\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb,mathrsfs}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\def\paperTitle{Bounded Gaps Between Primes: An Upper Bound of 152}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The authors would like to thank Eleanor M. Song and Lichen Zhang for very helpful discussions.}
\and Song Yue
}

\newcommand{\ind}{\mathbf 1}

\renewcommand{\d}{\mathrm{d}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\begin{document}

\date{December 17, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
Let $p_n$ be the $n$th prime and set $H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n)$.
Zhang~\cite{zha14} proved $H_1<7\times 10^7$.
Polymath8a~\cite{pol14} proved $H_1\le4680$.
Maynard~\cite{may15} proved $H_1\le600$.
Polymath8b~\cite{polb14} proved $H_1\le246$.
Stadlmann~\cite{sta26} proved $H_1\le240$.
Song and Yue~\cite{sy26_236} proved $H_1\le236$.
Axiom~\cite{axi26} reported $H_1\le212$.
OpenAI~\cite{oai26} reported $H_1\le186$.
Sharifi~\cite{g26} reported $H_1\le182$.
Song and Yue~\cite{sy26_176} proved $H_1\le176$.
Song and Yue~\cite{sy26_168} proved $H_1\le168$.
Song and Yue~\cite{sy26_162} proved $H_1\le162$.
Song and Yue~\cite{sy26_158} proved $H_1\le158$.
Song and Yue~\cite{sy26_156} proved $H_1\le156$.
In this paper, we prove that $H_1\le152$, so there are infinitely many pairs of consecutive primes that differ by at most $152$.
\end{abstract}

\newpage

\section{Introduction}
What is the smallest gap that occurs infinitely often between consecutive primes?
Let $p_n$ be the $n$th prime and set $H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n)$.
If $H_1$ is finite, it is precisely this smallest gap.
Since all primes greater than $2$ are odd, $H_1\ge2$.
The twin prime conjecture asserts that $H_1=2$, or equivalently, that there are infinitely many
primes $p$ for which $p+2$ is also prime.
A weaker question asks whether $H_1$ is finite.
A bound $H_1\le B$ guarantees that some fixed even integer $d$ with $2\le d\le B$
occurs infinitely often as a gap between consecutive primes.

For each fixed positive even integer $d$, let $\pi_d(x)$ be the number of primes $p\le x$ for which $p+d$ is also prime.
Hardy and Littlewood~\cite[Conjecture~B]{hl23} conjectured that, as $x\to\infty$,
\[
 \pi_d(x)\sim 2C_2\prod_{\substack{q\mid d\\q>2}}\frac{q-1}{q-2}
 \frac{x}{(\log x)^2},
 \qquad C_2:=\prod_{q>2}(1-\frac{1}{(q-1)^2}),
\]
where both products run over primes $q$.
For $d=2$, the first product is empty and the conjecture predicts
$\pi_2(x)\sim 2C_2x/(\log x)^2$.
For $d=6$, the product has a single factor $(3-1)/(3-2)=2$.
Thus the conjecture predicts asymptotically twice as many prime pairs with difference $6$
as with difference $2$.
Every pair of primes differing by $2$ is consecutive.
For $d=6$, however, $\pi_6(x)$ also counts pairs such as $(5,11)$ with a prime between them.

The prime number theorem implies that the average gap between consecutive primes up to $x$
is asymptotic to $\log x$.
How small can a gap be compared with this average?
Goldston, Pintz, and Y{\i}ld{\i}r{\i}m~\cite{gpy09} proved $H_1\le16$ under the Elliott--Halberstam conjecture
and established unconditionally that
\[
 \liminf_{n\to\infty}\frac{p_{n+1}-p_n}{\log p_n}=0.
\]
In other words, for every $\varepsilon>0$ there are infinitely many $n$ for which
$p_{n+1}-p_n<\varepsilon\log p_n$.
However small we take $\varepsilon$, the quantity $\varepsilon\log p_n$ still tends to infinity with $n$.
Can we replace $\varepsilon\log p_n$ by an absolute constant?

In 2013, Zhang~\cite{zha14} answered this question unconditionally by proving $H_1<7\times10^7$.
This was the first proof that some fixed even integer occurs infinitely often as a gap
between consecutive primes.
Later that year, Polymath8a~\cite{pol14} lowered the bound to $4680$.

One can also ask for several consecutive gaps to be small at the same time.
For a positive integer $m$, set $H_m:=\liminf_{n\to\infty}(p_{n+m}-p_n)$.
For instance, $H_2\le B$ means that the sum of two successive gaps is at most $B$
infinitely often.
More generally, $H_m\le B$ means that $[p_n,p_n+B]$ contains at least $m+1$ primes
for infinitely many $n$.

Maynard~\cite{may15} proved $H_1\le600$ and $H_m\ll m^3e^{4m}$ unconditionally,
and $H_1\le12$ under the Elliott--Halberstam conjecture.
In 2014, Polymath8b~\cite{polb14} proved the unconditional bounds $H_1\le246$,
$H_2\le398130$, and $H_m\ll m\exp((4-28/157)m)$, and obtained $H_1\le6$
under the generalized Elliott--Halberstam conjecture.
Under this last conjecture, at least one of $2$, $4$, and $6$ occurs infinitely often
as a gap between consecutive primes.
Song and Yue~\cite{sy26_h2_16192} proved the unconditional bound $H_2\le16192$ for three consecutive primes.

In 2026, Stadlmann~\cite{sta26} improved the unconditional bound from $246$ to $240$.
Song and Yue~\cite{sy26_236} proved $H_1\le236$.
Axiom~\cite{axi26} reported $H_1\le212$.
OpenAI~\cite{oai26} reported $H_1\le186$.
Sharifi~\cite{g26} reported $H_1\le182$.

Song and Yue~\cite{sy26_176} proved $H_1\le176$.
Song and Yue~\cite{sy26_168} lowered the bound to $168$.
Song and Yue~\cite{sy26_162} proved $H_1\le162$.
Song and Yue~\cite{sy26_158} reduced the bound to $158$.
Song and Yue~\cite{sy26_156} proved $H_1\le156$.

\subsection{Our Result}
We state our result as follows.
\begin{theorem}[Informal version of Theorem~\ref{thm:gap_152}]
\label{thm:intro_gap_152}
We have $H_1\le152$.
\end{theorem}

This improves the bound of Song and Yue~\cite{sy26_156} from $156$ to $152$. 

\begin{table}[!ht]
\centering
\caption{Upper bounds for $H_1$.}\label{tab:prime_gap_bounds}
\begin{tabular}{|c|l|l|r|}
\hline
\textbf{Year} & \textbf{Authors} & \textbf{Reference} & \textbf{$H_1\leq$}\\
\hline
2013 & Zhang & \cite{zha14} & $7\times 10^7$\\
2013 & Polymath8a & \cite{pol14} & $4680$\\
2013 & Maynard & \cite{may15} & $600$\\
2014 & Polymath8b & \cite{polb14} & $246$\\
2026 & Stadlmann & \cite{sta26} & $240$\\
2026 & Song and Yue & \cite{sy26_236} & $236$\\
2026 & Axiom & \cite{axi26} & $212$\\
2026 & OpenAI & \cite{oai26} & $186$\\
2026 & Sharifi & \cite{g26} & $182$\\
2026 & Song and Yue & \cite{sy26_176} & $176$\\
2026 & Song and Yue & \cite{sy26_168} & $168$\\
2026 & Song and Yue & \cite{sy26_162} & $162$\\
2026 & Song and Yue & \cite{sy26_158} & $158$\\
2026 & Song and Yue & \cite{sy26_156} & $156$\\
\hline
2026 & This paper & Theorem~\ref{thm:intro_gap_152} & $152$\\
\hline
\end{tabular}
\end{table}
\section{Preliminaries}\label{sec:dhl33_preliminaries}

\subsection{Root measures and quadratic forms}\label{sec:ext_root}

\begin{definition}[Coordinate factors, {Song and Yue~\cite[Definitions 3.837--3.838 and 3.953]{sy26_156}}]\label{def:ext_coordinate}
Put $Y:=0.2866$, $X:=0.2628609$, $a:=0.14825$, $d:=Y/3477$ and $z:=(t-0.01)/(t+0.01)$.
Put $P_i(t):=P_i^o(t)$ for $1\le i\le13$ as in Definition~\ref{def:rep_cubic}, with $10^{-15}$
as the unit for the Legendre coefficients in $z$.
\end{definition}

\begin{definition}[Roots, {Song and Yue~\cite[Definitions 3.953 and 3.1092--3.1093]{sy26_156}}]\label{def:ext_measure}
Put $t(u):=\log_x u$, $w:=\log\log\log x$, $W_0:=\prod_{p\le w}p$ and $b_1:=\varphi(W_0)\log x/W_0$.
A root on $n$ sites has positive integer entries $r_j$ of squarefree product $r$ supported on $w<p\le x^a$.
Give it mass $\mu_{x,n}(\mathbf r):=1/(b_1^n\varphi(r))$ and write $s:=t(r)$.
\end{definition}

\begin{definition}[Retained tests, {Song and Yue~\cite[Definitions 3.855--3.856 and 3.971]{sy26_156}}]\label{def:ext_test}
After one deletion let $s'$ be the retained total and $C(y)$ the sum of retained prime lengths at least $y$.
Use $(s_*,b,b',c_*,e_*)$ equal to $(0.2133,0.1798,0.239258,0.25292,0.325858)$
for the inner test and $(0.23698,0.2,0.262938,0.272938,0.346058)$ for the outer test.
\end{definition}

\begin{definition}[Low test, {\cite[Definitions~3.855--3.856 and~3.971]{sy26_156}}]\label{def:ext_smalltest}
For $s'>s_*$ and $2\cdot10^{-6}\le y<0.007$, require
$C(y)\le b$ or $C(y)+1.5y\le\max(s',b')$ in Definition~\ref{def:ext_test}.
Apply the outer test at every deletion and the inner test also if $s\le X$.
\end{definition}

\begin{definition}[Rounded test, {Song and Yue~\cite[Definitions 3.972--3.974]{sy26_156}}]\label{def:ext_rounded}
Put $\epsilon:=1/2000$, $y_j:=0.007+0.0015j$ for $0\le j\le28$ and
$B_j:=\lfloor\max(b,\min(c_*-1.5y_{j+1},e_*-3y_{j+1}))/\epsilon\rfloor$ for $j<28$.
Require $\sum_{p\mid r,\,t(p)\ge y_j}\lceil t(p)/\epsilon\rceil\le B_j$ on $0.2133<s\le X$ with the inner constants
and on $X<s\le Y$ with the outer constants of Definition~\ref{def:ext_test}.
\end{definition}

\begin{definition}[Probe constants, {Song and Yue~\cite[Definitions 3.998--3.999 and 3.1030]{sy26_156}}]\label{def:ext_lists}
Use the lengths $u$, centers $c_u$ and divisors $g_m$ of Table~A.5 there.
Definitions~\ref{def:rep_divisors} and~\ref{def:rep_probe} give these values for $0\le m\le5$, with $g_0=1$.
\end{definition}

\subsection{One-site limits}\label{sec:ext_sites}

\begin{definition}[Root factors, {Song and Yue~\cite[Definitions 3.1005--3.1006]{sy26_156}}]\label{def:ext_local}
For independent $I_p$ of mean $1/p$ taking values in $\{0,1\}$, use $w<p\le x^a$ and $t_p:=t(p)$.
Put $\lambda_p:=(1-pI_p)/(p-1)$, $Z(r):=b_1^{-1/2}\prod_p(1+e^{\mathrm irt_p}\lambda_p)$
and $V(z):=\prod_{I_p=1}(1-e^{-zt_p})$. Write $\mathcal L:=\log x$ and
$d_x(r):=b_1^{-1}\exp(\sum_p\cos(rt_p)/p)$.
\end{definition}

\begin{definition}[Norms, {\cite[Definition~3.1006]{sy26_156}}]\label{def:ext_localnorm}
For real $r$ put $m(r):=\min(1+|r|,\mathcal L)$ and
$J_x(r):=\int_\mathbb R\|Z(r)V(1+\mathrm iv)\|_2\d v/(1+v^2)$
with Definition~\ref{def:ext_local}.
\end{definition}

\begin{lemma}[{\cite[Lemmas 3.1007--3.1008]{sy26_156}}]\label{lem:ext_freq}
For fixed $K$ and $|r|\le\mathcal L^K$, $m(r)d_x(r)+J_x(r)\ll(\log\mathcal L)^{O_K(1)}$.
For $|r|\le\mathcal L^{1/4}$ the bounds are $O(1),O(\log(2+|r|))$.
\end{lemma}

\begin{definition}[Site measures, {\cite[Definitions 3.1022--3.1024 and 3.1037--3.1038]{sy26_156}}]\label{def:ext_site}
Use the three measures $\nu_\varnothing,\nu_u,\nu_{uv}$ on the nonnegative quadrant there,
with the full diagonal exclusion $C$ and one factor $1/(0.4u)$ per probe of length $u$.
For centering replace each probe by itself minus $c_u/(0.4u)$, expanding by linearity.
\end{definition}

\begin{lemma}[{\cite[Lemmas 3.1012, 3.1014, 3.1025, 3.1039]{sy26_156}}]\label{lem:ext_kernel}
Paired sites converge at fixed frequencies to the transforms in Definition~\ref{def:ext_site}. The diagonal density decreases.
\end{lemma}

\begin{lemma}[{Song and Yue~\cite[Lemma 3.1040]{sy26_156}}]\label{lem:ext_variation}
For $\nu$ in Definition~\ref{def:ext_site} before centering,
$\int e^{-5(x+y)}|f(x)g(y)|\d|\nu|(x,y)\le C_\nu\|f\|_2\|g\|_2$
with $C_\nu=1,3.3,400$ in order.
\end{lemma}

\begin{definition}[Prime lists, {Song and Yue~\cite[proof of Lemma 3.977]{sy26_156}}]\label{def:ext_listdef}
For fixed $0<y\le a$, split one capped root coordinate into a residual length from primes
of length below $y$ and a list of the $j$ prime lengths $v_l\in[y,a]$. Use the mass
of Definition~\ref{def:ext_measure} with $n=1$, restricted to total length at most $Y$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[Lemma 3.958 and proof of Lemma 3.977]{sy26_156}}]\label{lem:ext_split}
In Definition~\ref{def:ext_listdef} the weak limit for symmetric tests is
$\rho_y(u)\d u\prod_l(\d v_l/v_l)/j!$ on $u+\sum_l v_l\le Y$, where $0\le\rho_y\le1$.
\end{lemma}

\subsection{Progressions and prime factors}\label{sec:ext_prime}

\begin{lemma}[Nonvanishing, {Alp\"oge~\cite{alp26}, Sutherland~\cite[statement~3]{sut26}}]\label{lem:ext_prime_zero}
For every Dirichlet character $\chi$, $L(s,\chi)\ne0$ for $\Re s>1/2$ away from the principal pole.
\end{lemma}

\begin{definition}[Discrepancy]\label{def:ext_prime_error}
Let $\Delta(f;q,u)$ be the sum in $u\bmod q$ minus the mean over units.
For the given squarefree moduli and unit lists, write $f\in\mathcal E$ if for all fixed $D,L>0$ we have
$\sum_q\tau(q)^D\max_u|\Delta(f;q,u)|\ll_{D,L}x(\log x)^{-L}$.
\end{definition}

\begin{definition}[Smooth convolution]\label{def:ext_prime_smoothdata}
Use the factors $\alpha,\psi$ of~\cite[Definitions~2.2 and~4.6]{sy26_158} at $M,N$ with $MN\asymp x$.
For squarefree $q$ put $\theta:=\log_x q\in[0.52,0.592]$ and $\lambda:=2\theta-1$.
Fix $0<\nu<10^{-3}$. Require $\log_x N\ge2\theta-3/4+5\nu$ and
$\log_x r\in[\lambda+2\nu,\lambda+3\nu]$ for some $r\mid q$.
\end{definition}

\begin{lemma}[One smooth factor, {\cite[Theorem~4.7]{sy26_158}}]\label{lem:ext_prime_smooth}
In Definitions~\ref{def:ext_prime_error}--\ref{def:ext_prime_smoothdata} the sum for $\alpha*\psi$ is $O_D(x^{1-\nu/2})$ for bounded unit lists at each prime.
\end{lemma}

\begin{lemma}[Two divisors, {\cite[Lemma~3.845]{sy26_158}}]\label{lem:ext_prime_bilinear}
Under~\cite[Definitions~3.840--3.844]{sy26_158}, $\sum_{b\in\mathcal D}|\Delta(\alpha*\beta;b,a_b)|\ll_L x(\log x)^{-L}$ for every fixed $L>0$.
\end{lemma}

\begin{lemma}[Cubic mean square, {\cite[Theorem~4.97]{sy26_158}}]\label{lem:ext_prime_cubic}
For the sums of~\cite[Definitions~4.77--4.80]{sy26_158}, with $RZ\le Q^2$ and $R^4M\le Q$, one has $\sum_{r,q}|T_{r,q}|^2\le x^{o(1)}RQ^2 Z$.
\end{lemma}

\begin{definition}[Shift moduli]\label{def:ext_prime_moduli}
Use the $34$ shifts, $W_0,b_1,c$ and $g_i$ of~\cite[Definitions~3.796--3.797]{sy26_156}.
At deletion $i$ use $q=W_0v$ for squarefree $v$ dividing the product of two retained roots.
Allow $c+h_i$ on $W_0$ and $h_i-h_j$ for $j\ne i$ at each prime of $v$.
\end{definition}

\begin{lemma}[Harmonic mass, {\cite[Lemma~3.748]{sy26_156}}]\label{lem:ext_prime_mass}
For each fixed $0<y\le0.2866$ the sum of $\mu^2(s)/\varphi(s)$ over $s\le x^y$ coprime to $W_0$ is $yb_1+o(b_1)$.
\end{lemma}

\begin{definition}[List tests]\label{def:ext_prime_lists}
Use the piecewise continuous tests $P$ of~\cite[Definitions~3.882--3.883]{sy26_156}
on squarefree lists with prime lengths at least $\rho$, $0.07\le\rho<1$.
Set $m(P):=\int P\,\d\nu_\rho$ with prime mass one.
A regular box is a symmetric indicator with finitely many fixed affine cuts,
null walls on composite slices and a limiting value at primes.
\end{definition}

\begin{lemma}[List means, {\cite[Lemma~3.783]{sy26_156}}]\label{lem:ext_prime_means}
For a regular box test $P$, the sum of $g_i(m)P(m)$ is $(m(P)+o(1))x/\log x$.
\end{lemma}

\begin{lemma}[Short products, {\cite[Lemma~3.780]{sy26_156}}]\label{lem:ext_prime_short}
On the moduli of Definition~\ref{def:ext_prime_moduli} for short pairs of~\cite[Definition~3.765]{sy26_156},
$g_iP\in\mathcal E$ for fixed regular boxes.
\end{lemma}

\begin{definition}[Signed tests]\label{def:ext_prime_signs}
Put $\pi:=\ind_{\mathbb P}$. Use $F_\pm,\chi_j,E,e,f$ from~\cite[Definitions~3.804, 3.807--3.811]{sy26_156}
with cutoffs $0.40352,\rho=0.19$ and $M_{\rm tr}$ of~\cite[Definitions~3.825--3.826]{sy26_156} with cutoff $0.403521$.
The two root classes are the inner and second supports of~\cite[Definitions~3.799--3.800]{sy26_156}.
\end{definition}

\begin{lemma}[Signs, {\cite[Lemmas~3.810--3.813]{sy26_156}}]\label{lem:ext_prime_signmass}
On $\operatorname{supp}g_i$ for large $x$, $F_-=\pi-E$, $F_+=\pi+(12/5)\chi_4$, $E=24\chi_5$.
The means are $1-e,1+f$, with $0\le e<417\cdot10^{-9}$ and $0\le f<64081\cdot10^{-9}$.
\end{lemma}

\begin{lemma}[Signed progressions, {\cite[Lemmas~3.823 and~3.831]{sy26_156}}]\label{lem:ext_prime_signed}
In Definition~\ref{def:ext_prime_signs}, $g_iF_\pm\in\mathcal E$ for inner by second pairs and $g_i M_{\rm tr}\in\mathcal E$ for second by second pairs.
\end{lemma}

\begin{lemma}[Marked triples, {\cite[Lemmas~3.827--3.828]{sy26_156}}]\label{lem:ext_prime_triples}
On $\operatorname{supp}g_i$ for large $x$, with $y=0.0268$, $E\le(24/(10y)+o(1))M_{\rm tr}$
and $(24/(10y))\sum_{l\in\mathcal L}1/l\le0.00047232+o(1)$ for the triples $\mathcal L$.
\end{lemma}

\begin{definition}[Mixed pairs]\label{def:ext_prime_mixed}
Use the pairs of~\cite[Definitions~3.854--3.856]{sy26_156} of total length at most the indicated level.
At levels $T_j$ use $S_j,E_j,\mathfrak m_j$ of~\cite[Definitions~3.861, 3.884 and~3.892]{sy26_156}.
At levels indexed by $171\le c\le186$ use $F_{cj}$ of~\cite[Definitions~3.912--3.920]{sy26_156}
with the applicable row $j$.
\end{definition}

\begin{lemma}[Mixed discrepancies, {\cite[proofs of Theorem~3.890 and Lemmas~3.897, 3.919]{sy26_156}}]\label{lem:ext_prime_replace}
In Definition~\ref{def:ext_prime_mixed}, $g_i(\pi-E_j)$ and $g_i(\pi-F_{cj})$ belong to $\mathcal E$ at their respective levels.
\end{lemma}

\begin{lemma}[Merged tests, {\cite[proof of Theorem~3.890]{sy26_156}}]\label{lem:ext_prime_merged}
At $T_0$ of Definition~\ref{def:ext_prime_mixed}, $g_i(P-\ind_{S_0}\Phi_P)\in\mathcal E$ for box tests $P$, with $\Phi_P$ from~\cite[Definition~3.885]{sy26_156}.
\end{lemma}

\begin{definition}[Layer costs]\label{def:ext_prime_pair}
Take the bins $u_a$, widths $\delta_j/18$, cutoffs $y_{ab}$, weights $w_{ab}$
and costs $\mathfrak m_j,p_j$ of~\cite[Definitions~3.892, 3.900, 3.902 and Tables~A.10--A.11]{sy26_156}.
Use the multiplier $w_{ab}/y_{ab}$ as in~\cite[proof of Lemma~3.903]{sy26_156}.
See Definitions~\ref{def:rep_layers}--\ref{def:rep_lrows} for the values.
\end{definition}

\begin{lemma}[Nested tests, {\cite[Lemmas~3.893 and~3.901]{sy26_156}}]\label{lem:ext_prime_nested}
For $1\le j\le69$, $0\le m(E_j-E_{j-1})\le \mathfrak m_j$.
The pair cover on each $S_j$ has weight at least $24$ for $0\le j\le69$.
\end{lemma}

\begin{definition}[Auxiliary squares]\label{def:ext_prime_squares}
Use $B_y^\circ$ and the marks of~\cite[Definitions~3.739, 3.746, 3.753--3.756, 3.920--3.924]{sy26_156}.
For $1\le j\le5$ take $K_j$ successively equal to $3331,3364,3402,3438,3477$
and $Y_j$ equal to $3250,3200,3140,3080,3015$, respectively.
\end{definition}

\begin{definition}[Exterior weights]\label{def:ext_prime_weights}
Take $B_v,s_v$ from~\cite[Definitions~3.753--3.756]{sy26_156}. For row $j$ use
$w_0,w_P,B_P,u(P)$ of~\cite[Definitions~3.922--3.924 and Table~A.12]{sy26_156}.
Definitions~\ref{def:rep_base} and~\ref{def:shares_integer} give the weights.
Put $\kappa:=0.99944584064$. Let $b_v^*,b_P^*$ denote $\sum_d c_d/d$ over
marked divisors with $d=c_d=1$ on unmarked terms.
\end{definition}

\begin{definition}[Prefix indices]\label{def:ext_prime_indices}
Use the grouping of~\cite[Definitions~3.908, 3.913, 3.920 and~3.941]{sy26_156}.
For prefix $k$ take the least $j$ with $k\le K_j$ in Definition~\ref{def:ext_prime_squares}.
Put $s_c:=\lfloor T/d\rfloor$ for $T:=(c/400+1.7)/4-30\cdot10^{-6}$ at $171\le c\le186$.
\end{definition}

\begin{lemma}[Exterior masses, {\cite[Lemmas~3.755, 3.760, 3.925--3.926]{sy26_156}}]\label{lem:ext_prime_outer}
In Definition~\ref{def:ext_prime_weights}, $\sum_v s_v b_v^*\le\kappa+o(1)$,
$b_P^*\le u(P)+o(1)$ and $\sum_{P\ne\emptyset}w_P=1-w_0$.
\end{lemma}

\begin{definition}[List values, {\cite[Definition~3.927]{sy26_156}}]\label{def:pr_values}
On the lists of Definition~\ref{def:ext_prime_lists} with $\rho:=0.07$, put
$T_y:=\sum_I(-1)^{|I|}(y-\sum_{i\in I}u_i)_+$ over subsets of positions.
Use $T_y^2/y$ for $B_y^\circ$ and match the marked positions in each component.
\end{definition}

\begin{lemma}[List limits, {\cite[Lemmas~3.790 and~3.928]{sy26_156}}]\label{lem:ext_prime_den}
Each component of Definition~\ref{def:ext_prime_weights} equals its value of
Definition~\ref{def:pr_values} up to $o(1)$ uniformly on the lists.
\end{lemma}

\begin{definition}[Cells, {\cite[Definitions~3.929--3.937]{sy26_156}}]\label{def:pr_cells}
Use the sorted bins $q_i:=\lfloor200u_i\rfloor$, slice height $h:=200-\sum_i q_i$,
$A_c:=\lceil c/2\rceil$, mass bound $W$, square bounds $t_y$ and base lower bound $K_0$.
Let $L_j$ be the sum of the rounded nonempty terms of~\cite[Definition~3.937]{sy26_156}.
Put $I_*:=[0.19295,0.20470]$.
\end{definition}

\begin{lemma}[Cell bounds, {\cite[Lemmas~3.932, 3.935 and~3.938]{sy26_156}}]\label{lem:ext_prime_cells}
Retained lists lie a.e. in these cells with mass $\le W$ per cell.
Low means bin sum $<A_c$, and $0\le t_y\le T_y^2$.
\end{lemma}

\begin{lemma}[Merged bins, {\cite[proof of Lemma~3.940]{sy26_156}}]\label{lem:pr_mergedbins}
On $S_0$ all mergers are retained, with bins $38$--$40$, $77$--$80$, $119$--$122$, $159$--$161$, $200$
by block size and singleton lengths in $I_*$.
\end{lemma}

\begin{definition}[Retained forms]\label{def:ext_prime_forms}
Use the divisor sums $D_i(R)$, inner products $(R,S)_x$ and pairings $[R,S]_P$
of~\cite[Definitions~3.857--3.858]{sy26_156}. For $n$ retained sites the first two
use $b_1^{-n}$ and the pairing sums the averages of $P(m_i)D_i(R)D_i(S)$
over the deletions.
\end{definition}

\begin{lemma}[Cell quadrature, {\cite[Lemma~3.848]{sy26_156}}]\label{lem:ext_prime_cell}
On each cell of width $h=10^{-5}$ the nine-node rule of~\cite[Definition~3.847]{sy26_156} integrates $P_iP_j$ with absolute error below $10^{-16}h$.
\end{lemma}

\subsection{Coordinate integrals and discarded roots}\label{sec:ext_mask}

\begin{definition}[Coordinate densities, {Song and Yue~\cite[Definition 3.959]{sy26_156}}]\label{def:ext_mask_density}
Use Definitions~\ref{def:ext_coordinate} and~\ref{def:ext_measure} and put $\rho(t):=1-\log\max(1,t/a)$ for $t\ge0$.
For the thirteen factors $P_i$ set $f_{ij}:=P_iP_j\rho$ and $g_{ij,n}:=f_{ij}^{*n}$ for $n\ge1$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[Lemmas 3.958 and 3.963]{sy26_156}}]\label{lem:ext_mask_coordinate}
On $[0,Y]$ the capped coordinate measure tends weakly to $\rho(t)\d t$.
Each $P_i$ decreases from below $30$ to zero and $\int_0^\infty P_i^2<1.04$.
\end{lemma}

\begin{definition}[Transform, {Song and Yue~\cite[Definition 3.962]{sy26_156}}]\label{def:ext_mask_spec}
For fixed $i,j$ in Definition~\ref{def:ext_mask_density} set $T:=2Y$, $q_m:=147+2\pi\mathrm i m/T$
and $b_m:=\int_0^\infty e^{-q_mt}f_{ij}(t)\d t$ for $m\in\mathbb Z$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[proof of Lemma 3.966]{sy26_156}}]\label{lem:ext_mask_variation}
In Definition~\ref{def:ext_mask_spec}, $\|f_{ij}\|_1<1.06$, $\|f_{ij}\|_\infty\le900$ and
$2\pi|m b_m|\le1820T$.
\end{lemma}

\begin{definition}[Integration rules, {Song and Yue~\cite[proofs of Lemmas 3.965, 3.968 and 3.969]{sy26_156}}]\label{def:ext_mask_rules}
For $b_m$ of Definition~\ref{def:ext_mask_spec} use partial fractions and the $40$-node rule for the logarithm.
For the first two primitives of $P_i\rho$ use degree $31$ on the mesh $0.0021581/16$,
starting at $0$ and at $a$ for the two parts.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[proofs of Lemmas 3.965 and 3.969]{sy26_156}}]\label{lem:ext_mask_errors}
In Definition~\ref{def:ext_mask_rules} the errors per monomial are below $10^{-45}$ before the logarithmic prefactor and $10^{-33}$ per primitive step.
\end{lemma}

\begin{definition}[Low thresholds, {Song and Yue~\cite[Definitions 3.971 and 3.978]{sy26_156}}]\label{def:ext_mask_low}
For $y=0.007(25/27)^j$, $1\le j\le107$, let $u$ be the sum of prime lengths below $y$ in one coordinate of length $t\le Y$ in Definition~\ref{def:ext_test}. Set $M_i(y):=\int_0^Y e^{-15t/y}P_i(t)^2\d t+\frac1{15}\int_y^Y P_i(t)^2\d t$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[Lemma 3.979 and proof of Lemma 3.981]{sy26_156}}]\label{lem:ext_mask_tilt}
In Definition~\ref{def:ext_mask_low}, the limiting integrals of $e^{-15u/y}P_i^2$ and $e^{-15u/y}$ are at most $M_i(y)$ and $(y+Y)/15$.
\end{lemma}

\begin{definition}[Rounded sums, {Song and Yue~\cite[Definition 3.982]{sy26_156}}]\label{def:ext_mask_rounded}
For $0\le j<28$ in Definition~\ref{def:ext_rounded} mark a coordinate by $\sum_{t(p)\ge y_j}\lceil t(p)/\epsilon\rceil$ over its primes.
For either cutoff sequence take $B_{-1}:=615$ and $I_j:=\{B_j+1,\ldots,B_{j-1}\}$.
Put $\beta_{mk}:=[z^m](\sum_{r=15+3j}^{297}z^r\log(r/(r-1)))^k/k!$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[Lemma 3.983]{sy26_156}}]\label{lem:ext_mask_majorant}
In Definition~\ref{def:ext_mask_rounded} the limiting measure for mark $m$ is dominated by
$\sum_{k\ge0}\beta_{mk}\ind_{t\ge(m-k)\epsilon}\d t$.
\end{lemma}

\begin{definition}[Marked transforms, {Song and Yue~\cite[Definitions 3.984--3.985]{sy26_156}}]\label{def:ext_mask_marked}
In Definition~\ref{def:ext_mask_rounded} put $\nu:=177$, $\tau:=0.16$, $\omega:=2\pi/\tau$,
$r:=(m-k)\epsilon$ and $b_{mk}:=\beta_{mk}e^{\nu k\epsilon}$. Use $0\le k\le m\le615$,
$r<0.287$ and $W(m):=\sum_k b_{mk}/\nu$.
\end{definition}

\begin{definition}[Marked coefficients]\label{def:ext_mask_z}
With Definition~\ref{def:ext_mask_marked}, for $p\in\mathbb Z$ and rows $i,i'$ set
$Z_p(m):=\sum_k b_{mk}e^{-\mathrm i p\omega r}\int_r^{0.287}
e^{-(\nu+\mathrm i p\omega)(t-r)}P_i(t)P_{i'}(t)\d t$.
Use $W,Z_p$ as polynomials with coefficients indexed by $m$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[proof of Lemma 3.988]{sy26_156}}]\label{lem:ext_mask_l1}
In Definition~\ref{def:ext_mask_z}, $\sum_m W(m)<27/177$ and
$\sum_m|Z_p(m)|\le1500/(|p|\omega)$ for $p\ne0$.
\end{lemma}

\begin{definition}[Quadrature for marks, {Song and Yue~\cite[proof of Lemma 3.992]{sy26_156}}]\label{def:ext_mask_markrule}
For $|p|\le256$ split the integrals in Definition~\ref{def:ext_mask_z} at multiples of $\epsilon$.
Use $32$ Gauss--Legendre nodes per cell on each of the seven monomials,
with the exponential based at the left endpoint of the cell.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[proof of Lemma 3.992]{sy26_156}}]\label{lem:ext_mask_cellerror}
The error in Definition~\ref{def:ext_mask_markrule} per monomial per cell is below $10^{-32}$.
\end{lemma}

\subsection{Exponential sums and interpolation}\label{sec:ext_fourier}

\begin{definition}[Collection, {Song and Yue~\cite[proofs of Lemmas 3.1036 and 3.1079]{sy26_156}}]\label{def:ext_fourier_collection}
Match positions in the two lists by partial bijections. Sort singles, pairs and entries of pairs,
then collect equal products. At each active degree group the products by a common left
factor using the prefix and suffix counts of the cited construction.
\end{definition}

\begin{definition}[Sites, {Song and Yue~\cite[Definitions 3.1034, 3.1038 and 3.1041--3.1045]{sy26_156}}]\label{def:ext_fourier_sites}
Order the normalized sites as untouched, single and pair.
For $p,q\ge0$ put $\beta:=\pi p/0.8$, $\tau:=\pi(2q+1)/T$ and
$\sigma_p:=(4-2\ind_{p=0})/(0.8T)$. Write $s,t$ for the two exponential parameters,
$h:=s+t$, $d:=s-t$ and $W(h):=\exp(-\int_a^\infty e^{-hv}\d v/v)$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[Lemmas 3.1040, 3.1046 and proof of Lemma 3.1048]{sy26_156}}]\label{lem:ext_fourier_decay}
At damping five the uncentered bounds are $230/p$ for $p>0$ and $3.5,480$
for all $p$ on the active sites.
\end{lemma}

\begin{definition}[Exponential rows, {Song and Yue~\cite[Definitions 3.1049--3.1055 and 3.1063]{sy26_156}}]\label{def:ext_fourier_nodes}
Write $e^{-5v}P_i(v)=\sum_{k=0}^3a_{ik}f_k(v)$. Use the $132$ nodes of orders $36,32,32,32$
to replace $f_k$ by $\sum_\nu q_{\nu k}e^{-\lambda_\nu v}$.
Put $m_\nu:=\max_i\sum_k|a_{ik}q_{\nu k}|$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[Lemmas 3.1043, 3.1054 and 3.1056]{sy26_156}}]\label{lem:ext_fourier_residual}
Definition~\ref{def:ext_fourier_nodes} changes each site by less than $10^{-20}$ at all frequencies.
\end{lemma}

\begin{definition}[Arithmetic, {Song and Yue~\cite[Definitions 3.1072--3.1074]{sy26_156}}]\label{def:ext_fourier_arithmetic}
Use binary64 rounded to nearest with separate products and sums.
Take midpoints of intervals of radius below $2^{-66}$ before rounding.
Reduce phases to the nearest multiple of $2\pi/4096$ and use degree five in the remainder.
Use the three cases for $W$ in the proof of Lemma 3.1076 of~\cite{sy26_156}.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[proof of Lemma 3.1076]{sy26_156}}]\label{lem:ext_fourier_phase}
With Definition~\ref{def:ext_fourier_arithmetic}, the phase error is below $2\cdot10^{-15}$
and the relative error for $W(h)$ is below $5\cdot10^{-15}$ for the node sums.
\end{lemma}

\begin{definition}[Site radii, {\cite[Definitions 3.1072--3.1073]{sy26_156}}]\label{def:ext_fourier_radii}
Sum absolute terms with $m_\nu m_\mu$, decays and normalizers.
For active terms separate $1/(st)=(1/s+1/t)/h$ and the constant and linear terms of the mixed
exponential. Use $|\Re z|+|\Im z|$ for rational factors and $W$.
Scale by $6\cdot10^{-14}$ for untouched and $1.6\cdot10^{-12}$ for active entries.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[Lemma 3.1076]{sy26_156}}]\label{lem:ext_fourier_round}
For $T=0.656$, damping five and $p<126$, the radii
of Definition~\ref{def:ext_fourier_radii} suffice with absolute centering and $10^{-20}$ per active site.
\end{lemma}

\begin{definition}[Absolute sums, {Song and Yue~\cite[Definition 3.1078 and proofs of Lemmas 3.1079 and 3.1081]{sy26_156}}]\label{def:ext_fourier_positive}
For each block let $C$ be its polynomial with absolute coefficients.
For moduli $v$ and radii $e$ take $C(v+e)$ for size and
$e\cdot\nabla C(v+e)$ for error, using the same rule for products.
\end{definition}

\begin{definition}[Knot sums, {Song and Yue~\cite[Definitions 3.1058 and 3.1077]{sy26_156}}]\label{def:ext_fourier_knots}
For an affine spline with zero exterior use the left minus right value $e_j$ and right minus
left slope $f_j$ at each knot $t_j$. For $\Re z=5$ put
$R(z):=\sum_j e^{5t_j}(|e_j|/|z|+|f_j|/|z|^2)$.
Add bounds for differences of splines.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[proofs of Lemmas 3.1059 and 3.1079]{sy26_156}}]\label{lem:ext_fourier_radial}
The transform is $\sum_j e^{zt_j}(e_j/z+f_j/z^2)$.
For $T=0.656,p<126,q<1968$ the radius is $2.8\cdot10^{-14}R(z)$.
\end{lemma}

\begin{definition}[Taylor bounds, {Song and Yue~\cite[Definitions 3.1060--3.1063]{sy26_156}}]\label{def:ext_fourier_taylor}
Fix $\Omega>\beta$ and set $x:=\Omega/\tau$. Coefficient $j$ of a polynomial in $y$ bounds
the absolute $j$th derivative in $x$ divided by $j!$ on $[0,1]$, for $0\le j\le6$.
For $x/(\pm\mathrm i\omega+zx)$ take $v+\omega v^2\sum_{j=1}^6(|z|v)^{j-1}y^j$
where $v:=1/(\omega-|\Im z|)$ and $\omega>|\Im z|$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[Lemmas 3.1062 and 3.1064]{sy26_156}}]\label{lem:ext_fourier_majorant}
With fixed phases, absolute partial fractions in $1/s,1/d$ and their transposes
bound the uncentered Taylor coefficients.
\end{lemma}

\begin{definition}[Interpolation, {Song and Yue~\cite[Definitions 3.1057 and 3.1068]{sy26_156}}]\label{def:ext_fourier_grid}
For $T=0.656$ set $Q:=1968$, $\Omega:=2\pi Q/T$ and $q:=Q+r+656m$,
$0\le r<656$, $m\ge0$. At fixed $r$ retain the phases and interpolate in $x$
at $x_l\in\{1,9,24,40,55,63\}/64$ after removing $\tau^{-2}$ and the knot phases.
Write $\ell_l$ for the cardinal polynomials and $\delta:=0.0021581$.
\end{definition}

\begin{definition}[Residue moments, {Song and Yue~\cite[Definitions 3.1068 and 3.1070]{sy26_156}}]\label{def:ext_fourier_moments}
For $|n|\le105$ and Definition~\ref{def:ext_fourier_grid} put
$x_m':=3/(m+3+(r+1/2)/656)$ and $\zeta_n:=\exp(2\pi\mathrm i n\,1581/10000)$.
Set $M_{rnl}:=\sum_{m\ge0}\zeta_n^m(x_m')^2\ell_l(x_m')$ and
$\tau_r:=\pi(2Q+2r+1)/T$.
\end{definition}

\begin{lemma}[{Song and Yue~\cite[Lemmas 3.1069 and 3.1071]{sy26_156}}]\label{lem:ext_fourier_moment}
For knot difference $n\delta$ the weight of node $l$ is $e^{\mathrm i\tau_r n\delta}M_{rnl}/\Omega^2$.
The moment error before conversion is below $10^{-14}$.
\end{lemma}

\begin{lemma}[{Song and Yue~\cite[proofs of Lemmas 3.1067 and 3.1081]{sy26_156}}]\label{lem:ext_fourier_error}
In Definition~\ref{def:ext_fourier_grid}, $\sup_{[0,1]}|\prod_l(x-x_l)|<1.106/2048$,
$|M_{rnl}|<8$ and $\sum_{q\ge Q}\tau^{-2}\le Q/\Omega^2$.
\end{lemma}

\subsection{Cubic reciprocal sums}\label{sec:tr_inputs}

\begin{definition}[Scales]\label{def:tr_scale}
In the reciprocal sums $U\preccurlyeq V$ means $|U|\ll_\epsilon x^\epsilon V$ for every $\epsilon>0$.
All scales, integer parameters and real frequencies have at most polynomial size in $x$.
Smooth weights have fixed compact support in $(0,\infty)$ with each fixed derivative $\preccurlyeq1$.
\end{definition}

\begin{definition}[Characters]\label{def:tr_chars}
Set characters to zero off the units and compare them on the units of the least common multiple of their moduli.
Put $e_f(t):=\exp(2\pi\mathrm i t/f)$ and $\tau_f(\rho):=\sum_{t\bmod f}\rho(t)e_f(t)$.
A star on a character sum restricts it to primitive characters.
\end{definition}

\begin{lemma}[Logarithm, {\cite[proof of Lemma~3.874]{sy26_156}}]\label{lem:tr_log}
For nonprincipal $\xi\bmod q$, $\Re s\ge1/2+\epsilon$ and some $\delta(\epsilon)>0$,
$|\log L(s,\xi)|\ll_\epsilon(\log(2q(2+|\Im s|)))^{1-\delta}$ for the Euler branch.
\end{lemma}

\begin{definition}[Equal products]\label{def:tr_hyper}
For a prime $p$ take two lists of characters $a_i,b_i$ modulo $p$, $1\le i\le n$, with every $a_i\ne b_j$.
Put $\mathcal H:=\sum_{\prod_i u_i=\prod_i v_i}\prod_i (a_i(u_i)\overline{b_i(v_i)}e_p(u_i-v_i))$,
where all entries are units in $\mathbb F_p$ and the equality is in $\mathbb F_p$.
\end{definition}

\begin{lemma}[Katz, {Xi~\cite[Lemma~2.2]{xi18}}]\label{lem:tr_katz}
In Definition~\ref{def:tr_hyper} with $n\ge1$, $|\mathcal H|\le n p^{n-1/2}$, including repetitions within either list.
\end{lemma}

\begin{definition}[Frequency factors, {\cite[Definition~4.79]{sy26_158}}]\label{def:tr_freq}
Use the Dirichlet convolution $w$ of $W_i(n/H_i)\ind_{(n,d_i)=1}$ for $1\le i\le3$,
where $H_i\ge1$ and the $W_i$ satisfy Definition~\ref{def:tr_scale}.
Put $H:=H_1H_2H_3$. For positive integers $g,d$ the effective length of $w(gu)\ind_{(u,d)=1}$ is $H/g$.
\end{definition}

\begin{definition}[Frequency sum]\label{def:tr_freqsum}
In Definition~\ref{def:tr_freq} put $F(\xi,t):=\sum_{(u,d)=1} w(gu)\xi(u)u^{\mathrm i t}$.
Let $f$ be the conductor of $\xi$ and fix $\epsilon>0$.
\end{definition}

\begin{lemma}[Frequency estimates, {\cite[Lemma~4.94 and proof]{sy26_158}}]\label{lem:tr_freqbound}
In Definition~\ref{def:tr_freqsum}, $F(\xi,t)\preccurlyeq\sqrt{H/g}$ if $f>1$ or $|t|>x^\epsilon$.
For $f>1$ also $F(\xi,t)\preccurlyeq f^3(1+|t|)^3$.
\end{lemma}

\begin{definition}[Cubic kernel, {\cite[Definition~4.77]{sy26_158}}]\label{def:tr_kernel}
For squarefree $f$ and the characters of Definition~\ref{def:tr_chars} put
$K_f(t):=(f\varphi(f))^{-1}\sum_{\rho\bmod f}^*\tau_f(\rho)^3\bar\rho(t)$.
Set the value at a fraction to zero if either entry is a nonunit.
\end{definition}

\begin{lemma}[Local bounds, {\cite[Lemma~4.78]{sy26_158}}]\label{lem:tr_localbounds}
For $f=rq$ in Definition~\ref{def:tr_kernel}, $K_f(t)=K_r(t/q^3)K_q(t/r^3)$ on units,
$K_f(t)\preccurlyeq1$ and $\sum_{t\bmod f}|K_f(t)|^2\le f$.
\end{lemma}

\begin{definition}[Determinant variables, {\cite[Definitions~4.84--4.86]{sy26_158}}]\label{def:tr_det}
Take squarefree $r>1$, a unit $a_r\bmod r$, $(gl,r)=(g,l)=1$ and $j\ne0$.
For pairs $(u,v),(u',v')$ of units at $r|j|$ put $D':=uv'-u'v$, $z:=uv'/(u'v)$, $y:=v'v^3(u')^2$
and $c_p:=a_r g/(l(r/p)^3)\bmod p$ for $p\mid r$.
\end{definition}

\begin{definition}[Local expansion, {\cite[Definitions~4.86 and~4.89]{sy26_158}}]\label{def:tr_expansion}
In Definition~\ref{def:tr_det} impose $j\mid D'$ and $(D'/j,r)=1$ in the product of
$K_r(a_r gu/(lv(D'/j)^3))$ and the conjugate with $u',v'$.
Use characters $\eta(z)\chi(y)$ at each $p\mid r$, with $\eta\bmod p^{1+v_p(j)}$ and $\chi\bmod p$.
Outside $r$ use orthogonality for $j\mid D'$.
\end{definition}

\begin{definition}[Principal coefficients]\label{def:tr_both}
Let $P_j$ be the sum of the terms of Definition~\ref{def:tr_expansion} with principal characters on $u,u'$,
including the character values on $v,v'$. Set it to zero unless all four variables are units at $r|j|$.
\end{definition}

\begin{lemma}[Principal sum, {\cite[Lemma~4.90]{sy26_158}}]\label{lem:tr_principal}
In Definition~\ref{def:tr_both}, fixing all data except $j$, $\sum_{j\in I}|j|P_j\preccurlyeq1$ on each interval $I$ of one sign.
\end{lemma}

\begin{lemma}[Shared prime, {\cite[Lemma~4.88 and proof]{sy26_158}}]\label{lem:tr_shared}
At $p\mid(r,j)$ in Definition~\ref{def:tr_expansion} coefficient moduli depend on $j$ only via $e:=v_p(j)$.
Their sum is $O(p)$, or $O(p^{-e})$ for $\eta=1$.
\end{lemma}

\subsection{Distribution estimates for the prime tests}\label{sec:distribution_inputs}

\begin{definition}[Factor lengths]\label{def:dist_external}
Use $t$ of Definition~\ref{def:ext_measure}, $\eta:=10^{-6}$, the unit classes of
Definition~\ref{def:ext_prime_moduli} and the coefficient groups of~\cite[Definitions~3.869--3.870]{sy26_156}.
Property S is the Siegel--Walfisz estimate with auxiliary coprimality of~\cite[Definition~2.53]{sy26_156}.
\end{definition}

\begin{lemma}[Localization, {\cite[Lemmas~3.780 and~3.888]{sy26_156}}]\label{lem:dist_local}
Lemma~\ref{lem:ext_prime_short} needs no tail cuts through $0.4999$.
Localized rough groups of length at least $0.39$ have S.
\end{lemma}

\begin{definition}[Rough blocks, {\cite[Definitions~3.882, 3.887 and Lemma~3.888]{sy26_156}}]\label{def:dist_rough}
For $0.07\le b\le0.193$ let $R_b$ indicate integers without prime factors below $x^b$.
Use the smooth partitions there to expand up to four such factors into one free factor
each and pieces of lengths at most $b+o(1)$.
\end{definition}

\begin{lemma}[Transfer, {\cite[Lemmas~3.770 and~3.871]{sy26_156}}]\label{lem:dist_transfer}
On those enlargements logarithmic savings of every order for coherent units imply
$\mathcal E$ for bounded unit lists.
\end{lemma}

\begin{lemma}[Smooth factors, {\cite[Lemmas~2.64, 2.66, 3.778 and~3.818]{sy26_156}}]\label{lem:dist_short}
The one- and three-factor bounds hold in the stated ranges for singly $x^{3\eta}$-densely divisible moduli.
\end{lemma}

\begin{definition}[Conductor notation, {\cite[Definitions~3.876 and~3.878]{sy26_156}}]\label{def:dist_conductor}
Take a modulus $B=Df$ of length $\theta$ with character conductor $f$ of length $\nu$.
Put $U_0:=\theta-\nu$. Use three smooth lengths at product scale $x/M$ and a divisor-bounded
coefficient of length $M=x^\mu$. For $r\mid f$ put $s:=t(r)$ and $q:=f/r$.
\end{definition}

\begin{lemma}[Small conductors, {\cite[proof of Lemma~3.877]{sy26_156}}]\label{lem:dist_small}
In Definition~\ref{def:dist_conductor} the cost of $f\asymp F_0$ at fixed $D$ is
$\preccurlyeq\sqrt{x(F_0^2+M)}/\varphi(D)$ for the nonprincipal terms.
\end{lemma}

\begin{lemma}[Poisson reduction, {\cite[proof of Lemma~3.880]{sy26_156}}]\label{lem:dist_poisson}
For $f\asymp F_0$, $l=l_1l_2l_3$, $l_i\mid D$,
separation gives $Z\ll x^{3\eta}F_0^3lM^2/x$ and prefactor $O(x/(\varphi(D)MlF_0^2))$.
\end{lemma}

\providecommand{\tr}{\operatorname{tr}}
\begin{lemma}[Twisted products, {Xi~\cite[Lemma~2.2]{xi18}}]\label{lem:char_twist_katz}
The bound of Lemma~\ref{lem:tr_katz} holds with $\prod_i u_i=t\prod_i v_i$
for every $t\in\mathbb F_p^\times$.
\end{lemma}

\begin{definition}[Normalized sums]\label{def:char_kl}
For $p>3$, $\kappa\in\{2,3\}$ and $a\in\mathbb F_p^\times$ put
\[
 \mathrm{Kl}_\kappa(a):=(-1)^{\kappa-1}p^{(1-\kappa)/2}
\sum_{x_1\cdots x_\kappa=a}e_p(x_1+\cdots+x_\kappa).
\]
Sum over units. Use $\overline{\mathbb Q}_2$ coefficients with a fixed complex realization.
\end{definition}

\begin{lemma}[Kloosterman sheaf, {Katz~\cite[Theorems~4.1.1 and 11.1]{k88}}]\label{lem:char_kl_sheaf}
In Definition~\ref{def:char_kl}, $\mathrm{Kl}_\kappa$ has a pure weight-zero lisse
sheaf $\mathcal K$ on $\mathbb G_m$ with geometric group $\mathrm{SL}_\kappa$.
\end{lemma}

\begin{lemma}[Ramification, {Katz~\cite[Theorems~4.1.1 and 7.4.3]{k88}}]\label{lem:char_kl_ram}
In Lemma~\ref{lem:char_kl_sheaf}, inertia at zero is tame unipotent with one Jordan block.
The Swan conductor at infinity is one.
\end{lemma}

\begin{definition}[Cohomology on a curve]\label{def:char_curve}
For a constructible sheaf $\mathcal F$ on a smooth geometrically connected affine
curve over $\mathbb F_p$ use geometric compactly supported cohomology $H_c^i$.
Let $V$ be its generic stalk and $\Gamma$ the geometric fundamental group on
an open set of lissity.
\end{definition}

\begin{lemma}[Trace, {Deligne~\cite[Sommes trigonom\'etriques, \S\S1--2]{d77}}]\label{lem:char_trace_formula}
In Definition~\ref{def:char_curve}, sums of traces equal alternating traces on $H_c^*$,
$H_c^2=V_\Gamma(-1)$ and $H_c^0=0$ for lisse sheaves.
\end{lemma}

\begin{lemma}[Weights, {Deligne~\cite[Th\'eor\`eme~3.3.1]{d80}}]\label{lem:char_weights_push}
For a separated morphism $f$ of finite type over $\mathbb F_p$ and $\mathcal F$ mixed of weights
at most $w$, $R^i f_!\mathcal F$ has weights at most $w+i$.
\end{lemma}

\begin{definition}[Complexity]\label{def:char_complexity}
Use complexity as in~\cite[\S\S3 and 6]{sffk23}
for the indicated locally closed embeddings into projective space.
Use maps between fibers of fixed families of finite type over $\mathbb Z[1/2]$.
\end{definition}

\begin{lemma}[Complexity, {\cite[6.8, 6.19, 7.3]{sffk23}}]\label{lem:char_uniform}
In Definition~\ref{def:char_complexity}, shifts, tensor products, $f^*$ and $Rf_!$ preserve
bounded complexity, which bounds compact Betti sums on curves.
\end{lemma}

\begin{lemma}[Large sieve for fractions, {Young~\cite[Theorem~1.3]{you24}}]\label{lem:char_young}
For $K,N\ge1$ and coprime positive pairs with $uv\le N$,
$\sum_{k\le K}\sum_{\psi\bmod k}^*|\sum_{u,v}c_{u,v}\psi(u)\bar\psi(v)|^2
\ll_\epsilon(K^2+N)^{1+\epsilon}\sum_{u,v}|c_{u,v}|^2$.
\end{lemma}

\begin{definition}[Original list tests, {\cite[Definitions~3.894--3.895 and~3.915--3.917]{sy26_156}}]\label{def:dist_original}
Use the subset and singleton keys there. On retained lists let $H$ be the alternating
low subset count including the empty set, $P_3$ the number of partitions into three
nonempty low blocks and $K_{\rm tr}$ the number of high triples with all pairs low.
Off those lists set all counts to zero.
\end{definition}

\providecommand{\E}{\mathbb E}
\begin{lemma}[Prime intervals, {OpenAI~\cite[Proposition~2.10]{oai26}}]\label{lem:ext_sw_primes}
For $T\ge3$ and any interval $I\subseteq[T,2T]$, the prime indicator restricted to $I$
has property S of Definition~\ref{def:dist_external} with $x:=T$.
\end{lemma}

\subsection{Kloosterman sums and geometric cohomology}\label{sec:ext_graph}

\begin{lemma}[Kloosterman bound, {Katz~\cite[Theorem~4.1.1]{k88}}]\label{lem:prj_ext_kl}
For every prime $p$, $m\in\{3,4\}$ and $t\in\mathbb F_p^\times$,
$|\sum_{s_1\cdots s_m=t}e_p(s_1+\cdots+s_m)|\le m p^{(m-1)/2}$.
\end{lemma}

\begin{lemma}[Extension fields, {Katz~\cite[Theorem~4.1.1]{k88}}]\label{lem:prj_ext_lift}
For $\kappa=3$ in Lemma~\ref{lem:char_kl_sheaf}, the trace over $\mathbb F_{p^r}$
is given by Definition~\ref{def:char_kl} with $p$ replaced by $p^r$ and $e_p$ by $e_p\circ\operatorname{Tr}_{\mathbb F_{p^r}/\mathbb F_p}$.
\end{lemma}

\begin{lemma}[Cubic pullback, {Fu and Wan~\cite[Theorem~1.1]{fw04}}]\label{lem:prj_ext_cubic}
For $\kappa=3$ in Lemma~\ref{lem:char_kl_sheaf}, at geometric infinity
$(z\mapsto z^3)^*\mathcal K\simeq\bigoplus_{\zeta^3=1}\mathcal L_{e_p}(3\zeta z)$
with Artin--Schreier summands.
\end{lemma}

\begin{lemma}[Base change, {\cite[XII, 5.1 and XVI, 1.2]{agv73}}]\label{lem:prj_ext_change}
For constructible $\overline{\mathbb Q}_2$-complexes in odd characteristic,
$Rf_*$ commutes with base change if $f$ is proper or the base change is smooth.
\end{lemma}

\begin{lemma}[Affine vanishing, {Artin~\cite[XIV, 3.1--3.2]{agv73}}]\label{lem:prj_ext_affine}
On an affine variety $X$ over $\overline{\mathbb F}_p$, $p>3$, a constructible
$\overline{\mathbb Q}_2$-sheaf $\mathcal G$ satisfies $H^i(X,\mathcal G)=0$ for $i>\dim X$.
\end{lemma}

\begin{lemma}[K\"unneth formula, {\cite[XVII, 5.4.3]{agv73}}]\label{lem:prj_ext_kunneth}
For separated maps of varieties over a common base and coefficients as in
Lemma~\ref{lem:prj_ext_change}, $R(f\times g)_!(K\boxtimes L)\simeq Rf_!K\boxtimes Rg_!L$.
\end{lemma}

\begin{lemma}[Trace formula, {\cite[Rapport, (3.2)]{d77}}]\label{lem:prj_ext_trace}
On a separated $\mathbb F_p$-variety with coefficients as in Lemma~\ref{lem:prj_ext_change},
the Frobenius trace sum equals the alternating trace on geometric $H_c^*$.
\end{lemma}

\section{Proof}\label{sec:dhl33_proof}

\subsection{The weight}\label{sec:sieve_weight}

\begin{definition}[Radial parameters]\label{def:dhl33_data}
Let $V,U$ be fixed integer matrices of sizes $13\times106$ and $13\times95$
with rows ordered as in Definition~\ref{def:ext_coordinate}.
Use the shared arrays and $\Gamma$ of Definitions~\ref{def:rep_group_start} and~\ref{def:rep_group_end}.
For $3191\le k\le3477$, row $k$ of $H$ lists the residual height and the $70$ layer heights,
and row $k$ of $\Gamma$ gives $10^{20}\gamma_k$.
\end{definition}

\begin{definition}[Progression]\label{def:dhl33_progress}
Fix distinct admissible shifts $h_1,\ldots,h_{33}$. Fix a further shift $h_*:=h_1+m\prod_{p\le34}p$
distinct from them, with $m$ an integer. Choose $c\bmod W_0$ avoiding the negatives of all $34$
shifts at each prime of $W_0$ in Definition~\ref{def:ext_measure}. Write $m_i:=n+h_i$.
\end{definition}

\begin{definition}[Average]\label{def:dhl33_average}
Fix $0\le g\in C_c^\infty(1,2)$ of integral one. For Definition~\ref{def:dhl33_progress} put
$\langle f\rangle_x:=(W_0 b_1^{33}/x)\sum_{n\equiv c\bmod W_0}g(n/x)f(n)$,
$I_{p,j}:=\ind_{p\mid m_j}$ and $\lambda_{p,j}:=(1-pI_{p,j})/(p-1)$.
\end{definition}

\begin{definition}[Profiles]\label{def:dhl33_profile}
For $C=V,U$ linearly interpolate $10^{-15}C$ of Definition~\ref{def:dhl33_data}
at $t_k:=0.0599995+0.0021581k$ through $k=105,94$, respectively, and extend by zero.
Write $A_i^C$ for the rows and put $F_C(\mathbf r):=\sum_i A_i^C(s)\prod_{j=1}^{33}P_i(t(r_j))$
on the roots of Definition~\ref{def:ext_measure}.
\end{definition}

\begin{definition}[Radial coefficients for $0\le i<83$]\label{def:dhl33_coef_0}
Use the first $e>i$ and its coefficients.
\[
\begin{array}{c|rrrrrrr}
e&40&50&60&70&76&80&83\\ \hline
a_e&-57&-753&-394&-133&54&52&16\\
b_e&9&-296&-278&-209&-214&-247&-258\\
c_e&130&785&473&250&63&39&44\\
d_e&25&305&287&223&220&240&236\\
\end{array}
\]
\end{definition}

\begin{definition}[Radial coefficients for $83\le i<94$]\label{def:dhl33_coef_1}
Use the first $e>i$ and its coefficients.
\[
\begin{array}{c|rrrrrrrr}
e&86&88&89&90&91&92&93&94\\ \hline
a_e&157&211&219&220&214&182&189&67\\
b_e&-157&-94&-79&-71&-67&-66&-72&-32\\
c_e&-123&-213&-234&-250&-263&-268&-299&-150\\
d_e&124&36&10&-3&-7&-3&22&-6\\
\end{array}
\]
\end{definition}

\begin{definition}[Radial coefficients for $94\le i<100$]\label{def:dhl33_coef_2}
Use the first $e>i$ and its coefficients.
\[
\begin{array}{c|rrrrrr}
e&95&96&97&98&99&100\\ \hline
a_e&27&58&73&83&83&76\\
b_e&0&0&0&0&0&0\\
c_e&0&0&0&0&0&0\\
d_e&0&0&0&0&0&0\\
\end{array}
\]
\end{definition}

\begin{definition}[Radial coefficients for $100\le i<105$]\label{def:dhl33_coef_3}
Use the first $e>i$ and its coefficients.
\[
\begin{array}{c|rrrrr}
e&101&102&103&104&105\\ \hline
a_e&60&32&-8&-64&-150\\
b_e&0&0&0&0&0\\
c_e&0&0&0&0&0\\
d_e&0&0&0&0&0\\
\end{array}
\]
\end{definition}

\begin{definition}[Radial correction]\label{def:dhl33_adjust}
Write $\mathbf F:=(F_V,F_U)^\top$.
On $[t_i,t_{i+1})$ use Definitions~\ref{def:dhl33_coef_0}--\ref{def:dhl33_coef_3} and set
\[
 J_e:=10^{-5}\begin{pmatrix}a_e&b_e\\c_e&d_e\end{pmatrix},\qquad
 \mathbf G:=J_e^\top\mathbf F,\qquad \mathbf P:=\mathbf F-\mathbf G.
\]
Take left values at $X,Y$ and zero off the knot range. Use subscripts $V,U$ in that order.
\end{definition}

\begin{definition}[Quadratic forms]\label{def:dhl33_matrix}
Take $M$ from \texttt{D016} of Definition~\ref{def:rep_proj} in units of $10^{-14}$.
Fix a rational $E$ with five columns, first column $e_1$ and one row per list in Definition~\ref{def:dhl33_probe_data}.
Let $S$ be the $5\times5$ skew matrix with only $S_{24}=S_{35}=1$ nonzero above the diagonal.
Let $S_*$ have blocks $S,-S$ at $(1,2),(2,1)$ on the first ten positions and zeros elsewhere.
Put $d_1:=e_1-e_{11}$ and $d_2:=e_6-e_{12}$.
\end{definition}

\begin{definition}[Four entries of the vector]\label{def:dhl33_aux}
Put $I:=(1,6,11,12)$ and $M^0:=\operatorname{diag}(M,0_2)$.
Define $M^+$ by adding to $M^0$ on $I\times I$ the matrix
\[
 10^{-10}\begin{pmatrix}
 -66234948&22615256&-9933727577&99893169\\
22615256&-8626369&3099271123&19111313\\
-9933727577&3099271123&2378068966023&-1323284450640\\
99893169&19111313&-1323284450640&1982330496432
\end{pmatrix}.
\]
\end{definition}

\begin{definition}[Prime comparison coefficients]\label{def:dhl33_rebalance}
Put $\alpha_*:=0.996271$, $\beta_*:=0.002858$ and
\[
 B_*^{\rm mat}:=\alpha_*(d_1d_1^\top-d_2d_2^\top)
 -\beta_*(d_1-d_2)(d_1-d_2)^\top .
\]
\end{definition}

\begin{lemma}[Positivity]\label{lem:dhl33_matrix}
$S$ is skew-symmetric, the first column of $E$ is $e_1$ and $M$ is positive definite. Both $M^+$ and $M^+-S_*-B_*^{\rm mat}$ are positive definite.
The last two rows of $M^+$ vanish outside columns $1,6,11,12$.
\end{lemma}
\begin{proof}
Entrywise comparison gives the first column, the asserted zeros, $S^\top=-S$ and $M^\top=M$.
For each symmetric form in the assertion multiply by $10^{14}$ to obtain the integer matrix $C$.
Start at $\delta:=1$. For $k$ up to the dimension, starting at one, record $C_{kk}$, simultaneously replace
$C_{ij}$ for $i,j>k$ by $(C_{kk}C_{ij}-C_{ik}C_{kj})/\delta$ and set $\delta:=C_{kk}$.
The recorded entries are the leading principal minors, by the identity for the
determinant of a bordered Schur complement. For the two larger matrices the counts of positive,
zero and negative entries recorded are $(12,0,0)$, and each final entry has $118$
decimal digits. Their residues modulo $1000003$ are $459574$ and $595520$, respectively.
For the leading block of $M^0$ the same calculation gives $10$ positive
entries and final residue $735437$ with $102$ digits.
Sylvester's criterion gives all three positivity assertions.
\end{proof}

\begin{definition}[Cutoff for a long prime]\label{def:cross_floor}
For $u>0.10575$ put
\[
 b(u):=\begin{cases}
 \min(0.212,0.15+u/2)&u\le0.145,\\
 0.20875&0.145<u\le0.14675,\\
 0.205875&u>0.14675 .
 \end{cases}
\]
\end{definition}

\begin{definition}[Outer cutoffs with several lengths]\label{def:cross_steps}
If at least three prime lengths are at least $0.0405$, set $b_+:=0.212$.
For $68\le j\le74$ put $y'_j:=0.007+0.0005j$.
When $b_+$ is defined and all lengths at least $0.03$ are at least $y'_j$, raise $b_+$ to
$0.1715+y'_j$ using the largest such $j$.
\end{definition}

\begin{definition}[An additional pair]\label{def:extra_pair}
When exactly two prime lengths are at least $0.03$, denote them by $u\ge v$.
For $u\le0.143375$ and $0.05\le v\le0.103375$ put
\[
 b_\diamond:=\begin{cases}0.2155&v\le0.09475,\\0.211&v>0.09475.\end{cases}
\]
Leave $b_\diamond$ undefined in every other case.
\end{definition}

\begin{definition}[Rounded exclusion]\label{def:dhl33_round}
In Definition~\ref{def:ext_rounded} use $b=0.1975$ for the inner constants only.
Use the same thresholds in Definition~\ref{def:ext_mask_rounded}.
Keep $b=0.1798$ in the inner low test of Definition~\ref{def:ext_smalltest}.
For the finer test replace $\epsilon,y_j$ by $\epsilon':=1/8000$ and
$y'_j:=0.007+0.0005j$, $0\le j\le84$, with cutoffs $B'_j$
given by the same formula using $y'_{j+1}$ for $j<84$.
In this finer test only, for $X<s\le Y$ with largest prime length
$u\ge0.1005$ use $b:=\min(0.202875,0.15+u/2)$.
For $u>0.10575$ on this range take $b:=b(u)$ of Definition~\ref{def:cross_floor} instead.
On $X<s\le Y$ in the finer test use $b:=b_+$
when defined in Definition~\ref{def:cross_steps}.
For $X<s\le Y$ raise the floor to
$\max(b,b_\diamond)$ when $b_\diamond$ is defined.
\end{definition}

\begin{definition}[Root sums]\label{def:dhl33_roots}
Let $\mathcal R$ be failure of the low test of Definition~\ref{def:ext_smalltest}
or the original rounded test in Definition~\ref{def:dhl33_round}.
Let $\mathcal R'$ denote failure with the finer test in place of the original
rounded test and put $T_C:=\ind_{\mathcal R'}P_C$, $W_C:=G_C+T_C$ for $C=V,U$.
Put $D(F):=b_1^{-33}\sum_{\mathbf r}F(\mathbf r)\prod_j\prod_{p\mid r_j}\lambda_{p,j}$ and
$y:=(D(F_V),D(F_V-F_U))^\top$, $v:=(D(W_V),D(W_V-W_U))^\top$.
\end{definition}

\begin{definition}[Length intervals]\label{def:dhl33_hit_intervals}
Put $(u_0,\ldots,u_7):=(4,15,29,45,63,87,113,148)/1000$.
For $1\le r\le7$ write $l_r:=u_{r-1}$, $I_r:=(l_r,u_r]$ and $\delta_r:=u_r-l_r$.
At site $j$ define
\[
 H_j(r):=\sum_{p\mid m_j,\,t(p)\in I_r}t(p)/u_r,
\]
where $p$ ranges over primes. Its length is $u_r$.
\end{definition}

\begin{definition}[Probe lists]\label{def:dhl33_probe_data}
Fix finitely many distinct nondecreasing lists with integer exponents $e_\ell$.
The first is empty with exponent zero. Each list has at most six entries in $\{0,\ldots,13\}$ of total length at most $0.213$.
Entries $r-1,r+6$ have length $u_r$ for $1\le r\le7$.
Use $g_m$ of Definition~\ref{def:ext_lists} for $m\le5$ and put $g_6:=834000$.
\end{definition}

\begin{definition}[Site functions]\label{def:dhl33_functions}
Put $K_j(u):=\sum_{d'\mid m_j,\,(d',W_0)=1}\mu(d')(u-t(d'))_+$.
For $1\le r\le7$ define
\[
 X_{j,r-1}:=K_j(u_r)/(0.4u_r),\qquad X_{j,r+6}:=H_j(r).
\]
Use centers $\chi_v:=c_{u_r}/(0.4u_r)$ at $v=r-1$, with $c_{u_r}$
of Definition~\ref{def:ext_lists}, and $\chi_v:=0$ at $v=r+6$.
\end{definition}

\begin{definition}[Probes]\label{def:dhl33_probes}
For $\ell=(v_1,\ldots,v_m)$ in Definition~\ref{def:dhl33_probe_data}
put $B_j(v):=X_{j,v}-\chi_v$ and
\[
 \widehat b_\ell:=\frac{2^{-e_\ell}}{g_m}\sum_{j_1,\ldots,j_m\ {\rm distinct}}
  \prod_{l=1}^m B_{j_l}(v_l),\qquad b':=E^\top\widehat b.
\]
\end{definition}

\begin{definition}[Weight]\label{def:dhl33_weight}
Use Definitions~\ref{def:dhl33_matrix}, \ref{def:dhl33_roots} and~\ref{def:dhl33_probes}.
Put $z:=(y\otimes b',v)$ as a column and $w_x:=z^\top M^+z$.
Use subscript $0$ for quantities formed with $M^0$ in place of $M^+$
in Definition~\ref{def:dhl33_aux}.
\end{definition}

\begin{definition}[Residue laws]\label{def:dhl33_laws}
For $w<p\le x^a$ sample $n\bmod p$ independently and uniformly, with expectation $\E$.
Under $\E_*$ sample all $I_{p,j}$ independently with means $1/p$.
In $w_x^{(i)}$ set $I_{p,i}=0$ for every such $p$, including in the probes.
Keep the squarefree product condition under both laws.
\end{definition}

\begin{definition}[Means]\label{def:dhl33_means}
Set $D_x:=\langle w_x\rangle_x$, $A_x:=\langle w_x\sum_{i=1}^{33}\ind_{\mathbb P}(m_i)\rangle_x$
and $N_x:=b_1^{32}\sum_{i=1}^{33}\E[w_x^{(i)}]$.
\end{definition}

\begin{lemma}[Sampling]\label{lem:dhl33_sample}
The progression exists. With either choice of matrix, $w_x\ge0$ and
$D_x=b_1^{33}\E[w_x]+o(1)$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:dhl33_progress}, $h_*$ repeats $h_1$ modulo all primes at most $34$.
At larger primes the $34$ exclusions leave a class. Use admissibility and the Chinese remainder theorem.
Lemma~\ref{lem:dhl33_matrix} gives nonnegativity.

Expand the two roots, the two lists and the numerators in Definition~\ref{def:dhl33_average}.
Each consistent system at primes above $w$ gives one residue class modulo their product.
Before the factor $b_1^{33}$, summation on that class gives its local probability
with error $O_g(W_0/x)$ by bounded variation. An inconsistent system contributes zero.
By Definition~\ref{def:dhl33_probe_data} each list has length at most $0.213$.
A selected prime in $H_j(r)$ has length at most $u_r$
with coefficient at most one. The product of the two roots and all probe divisors is at most $x^{2(Y+0.213)}=x^{0.9992}$
by Definitions~\ref{def:dhl33_probe_data} and~\ref{def:dhl33_profile}.
For a fixed product $m$ the choices of factors and the absolute coefficients together
cost $O(\tau(m)^C)$ for a fixed $C$, since each prime has boundedly many assignments
and $p/(p-1)\le2$. Thus the total error is at most
$W_0b_1^{33}x^{-0.0008+o(1)}=o(1)$.
\end{proof}

\begin{lemma}[Products without probes]\label{lem:dhl33_bare}
With no probes, products in $D_x,N_x$ have the same limits under both residue laws.
Only equal retained roots contribute in the limit.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:dhl33_laws} and Lemma~\ref{lem:dhl33_sample}.
For large $x$ the shifts are distinct modulo every $p>w$.
A lone retained factor has mean zero. A matching pair has mean $1/(p-1)$.
A pair at distinct sites has mean $-1/(p-1)^2$ under $\E$ and zero under $\E_*$.
At an erased site each occurrence gives $1/(p-1)$.
The product of the absolute local sums over the other primes is
$O(b_1^{33})$ without erasure and $O(b_1^{34})$ with erasure.
Indeed the local sums are $1+33/(p-1)+O(p^{-2})$ and $1+34/(p-1)+O(p^{-2})$,
respectively, and $d_x(0)=O(1)$ by Lemma~\ref{lem:ext_freq}.
These powers cancel the normalizations in Definitions~\ref{def:dhl33_roots} and~\ref{def:dhl33_means}.
Thus the total effect of mismatches and repeated primes across independent coordinates
is $O(\sum_{p>w}p^{-2})=o(1)$, since the profiles are bounded.

The remaining measure is $\mu_{x,33}$ or $\mu_{x,32}$ with two separate insertions
of mass $1/(b_1\varphi(u))$ each. Apply Lemma~\ref{lem:ext_split} at $y=2\cdot10^{-6}$.
The tests in Definitions~\ref{def:ext_smalltest} and~\ref{def:dhl33_round} depend on the prime lists
and residual totals. It suffices to check endpoints and one-sided limits at listed lengths,
since $C$ is constant between them. After fixing list sizes, orders and rounding cells,
constant comparisons are fixed. The other boundaries and the knots lie on finitely many
null hyperplanes. Weak convergence therefore gives the stated limits, also for two masks
sharing the same retained root.
\end{proof}

\begin{definition}[Simultaneous differences]\label{def:dhl33_hit_diff}
Write $\nu$ for the untouched measure and $\kappa_v$ for the
single-probe measure before division by $0.4v$ in Definition~\ref{def:ext_site}.
Put $\kappa_v:=0$ for $v\le0$. For a measure $\lambda$ let
$\mathcal D_z\lambda$ act on $f\otimes g$ by integrating
$(f(x)-f(x+z))(g(y)-g(y+z))$ against $\lambda(\d x,\d y)$.
\end{definition}

\begin{definition}[Measures for the prime divisors]\label{def:dhl33_hit_measure}
Use the following entries for $H(r)$ alone, with $H(k)$, or with $K(v)/(0.4v)$, respectively.
\[
\begin{aligned}
 \nu_r^H&:=u_r^{-1}\int_{I_r}\mathcal D_z\nu\,\d z,\\
 \nu_{rk}^{HH}&:=(u_ru_k)^{-1}\int_{I_r}
   (\int_{I_k}\mathcal D_z\mathcal D_w\nu\,\d w+\ind_{r=k}z\mathcal D_z\nu)\d z,\\
 \nu_{rv}^{HK}&:=(0.4vu_r)^{-1}\int_{I_r}\mathcal D_z(\kappa_v-\kappa_{v-z})\d z .
\end{aligned}
\]
\end{definition}

\begin{lemma}[Selection of a prime divisor]\label{lem:dhl33_hit_limit}
At fixed frequencies the additional sites have the limits in
Definition~\ref{def:dhl33_hit_measure} under both laws.
They cost a bounded factor in the frequency majorants of
Lemma~\ref{lem:ext_freq} after removing the selected primes.
\end{lemma}
\begin{proof}
Expand the sums defining $H_j$ and group equal selected primes.
A selected prime of length $z$ requires a hit at the indicated site.
In Definition~\ref{def:ext_local} its value of $\lambda_p$ is $-1$.
Consequently, apart from the probability $1/p$, its two root factors at
frequencies $r',s'$ contribute
$(1-e^{\mathrm i r'z})(1-e^{\mathrm i s'z})$.
This is the simultaneous difference of Definition~\ref{def:dhl33_hit_diff}.
In the presence of an opposite $K(v)$ the divisor either omits $p$ or includes
it once with negative sign. These choices give the difference of cutoffs
$v$ and $v-z$, with all remaining divisors prime to $p$.

For distinct sites a shared hit is impossible under the residue law for large $x$
and has probability $1/p^2$ under the independent law. At any other site the
unhit factor differs from one by $O(1/p)$, including at a deletion.
All local factors at a selected hit are bounded in modulus uniformly in the
frequencies. The ordinary local means and local squared norms for $Z$ or $ZV$,
before the common normalization, are $1+O(1/p)$ by separating the hit and
nonhit cases. Thus removing the selected primes changes the remaining Euler
products by a factor $1+O(\sum_{p\ {\rm selected}}1/p)$.
The same estimate holds for the squared norms in the integral defining
$J_x$ before taking square roots. The sum of $1/p$ over the seven
intervals is bounded, and $\sum_{p>x^{0.004}}1/p^2=o(1)$.
There are at most twelve selected positions. Summing over assignments of
primes to them costs at most a fixed polynomial in $\sum_{p:\,t(p)\in\cup_r I_r}1/p$.
This proves the majorant assertion and permits the remaining factors to
use Lemma~\ref{lem:ext_kernel}.

By partial summation over primes the measure assigning $1/p$ to $t(p)$ on
each interval converges to $\d z/z$. One selection has multiplier $z/u_r$,
and distinct selections have the product of their multipliers.
Two selections at one site can use the same prime only when $r=k$.
They then have multiplier $z^2/u_r^2$ with one hit probability and one
simultaneous difference. This gives exactly the second term of
$\nu_{rk}^{HH}$. A site set to zero hits contributes zero for any selection.
\end{proof}

\begin{lemma}[Variation after selection]\label{lem:dhl33_hit_norm}
The three additional measures in Definition~\ref{def:dhl33_hit_measure}
satisfy the estimate in Lemma~\ref{lem:ext_variation} with constants
$4,20,12$, respectively. Their supports satisfy $|x-y|$ at most the
sum of their lengths.
\end{lemma}
\begin{proof}
Before multiplication of the two-variable Laplace transform by $W(s+t)$
in Definition~\ref{def:ext_fourier_sites}, the kernel of $\kappa_v$ acts by
\[
 T_v f(y):=\frac12\int_{y-v}^{y+v} f(|x|)\d x
 \quad (v>0),\qquad T_v:=0\quad(v\le0).
\]
Indeed for $f(x)=e^{-sx}$ split at $y=v$ and integrate against $e^{-ty}$.
The result is $1/(st)+t e^{-sv}/(s(s+t)(s-t))+s e^{-tv}/(t(s+t)(t-s))$,
the single-probe transform of Definition~\ref{def:ext_site} without $W$.
Uniqueness of the Laplace transform gives the kernel.
The nonnegative symmetric kernel $T_v-T_{v-z}$ has both marginal integrals
$\min(v,z)$, so its operator norm is at most this number by Cauchy--Schwarz.
Multiplication by $W$ translates both variables by the same amount with
signed measure $\sum_{j\ge0}(-1)^j\eta^{*j}/j!$, where
$\eta(\d t):=\ind_{t\ge a}\d t/t$ and the zeroth power is unit mass at zero.
Its variation after damping is bounded by
$\exp(\int_a^\infty e^{-10t}\d t/t)\le\exp(e^{-10a}/(10a))<1.2$.
Every forward translation is a contraction of the half-line $L^2$ norm.
Thus $\mathcal D_z$ costs at most four, including for variation.
The three constants follow from $4$, $16+4/2$ and $4(1.2)/0.4$
using Lemma~\ref{lem:ext_variation} for the untouched measure.
A difference increases the width by at most its shift, and a common
translation preserves it.
\end{proof}

\subsection{Character sums of truncated M\"obius coefficients}\label{sec:tr_char}

\begin{definition}[Residual coefficients]\label{def:tr_res}
For fixed $b>0$ put $\mu_b(n):=\mu(n)\ind_{P^+(n)<x^b}$, with $P^+(1):=1$.
Let $\alpha(n):=(f_1*f_2*f_3)(k_0 n)$ at length $N:=N_1N_2N_3/k_0$ for a fixed positive integer $k_0$.
Set $f_i(n):=\mu_b(n)n^{\mathrm i t_i}\ind_{(n,d_i)=1}W_i(n/N_i)$ with Definition~\ref{def:tr_scale}.
\end{definition}

\begin{lemma}[Prime cutoffs]\label{lem:tr_prime}
For nonprincipal $\xi$, $\Re s\ge1/2+\epsilon$ and prime intervals $I$ under Definitions~\ref{def:tr_scale} and~\ref{def:tr_chars},
$\sum_{p\in I}\xi(p)p^{-s}=o(\log x)$ uniformly.
\end{lemma}
\begin{proof}
Take $0<\epsilon<1/4$ and $1/2+\epsilon\le\Re s\le2$, since absolute convergence suffices farther right.
Use Lemma~\ref{lem:ext_prime_zero} to continue $\log L(s,\xi)$ from the Euler product.
For a half-integral upper cutoff $T\ge1$ apply Perron inversion to $\log L(s+z,\xi)$ on $\Re z=1$.
At height $U$ the truncation error is $O(T^2/U)$ by absolute summation, since $|\log(T/n)|\gg1/T$.
Take $U$ a sufficiently large power of $x$ and shift to $\Re z=-\epsilon/2$.
The residue is $\log L(s,\xi)$.
The horizontal integrals are $o(1)$ and the new vertical integral costs $O_\epsilon(T^{-\epsilon/2}(\log x)^2)$
by Lemma~\ref{lem:tr_log}. Higher prime powers cost $O_\epsilon(1)$.
Lemma~\ref{lem:tr_log} thus gives $o(\log x)$ for $T\ge(\log x)^{6/\epsilon}$.

For smaller $T$ smooth the cutoff over relative width $\Delta:=(\log x)^{-8/\epsilon}$,
at cost $O(1+T\Delta)$. Shift the Mellin integral to $\Re z=1/\log x$.
By integration by parts the transform of the cutoff, equal to one near zero,
is $O_A(|z|^{-1}(1+\Delta|\Im z|)^{-A})$ there.
Its absolute integral is $O(\log\log x)$, and $T^{1/\log x}=O(1)$.
Lemma~\ref{lem:tr_log} bounds the integral up to polynomial height by
$O_\epsilon((\log x)^{1-\delta}\log\log x)$ for some $\delta>0$.
Beyond this height rapid decay absorbs the logarithmic growth.
This gives $o(\log x)$ also for small $T$. Subtracting two upper-cutoff sums proves the lemma.
\end{proof}

\begin{lemma}[Individual twists]\label{lem:tr_single}
For $\alpha$ of length $N$ in Definition~\ref{def:tr_res} and nonprincipal $\xi$,
$\sum_n\alpha(n)\xi(n)n^{\mathrm i t}\preccurlyeq\sqrt N$, also with a fixed restriction $(n,d)=1$.
\end{lemma}
\begin{proof}
Use one Mellin variable per factor. Start in absolute convergence and move all three real parts to
$\sigma:=1/2+\epsilon$. The Dirichlet series before insertion of the weights is a finite Euler product
since the prime factors are below $x^b$. At a prime outside the fixed multipliers and coprimality
restrictions, each linear term is a signed twist $\xi(p)p^{-s}$ with $\Re s=\sigma$.
The higher terms are $O_\epsilon(p^{-2\sigma})$.
By Lemma~\ref{lem:tr_prime} the product over these primes is $x^{o(1)}$ at polynomial heights.
Omitting the primes of any polynomial-sized integer changes the linear sum by $o(\log x)$,
by splitting at $\log x$ and counting the larger primes.

At $p^a\Vert k_0$ the total exponent is at least $a$.
Its allocations cost $O_\epsilon((1+a)^C p^{-a\sigma})$ for an absolute $C$.
The product cancels the multiplier in $(k_0N)^\sigma$ up to a divisor power.
Mellin inversion costs $x^{o(1)}$ by Definition~\ref{def:tr_scale}.
Indeed one may truncate at a large polynomial height before shifting.
On the horizontal faces the absolute values of the Euler products have polynomial bounds by the
same argument, uniformly for all intermediate real parts, and the transforms decay rapidly.
This gives $\preccurlyeq N^{1/2+\epsilon}$ for every $\epsilon>0$, hence the stated bound.
\end{proof}

\begin{definition}[Fourfold products]\label{def:tr_four}
Let $A:=*_{i=1}^4(\alpha_i\xi_i)$ with $\alpha_i$ as in Definition~\ref{def:tr_res} of lengths $N_i\le M$
and $\xi_i$ as in Definition~\ref{def:tr_chars}. Put $L:=\prod_i N_i$.
Take another such product $B$ with characters $\zeta_i$ and the same product length $L$.
Allow fixed coprimality restrictions and twists $n^{\mathrm i t}$.
\end{definition}

\begin{lemma}[Divisibility]\label{lem:tr_divide}
In Definition~\ref{def:tr_four}, $\sum_m A(dm)\psi(m)\preccurlyeq\sqrt{L/d}$ if all $\xi_i\psi$ are nonprincipal.
Allow a factor $\sqrt{N_i}$ if only $\xi_i\psi$ is principal.
\end{lemma}
\begin{proof}
Use the contours of Lemma~\ref{lem:tr_single} for all factors.
Away from the primes of $d$ the linear terms have characters $\xi_i\psi$.
At $p\mid d$ take absolute values.
The sum of the exponents beyond the prescribed multipliers is at least $v_p(d)$,
giving the saving $d^{-1/2}$ up to divisor powers.
For a principal $\xi_i\psi$ use real part $1+\epsilon$ for its three factors,
which gives absolute convergence and costs $\sqrt{N_i}$ relative to the preceding bound.
\end{proof}

\begin{lemma}[Equal products]\label{lem:tr_diagonal}
For the two products in Definition~\ref{def:tr_four}, the conditions $\xi_i\ne\zeta_j$ for all $i,j$ imply
$\sum_n A(n)\overline{B(n)}\preccurlyeq\sqrt L$.
\end{lemma}
\begin{proof}
Impose equality of products at each prime. In the proof of Lemma~\ref{lem:tr_single}
use real part $1/4+\epsilon$ on both sides.
One matched prime has character $\xi_i\bar\zeta_j$ at real part $1/2+2\epsilon$,
so Lemma~\ref{lem:tr_prime} applies. The terms with at least two matches are $O_\epsilon(p^{-1-4\epsilon})$.
At primes in the multipliers remove the prescribed exponents on each side first.
The remaining scale factors are $L^{1/4+\epsilon}$ on both sides.
Their product gives the result as $\epsilon$ decreases to zero.
\end{proof}

\begin{definition}[Coprime pair]\label{def:tr_pairdata}
Fix smooth $\Phi$ on $[0,\infty)$, one up to $1$ and zero above $2$.
Use $w_1,\alpha_1$ of lengths $H',M'$ in Definitions~\ref{def:tr_freq} and~\ref{def:tr_res}
with unit masks and twists. For characters $\xi,\zeta$ put
\[
 S(d):=\mu(d)\sum_{d\mid u,\,d\mid v}w_1(u)\alpha_1(v)\xi(u)\zeta(v).
\]
\end{definition}

\begin{lemma}[Divisor tail]\label{lem:tr_pair}
For nonprincipal $\xi,\zeta$ in Definition~\ref{def:tr_pairdata}, $\sum_d|S(d)|\preccurlyeq\sqrt{H'M'}$.
If also $\xi\zeta$ is nonprincipal, $\sum_d(1-\Phi(d/D_0))S(d)\preccurlyeq\sqrt{H'M'/D_0}$ for $D_0\ge1$.
\end{lemma}
\begin{proof}
Fixing $d$ gives $|S(d)|\preccurlyeq\sqrt{H'M'}/d$ by Lemmas~\ref{lem:tr_freqbound} and~\ref{lem:tr_single}
after division in both arguments. Sum the harmonic series over the occurring range.

For the second bound use a smooth dyadic partition of the tail.
On a piece at $D$ use the contours of Lemma~\ref{lem:tr_single} with a further Mellin variable
for $d$ at real part $-1/2+\epsilon$.
Remove fixed multipliers before testing divisibility of $u,v$.
At a prime of $d$ one occurrence on each side gives the character $\xi\zeta$
at real part $1/2+3\epsilon$. Every further occurrence contributes a factor of modulus at most $p^{-1/2-\epsilon}$,
since $d$ is squarefree. Outside $d$ the linear terms have characters $\xi,\zeta$.
The terms for the unrestricted frequency factors use the full Euler products of
$L$-functions with character $\xi$, bounded by Lemma~\ref{lem:tr_log}.
All other linear terms have the cutoff of Definition~\ref{def:tr_res}, so Lemma~\ref{lem:tr_prime} applies.
In shifting, move the factor contours first and the $d$ contour last.
Factoring out the unrestricted $L$-functions leaves absolutely summable higher terms
and the finite products just bounded. Thus the piece costs
$\preccurlyeq\sqrt{H'M'}D^{-1/2+\epsilon}$. Summing proves the second bound.
\end{proof}

\subsection{A fourth moment over primitive characters}\label{sec:tr_mixed}

\begin{definition}[Primitive average]\label{def:tr_mixeddata}
In Definition~\ref{def:tr_four} take eight pairwise distinct characters.
Fix $r\ge1$, $K\ge\sqrt L$ and a smooth weight $W$ of Definition~\ref{def:tr_scale}.
Put
\[
 \mathcal M:=\sum_{(k,r)=1}W(k/K)\sum_{\psi\bmod k}^*
 \sum_{m,n}A(m)\overline{B(n)}\psi(m)\bar\psi(n).
\]
\end{definition}

\begin{lemma}[Mixed moment]\label{lem:tr_mixed}
In Definition~\ref{def:tr_mixeddata}, $\mathcal M\preccurlyeq K^2\sqrt L+KL(\sqrt L+\sqrt M)$.
\end{lemma}
\begin{proof}
We have
\[
 \sum_{\psi\bmod k}^*\psi(m)\bar\psi(n)
 =\ind_{(k,mn)=1}\sum_{ab=k}\mu(b)\varphi(a)\ind_{a\mid m-n}.
\]
The first step follows by M\"obius inversion over the conductor in character orthogonality.

Put $P:=K/\sqrt L$. For $b>P$ expand the unit congruence in characters modulo $a$,
retaining $(mn,b)=1$. At most one of the eight characters becomes principal upon twisting by
the same character, since they are distinct on the units of the common modulus.
There are at most eight exceptional twists since lifting from modulus $a$ is injective.
By Lemma~\ref{lem:tr_divide} the average costs $\preccurlyeq L(1+\sqrt M/a)$.
Multiplying by $\varphi(a)$ and summing over $a\asymp K/b$, $b>P$ costs
$\preccurlyeq L(K^2/P+K\sqrt M)$ by summing $K^2/b^2$ and $K/b$ separately.

For $b\le P$ the diagonal costs $\preccurlyeq K^2\sqrt L$ by Lemma~\ref{lem:tr_diagonal} with the mask $(mn,k)=1$.
For $m\ne n$ put $l:=|m-n|/a\ll Lb/K$. Retain $(mn,b)=(b,r)=1$.
We have
\[
 \varphi(a)=a\sum_{f\mid a}\frac{\mu(f)}f,\qquad
 \ind_{(a,r)=1}=\sum_{g\mid(a,r)}\mu(g),\qquad
 \ind_{(a,mn)=1}=\sum_{d\mid(a,m,n)}\mu(d).
\]
The first two equations follow by M\"obius inversion.
The last uses $a\mid m-n$, so a prime of $a$ dividing one of $m,n$ divides both.
Since $d,f\mid a$, retain $d,f\ll K/b$ throughout separation.
The new congruence has modulus $D:=l[f,g,d]$ with $d\mid m,n$.

The smooth factor $aW(ab/K)$ separates at cost $\preccurlyeq K/b$.
For each sign take $s:=\log(m/n)$, $t:=\log(n/L)$ and $\Delta:=lK/(Lb)$.
On the support $|s|\ll\Delta\ll1$.
All fixed derivatives of $abW(ab/K)/K$ in $s/\Delta,t$ are $\preccurlyeq1$
since $ab/K=e^t|e^s-1|/\Delta$ stays away from zero.
Smooth compact cutoffs in $m/L,n/L$ permit Fourier inversion with absolute integral $\preccurlyeq1$,
giving separate multiplicative twists at polynomial frequencies up to negligible error.

Fix $e:=(m,D)=(n,D)$, so $d\mid e$.
Upon division by $e$ the congruence is a unit congruence modulo $D/e$.
Its character average costs $\preccurlyeq (L/e)(1+e\sqrt M/D)$
by Lemma~\ref{lem:tr_divide} and the same exceptional twist count.
Sum over $e\mid D$ with $d\mid e$, then over $d$.
The first term costs $\preccurlyeq L$ by $e\ge d$, and the second costs
$\preccurlyeq L\sqrt M/l$ by $D\ge ld$.
The $f$ sum is harmonic and $g\mid r$.
Let $\mathcal M_0$ denote the contribution with $b\le P$ and $m\ne n$.
We have
\[
 \mathcal M_0\preccurlyeq
 \sum_{b\le P}\frac{KL}{b}\sum_{l\ll Lb/K}(1+\sqrt M/l)
 \preccurlyeq L(PL+K\sqrt M).
\]
The first step follows from the separated multiplier and the congruence estimate.
The last step follows by counting $l$ for the first term and summing harmonically for the second.
Since $PL=K^2/P=K\sqrt L$, adding the three contributions proves the bound.
\end{proof}

\begin{definition}[Local product]\label{def:tr_localdata}
For a prime $p$ and units $z,y,C$ put $w_0:=y(z-1)^3/C$.
Let $c_{\eta,\chi}(C)$ be the coefficient of $\eta(z)\chi(y)$
in $\ind_{z\ne1}K_p(z/w_0)\overline{K_p(1/w_0)}$ for normalized counting measure on the unit groups.
Use Definition~\ref{def:tr_kernel} and take the product to be zero at $z=1$.
\end{definition}

\begin{lemma}[Local bound]\label{lem:tr_local}
In Definition~\ref{def:tr_localdata}, $|c_{\eta,\chi}(C)|\ll1/p$ and $c_{\eta,\chi}(C)=\bar\chi(C)c_{\eta,\chi}(1)$.
\end{lemma}
\begin{proof}
Put $\tau:=\tau_p$ and $J(A,B):=\sum_t A(t)B(1-t)$ over $\mathbb F_p$.
We have
\[
 c_{\eta,\chi}(C)=\frac{\bar\chi(C)\chi^3(-1)}{p^2(p-1)^3}
 \sum_{\rho\notin\{1,\chi\}}\tau(\rho)^3\overline{\tau(\rho\bar\chi)^3}
 J(\bar\rho\bar\eta,\chi^3).
\]
The first step follows from Definition~\ref{def:tr_kernel} since orthogonality in $y$
fixes the second character as $\rho\bar\chi$ and the $z$ sum gives the Jacobi sum.

This gives the dependence on $C$.
If $\chi^3=1$, every Jacobi sum has magnitude one except possibly one of size at most $p$,
giving $O(p^{-1})$. Otherwise
$J(B,\chi^3)=\tau(B)\tau(\chi^3)\overline{\tau(B\chi^3)}/p$
by Gauss summation, including $B=1$ or $B\chi^3=1$ since $\tau(1)=-1$.
Using $\tau(\bar\xi)=\xi(-1)\overline{\tau(\xi)}$ gives the two lists of parameters
multiplying $\rho$ in the direct and conjugated Gauss sums,
$(1,1,1,\eta\bar\chi^3)$ and $(\bar\chi,\bar\chi,\bar\chi,\eta)$,
up to a phase independent of $\rho$.

Complete the sum over $\rho$ and remove common parameters in pairs using
$|\tau(\rho a)|^2=p$ for $\rho a\ne1$.
The omitted and exceptional characters cost $O(p^4)$ before multiplication by $\tau(\chi^3)/p$.
The remaining lists have equal size $n\ge1$ since $\chi\ne1$.
Expanding the Gauss sums and summing over $\rho$ imposes equal products,
giving $(p-1)\mathcal H$ of Definition~\ref{def:tr_hyper}.
Lemma~\ref{lem:tr_katz} bounds this by $n(p-1)p^{n-1/2}$.
Restoring the $4-n$ removed powers of $p$ gives $O(p^{9/2})$.
Multiplication by $|\tau(\chi^3)|/p=p^{-1/2}$ and division by $p^2(p-1)^3$ give the result.
\end{proof}

\begin{definition}[Residual vectors]\label{def:tr_vectors}
Take squarefree $r\asymp R$ and $r_2\mid r$.
For $i=1,2$ take $\beta_i$ of length $M_i\le M$ as in Definition~\ref{def:tr_res}
and a character $\theta_i$ of modulus supported on primes of $r/r_2$.
Put $V_i(\rho):=M_i^{-1/2}\sum_n\beta_i(n)\theta_i(n)\rho(n)$.
Allow fixed unit restrictions and real twists.
\end{definition}

\begin{definition}[Trace matrix]\label{def:tr_matrix}
For characters $A,B,\gamma,\kappa$ modulo $r_2$ with $\gamma,\kappa$ fixed and $\kappa^2=1$ put
$T_{AB}:=C_{AB}\overline{V_1(\psi\gamma\kappa\bar A B^3)}V_2(\psi\gamma\kappa A^3\bar B)$.
Vary primitive $\psi\bmod k$ with $(k,r)=1$.
Fix $|C_{AB}|\preccurlyeq1/r_2$ and the data of Definition~\ref{def:tr_vectors} independently of $k,\psi$.
\end{definition}

\begin{lemma}[Trace bound]\label{lem:tr_trace}
In Definition~\ref{def:tr_matrix}, if $R\ll M_1M_2\le M^2\ll K/R$ and $K\gg1$, then
$K^{-2}\sum_{k\asymp K,\,k>1,\,(k,r)=1}\sum_{\psi\bmod k}^*\|T\|_{\rm op}\preccurlyeq r_2^{-1/4}$.
\end{lemma}
\begin{proof}
Each normalized sum in Definition~\ref{def:tr_vectors} costs $\preccurlyeq1$ by Lemma~\ref{lem:tr_single}
since $k>1$ and $(k,r)=1$. This proves the claim for bounded $R$.
For large $R$, majorize the range of $k$ by a fixed smooth nonnegative weight
as in Definition~\ref{def:tr_mixeddata}, supported on $k>1$ since $K\gg R^2$.
Expand $\operatorname{tr}((TT^*)^2)$.
At the four corners $(A_i,B_j)$ the eight characters at $r_2$, omitting the common factor $\gamma\kappa$, are
$\bar A_i B_j^3,A_i^3\bar B_j$ for $1\le i,j\le2$.
The number of rectangles with a collision is $\preccurlyeq r_2^3$.
Indeed, some exponent difference has absolute value between one and four,
so any equality determines one of the four coordinates up to $4^{\omega(r_2)}$ choices.
Use the individual bound on those rectangles.

For the other rectangles the unconjugated factors are $V_2$ at $(1,1),(2,2)$
and $V_1$ at $(2,1),(1,2)$. Both sides have product length $L:=(M_1M_2)^2$.
The eight characters stay distinct after including the fixed factors away from $r_2$.
Let $E$ be the sum of these products with the smooth weight, divided by $K^2$.
We have
\[
 E\preccurlyeq L^{-1/2}+(\sqrt L+\sqrt M)/K\preccurlyeq R^{-1}.
\]
The first step follows from Lemma~\ref{lem:tr_mixed} after division by $K^2 L$.
The last step follows from $R\ll\sqrt L\le M^2\ll K/R$.

Each product of four coefficients costs $\preccurlyeq r_2^{-4}$ independently of $k,\psi$.
The rectangles with collisions thus cost $\preccurlyeq r_2^{-1}$ and the others
$\preccurlyeq R^{-1}\ll r_2^{-1}$ in the trace average.
Use $\|T\|_{\rm op}^4\le\operatorname{tr}((TT^*)^2)$ and H\"older's inequality,
since the total mass of the normalized average is bounded.
This yields the asserted $r_2^{-1/4}$ bound.
\end{proof}

\subsection{The structured cubic mean square}\label{sec:tr_result}

\begin{definition}[Reciprocal sum]\label{def:tr_sum}
Use $w,\alpha$ in Definitions~\ref{def:tr_freq} and~\ref{def:tr_res} at lengths $H,M$, independently of $r,q$.
Take $r\asymp R$, $q\asymp Q$ with $rq$ squarefree, $r>1$, and units $a_{rq}\equiv a_r\bmod r$.
For Definition~\ref{def:tr_kernel} put $Z:=HM$ and
$T_{r,q}:=\sum_{h,m}w(h)\alpha(m)K_{rq}(a_{rq}h/m)$.
\end{definition}

\begin{definition}[Range]\label{def:tr_range}
In Definition~\ref{def:tr_sum} assume $H,M\gg1$, $R^{3/4}Z\ll Q^2$, $R^4M\ll Q$,
$R^{9/4}M^2\ll Q$ and $M\gg R^{5/4}$.
\end{definition}

\begin{definition}[Determinant sum]\label{def:tr_detdata}
Fix $r$ of Definition~\ref{def:tr_sum} and $e_0\ge1$ coprime to $r$.
Put $H_0:=H/e_0$, $M_0:=M/e_0$, $Z_0:=H_0M_0$.
For $(h,m)=1$ put $b_q(h,m):=w(e_0h)\alpha(e_0m)K_r(a_r h/(q^3m))$.
Fix smooth $W\ge0$ majorizing the $q/Q$ range on a fixed compact subinterval of $(0,\infty)$.
\end{definition}

\begin{definition}[Determinant form]\label{def:tr_form}
For the primitive pairs of Definition~\ref{def:tr_detdata} set $D:=hm'-h'm$ and
\[
 \mathcal D_r:=\sum_{(q,r)=1}qW(q/Q)
 \sum_{q\mid D}b_q(h,m)\overline{b_q(h',m')}.
\]
\end{definition}

\begin{lemma}[Determinant reduction]\label{lem:tr_reduction}
For Definition~\ref{def:tr_detdata}, restricting $T_{r,q}$ to $(h,m)=e_0$ gives $\sum_q |T_{r,q}|^2\le\mathcal D_r$.
In $\mathcal D_r$ the diagonal costs $\preccurlyeq Q^2Z_0$.
\end{lemma}
\begin{proof}
If $(e_0,q)>1$ the restricted sum vanishes.
Otherwise divide both entries by $e_0$ and use Lemma~\ref{lem:tr_localbounds}.
Group the resulting primitive pairs by equality modulo $q$ up to a common unit.
Two pairs belong to the same class precisely when $q\mid D$.
Indeed, modulo each prime power dividing $q$ a primitive pair has a unit coordinate,
which determines the common multiplier, necessarily a unit by primitivity of the second pair.
The $K_q$ factor vanishes unless both entries are units at $q$.
On the remaining classes its squared norm is at most $q$ by Lemma~\ref{lem:tr_localbounds}.
Cauchy--Schwarz therefore gives the summand of Definition~\ref{def:tr_form} before the weight.
The inner sum is a sum of squares for every $q$, so we may extend to all $(q,r)=1$ with $W$.
For $D=0$ the pairs coincide.
There are $O(Z_0)$ possible pairs with nonzero weight and $b_q(h,m)\preccurlyeq1$
by the divisor bound and Lemma~\ref{lem:tr_localbounds}. This gives $\preccurlyeq Q^2Z_0$.
\end{proof}

\begin{definition}[Reduced lengths]\label{def:tr_reduced}
For $D\ne0$ in Definition~\ref{def:tr_form} put
$t:=D/q$, $g:=(h,|t|)$, $l:=(m,|t|)$ and $j:=t/(gl)$.
Set $(u,v):=(h/g,m/l)$ and $(u',v'):=(h'/g,m'/l)$.
Put $H':=H_0/g$, $M':=M_0/l$ and $Z':=H'M'$.
Use a signed dyadic interval $J\le |j|<2J$.
\end{definition}

\begin{lemma}[Reduction and separation]\label{lem:tr_separate}
In Definition~\ref{def:tr_reduced}, $q=D'/j$ and $J\ll Z'/Q$.
The weight $qW(q/Q)$ separates into twists at cost $O(Q)$ uniformly in the block.
\end{lemma}
\begin{proof}
The two primitive pairs agree up to a unit modulo $|t|$ by the argument of Lemma~\ref{lem:tr_reduction}.
Thus $(h',|t|)=g$ and $(m',|t|)=l$.
Nonzero terms have $(g,l)=(gl,r)=1$.
By division, $q=D'/j$ in Definition~\ref{def:tr_det}, and both reduced pairs satisfy
$(u,v)=(u,ljr)=(v,gjr)=1$.
Conversely these conditions for both pairs, $j\mid D'$ and $(D'/j,r)=1$ recover the stated
greatest common divisors on the support of $W$.
The length bound follows from $|D'|\ll Z'$.

Put $\delta:=|j|Q/Z'$, $s:=\log(uv'/(u'v))$ and $t_1:=\log(u'v/Z')$.
Then $q/Q=\operatorname{sgn}(j)e^{t_1}(e^s-1)/\delta$.
Extend $W$ by zero, so $D'=0$ and the wrong sign contribute zero.
Insert fixed compact cutoffs in $s,t_1$ equal to one on the occurring ranges.
On the support $|s|\ll\delta$. The derivatives in $\delta\partial_s,\partial_{t_1}$
of $(q/Q)W(q/Q)$ with these cutoffs are bounded.
Integration by parts bounds the transform at $\xi,\zeta$ by
$O_A(\delta(1+\delta|\xi|)^{-A}(1+|\zeta|)^{-A})$.
Its supremum over $j$ in the block has bounded integral since $\delta$ varies by a factor at most two.
Polynomial frequency truncation gives arbitrary power savings.
The twists of $u,v'$ have frequency $\xi$ and those of $u',v$ have frequency $\zeta-\xi$.
Restoring $Q$ proves the claimed cost.
\end{proof}

\begin{lemma}[Principal frequencies]\label{lem:tr_principalbound}
In Definitions~\ref{def:tr_range} and~\ref{def:tr_reduced}, the terms principal on $u$ or $u'$
cost $\preccurlyeq Q^2Z'$ at fixed $r,e_0,g,l,J$.
\end{lemma}
\begin{proof}
When both characters in Definition~\ref{def:tr_expansion} are principal on the frequency arguments, use Lemma~\ref{lem:tr_principal} by partial summation with
$(Q/|j|)(D'/(jQ))W(D'/(jQ))$.
Its supremum and total variation are $O(Q/J)$.
At fixed $u,v,v'$ the condition $|D'|\ll JQ$ permits $O(1+JQ/M')=O(JQ/M')$ choices of $u'$,
since $M'\le M\ll Q$. Thus this part costs
$\preccurlyeq (Q/J)H'(M')^2(JQ/M')=Q^2Z'$.

For exactly one principal character interchange the two pairs and negate $j$ if necessary,
so this character is on $u$.
At primes outside $r$ the character enforcing $j\mid D'$ is trivial.
At $p\mid r$ we have $\eta=1$, and the character on $u'$ has conductor dividing $r$.
For $p\mid r$, $p\nmid j$, put $C:=c_pj^3$.
Substituting $D'=u'v(z-1)$ gives the local product of Definition~\ref{def:tr_localdata}.
Summing the bound of Lemma~\ref{lem:tr_local} over $\chi$ costs $O(1)$ there.
Together with Lemma~\ref{lem:tr_shared} and the reciprocal totients away from $r$
this bounds the absolute coefficient sum by $\preccurlyeq 1/|j|$.

Separate by Lemma~\ref{lem:tr_separate} with $v,v'$ fixed, keeping all coprimality restrictions.
For $|\xi|>x^\epsilon$ both frequency sums cost $\preccurlyeq\sqrt{H'}$
by Lemma~\ref{lem:tr_freqbound}.
Otherwise restrict also to $|\zeta|\le x^\epsilon$ by rapid decay and use
$\preccurlyeq H'$ on $u$ and $\preccurlyeq R^3x^{3\epsilon}$ on $u'$ by Lemma~\ref{lem:tr_freqbound}.
Summation over $j,v,v'$ and arbitrary $\epsilon>0$ gives
$\preccurlyeq QH'(M')^2(1+R^3)\ll Q^2 Z'$ by Definition~\ref{def:tr_range}.
\end{proof}

\begin{definition}[Primitive conductor]\label{def:tr_conductor}
In Definition~\ref{def:tr_reduced} put $r_1:=(r,j)$ and $r_2:=r/r_1$.
Factor $|j|=j_0ck$ with all primes of $j_0$ in $r_1$, $(ck,r)=1$
and $k$ the conductor of the character modulo $ck$ in Definition~\ref{def:tr_expansion}.
Put $K:=J/(j_0c)$.
\end{definition}

\begin{lemma}[Long determinant range]\label{lem:tr_length}
In Definitions~\ref{def:tr_range} and~\ref{def:tr_conductor}, $J>Q/R$ implies $e_0^2gl\ll R^{1/4}$ and $M'\gg R$.
If also $j_0c\le R^{1/4}$, then $K\gg RM^2$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:tr_separate} gives $J\ll Z'/Q$.
Thus $e_0^2gl\ll RZ/Q^2\ll R^{1/4}$ by Definition~\ref{def:tr_range}.
Since $e_0l\le e_0^2gl$ and $M\gg R^{5/4}$, this gives $M'=M/(e_0l)\gg R$.
Finally $K>Q/R^{5/4}\gg RM^2$ by $R^{9/4}M^2\ll Q$.
\end{proof}

\begin{lemma}[Two nonprincipal frequencies]\label{lem:tr_gain}
Under Definition~\ref{def:tr_range}, at fixed $r,e_0,g,l,J$ in Definition~\ref{def:tr_reduced},
the terms nonprincipal on both $u,u'$ cost $\preccurlyeq Q^2 Z'$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:tr_separate} and fix the Mellin frequencies, taking the absolute value
for each $j$ before integration.
In Definition~\ref{def:tr_conductor} there are $\preccurlyeq1$ choices of $j_0$,
since their number is at most $(2J)^\epsilon\prod_{p\mid r}(1-p^{-\epsilon})^{-1}$
for every $\epsilon>0$.
Fix the characters at $p\mid r_1$. Their absolute coefficient sum is $\preccurlyeq r_1$
by Lemma~\ref{lem:tr_shared}, uniformly in $ck$ with each modulus fixed by $j_0$.
At $r_2$ the coefficients are $\preccurlyeq1/r_2$ by Lemma~\ref{lem:tr_local}
with $C=c_pj^3$ at $p\mid r_2$, so their absolute sum is $\preccurlyeq r_2$.
Outside $r$ the character is a primitive $\psi\bmod k$ with a unit restriction at $c$,
and its coefficient is $1/\varphi(ck)$.

For $k=1$ fix both coprimality divisors $d,d'$ of Definition~\ref{def:tr_pairdata}.
Use Lemma~\ref{lem:tr_freqbound} on the frequency sums and the divisor bound on the residual sums.
This costs $\preccurlyeq Z'M'/(dd')^{3/2}$.
Since $\sum_{c\asymp J/j_0}1/\varphi(c)\preccurlyeq1$, this range costs
$\preccurlyeq QZ'RM'\ll Q^2Z'$.

For $k>1$ all four characters are nonprincipal at $k$.
Let $E(j_0,c)$ be the contribution at fixed $j_0,c$.
There are $O(K^2)$ primitive characters in the block, each with coefficient $\preccurlyeq1/(cK)$.
We have
\begin{equation}\label{eqn:tr_basic}
 E(j_0,c)\preccurlyeq QZ'R K/c=QZ'R J/(j_0c^2).
\end{equation}
The first step follows from the full pair estimate of Lemma~\ref{lem:tr_pair} on both pairs
and the absolute coefficient bounds. The last follows from Definition~\ref{def:tr_conductor}.

For $J\le Q/R$ summing Eq.~\eqref{eqn:tr_basic} suffices.
Otherwise the terms with $j_0c>R^{1/4}$ cost $\preccurlyeq QZ'JR^{3/4}$
by $\sum_{c>R^{1/4}/j_0}c^{-2}\ll j_0/R^{1/4}$.
Take $j_0c\le R^{1/4}$.
In Definition~\ref{def:tr_expansion} the characters at $r_2$ on $u,u',v,v'$ are
$\eta,\bar\eta\chi^2,\bar\eta\chi^3,\eta\chi$.
For $\chi^3=1$ their absolute coefficient sum is $\preccurlyeq1$
since there are at most $3^{\omega(r_2)}$ such $\chi$.
This saves $r_2$ in Eq.~\eqref{eqn:tr_basic}.
Otherwise each pair has product $\chi^3$ at $r_2$.
In each pair insert $\Phi(d/\sqrt R)$ of Definition~\ref{def:tr_pairdata}.
Lemma~\ref{lem:tr_pair} saves $R^{1/4}$ on the discarded terms by applying the tail estimate
on one pair and the full absolute bound on the other.

Fix $d,d'\le2\sqrt R$ with $(dd',gljr)=1$ and put $M_1:=M'/d$, $M_2:=M'/d'$.
Use characters $A,B$ modulo $r_2$, representatives $\gamma$ modulo squares and $\kappa^2=1$.
Parametrize $\eta:=\gamma A^2$, $\chi:=\kappa A\bar B$, so $\eta\bar\chi^2=\gamma B^2$.
Each original pair has multiplicity the square of the two-torsion size,
by choosing a square root for each frequency character after removing $\gamma$.
This multiplicity and the numbers of $\gamma,\kappa$ are $\preccurlyeq1$.
The residual characters become $\bar\gamma\kappa^3 A\bar B^3,\gamma\kappa A^3\bar B$,
with $\bar\psi,\psi$ respectively outside $r$.
Their normalized sums give Definition~\ref{def:tr_matrix}, conjugating the first residual coefficient
and its Mellin twist inside $V_1$ before taking the outer conjugate.
Set entries with $\chi^3=1$ to zero.

The $j$ dependence at $r_2$ is $\bar\chi^3(j)$ by Lemma~\ref{lem:tr_local}.
Division by $d,d'$ preserves $z$ and extracts $(dd')^3$ from $y$.
These phases split by row and column and preserve the operator norm.
The fixed choices at $r_1$ contribute only a common scalar and fixed characters.
Thus $C_{AB}$ and the coefficients inside $V_i$ are independent of $k,\psi$.
The two frequency vectors depend separately on $A,B$,
with norms $\preccurlyeq\sqrt{r_2}$ after normalization by $\sqrt{H'/d},\sqrt{H'/d'}$
by Lemma~\ref{lem:tr_freqbound}.

After bounding the bilinear form by the operator norm,
extend the nonnegative sum by dropping $(dd',k)=1$.
Lemma~\ref{lem:tr_length} gives $M_1M_2\gg R$ and $K\gg RM^2$.
Thus Lemma~\ref{lem:tr_trace} saves $r_2^{1/4}$ in Eq.~\eqref{eqn:tr_basic}.
The restored scales give $Z'/(dd')$, so the divisor sums cost only logarithms.
Since $r_1\mid j_0$, $r_2^{-1/4}/j_0\ll R^{-1/4}$.
Summing the improved bounds over $c,j_0$ gives
$\preccurlyeq QZ'JR^{3/4}\ll Q^2Z'$ by $J\ll Z'/Q$ and $R^{3/4}Z'\ll Q^2$.
\end{proof}

\begin{lemma}[Structured cubic mean square]\label{lem:tr_mean}
Under Definitions~\ref{def:tr_sum} and~\ref{def:tr_range}, $\sum_{r,q}|T_{r,q}|^2\preccurlyeq RQ^2Z$.
\end{lemma}
\begin{proof}
Fix $e_0=(h,m)$ in Definition~\ref{def:tr_sum}.
Multiplying the argument by $e_0$ preserves Definition~\ref{def:tr_res} with multiplier $k_0e_0$
and the frequency form of Definition~\ref{def:tr_freq}.
Use Lemma~\ref{lem:tr_reduction}. Lemmas~\ref{lem:tr_principalbound} and~\ref{lem:tr_gain}
bound all nonzero determinant terms.
Since $Z'=Z_0/(gl)$, summing the dyadic ranges and $g,l$ costs only logarithms.
Thus the squared norm for this $e_0$ after summing over $r$ is $\preccurlyeq RQ^2Z/e_0^2$.
By the Euclidean triangle inequality, the norm of the full array is
$\preccurlyeq Q\sqrt{RZ}$ upon summing $1/e_0$.
Squaring proves the lemma.
\end{proof}

\subsection{An estimate for primitive characters}\label{sec:primitive_sieve}

\begin{definition}[Dyadic character sums]\label{def:pr_sieve_data}
For $Y,L\ge1$ take complex coefficients $b_n$ supported on $L\le n<2L$.
Use $Y\le q<2Y$ and put $T(\chi):=\sum_n b_n\chi(n)$ for characters modulo $q$
as in Definition~\ref{def:tr_chars}.
\end{definition}

\begin{lemma}[Multiplicative large sieve]\label{lem:pr_sieve}
In Definition~\ref{def:pr_sieve_data},
$\sum_q(q/\varphi(q))\sum_{\chi\bmod q}^*|T(\chi)|^2\ll (L+Y^2)\sum_n |b_n|^2$.
\end{lemma}
\begin{proof}
Put $F(t):=\sum_n b_n e^{2\pi\mathrm i nt}$. For primitive $\chi\bmod q$ set
$G(n):=\sum_{a\bmod q}\bar\chi(a)e_q(an)$.
Then $G(n)=\chi(n)G(1)$ by substitution for units.
For $(n,q)=d>1$ choose a unit $u\equiv1\bmod q/d$ with $\chi(u)\ne1$.
Such a unit exists since reduction on units is surjective by the Chinese
remainder theorem and $\chi$ does not factor modulo $q/d$.
Multiplication by $u$ preserves the additive phase and forces $G(n)=0$.
Additive orthogonality gives
$\varphi(q)|G(1)|^2=\sum_{n\bmod q}|G(n)|^2=q\varphi(q)$.
We have
\[
 \frac{q}{\varphi(q)}\sum_{\chi\bmod q}^*|T(\chi)|^2
 \le\frac1{\varphi(q)}\sum_{\chi\bmod q}
 |\sum_{a\bmod q}\bar\chi(a)F(a/q)|^2
 =\sum_{\substack{a\bmod q\\(a,q)=1}} |F(a/q)|^2.
\]
The first step uses $G(1)T(\chi)=\sum_a\bar\chi(a)F(a/q)$ for primitive
characters and adds the other squares. The last step uses orthogonality on units.

Distinct reduced fractions in these sums have circular distance at least
$\delta:=1/(4Y^2)$ by cross multiplication. Around each fraction $t$ take
the arc $I_t$ of length $\delta$ centered at $t$. Integrating the fundamental
theorem of calculus from each point of $I_t$ to $t$ gives
\[
 |F(t)|^2\le\delta^{-1}\int_{I_t}|F|^2+2\int_{I_t}|F F'|.
\]
The interiors are disjoint. Thus the sum is at most
$\delta^{-1}\|F\|_2^2+2\|F\|_2\|F'\|_2$ by Cauchy--Schwarz on the circle.
Parseval gives $\|F\|_2^2=\sum_n|b_n|^2$ and
$\|F'\|_2\le4\pi L\|F\|_2$, which prove the bound.
\end{proof}

\subsection{Two and three frequency factors}\label{sec:char_two_three}

\begin{definition}[Prime kernels]\label{def:char_kernel}
Take $\kappa\in\{2,3\}$ and squarefree $f$. With the conventions of
Definitions~\ref{def:tr_chars} and~\ref{def:tr_kernel} put
\[
 K_f^{(\kappa)}(t):=f^{(1-\kappa)/2}\varphi(f)^{-1}
 \sum_{\rho\bmod f}^*\tau_f(\rho)^\kappa\bar\rho(t).
\]
\end{definition}

\begin{definition}[Scales and coefficients]\label{def:char_scales}
Take $r\asymp R$, $q\asymp Q$ with $r>1$, $rq$ squarefree, and units
$a_{rq}\equiv a_r\bmod r$. Use the first $\kappa$ factors of
Definition~\ref{def:tr_freq} for $w$ and $H$. Take $b_{rq},\alpha_m\preccurlyeq1$,
with $w,\alpha$ independent of $r,q$ and $\alpha$ supported on $m\asymp M$.
\end{definition}

\begin{definition}[Weighted sums]\label{def:char_sums}
Use Definitions~\ref{def:tr_scale} and~\ref{def:char_scales} with $R,Q,M\gg1$.
Put $Z:=HM$, $B_0:=Z/Q$,
$T_{r,q}:=\sum_{h,m}w(h)\alpha_m K_{rq}^{(\kappa)}(a_{rq}h/m)$
and $S_\kappa:=\sum_{r,q}b_{rq}T_{r,q}$.
\end{definition}

\begin{lemma}[Second and fourth moments]\label{lem:char_local}
For Definition~\ref{def:char_kernel}, $\sum_{t\bmod f}|K_f^{(\kappa)}(t)|^2\le f$
and $\sum_{t\bmod f}|K_f^{(\kappa)}(t)|^4\preccurlyeq f$.
\end{lemma}
\begin{proof}
The Chinese remainder theorem factors $K_{rq}^{(\kappa)}(t)$ as
$K_r^{(\kappa)}(t/q^\kappa)K_q^{(\kappa)}(t/r^\kappa)$, since
$\tau_{rq}(\rho_r\rho_q)=\rho_r(q)\rho_q(r)\tau_r(\rho_r)\tau_q(\rho_q)$.
At a prime $p$, orthogonality and $|\tau_p(\rho)|^2=p$ for nonprincipal
$\rho$ give second moment $p(p-2)/(p-1)$. For $\kappa=3$ the kernel on units equals $\mathrm{Kl}_3(t)+1/(p(p-1))$
by restoring the principal character and using multiplicative orthogonality.
Lemma~\ref{lem:char_kl_sheaf} bounds its modulus by four for $p>3$,
and the two smaller primes contribute bounded constants.
This gives fourth moment $O(p)$.

For $\kappa=2$ and $t\ne0$ the kernel is
$p^{-1/2}(G(t)-1/(p-1))$ with
$G(t):=\sum_{a\in\mathbb F_p^\times}e_p(a+t/a)$,
by adding and subtracting the principal character.
Put $H_s:=\sum_{a^{-1}+b^{-1}=s} e_p(a+b)$ over nonzero $a,b$.
Orthogonality gives $\sum_t|G(t)|^4=p\sum_s|H_s|^2$.
We have $H_0=p-1$. For $s\ne0$ substitute $u=1/(sa)$ to get
$H_s=\sum_{u\ne0,1}e_p(1/(su(1-u)))$.
Extending the sum over $1/s$ to the whole field gives
$\sum_{s\ne0}|H_s|^2\le 2p^2$ by orthogonality,
since $u(1-u)=v(1-v)$ permits at most two values of $v$ per $u$.
Thus the fourth moment is $O(p)$ for the normalized kernel.
Multiplying these bounds costs at most a fixed power of the divisor function.
\end{proof}

\begin{definition}[Fourier coefficients at a prime]\label{def:char_coeff}
For units $z,y,C$ modulo $p$ put $w_0:=y(z-1)^\kappa/C$.
Let $c_{\eta,\chi}(C)$ be the coefficient of $\eta(z)\chi(y)$ in
$K_p^{(\kappa)}(z/w_0)\overline{K_p^{(\kappa)}(1/w_0)}$,
extended by zero at $z=1$, for uniform probability on both unit groups.
\end{definition}

\begin{lemma}[An unshared prime]\label{lem:char_unshared}
In Definition~\ref{def:char_coeff}, $c_{\eta,\chi}(C)=\bar\chi(C)c_{\eta,\chi}(1)$
and $|c_{\eta,\chi}(1)|\ll p^{-1}$.
\end{lemma}
\begin{proof}
The substitution $y\gets Cy$ gives the first identity.
The cubic case is Lemma~\ref{lem:tr_local}. For $\kappa=2$ put
$J(A,B):=\sum_{t\in\mathbb F_p} A(t)B(1-t)$ and $\tau:=\tau_p$.
We have
\[
 c_{\eta,\chi}(1)
 =\frac1{p(p-1)^3}
 \sum_{\rho\notin\{1,\chi\}}
 \tau(\rho)^2\overline{\tau(\rho\bar\chi)^2}
 J(\bar\rho\bar\eta,\chi^2).
\]
The identity follows by character orthogonality in $y$ and summation in $z$.
For $\chi^2=1$, at most one Jacobi sum has modulus greater than one
and that modulus is at most $p$. This gives the claimed bound.

Otherwise substitute
$J(B,\chi^2)=\tau(B)\tau(\chi^2)\overline{\tau(B\chi^2)}/p$.
The identity follows by grouping the Gauss product according to the sum
of the two arguments, using $\tau(1)=-1$ when $B$ or $B\chi^2$ is principal.
Since $\tau(\bar A)=A(-1)\overline{\tau(A)}$, the direct and conjugated
lists multiplying $\rho$ in the Gauss sums are
$(1,1,\eta\bar\chi^2)$ and $(\bar\chi,\bar\chi,\eta)$, up to a constant phase.
Complete the sum and remove common parameters using $|\tau(A)|^2=p$
for $A\ne1$. The omitted and exceptional terms cost $O(p^3)$.
The remaining lists have equal size $n\ge1$, since $\chi\ne1$.
Expanding and summing over $\rho$ gives $(p-1)\mathcal H$
of Definition~\ref{def:tr_hyper}. Lemma~\ref{lem:tr_katz} gives
$O(p^{n+1/2})$, hence $O(p^{7/2})$ with the $3-n$ removed powers restored.
The factor $|\tau(\chi^2)|/p=p^{-1/2}$ and division by $p(p-1)^3$
give $O(1/p)$.
\end{proof}

\begin{definition}[Matrix coefficients]\label{def:char_matrixcoeff}
For squarefree $D$ let $\xi_p,\omega_p$ be the local components of
characters $\xi,\omega$ modulo $D$. In the notation of Definition~\ref{def:char_coeff} put
$C_D(\xi,\omega):=\prod_{p\mid D}((p-1)^2/p)c_{\bar\xi_p,\bar\omega_p}(1)$,
with $C_1:=1$.
\end{definition}

\begin{definition}[Character sums]\label{def:char_weights}
Let $U,V$ be character sums on dyadic intervals of lengths $B_1,B_2\gg1$,
divided by $\sqrt{B_1},\sqrt{B_2}$, with coefficients $\preccurlyeq1$
independent of $k,\psi$. Take $k\ge1$, $(k,D)=1$, $\psi$ primitive modulo $k$
and $z$ a unit modulo $D$.
\end{definition}

\begin{definition}[Character matrix]\label{def:char_matrix}
On the characters modulo $D$ with uniform probability use
Definitions~\ref{def:char_matrixcoeff} and~\ref{def:char_weights} to form the kernel
\[
 L_{\psi,z}(\xi,\beta):=
 \sum_{\omega:\beta=\xi\bar\omega^{\kappa-1}}
 C_D(\xi,\omega)\omega(z)
 U(\bar\psi\xi\bar\omega^\kappa)V(\psi\bar\xi\bar\omega).
\]
\end{definition}

\begin{definition}[Matrix averages]\label{def:char_average}
For $K\gg1$ let $\mathcal A_\kappa$ be $K^{-2}$ times the sum of the norms
of $L_{\psi,z}$ in Definition~\ref{def:char_matrix} over $k\asymp K,\psi$.
Use the operator norm at $\kappa=2$ and Schatten $6$-norm at $\kappa=3$.
\end{definition}

\begin{definition}[Auxiliary twists]\label{def:char_auxiliary}
For $\kappa=2$ fix $m_0\ge1$ coprime to $D$.
In $\mathcal A_2$ retain $(k,m_0)=1$ and replace $\psi$ by $\psi\lambda$,
averaging over all $\lambda\bmod m_0$. Denote the result by $\mathcal A_2(m_0)$.
The coefficients of $U,V$ are independent of $\lambda$.
\end{definition}

\begin{definition}[Matrix conditions]\label{def:char_conditions}
Put $B:=\sqrt{B_1B_2}$. Condition $\mathsf H_2$ is the uniform bound
$\mathcal A_2(m_0)\preccurlyeq D^{-1/8}+B/(K\sqrt{D m_0})$.
Condition $\mathsf H_3$ is
$\mathcal A_3\preccurlyeq D^{-1/3}(1+BK^{-1/3})$.
Use Definitions~\ref{def:char_average} and~\ref{def:char_auxiliary} at fixed $z$.
\end{definition}

\subsection{The sixth norm at a prime}\label{sec:local_six}

\begin{definition}[Matrices on units]\label{def:char_physical}
For a prime $p$ and a unit $z$ let $P_{p,z}$ have rows and columns indexed by
$\mathbb F_p^\times$, zero diagonal and entries
$P_{p,z}(u,v):=p^{-1}K_p^{(\kappa)}(zu/(u-v)^\kappa)
\overline{K_p^{(\kappa)}(zv/(u-v)^\kappa)}$ for $u\ne v$.
Use ordinary matrix multiplication.
\end{definition}

\begin{definition}[Kernel on the complement of the diagonal]\label{def:char_surface}
For Definition~\ref{def:char_kl} and a unit $z$ let $\mathcal B$ on $uv(u-v)\ne0$
be the tensor product of the pullbacks of $\mathcal K,\mathcal K^\vee$
by $zu/(u-v)^\kappa,zv/(u-v)^\kappa$, respectively.
Let $B(u,v)$ be its trace, extended by zero on the diagonal.
\end{definition}

\begin{lemma}[Distinct rows and columns]\label{lem:char_distinct}
On common dense opens the rows of Definition~\ref{def:char_surface} are geometrically
irreducible and pairwise geometrically nonisomorphic. The same holds for columns.
\end{lemma}
\begin{proof}
Fix $u\ne0$ and vary $v$ off $0,u$. Both rational functions are nonconstant
and separable, since their degrees are at most $\kappa<p$.
Each pullback retains the connected geometric group $\mathrm{SL}_\kappa$
of Lemma~\ref{lem:char_kl_sheaf}. Indeed, after deleting finitely many points
one has a finite \'etale covering of an open subset of $\mathbb G_m$.
The resulting image has finite index in the original image, so its
Zariski closure is the full connected group.

At $v=0$ the first map has a nonzero finite value and the second has a
simple zero. Thus the joint geometric group contains $(1,U)$ with $U$
nontrivial unipotent by Lemma~\ref{lem:char_kl_ram}.
Its intersection with the second factor projects to a closed normal
subgroup of $\mathrm{SL}_\kappa$ containing $U$.
The powers of $U$ are distinct in characteristic zero, so this subgroup
has positive dimension. Its Lie algebra is a nonzero ideal of
$\mathfrak{sl}_\kappa$, hence is the full algebra.
The joint group contains the second factor and projects onto the first,
so it is the product. Its tensor representation is irreducible since the
two standard representations, also after dualizing either one, are irreducible.

At $v=u$ the first map has a pole of order $\kappa$.
The local extension is tame, so the wild inertia subgroup is unchanged
and acts nontrivially by Lemma~\ref{lem:char_kl_ram}.
Its image cannot be scalar since scalar matrices in $\mathrm{SL}_\kappa$
have order dividing $\kappa$ and wild inertia is pro-$p$.
A tensor of two invertible matrices can equal the identity only if both are
scalar, as one sees by applying it to all pure tensors.
Thus the row is ramified at $u$, where every other row is lisse.
This distinguishes their geometric representations even on a smaller open.
For a column the two maps exchange roles at zero and both still have poles
of order $\kappa$ on the diagonal. The same argument proves the column assertion.
\end{proof}

\begin{definition}[Column correlations]\label{def:char_correlation}
For a unit $b$ put $H_b(t):=\sum_{y\ne0}\overline{B(y,t)}B(y,b)$ for $t\ne0$.
On $t\ne0,b$ put $\mathcal H_b:=R^1\pi_!(\mathcal B(y,t)^\vee\otimes\mathcal B(y,b))$,
where $\pi(y,t):=t$ and $y\ne0,t,b$.
\end{definition}

\begin{lemma}[Correlation sheaf]\label{lem:char_correlation_bound}
In Definition~\ref{def:char_correlation}, $H_b(t)$ for $t\ne b$ is minus the trace of
$\mathcal H_b$, of bounded complexity and weights at most one. Thus $|H_b(t)|\ll\sqrt p$.
\end{lemma}
\begin{proof}
By purity in Lemma~\ref{lem:char_kl_sheaf}, duality gives complex conjugation
on traces. On each geometric fiber of $\pi$ the two column representations
are irreducible and nonisomorphic by Lemma~\ref{lem:char_distinct}.
The dual of the coinvariant space is the space of intertwiners in the
opposite direction, hence vanishes. Lemma~\ref{lem:char_trace_formula} leaves
only $H_c^1$. By base change for compact supports the direct image complex
is $\mathcal H_b[-1]$. The trace sign follows from the degree,
and Lemma~\ref{lem:char_weights_push} gives the weight bound.

The complexity of $\mathcal K$ and its dual is bounded by
\cite[Theorem~7.3]{sffk23} using their ranks and Lemma~\ref{lem:char_kl_ram}.
All maps above, including restriction to a fiber, are given by fixed formulas
with parameters $z,b,t$. They belong to fixed families as in
Definition~\ref{def:char_complexity}. Lemma~\ref{lem:char_uniform} bounds the
complexity of the direct image and the compact Betti numbers on each fiber.
The rank bound and the weight bound give the estimate.
\end{proof}

\begin{lemma}[A third matrix factor]\label{lem:char_third}
For each fixed $b$ the entries $(BB^*B)(u,b)$ are $O(p)$ except at $O(1)$
values of $u$, where they are $O(p^{3/2})$.
\end{lemma}
\begin{proof}
The matrix product sums $B(u,t)H_b(t)$ over units $t$.
The term with $t=b$ costs $O(p)$ since $|B|\le\kappa^2$
by Lemma~\ref{lem:char_kl_sheaf}. For the rest, on $t\ne0,b,u$ consider
the tensor product of row $u$ with $\mathcal H_b$.
It is mixed of weights at most one by Lemma~\ref{lem:char_correlation_bound}.
Its compact Betti numbers are bounded by Lemma~\ref{lem:char_uniform}.

If its second compact cohomology is nonzero, Lemma~\ref{lem:char_trace_formula}
gives a nonzero geometric map from the generic stalk of $\mathcal H_b$
to the dual of row $u$. Indeed a functional on the coinvariants is an
invariant bilinear form on the two representations.
The target is irreducible by Lemma~\ref{lem:char_distinct}, so it occurs as a quotient.
All representations may be compared over the geometric function field of
the $t$-line. The source has bounded dimension by the fiber bound in
Lemma~\ref{lem:char_correlation_bound}, and distinct targets are nonisomorphic.
Hence only $O(1)$ values of $u$ are exceptional.

For the other rows apply Lemmas~\ref{lem:char_trace_formula} and~\ref{lem:char_weights_push}
to the structure map. The terms from degrees zero and one cost
$O(\sqrt p)$ and $O(p)$, respectively. For the exceptional rows
sum the individual bounds of Lemma~\ref{lem:char_correlation_bound}.
This gives the two asserted estimates.
\end{proof}

\begin{lemma}[Sixth norm at a prime]\label{lem:char_physical_six}
For $\kappa=3$ in Definition~\ref{def:char_physical}, $\|P_{p,z}\|_{S_6}\ll p^{-1/3}$.
\end{lemma}
\begin{proof}
The primes $p\le3$ are absorbed by a constant. For $p>3$ we have
\[
 \|B\|_{S_6}^6=\sum_{u,b}|(BB^*B)(u,b)|^2
 \ll p^2\cdot p^2+p\cdot p^3\ll p^4.
\]
The first step follows from singular value decomposition. The second uses Lemma~\ref{lem:char_third} on the ordinary and exceptional rows in each column.
The last step is immediate. By multiplicative orthogonality the complete character sum in
Definition~\ref{def:char_kernel}, including the principal character, is
$(-1)^{\kappa-1}\mathrm{Kl}_\kappa$.
The omitted character contributes $p^{(1-\kappa)/2}(-1)^\kappa/(p-1)$
on units. Thus $P_{p,z}-B/p$ has entries $O(p^{-3})$ and Hilbert--Schmidt
norm $O(p^{-2})$. The triangle inequality and
$\|\cdot\|_{S_6}\le\|\cdot\|_{S_2}$ prove the result.
\end{proof}

\subsection{Averaging the sixth power}\label{sec:average_six}

\begin{definition}[Constant sums]\label{def:char_constant}
Let $L_z^0$ denote the operator of Definition~\ref{def:char_matrix}
with $U=V=1$. Its ordinary matrix entries are the kernel entries
divided by $\varphi(D)$.
\end{definition}

\begin{lemma}[Change of basis]\label{lem:char_transform}
In Definition~\ref{def:char_constant}, $L_z^0$ is unitarily equivalent to
$\bigotimes_{p\mid D}P_{p,z\bmod p}$ of Definition~\ref{def:char_physical}.
\end{lemma}
\begin{proof}
Put $F(u,\xi):=\bar\xi(u)/\sqrt{\varphi(D)}$ on units $u$ and characters $\xi$
modulo $D$. By character orthogonality $F$ is unitary.
We have
\[
 (FL_z^0 F^*)(u,v)=
 \frac1{\varphi(D)^2}\sum_{\xi,\omega}
 C_D(\xi,\omega)\bar\xi(u/v)\omega(z/v^{\kappa-1}).
\]
This follows from $\beta=\xi\bar\omega^{\kappa-1}$ in
Definition~\ref{def:char_matrix}. The sum factors over $p\mid D$
by Definition~\ref{def:char_matrixcoeff}.
In Definition~\ref{def:char_coeff} take the arguments
$u/v$ and $v^{\kappa-1}/z$ with $C=1$.
Fourier inversion gives zero when $u=v$ modulo $p$ and otherwise
$w_0=(u-v)^\kappa/(zv)$.
The scalar factor is $(p-1)^2/(p\varphi(p)^2)=1/p$,
which gives exactly $P_{p,z\bmod p}(u,v)$.
\end{proof}

\begin{lemma}[Averaging matrix products]\label{lem:char_moment}
If $\|P_{p,z}\|_{S_{2h}}\ll p^{-\delta}$ uniformly for fixed integer $h\ge1$ and $\delta\ge0$,
then $K^{-2}\sum_{k,\psi}\|L_{\psi,z}\|_{S_{2h}}^{2h}
\preccurlyeq D^{-2h\delta}(1+B^{2h}/K^2)$.
\end{lemma}
\begin{proof}
Take an integer $h$ and use the family of Definition~\ref{def:char_average}
with $B:=\sqrt{B_1B_2}$. By Lemma~\ref{lem:char_transform},
$\|L_z^0\|_{S_{2h}}\preccurlyeq D^{-\delta}$, since the singular values
of a tensor product are products of singular values.
Let $a_m,b_n$ be the coefficients in $U,V$ and
$E_t$ the diagonal matrix with entry $\xi(t)$ on row $\xi$.
For units $m,n$ at $D$ put $X_{m,n}:=E_{m/n}L^0_{z/(m^\kappa n)}$.
We have
\[
 L_{\psi,z}=B^{-1}\sum_{(mn,D)=1}
 a_m b_n\bar\psi(m)\psi(n)X_{m,n}.
\]
This identity follows by expanding the two sums in
Definition~\ref{def:char_matrix}. The omitted nonunits vanish, and each
$E_{m/n}$ is unitary. For $k=1$ this expansion and the triangle inequality
give $\|L_{\psi,z}\|_{S_{2h}}\preccurlyeq B D^{-\delta}$.
Its contribution after normalization is at most
$K^{-2}B^{2h}D^{-2h\delta}$ up to subpower factors. Now restrict to $k>1$.

Form $Y_\psi$ as the alternating product of $h$ matrices
$L_{\psi,z},L_{\psi,z}^*,L_{\psi,z},\ldots$.
Then $\|Y_\psi\|_{S_2}^2=\|L_{\psi,z}\|_{S_{2h}}^{2h}$
by singular value decomposition.
Expand the product and group by the two arguments of $\psi$ and $\bar\psi$.
They are $a:=\prod_{i\text{ odd}}n_i\prod_{i\text{ even}}m_i$
and $b:=\prod_{i\text{ odd}}m_i\prod_{i\text{ even}}n_i$.
Their scales multiply to $B^{2h}$. For each fixed $a,b$ there are
$\preccurlyeq1$ tuples by the divisor bound. The combined coefficient matrix
has Hilbert--Schmidt norm $\preccurlyeq B^{-h}D^{-h\delta}$
by H\"older's inequality for Schatten norms applied to the $h$ factors.

For $g:=(a,b)$ put $u:=a/g$, $v:=b/g$.
At fixed $g$ the new coefficients are independent of $k,\psi$.
Keep $(g,k)=1$ until forming the squared norm for this $g$, then
enlarge to the whole primitive family. There are $O(B^{2h}/g^2)$
pairs at this $g$, all of height $uv\ll B^{2h}/g^2$.
Let $Y_{\psi,g}$ denote this part of the product.
We have
\[
 (K^{-2}\sum_{k,\psi}\|Y_\psi\|_{S_2}^2)^{1/2}
 \le\sum_g(K^{-2}\sum_{k,\psi}\|Y_{\psi,g}\|_{S_2}^2)^{1/2}
 \preccurlyeq D^{-h\delta}\sum_{g\ll B^h}\frac{1+B^h/(gK)}g .
\]
The first step is the triangle inequality. The last step applies
Lemma~\ref{lem:char_young} to each matrix entry and sums the resulting
squared coefficient bounds. Summing over $g$ and squaring proves the result.
\end{proof}

\begin{lemma}[Sixth Schatten average]\label{lem:char_six}
Condition $\mathsf H_3$ of Definition~\ref{def:char_conditions} holds.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:char_moment} with $h=3$ and $\delta=1/3$ by
Lemma~\ref{lem:char_physical_six}. The total mass of
$K^{-2}\sum_{k,\psi}$ is bounded, since there are at most $k$
characters per modulus. H\"older's inequality therefore gives
$\mathcal A_3\preccurlyeq D^{-1/3}(1+B^6/K^2)^{1/6}$.
Subadditivity of the sixth root proves the stated bound.
\end{proof}

\subsection{The operator with two frequency factors}\label{sec:char_pair}

\begin{definition}[Character groups]\label{def:char_groups}
Take $\kappa=2$. Use additive notation on the character group $G_D$ modulo $D$,
with uniform probability in each average and norm.
Put $F_D(A,B):=C_D(-A,B-A)$ for $A,B\in G_D$.
For a prime $p$ put $g(A):=\tau_p(A)/\sqrt p$.
\end{definition}

\begin{lemma}[A product of Gauss sums]\label{lem:char_gauss_product}
In Definition~\ref{def:char_groups}, $F_p(A,B)=g(-A)^2g(B)^2g(A-B)^4+O(p^{-1/2})$
except at $(0,0)$, where $F_p$ is bounded.
\end{lemma}
\begin{proof}
In this proof use multiplicative notation and set $\eta:=A$, $\chi:=A\bar B$,
$\tau:=\tau_p$, $J(a,b):=\sum_t a(t)b(1-t)$.
By Definitions~\ref{def:char_matrixcoeff} and~\ref{def:char_coeff} the quantity to estimate is
$(p-1)^2c_{\eta,\chi}(1)/p$.
For $\chi=1$, summing first over $y$ imposes equality of the two
nonprincipal characters in the kernels. The sum over $z\ne0,1$ then gives
$\ind_{\eta\ne1}-(p-2)/(p-1)$ since $|\tau(\rho)|^2=p$ for $\rho\ne1$.
This proves the assertion in this case.

For $\chi\ne1$ replace each $K_p^{(2)}(x)$ on units by
$p^{-1/2}\sum_{a\ne0} e_p(a+x/a)$. By the proof of
Lemma~\ref{lem:char_local} the difference is $1/(\sqrt p(p-1))$.
Each original kernel has bounded mean square over $y$ at fixed $z\ne0,1$.
Thus this replacement costs $O(p^{-1/2})$ by Cauchy--Schwarz, including
the factor $(p-1)^2/p$. Let $F'$ be the changed coefficient.
We have
\[
\begin{aligned}
 F'&=\frac{\tau(\chi)^2}{p^2}
 \sum_{z\ne0,1}\sum_{t\ne1,z}
 \bar\eta(z)\chi(t(z-1)^2/((z-t)(t-1)))\\
 &=\frac{\tau(\chi)^2}{p^2}
 (\bar\eta(-1)J(\bar\eta,\chi)J(\eta\bar\chi,\bar\eta)-J(\bar\chi,\bar\chi)).
\end{aligned}
\]
For the first step let $a,b$ denote the two summation variables and put
$a=tb$. The phase is $b(t-1)+(z-t)/(ytb(z-1)^2)$.
Summing first over $y$ against $\bar\chi$ and then over $b$ against
$\chi$ gives the two Gauss sums. The term $t=0$ is zero in the resulting expression.
For the last step put $t=1+c(z-1)$ and extend the sum to $z=1$.
The summand becomes $\bar\eta(z)\chi((1-c+cz)/(c(1-c)))$.
Substitution $z=-(1-c)u/c$ gives the two Jacobi sums.
The subtracted value at $z=1$ gives the last sum.

The latter sum has modulus at most $\sqrt p$ by the Gauss product formula,
using $J(a,\bar a)=-a(-1)$ for $a\ne1$, which follows by substituting
$t/(1-t)$. When $\eta=1$ or $\eta=\chi$, the first two Jacobi sums
have modulus one, and the proposed main term is $O(p^{-1})$.
Otherwise replace those sums by $J(a,b)=\tau(a)\tau(b)/\tau(ab)$ and use
$\tau(a)\tau(\bar a)=a(-1)p$ for the nonprincipal characters.
The product including its prefactor becomes
$p^{-4}\tau(\bar\eta)^2\tau(\eta\bar\chi)^2\tau(\chi)^4$.
Returning to additive notation gives the formula.
\end{proof}

\begin{definition}[Differences]\label{def:char_diff}
On a finite abelian group put
$\Delta_h f(a):=f(a)\overline{f(a+h)}$.
For functions on $G_D^2$ let $\mathcal D_t:=\Delta_{(2t,t)}$
and $\mathcal E_s:=\Delta_{(s,2s)}$.
\end{definition}

\begin{lemma}[Mixed differences]\label{lem:char_mixed_difference}
For $s,t\in G_p\setminus\{0\}$ in Definition~\ref{def:char_diff}, the kernel
$\mathcal E_s\mathcal D_t F_p$ has operator norm $O(p^{-1/2})$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:char_gauss_product} replacing each factor by its main term
costs $O(p^{-1/2})$ in Hilbert--Schmidt norm.
Indeed all factors are bounded and the four possible exceptional entries
have total mass at most $4/(p-1)^2$.
The row and column factors from $g(-A)^2$ and $g(B)^2$ have modulus at most one,
so their diagonal matrices are contractions.
The remaining kernel is convolution with
\[
 H(d):=g(d)^4\overline{g(d+t)^4g(d-s)^4}g(d+t-s)^4.
\]
The operator norm is the largest absolute value of
$(p-1)^{-1}\sum_{d\in G_p}d(v)H(d)$ for $v\in\mathbb F_p^\times$
by Fourier inversion. Expand the sixteen Gauss sums.
Orthogonality in $d$ equates the product of the eight direct arguments
times $v$ to the product of the eight conjugated arguments.
The two lists are $0,t-s$ and $t,-s$, each entry repeated four times.
They are disjoint since $s,t$ are nonzero.
Lemma~\ref{lem:char_twist_katz} therefore gives $O(p^{8-1/2})$
before the factor $p^{-8}$, proving the bound.
\end{proof}

\begin{lemma}[One sum]\label{lem:char_one_sum}
If $t_p\ne0$ for each $p\mid D$, then
$|\E_{A,B}[\mathcal D_tF_D(A,B)f(A)h(B)W(2A-B)]|
\preccurlyeq D^{-1/4}\|f\|_2\|h\|_2\|W\|_2$.
\end{lemma}
\begin{proof}
The fibers of $(A,B)\mapsto 2A-B$ are translates of
$\{(s,2s):s\in G_D\}$. By Cauchy--Schwarz on their uniform averages,
the square of the left side is bounded by $\|W\|_2^2$ times
\[
 \E_{s,A,B}[(\mathcal E_s\mathcal D_tF_D)(A,B)
 (\Delta_s f)(A)(\Delta_{2s} h)(B)].
\]
Group $s$ by $e:=\prod_{p\mid D,\ s_p=0}p$ and put $d:=D/e$.
The coordinates at $e$ have probability $1/\varphi(e)$.
Fix those coordinates $a,b$ of $A,B$ and let $f_a,h_b$ be the corresponding
functions on $G_d$. The local kernel factors on $e$ are bounded by
a fixed constant per prime by Lemma~\ref{lem:char_gauss_product}.
On $G_d$ the kernel is a tensor product of the kernels in
Lemma~\ref{lem:char_mixed_difference}, so its norm is $\preccurlyeq d^{-1/2}$.
Here and below constants raised to the number of prime factors cost $\preccurlyeq1$.
Hence this contribution in absolute value, averaged over $s$ on $G_d$
with its remaining restrictions, is bounded up to subpower factors by
\[
 \frac{d^{-1/2}}{\varphi(e)}
 \E_{s\in G_d}[\|\Delta_s f_a\|_2\|\Delta_{2s}h_b\|_2]
 \preccurlyeq \frac{d^{-1/2}}{\varphi(e)}\|f_a\|_2^2\|h_b\|_2^2.
\]
We dropped the restrictions on $s$ after taking the norms.
The displayed step follows by Cauchy--Schwarz, since
$\E_s[\|\Delta_s f_a\|_2^2]=\|f_a\|_2^4$ and multiplication by two
has fibers of size at most $2^{\omega(d)}$.
Average separately over $a,b$ and sum over $e\mid D$,
using $d^{-1/2}/\varphi(e)\preccurlyeq D^{-1/2}$.
Taking square roots proves the assertion, also when $d=1$ occurs.
\end{proof}

\begin{lemma}[Two sums]\label{lem:char_two_sums}
On $G_D$ the mean of $F_D(A,B)f(A)h(B)U(A-2B)V(2A-B)$
has modulus $\preccurlyeq D^{-1/8}\|f\|_2\|h\|_2\|U\|_2\|V\|_4$.
\end{lemma}
\begin{proof}
Cauchy--Schwarz on the fibers of $A-2B$ bounds the square of the modulus
by $\|U\|_2^2$ times
\[
 \E_{t,A,B}[(\mathcal D_t F_D)(A,B)
 (\Delta_{2t}f)(A)(\Delta_t h)(B)(\Delta_{3t}V)(2A-B)].
\]
Group $t$ by $e:=\prod_{p\mid D,\ t_p=0}p$ and put $d:=D/e$.
Fix the coordinates $a,b$ of $A,B$ at $e$ and use $f_a,h_b$
as in the proof of Lemma~\ref{lem:char_one_sum}.
For $c:=2a-b$ let $V_c$ be the restriction of $V$ at these coordinates.
For the shift $t'$ on $G_d$ the remaining factor involving $V$ has norm
\[
 \|\Delta_{3t'}V_c\|_2\le \|V_c\|_4^2
 \le \varphi(e)^{1/2}\|V\|_4^2.
\]
The first step is Cauchy--Schwarz and translation invariance.
The last step retains just one coordinate slice in the fourth moment.

Use Lemma~\ref{lem:char_one_sum} on $G_d$ with $\Delta_{2t'}f_a$,
$\Delta_{t'}h_b$ and $\Delta_{3t'}V_c$. At $e$ use
Lemma~\ref{lem:char_gauss_product}. Including the mass $1/\varphi(e)$
and enlarging the average over $t'$ after taking norms gives a bound
\[
 \preccurlyeq
 \frac{d^{-1/4}}{\varphi(e)^{1/2}}\|V\|_4^2
 \E_{t'\in G_d}[\|\Delta_{2t'}f_a\|_2\|\Delta_{t'}h_b\|_2]
 \preccurlyeq D^{-1/4}\|V\|_4^2\|f_a\|_2^2\|h_b\|_2^2.
\]
The last step uses the same Cauchy--Schwarz bound on differences and
$d^{-1/4}\varphi(e)^{-1/2}\preccurlyeq D^{-1/4}$.
Average over $a,b$, sum over $e\mid D$ and take square roots.
\end{proof}

\begin{lemma}[An auxiliary modulus]\label{lem:char_residue}
For $L,J\ge1$ take $b_n$ at $n\asymp L$, $k\asymp K$ coprime to $J$ and primitive $\psi$. Then
$\sum_{k,\psi} \E_{\rho\in G_J}[|\sum_n b_n (\rho\psi)(n)|^2]
\ll (K^2+L/J)\sum_n |b_n|^2$.
\end{lemma}
\begin{proof}
Orthogonality in $\rho$ gives one square per unit class $a\bmod J$,
supported at $n=a+Jj$ with $0\le j\ll L/J$, choosing $1\le a\le J$.
Use the Gauss sum argument of Lemma~\ref{lem:pr_sieve} for this square.
The phase of $a$ drops out and the additive frequencies are $Ju/k$
for units $u\bmod k$. Multiplication by $J$ permutes those units.
Thus the frequencies are separated by $\gg K^{-2}$ on the circle.
The disjoint arc argument there with the polynomial
$\sum_j b_{a+Jj} e^{2\pi\mathrm i jt}$ gives
$O((K^2+L/J)\sum_j|b_{a+Jj}|^2)$, since its degree is $O(L/J)$.
Summing over the classes proves the bound.
\end{proof}

\begin{lemma}[Two factors on average]\label{lem:char_pair_average}
Condition $\mathsf H_2$ of Definition~\ref{def:char_conditions} holds.
\end{lemma}
\begin{proof}
In Definition~\ref{def:char_matrix} take $\xi=-A$, $\beta=-B'$ and $\omega=B'-A$
in additive notation on $G_D$. The phase $\omega(z)$ factors by row and column.
With $\psi\lambda$ of Definition~\ref{def:char_auxiliary} put
$U_*(a):=U(\overline{\psi\lambda}a)$ and $V_*(a):=V(\psi\lambda a)$,
using multiplication between characters of distinct moduli.
Lemma~\ref{lem:char_two_sums} applied to unit test vectors gives
\[
 \|L_{\psi\lambda,z}\|_{\rm op}\preccurlyeq
 D^{-1/8}\|U_*\|_2\|V_*\|_4.
\]
Indeed the two arguments are $A-2B'$ and $2A-B'$ and the kernel
coefficient is $F_D(A,B')$.
The bound with the two norm exponents exchanged follows by swapping
$A,B'$ and negating both arguments of the functions.
For the transposed kernel the mixed differences are transposes
of the same differences with $s,t$ exchanged, so
Lemmas~\ref{lem:char_mixed_difference}--\ref{lem:char_two_sums} apply unchanged.

Assume $B_2\le B_1$ using this choice of exponents.
Let $J:=Dm_0$, $X:=K\sqrt J$ and let $\mathcal M$ denote the outer average
of Definition~\ref{def:char_auxiliary}, of bounded total mass.
Apply Lemma~\ref{lem:char_residue} to the first sum and the square of the second.
Indeed averaging the character at $D$ and $\lambda$ gives all characters
at $J$, and conjugation preserves the primitive families.
The squared sum has coefficients $\preccurlyeq1/B_2$ at scale $B_2^2$
by the divisor bound. Thus
$\mathcal M\|U_*\|_2^2\preccurlyeq1+B_1/X^2$
and $\mathcal M\|V_*\|_4^4\preccurlyeq1+B_2^2/X^2$.
We have
\[
 \mathcal A_2(m_0)
 \preccurlyeq D^{-1/8}(1+\sqrt{B_1}/X)(1+\sqrt{B_2/X})
 \ll D^{-1/8}+B/X.
\]
The first step follows by H\"older's inequality and the two moment bounds.
For the last step use $\sqrt{B_1}\ll B$, $B_2\le B$, $X\gg1$
and $\sqrt{B_1B_2}/X^{3/2}\ll B/X$.
\end{proof}

\subsection{The determinant for general coefficients}\label{sec:char_assembly}

\begin{definition}[Size conditions]\label{def:char_ranges}
In Definition~\ref{def:char_sums} require
$R^{1/2}M+R\sqrt M+R^{7/8}B_0\ll Q$ for $\kappa=2$.
For $\kappa=3$ require
$RM+R^{3/2}\sqrt M+R^{2/3}(B_0+MB_0^{2/3})\ll Q$.
\end{definition}

\begin{lemma}[Frequency bounds]\label{lem:char_freq}
With $\kappa$ factors, the first estimate of Lemma~\ref{lem:tr_freqbound} holds.
For $f>1$ one also has $F(\xi,t)\preccurlyeq f^{\kappa/2}(1+|t|)^\kappa$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:tr_freqsum}. For $\kappa=2$ append a third factor at
scale one given by a smooth function supported in $(1/2,3/2)$ and equal
to one at $1$. Thus Lemma~\ref{lem:tr_freqbound} gives the first estimate
for both values of $\kappa$.

For the second estimate allocate $g$ among the $\kappa$ original factors.
Given the part $g_i$ still to allocate, take its greatest common divisor
$e_i$ with the next argument $n_i$, starting at $g_1=g$.
Impose $(n_i/e_i,g_i/e_i)=1$ and continue with $g_{i+1}=g_i/e_i$,
requiring $g_{\kappa+1}=1$. This gives fixed unit restrictions on each
quotient and at most $\tau(g)^\kappa$ choices.
The product of the quotients is the argument of $\xi$.
Use the primitive character of conductor $f$ and impose the further
unit restrictions by M\"obius inversion.
Terms with a fixed multiplier not coprime to $f$ vanish.
The primitive character sum on any interval is $O(\sqrt f\log(2f))$.
Indeed its additive Fourier coefficients, with probability normalization,
have absolute values at most $f^{-1/2}$ by the primitive Gauss sum formula,
and the zero coefficient vanishes. Sum the geometric bounds
$O(f/\min(a,f-a))$ for $1\le a<f$.
After division by each fixed multiple the smooth weight times the
power twist has supremum and total variation
$\preccurlyeq1+|t|$ by Definition~\ref{def:tr_scale}.
Partial summation and multiplication over the $\kappa$ variables give
$F(\xi,t)\preccurlyeq f^{\kappa/2}(1+|t|)^\kappa$.
\end{proof}

\begin{definition}[General determinant]\label{def:char_det}
Use Definitions~\ref{def:tr_detdata}, \ref{def:tr_form} and~\ref{def:tr_reduced}
with the data of Definition~\ref{def:char_sums}, replacing $K_r$ by
$K_r^{(\kappa)}$ and $q^3$ by $q^\kappa$.
Put $D':=uv'-u'v$ on the reduced pairs.
\end{definition}

\begin{lemma}[Reduction to nonzero determinants]\label{lem:char_reduce}
Under Definition~\ref{def:char_ranges}, Lemmas~\ref{lem:tr_reduction} and~\ref{lem:tr_separate}
hold for Definition~\ref{def:char_det}.
\end{lemma}
\begin{proof}
The primitive-pair argument of Lemma~\ref{lem:tr_reduction} uses the
factorization and second moment in Lemma~\ref{lem:char_local}.
The extension to all $q$ uses only positivity of the class squares.
To estimate the diagonal, fix a pair with unit coordinates at $r$.
As $q$ ranges over the units modulo $r$, its inverse $\kappa$-th power
assumes each value at most $\kappa^{\omega(r)}$ times by the Chinese
remainder theorem. Thus the squared kernel on this pair sums to
$\preccurlyeq r$ in a complete period by Lemma~\ref{lem:char_local}.
Since $Q\gg R$ by Definition~\ref{def:char_ranges}, the diagonal costs
$\preccurlyeq Q^2Z_0$ after summation over pairs and insertion of $qW(q/Q)$.
For the other determinants the greatest common divisors and the
smooth weight are unchanged. The proof of Lemma~\ref{lem:tr_separate}
therefore gives $q=D'/j$, $J\ll Z'/Q$ and separation at cost $O(Q)$.
\end{proof}

\begin{definition}[Local variables]\label{def:char_localdata}
After reduction to $D'$ in Definition~\ref{def:char_det} put $z:=uv'/(u'v)$,
$y:=v'v^\kappa(u')^{\kappa-1}$ and $c_p:=a_r g/(l(r/p)^\kappa)\bmod p$
for $p\mid r$. Put $r_1:=(r,j)$, $D:=r/r_1$ and let $j_0$ be the
largest divisor of $|j|$ supported on primes dividing $r$.
\end{definition}

\begin{definition}[Local coefficients]\label{def:char_expansion}
At $p\mid r$ take $e:=v_p(j)$. Expand the local kernel product times
$\ind_{v_p(D')=e}$ in $\eta(z)\chi(y)$ for $\eta\bmod p^{e+1}$ and $\chi\bmod p$.
Use uniform probability on the units. For $e=0$ the coefficients are
$c_{\eta,\chi}(c_pj^\kappa)$ of Definition~\ref{def:char_coeff}.
\end{definition}

\begin{lemma}[A shared prime]\label{lem:char_shared}
For $e>0$ in Definition~\ref{def:char_expansion}, we have
\[
 \sum_\chi\max_\eta|b_{\eta,\chi}|\ll p^{-e},\qquad
 \sum_\chi|b_{1,\chi}|\ll p^{-e}.
\]
\end{lemma}
\begin{proof}
Expand $|K_p^{(\kappa)}(1/y)|^2=\sum_\chi a_\chi\chi(y)$
on the units. Parseval and Lemma~\ref{lem:char_local} give
$\sum_\chi|a_\chi|^2\ll1$, using the absolute local fourth moment
bound $O(p)$ in its proof.
On the support, $z=1+p^e w\bmod p^{e+1}$ with $w\ne0\bmod p$.
Put $C:=c_p(j/p^e)^\kappa$.
We have
\[
 b_{\eta,\chi}=
 \frac{a_\chi\bar\chi(C)}{\varphi(p^{e+1})}
 \sum_{w\ne0\bmod p}\chi^\kappa(w)\bar\eta(1+p^e w).
\]
Indeed $D'=u'v(z-1)$ and the two local kernel arguments both reduce
to $C/(y w^\kappa)$, by Definition~\ref{def:char_localdata}.
For $e=0$ these arguments instead equal $z/w_0,1/w_0$
with $w_0$ in Definition~\ref{def:char_coeff} and $C=c_pj^\kappa$,
which verifies the unshared convention.

The restriction of $\bar\eta$ gives an additive character in $w$.
For $\chi^\kappa\ne1$ the sum is zero or has modulus $\sqrt p$.
The remaining at most $\kappa$ values of $\chi$ cost at most $p$ each.
By Cauchy--Schwarz, $\sum_\chi|a_\chi|\ll\sqrt p$.
Thus $\sum_\chi\max_\eta|b_{\eta,\chi}|\ll p/\varphi(p^{e+1})\ll p^{-e}$,
which also bounds the sum at $\eta=1$.
\end{proof}

\begin{definition}[Characters away from the shared primes]\label{def:char_twists}
Enforce $j\mid D'$ outside $r$ by averaging $\psi(z)$ over all characters
modulo $|j|/j_0=ck$, where $k$ denotes the conductor of the term.
Use its primitive character $\psi\bmod k$ with the unit restriction at $c$.
Put $K:=J/(j_0c)$.
\end{definition}

\begin{definition}[Frequency and residual characters]\label{def:char_labels}
In Definitions~\ref{def:char_expansion} and~\ref{def:char_twists} the labels on
$u,u',v,v'$ at $r$ are
$\eta,\bar\eta\chi^{\kappa-1},\bar\eta\chi^\kappa,\eta\chi$, respectively.
Outside $r$ they are $\psi,\bar\psi,\bar\psi,\psi$.
Call the first two the frequency characters.
\end{definition}

\begin{lemma}[Two principal characters]\label{lem:char_both}
In Definition~\ref{def:char_det} under Definition~\ref{def:char_ranges}, the terms
principal on both frequencies cost $\preccurlyeq Q^2Z'$ per $r,e_0,g,l,J$.
\end{lemma}
\begin{proof}
Fix $u,u',v,v'$ coprime to $r$ and let $P_j$ be the sum of the coefficients
including residual characters and the restrictions to units at $j$.
By Definition~\ref{def:char_labels} the characters $\psi,\eta$ are principal
and $\chi^{\kappa-1}=1$. For $e>0$, Lemma~\ref{lem:char_shared} also forces
$\chi^\kappa=1$ through its sum over $w$, so $\chi=1$ there.

Let $A_p$ be the mean of $|K_p^{(\kappa)}|^2$ over units, at most
$p(p-2)/(p-1)^2\le1$ by Lemma~\ref{lem:char_local}.
For $\chi=1$ the local factor equals $A_p/p^e$ when $e>0$ by the shared
formula, and $-A_p/(p-1)$ otherwise. Indeed at $e=0$ change $y$ to $w_0$
for each $z\ne1$. The sum over all unit $z$ of $K_p^{(\kappa)}(z/w_0)$
is zero by Definition~\ref{def:char_kernel}, leaving the negative diagonal.

Fix the product $a$ of primes with $\chi\ne1$ and their characters.
Put $b:=r/a$, $\chi_a:=\prod_{p\mid a}\bar\chi_p^\kappa$ and
$R_b(j):=\sum_{d\mid(b,j)}d\mu(b/d)$. For this choice the contribution
to $|j|P_j$ is a constant of size $\preccurlyeq1/a$ times
\[
 \ind_{(j,uu'vv')=1}\chi_a(j)
 \frac{R_b(j)}{\varphi(b)}
 \prod_{\substack{p\mid j\\p\nmid r}}(1-1/p)^{-1}.
\]
This follows by multiplying the principal factors above, the factors
in Lemma~\ref{lem:char_unshared} on $a$ and $1/\varphi(ck)$ off $r$.
The character $\chi_a$ vanishes on nonunits at $a$, as required.

Expand the indicator by inversion and the last product as a sum of
$\mu^2(n)/\varphi(n)$ over $n\mid j$ coprime to $r$.
The total absolute weight is $\preccurlyeq1$ by the divisor bound and
$\sum_{n\ll J}1/\varphi(n)\preccurlyeq1$.
Each resulting divisibility condition has modulus coprime to $r$.
For $a>1$, the character $\chi_a$ is nonprincipal, so after expanding
$R_b$ each progression sum on an interval is $O(a)$ by periodicity.
For $a=1$ one has $b=r>1$ and the length terms cancel since
$\sum_{d\mid b}\mu(b/d)=0$, leaving errors $O(1)$.
As $\sum_{d\mid b}d/\varphi(b)\preccurlyeq1$, the partial sums of
$|j|P_j$ are $\preccurlyeq1$ even after summing the divisor-bounded choices.

The partial summation in Lemma~\ref{lem:tr_principalbound} therefore gives
$\preccurlyeq Q/J$ per quadruple. As $M'\ll Q$, fixing $u,v,v'$ leaves
$O(JQ/M')$ choices of $u'$ with $|D'|\ll JQ$.
The cost is $\preccurlyeq (Q/J)H'(M')^2(JQ/M')=Q^2Z'$.
\end{proof}

\begin{lemma}[One principal character]\label{lem:char_one}
Under the conditions of Lemma~\ref{lem:char_both}, the terms principal on
exactly one frequency cost $\preccurlyeq Q^2Z'$ per $r,e_0,g,l,J$.
\end{lemma}
\begin{proof}
Interchange the two pairs and negate $j$ if necessary so the principal
character occurs on $u$. Then $\psi$ and every $\eta$ in
Definition~\ref{def:char_labels} are principal. The conductor on $u'$ thus
lies between $2$ and $r$. At fixed $j$ the sum of absolute coefficients
on $r_1$ costs $\preccurlyeq1/j_0$ by Lemma~\ref{lem:char_shared}.
Outside $r$ the cost is $1/\varphi(|j|/j_0)$.
For each character $\chi_D$ on $D$ the remaining coefficient is
$\preccurlyeq1/D$ by Lemma~\ref{lem:char_unshared}.

Separate as in Lemma~\ref{lem:char_reduce}. At $|\xi|>x^\epsilon$ fix $v,v'$.
Both frequency sums are $\preccurlyeq\sqrt{H'}$ by Lemma~\ref{lem:char_freq},
including the unit restrictions from $(u,v)=(u',v')=1$.
After summing $1/|j|$, this costs $\preccurlyeq QH'(M')^2\ll Q^2Z'$.

Otherwise truncate $|\zeta|$ at $x^\epsilon$ with arbitrary power saving
as in Lemma~\ref{lem:tr_separate}. For each $v'$ use Lemma~\ref{lem:char_freq}
to bound the $u'$ sum by $\preccurlyeq R^{\kappa/2}x^{\kappa\epsilon}$.
On the first pair sum over $u$ trivially, keeping the result as a
coefficient of $v$. At fixed shared characters this leaves a sum
$\sum_{v\asymp M'}b_v\chi_D^\kappa(v)$ with $b_v\preccurlyeq H'$
independent of $\chi_D$. The power map on characters modulo $D$ has
fibers of size at most $\kappa^{\omega(D)}$.
Cauchy--Schwarz and orthogonality, counting pairs congruent modulo $D$,
bound the average absolute sum by
$\preccurlyeq H'\sqrt{M'(1+M'/D)}$.

For fixed $j_0$, summing $1/|j|$ over this block costs $O(1/j_0)$.
Thus, letting $\epsilon$ decrease to zero, the cost is
$\preccurlyeq QZ'R^{\kappa/2}(\sqrt{M'}+M'/\sqrt D)/j_0$.
Since $r_1\mid j_0$ and $r_1D=r$, Definition~\ref{def:char_ranges} bounds
this by $\preccurlyeq Q^2Z'$.
There are $\preccurlyeq1$ choices of $j_0$ by the divisor-product
argument in Lemma~\ref{lem:tr_gain}, proving the claim.
\end{proof}

\begin{definition}[Coprime pairs after separation]\label{def:char_separated}
For two nonprincipal frequency characters use Lemma~\ref{lem:char_reduce}.
Expand $(u,v)=(u',v')=1$ by M\"obius inversion with divisors $d,d'$,
respectively. Put $B_1:=M'/d$, $B_2:=M'/d'$ and
$B:=\sqrt{B_1B_2}$.
\end{definition}

\begin{lemma}[Trivial conductor away from $r$]\label{lem:char_trivial}
Under Definition~\ref{def:char_ranges}, the terms of Definition~\ref{def:char_separated}
with $k=1$ cost $\preccurlyeq Q^2Z'$ per $r,e_0,g,l,J$.
\end{lemma}
\begin{proof}
Fix $j$, the twists and $d,d'$ in Definition~\ref{def:char_separated}.
Only $(dd',gljr)=1$ contributes by the unit restrictions of
Lemma~\ref{lem:tr_separate}. After division by $d,d'$ the inserted
characters contribute phases of modulus one.
Use Lemma~\ref{lem:char_freq} for both frequency sums at cost
$\preccurlyeq H'/\sqrt{dd'}$, then drop their nonprincipality
restrictions in the absolute upper bound.

In Definition~\ref{def:char_expansion} the combined $\eta$ ranges over all
characters modulo $rj_0$ and $\chi$ over those modulo $r$.
The sum over $\chi$ of the maximum over $\eta$ of the absolute product
of local coefficients is $\preccurlyeq1/j_0$ by
Lemmas~\ref{lem:char_unshared} and~\ref{lem:char_shared}.
At fixed $\chi$, the residual sums carry $\bar\eta,\eta$ respectively.
Their mean squares over $\eta$ are
$\preccurlyeq B_i(1+B_i/(rj_0))$ for $i=1,2$, by counting congruent
pairs as in Lemma~\ref{lem:char_one}. All unit restrictions remain in
the coefficients, whose absolute values are $\preccurlyeq1$.
Thus Cauchy--Schwarz bounds the sum of the absolute products by
$\preccurlyeq rj_0 B(1+M'/r)$.

The conductor-one term in Definition~\ref{def:char_twists} has weight
$1/\varphi(c)$, where $c=|j|/j_0$.
Multiplication, including the separation cost, gives
$\preccurlyeq QZ'(r+M')/(dd'c)$.
Summing $1/(dd'c)$ costs only logarithms, since $j$ is fixed up to
sign by $j_0,c$. As in Lemma~\ref{lem:char_one} the number of choices
of $j_0$ is $\preccurlyeq1$. Now $r+M'\ll Q$ by
Definition~\ref{def:char_ranges}, proving the bound.
\end{proof}

\begin{lemma}[Reduction to the character matrices]\label{lem:char_apply}
For $k>1$ in Definition~\ref{def:char_separated}, the cost per $r,e_0,g,l,J,j_0,c$
is $\preccurlyeq QZ'r_1DK/c$ times the supremum of $\mathcal A_2(j_0)$ or $\mathcal A_3$ with $B_i\le M$,
respectively.
\end{lemma}
\begin{proof}
Take absolute values separately for each $j$ after separation and use
the integrable majorant uniform in $j$ in Lemma~\ref{lem:tr_separate}.
Fix the two real frequencies and $d,d'$ in Definition~\ref{def:char_separated}.
At $p\mid r_1$ fix $\chi$ and the restriction of $\eta$ to
$1+p^e\mathbb F_p$ in the proof of Lemma~\ref{lem:char_shared}.
All extensions of that restriction differ by a character modulo $p^e$,
with the same coefficient. Indeed those characters are precisely the
ones trivial on the kernel of reduction modulo $p^e$.
Combine the extensions into an average over $\lambda\bmod j_0$.
The sum of the absolute weights of the fixed choices, including
the numbers of extensions, is $\preccurlyeq r_1$ by
Lemma~\ref{lem:char_shared}, multiplying by $\varphi(p^{e+1})$ at each prime.
This also bounds the sum of their suprema over $k,\psi$, since the
only dependence in that formula is a unit phase.

At $D$ put $\xi:=\bar\eta$, $\omega:=\bar\chi$ and
$\beta:=\xi\bar\omega^{\kappa-1}$.
The frequency labels in Definition~\ref{def:char_labels} are $\bar\xi,\beta$
and the residual labels are $\xi\bar\omega^\kappa,\bar\xi\bar\omega$.
Dividing the pairs by $d,d'$ preserves $z$ and extracts $(dd')^\kappa$
from $y$ in Definition~\ref{def:char_localdata}.
Hence the coefficient at $D$ is
$D C_D(\xi,\omega)\omega(z_*)/\varphi(D)^2$, where
$z_*\equiv c_p(j/(dd'))^\kappa\bmod p$ at each $p\mid D$,
by Definition~\ref{def:char_matrixcoeff}. Here $(dd',gljr)=1$ as before.

The residual sums on the two sides give $U,V$ of
Definition~\ref{def:char_weights} after normalization by $\sqrt{B_1},\sqrt{B_2}$
and replacement of $\psi$ by $\psi\lambda$.
Their coefficients use $\alpha_{e_0ldm}$ and
$\overline{\alpha_{e_0ld'm}}$, respectively, with the fixed twists,
characters from chosen extensions at $r_1$, and masks at $g,r,c$.
These coefficients are $\preccurlyeq1$ and independent of $k,\psi,\lambda$.
The unit conditions at $k$ are imposed by $\psi$ itself, even when
$(k,c)>1$. The two frequency vectors normalized at lengths
$H'/d,H'/d'$ have entries $\preccurlyeq1$ by Lemma~\ref{lem:char_freq},
since $k>1$ and $(k,r)=1$.
They depend separately on $\xi,\beta$.
Discard empty scales, for which the corresponding sum vanishes.
For the others $B_1,B_2\gg1$ by support. A fixed number of dyadic pieces
suffices for each sum, with absolute constants in its normalization.
In taking suprema use the common coefficient bound $\sup_m|\alpha_m|$.
The sum over $\xi,\omega$ is therefore bounded by $D$ times the
operator norm in Definition~\ref{def:char_matrix}, times the restored
scales $Z'/(dd')$. Indeed the two factors $1/\varphi(D)$ give the
two probability measures, and each vector has norm $\preccurlyeq1$.

Changing $z_*$ by a $(\kappa-1)$-st power $w^{\kappa-1}$
multiplies entry $(\xi,\beta)$ by $\xi(w)\bar\beta(w)$ and preserves
the norm. Thus at most $2^{\omega(D)}$ fixed representatives suffice,
even for $z_*$ varying with $k$. After taking norms drop $(dd',k)=1$.
For $\kappa=2$ take $\mathcal A_2(j_0)$ of Definition~\ref{def:char_auxiliary},
since $(k,j_0)=1$. For $\kappa=3$ fix $\lambda$ in the coefficients
and use $\mathcal A_3$ of Definition~\ref{def:char_average}, which dominates
the average of operator norms. In either case enlarge only nonnegative sums.
The factor $1/\varphi(ck)$ costs $\preccurlyeq1/(cK)$, and removing the
normalization of the matrix average costs $K^2$. Summing over $d,d'$
and restoring the separation factor $O(Q)$ gives the stated bound.
\end{proof}

\begin{lemma}[Nontrivial conductors]\label{lem:char_nontrivial}
Under Definition~\ref{def:char_ranges}, the terms of Definition~\ref{def:char_separated}
with $k>1$ cost $\preccurlyeq Q^2Z'$ per $r,e_0,g,l,J$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:char_apply} take $B\le M$, $K=J/(j_0c)$
and $r_1D=r\asymp R$.
For fixed $j_0,c$ let $E_\kappa$ be the cost divided by $QZ'$.
For $\kappa=2$ we have
\[
 E_2\preccurlyeq \frac{r_1D^{7/8}J}{j_0c^2}
 +\frac{r_1\sqrt D M}{c\sqrt{j_0}}
 \ll\frac{R^{7/8}J}{c^2}+\frac{\sqrt R M}c .
\]
The first step follows by substituting Lemma~\ref{lem:char_pair_average}.
The last step follows from $r_1\mid j_0$.

For $\kappa=3$ we have
\[
 E_3\preccurlyeq r_1D^{2/3}
 (\frac J{j_0c^2}+\frac{M J^{2/3}}{j_0^{2/3}c^{5/3}})
 \ll R^{2/3}(\frac J{c^2}+\frac{M J^{2/3}}{c^{5/3}}).
\]
The first step follows by substituting Lemma~\ref{lem:char_six}.
The last step again uses $r_1\mid j_0$.

Sum over $c$ at logarithmic cost and over $j_0$ as in Lemma~\ref{lem:char_one}.
Since $J\ll Z'/Q\le B_0$ by Lemma~\ref{lem:char_reduce},
Definition~\ref{def:char_ranges} bounds both sums by $\preccurlyeq Q$.
Restoring $QZ'$ gives the claim.
\end{proof}

\begin{lemma}[Weighted estimate]\label{lem:char_weighted}
In Definitions~\ref{def:char_sums} and~\ref{def:char_ranges} one has
$|S_\kappa|^2\preccurlyeq (RQ)RQ^2Z$.
\end{lemma}
\begin{proof}
Fix $r,e_0$ as in Definition~\ref{def:char_det}.
Apply Lemma~\ref{lem:char_reduce} for the diagonal.
Lemmas~\ref{lem:char_both}, \ref{lem:char_one}, \ref{lem:char_trivial}
and~\ref{lem:char_nontrivial} exhaust the other terms.
Since $Z'=Z/(e_0^2gl)$, the sums over $g,l$ and dyadic ranges cost
only logarithms. The squared norm over $r,q$ for each $e_0$ is
thus $\preccurlyeq RQ^2 Z/e_0^2$.
The triangle inequality over $e_0$ gives
$\sum_{r,q}|T_{r,q}|^2\preccurlyeq RQ^2Z$ after squaring.
As $\sum_{r,q}|b_{rq}|^2\preccurlyeq RQ$ by Definition~\ref{def:char_scales},
Cauchy--Schwarz proves $|S_\kappa|^2\preccurlyeq(RQ)RQ^2Z$.
\end{proof}

\subsection{Cancellation in localized products}\label{sec:factor_sw}

\begin{definition}[Restricted factors]\label{def:pr_sw_data}
Fix $\delta,C>0$ and let $x^\delta\le M\le x^C$.
On an interval in $[M,2M]$ let $b$ be $1$, the prime indicator or
$\mu$ restricted to integers with every prime divisor in a union of at most $C$ intervals.
Set $b$ to zero elsewhere.
\end{definition}

\begin{lemma}[Cancellation on one interval]\label{lem:pr_sw_one}
Each $b$ of Definition~\ref{def:pr_sw_data} has property S of Definition~\ref{def:dist_external},
uniformly in the intervals.
\end{lemma}
\begin{proof}
Fix $A>0$, integers $q,v\ge1$ and a unit $a\bmod q$. Put $L:=\log x$.
By Definition~\ref{def:ext_prime_error} it suffices to bound the discrepancy of
$b(n)\ind_{(n,v)=1}$ modulo $q$ at $a$ by $O_A(\tau(qv)^K M L^{-A})$
for some fixed $K\ge1$ independent of $A$.
For the constant factor expand $\ind_{(n,v)=1}=\sum_{d\mid(n,v)}\mu(d)$.
A divisor sharing a prime with $q$ contributes zero. For each remaining $d$ the
counts of multiples of $d$ in any two unit classes differ by at most one.
This gives discrepancy at most $\tau(v)$. For primes apply
Lemma~\ref{lem:ext_sw_primes} at $T=M$, since $\log M\ge\delta L$.

For the restricted M\"obius factor put $Y:=\exp(\sqrt L)$ and
$\lambda:=1/\log Y$. Let $E$ count squarefree integers in $[M,2M]$
with all prime divisors below $Y$.
For $z\ge3$ the Euler product gives
$\sum_{p\le z}1/p\le e\log\zeta(1+1/\log z)$,
and the integral test bounds the zeta value by $1+\log z$.
Weighting each such $n$ by $(2M/n)^{1-\lambda}$ thus gives
$E\le(2M)^{1-\lambda}\prod_{p<Y}(1+p^{-1+\lambda})$.
Since $p^\lambda\le e$ for $p<Y$ and $M^{-\lambda}\le e^{-\delta\sqrt L}$,
these integers contribute at most $2E\ll M e^{-\delta\sqrt L} L^{O(1)}$
to the absolute discrepancy.

Every remaining nonzero term has a unique decomposition $n=dp$ with $p\ge Y$
prime and strictly larger than all prime divisors of $d$.
Fix $d\le 2M/Y$ squarefree, with allowed prime divisors and $(d,qv)=1$.
Then $\mu(dp)=-\mu(d)$, and the restrictions on $p$ give at most $C$
intervals in $[M/d,2M/d]$. The class becomes $a d^{-1}\bmod q$,
and multiplication by $d$ permutes the classes in the unit mean.
Use Lemma~\ref{lem:ext_sw_primes} with $T=M/d$ and saving exponent $2A+4$,
retaining $(p,v)=1$. Since $\log T\ge\sqrt L-\log 2$, the contribution
for this $d$ is $O_A(\tau(qv)^K(M/d)L^{-A-2})$ with $K$ as in that lemma.
Summing $1/d$ costs $O(L)$, so the total discrepancy is
$O_A(\tau(qv)^K M L^{-A})$, as required.
\end{proof}

\begin{definition}[Localized convolution]\label{def:pr_sw_group}
Take a fixed number of factors supported on dyadic intervals with product scale
$N\le x^{O(1)}$, each bounded by $(\tau(n)\log x)^C$ up to a constant.
One factor is $b w$ with $b$ from Definition~\ref{def:pr_sw_data}
and $\|w\|_\infty+\operatorname{Var}(w)\le(\log x)^C$.
\end{definition}

\begin{lemma}[Property S for products]\label{lem:pr_sw_factors}
The Dirichlet convolution in Definition~\ref{def:pr_sw_group} has property S
of Definition~\ref{def:dist_external}.
\end{lemma}
\begin{proof}
Put $L:=\log x$ and let $\alpha$ be the convolution of the other factors,
using the identity for an empty product. Since each input to a factorization
of $n$ divides $n$ and there are at most $\tau(n)$ choices per input,
both $\alpha$ and the full convolution satisfy fixed divisor and logarithm bounds.
In particular $\sum_d|\alpha(d)|\ll (N/M)L^H$ for some fixed $H$.
Indeed for $U\ge3$ and fixed $j>0$, the sum of $\tau(d)^j/d$ through $U$
is bounded by the product of $1+O_j(1/p)$ over $p\le U$, by summing
$(k+1)^j/p^k$ at each prime. This product is bounded by a fixed power
of $1+\log U$ since $\sum_{p\le U}1/p\le e\log\zeta(1+1/\log U)$
by the Euler product.

Fix $q,v\ge1$, a unit $a\bmod q$ and $A>0$. By partial summation,
Lemma~\ref{lem:pr_sw_one} with exponent $A+H+C$ bounds the discrepancy of
$b(n)w(n)\ind_{(n,v)=1}$ in every unit class by
$O_A(\tau(qv)^K M L^{-A-H})$ for a fixed $K$.
In the convolution only $d$ coprime to $qv$ contribute,
and each such $d$ replaces $a$ by $ad^{-1}$ and preserves the unit mean.
Thus the absolute discrepancy is at most a constant times
$\tau(qv)^K M L^{-A-H}\sum_d|\alpha(d)|$, giving
$O_A(\tau(qv)^K N L^{-A})$ as required.
\end{proof}

\subsection{Moduli for the enlarged inner support}\label{sec:dist_packing}

\begin{definition}[Inner roots]\label{def:dist_support}
Use the inner condition of Definition~\ref{def:ext_prime_signs}, with total length below $3189d$.
Replace its threshold $0.1798$ by $0.1975$ only at and above $0.007$.
Keep the second support of Definition~\ref{def:ext_prime_signs}. In the outer support
of Definition~\ref{def:ext_prime_mixed} for $y\ge0.007$ raise $0.2$ to
$\min(0.202875,0.15+u/2)$ if the largest retained prime length $u$ is at least $0.1005$.
Call these outer roots ordinary. For $u>0.10575$ allow $b(u)$ instead
at $y\ge0.007$ as in Definition~\ref{def:cross_floor}.
At $y\ge0.007$ allow $b_+$ of Definition~\ref{def:cross_steps}
when defined for the retained lengths.
Also allow $b_\diamond$ when defined at $y\ge0.007$.
Call a retained root shifted if it needs this last increase.
\end{definition}

\begin{definition}[Exceptional roots]\label{def:cross_exception}
An outer root is exceptional when its retained total exceeds $0.23698$
and it fails the ordinary outer conditions but satisfies the enlarged ones. An inner root is exceptional
when its total exceeds $0.2133$ and it has two prime lengths $t\ge w$
with either $w>0.082$ or all four inequalities
\[
 t>0.13372,\quad w>0.04741,\quad t+w>0.18544,\quad t+3w>0.28888.
\]
A mixed pair has one inner and one outer root
with at most one exceptional root. Use the outer conditions above $0.23698$
and the inner conditions above $0.2133$.
\end{definition}

\begin{definition}[Restricted pairs]\label{def:extra_balance}
Enlarge the two exceptional sets of Definition~\ref{def:cross_exception},
keeping the same total length conditions. Add inner roots with $w>0.08175$.
Add ordinary outer roots with two lengths $u\ge v$ satisfying either
$0.09975\le v\le u\le0.10025$ or
$v\ge0.070625$, $u\ge0.13175$, $u+v\le0.202875$.
A restricted pair is a mixed pair with at most one root in these enlarged sets.
\end{definition}

\begin{definition}[Levels]\label{def:dist_levels}
In Definition~\ref{def:dist_external} take $(T,a')=(0.52498,0.4)$ for two inner roots.
For mixed pairs take $(T_0,a_0):=(0.525858,0.40352)$ or $(T_j,a_j)$ with
$T_j:=\eta\lceil(6379+j)d/\eta\rceil$, $a_j:=4T_j-1.7+110\eta$, $1\le j\le69$.
In each case require length sum at most $T$.
\end{definition}

\begin{definition}[Later levels]\label{def:dist_later}
For $171\le c\le186$ put $a_c^*:=c/400$, $T_c^*:=(a_c^*+1.7)/4-30\eta$.
Put $(T_c^+,a_c^+):=(T_c^*,a_c^*)$ except at $c=172$, where
$T_{172}^+:=6459d+20\eta$ and $a_{172}^+:=4T_{172}^+-1.7+66\eta$.
Use either $(T,a')=(T_c^*,a_c^*)$ or $(T,a')=(T_c^+,a_c^+)$
for mixed pairs of length sum at most $T$. In Definition~\ref{def:ext_prime_indices}
retain $s_c=\lfloor T_c^*/d\rfloor$, so $s_cd\le T_c^+\le T_c^*$.
\end{definition}

\begin{definition}[Enlargements]\label{def:dist_lift}
Above length sum $0.4999$ enlarge the modulus $q_0$ of Definition~\ref{def:ext_prime_moduli}
to squarefree $B=q_0e\in[x^{T+5\eta}/2,x^{T+5\eta}]$ with $0.6\eta\le t(p)\le1.5\eta$ for $p\mid e$.
Put $\theta:=t(B)$ and $L(y):=\sum_{p\mid B,\,t(p)\ge y}t(p)$.
\end{definition}

\begin{lemma}[Enlargement]\label{lem:dist_lift}
Lemma~\ref{lem:dist_transfer} holds for the enlargements of
Definition~\ref{def:dist_lift} at all levels of Definitions~\ref{def:dist_levels} and~\ref{def:dist_later}, including all $T\in[T_0,0.5443]$ for mixed pairs with total length at most $T$.
\end{lemma}
\begin{proof}
Put $Z:=x^{T+5\eta}/q_0$ and $h:=\lceil t(Z)/(1.5\eta)\rceil$.
Since $q_0\le W_0x^T$, we have $Z\ge x^{4\eta}$ eventually and $h$ is bounded.
Choose $h$ distinct primes coprime to $q_0$ in $[(1-1/(2h))Z^{1/h},Z^{1/h}]$.
Their lengths lie in the required interval since $t(Z)/h>0.6\eta$ with fixed slack.
The prime number theorem gives $\gg Z/(\log x)^h$ products, each between $Z/2$ and $Z$.
Summing the lifted unit classes adds $(m,e)=1$. The omitted multiples cost
$(x/q_0)x^{-0.6\eta+o(1)}$ for divisor-bounded coefficients, by the Chinese remainder theorem.
There are at most $Z$ lifts, absorbed by averaging over the products up to logarithmic powers.
Each $B$ has at most $\tau(B)$ original divisors. As in Lemma~\ref{lem:dist_transfer},
average one additional unit per prime for the lifts and use the same divisor moments
for the bounded original lists. These bounds give the required transfer.
\end{proof}

\begin{lemma}[Two tail bounds]\label{lem:dist_tails}
In Definition~\ref{def:dist_lift}, for $2\eta<y<0.049$ we have
$L(y)+3y\le T$ or $L(y)+2y\le0.511$.
In the second alternative one may use $0.498375$ without an exceptional
outer root. With one, use $0.499875$ if $y<0.043375$, or if $y<0.045$
and neither $b_+$ nor $b_\diamond$ is used, or if $y<0.04675$ and $u>0.145$,
or if $y<0.04825$ and $u>0.14675$.
\end{lemma}
\begin{proof}
Both parent tests are active since $0.2133+Y=0.4999$ and $3189d+0.23698<0.4999$.
The primes of $W_0e$ are shorter than $y$ and a common prime counts only once.
Call a tail exceeding its threshold in Definition~\ref{def:dist_support} an excess.
Use the ordinary threshold for ordinary roots, and the original low tests below $0.007$.
Below $0.007$ two excesses give $L(y)+3y\le\max(T,0.26292+0.239258)$ for two inner roots.
For a mixed pair the bound is $\max(T,0.239258+0.2866,0.26292+0.262938)$.
These follow by adding the two low bounds, using $3189d<0.26292$.
At or above $0.007$ two excesses give $2(0.25292)$ or $0.25292+0.272938$,
respectively. All four bounds are at most $T$.

Without an excess, $L(y)+2y\le0.1975+0.2155+2y$,
with $0.2155$ reduced to $0.212$ when neither $b_+$ nor $b_\diamond$ is used,
and to $0.202875$ without an exceptional outer root.
For exceptional roots with $u>0.145$ reduce it to $0.20875$,
and above $0.14675$ to $0.205875$.
Indeed $0.145+2(0.0405)>0.2155>0.272938-1.5(0.0405)$
rules out the three-prime cutoff there, and $u>0.145$ precludes $b_\diamond$.
With one excess below $0.007$ use $\max(0.26292+0.2,0.1798+0.2866)+0.0035$.
For one above or at $0.007$ use $\max(0.25292+0.2155,0.1975+0.272938)+0.0245$.
These bounds follow by adding $y/2$ to the bound for the excess and the other threshold.
Both are below $0.498375$.
\end{proof}

\begin{definition}[Capacities]\label{def:dist_cap}
For two inner roots take $T=0.52498$, $u_0:=0.299985$ and $0.4-\eta\le\gamma\le1/2$.
For mixed pairs take $T_0\le T\le0.5443$, $u_0:=0.3021$ and
$4T-1.6977\le\gamma\le1/2$. Use Definition~\ref{def:dist_lift}.
Put $(d_1,d_2,d_3,d_4):=(u_0,\gamma-10\eta-u_0,1/2-\gamma+\eta,\theta-1/2+9\eta)$.
\end{definition}

\begin{lemma}[Large outer primes]\label{lem:outer_two}
At most one length exceeds $0.1$ per tested parent ($0.103375$ if shifted).
In an exceptional outer root the lengths at least $0.0295$ exceed $0.040625$
and their sum lies in $(0.2,0.2155]$. For three to five lengths the sum
excluding the smallest is at most $0.1715$. Take $y_0:=0.043375$ here
and for shifted pairs with $0.2<u+v\le b_\diamond$. Other exceptional pairs
have $u>0.10575$, $0.054625<v\le0.097125$, $0.202875<u+v\le b(u)$.
Use $y_0:=0.045,0.04675,0.04825$ respectively in Definition~\ref{def:cross_floor}.
\end{lemma}
\begin{proof}
For a shifted root failure of the previous cuts occurs above $0.03$
since $0.272938-1.5(0.03)>0.2155$ and $0.346058-3(0.03)>0.2155$.
It requires both primes, the only lengths at least $0.03$.
Their total exceeds $0.2$ and is at most $b_\diamond$, so $v>0.056625$.
The tail is constant up to $v$ and the cutoffs are nonincreasing,
hence the failure also occurs above $0.040625$.
On the other exceptional roots the ordinary test fails at some $y>0.040625$.
Indeed for floors at most $0.212$ this follows from
$0.272938-1.5(0.040625)>0.212$ and $0.346058-3(0.040625)>0.212$.
For higher floors any violation occurs above $0.03$,
and the tail is constant on $[0.03,0.041)$ by Definition~\ref{def:cross_steps}.
The violating tail is in $(0.2,0.2155]$.
It contains at least two and at most five lengths since
$0.14825<0.2$ and $6(0.040625)>0.2155$.
No further length reaches $0.0295$ since
$0.2+0.0295>0.272938-1.5(0.0295)>0.2155$.
Removing the smallest of at least three leaves at most
$0.212-0.040625$ or $0.1715+y'_j-y'_j$, respectively.
With at least three lengths, two exceeding $0.1$ would give total above $0.240625$.
If there are two on an unshifted root, only the long prime cutoff can give the failure,
so $u>0.10575$ and $0.202875<u+v\le b(u)$.
Thus $v>0.202875-0.14825$ and $v\le0.15-u/2<0.097125$.
Two inner lengths above $0.1$ would contradict the bound $0.1975$
at $0.049$. For an ordinary outer root, if the tail there exceeds $0.2$
its part after the largest length is at most $0.15-u/2<0.1$.
\end{proof}

\begin{lemma}[Ordinary outer lengths]\label{lem:ordinary_outer}
With the rounded tests active, an ordinary outer tail at $0.049$ is at most $0.202875$.
Write $C$ for its tail at $0.0499$ and take $y_0:=0.04975$ if $C>0.202625$,
$y_0:=0.0499$ if $0.2<C\le0.202625$, and $y_0:=0.05$ otherwise.
If $C>0.2$ there are exactly two outer lengths $u>v$ at least $y_0$,
with $u\ge0.1005$ and $0.05175<v\le0.09975$.
\end{lemma}
\begin{proof}
At $0.049$ both $0.272938-1.5(0.049)$ and $0.346058-3(0.049)$ are below $0.2$.
An outer tail there above $0.2$ requires $u\ge0.1005$ by
Definition~\ref{def:dist_support}. The remaining lengths in that tail total
at most $0.15-u/2\le0.09975$. For the inner tail use $0.1975$.

Since $u+2(0.0499)>0.15+u/2$ for $u\ge0.1005$, a tail above $0.2$
at $0.0499$ contains just two lengths, the smaller exceeding
$0.2-0.14825=0.05175$. A tail above $0.202625$ at $0.04975$
requires $u>0.10525$, so again $u+2(0.04975)>0.15+u/2$.
Both lengths then exceed $0.0499$. In particular such a tail implies
$C>0.202625$.
\end{proof}

\begin{lemma}[Insertion below the initial cutoff]\label{lem:pr_tag_insert}
Use the lifts of Lemma~\ref{lem:dist_lift}, allowing any $T\in[T_0,0.5443]$
for mixed pairs and any added primes shorter than $x^{2\eta}$.
For two inner parents put $y_0:=0.05$. For mixed pairs take $y_0$
from Lemmas~\ref{lem:outer_two} and~\ref{lem:ordinary_outer}. If $2\eta<y<y_0$, then
$L(y)+3y\le T$ or $L(y)+2y\le0.499925$.
\end{lemma}
\begin{proof}
Below $0.049$ use Lemma~\ref{lem:dist_tails}, whose mixed proof uses only
$T\ge T_0$ and added lengths below $2\eta$.
Above or at $0.049$ two inner parents give $L(y)+2y\le0.495$.
For mixed pairs the inner tail is at most $0.1975$.
Below $0.04975$ add $0.202875+0.0995$.
On $[0.04975,0.0499)$ we have $C\le0.202625$ since $y<y_0$,
so add at most $0.202625+0.0998$ by Lemma~\ref{lem:ordinary_outer}.
On $[0.0499,0.05)$ we have $C\le0.2$, so add at most $0.2+0.1$.
\end{proof}

\begin{lemma}[Placement of the exceptional pair]\label{lem:cross_pack}
For mixed pairs above length sum $0.4999$ with an exceptional
outer root having two lengths in Lemma~\ref{lem:outer_two},
assign the distinct primes
of length at least $y_0$ to their parents, with priority to the outer one.
They fit in three capacities with $d_1\ge0.2975$, $d_2\ge0.10344$,
$d_3\ge0$ and $d_2+d_3>0.1975$.
\end{lemma}
\begin{proof}
First place the full union of the two sets of primes at or above $y_0$.
Removing primes absent from the modulus can only free space.
Take $u,v$ from Lemma~\ref{lem:outer_two}. If at most three primes occur,
put $v$ in part two and the others in part one since $2(0.14825)<0.2975$.
Otherwise the inner parent supplies at least two lengths, the smallest
$w$ satisfying $y_0\le w\le0.082$ by Definition~\ref{def:cross_exception}.
Their sum is at most $0.1975$ since $0.25292-1.5(0.043375)<0.1975$.
If $v$ or $w$ fits in part three, put the other in part two.
The remaining total is at most $u+0.1975-y_0\le0.2975$
by the three original choices of $y_0$, or by
$0.143375+0.1975-0.043375=0.2975$ for a shifted pair.
If neither fits, put all inner lengths except $w$ in part two,
since they total at most $0.1975-w<0.1975-d_3<d_2$.
The rest fit in part one since $0.2155+0.082=0.2975$.
\end{proof}

\begin{lemma}[Two inner lengths against several outer lengths]\label{lem:two_inner_pack}
Use $d_1\ge0.2975$, $d_2\ge0.10344$, $d_3\ge0$ and $d_2+d_3\ge0.197891$.
Take three or four outer lengths at least $0.043375$ with total
$0.2<S\le0.2155$ and two inner lengths $w\le t\le0.14825$
with $w\le d_3$. Unless all four inequalities of
Definition~\ref{def:cross_exception} hold, the lengths fit in the three parts.
\end{lemma}
\begin{proof}
Let $x\le y$ be the two smallest outer lengths.
If any outer length in $[t-0.082,d_2]$ occurs, put it in part two
and $w$ in part three. The rest total at most $S+0.082\le0.2975$.
Otherwise at most one outer length exceeds $d_2$ since
$2(0.10344)+0.043375>0.2155$. Hence $x\le y<t-0.082\le0.06625$.

If $x+y\le d_2$, put them in part two and $w$ in part three.
The rest total at most $0.14825+0.2155-2(0.043375)<0.2975$.
Otherwise $t>0.082+0.10344/2=0.13372$ and $y\le d_3$.
Indeed $x\le0.05603$ by the bound below, so $x+2y<0.197891$,
while $x+y>d_2$.
If $x+w\le d_2$, put this pair in part two and $y$ in part three,
leaving the same remainder.

To check the bound on $x$, with four outer lengths use $x\le0.2155/4$.
With three the largest exceeds $d_2$ since $3(0.06625)<0.2$.
Thus $x\le0.05603=(0.2155-0.10344)/2$ in either case.
It remains that $x+w>d_2$, giving $w>0.04741$.
Put $x$ in part two and $y$ in part three. The remaining sum satisfies
\[
 t+w+S-x-y<\min(t+w+0.11206,t+3w+0.00862)\le0.2975,
\]
where the first step uses $x+y>0.10344$ and $x+y\ge2x>2(0.10344-w)$
for the respective bounds, and the second uses the failure of at least
one of the last two inequalities. This proves the placement.
\end{proof}

\begin{lemma}[Placement of three to five outer primes]\label{lem:many_pack}
For a mixed pair above length sum $0.4999$ with three to five
exceptional outer lengths as in Lemma~\ref{lem:outer_two},
the primes of length at least $0.043375$ fit in three capacities
$d_1\ge0.2975$, $d_2\ge0.10344$, $d_3\ge0$ with $d_2+d_3\ge0.197891$.
\end{lemma}
\begin{proof}
Use the full union, assigning common primes to the outer root.

The inner lengths total at most $0.1975$ since
$0.25292-1.5(0.043375)<0.1975$, and number at most four.
Always put in part one all lengths left after the specified placements.

If any outer length of Lemma~\ref{lem:outer_two} falls below $0.043375$,
the remaining outer lengths total at most $0.1715$.
For at most three lengths in all put up to two largest in part one
and any third in part two since each parent has at most one above $0.1$.
Otherwise if some length fits in part three, put it there and one
of the others of length at most $0.1$ in part two. The rest total
at most $0.1715+0.1975-2(0.043375)<0.2975$.
If none fits in part three, some parent supplies at least two lengths.
Put all but its smallest in part two since their sum is below $0.1975-d_3<d_2$.
That smallest length is at most $0.1975/2$ and the other parent
supplies at most $0.1975$, so these fit in part one.

Now suppose all outer lengths remain. There are at most four since
$5(0.043375)>0.2155$. Let $v$ be their smallest, so $0.043375\le v\le0.2155/3$.

With at most one inner length, if an outer length lies in
$[0.06625,d_2]$, put it in part two, leaving at most
$0.14825+0.2155-0.06625=0.2975$.
Otherwise the two smallest outer lengths are below $0.06625$.
Indeed at most one exceeds $d_2$ since $2(0.10344)+0.043375>0.2155$.
Put these two in part two if they fit, and otherwise split them
between parts two and three. In the latter case the smaller is at most $0.05603$
by the same argument as in Lemma~\ref{lem:two_inner_pack}, and $d_3>0.197891-2(0.06625)>0.05603$.
The rest total at most $0.14825+0.2155-2(0.043375)<0.2975$.

With at least two inner lengths, let $w$ be their smallest and $t$ their largest.
Then $w\le0.082$ by Definition~\ref{def:cross_exception}.
If $w>d_3$ put all other inner lengths in part two, since
$0.1975-w<d_2$, leaving at most $0.2155+0.082=0.2975$.
Otherwise proceed as follows.

With two inner lengths apply Lemma~\ref{lem:two_inner_pack}.
With three, if $t\le d_2$ put $t$ in part two and $w$ in part three,
leaving the intermediate inner length at most $(0.1975-0.043375)/2$ in
addition to the outer lengths. If $t>d_2$, put both smaller inner
lengths in part two since $0.1975-0.10344<d_2$.
Put $v$ in part three since $t\le0.1975-2(0.043375)=0.11075$
and $d_3>0.197891-0.11075$. The remainder is at most
$0.11075+0.2155-0.043375<0.2975$.

With four inner lengths put $w$ in part three and the two intermediate
ones in part two since their sum is at most $2(0.1975-0.043375)/3<0.10344$.
The remainder is at most $0.2155+0.1975-3(0.043375)<0.2975$.
\end{proof}

\begin{lemma}[Four divisors]\label{lem:dist_four}
In Definition~\ref{def:dist_cap} there is a factorization $B=B_1B_2B_3B_4$
with $0\le d_i-t(B_i)\le2\eta$ for $i\le3$ and $0\le t(B_4)-d_4\le6\eta$.
\end{lemma}
\begin{proof}
The capacities sum to $\theta$. We have $d_2\ge0.100004$ and
$d_2+d_3\ge0.197891$. Assign primes of length at least $y_0$ from
Lemma~\ref{lem:pr_tag_insert} to supplying parents, giving priority to the outer one.
For an exceptional outer root use Lemma~\ref{lem:cross_pack}
or~\ref{lem:many_pack}, since on mixed pairs
$d_2\ge4T_0-1.6977-10\eta-0.3021>0.10344$.
For all other pairs make the following initial placement.
If there are at most three, two fit in part one since $2(0.14825)<d_1$,
and a third, chosen smallest, fits in part two by Lemma~\ref{lem:outer_two}.

Otherwise the total is at most $0.400375$ for mixed pairs and $0.395$
for two inner parents. If the smallest fits in part three, put the next
smallest in part two and the others in part one. The latter total at most
$0.400375-2(0.04975)$ or $0.395-2(0.05)$, respectively.

Suppose every length exceeds $d_3$. If an inner parent supplies exactly two,
put its larger length in part two since it is below $0.1975-d_3<d_2$.
This leaves at most $0.09875+0.202875$ or $0.09875+0.1975$, respectively.
If an inner parent supplies at least three then $d_3<0.1975/3$, so put its two
smallest in part two since their sum is at most $2(0.1975)/3<d_2$.
The remainder fits as before. If every inner parent supplies at most one
then the pair is mixed and the outer assignment contains at least three
lengths. It totals at most $0.2$ by Lemma~\ref{lem:ordinary_outer}, so put its
smallest in part two and the rest of both assignments in part one since
$0.14825+0.2-0.05<0.3021$.

Insert remaining primes longer than $2\eta$ in decreasing order wherever they fit.
At a first failure of length $y$ the used length is at most $L(y)-y$ and
all four residual capacities are below $y$. Bounding the fourth also by $d_4$ gives
$\theta<L(y)+3y$ and $\theta-d_4<L(y)+2y$.
This contradicts Lemma~\ref{lem:pr_tag_insert} since $\theta>T$ and $\theta-d_4=0.499991$.
Fill the first three parts successively with the smaller primes until the next prime
would overflow. Their deficits are at most $2\eta$ each and sum to the excess in part four.
\end{proof}

\begin{lemma}[Divisor intervals]\label{lem:dist_mesh}
For $0\le u\le\theta$ in Definition~\ref{def:dist_lift}, a divisor of $B$ has length in $[u-2\eta,u]$.
\end{lemma}
\begin{proof}
For an occurring length $2\eta<y<0.049$, Lemma~\ref{lem:dist_tails} gives $L(y)+y<\theta$.
For $0.049\le y\le0.103375$ use $0.413+0.103375<\theta$. Above $0.103375$ at most one prime
comes from each parent by Lemma~\ref{lem:outer_two} and $3(0.14825)<\theta$. Thus each length exceeding $2\eta$
is below the sum of all strictly smaller lengths. Starting with $[0,2\eta]$,
adjoin the translate of the current interval by each successive length in increasing order.
The intervals overlap and cover $[0,\theta+2\eta]$. Their left endpoints before taking
unions are divisor lengths, giving the claim.
\end{proof}

\begin{lemma}[Bilinear estimates]\label{lem:dist_bilinear}
For Definition~\ref{def:dist_cap} the two-divisor bound of Lemma~\ref{lem:ext_prime_bilinear} applies
to the localized groups with shorter length $\gamma$ and property S.
For mixed pairs the same discrepancy conclusion holds also at
$4T-1.702490\le\gamma<4T-1.6977$.
\end{lemma}
\begin{proof}
For the additional interval use the completion argument of
Lemma~\ref{lem:pr_short_bilinear} below, which uses only the packing and
completion estimates on that interval.
In the other range take $r:=B_1B_2,q:=B_3B_4$ from Lemma~\ref{lem:dist_four}. For the divisor of $r$ take
$B_1$ and for both divisors of $q$ take $B_4$. The two divisors may coincide.
Use dyadic scales $R,Q,\Delta_*,S_*$ for $r,q,B_1,B_4^2$, respectively.
For given scales choose available divisors separately for each factor as in
\cite[proof of Lemma~3.872]{sy26_156}. Up to $O(1/\log x)$ set
$f:=\gamma-t(R)\in[10,14]\eta$, $u:=t(\Delta_*)\in u_0+[-2,0]\eta$ and
$v:=t(S_*)\in2\theta-1+[18,30]\eta$.
Put $h:=2\theta-1+f$, $k:=1-\gamma+h+v-u$.

For $h+v+u-\gamma,h-v,u+2h-\gamma,k+4h-2\gamma,3k+4h-2\gamma-2u$
use units of $\eta$.
We have the following upper bounds.
\[
\begin{array}{c|rrrrr}
 T=0.52498&-30&-4&-46&-200060&-22\\
 T_0\le T\le0.5443&-136&-4&-152&-208838&-21702
\end{array}
\]
Each entry follows by substituting both endpoints of the ranges for $\gamma,f,u,v-2\theta+1$
and $\theta\in T+[4,5]\eta$ with $\gamma$ at the endpoints in Definition~\ref{def:dist_cap}.
The expressions are affine, so for mixed pairs it suffices to use
$T=T_0,0.5443$.
The same substitutions give $t(Q)\le0.125$, $t(RQ^2)\le0.649985$ and $t(RQ)>0.52$.
The first column bounds the exponent for the number of pieces and the last two use doubled
exponents, as in~\cite[Definitions~2.67--2.69]{sy26_156}. The margin $10^{-7}$ survives
the dyadic errors. This verifies the hypotheses of Lemma~\ref{lem:ext_prime_bilinear}.
\end{proof}

\subsection{The conductor split for the additional partitions}\label{sec:dist_split}

\begin{definition}[Length parameters]\label{def:dist_length}
For $171\le c\le179$ put $n:=s_c$ and $(T,a'):=(T_c^+,a_c^+)$.
For $n=6452,6459$ put $m_*:=(3a'-1)/2$. For the following pairs $(n,200r_*)$
put $m_*:=r_*-(1-c/200)$, in order for $173\le c\le179$.
\[
 (6467,55),(6475,54),(6482,52),(6490,51),(6497,49),(6505,48),(6512,47).
\]
\end{definition}
\begin{definition}[Conductor split]\label{def:dist_split}
In Definition~\ref{def:dist_conductor} use Definition~\ref{def:dist_length} with $\theta\in T+[4,5]\eta$, $0.4998<\nu\le\theta$ and $U:=\theta-\nu$. Put $t:=2\theta-1-8U/11$. Choose a divisor of length in $t+[6,8]\eta$. Write $s$ for the length of its gcd with the conductor.
\end{definition}
\begin{lemma}[Scale check]\label{lem:dist_scale}
Under Definition~\ref{def:dist_split} the divisor exists. If $\mu\le m_*+o(1)$, the scales of~Lemma~\ref{lem:dist_poisson} satisfy Definition~\ref{def:tr_range} or $RZ\ll Q^2$, $R^4M\ll Q$.
\end{lemma}
\begin{proof}
The interval lies in $(0,\theta)$ since $U\le\theta-0.4998$ and $0.531<\theta<0.537$. Apply Lemma~\ref{lem:dist_mesh}. Then $t+6\eta-U\le s\le t+8\eta=:s_+$. Put $h:=\nu+3U+3\eta$.
We have
\[
\begin{aligned}
 \nu-5s_+-m_* &>0.0383, &
 \nu-13s_+/4-2m_* &>0.03242,\\
 1-11s_+/4-h-2m_* &>0.00000323, &
 (1-3s_+-h)/2-5s_+/4 &>0.02887 .
\end{aligned}
\]
Each expression is affine in $(\theta,\nu)$ for fixed $n$. Substitute $\theta=T+4\eta,T+5\eta$ and $\nu=0.4998,\theta$ in the nine rows of Definition~\ref{def:dist_length}. The smallest third expression occurs at $n=6459$, $\theta=T+5\eta$, independently of $\nu$ since $11(8/11)/4=2$. Its value is $7491\eta/2318$.
The fourth expression has minimum $0.0288765$ at $n=6512$,
$\theta=\nu=T+5\eta$.

The exponents of $R,Q,M$ are $s,\nu-s,\mu$ up to $o(1)$, and the exponent of $Z$ is at most $3\nu+3U+2\mu-1+3\eta+o(1)$ by~Lemma~\ref{lem:dist_poisson}. The first three inequalities give $R^4M\ll Q$, $R^{9/4}M^2\ll Q$ and $R^{3/4}Z\ll Q^2$. If $RZ>Q^2$, then $\mu\ge(1-3s_+-h)/2-o(1)$, so the fourth gives $M\gg R^{5/4}$.
\end{proof}

\begin{lemma}[Three factors]\label{lem:dist_application}
In Lemma~\ref{lem:dist_scale} with residual coefficient as in Definition~\ref{def:tr_res} and $k_0=1$,
the three-factor convolution has discrepancy $\mathcal E$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:dist_small} the conductors up to $x^{0.4998}$ cost
$\preccurlyeq x^{0.9998}$ since $\mu\le0.145+o(1)$ and
$\sum_{D\le x}1/\varphi(D)\ll\log x$.
Fix $D$ at the larger conductors. Its unit mask distributes over the three residual
factors. The divisors $l_i$ in Lemma~\ref{lem:dist_poisson} are now fixed.
After separating the smooth factors in the conductor variable as in that lemma,
the three frequency weights and the residual coefficients are independent of $r,q$.
The reduced unit at fixed $r$ is the coherent unit times a fixed sign and the inverse
of $l$. This gives Definition~\ref{def:tr_sum}, with $r>1$ by the lower bound for $s$.

Use Lemma~\ref{lem:tr_mean} in the first range of Lemma~\ref{lem:dist_scale}
and Lemma~\ref{lem:ext_prime_cubic} in the other. The latter only needs a divisor bound
on the residual coefficients. The inequalities for its scales have fixed power
slack except possibly $RZ\ll Q^2$, where one uses the actual split $RZ\le Q^2$.
For a dyadic contribution divided by $x/\varphi(D)$ let $E$ be its squared modulus.
We have
\[
 E\preccurlyeq \frac{F_0 RQ^2 Z}{M^2l^2 F_0^4}
 \ll \frac{x^{3\eta} F_0^2}{xRl}
 \preccurlyeq x^{-3\eta}.
\]
The first bound follows by Cauchy--Schwarz over $O(F_0)$ conductors and the common
mean square. The second uses Lemma~\ref{lem:dist_poisson} and $RQ\asymp F_0$.
For the third, $s\ge2\nu-1+3U/11+6\eta$ by Definition~\ref{def:dist_split}.
Taking square roots absorbs the divisor and dyadic sums at subpower cost.
Sum over $D$ as above and apply Lemma~\ref{lem:dist_lift}.
\end{proof}

\subsection{Discrepancies on the revised supports}\label{sec:dist_apply}

\begin{lemma}[Short pairs]\label{lem:dist_shortpairs}
For two inner roots in Definition~\ref{def:dist_support} with length sum at most $0.52498$,
$g_iP\in\mathcal E$ for every regular box of Definition~\ref{def:ext_prime_lists}.
\end{lemma}
\begin{proof}
Through $0.4999$ apply Lemma~\ref{lem:dist_local}. Otherwise use Lemma~\ref{lem:dist_lift}.
The localized factorization in~\cite[proofs of Lemmas~3.778--3.780]{sy26_156}
depends only on the box. Its long smooth factor of length at least $0.6000004-o(1)$
can be summed first since the cofactor length plus the modulus length is below one.
In the grouped case the shorter length is at least $0.3999996-o(1)$,
so Lemma~\ref{lem:dist_bilinear} applies. The remaining case has three smooth
factors. Lemma~\ref{lem:dist_mesh} supplies single $3\eta$-dense divisibility
and $\theta\le0.524985$ permits the parameters
$(\omega,\delta,\sigma)=(0.0125,3\eta,0.1)$ in Lemma~\ref{lem:dist_short}.
The sharp-cut errors in the cited localization are unchanged. Indeed the original modulus
divides $W_0\prod_{j\ne i}(m+h_j-h_i)$, so a divisor-bounded error on $N$ integers
costs $\ll\sqrt{xN}(\log x)^{O(1)}$ by Cauchy--Schwarz and the fixed divisor moments.
\end{proof}

\begin{lemma}[Signed products]\label{lem:dist_signs}
For an inner and a second root in Definition~\ref{def:dist_support}, $g_iF_\pm\in\mathcal E$.
\end{lemma}
\begin{proof}
Their length sum is at most $6379d<T_0$. Through $0.4999$ use Lemma~\ref{lem:dist_local}.
In the proof of Lemma~\ref{lem:ext_prime_signed} for the other sums, the modulus is used
in the three splits of~\cite[Lemma~3.818]{sy26_156}. Use Lemma~\ref{lem:dist_bilinear}
for the first, with $\gamma\ge0.40352-o(1)$. For the smooth splits,
Lemma~\ref{lem:dist_mesh} and $\theta\le0.525863$ give the required divisibility
and size at $\omega=0.01294$, $\delta=3\eta$ with $\sigma=0.159,0.09647$
for one and three factors, respectively. Thus Lemma~\ref{lem:dist_short}
gives both estimates, using direct summation above length $1-0.40352$.
The same three splits apply to the prime lists with a position in $[0.07,0.19)$
in~\cite[Theorem~3.795]{sy26_156}. The grouping and removal of narrow strips in
\cite[Lemmas~3.821--3.823]{sy26_156} use only the factor lengths and the error estimate
in the proof of Lemma~\ref{lem:dist_shortpairs}. Apply Lemma~\ref{lem:dist_lift}.
\end{proof}

\begin{definition}[Unchanged levels]\label{def:dist_old}
For $(T,a')=(T_j,a_j)$, $0\le j\le69$, put $z:=a'/2$, $h_*:=(3a'-1)/2$.
For $(T_c^*,a_c^*)$ use the original $z,r$ of~\cite[Definition~3.912]{sy26_156}
and $h_*:=r-(1-2a_c^*)$. In both cases put $\theta_0:=T+5\eta$.
\end{definition}

\begin{lemma}[Smooth factors]\label{lem:dist_ordinary}
For mixed pairs in Definition~\ref{def:dist_old} above $0.4999$ one smooth length at least
$1-a'-z-o(1)$ or three smooth lengths with residual $\mu\le h_*+o(1)$ give $\mathcal E$.
\end{lemma}
\begin{proof}
Use the coefficients of Definitions~\ref{def:ext_prime_smoothdata} and~\ref{def:dist_conductor},
respectively.
We have
\[
\begin{aligned}
 1-a'-z-(2\theta_0-0.75+30\eta)&\ge20\eta, & h_*&\le0.139117,\\
 5(2\theta_0-1+42\eta)+h_*&\le0.498710,&7\theta_0-3+2h_*&\le0.999200 .
\end{aligned}
\]
These bounds follow by substitution of the $70+16$ rows.
The first margin and Lemma~\ref{lem:dist_mesh} with $u=2\theta-1+18\eta$
give Lemma~\ref{lem:ext_prime_smooth} with parameter $6\eta$.
For three factors use Lemma~\ref{lem:dist_small} as in Lemma~\ref{lem:dist_application}.
Above conductor length $0.4998$, choose $u=2\theta-1-2U_0/3+40\eta$.
Intersect the divisor from Lemma~\ref{lem:dist_mesh} with the conductor.
Its length $s$ is at least $2\nu-1+38\eta$ and at most $u$.
The third numerical bound gives $5s+\mu<\nu$.
We have
\[
 t(RZ/Q^2)\le 3s+\nu+3U_0+2\mu-1+3\eta+o(1)
 \le 0.999200+123\eta-1+o(1)<0 .
\]
Here the first bound uses Lemma~\ref{lem:dist_poisson} and the second uses $s\le u$ and the fourth numerical bound.
Thus Lemma~\ref{lem:ext_prime_cubic} applies. The normalized square estimate and
transfer of Lemma~\ref{lem:dist_application} use no further coefficient structure.
\end{proof}

\begin{lemma}[Merged lists]\label{lem:dist_merged}
For mixed pairs in Definition~\ref{def:dist_support} through $T_0$ and regular boxes $P$,
$g_i(P-\ind_{S_0}\Phi_P)\in\mathcal E$.
\end{lemma}
\begin{proof}
In the proof of Lemma~\ref{lem:ext_prime_merged} the part with a prime below $x^{0.19}$
uses the three splits verified in the proof of Lemma~\ref{lem:dist_signs}.
The five exceptional smooth lengths there exceed $0.19296$ each and the remaining
total is below $11/1875$, so a position in $[0.07,0.19)$ is excluded.
For at most four rough factors apply Lemmas~\ref{lem:dist_bilinear}
and~\ref{lem:dist_ordinary} to the groupings of~\cite[Lemma~3.889]{sy26_156}.
For the five factors outside $S_0$ use the witnessing pair as the bilinear split.
On $S_0$ the convolution logarithm producing $\Phi_P$ involves only the list.
This exhausts the modulus-dependent estimates. Small totals and strip errors
are covered by Lemma~\ref{lem:dist_local} and the proof of Lemma~\ref{lem:dist_shortpairs}.
\end{proof}

\begin{lemma}[Layer replacements]\label{lem:dist_replace}
For the mixed pairs of Definition~\ref{def:dist_support} through $T_j$, $0\le j\le69$,
$g_i(\pi-E_j)\in\mathcal E$.
\end{lemma}
\begin{proof}
For $j=0$ take the prime test in Lemma~\ref{lem:dist_merged}, with one-block
coefficient $24$. Otherwise use the count identity of~\cite[Lemma~3.896]{sy26_156}
at its original cutoffs. In the proof of Lemma~\ref{lem:ext_prime_replace} the first
intermediate subset gives a split at $a_j-o(1)$ or higher. In the unrestricted
subset and triple counts set aside, for a high triple, its smallest mark of length
at most $z+o(1)$. Start with the low marked sum and append the short pieces of
Definition~\ref{def:dist_rough} until reaching $a_j$. The last sum is at most
$a_j+(1-2a_j)+o(1)=1-a_j+o(1)$. Without a crossing the smooth length is at least
$1-a_j-z-o(1)$. For three low blocks use a free pair in $[a_j,1-a_j]$
or append the two blocks' own short pieces to a low pair. The other block is low,
so the crossing exists. If all three free pairs are high, adding their lower bounds
gives residual length at most $(3a_j-1)/2+o(1)$.
These splits give Lemmas~\ref{lem:dist_bilinear} and~\ref{lem:dist_ordinary},
with property S from Lemma~\ref{lem:dist_local}. The strip and short cases
are as in Lemma~\ref{lem:dist_merged}.
\end{proof}

\subsection{The mixed tests}\label{sec:dist_revised}

\begin{definition}[Cutoffs]\label{def:dist_revised}
For $171\le c\le186$ use $a:=c/400$, $b:=1-2a$ and $z$ of Definition~\ref{def:dist_old}.
Take $200r$ successively equal to $56,55,55,54,52,51,49,48,47,43,42,40,38,35,33,31$.
Use Definition~\ref{def:dist_original} with this $r$ and the original low and high tests.
\end{definition}

\begin{definition}[Mixed coefficients]\label{def:prime_revised}
To the keys of Definition~\ref{def:price_key_counts} add $(3)$ of value $H+2P_3-6K_{\rm tr}$ at $c=171,172$.
Put $F_{cj}:=\pi$ minus the sum of the keys with multiplicities times their coefficients.
Use the $282436$ integers of Remark~\ref{rem:rep_prices} in the order of Definition~\ref{def:price_index_rows}.
All other coefficients vanish. The added key has value one on a prime.
\end{definition}

\begin{lemma}[Marked subsets and composites]\label{lem:dist_marks}
On mixed pairs through $T_c^+$, $g_i$ times each subset or composite block count lies in $\mathcal E$.
This holds also for $K_{\rm tr}$ at $c=171,172$.
\end{lemma}
\begin{proof}
Take a fixed weight on the bins, using the total bin for the distinguished block.
By Lemma~\ref{lem:dist_local} we can suppose the length sum exceeds $0.4999$.
Use $(T,a')=(T_c^*,a_c^*)$ throughout since $T_c^*\ge T_c^+$. As in Lemma~\ref{lem:dist_replace}, subtract the
lists with an intermediate subset before expanding any rough factors. Localizing
at the first witness gives Lemma~\ref{lem:dist_bilinear}. For the unrestricted
subset count order the marks and divide by their factorial. For a high subset
set aside a deterministically chosen mark shorter than $z$ leaving a low subset.
For $K_{\rm tr}$ at $c=171,172$ take the smallest mark since its length is at most $a/2<z$.
Expand the rough cofactor and start with the low marked sum. First crossing
or a free length at least $1-a-z-o(1)$ gives Lemma~\ref{lem:dist_bilinear}
or Lemma~\ref{lem:dist_ordinary}, respectively.

In all sixteen rows $r<3b$ and $r-b<z$. Thus a composite block below $r$
has two prime marks of lengths $p,q\le r-b+o(1)$. Take their ordered count
with multiplier $1/2$, and two other nonempty ordered low rough blocks with
multiplier $1/2$. If either free length $v,w$ reaches $1-a-z-o(1)$ use
Lemma~\ref{lem:dist_ordinary}. Otherwise $v+p,w+q<1-a$.
If either sum reaches $a$ use Lemma~\ref{lem:dist_bilinear}.
If both are low, start at $v+p$ and adjoin the small pieces up to
$1-w-q+o(1)$. The first crossing works since $a+b=1-a$.
Property S and the boundary errors are as in Lemma~\ref{lem:dist_replace}.
\end{proof}

\begin{lemma}[Partition counts]\label{lem:dist_partitions}
On the same pairs, $g_i$ times the distinguished singleton counts, and $g_iP_3$
at $c=171,172$, belong to $\mathcal E$.
\end{lemma}
\begin{proof}
Use three ordered nonempty low rough blocks. For $P_3$ give them multiplier $1/6$.
For the singleton keys give them multiplier $1/2$, marking the first block
with its total bin and cutoff $r$. Subtract the composite contribution by
Lemma~\ref{lem:dist_marks}. Handle short totals and intermediate subsets as there.
For the remaining counts take $(T,a'):=(T_c^+,a_c^+)$.
In particular $a'\le a$ and $b\le 1-2a'$.

Localize the total of each block before expansion. On each nonempty range
$R_b=1*\mu_b$ by inclusion and exclusion. Localize the three free factors
and the three complementary products separately, removing the cutoffs on
their products by Fourier separation as in Definition~\ref{def:dist_rough}.
Decide the following cases from the free scales alone, allowing $o(1)$
in the lengths. If two free lengths have sum in $[a',1-a']$,
apply Lemma~\ref{lem:dist_bilinear}. If their sum is below $a'$,
expand the two complementary products into pieces of lengths at most $b+o(1)$.
The two full blocks have sum at least $1-a-o(1)$ since the third is low.
Adjoining pieces until first crossing therefore gives the same estimate.
In both bilinear cases expand all three complementary products as in
Definition~\ref{def:dist_rough} to obtain S on the shorter side.

Otherwise the free lengths $v_1,v_2,v_3$ have pair sums at least $1-a'-o(1)$.
Put $\mu:=1-v_1-v_2-v_3$. At $c=171,172$ sum the three inequalities
to obtain $\mu\le(3a'-1)/2+o(1)$ for either type of count.
For a distinguished first block at $c\ge173$ use the two sums containing it to get
$\mu\le v_1+2a-1+o(1)\le r-b+o(1)$.
No condition here depends on a factorization of a complementary product.
Use the smooth separation of Definition~\ref{def:dist_rough}
on the free factors. Keep the three $\mu_b$ factors unexpanded.
Their separated twists, smooth cutoffs and unit masks give precisely Definition~\ref{def:tr_res} with $k_0=1$.
Use Lemma~\ref{lem:dist_application} at the nine rows of
Definition~\ref{def:dist_length} for $171\le c\le179$.
The original singleton cutoffs at the other levels give Lemma~\ref{lem:dist_ordinary}.
\end{proof}

\begin{lemma}[Mixed replacement]\label{lem:prime_revised}
For the pairs of Definition~\ref{def:dist_support} through $T_c^+$,
$g_i(\pi-F_{cj})\in\mathcal E$ for each row of Definition~\ref{def:prime_revised}.
\end{lemma}
\begin{proof}
The difference is a fixed linear combination of the counts of
Lemmas~\ref{lem:dist_marks} and~\ref{lem:dist_partitions}.
For the extra key use the three counts separately. This requires no identity
between their linear combination and a prime test at $a=0.43$.
\end{proof}

\begin{definition}[Last levels]\label{def:pr_last_levels}
For $186\le c\le190$ put $a:=c/400$, $b:=1-2a$ and take in order
\[
 ((n_c,200z,200r))_{c=186}^{190}:=((6573,40,44),(6581,39,44),(6588,38,43),(6596,38,42),(6603,37,42)).
\]
Put $T:=\eta\lceil n_cd/\eta\rceil$. Use Definition~\ref{def:ext_prime_lists}
through cutoff $0.05$ with the same measure. Retain the prime and composites
with lengths at least $b$ and no subset sum in $[a,1-a]$.
\end{definition}

\begin{lemma}[Separation of the short factors]\label{lem:pr_last_s}
For $0.05\le b\le0.198114$ let $R_b$ indicate integers with no prime factor below $x^b$.
The expansion in Definition~\ref{def:dist_rough}
can be used at a first crossing. The localized groups of length at
least $0.39$ formed from smooth factors, prime factors and the resulting
restricted M\"obius factors have property S.
\end{lemma}
\begin{proof}
For each of at most four rough blocks write $R_b=1*\mu_b$ with $\mu_b$ restricted to
integers composed of primes below $x^b$. First localize the free
factor and the complementary product. For a crossing inside the latter
adjoin its primes in decreasing order. Treat the product of primes
below $Y:=\exp(\sqrt{\log x})$ as one last piece.
The sum of $1/d$ over squarefree $d>x^b$ composed of these primes
is at most
\[
 x^{-b/\log Y}\prod_{p<Y}(1+p^{-1+1/\log Y})
 \ll e^{-b\sqrt{\log x}}(\log x)^{O(1)}.
\]
Thus the exceptional multiples are negligible by the sparse error
estimate in Lemma~\ref{lem:dist_shortpairs} and fixed divisor moments.

If the crossing occurs at $p\ge Y$, write the complementary
product as $d_1 p d_2$ with prime factors respectively above and below $p$.
Bin $p$ in relative widths $(\log x)^{-B}$.
Excluding a second prime in its bin costs
$O(x(\log x)^{O(1)-B})$ integers by summing $x/(pq)$ over such pairs
$p,q\ge Y$ and bounding the number of choices of $q$ by the interval length
plus one. Thus both restrictions separate by using the bin endpoints.
For a crossing at the last piece separate at $Y$.
The crossing uses just the two localized sums before and after
this step. Only a bounded number of factors is needed.
Use the smooth separation in Definition~\ref{def:dist_rough} with
$B$ sufficiently large for the requested logarithmic saving.

There are at most a fixed logarithmic power of localized sums.
Each isolated M\"obius factor has its primes in an interval. Smooth
weights and the separated twists have logarithmically bounded variation
after the usual truncation by integration by parts. Each group of
length at least $0.39$ has one factor of length bounded below since
the number of factors is fixed. Lemma~\ref{lem:pr_sw_factors} therefore gives S.
\end{proof}

\begin{lemma}[Localization at the smaller cutoff]\label{lem:pr_last_local}
The list mean of Lemma~\ref{lem:ext_prime_means}, the discrepancy through
$0.4999$ of Lemma~\ref{lem:dist_local} and the inner discrepancy of
Lemma~\ref{lem:dist_shortpairs} hold for regular boxes of
Definition~\ref{def:pr_last_levels}.
\end{lemma}
\begin{proof}
Only lists with a prime length in $[0.05,0.07)$ are new.
There are at most $20$ positions. Ordering them, dividing by the
factorial and using prime partial summation gives the same measure
since all lengths are bounded below. The case of twenty positions
has zero limiting mass since all lengths must then equal $0.05$.
Prime powers in a position of length at least $0.05$ and coincidences
affect $O(x^{1-0.025}(\log x)^{O(1)})$ integers by summing $x/p^k$
for $k\ge2$, $p^k\ge x^{0.05}$. Use the sparse error estimate of
Lemma~\ref{lem:dist_shortpairs}. Strips of relative width $(\log x)^{-B}$
at a nonconstant cut have $O(x(\log x)^{O(1)-B})$ integers by fixing
the other factors and summing one position with nonzero coefficient
on its localized scale. Thus the same smooth localization and separation
apply, taking $B$ sufficiently large.

Through $0.4999$ separate a prime of scale $M$ in the new interval
from the rest of scale $N$, $MN\asymp x$.
For moduli $Df$ with primitive conductor $f\asymp F$, distribute
the unit mask at $D$ over both factors. Character orthogonality,
Cauchy--Schwarz and Lemma~\ref{lem:pr_sieve} bound the total for fixed $D$ by
\[
 \frac{(\log x)^{O(1)}}{\varphi(D)F}
 \sqrt{x(M+F^2)(N+F^2)}.
\]
Indeed the squared norms cost the scales times logarithmic powers and $\varphi(Df)=\varphi(D)\varphi(f)$.
For $F$ above a sufficiently large power of $\log x$ the factor
$1/F+1/\sqrt M+1/\sqrt N+F/\sqrt x$ gives the saving as
$F\ll x^{0.4999}$. For smaller $F$ apply Lemma~\ref{lem:pr_sw_factors}
to the prime factor, converting progression discrepancies to
nonprincipal character sums at logarithmic cost. Omitting the primes
of $D$ costs $O(\log x)$ terms. Sum using
$\sum_{D\le x}1/\varphi(D)\ll\log x$. Fixed divisor weights
follow by Cauchy--Schwarz, divisor moments and the trivial
$O(x/q)$ bound for the original box at modulus $q$ up to logarithms.

Above $0.4999$ localize each prime by $\Lambda(m)/\log m$.
For $A:=\mu\ind_{[1,(3x)^{1/20}]}$ use
\[
 \Lambda=\sum_{j=1}^{20}(-1)^{j-1}\binom{20}j
 A^{*j}*1^{*(j-1)}*\log
\]
through $3x$, since $(\ind_{\{1\}}-A*1)^{*20}$ vanishes there and
$1*\Lambda=\log$. All nonsmooth factors have length at most $0.05+o(1)$.
Use Lemma~\ref{lem:pr_last_s} for S.
If a subset has length in $[0.3999996,0.6000004]$ use
Lemma~\ref{lem:dist_bilinear} at $T=0.52498$.
An individual longer smooth factor permits direct summation.
Otherwise at most three factors exceed $0.2000008$ since the two
smallest of four give a split. There must be three, since with
at most two one can start with the largest and add the shorter
factors to a first crossing, leaving at most one other long factor.
The three are smooth and each pair exceeds $0.6000004$.
Thus the three-factor parameters in the proof of
Lemma~\ref{lem:dist_shortpairs} apply unchanged.
\end{proof}

\begin{definition}[Keys at the last levels]\label{def:pr_last_keys}
On the retained lists of Definition~\ref{def:pr_last_levels} take $A_c:=\lceil c/2\rceil$,
$r_s:=r$, $z_s:=z$ and use ordinary bins. Use the distinguished
singletons of Definition~\ref{def:dist_original} and the subset rule of
Definition~\ref{def:pr_group_deletion}. Group subsets of size at least five
by size alone. Use the sorted bin lists for smaller sizes, including zero.
Append the keys of Definition~\ref{def:pr_last_added}. Use zero off these lists.
\end{definition}

\begin{definition}[Additional marks at the last levels]\label{def:pr_last_added}
Use Definitions~\ref{def:pr_ordered_pair}, \ref{def:pr_plus_prime}
and~\ref{def:pr_many_keys} in order, with the conventions of Definition~\ref{def:pr_last_keys}.
Omit the second inequality in Definition~\ref{def:pr_plus_prime}.
In Definition~\ref{def:pr_many_marks} use only $|D|\in\{3,4\}$ and require
$U(D_1)\le r$ in place of $2U(D_1)\le b+\rho$.
\end{definition}

\begin{lemma}[Last replacements]\label{lem:pr_last_rep}
For mixed pairs through $T$ of Definition~\ref{def:pr_last_levels},
$g_i C\in\mathcal E$ for every key $C$ of Definition~\ref{def:pr_last_keys}.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:pr_last_local} for short totals and
Lemma~\ref{lem:pr_last_s} for the rough expansions and property S.
Put $\theta_0:=T+5\eta$ and $\rho:=1/2-23(\theta_0-1/2)/8-20\eta$.
Substitution gives
\[
\begin{aligned}
 a-a_\flat(T)&\ge80\eta,& 1-a-z-(2\theta_0-0.75+20\eta)&\ge88\eta,\\
 z-(r-b)&\ge0.025,& \rho-2r+b&\ge2695\eta.
\end{aligned}
\]
Use the lifts of Lemma~\ref{lem:pr_short_pack}. For the subset counts
subtract lists with an intermediate subset first. For each ordered bin list
fix the first witnessing $I$ in binary mask order. Set aside all of $I$,
of total length at most $z$, testing the low sum on the other marks.
Unrestricted counts
have either a first crossing, starting with the low marks and appending
short pieces of length at most $b+o(1)$, or a smooth length at least
$1-a-z-o(1)$ as in Lemma~\ref{lem:dist_marks}.
The first case permits Lemma~\ref{lem:pr_short_bilinear} since $a+b=1-a$.
The other permits Lemma~\ref{lem:ext_prime_smooth} with parameter $4\eta$
and a divisor in $2\theta-1+[10,12]\eta$ by Lemma~\ref{lem:dist_mesh}.

For a composite distinguished block below $r$, order all its primes
increasingly. Use the smallest prime and the product of the others
as the two marks in Lemma~\ref{lem:dist_marks}, with multiplier one.
Both lengths are below $r-b<z$ and the two marked products are fixed
before expanding the other blocks. For the counts before subtraction
use Lemma~\ref{lem:dist_partitions} with $a'=a$. If all three free
pairs are high, the two containing the first free factor of length
$v$ give residual length at most $v-b+o(1)$. Adding $v$ gives at most
$2r-b+o(1)$, so Lemma~\ref{lem:pr_pair_absorb} applies.
For the ordered pairs use the same second-block subtraction as in
Lemma~\ref{lem:pr_row_valid}.

For Definition~\ref{def:pr_plus_prime} take $P:=X$, $Q:=H$ and test
$X+H<a$ on the marks. For Definition~\ref{def:pr_many_keys} take the first
witnessing $D_1$ in binary mask order on the marked primes, in increasing
prime order. Then $P\le U(D_1)\le r$ and $Q\le U(D_2)\le\max(z,b+H)$.
Use the proof of Lemma~\ref{lem:pr_two_after_marks} with the rough expansions
and short cases above. Indeed $Q\le z$ permits the same one-factor step,
while $Q\le b+H$ gives $v+Q,w+Q<1-a$ up to $o(1)$.
If both $v+P,w+P$ are high, the residual has length at most $2r-b+o(1)$,
within $\rho+o(1)$ by the displayed margin. Both free lengths are at most
$a+o(1)\le0.475+o(1)$, so Lemma~\ref{lem:pr_pair_absorb} applies with
the third factor supported at one, listed first.
\end{proof}

\subsection{The prime comparison}\label{sec:prime_comparison}

\begin{definition}[Insertions]\label{def:dhl33_insert}
Let $\mathcal I_i$ sum over $r_i=u$ against $1/(b_1\varphi(u))$ on the roots in Definition~\ref{def:dhl33_roots}.
Apply it to $(P_U,P_V)$ and $(P_U-T_U,P_V-T_V)$, obtaining $(\widetilde U,\widetilde V)$ and $(U,V)$, respectively.
Use $D_i(R),(R,S)_x,[R,S]_P$ of Definition~\ref{def:ext_prime_forms}
with factor $b_1^{-32}$ in $D_i$ and the inner product, summing over $33$ deletions.
\end{definition}

\begin{definition}[Intervals and groups]\label{def:prime_groups}
Use intervals $[(l-1)d,ld)$ with $Y$ included in the last one. For $3191\le k\le3477$
group $U(l)$, $1\le l\le3189$, by $s:=k+l$ as in Definition~\ref{def:ext_prime_indices}.
Use $U_j$ for the $70$ layers, $X_c$ for the $16$ mixed levels, $A'$ for the terminal
group and $T'$ for the special group.
\end{definition}

\begin{definition}[Subdivision at a mixed level]\label{def:pr_cut}
If $l\le3179$ and $k+l=s_c+1$ for some $171\le c\le186$,
split the interval of $U(l)$ at $T_c^+-kd$ in Definition~\ref{def:dist_later}.
Assign its left part to $X_c$ and retain the original assignment on the right.
Use the resulting pieces in the second square, summing separately over them
at each $l$. Evaluate $B_{kl}$ and $C_U(l)$ pointwise. In a sum weighted by $B_{kl}$,
use the norm of the restriction of $U(l)$ to the piece in question.
\end{definition}

\begin{definition}[Mixed pieces at the upper endpoint]\label{def:pr_row_pieces}
In Definition~\ref{def:pr_cut} with $l\le3179$ and $6449\le s=k+l\le6566$,
denote by $X_{ks}^{\circ}$ the piece ending at $ld$, taking the whole
interval when undivided. On a divided interval include the left piece as well
if $D^+_{sj}\le D''_{cj}$, using the left index $c$ of Definition~\ref{def:pr_cut}.
Remove these pieces from the groups $X_c$ and sum their charges separately.
\end{definition}

\begin{definition}[Interior endpoints]\label{def:pr_inside_cut}
For $l\le3179$, $6450\le s=k+l\le6566$, put $H_s:=\{172\}$ through $6465$,
$H_{6466}:=\{171,172,173,175,177,182\}$, $H_s:=\{172,173,175,177\}$ for
$6467\le s\le6522$ and $H_s:=\{173\}$ thereafter.
For $h\in H_s$ put $e_h:=T_h^+-s_hd$ and $t_{sh}:=(s-1)d+e_h$.
When $3191\le s_h+1-l\le3477$ allow the test at $t_{sh}$ on the part of
$U(l)$ through $t_{sh}-kd$.
\end{definition}

\begin{definition}[Tests on the interior pieces]\label{def:pr_inside_tests}
Write $T:=\eta\lceil t_{sh}/\eta\rceil$ in Definition~\ref{def:pr_inside_cut}.
Through $s=6466$ take $(G_{sjh}^{\circ},D_{sjh}^{\circ}):=(G_{s-1,j}^+,D_{s-1,j}^+)$
of Definitions~\ref{def:pr_row_prices} and~\ref{def:pr_row_final}.
At $6466$ retain the prime and only the composites of
Definition~\ref{def:pr_row_keys} with $c:=172$ and $b:=1-2a$,
keeping the coefficients and price. Use $a:=0.429167$ for $h=172$.
For the other five tests there use $T:=0.532958$, $a:=0.429104$
on restricted pairs of Definition~\ref{def:extra_balance}.
\end{definition}

\begin{definition}[Later interior prices]\label{def:pr_inside_later}
For $6467\le s\le6566$ use $(G_{sjh}^{\circ},D_{sjh}^{\circ})$ given by the
rules for $(G_{sj}^+,D_{sj}^+)$ starting at Definition~\ref{def:pr_row_cut}
with $T$ from Definition~\ref{def:pr_inside_tests}. Keep $s,c_0,c,j$ and the initial
coefficients. Include Definitions~\ref{def:pr_thin_pair} and~\ref{def:pr_thin_box}
through $6485$. Recompute the cutoffs, keys, divided bins, translated boxes,
weights and all passes at this $T$.
\end{definition}

\begin{definition}[Tests at later endpoints]\label{def:pr_later_test}
For $l\le3179$ and $6467\le s=k+l\le6566$, let $u$ be the right endpoint
of a piece of $U(l)$ on the common subdivision of Definition~\ref{def:pr_cut}.
Put $T':=\eta\lceil(kd+u)/\eta\rceil$. Take $(\kappa,r):=(1.702738,44)$
for $T'\le0.538911$ and $(\kappa,r):=(1.702691,36)$ otherwise.
Put $a':=4T'-\kappa+\eta$, $b':=1-2a'$ and use $\theta'_0,M',\rho'$
of Definition~\ref{def:pr_row_cut} at $T'$ with index $s$.

Take a source $s_0\in\{s-1,s\}$ with $s_0\ge6467$. Use as candidates
the upper endpoint test at $s_0$ and each test of
Definition~\ref{def:pr_inside_later} at $s_0$, independently of the location
of the source cut. Use the same active row $j$. Write $T,a,b,M,\rho,z_{s_0}$
for the source parameters. Require
\[
 \eta\le T'-T\le r\eta,\qquad
 1-a'-z_{s_0}\ge2\theta'_0-0.75+21\eta,
\]
\[
 b'+M'\ge b+M,\qquad b'+\rho'\ge b+\rho.
\]
If $s_0\le6485$ require also $\sup I\le b'+M'-\eta$ for the source
interval of Definition~\ref{def:pr_thin_ranges}. Retain the source prime,
coefficients, cuts on the marks, divided bins and price. On composite
lists require in addition that each length be at least $b'$ and that
there be no subset sum in $[a',1-a']$. Set the test to zero off this
support.
\end{definition}

\begin{definition}[Choice on each piece]\label{def:pr_inside_choice}
On the common subdivision use the least of the price already assigned
and the allowed $D_{sjh}^{\circ}$, preferring the old choice and then smaller $h$
in ties. Include also the prices of Definition~\ref{def:pr_later_test}, last in
ties and ordered by increasing $s_0$ and then increasing source length.
Move each newly assigned piece into $X_{ks}^{\circ}$, removing it from
$X_c$ if necessary. In all products and charges on $X_{ks}^{\circ}$ sum
separately over its pieces, replacing $G_{sj}^+,D_{sj}^+$ on the new ones
by the chosen test and price before any sharing.
\end{definition}

\begin{definition}[Two factors at each prefix]\label{def:pr_prefix_factors}
Take $(\iota_k,\kappa_k):=(500,500)$ through $k=3213$ and on
$[3332,3340]\cup[3365,3370]\cup[3403,3406]\cup\{3439\}$.
Order the remaining $244$ indices through $3477$ as $k_1<\cdots<k_{244}$.
For the successive pairs $w_i$ below take $(\iota_{k_j},\kappa_{k_j}):=\sum_{i=1}^j w_i$.
Omit the line labels.
\end{definition}
\hbox{A001 1597 1795 -1457 -1549 56 -8 16 25 4 22 20 21 6 16 24 23 3 9 26 28 10 5 -8 -2}
\hbox{A002 24 16 0 8 18 7 0 3 17 13 11 2 -7 1 24 12 -11 -4 21 11 -7 -5 10 5 15 8 -16 -5}
\hbox{A003 18 5 -6 4 13 0 -8 -1 15 9 6 -3 -14 0 25 9 -17 -5 19 4 -4 4 4 -1 18 7 -22 -6 22}
\hbox{A004 4 -11 5 11 -1 -17 -1 14 8 -218 178 5 2722 59 1447 25 386 44 937 32 926 102}
\hbox{A005 2238 -80 -1285 26 695 -3 181 -295 -5724 425 9474 82 2327 45 0 137 0 293 0 -12}
\hbox{A006 -5643 -192 -4688 -908 -4668 -28 0 0 0 612 1105 -612 -1105 17 0 1458 0 -1475 0}
\hbox{A007 944 0 999 3988 -291 -512 -280 -657 -1029 -2819 -166 307 167 281 -25 -54 31 36}
\hbox{A008 -29 -63 161 219 719 -726 -546 0 -147 681 -159 -230 57 50 -63 154 23 7 124 176}
\hbox{A009 -449 -769 388 579 -33 -82 37 14 57 33 -9 -53 535 530 -828 -1090 -181 128 37}
\hbox{A010 434 13 -8 20 -1 38 28 10 -50 124 -11 87 -162 65 150 54 3 44 6 59 19 -12 -36 94}
\hbox{A011 135 -220 -391 187 242 24 5 23 4 19 -3 79 -43 -752 -449 2929 2601 -1799 -1477}
\hbox{A012 -160 -378 -693 -746 6 0 -166 0 -85 0 -19 0 3310 3518 -2134 -2529 -806 -989}
\hbox{A013 -303 0 -36 0 -24 0 -20 0 3064 3032 -1924 -2132 121 84 49 24 39 38 28 15 17 12}
\hbox{A014 -1353 -1048 -27 -25 2678 3536 -1727 -2781 101 170 35 5 15 20 -709 -763 -349}
\hbox{A015 -187 -32 0 2159 2274 -1147 -1430 39 29 23 16 19 15 20 13 -54 -57 -1002 -860}
\hbox{A016 800 622 76 58 -1 -2 -1 -5 0 -4 1 -4 122 109 -191 -178 81 71 4 0 -12 -13 23 20}
\hbox{A017 -4 -6 0 1 2688 2301 -3669 -2970 4 0 10 0 8 0 16 0 484 268 477 325 21 17 6 2 1}
\hbox{A018 1 136 106 -231 -183 115 89 6 3 -63 -57 98 88 -23 -27 132 111 -102 -87 -37 -36}
\hbox{A019 79 69 -24 -25 6 3 -36 -34 75 65 -24 -25 3 0 -25 -26 60 50 -31 -25 0 6 3899}
\hbox{A020 3973 -4954 -4651 -65 0 38 0 -52 0 4 0 310 142 831 544 -3 -3 -1 -5 2 1 8 -1 -2}
\hbox{A021 -2 344 400 -594 -799 216 297 7 0 4 -3 5 2 5 -2 5 0 5 -1 8 1 6 -2 2 -2 9 0 7 0}
\hbox{A022 8 0 8 -1 9 -1 8 0 9 -1 10 -1 12 0 11 -1 11 -1 11 -1 -1 0 -163 -1}

\begin{definition}[Last indices of the ranges]\label{def:pr_scale_values}
Let $t$ be the least index starting at one with $k\le e_t$, where
\[
 e:=(3259,3276,3289,3300,3310,3319,3331,3364,3402,3438,3453,3477).
\]
Set $f_0,f_5$ equal to entry $t$ of the respective vectors
\[
 \begin{gathered}
 (592,441,331,743,523,545,575,589,679,783,776,1103),\\
 (1000,508,702,2184,1446,1385,1400,1287,1289,1224,1009,1184).
 \end{gathered}
\]
\end{definition}

\begin{definition}[Interior factors]\label{def:pr_scale_interior}
For $t\ge7$ put $f_1=\cdots=f_4:=10^6$.
For $t\le6$ take $(f_1,f_2,f_3,f_4)$ to be tuple $t$ in
\[
 \begin{gathered}
 (592,745,745,745),\ (554,640,739,739),\ (497,552,686,799),\\
 (1328,1454,1881,2260),\ (1311,1499,2090,2739),\ (58300,826142,2409434,6605202).
 \end{gathered}
\]
\end{definition}

\begin{definition}[Relative allocation factors]\label{def:pr_scales}
For $3191\le k\le3477$ use Definitions~\ref{def:pr_scale_values} and~\ref{def:pr_scale_interior}.
For $0\le i\le69$ put
$j(i):=\min\{j:i\le b_j\}$ where $(b_0,b_1,b_2,b_3,b_4):=(0,23,45,60,69)$.
With Definition~\ref{def:pr_prefix_factors} set
$\sigma_i:=500000/(\iota_k f_{j(i)})$ and $\sigma_*:=500000/(\kappa_k f_5)$.
\end{definition}

\begin{definition}[Allocation]\label{def:prime_alloc}
Put $J:=10^{20}$, $p_{-1}:=0$. Use $\mathfrak m_j,p_j$ of Definition~\ref{def:ext_prime_pair}
as given in Definition~\ref{def:rep_lrows}.
For row $(k,t_*^0,h_0^0,\ldots,h_{69}^0)$ of $H$ in Definition~\ref{def:dhl33_data}
put $N_*^0:=t_*^0+\sum_{i=0}^{69}(p_i-p_{i-1})h_i^0$.
Take $h_i:=\sigma_i h_i^0$, $t_*:=\sigma_*t_*^0$ from Definition~\ref{def:pr_scales} and set
$N_*:=t_*+\sum_{j=0}^{69}(p_j-p_{j-1})h_j$, $H_j:=h_j/N_*$ and $\beta:=t_*/N_*$.
\end{definition}

\begin{definition}[Further first-square levels]\label{def:pr_additional_layers}
Put $I_k:=\min(k-3190,84)$ for $3260\le k\le3310$ and $I_k:=69$ otherwise.
For $70\le i\le84$ put $T_i:=\eta\lceil(6379+i)d/\eta\rceil$.
Keep $N_*,\beta,H_0,\ldots,H_{69}$ of Definition~\ref{def:prime_alloc}.
Through $I_k$ extend $H_i$ by $H_{69}$ for $70\le i\le78$ and by
$H_{69}(9,8,7,6,4,3)_{i-78}/10$ for $79\le i\le84$.
Set $H_{I_k+1}:=0$.
\end{definition}

\begin{definition}[Five-prime layers at the bilinear cutoff]\label{def:pr_shift_test}
For $0\le i\le84$ put $a'_i:=4T_i-1.702489$, $\delta'_i:=a'_i-0.4$, $\delta'_{-1}:=0$.
Let $S'_i$ denote the lists of five prime factors with all pair lengths below $a'_i$
in base $m$. Set $E'_i:=24\ind_{S'_i}$, $E'_{-1}:=0$ and
\[
 M'_i:=\frac{125((\delta'_i)^4-(\delta'_{i-1})^4)}
 {144(0.2-2\delta'_i)(0.2+\delta'_i/2)^4}.
\]
\end{definition}

\begin{definition}[First prices]\label{def:prime_first}
In Definitions~\ref{def:prime_groups}--\ref{def:prime_alloc} put $B_{kl}:=0$ for $s\le6064$.
For $6065\le s\le6448$ put $j:=\max(0,s-6379)$ and
$B_{kl}:=\sum_{i=0}^j\lceil JM'_i/H_i\rceil+
\ind_{l\ge3180}\lceil J(64498\cdot10^{-9})(1+9\ind_{k<3208})/H_9\rceil$.
\end{definition}

\begin{definition}[Prices by row]\label{def:pr_prices}
Use row $j$ of Definition~\ref{def:ext_prime_indices}. Put $R(x):=10^{-8}\lceil10^8x\rceil$. For $(D_{Aj},D_{Tj})$ take $R$
of each of the two upper bounds in the proof of Lemma~\ref{lem:pr_terminalbound},
using the unsplit bounds for $j=1$ and the rational endpoints for $2\le j\le5$.
For $171\le c\le180$ put
$e_c:=10^{-8}\lceil3(64498O_c+417N_c)/(24\cdot10^7)\rceil$
with $O_c,N_c$ from the proof of Lemma~\ref{lem:pr_correction}. Set $e_c:=0$ outside this range.
\end{definition}

\begin{definition}[Mixed prices by summation]\label{def:pr_price_sums}
Let $(c_1^*,\ldots,c_5^*):=(180,183,186,186,186)$.
For $1\le j\le5$ take the active range $171\le c\le c_j^*$.
Use the cells with the prime included in Lemma~\ref{lem:pr_cellbound} and
the assignments with multiplicities in Lemma~\ref{lem:pr_better_cells}. Put
\[
 \begin{aligned}
 D_{cj}&:=R(10^{-18}\textstyle\sum_{\mathbf q}\lceil10^{18}W F_{cj}^2/K^\flat\rceil),\\
 D'_{cj}&:=R(10^{-18}\textstyle\sum_{\mathbf q}\lceil10^{18}R_* F_{cj}^2\rceil),\\
 D''_{cj}&:=R(10^{-32}\textstyle\sum_i w_i f_i^2).
 \end{aligned}
\]
Use the final $f_i$ of Definition~\ref{def:pr_integer_keys}. Set all three prices to zero for inactive pairs.
\end{definition}

\begin{definition}[Transfer from the special group]\label{def:pr_transfer}
Use $c_*$ of Definition~\ref{def:prime_new_lengths} without altering $m_j$.
Set $\epsilon_k:=1$ if $k+3180\le s_{c_*}$ and either
$j=2$, $181\le c_*\le183$ or $j=3$, $184\le c_*\le186$. Otherwise set $\epsilon_k:=0$.
When $\epsilon_k=1$ move $X^\dagger:=\sum_{l=3180}^{s_{c_*}-k}U(l)$
from $T'$ into $X_{c_*}$. Use $T'$ for the remainder.
\end{definition}

\begin{definition}[Groups at the last levels]\label{def:pr_last_groups}
Put $n_{185}:=6566$. From the remaining $A'$ move each piece with
$n_{c-1}<k+l\le n_c$, $186\le c\le190$, to $X_c^\dagger$,
using Definition~\ref{def:pr_last_levels}. At $6567$ take the right part of
Definition~\ref{def:pr_cut} and, for $k\ge3395$, also move the left part
from $X_{186}$ to $X_{186}^\dagger$. Keep $A'$ for
the remainder. Take $D_l:=\widehat D_{kcj}$ of Definition~\ref{def:pr_nest_cost}
on each $X_c^\dagger$.
\end{definition}

\begin{definition}[Terminal lengths]\label{def:pr_centerlengths}
On $A'$ put $\ell_l:=\min(0.3549,0.875-2ld-26\cdot10^{-6})$.
On the remaining $T'$ put $\ell_l:=0.34925$.
Use the pieces of Definitions~\ref{def:pr_cut} and~\ref{def:pr_transfer}.
\end{definition}

\begin{definition}[Prices]\label{def:prime_second}
For $s>6448$ in Definition~\ref{def:prime_groups} use Definitions~\ref{def:pr_prices} and~\ref{def:pr_price_sums}.
On $X_c$ in Definition~\ref{def:pr_cut} use $D_l:=D''_{cj}$ of Lemma~\ref{lem:pr_integer_costs}
for $l\le3179$ and $D_l:=D'_{cj}+\ind_{j=1}e_c+0.03\epsilon_k$ for $l\ge3180$.
On $X_{ks}^{\circ}$ use $D_l:=D_{sj}^{+}$ with Definition~\ref{def:pr_inside_choice}.
For $A',T'$ use $m_{kr},n_{kr}$ of Definition~\ref{def:pr_semi_cut}.
Put $c_l':=0.05853$ on $A'$ and $c_l':=0.06143$ on $T'$. Define
\[
 e_l:=n_{k,3191}\ell_l^2+c_l'm_{k,3191},\qquad
 a_l:=\begin{cases}1&\epsilon_k=1,\\
 \ell_l/(\ell_l-e_l)&\epsilon_k=0.\end{cases}
\]
When $\epsilon_k=1$ put $b_l:=0.65077-e_l$ on the remaining $T'$.
Otherwise put
\[
 b_l:=1-a_l\ell_l+\ind_{T'}(1-2a_l\ell_l)64081\cdot10^{-9}.
\]
On both groups use
\[
 D_l:=10^{-8}\lceil10^8D'_{Aj}b_l/0.65077\rceil+0.008\epsilon_k\ind_{T'}.
\]
Use Lemmas~\ref{lem:pr_better_cells} and~\ref{lem:pr_better_terminal} for the primed prices.
Set $B_{kl}:=\lceil JD_l/\beta\rceil$.
\end{definition}

\begin{definition}[Sharing two comparisons]\label{def:pr_sharing}
Let $\mathcal I_k:=\{l\le3179:6065\le k+l\le6448\}$. For $l\in\mathcal I_k$ put
$\nu_l:=\max(0,k+l-6379)$ and $D_{kl}^*:=\lceil JD^\star_{\nu_l j}/\beta\rceil$
with row $j$ of Definition~\ref{def:ext_prime_indices} and $D^\star$ of Definition~\ref{def:pr_layer_final}.
Set $u_{kl}:=D_{kl}^*/(B_{kl}+D_{kl}^*)$ and
$\widehat B_{kl}:=\lceil B_{kl}u_{kl}\rceil$ there.
Elsewhere put $u_{kl}:=1$ and $\widehat B_{kl}:=B_{kl}$.
\end{definition}

\begin{definition}[Additional overlap]\label{def:pr_overlap}
For $6065\le s\le6379+I_k$ let $B_{kl}^{(1)}$ be the formula for $B_{kl}$
in Definition~\ref{def:prime_first}, using the extended $H_i$.
Let $\mathcal J_k:=\{1\le l\le3189:6449\le k+l\le6379+I_k\}$.
On $\mathcal J_k$ take $B_{kl}$ from Definition~\ref{def:prime_second}
and replace $u_{kl},\widehat B_{kl}$ on each piece by
\[
 u_{kl}:=\frac{B_{kl}}{B_{kl}^{(1)}+B_{kl}},
 \qquad\widehat B_{kl}:=\lceil B_{kl}^{(1)}u_{kl}\rceil .
\]
\end{definition}

\begin{definition}[Divided groups]\label{def:pr_overlap_weights}
For $70\le i\le I_k$ put $U_i:=U(6379+i-k)$.
For $k+l>6448$ put $U^{(2)}(l):=(1-u_{kl})U(l)$ on $\mathcal J_k$
and $U^{(2)}(l):=U(l)$ otherwise.
Use $U^{(2)}(l)$ in place of $U(l)$ in $X_c$ and $X_{ks}^\circ$
after assigning the pieces. Keep the same prices per piece.
\end{definition}

\begin{definition}[Shared groups]\label{def:pr_shared_groups}
For $0\le j\le I_k$ form $U_j^\circ$ from $U_j$ by replacing each $U(l)$ by $u_{kl}U(l)$.
With Definition~\ref{def:pr_sharing} put
$Z_k^\star:=\sum_{l\in\mathcal I_k}G_{\nu_l j}(1-u_{kl})U(l)$
using the tests of Definition~\ref{def:pr_layer_prices}.
\end{definition}

\begin{definition}[Triple slices]\label{def:pr_triple_slices}
For $0\le i\le84$ use $\delta'_i$ from Definition~\ref{def:pr_shift_test}.
For $0\le v\le1$ put $t:=v\delta'_i$, $s(v):=5t/2$, $b(v):=0.2-2t$,
$w(v):=0.2+t/2$ and $c(v):=0.2-t/3$. Set
\[
 F_i(v):=\frac{1-s(v)^2(w(v)/4-s(v)/60)/c(v)^3}{b(v)w(v)^2}.
\]
\end{definition}

\begin{definition}[Triple prices]\label{def:pr_triple_prices}
For $v_n:=n/1000$ put $z_{irn}:=\xi Z_r-0.3+v_{n-1}\delta'_i/2$
using Definition~\ref{def:prime_new_lengths}. With $J$ from Definition~\ref{def:prime_alloc} set
\[
 P_{ir}:=J^{-1}\sum_{n=1}^{1000}
 \lceil J\cdot25(\delta'_i)^3(v_n^3-v_{n-1}^3)F_i(v_n)/(6z_{irn})\rceil.
\]
\end{definition}

\begin{definition}[Exterior multipliers]\label{def:prime_harmonic}
Use $Z_r$ and $\chi^\flat_{kr}$ of Definitions~\ref{def:prime_new_lengths}
and~\ref{def:pr_semi_prices}, with $\rho_{kr}$ from the latter. Take $\delta_{kr}^+$ from Definition~\ref{def:pr_slot_cost}.
With Definition~\ref{def:pr_additional_layers} put $\beta_k:=\beta$ and
\[
 a^{(1)}_{kr}:=\sum_{i=0}^{I_k}(H_i-H_{i+1})P_{ir},\qquad
 a_{kr}:=a^{(1)}_{kr}+\beta_k(\chi^\flat_{kr}+\delta_{kr}^+-\rho_{kr}).
\]
\end{definition}

\begin{definition}[Charges]\label{def:dhl33_cost}
In Definitions~\ref{def:prime_first}--\ref{def:pr_sharing} put $1/\gamma_{3478}:=0$,
$\omega_k:=(N_*^0/N_*)(1/\gamma_k-1/\gamma_{k+1})$,
$C_U(l):=J^{-1}\sum_{k=3191}^{3477}\lceil\omega_k \widehat B_{kl}\rceil$. For $3191\le r\le3477$ put
\[
 C_V(r):=J^{-1}\lceil J^2/\sum_{k\ge r}\lfloor J\omega_k/a_{kr}\rfloor\rceil,\qquad
 y_{kr}:=\frac{1/a_{kr}}{\sum_{i\ge r}\omega_i/a_{ir}}.
\]
Extend each price by zero off its intervals.
\end{definition}

\begin{definition}[Charged form]\label{def:prime_charged}
With Definitions~\ref{def:dhl33_insert} and~\ref{def:dhl33_cost} set
$Q_P(R,S):=2[R,S]_P-[R,R]_P$, $Q(R,S):=2(R,S)_x-\|R\|_x^2$ and
$Q_c(R,S):=Q(R,S)-(C_U R,R)_x-(C_V S,S)_x$.
\end{definition}

\begin{lemma}[Prime evaluation]\label{lem:prime_support}
$A_x\ge\alpha_*Q_\pi(U,V)-\beta_*[U,U]_\pi$. The arrays $U,V$ meet the individual inner and outer supports
of Definition~\ref{def:dist_support}.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:dhl33_progress}--\ref{def:dhl33_means} and~\ref{def:prime_charged}.
At $m_i$ prime, the local factor at each inserted prime $p$ is $1/(p-1)$ since
$p\le x^a<m_i$. Together with $b_1^{-1}$ this gives precisely the insertion measure.
By Definition~\ref{def:dhl33_matrix}, the first column of $E$ selects the empty list, so $d_j^\top z=y_j-v_j$.
Also $z^\top S_*z=2y_1y_2(b')^\top S b'=0$ by skew symmetry.
Thus $w_x\ge z^\top B_*^{\rm mat} z$ by Lemma~\ref{lem:dhl33_matrix}.
Since $F_C-W_C=P_C-T_C$ for $C=V,U$, on this event the two differences
are $D_i(V)$ and $D_i(V-U)$. Expanding the two squares and the square
of their difference and summing gives the assertion.

Lemma~\ref{lem:ext_prime_mass} bounds every insertion uniformly. A retained total is at most
the full total. Below $0.007$ Definition~\ref{def:ext_smalltest} imposes the tests at every deletion.
On $[y'_j,y'_{j+1})$ the retained tail is at most the full finer rounded length at $y'_j$,
which is bounded by the threshold at $y'_{j+1}$ by Definition~\ref{def:dhl33_round}.
The last such bound continues to hold above $0.049$ by monotonicity.
On the inner range the thresholds are unchanged, so $U$ also meets
the second support as required for the signed inner squares.
When using $b_\diamond$, removing either prime leaves at most
$0.143375$ at and above $0.03$, and below $0.03$ that floor
does not increase any threshold. If both primes remain, the floor
is still available since the total has not increased.
If the largest prime used for the long prime cutoff is removed at deletion,
the retained total is at most $Y-0.1005<0.2$.
It then meets the original outer cuts.
If a full root uses $b_+>0.212$ and a prime of length
at least $0.03$ is removed, the retained tail at $0.03$ is at most
$0.1715+y'_j-y'_j<0.2$ by the full cut at $y'_j$, since
the tails at $0.03$ and $y'_j$ agree and $0.272938-1.5y'_j<0.212$.
For $0.007\le y<0.03$ the ordinary threshold is above $0.2155$.
If no such length is removed the same floor remains available.
For $b_+=0.212$ and a deletion removing a prime of length
at least $0.0405$, the retained tail for $y\ge0.0405$ is
at most $0.212-0.0405<0.2$ by the full finer cut at $y'_{67}=0.0405$.
For $0.007\le y<0.0405$ the ordinary threshold is at least
$0.272938-1.5(0.0405)>0.212$. Hence loss of the third prime
leaves an ordinary outer root on the active range.
The inner thresholds imply the outer thresholds. Above $X$ we have $b_e=d_e=0$,
so $P_U$ vanishes. Since $X<3189d$,
this gives the supports in Definition~\ref{def:dist_support}.
\end{proof}

\begin{lemma}[Retained means]\label{lem:prime_mean}
For bounded retained arrays $R,S$, if $g_iP\in\mathcal E$ on their paired moduli for all $i$,
then $[R,S]_P=m(P)(R,S)_x+o(1)$ for the tests of Definition~\ref{def:ext_prime_lists}.
\end{lemma}
\begin{proof}
Use the auxiliary shift of Definition~\ref{def:dhl33_progress} and the progression of
Lemma~\ref{lem:dhl33_sample}. Append a unit coordinate to each retained root. The moduli and classes in Definition~\ref{def:ext_prime_moduli} then contain the
original ones with unchanged divisors, lengths and tails. Hence the absolute sums in
Definition~\ref{def:ext_prime_error} decrease on restriction. This restriction precedes
the normalizations of Definition~\ref{def:dhl33_insert}.

All primes dividing shift differences eventually lie in $W_0$. Thus at a selected prime
$p>w$ the retained classes are distinct units. In the two divisor sums there are at most
$3\cdot32$ choices of selected site and nonempty set of sides. The unselected constant
factors cost $O(b_1)$ per coordinate by Lemma~\ref{lem:ext_prime_mass}, canceling $b_1^{-64}$.
The remaining coefficient per modulus is bounded by a fixed divisor power.
The discrepancy bound absorbs $W_0b_1^{33}$, a logarithmic power.

At $p\nmid W_0m_i$ let $l_1,l_2,l_3$ be the unit means of one occurrence, a matched pair
and a pair at distinct sites, respectively.
We have
\[
 l_1=-1/(p-1)^2,\qquad l_2=1/(p-1)+(p-2)/(p-1)^3,\qquad
 l_3=-(p+1)/(p-1)^3 .
\]
The first step follows by counting one hit per site among $p-1$ units,
with value $-1$ on a hit and $1/(p-1)$ otherwise. At $p\mid m_i$ only constants
remain. The local absolute sum away from $W_0m_i$ is $1+32/(p-1)+O(p^{-2})$.
Its product is $O(b_1^{32})$ by Lemma~\ref{lem:ext_freq} at zero.
Keeping only empty states and matches of mass $1/(p-1)$ costs
$O(\sum_{p>w}p^{-2}+\sum_{p\mid m_i}1/p)=o(1)$ after normalization, by telescoping.
Indeed the lists have bounded length and each prime exceeds a fixed power of $x$.
The resulting roots coincide. The factor $W_0b_1/\varphi(W_0)=\log x$ gives
$m(P)$ by Lemma~\ref{lem:ext_prime_means} and approximation on the finitely many pieces.
This yields the claimed inner product.
\end{proof}

\begin{lemma}[Short and merged means]\label{lem:prime_list}
For inner pairs of length sum at most $0.52498$ the formula of Lemma~\ref{lem:prime_mean}
holds for $P$. Through $T_0$ it holds for $P-\ind_{S_0}\Phi_P$ on mixed pairs.
\end{lemma}
\begin{proof}
Use $P$ of Definition~\ref{def:ext_prime_lists}. On regular boxes use Lemmas~\ref{lem:dist_shortpairs}
and~\ref{lem:dist_merged} with Lemma~\ref{lem:prime_mean}. Each partition $\mathcal P$ of five positions contributes
the coefficient $(-1)^{5-|\mathcal P|}\prod_{B\in\mathcal P}(|B|-1)!$.
Constant comparisons are evaluated before approximation, using the prime convention
on one block. The remaining affine walls pull back to null walls.

Extend by zero to $\rho=0.07$ and set $y=\rho/2$.
Sum $\mu^2(u)\prod_{p\mid u}\lambda_{p,i}$ over $u\le x^y$ coprime to $W_0$
and divide by $b_1$. When $m_i$ has no prime factor below $x^\rho$,
this sum is $y+o(1)$ by Lemma~\ref{lem:ext_prime_mass}.
Multiply its square by $D_i(R)^2$.
The expansion has $x^{2(Y+y)+o(1)}$ terms and each congruence has counting error
$O(W_0/x)$ before logarithmic factors, so the total error is $o(1)$.
Under independent residues, one occurrence has zero mean, a match has mean
$1/(p-1)$ and any pattern involving distinct sites costs $O(p^{-2})$.
Indeed at most one site is hit and each occurs at most twice.
The product of the local bounds $1+33/(p-1)+O(p^{-2})$ costs $O(b_1^{33})$,
canceling $b_1^{33-2-64}$. Thus the rough second moment is bounded.

Approximate uniformly on the closures of the pieces by step functions retaining
the cuts. The merged error is at most $5!$ times the uniform error, by counting
permutations by cycles. Cauchy--Schwarz and the rough second moment now give both formulas.
\end{proof}

\begin{definition}[Marked squares]\label{def:prime_marked}
Let $B_*(m):=\sum_{v\mid m}c_v B_y^\circ(m/v)$ with Definition~\ref{def:ext_prime_squares}.
Use triples from Definition~\ref{def:ext_prime_signs} on the second support,
the pair cover on outer prefixes, or components from Definition~\ref{def:ext_prime_weights}
on their respective supports.
\end{definition}

\begin{lemma}[Marked averages]\label{lem:prime_marks}
For bounded $R$ in Definition~\ref{def:prime_marked},
$[R,R]_{B_*}=\|R\|_x^2\sum_v c_v/v+o(1)$.
\end{lemma}
\begin{proof}
Use the cutoffs of Definition~\ref{def:ext_prime_squares}.
Every marked prime exceeds $x^y$, so $B_y^\circ(m/v)=B_y^\circ(m)$ when $v\mid m$.
In its unsquared sum the coefficient at $u$ is bounded by $uH_x(y)/\varphi(u)$
with $H_x(y)$ the harmonic sum of Lemma~\ref{lem:ext_prime_mass}.
The two square divisors have at most three assignments per prime of their least
common multiple. The marked coefficients are bounded since the bin lists,
multipliers and numbers of slots are fixed. Thus the resulting divisor
coefficients are bounded by a fixed divisor power.

The triples have discrepancy by Lemma~\ref{lem:ext_prime_signed}. For the base weights
and the pair cover the divisor lengths are at most $0.552$ and $0.6034$.
Enlarge to squarefree moduli of exponent at most $\theta_*:=0.573210$.
For the additional marks in row $j$
use instead $\theta_*:=2K_jd+10\eta$, $\eta:=10^{-6}$, and divisor lengths at most
$2Y_j/10^4$. Both roots have length at most $K_jd$. The base terms also admit
the disjoint groups $A',T'$ of Definition~\ref{def:prime_groups}, since their lengths
are at least $3089d>0.23698$ and the inner support implies the outer one.

For original modulus $q$ set $Z:=x^{\theta_*}/q\ge x^{9\eta}$,
$r:=\lceil t(Z)/(1.5\eta)\rceil$. Take $r$ distinct primes outside $q$ in
$[(1-1/(2r))Z^{1/r},Z^{1/r}]$. Their products give $\gg Z/(\log x)^r$
enlargements of $q$ to $b\in[x^{\theta_*}/2,x^{\theta_*}]$ by the prime number
theorem, with $r$ bounded. Put $\theta:=t(b)$.
For an occurring prime length $u>2\eta$ let $C(u)$ be the total length at least $u$ in $b$.
We have
\[
 C(u)+u\le
 \begin{cases}
 0.52575&u\ge0.049,\\
 0.5481&u<0.049\text{ and at most one tail exceeds }0.2155,\\
 0.545876-2u&0.007\le u<0.049\text{ with two excesses},\\
 \theta_*-10\eta-2u&u<0.007\text{ with two excesses}.
 \end{cases}
\]
For $0.049\le u\le0.09475$ use $2(0.2155)+0.09475$.
Above $0.09475$ the tail on a shifted root is at most $0.211$,
since the higher pair floor loses the smaller length.
A root using $b_+>0.212$ loses a length of at least $0.041$
from its tail at $0.03$, which equals the tail at $y'_j$ and
is at most $0.2155$. Thus through $0.1$ use $2(0.212)+0.1$.
On $(0.1,0.103375]$ use $2(0.211)+0.103375$ since unshifted
roots have only one possible prime there or above.
Above $0.103375$ use $3(0.14825)$ by Lemma~\ref{lem:outer_two}.
When $0.046\le u<0.049$
both tails are at most $0.2155$ since $0.272938-1.5(0.046)<0.2155$.
Below $0.046$ use $0.2155+Y+0.046$ with at most one excess,
and add the two outer cuts of Lemma~\ref{lem:prime_support} otherwise.
Each bound is below $\theta$ since
$0.545876<0.5481<0.548252\le\theta_*$ and
$\theta\ge\theta_*-\eta$ eventually. Inserting the primes in increasing order therefore
covers $[0,\theta]$ by divisor lengths thickened on the right by $2\eta$.
In particular a divisor has length in $2\theta-1+[12,18]\eta$.

For the complementary smooth factor the length is at least $0.3966-o(1)$
or $1-2Y_j/10^4-o(1)$, respectively. Substitution of the five pairs gives
$0.548252<2K_jd+10\eta<0.592$ and $1-2Y_j/10^4>2(2K_jd+10\eta)-0.75+31\eta$.
Separate $g_i$ on each dyadic divisor range by integrating its derivative
in the rescaled divisor variable. This leaves smooth complementary weights
with bounded rescaled derivatives. Thus Lemma~\ref{lem:ext_prime_smooth} applies with
$\nu=6\eta$. Sum over unit lifts from $q$ to $b$. This restricts $m_i$
to be coprime to $b/q$, at cost $(x/q)x^{-\eta+o(1)}$ by counting multiples.
Append one independent uniform unit per prime. The absolute lift sum is bounded by
$Z$ times the expected maximum on the enlarged lists.
Averaging over enlargements costs a fixed logarithmic power and at most $\tau(b)$
choices of $q$, absorbed by the power saving. This gives $\mathcal E$.

Expand the retained sums as in Lemma~\ref{lem:prime_mean}. At a divisor $u$
the unit mean is zero if $(u,q)>1$, otherwise $x/(uq)+O(\tau(q)/\varphi(q))$
by inclusion and exclusion. The largest divisor exponent, including the triples,
is $0.6588815$, giving normalized error $x^{0.6588815-1+o(1)}$.
The main terms are the independent residue probabilities. Conditional on $v\mid m_i$,
repeat the local calculation of Lemma~\ref{lem:prime_list}. Removing all occurrences
at $p\mid v$ costs $O(\sum_{p\mid v}1/p)=o(1)$ uniformly.
A shared prime between retained and auxiliary matches costs $O((p-1)^{-2})$.
Consequently the matched auxiliary sum contributes $H_x(y)/(yb_1)=1+o(1)$.
Summing against $c_v/v$, of bounded total by the fixed prime bins or
Lemma~\ref{lem:ext_prime_triples}, proves the claim.
\end{proof}

\begin{definition}[Tail arrays]\label{def:prime_tail}
Let $V_{\rm in}$ be $V$ through interval $3190$.
Write $V_o:=V-V_{\rm in}$.
\end{definition}

\begin{definition}[Exterior indices for pairs]\label{def:extra_index}
An exterior root of interval $r$ uses the index
\[
 i(r):=\max(3425,\min(3460,r+32),r)
\]
if shifted, and $\max(3213,r)$ otherwise.
In exterior comparisons group
$V(r)$ by assigned index. Let $C'_V$ equal $C_V$ there and vanish elsewhere.
\end{definition}

\begin{definition}[Restricted arrays]\label{def:cross_arrays}
Write $U_b,V_b$ for restriction to the respective enlarged sets
of Definition~\ref{def:extra_balance}, and $U_g,V_g$ for their complements.
Apply the same subscripts to the interval restrictions of Definition~\ref{def:prime_tail}.
\end{definition}

\begin{lemma}[Exceptional inner square]\label{lem:prime_sign}
For every bounded retained array $R$ supported on the inner and second supports,
$[R,R]_E\le64498\cdot10^{-9}\|R\|_x^2+o(1)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:ext_prime_signmass} one has $0\le E\le F_+-F_-$.
Lemmas~\ref{lem:dist_signs} and~\ref{lem:prime_mean} give
$[R,R]_{F_+-F_-}=(e+f)\|R\|_x^2+o(1)$.
Now $e+f<(417+64081)10^{-9}$. Both support conditions hold for
restrictions of $U$ by the proof of Lemma~\ref{lem:prime_support}.
\end{proof}

\begin{definition}[Prefix]\label{def:prime_prefix}
For the groups of Definitions~\ref{def:prime_groups}--\ref{def:pr_last_groups} put
$Y_k:=\sum_{r=3191}^k y_{kr} V(r)$,
$W_{kr}:=y_{kr}^2\|V(r)\|_x^2$ and
$Z:=Z_k^\star+\sum_{c=186}^{190}F_{cj}^\dagger X_c^\dagger+\sum_s G_{sj}^{+}X_{ks}^{\circ}+\sum_c(F'_{cj}X_c^-+F_{cj}X_c^+)+\pi(A'+T')$ by Definitions~\ref{def:prime_revised} and~\ref{def:pr_integer_keys}.
Here $X_c^-,X_c^+$ partition $X_c$ at $l\le3179$ and $l\ge3180$ respectively.
Inside a site average each array denotes its retained divisor sum at that deletion.
\end{definition}

\subsection{The auxiliary square and mixed prices}\label{sec:auxiliary_square_prices}

\begin{definition}[Prime weights]\label{def:pr_parameters}
For $2\le j\le5$ put $y:=10^{-4}Y_j$ with Definition~\ref{def:ext_prime_squares}.
Divide the integers after $j$ in row $j$ of $W$ by $10^5$ to get
$\alpha,\delta$ and $\zeta_q$ for $\lceil100y\rceil\le q<\lceil200y\rceil$ in order.
Put $I_q:=[q/200,(q+1)/200)$.
\end{definition}

\begin{definition}[Harmonic integrals]\label{def:pr_harm}
In Definition~\ref{def:pr_parameters} put $J_q(v):=\int_{I_q}(v-t)_+\,\d t/t$,
$J_0(v):=v_+-\sum_qJ_q(v)$ and
$G_a(v):=J_0(v)+\sum_q\zeta_q^aJ_q(v)$ for $a=1,2$.
Set $N_f:=G_2(y)$.
\end{definition}

\begin{definition}[Weighted square]\label{def:pr_square}
For squarefree $s\le x^y$ coprime to $W_0$ set $f(s):=\zeta_q$ if
$t(p)\in I_q$ for some $p\mid s$, and $f(s):=1$ otherwise.
Use Definitions~\ref{def:pr_parameters}--\ref{def:pr_harm} and put
$B_f(m_i):=(N_fb_1^2)^{-1}(\sum_s f(s)\prod_{p\mid s}\lambda_{p,i})^2$.
\end{definition}

\begin{lemma}[Harmonic sums]\label{lem:pr_harmonic}
In Definition~\ref{def:pr_square}, $N_f>0$ and
$\sum_{s\le x^v}f(s)^a/\varphi(s)=b_1(G_a(v)+o(1))$ uniformly for $0\le v\le y$, $a=1,2$.
\end{lemma}
\begin{proof}
Two distinct primes of length at least $y/2$ have product greater than $x^y$.
Thus at most one prime determines $f(s)$.
The unweighted mass divided by $b_1$ is $v+o(1)$ uniformly up to $0.32$.
Indeed, as in the proof of Lemma~\ref{lem:ext_prime_mass}, convolve $1/n$ with
the multiplicative function $a_0$ whose nonzero entries at positive prime powers are
$-1/p$ at $p\le w$ and $a_0(p)=-a_0(p^2)=1/(p(p-1))$ at $p>w$.
The local factors give $\sum_n a_0(n)=\varphi(W_0)/W_0$.
Taking absolute values gives $\sum_n |a_0(n)|(1+\log n)\ll w(1+\log^2 w)=o(b_1)$
by bounding $\prod_{p\le w}(1+1/p)$ by $\prod_{2\le n\le w}(1+1/n)$.
The error on replacing the inner harmonic sum by $v\log x$ is bounded by this
absolute sum up to a constant, since $v\log x\le\log n$ on the omitted tail.

Fix a prime $p$ in bin $q$ of Definition~\ref{def:pr_parameters}.
Excluding a second occurrence of $p$ costs $O(1/p)$ in normalized mass by
factoring it out. The remaining factor thus contributes $(v-t(p))_++o(1)$.
Summing with weight $1/(p-1)$ gives $J_q(v)+o(1)$ by partial summation of
prime reciprocals, uniformly by monotonicity and a fixed fine subdivision.
Applying Definition~\ref{def:pr_harm} gives the asserted $G_a(v)$.
Moreover $J_0'(v)\ge1-\log 2$ for $0<v<y$ since all selected bins start
at or above $y/2$. Hence $N_f\ge J_0(y)>0$.
\end{proof}

\begin{lemma}[Weighted exterior mean]\label{lem:pr_exterior}
For $2\le j\le5$ and any bounded linear combination $R$ of $Y_k,A',T'$,
$[R,R]_{B_f}=\|R\|_x^2+o(1)$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:prime_prefix}. In Definition~\ref{def:pr_square} the two auxiliary divisors acquire factors bounded
by $\max(1,\max_q|\zeta_q|)^2$ in product.
The divisor expansion in Lemma~\ref{lem:prime_marks} therefore still costs a
fixed divisor power, with divisor length at most $2y$.
The inner roots used here have length at least $3089d>0.23698$ since
$6567-3477=3090$ and the special indices start at $3180$.
They meet the outer conditions by Lemma~\ref{lem:prime_support}.
Both parents have length at most $K_jd$. For $\eta:=10^{-6}$ and
$\theta_j:=2K_jd+10\eta$, the four pairs of Definition~\ref{def:ext_prime_squares}
give $1-2y>2\theta_j-0.75+308\eta$.
The enlargement and divisor construction in Lemma~\ref{lem:prime_marks}
therefore apply with $\theta_*=\theta_j$ and the smooth estimate of
Lemma~\ref{lem:ext_prime_smooth}. The unit mean error is $x^{2y-1+o(1)}$.

In the independent residue calculation take primes through $x^{0.32}$.
The product of the local absolute bounds over the $32$ retained sites and the
auxiliary site is $O(b_1^{33})$, as in Lemma~\ref{lem:prime_list}.
The two bounded factors may be taken outside the absolute sums for
mismatches and simultaneous matches, so these errors remain $o(1)$.
Equal auxiliary divisors give the factor
$(N_fb_1)^{-1}\sum_s f(s)^2/\varphi(s)=1+o(1)$
by Lemma~\ref{lem:pr_harmonic}. This leaves $\|R\|_x^2+o(1)$.
\end{proof}

\begin{definition}[Base shares]\label{def:pr_base}
In row one take $\alpha:=w_0$ and $\delta:=0$.
In rows two through five use Definition~\ref{def:pr_parameters}.
In Definition~\ref{def:ext_prime_weights} split the unmarked share $s_3$ at $0.276$
into $(1-\delta)s_3$ at $0.276$ and $\delta s_3$ on $B_f$, omitting the latter in row one.
Denote the new base shares by $\sigma_v$.
\end{definition}

\begin{definition}[Denominator]\label{def:pr_common}
Put $\lambda:=\alpha/\kappa$ and $\tau:=(1-\alpha)/(1-w_0)$.
For the components in Definitions~\ref{def:ext_prime_weights} and~\ref{def:pr_base}
set $B:=\sum_v t_v B_v$ with $t_v:=\lambda\sigma_v$ on the base
and $t_v:=\tau w_P/u(P)$ for each nonempty $P$ in Definition~\ref{def:rep_shares}.
\end{definition}

\begin{definition}[Prime values]\label{def:pr_mom}
Let $b'_v$ be the prime value of each base component in Definition~\ref{def:pr_base}.
Set $p_x:=\sum_v\sigma_v b'_v$ and $r_x:=\sum_v\sigma_v(b'_v)^2$.
Denote their limits by $p_*,r_*$, respectively.
\end{definition}

\begin{definition}[List denominator]\label{def:pr_limit}
In $B$ of Definition~\ref{def:pr_common} replace the original components by
Definition~\ref{def:pr_values} and $B_f$ by $K_f:=N_f^{-1}(\sum_I(-1)^{|I|}G_I)^2$
to obtain $K$. Put $G_I:=0$ if $v_I:=y-\sum_{i\in I}u_i\le0$.
Else use $\zeta_q v_I$ if a position of $I$ lies in $I_q$, and $G_1(v_I)$ otherwise.
\end{definition}

\begin{lemma}[Common lower bound]\label{lem:pr_positive}
On the lists of Definition~\ref{def:pr_values}, $B=K+o(1)$ uniformly and
$K\ge0.0699\lambda/125>0$. At primes $B=\lambda p_x$.
\end{lemma}
\begin{proof}
For the original components use Lemma~\ref{lem:ext_prime_den}.
In Definition~\ref{def:pr_square} fix the positions $I$ of primes common to $s$ and
$m_i$. Each contributes $-1$, while the remaining factors contribute their
reciprocal totients. Removing the at most $14$ list primes from the latter
sum costs $O(x^{-0.07})$ after normalization by Lemma~\ref{lem:pr_harmonic}.
If $v_I>0$ and a selected prime is present, no other selected prime can occur,
and the normalized sum is $\zeta_q v_I+o(1)$ before the sign.
Otherwise Lemma~\ref{lem:pr_harmonic} gives $G_1(v_I)+o(1)$ when $v_I\ge0$.
For $v_I<0$ the sum is zero. This gives $K_f+o(1)$ after squaring and hence
$K+o(1)$ by Definition~\ref{def:pr_limit}.
The unchanged share $1/125$ at $0.0699$ gives the lower bound.
All marked components vanish at sample primes, giving $B=\lambda p_x$
by Definition~\ref{def:pr_mom}.
\end{proof}

\begin{definition}[Logarithm bounds]\label{def:pr_logs}
For $0<v\le y$ take $l:=q/200$ and $h:=\min(v,(q+1)/200)$.
Use $J_q(v)=0$ for $h\le l$. Otherwise in $J_q(v)=v\log(h/l)-(h-l)$
use the alternating partial sums through degrees $22,23$ in $(h-l)/l$
as lower and upper bounds for $\log(h/l)$.
\end{definition}

\begin{lemma}[Terminal prices]\label{lem:pr_terminalbound}
The limits in Definition~\ref{def:pr_mom} exist and satisfy
$0<r_*<p_*$, $(p_*-r_*)/(\lambda p_*^2)\le D_{Aj}$ and $1/(4\lambda r_*)\le D_{Tj}$.
\end{lemma}
\begin{proof}
The four original unmarked components have prime limits
$0.0699,0.0999,0.2199,0.276$ by Lemma~\ref{lem:ext_prime_den}.
The split component has limit $G_1(y)^2/N_f$ by Lemma~\ref{lem:pr_harmonic}.
The other terms vanish at primes. Form both moments with the shares of
Definition~\ref{def:pr_base}. In Definition~\ref{def:pr_logs}, integration gives the formula
for $J_q$ and $0<(h-l)/l\le1/30$ gives the stated bounds.
Apply interval arithmetic termwise in Definition~\ref{def:pr_harm}, using each
lower endpoint for a positive coefficient in a lower bound, and the upper
endpoint for a negative coefficient. Reverse these choices for upper bounds.

For $2\le j\le5$ the resulting intervals $[p_-,p_+]$ and $[r_-,r_+]$ satisfy
$0<r_-\le r_+<p_-\le p_+$ by rational comparison.
Rounding $(p_+-r_-)/(\lambda p_-^2)$ and $1/(4\lambda r_-)$ up in units
of $10^{-8}$ gives $D_{Aj},D_{Tj}$. In row one all nonzero prime limits are in $(0,1)$.
Substitution for the unsplit shares gives $0<r_*<p_*$ and upper bounds
$2.69868/w_0$ and $3.37977/w_0$ before rounding.
Rounding these bounds up gives the first pair of prices.
\end{proof}

\begin{definition}[Cell intervals]\label{def:pr_intervals}
For $I$ of Definition~\ref{def:pr_limit} put $s:=\sum_{i\in I}q_i$ and $k:=|I|$.
Enclose $(v_I)_+$ by $[(y-(s+k)/200)_+,(y-s/200)_+]$.
At the prime use only $I=\emptyset$. Enclose $G_I$ by interval arithmetic
using Definition~\ref{def:pr_logs} and monotonicity of $J_q,J_0$.
\end{definition}

\begin{definition}[Cell square]\label{def:pr_lowerf}
Round both endpoints of each signed interval $(-1)^{|I|}G_I$ of
Definition~\ref{def:pr_intervals} outwards in units of $10^{-24}$.
Let $t_f$ be the squared distance of the sum interval from zero
divided by the upper bound for $N_f$ of Definition~\ref{def:pr_logs}.
\end{definition}

\begin{definition}[Rounding]\label{def:pr_rounding}
Use $\lfloor\cdot\rfloor_J,\lceil\cdot\rceil_J$ for rounding down and up in units of
$1/J$ with $J=10^{20}$. In Definition~\ref{def:pr_cells} use $t_y:=y^2$ at the prime.
Put $C_3:=s_3t_{0.276}/0.276$ and $K_-:=(K_0-\lceil C_3\rceil_J)_+$.
\end{definition}

\begin{definition}[Lower denominators]\label{def:pr_lower}
In row one use $K^\flat:=\lfloor\lambda K_0\rfloor_J+L_j$.
In rows two through five use Definitions~\ref{def:pr_common} and~\ref{def:pr_lowerf}--\ref{def:pr_rounding} to set
$K^\flat:=\lfloor\lambda K_-\rfloor_J+\lfloor\lambda(1-\delta)C_3\rfloor_J+
\lfloor\lambda\delta s_3t_f\rfloor_J+\lfloor\tau L_j\rfloor_J$.
\end{definition}

\begin{lemma}[Lower bounds on cells]\label{lem:pr_lowerbound}
On each cell of Definition~\ref{def:pr_cells}, $0<K^\flat\le K$.
\end{lemma}
\begin{proof}
Each summand of Definition~\ref{def:pr_limit} with $s\ge200y$ vanishes.
In particular $k\ge5$ gives zero since every bin is at least $14$.
Otherwise at most one selected bin occurs and it must be the largest.
The bounds in Definition~\ref{def:pr_intervals} follow by adding the $k$ bin intervals.
Both $J_0$ and $J_q$ are nondecreasing by Lemma~\ref{lem:pr_harmonic} and
Definition~\ref{def:pr_harm}. For $J_0$ evaluate $v-\sum_qJ_q(v)$ at each endpoint
using Definition~\ref{def:pr_logs}, then take the lower bound at the left and the
upper bound at the right. For each negative $\zeta_q$ reverse interval endpoints
when multiplying. This encloses the signed sum, so Definition~\ref{def:pr_lowerf}
gives $0\le t_f\le K_f$.

Lemma~\ref{lem:ext_prime_cells} bounds the original squares from below by $t_y$.
In $K_0$ the cutoff $0.276$ occurs only for the unmarked component by
Definition~\ref{def:ext_prime_weights}. Its contribution before rounding is exactly
$C_3$. Thus subtracting $\lceil C_3\rceil_J$ from $K_0$ gives a lower bound for
the other base terms, whether rounding down per cutoff or once for the sum
at the prime. These terms are nonnegative, so $K_-$ is also a lower bound.
Restoring the retained part of $C_3$ and scaling the remaining contributions
as in Definition~\ref{def:pr_common} proves the upper inequality.
The share $1/125$ gives $0.0699/125$ before rounding in the unsplit base since
all list lengths exceed $0.0699$. Even after two errors of $1/J$ before
multiplication by $\lambda>0.01$ and one afterwards, this is positive.
\end{proof}

\begin{lemma}[Mixed prices]\label{lem:pr_cellbound}
For every active pair $(c,j)$,
$m(F_{cj}^2/K)\le D_{cj}$ with $F_{cj}$ of Definition~\ref{def:prime_revised}.
\end{lemma}
\begin{proof}
In Definition~\ref{def:pr_cells} add the prime with mass one.
For $2\le n\le\lfloor199/(200-c)\rfloor$ enumerate nondecreasing
$q_1,\ldots,q_n\ge200-c$ with $1\le h<n$.
Discard lists with complementary subsets both of bin sum at least $A_c$,
or with a subset of $k$ positions of bin sum in $[A_c,200-A_c-k]$.
For each remaining cell use $W$ of Definition~\ref{def:pr_cells}.
These cells cover up to null sets by Lemma~\ref{lem:ext_prime_cells}.

To compute $F_{cj}$, test low subsets by bin sum below $A_c$.
For a possible marked deletion in a subset it suffices to test the largest
eligible bin, since its removal leaves the smallest sum.
For a distinguished singleton count the splits of the remaining positions into
two nonempty low blocks by placing the first remaining position in the first block.
For the extra key at $c=171,172$, count ordered disjoint nonempty low subsets
with nonempty low complement and divide by six to get $P_3$.
For triples with sorted bins $p,q,r$ test $q+r<A_c\le p+q+r$.
Together with the alternating low count including the empty set this computes
the extra key of Definition~\ref{def:prime_revised}. At the prime only the
empty subset and the alternating low count contribute to the keys.
All these counts are constant on the cell by Lemma~\ref{lem:ext_prime_cells}.

Use $K^\flat$ of Definition~\ref{def:pr_lower}, including the prime in the sum.
We have
\[
 H_{cj}:=\sum_{\mathbf q}\lceil10^{18}W F_{cj}^2/K^\flat\rceil,
 \qquad
 10^8D_{cj}=\lceil H_{cj}/10^{10}\rceil .
\]
The first rounding bounds each contribution in units of $10^{-18}$ by
Lemmas~\ref{lem:ext_prime_cells} and~\ref{lem:pr_lowerbound}. The second rounds the sum
up in units of $10^{-8}$, giving $D_{cj}$. The counts total $637599$.
\end{proof}

\begin{definition}[Fractional positions]\label{def:pr_positions}
In Definition~\ref{def:pr_cells} put
$x_i:=200u_i-q_i$, so $0\le x_i\le1$ and $\sum_i x_i=h$.
For $I$ of size $k$ put $s:=\sum_{i\in I}q_i$, $w:=y-s/200$,
$d_I:=k/200$, $X_I:=\sum_{i\in I}x_i$.
Use $h:=0$ on the empty list representing the prime.
In the split term omit $I$ with $w\le0$.
\end{definition}

\begin{definition}[Endpoint values]\label{def:pr_endpoints}
Set $g_I(v):=\zeta_q v_+$ if $I$ contains a selected bin $q$,
and $g_I(v):=G_1(v_+)$ otherwise.
Define $a_I,b_I$ as the lower bounds for $g_I(w),g_I(w-d_I)$,
respectively, using Definition~\ref{def:pr_logs} in
$G_1(v)=v+\sum_q(\zeta_q-1)J_q(v)$ for $v\ge0$.
Use exact values for the selected bin.
\end{definition}

\begin{definition}[Affine bounds]\label{def:pr_affine}
Put $P:=10^{12}$ and use $[v]_\downarrow,[v]_\uparrow$ for rounding
outwards to the lower and upper multiples of $1/P$.
For $\epsilon:=(-1)^k$ put
$A_I:=[\epsilon a_I]_\downarrow$,
$C_I:=[\epsilon(b_I-a_I)/k]_\downarrow$, taking $C_\emptyset:=0$.
Set $T:=\sum_I(A_I+C_IX_I)$.
\end{definition}

\begin{definition}[Remainders]\label{def:pr_remainders}
If $w<d_I$ put $R_I:=\gamma w(d_I-w)/d_I$ with
$\gamma:=|\zeta_q|$ in the selected case and $\gamma:=1$ otherwise.
If $w\ge d_I$ put $R_I:=0$ in the selected case and $R_I:=10d_I^2/8$ otherwise.
Put $E:=\sum_I([R_I+\delta_I]_\uparrow+(k+1)/P)$, where
$\delta_I:=0$ in the selected case and $10^{-16}$ otherwise.
\end{definition}

\begin{lemma}[Coupled cell bound]\label{lem:pr_coupled}
Let $l,u$ be the minimum and maximum of $T$ on the box slice
of Definition~\ref{def:pr_positions}. Then
$|\sum_I(-1)^{|I|}G_I-T|\le E$ at each point of the slice and
$\sum_I(-1)^{|I|}G_I\in[l-E,u+E]$.
\end{lemma}
\begin{proof}
The summand before its sign is $g_I(w-X_I/200)$.
For $0<w<d_I$ the interval crosses zero. Here $k\le4$ since $q_i\ge14$
and $y\le0.32$. Thus $w<0.02$ and no selected harmonic interval
contributes to $G_1$ there. Interpolating $v_+$ between $w-d_I$ and
$w$ incurs its largest error at zero, namely $w(d_I-w)/d_I$.
This proves the first bound, including the absolute multiplier.

On a nonnegative interval the selected function is linear.
For $G_1$, the derivative is continuous from the right at zero and
continuous at every bin boundary. On each open bin $I_q$ its second
derivative is $(\zeta_q-1)/v$ and off the bins it is zero.
Since $200|\zeta_q-1|\le10q$ by integer comparison, the derivative is
$10$-Lipschitz. The chord error is therefore at most $10d_I^2/8$
by integrating the derivative or by convexity after adding and
subtracting quadratics.

At the endpoints the gap in the logarithm bounds is at most
$30^{-23}/23$. Summing over at most $32$ bins gives error below
$10^{-16}$ in either unselected endpoint. The interpolant is a convex
combination of the endpoints. Rounding $A_I,C_I$ costs at most
$(k+1)/P$ since $0\le X_I\le k$. Summing gives the pointwise bound.
Taking the extrema of $T$ gives the interval.
To obtain $l,u$, add to the constant of $T$ the sums of its $h$
smallest and $h$ largest coefficients, respectively. Indeed shifting
mass towards a smaller coefficient cannot increase the value.
\end{proof}

\begin{definition}[Split contribution]\label{def:pr_split_bound}
Sum the signed intervals of Definition~\ref{def:pr_intervals}, rounding
each signed interval outwards in units of $1/P$. Intersect the sum with
$[l-E,u+E]$. Let $t$ be the distance of this intersection from zero.
For the upper bound $N_+$ of $y+\sum_q(\zeta_q^2-1)J_q(y)$ from Definition~\ref{def:pr_logs}
put $b:=[\lambda\delta s_3/N_+]_\downarrow$ and
$K_f':=[[bt]_\downarrow t]_\downarrow$.
\end{definition}

\begin{definition}[Other contributions]\label{def:pr_other_bound}
For each remaining component $v$ of Definition~\ref{def:pr_common}
with cutoff $y_v$, sum over unordered choices of positions bearing
its bins. For each choice use the multiplier
$M_v:=\prod_{a\ {\rm marked}}a\prod_q m_q!$
with bin multiplicities $m_q$ of the mark list, including one empty choice
of multiplier one for unmarked terms.
Set $K':=K_f'+[\sum [t_v M_v/y_v]_\downarrow t_{y_v}]_\downarrow$.
\end{definition}

\begin{definition}[Bin slices]\label{def:dhl33_slices}
For a composite cell of Definition~\ref{def:pr_cells} put $x_i:=200u_i-q_i$.
Use the slice $\sum_i x_i=h$ in $[0,1]^n$ with volume
$(n-1)!\d x_1\cdots\d x_{n-1}$. For a subset $J$ put $s_J:=\sum_{i\in J}q_i$.
Impose the constraints $x_J:=\sum_{i\in J}x_i<t_J$ with
$t_J:=c/2-s_J$ for nonempty proper $J$ with $s_J<A_c$.
Let $m_v$ be the multiplicity of bin $v$.
\end{definition}

\begin{definition}[One constraint]\label{def:dhl33_slice_one}
Put $V_n(h):=\sum_{i=0}^n(-1)^i\binom ni(h-i)_+^{n-1}$.
For $1\le k<n$ put
\[
 B_n(h,k,t):=\sum_{i=0}^k\sum_{j=0}^{n-k}(-1)^{i+j}\binom ki\binom{n-k}j
 \sum_{l=k}^{n-1}\binom{n-1}l z^l(H-z)^{n-1-l},
\]
where $H:=(h-i-j)_+$, $z:=\min(H,(t-i)_+)$ and $0^0:=1$.
\end{definition}

\begin{lemma}[Slice subdivision]\label{lem:dhl33_slice_subdivision}
An upper bound $U$ on the constrained volume in Definition~\ref{def:dhl33_slices}
is the minimum of $V_n(h)$ and any of the $B_n(h,|J|,t_J)$.
One may also take the minimum with $2^{1-n}$ times the sum of upper
bounds over $b\in\{0,1\}^n$ at height $2h-\sum_i b_i$ with
thresholds $2t_J-\sum_{i\in J}b_i$. This procedure may be iterated.
\end{lemma}
\begin{proof}
The unrestricted nonnegative simplex slice of height $H$ has volume $H^{n-1}$.
With the sum of $k$ selected coordinates below $z\in[0,H]$, its volume is
\[
 \frac{(n-1)!}{(k-1)!(n-k-1)!}
 \int_0^z t^{k-1}(H-t)^{n-k-1}\d t
 =\sum_{l=k}^{n-1}\binom{n-1}l z^l(H-z)^{n-1-l}.
\]
The integral follows by splitting the two groups at their totals.
The equality follows by differentiation in $z$ and evaluation at zero.
Impose the unit upper bounds by inclusion and exclusion, translating
$i$ selected and $j$ other coordinates by one. This gives
$B_n(h,k,t_J)$ for one constraint and $V_n(h)$ without a constraint.
For subdivision put $b_i:=\lfloor2x_i\rfloor$ off the null walls.
The change to $2x_i-b_i$ gives the stated height and thresholds and
scales volume by $2^{n-1}$.
\end{proof}

\begin{lemma}[Restricted cell mass]\label{lem:dhl33_slice_mass}
With $V:=V_n(h)$, $0\le U\le V$ from Lemma~\ref{lem:dhl33_slice_subdivision}
and $a_i:=h/(n(q_i+1))$, put $H:=1-\sum_i a_i+\sum_{i<j}a_i a_j$.
The retained mass of the cell is at most
\[
 W':=\frac{200\min(U,VH-(V-U)(1-h/q_1))}
 {(n-1)!\prod_i q_i\prod_v m_v!}.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:ext_prime_cells}, the low subsets satisfy the constraints
of Definition~\ref{def:dhl33_slices}. The list measure of Definition~\ref{def:ext_prime_lists}
in the new coordinates has density $200/\prod_i(q_i+x_i)$ relative to
$\d x_1\cdots\d x_{n-1}$ in sorted order. The constraints and density
are invariant under permutations within equal bins, so integrating on the
unsorted constrained slice and dividing by $\prod_v m_v!$ gives an upper bound.

Put $f:=\prod_i q_i/(q_i+x_i)$ and $z_i:=x_i/(q_i+1)$. We have $f\le1$ and
\[
 0<1-h/q_1\le f\le\prod_i(1-z_i)\le
 1-\sum_i z_i+\sum_{i<j}z_i z_j,
\]
where the first step uses $h<n\le14\le q_1$, the second follows by the
union bound with probabilities $x_i/(q_i+x_i)$, the third uses $x_i\le1$,
and the last is the two-term inclusion and exclusion bound.
On the full slice the mean of $x_i$ is $h/n$ and that of
$x_i x_j$ is at most $h^2/n^2$ for $i\ne j$
by symmetry and $\sum_i x_i^2\ge h^2/n$.
Hence the full integral is at most $VH$. Removing the excluded volume
subtracts at least $(V-U)(1-h/q_1)$. The bound $f\le1$ also gives $U$.
\end{proof}

\begin{definition}[Cell volumes]\label{def:pr_volume}
For $n\le7$ use six subdivisions in
Lemma~\ref{lem:dhl33_slice_subdivision}, using the minimum over the full volume
and all single constraints at the leaves. Discard heights outside $(0,n)$.
For $n>7$ take no subdivisions and use just the constraints with $s_J=A_c-1$
in that minimum. Denote the resulting upper bound by $U$.
Put $f_0:=1-h/q_1$, $W_0':=\min(U,VH-(V-U)f_0)$ as in Lemma~\ref{lem:dhl33_slice_mass}.
\end{definition}

\begin{definition}[Affine bounds for the other terms]\label{def:pr_unsplit}
For a component of Definition~\ref{def:pr_other_bound} write $r:=10000y_v-50s$.
Use zero for $(r-50X_I)_+$ when $r\le0$ and the exact affine expression when $r\ge50k$.
Otherwise take the upper chord $r-rX_I/k$ and the lower bound $r-50X_I$
if $rn\ge50kh$, zero otherwise. Sum with signs, reversing bounds for negative signs,
and divide by $10000$ to obtain affine bounds $L_v,H_v$ for $T_{y_v}$.
\end{definition}

\begin{definition}[Increments on the slice]\label{def:pr_increment}
Take extrema and means on the full slice of Definition~\ref{def:dhl33_slices}.
For each choice in Definition~\ref{def:pr_other_bound} set $t_v':=\max(0,\min L_v,-\max H_v)$.
Take $Z_v:=L_v$ if $t_v'=\min L_v>0$, $Z_v:=-H_v$ if $t_v'=-\max H_v>0$,
and zero otherwise. Put
\[
 z:=\sum_v 2[t_v M_v/y_v]_\downarrow t_v'(Z_v-t_v').
\]
\end{definition}

\begin{definition}[Increment of the split term]\label{def:pr_increment_split}
Use $T,l,u,E$ of Lemma~\ref{lem:pr_coupled} and $b,t$ of Definition~\ref{def:pr_split_bound}.
Write $\bar T$ for the full slice mean. Put
$z_+:=(\max(u,-l)-E-t)_+$ and $z_-:=(|\bar T|-E-t)_+$.
In row one set $b,t,z_+,z_-$ and $K_f'$ to zero.
\end{definition}

\begin{definition}[Two bounds for the increment]\label{def:pr_z}
Writing bars for means over the full slice, put
\[
 X_*:=[\sum_v \max z_v]_\uparrow+[[2bt]_\uparrow z_+]_\uparrow,\qquad
 S_*:=[n\bar z]_\downarrow+[[2bt]_\downarrow n z_-]_\downarrow,
\]
where $z_v$ denotes the summand of $z$ in Definition~\ref{def:pr_increment}.
Set $K'$ as in Definition~\ref{def:pr_other_bound} using $t_{y_v}:=(t_v')^2$.
At the prime use $t_{y_v}:=y_v^2$ instead.
\end{definition}

\begin{lemma}[Integrated reciprocal]\label{lem:pr_reciprocal}
On a composite cell the integral of $1/K$ in the retained list measure is at most
\[
 R_*:=\frac{200}{K'(n-1)!\prod_iq_i\prod_v m_v!}
 (W_0'-f_0\frac{(VS_*/n-(V-U)X_*)_+}{K'+X_*}).
\]
At the prime use $R_*:=1/K'$.
\end{lemma}
\begin{proof}
Every assigned prime is longer than $y_v$, so removing it from the cofactor
does not change $T_{y_v}$. The factors of $M_v$ count the ordered assignments
and their slot multipliers. The bounds in Definition~\ref{def:pr_unsplit} follow
from convexity of the positive part and the two affine minorants.
Consequently $T_{y_v}^2\ge(t_v')^2+2t_v'(Z_v-t_v')$ by completing the square.
The contribution of all these components is at least $K'-K_f'+z$.
In particular $K'>0$ by the unmarked component at $0.0699$ after rounding.

On split rows let $Y_f:=\sum_I(-1)^{|I|}G_I$. The signed intervals and
Lemma~\ref{lem:pr_coupled} give $|Y_f|\ge t$ and $|Y_f|\ge |T|-E$.
Put $z_f:=2bt(|T|-E-t)_+$ there and zero in row one.
Then the split component contributes at least $K_f'+z_f$ by
$bY_f^2\ge bt^2+2bt(|Y_f|-t)$.
On the full slice $0\le z_f\le2btz_+$ and $\bar z_f\ge2btz_-$
by convexity. With $Z:=z+z_f$ we thus have $K\ge K'+Z$
on the retained set, $0\le Z\le X_*$ everywhere and $n\bar Z\ge S_*$.
At the prime the constant lower bound $K\ge K'$ suffices.

Write $C$ for the constrained slice of Definition~\ref{def:dhl33_slices}
and $u_0$ for its volume. Use $f$ of Lemma~\ref{lem:dhl33_slice_mass}.
By nonnegativity we can bound the retained integral on the unsorted slice
by integrating $f/(K'+Z)$ over $C$, with the prefactor
$200/((n-1)!\prod_i q_i\prod_v m_v!)$.
The same permutation symmetry holds for the cell bounds. We have
\[
\begin{aligned}
 \int_C\frac{fK'}{K'+Z}
 &\le\int_C f-\frac{f_0}{K'+X_*}\int_C Z\\
 &\le\min(u_0,VH-(V-u_0)f_0)
 -\frac{f_0}{K'+X_*}(VS_*/n-(V-u_0)X_*)_+ .
\end{aligned}
\]
The first step follows by subtracting $fZ/(K'+Z)$ from $f$ and using $f\ge f_0$.
The second follows from the two bounds on the integral of $f$ in
Lemma~\ref{lem:dhl33_slice_mass} and the cost at most $(V-u_0)X_*$
of removing the complement from the integral of $Z$.
The minimum has slopes at least $f_0$, while the subtracted term has slopes
at most $f_0X_* /(K'+X_*)$. Increasing $u_0$ to $U$ proves the result.
\end{proof}

\begin{lemma}[Integrated mixed costs]\label{lem:pr_better_cells}
For each active pair of Definition~\ref{def:pr_price_sums}, $m(F_{cj}^2/K)\le D'_{cj}$.
\end{lemma}
\begin{proof}
Enumerate the same cells and integers $10^9F_{cj}$ as in Lemma~\ref{lem:pr_cellbound}.
Use Definition~\ref{def:pr_volume}. For any affine function take its mean by setting
each $x_i=h/n$ by symmetry. Compute the two extrema by the ordered coefficients
as in Lemma~\ref{lem:pr_coupled}. For each unordered assignment retain the multiplicity
in Definition~\ref{def:pr_other_bound}. Sum $\lceil10^{18}R_* F_{cj}^2\rceil$
over the cells including the prime. Divide by $10^{10}$ and round up to obtain
$10^8D'_{cj}$. This is an upper bound by Lemma~\ref{lem:pr_reciprocal}
since $F_{cj}$ is constant on the retained part of each cell.
\end{proof}

\subsection{Dispersion in arithmetic progressions}\label{sec:disp_progression}

\begin{definition}[Dispersion conventions]\label{def:disp_conventions}
Use $t,\eta$ of Definition~\ref{def:dist_external} and the notation of
Definitions~\ref{def:tr_scale} and~\ref{def:tr_chars}. Use modular division in residue classes.
Put $\widehat\psi(y):=\int_{\mathbb R}\psi(t)e_1(-yt)\,\d t$.
Fix a compact interval $I\subset(0,\infty)$.
\end{definition}

\begin{definition}[Progression block]\label{def:disp_progression}
Take $MN\asymp x$, $x^{c_0}\le N\ll x^{1/2}$ for fixed $c_0>0$.
Take squarefree $B\asymp x^\theta\ll x$ with one split $B=rs_0$,
$r\asymp R:=x^\sigma$ and coherent units $a_p$ at the primes.
Let $a_b$ be their common lift modulo any squarefree $b$.
\end{definition}

\begin{definition}[Bilinear coefficients]\label{def:disp_coeff}
Take $\alpha,\beta$ supported on $MI,NI$, independent of $B$, of size at most
$(\tau(\cdot)\log x)^C$ for fixed $C$. Require property S of
Definition~\ref{def:dist_external} for $\beta$.
Take $|\lambda_B|\le(\log x)^C$ with $\lambda_B=0$ off the block.
\end{definition}

\begin{definition}[Progression discrepancy]\label{def:disp_progression_discrepancy}
In Definitions~\ref{def:disp_progression} and~\ref{def:disp_coeff} put
\[
 \mathcal D:=\sum_{B,m,n}\lambda_B\alpha(m)\beta(n)
 (1_{mn\equiv a_B\bmod B}-1_{(mn,B)=1}/\varphi(B)).
\]
\end{definition}
\begin{definition}[Conductor ranges]\label{def:disp_cond}
In Definition~\ref{def:disp_progression_discrepancy}, let $f$ be the conductor on $s_0$ and $E:=s_0/f$.
Put $\xi:=10^{-8}$. Denote the parts $f\le x^\xi$ and $f>x^\xi$
by $\mathcal D_-$ and $\mathcal D_+$, respectively.
\end{definition}

\begin{lemma}[Small complementary conductor]\label{lem:disp_small}
In Definitions~\ref{def:disp_progression}--\ref{def:disp_cond}, if
$\sigma+\xi\le1/2-0.97\eta$, then $\mathcal D_-\ll_A x(\log x)^{-A}$ for every $A>0$.
\end{lemma}
\begin{proof}
Put $\Lambda:=\log x$. Orthogonality at $B$ removes just the principal
character. Each surviving character has primitive conductor $y>1$,
with $f=(y,s_0)$ and $b:=B/y$. Thus $y\ll Rx^\xi$ in $\mathcal D_-$.
The induced character is $\chi(t)1_{(t,b)=1}$ with $\chi$ primitive
modulo $y$. Put
$A_b(\chi):=\sum_m\alpha(m)1_{(m,b)=1}\chi(m)$ and define
$B_b(\chi)$ similarly with $\beta$. The factor outside their product
is $\lambda_B\bar\chi(a_B)/(\varphi(b)\varphi(y))$.
Each $(b,y)$ occurs at most once because $B$ has one chosen split.

For every fixed $k\ge0$ one has
$\sum_{t\le X}\tau(t)^k\ll_k X(\log(2X))^{O_k(1)}$.
Indeed for integral $k$ one can majorize $\tau^k$ by the
$2^k$-fold divisor function. At each prime a choice of $k$ exponents
in $[0,e]$ determines the counts of the subsets of indices whose
exponents reach each of the $e$ positive levels. These counts recover
the exponents. Summing over the first $2^k-1$ factors gives the
assertion, with larger integral $k$ sufficient for real $k$.
Partial summation and $t/\varphi(t)\le\tau(t)$ bound
$\sum_{t\ll x}\tau(t)^k/\varphi(t)$ by a fixed power of $\Lambda$.

Choose $K$ large in terms of $A,C$ and first take $y\le\Lambda^K$.
The mean term in property S cancels on summing against $\chi$ over
the units modulo $y$. Hence
$|B_b(\chi)|\ll_H\varphi(y)\tau(by)^{C_1}N\Lambda^{-H}$
for fixed $C_1$ and arbitrary $H$.
The bound $|A_b(\chi)|\ll M\Lambda^{O_C(1)}$, the preceding harmonic
estimate and at most $\varphi(y)$ characters at $y$ give
$\ll x\Lambda^{-H+O_{K,C,C_1}(1)}$ in total. Choose $H$ last.

For $y>\Lambda^K$ fix $b$ and restrict to $y\asymp Y$. Up to fixed
powers of $\Lambda$, the absolute contribution divided by $x/\varphi(b)$
is at most
\[
 \frac{\sqrt{(M+Y^2)(N+Y^2)}}{Y\sqrt{MN}}
 \le \frac1Y+\frac1{\sqrt M}+\frac1{\sqrt N}+\frac Y{\sqrt x}.
\]
The bound before the inequality follows by Cauchy--Schwarz over
$(y,\chi)$, Lemma~\ref{lem:pr_sieve} on $O_I(1)$ dyadic pieces of each masked sequence,
and the divisor moments. The dyadic split here comes after the use of
property S at the smaller conductors. The inequality follows from
$\sqrt{t+Y^2}\le\sqrt t+Y$. The last three terms save fixed powers
by the bounds for $N$ and $Rx^\xi$. The first saves $\Lambda^{-K}$
up to a constant. Summing over $Y$ and $b$ therefore gives the claimed
bound on $\mathcal D_-$.
\end{proof}

\begin{definition}[Primitive kernel]\label{def:disp_kernel}
For squarefree $f$ put
$D_f(t):=\prod_{p\mid f}(1_{t\equiv a_p\bmod p}-1_{p\nmid t}/(p-1))$.
For fixed $E$ put $\beta_E(n):=\beta(n)1_{(n,E)=1}$.
Let $\lambda_{r,f}$ be $\lambda_{rEf}$ for the chosen split $(r,Ef)$
with $f>x^\xi$ and zero otherwise.
\end{definition}

\begin{definition}[Dispersion square]\label{def:disp_square}
Fix a nonnegative smooth $\psi$ of compact support in $(0,\infty)$ majorizing $1$ on $I$. Put
\[
 \mathcal B_E:=\frac R{MN^2}\sum_{r\asymp R,m}\psi(m/M)
 |\sum_{f,n}\lambda_{r,f}\beta_E(n)1_{mn\equiv a_r\bmod r} D_f(mn)|^2.
\]
\end{definition}

\begin{lemma}[First Cauchy inequality]\label{lem:disp_first}
In Definition~\ref{def:disp_square}, $|\mathcal D_+|/x\preccurlyeq\sum_E\sqrt{\mathcal B_E}/\varphi(E)$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:disp_kernel}, at each prime dividing $f$ subtract the principal character from
character orthogonality. Their product gives
$D_f(t)=\varphi(f)^{-1}\sum_{\chi\bmod f}^*\bar\chi(a_f)\chi(t)$.
The conductor $f>x^\xi$ already rules out the principal character at
$B$. Summing all characters at $r$ restores the congruence modulo $r$.
The principal character at $E$ gives the two coprimality indicators
and $1/\varphi(E)$. At fixed $E$ the inner sum of
Definition~\ref{def:disp_square} is thus multiplied by
$\alpha(m)1_{(m,E)=1}/\varphi(E)$ and summed over $r,m$.
Cauchy--Schwarz over $r,m$ bounds the first norm by
$\preccurlyeq\sqrt{RM}$, absorbing the indicator at $m$.
The other norm is at most $\sqrt{MN^2\mathcal B_E/R}$ by the
choice of $\psi$. Multiplying and using $MN\asymp x$ proves the claim.
\end{proof}

\subsection{The first square}\label{sec:disp_first}
\begin{definition}[Paired variables]\label{def:disp_pairs}
In the expansion of $\mathcal B_E$ take $n_1:=n$ and
$n_2:=n'=n+\ell r$ with $\ell\in\mathbb Z$, where the second copy is
conjugated. Put $F:=x^{\theta-\sigma}/E$, $g:=(f_1,f_2)$
and $D_*:=r[f_1,f_2]$, with brackets denoting least common multiple.
\end{definition}

\begin{lemma}[Diagonal]\label{lem:disp_diag}
If $2\theta-\sigma\le1$, the contribution of $\ell=0$
in Definition~\ref{def:disp_pairs} is $\preccurlyeq R/N$ in absolute value.
\end{lemma}
\begin{proof}
Since $t(D_*)\le 2\theta-\sigma+O(1/\log x)$, the hypothesis gives $D_*\ll x$. For fixed $r,f_1,f_2$ put $t:=mn$. There are $\preccurlyeq1$
representations of each $t\asymp x$. On the class $a_r\bmod r$,
the sum of $|D_{f_1}(t)D_{f_2}(t)|$ over a period of length $D_*$
is $\preccurlyeq1$. Indeed $\sum_{t\bmod p}|D_p(t)|\le2$ and
$|D_p|\le1$, so the Chinese remainder theorem gives the bound
$2^{\omega([f_1,f_2])}$, where $\omega$ counts distinct prime factors.
Since $D_*\ll RF^2\ll x$, these terms cost $\preccurlyeq x/D_*$
before normalization. The other coefficients have subpower size.
We have
\[
 \sum_{r,f_1,f_2}\frac1{D_*}
 \ll\sum_{r\asymp R}\frac1r
 \sum_{g\ll F}\frac g{F^2}(F/g)^2
 \ll\log(2+F).
\]
The first step follows from $f_i\asymp F$ and counting multiples of
$g$. The last step follows by harmonic summation.
Multiplication by $Rx/(MN^2)$ proves the diagonal bound.
\end{proof}

\begin{definition}[Physical mean]\label{def:disp_mean}
For $\ell\ne0$ impose $(n,r)=(n_i,f_i)=1$. To form the mean in $\mathcal B_E$ replace the $m$-sum by
\[
 M\widehat\psi(0)D_*^{-1}\sum_{m\bmod D_*}1_{mn\equiv a_r\bmod r}D_{f_1}(mn)D_{f_2}(mn').
\]
\end{definition}

\begin{lemma}[Complete mean]\label{lem:disp_mean_bound}
The contribution of Definition~\ref{def:disp_mean} is
$\preccurlyeq x^{-\xi}$ in absolute value.
\end{lemma}
\begin{proof}
A prime dividing just one of $f_1,f_2$ gives a factor
$\sum_{m\bmod p}D_p(mn_i)=0$. For $f_1=f_2=f$ the complete average is
\[
 \frac1{rf}\prod_{p\mid f}(1_{p\mid\ell}-1/(p-1)).
\]
Indeed the sum of the product at $p$ on the units is the intersection
size of the two prescribed classes minus $1/(p-1)$, and these classes
coincide exactly when $p\mid\ell$ since $(r,p)=1$.
Put $H:=N/R$. For each fixed $n$ one has
\[
 \sum_{0<|\ell|\ll H}|\prod_{p\mid f}(1_{p\mid\ell}-1/(p-1))|
 \ll\sum_{b\mid f}\frac H{b\varphi(f/b)}
 \preccurlyeq\frac Hf.
\]
The first step follows by expanding the product and counting nonzero
multiples of $b$. The last step follows from the divisor bound.
Including the $n$-sum and the normalization gives
\[
 \frac R{MN^2}\sum_{r\asymp R}\sum_{f>x^\xi}\frac M{rf}N\frac Hf
 \ll x^{-\xi},
\]
up to subpower factors, by harmonic summation over $r$ and the tail of
$\sum_f f^{-2}$. This proves the claim.
\end{proof}

\begin{definition}[Prime divisors outside the intersection]\label{def:disp_unmatched}
In Definition~\ref{def:disp_mean} take $v_i\mid f_i/g$, $V:=v_1v_2$,
$c\mid V$ and $b_i:=f_i/(gv_i)$. Put $D:=rgcb_1b_2$,
$Z:=F^2/(g^2V)$, $h:=2\theta-1+\gamma-\sigma$ with $\gamma:=t(N)$,
and $J:=x^{h+\epsilon_0}c/(E^2gV)$, $\epsilon_0:=10^{-11}$.
\end{definition}

\begin{definition}[Fourier factors]\label{def:disp_fourier}
For Definition~\ref{def:disp_unmatched} use $H_g$ on all $n,n'$ and $\Phi$ on the unit masks.
\[
 H_g(s):=\sum_{t\bmod g}D_g(tn)D_g(tn')e_g(st),\qquad
 \Phi(j):=e_r(\frac{ja_r}{(D/r)n})
 \prod_{i=1}^2e_{b_i}(\frac{ja_{b_i}}{(D/b_i)n_i}).
\]
\end{definition}

\begin{lemma}[Shared primes]\label{lem:disp_shared}
In Definition~\ref{def:disp_fourier}, $|H_g(s)|\preccurlyeq(g,\ell)/g$
uniformly in $s$.
\end{lemma}
\begin{proof}
If $(nn',g)>1$, the product vanishes identically. Otherwise for $p\mid g$ let $\delta_i(t):=1_{tn_i\equiv a_p\bmod p}$.
The local product equals
\[
 1_{p\mid\ell}\delta_1(t)
 -\frac{\delta_1(t)+\delta_2(t)}{p-1}
 +\frac{1_{p\nmid t}}{(p-1)^2}.
\]
Thus the sum of its absolute values over $t\bmod p$ is at most
$1_{p\mid\ell}+3/(p-1)$. Taking products gives at most
$7^{\omega(g)}(g,\ell)/g$, as required.
\end{proof}

\begin{definition}[Nonzero modes]\label{def:disp_modes}

For each $r,f_1,f_2,n,\ell$ of Definition~\ref{def:disp_mean} put
\[
 T:=\sum_{v_1,v_2,c}\frac{\mu(V/c)M}{\varphi(V)D}
 \sum_{0<|j|\le J}\widehat\psi(jM/D)H_g(\frac j{D/g})\Phi(j).
\]
\end{definition}

\begin{lemma}[Poisson summation in the long variable]\label{lem:disp_poisson}
After subtracting its complete mean the $m$-sum in
Definition~\ref{def:disp_mean} equals $T+O_A(x^{-A})$ for every $A>0$.
\end{lemma}
\begin{proof}
The two congruences at $r$ force $(n,r)=1$ and $n'\equiv n\bmod r$.
The kernels vanish unless $(n_i,f_i)=1$. At $p\mid f_i/g$ use
\[
 D_p(mn_i)=1_{m\equiv a_p/n_i\bmod p}
 +(1_{p\mid m}-1)/(p-1).
\]
Select the second term at the primes of $v_i$ and the divisibility
indicator at those of $c$. This gives coefficient
$\mu(V/c)/\varphi(V)$, the single class $0\bmod c$, and the prescribed
classes modulo $b_i$. Only the product at $g$ remains.
These factors have a common period $D$ dividing $D_*$.
On the class $m\equiv a\bmod D$, Poisson summation gives
$(M/D)\sum_j\widehat\psi(jM/D)e_D(ja)$.
The Chinese remainder theorem gives exactly the factors of
Definition~\ref{def:disp_fourier}, with $c$ contributing phase $1$.
The terms with $j=0$, summed over $v_i,c$, give the original mean
by linearity since all periods divide $D_*$.

The scales give $D\asymp RgcZ$ and $J\asymp x^{\epsilon_0}D/M$.
For $k>1$ the tail with its prefactor $M/D$ is bounded, apart from
subpower factors from Lemma~\ref{lem:disp_shared} and the divisor sums, by
\[
 \frac MD\sum_{|j|>J}(1+|j|M/D)^{-k}\ll_k x^{-(k-1)\epsilon_0}.
\]
For $J\ge1$ this follows by summing $|j|^{-k}$ beyond $J$.
For $J<1$ use $D/M\ll x^{-\epsilon_0}$ and the full convergent sum.
Choosing $k$ large proves the asserted approximation.
\end{proof}

\subsection{The second square}\label{sec:disp_second}
\begin{definition}[Divisors]\label{def:disp_factors}
Fix $d\asymp\widehat D$ dividing each $r$, depending only on $r$, and fix $z_0\mid s_0$
for each split before squaring. Put $r_0:=r/d$, $\widehat T_0:=R/\widehat D$,
$z_i:=(z_{0,i},b_i)$, $w_i:=b_i/z_i$, $w:=w_1w_2$ and $z:=z_1z_2$.
\end{definition}

\begin{definition}[Dyadic ranges]\label{def:disp_blocks}
Fix $E,g,v_1,v_2,c$ as in Definition~\ref{def:disp_unmatched}.
Group $z_{0,i},w_i,z_i$ into dyadic intervals with
$z_{0,1}z_{0,2}\asymp x^u$, $z\asymp U$ and $w\asymp Z/U$.
Use $0<|\ell|\ll N/R$. Take a fixed nonnegative smooth compactly supported
$\Psi$ on $(0,\infty)$ majorizing $1$ on $I$.
\end{definition}

\begin{definition}[Prime colours]\label{def:disp_colours}
Give every prime one of two colours. Retain the tuples with all primes
of $b_i$ of colour $i$. Put $D_z:=rgcwz$ and
\[
 A_j(z;d):=2^{\omega(wz)}\lambda_{r,f_1}\overline{\lambda_{r,f_2}}
 \frac{RgcZ}{D_z}\widehat\psi(jM/D_z).
\]
\end{definition}

\begin{definition}[Inner sum]\label{def:disp_inner_sum}
For $s\bmod g$ sum over the retained pairs $(z_1,z_2)$ with the prescribed splits,
coefficients as in Definition~\ref{def:disp_colours}, and $(n,r)=(n_i,b_i)=1$.
Put
\[
 I_s:=\sum_{z_1,z_2}\sum_{\substack{0<|j|\le J\\j\equiv sz\bmod g}} A_j(z;d)\Phi(j).
\]
\end{definition}

\begin{definition}[Second square]\label{def:disp_second}
For the data of Definitions~\ref{def:disp_blocks}--\ref{def:disp_inner_sum} put
\[
 \mathcal C:=\frac1{RNZU}
 \sum_{r,w_1,w_2,n}\Psi(n/N)\sum_{s\bmod g}|I_s|^2.
\]
\end{definition}

\begin{lemma}[Residue classes at the shared primes]\label{lem:disp_shared_residues}
For fixed $g,v_1,v_2,c$ the contribution of the nonzero modes to $\mathcal B_E$
is $\preccurlyeq (cg^{3/2}V)^{-1}\sup\sqrt{\mathcal C}$ over the ranges, shifts and colours.
\end{lemma}
\begin{proof}
We use the colouring argument of Song and Yue~\cite[proof of Lemma~3.857]{sy26_158}, keeping a residue at $g$
in Definition~\ref{def:disp_second}.
Since $b_1,b_2$ are coprime, independent fair colours retain each pair with
probability $2^{-\omega(wz)}$. Averaging Definition~\ref{def:disp_colours} therefore
restores the original weights. We may take the supremum over colours by
the triangle inequality and over the dyadic intervals at logarithmic cost.
For each fixed choice, put
\[
 \beta_0:=\beta_E(n)\overline{\beta_E(n+\ell r)}
 1_{(n_1,v_1)=(n_2,v_2)=1}\frac{V\mu(V/c)}{\varphi(V)}.
\]
By Definition~\ref{def:disp_modes} the contribution on this block is
\[
 \frac1{gcV}\frac RN\sum_\ell \mathcal A_\ell,\qquad
 \mathcal A_\ell:=\frac1{RNZ}\sum_{r,w_1,w_2,n}\beta_0
 \sum_{s\bmod g}H_g(\frac{s}{rcw})I_s .
\]
Here $j/z\equiv s\bmod g$ and $D_z/g=rcwz$. The scalar factors
multiply to $R\mu(V/c)/(N^2\varphi(V)D_z)$ before the smooth Fourier weight.
The masks at $E,v_i$ and both support conditions on $n,n'$ are in $\beta_0$.
The factor $H_g$ vanishes unless $(nn',g)=1$. Only the masks of
Definition~\ref{def:disp_inner_sum} are imposed in $I_s$.

On the support of $\beta_0$ the count of $(r,w_1,w_2,n,s)$ is
$\ll RNZg/U$. Since $|\beta_0|\preccurlyeq1$, Cauchy--Schwarz, Lemma~\ref{lem:disp_shared}
and the majorant $\Psi$ give
\[
 |\mathcal A_\ell|
 \preccurlyeq \frac{(g,\ell)}g
 \frac{(RNZg/U)^{1/2}(RNZU\mathcal C)^{1/2}}{RNZ}
 =\frac{(g,\ell)}{\sqrt g}\sqrt{\mathcal C}.
\]
The shift is nonzero, so
$\sum_{0<|\ell|\ll N/R}(g,\ell)\ll(N/R)\sum_{b\mid g}\varphi(b)/b$
by counting the multiples of each $b$. The divisor bound gives the claim.
\end{proof}
\begin{definition}[Paired divisors]\label{def:disp_twins}
Pair two inner tuples with common $d,r_0,w_1,w_2$, priming the second copy. Put $k:=(z,z')\asymp G$, $q_i:=w_i[z_i,z_i']$,
$q:=r_0q_1q_2$, $Q:=\widehat T_0 ZU/G$ and $\widehat T:=JU/G$.
Write $\mathcal P_G$ for the distinct tuples $(r_0,w_1,w_2,z_1,z_2,z_1',z_2')$
so obtained for some $d$ in the block.
\end{definition}

\begin{definition}[Two characters]\label{def:disp_phase}
For $B$ equal to $0$ modulo $r_0q_1$ and $\ell r_0$ modulo $q_2$,
put $A:=a_q/(gc)\bmod q$ and $a(d):=a_d/(gc)\bmod d$ for $(d,qgc)=1$.
At unit denominators put
$K_d(n,y):=e_d(a(d)y/(qn))e_q(Ay/(d(n+Bd)))$.
Else put $K_d(n,y):=0$.
\end{definition}

\begin{definition}[Completion average]\label{def:disp_completion_average}
Use squarefree $d\asymp\widehat D$ with $(d,qgc)=1$.
For each tuple take $|c_y|\le1$ supported on $0<|y|\ll\widehat T$, independent of $d,n$.
Put
\[
 \mathcal S_G:=\frac1Q\sum_{\mathcal P_G}\sup_{(c_y)}
 \frac1{\widehat D N}\sum_d|\sum_{y,n}c_y\Psi(n/N)K_d(n,y)|.
\]
\end{definition}

\begin{lemma}[Size of the family]\label{lem:disp_size}
One has $x^u/(E^2g^2V)\ll U\ll x^u$. The modulus $q$ is squarefree of scale $Q$,
and each $q$ arises from $\preccurlyeq1$ tuples of $\mathcal P_G$.
\end{lemma}
\begin{proof}
Since $z_{0,i}\mid Egv_i b_i$ and the factors are coprime,
$z_{0,i}/z_i\mid Egv_i$. Multiplication gives the bounds for $U$.
The two colours give coprimality across the two sides. Within each side
$w_i$ is fixed and coprime to both copies of $z_i$. All are coprime to $r_0$.
Thus $q=r_0w[z,z']$ is squarefree and of size
$\asymp\widehat T_0(Z/U)U^2/G=Q$.
All seven entries divide $q$, so their multiplicity is at most $\tau(q)^7$.
\end{proof}

\begin{definition}[Combined frequency]\label{def:disp_freq}
In a term of the expansion of $\mathcal C$ put
$y:=(jz'-j'z)/k$ and $H_G:=JG/U$. Write $\mathcal C_G$ for the terms with
$k\asymp G$ in the dyadic partition.
\end{definition}

\begin{lemma}[Combination of the two copies]\label{lem:disp_combine}
The sum over $s$ imposes $g\mid y$ with multiplicity one. On this condition
$\Phi(j)\overline{\Phi'(j')}=K_d(n,y)$ with the unit masks included.
\end{lemma}
\begin{proof}
Both $z,z'$ are units modulo $g$. Equality of $j/z$ and $j'/z'$ modulo $g$
is equivalent to $g\mid y$, since $(k,g)=1$. On the unit masks let $\rho$
modulo $rwz$ be $a_p/n_i$ at $p\mid w_i z_i$ and $a_p/n$ at $p\mid r$.
By the Chinese remainder theorem $\Phi(j)=e_{rwz}(j\rho/(gc))$.
Both copies use the same $n'=n+\ell r$ on the second side.
The colours and the coherent units give a common lift $\widetilde\rho$ of
$\rho,\rho'$ modulo $rw[z,z']=dq$. Passing to this modulus multiplies
the numerators by $z'/k$ and $z/k$ respectively. Hence the product is
$e_{dq}(y\widetilde\rho/(gc))$.

At $d$ the lift equals $a_d/n$. At $q$ it equals $a_q/(n+Bd)$, since
$r=dr_0$ and $B$ has the two prescribed residues.
Splitting the last character by the Chinese remainder theorem gives
Definition~\ref{def:disp_phase}. The two sets of masks together say precisely
$(n,d)=(n+Bd,q)=1$, including when a prime divides $y$.
\end{proof}

\begin{lemma}[Number of pairs]\label{lem:disp_pairs_count}
For each tuple the frequency satisfies $|y|\ll\widehat T$.
There are $\ll H_G$ pairs at zero and $\ll1+H_G$ pairs at each nonzero $y$.
\end{lemma}
\begin{proof}
The bounds $|j|,|j'|\le J$ and $z,z'\asymp U$ give the size bound.
The two integers $z/k,z'/k$ are coprime. The solutions for fixed $y$
therefore lie on a progression of step $(z/k,z'/k)$.
At zero the progression passes through the origin, which is excluded.
The number of remaining steps is $O(JG/U)$. For general $y$
a translated progression adds at most one point.
\end{proof}

\begin{lemma}[Contribution of one common divisor range]\label{lem:disp_blockbound}
For Definition~\ref{def:disp_freq},
$|\mathcal C_G|\preccurlyeq (H_G+(1+H_G)\mathcal S_G)/G$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:disp_combine} and fix a tuple and $d$. The original splitting conditions and the two
coefficients $\lambda$ in each copy are independent of $j,j'$ and $n$.
Once the unit masks have entered $K_d$, all remaining factors apart from
the smooth Fourier weights can be taken outside the sum in $n,j,j'$ at
subpower cost. Indeed the factors $RgcZ/D_z$ are bounded, and the colour
multipliers are subpower. There is only one chosen split for each modulus.
Thus we may take absolute values for each tuple and $d$ and then enlarge
the set of $d$ to the range of Definition~\ref{def:disp_completion_average}.

At $y=0$ the inner sum costs $\ll NH_G$ by Lemma~\ref{lem:disp_pairs_count}.
For a nonzero pair of modes write
\[
 F_{j,j'}(t):=\widehat\psi(\frac{jM}{tr_0gcwz})
 \overline{\widehat\psi(\frac{j'M}{tr_0gcwz'})}.
\]
On the interval $[a,b]$ for $d$ the supremum of
$|F_{j,j'}(t)|+\widehat D|F_{j,j'}'(t)|$ is bounded uniformly, since
$\widehat\psi(v)$ and $v\widehat\psi'(v)$ are bounded. Use
\[
 F_{j,j'}(d)=F_{j,j'}(a)+\int_a^b1_{t\le d}F'_{j,j'}(t)\,dt .
\]
In each term sum over the pairs with given $y$, keeping $g\mid y$.
By Lemma~\ref{lem:disp_pairs_count} the resulting coefficients are bounded by
$O(1+H_G)$ at the endpoint and $O((1+H_G)/\widehat D)$ in the integral.
They are independent of $d,n$. The integral costs a further $O(\widehat D)$
after taking absolute values and dropping $1_{t\le d}$ outside the inner sum.

Lemma~\ref{lem:disp_size} bounds the number of tuples by $\preccurlyeq Q$.
The zero and nonzero terms now give
\[
 |\mathcal C_G|\preccurlyeq
 \frac{Q\widehat D N}{RNZU}(H_G+(1+H_G)\mathcal S_G)
 =\frac{H_G+(1+H_G)\mathcal S_G}{G}.
\]
The first step uses Definition~\ref{def:disp_completion_average} for the nonzero frequencies.
The last step uses $Q=\widehat T_0ZU/G$.
\end{proof}

\begin{definition}[Remainder bound]\label{def:disp_rem}
Use the suprema of Lemma~\ref{lem:disp_shared_residues} over occurring data with $J\ge1$. Omit empty ranges. Put
\[
 \mathcal R_E:=\sum_{g,v_1,v_2}\sum_{c\mid V}
 \frac1{cg^{3/2}V}\sup
 (\sum_G\frac{H_G+(1+H_G)\mathcal S_G}{G})^{1/2}.
\]
\end{definition}

\begin{lemma}[Dispersion reduction]\label{lem:disp_reduction}
If $\gamma-\sigma\ge\xi$, $\sigma+\xi\le1/2-0.97\eta$ and $h<\gamma$,
then $\mathcal B_E\preccurlyeq R/N+x^{-\xi}+\mathcal R_E+x^{-100}$.
\end{lemma}
\begin{proof}
The inequality $h<\gamma$ gives $2\theta-\sigma<1$.
Lemmas~\ref{lem:disp_diag} and~\ref{lem:disp_mean_bound} bound the diagonal and complete
mean by $\preccurlyeq R/N+x^{-\xi}$. In Lemma~\ref{lem:disp_poisson} take $A$
large enough to leave $O(x^{-100})$ after summation, since all indices have
polynomial ranges and all original weights have subpower size.
Apply Lemma~\ref{lem:disp_shared_residues} to the remaining modes. Use
$\mathcal C\le\sum_G|\mathcal C_G|$ and Lemma~\ref{lem:disp_blockbound}.
Summing gives Definition~\ref{def:disp_rem} and proves the result.
\end{proof}

\subsection{Rows and input fractions}\label{sec:disp_rows}

\begin{definition}[Completion scales]\label{def:two_data}
In Definitions~\ref{def:disp_twins}--\ref{def:disp_completion_average} put
$\Delta:=\widehat D$, $T:=\widehat T$, $T_0:=\widehat T_0$,
$P:=N/\Delta$ and $L:=TP/Q$. Assume $1\ll T\ll P$.
For a function $D$ of the tuple put
$\langle D\rangle:=Q^{-1}\sum_{\mathcal P_G}D$.
\end{definition}

\begin{definition}[Integer parameters]\label{def:two_vars}
In the row estimates let $w,b$ be positive integers with $(wb,q)=1$,
$wb\ll T$ and put $Y:=T/(wb)$. Let $1\le v\ll Y$ have all prime
factors dividing $q$. Put $s:=(q,v)$ and $m:=q/s$.
Sums at a tuple use these ranges with fixed large box constants.
\end{definition}

\begin{definition}[Fraction inputs]\label{def:two_frac}
For $0<|u|\ll Y/v$, $(u,q)=1$, $|k|\ll P$ and $(k+B,s)=1$ take
complex coefficients $|f_{u,k}|\le1$. On residues modulo $m$ put
\[
 F(z):=\sum_{u,k} f_{u,k}1_{z\equiv(k+B)/(vu)\bmod m}.
\]
\end{definition}

\begin{definition}[Rows]\label{def:two_rows}
For a unit $a$ modulo $m$ put
$I_mF(e,j):=\sum_{z\bmod m}F(z)e_m(a/(ej+e^2z))$
with summand zero at nonunit denominators.
Set $\mathcal W(F):=\sum_{|e|,|j|\ll\Delta}|I_mF(e,j)|^2$.
Modulo one use one residue and character value one.
\end{definition}

\begin{lemma}[Input norm]\label{lem:two_norm}
In Definitions~\ref{def:two_data}--\ref{def:two_frac},
$\|F\|_2^2:=\sum_{z\bmod m}|F(z)|^2\preccurlyeq(1+L)PY/v$.
\end{lemma}
\begin{proof}
The square is bounded by the count of pairs giving the same residue.
For denominators $vu,vu'$ put $h:=(u,u')$, $i:=u/h$, $i':=u'/h$
and $D:=\max(|i|,|i'|)$. Since $h,v$ are units modulo $m$, equality
requires $i'k-ik'\equiv(i-i')B\bmod m$.
There are $O(1+PD/m)$ possible integer values of the left side.
For each value the solutions lie on a progression with step $(i,i')$
by coprimality. Thus there are $O(P/D)$ solutions for each value,
since $D\ll Y/v\ll P$. For fixed $D$ there are $O(D)$ pairs $(i,i')$.
We have
\[
 \|F\|_2^2
 \ll\sum_{h\ll Y/v}\sum_{1\le D\ll Y/(hv)}
 D(1+PD/m)P/D
 \preccurlyeq PY/v+P^2Y^2/(mv^2)
 \ll(1+L)PY/v .
\]
The first step follows from these counts. The second step follows by
summing in $D$ and using the harmonic and inverse square sums in $h$.
The last step uses $mv=qv/s\ge q\asymp Q$ and $Y\le T$.
\end{proof}

\begin{lemma}[Row bound]\label{lem:two_row_bound}
In Definitions~\ref{def:two_data}--\ref{def:two_rows},
$\mathcal S_G^2\preccurlyeq N^{-2}\sum_{w,b}
\langle \sum_v\sup_{F,a}\mathcal W(F)\rangle$.
\end{lemma}
\begin{proof}
Fix the tuple and the coefficients of Definition~\ref{def:disp_completion_average}.
Use the divisor separation of Song and Yue~\cite[proofs of Lemmas~3.861 and~3.863]{sy26_158},
taking the full prime powers in the variables of Definition~\ref{def:two_vars}.
For each $d$ let $w$ be the full part of $|y|$ supported on primes
dividing $d$, and put $y=w\lambda$. Thus $(\lambda,d)=1$.
For $n$ coprime to $d$ take the unique $0\le j<d$ with
$n\equiv j\lambda\bmod d$. This $j$ is a unit.
In Definition~\ref{def:disp_phase} the first character now equals
$e_d(a(d)w/(qj))$, independent of $n,\lambda$.
Take absolute values separately for $w,j$ and discard that character.
On the unit classes of $j$ the condition $(n,d)=1$ is automatic.
Dropping it and then extending the sum of absolute values to every
$j$ only enlarges the bound.

Put $n=j\lambda+dk$. For each $\lambda$ let $v$ be the full part of
$|\lambda|$ supported on primes dividing $q$. Extend the remaining summand by its same formula to all $\lambda$,
keeping the mask $(n+Bd,q)=1$ and $\operatorname{rad}(w)\mid d$.
Here $\operatorname{rad}(w)$ denotes the product of the primes dividing $w$.
Impose the removed condition by
$1_{(\lambda,d)=1}=\sum_{b\mid(\lambda,d)}\mu(b)$.
Use the triangle inequality over $b,v$ and put $d=be$, $\lambda=bvu$.
The condition that all primes of $w$ divide $d$ is kept on the rows.
Here $(d,q)=1$, so $(b,q)=1$, $(u,q)=1$ and $(v,m)=1$
by squarefreeness of $q$. The remaining phase on the unit mask is
\[
 e_q(\frac{Ay}{d(n+Bd)})
 =e_q(\frac{Awvu}{be(jvu+e(k+B))})
 =e_m(\frac{Aw/(bs)}{ej+e^2(k+B)/(vu)}).
\]
The first step substitutes $n,y,d,\lambda$.
For the last step the character is trivial at $s$ since $s\mid v$.
The Chinese remainder theorem supplies the factor $1/s$ at $m$,
where $vu$ is invertible. The unit mask at $s$ is $(k+B,s)=1$
since $be$ is a unit there. At $m$ it is exactly the denominator
condition of Definition~\ref{def:two_rows}. Thus $a:=Aw/(bs)$ is a unit
modulo $m$ independent of $e,j$.

The support gives $|u|\ll Y/v$ and $|k|\ll P$ since $j<d$,
$|\lambda|\ll T/w$ and $T\ll P$. For fixed $w,b,v$ the only restriction
on $u,k$ involving the row is the denominator condition in $I_m$.
The weight is
\[
 \Psi(n/N)=\Psi((j/\Delta)(bvu/P)+(d/\Delta)(k/P)).
\]
All four arguments of the products lie in a fixed box. Multiply
the smooth function of these four variables by a fixed smooth cutoff
equal to one there and expand periodically on a larger box.
Integrating by parts six times in a largest frequency gives
absolutely summable coefficients with bounded total.
Each term separates a row factor of modulus one from an input
factor of modulus one. The latter and $c_{wbvu}$ give coefficients
of Definition~\ref{def:two_frac}, with any additional input restrictions
imposed by zeros. The triangle inequality in the Euclidean norm over
$e,j$ thus bounds the sum of the row squares for these $w,b,v$ by
$O(\sup_{F,a}\mathcal W(F))$. Here we enlarged the row set after
separation, using $|e|,|j|\ll\Delta$.

For fixed $d$ the number of choices of $w,b,v$ is $\preccurlyeq1$.
Indeed $b\mid d$, and the count of integers up to $X\ll x^{O(1)}$
with prime factors dividing $D\ll x^{O(1)}$ is at most
$X^\epsilon\prod_{p\mid D}(1-p^{-\epsilon})^{-1}$ for every
$\epsilon>0$. The product is at most
$(1-2^{-\epsilon})^{-\omega(D)}=x^{o(1)}$ for fixed $\epsilon$.
Apply this with $D=d,q$ for $w,v$ respectively.
Cauchy--Schwarz over $d,w,j,b,v$ costs $\preccurlyeq\Delta^2$
in the square, cancelling the corresponding part of $(\Delta N)^2$.
For fixed $b$ each $e$ determines $d$ uniquely.
The row estimate therefore gives the asserted bound per tuple
before averaging. It is uniform in the original coefficients.
Finally $\langle1\rangle\preccurlyeq1$ by Lemma~\ref{lem:disp_size},
so Cauchy--Schwarz over the tuples gives the claimed estimate
for $\mathcal S_G^2$.
\end{proof}

\subsection{A graph of projective transformations}\label{sec:disp_graph}

\begin{definition}[Kloosterman sums]\label{def:prj_kl}
For a prime $p$ and $t\in\mathbb F_p^\times$ put
$C_m(t):=\sum_{s_1\cdots s_m=t}e_p(s_1+\cdots+s_m)$ for $m=3,4$,
with each $s_i\in\mathbb F_p^\times$. Put $\mathrm{Kl}_3(t):=C_3(t)/p$.
\end{definition}

\begin{lemma}[Kloosterman sheaf]\label{lem:prj_sheaf}
One has $|C_m(t)|\le m p^{(m-1)/2}$. For $p>7$ the trace $\mathrm{Kl}_3$
comes from a rank-three lisse sheaf of weight zero on $\mathbb G_m$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:prj_ext_kl} gives the bound. For $p>7$ the sign in
Definition~\ref{def:char_kl} is positive at $\kappa=3$, so $C_3(t)/p$
is the trace in Lemma~\ref{lem:char_kl_sheaf}.
\end{proof}

\begin{definition}[Coefficients]\label{def:prj_coeff}
For $p>7$ take $\overline{\mathbb Q}_2$ coefficients with a fixed
complex realization. Use geometric cohomology, and write
$\mathrm{Kl}_{3,!}$ for the extension by zero of the sheaf in
Lemma~\ref{lem:prj_sheaf} to $\mathbb A^1$. Put
$\mathcal F:=\mathrm{Kl}_{3,!}^{\boxtimes6}$.
\end{definition}

\begin{definition}[Graph]\label{def:prj_graph}
Take pairwise distinct $d_i\in\mathbb F_p$ and $a_i\in\mathbb F_p^\times$
for $1\le i\le6$. In $(\mathbb P^1_x)^6\times(\mathbb P^1_t)^6$
let $\bar Z$ be defined by the separately homogenized cyclic equations
$t_i(x_{i+1}-x_i)=a_i(x_i-d_i)(x_{i+1}-d_i)$.
\end{definition}

\begin{definition}[Finite parameters]\label{def:prj_finite}
Let $j:Z\to\bar Z$ be the open immersion where all $t_i$ are finite.
For $f:Z\to\mathbb A^6_t$ the projection, use Definition~\ref{def:prj_coeff} and put
$\mathcal A:=f^*\mathcal F$. Call the $i$th equation of
Definition~\ref{def:prj_graph} the arrow from $x_i$ to $x_{i+1}$.
\end{definition}

\begin{lemma}[Ordinary cohomology]\label{lem:prj_ordinary}
In Definition~\ref{def:prj_finite}, $H^r(Z,\mathcal A)=0$ for $r>6$.
\end{lemma}
\begin{proof}
The projection $f$ is proper since the six point coordinates
lie in projective lines. By Lemma~\ref{lem:prj_ext_change}, the stalk of $R^k f_*\mathcal A$
is the tensor product of the corresponding stalk of $\mathcal F$
and the degree-$k$ cohomology of the geometric fiber with constant
coefficients. In particular it vanishes if any $t_i=0$.

For all $t_i\ne0$, each arrow is a projective transformation,
given in the coordinate $1/(x-d_i)$ by
\[
 \frac1{x_{i+1}-d_i}=\frac1{x_i-d_i}-\frac{a_i}{t_i}.
\]
Hence the fiber is the fixed point scheme of the composite
transformation. It is finite unless the composite is the identity,
in which case the fiber is a projective line. Thus only $k=0,2$
can occur.

The identity locus has dimension at most four. Indeed, after fixing
$t_3,\ldots,t_6$ the product of the first two transformations is
prescribed. The two translation subgroups in their respective
coordinates meet only in the identity, since a nonidentity element
has a unique fixed point and the centers differ. Thus the product
determines each transformation, hence $t_1,t_2$. The projection of
the locus to its last four parameters has finite fibers.
Its closure therefore has dimension at most four as well.

Apply Lemma~\ref{lem:prj_ext_affine}
on $\mathbb A^6$ for $R^0 f_*\mathcal A$ and on this closed affine
support for $R^2 f_*\mathcal A$. Passage from torsion to adic
coefficients uses finiteness at each finite level.
The groups $H^b(\mathbb A^6,R^k f_*\mathcal A)$ vanish for $b+k>6$,
so the Leray spectral sequence proves the claim.
\end{proof}

\begin{lemma}[Uniform Betti bound]\label{lem:prj_betti}
In Definition~\ref{def:prj_finite}, $\sum_r\dim H_c^r(Z,\mathcal A)\ll1$
uniformly in the prime, centers and coefficients.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:char_complexity}.
On the line with its standard embedding into $\mathbb P^1$,
the defining sections for complexity are the whole line and a
generic point. The latter contributes rank three. The geometric group
$\mathrm{SL}_3$ of Lemma~\ref{lem:char_kl_sheaf} has zero coinvariants
on the standard representation. Thus $H_c^0$ and $H_c^2$ on
$\mathbb G_m$ vanish by Lemma~\ref{lem:char_trace_formula}.
Over $\mathbb F_{p^r}$ the sum of the normalized
trace equals $-p^{-r}$ by summing the three independent nonzero
variables of Definition~\ref{def:prj_kl} with the character lifted
by the field trace as in Lemma~\ref{lem:prj_ext_lift}.
Thus Lemma~\ref{lem:prj_ext_trace}
gives $\operatorname{tr}(\mathrm{Frob}^r\mid H_c^1)=p^{-r}$ for
every $r\ge1$. The eigenvalues are nonzero, so the Vandermonde
identity on the distinct eigenvalues together with $1/p$ gives a
single eigenvalue $1/p$ of multiplicity one.
This bounds the complexity of $\mathrm{Kl}_{3,!}$.

The graph, its coordinate maps to the six lines and its map to a
point form fixed families of finite type over the parameter space
of the $a_i,d_i$ over $\mathbb Z[1/2]$. Use the Segre embedding
of the product of projective lines. Apply Lemma~\ref{lem:char_uniform}
to the six pullbacks, their tensor product and the direct image
with compact support to a point. Complexity on a point is the sum
of the dimensions of the cohomology groups.
\end{proof}

\subsubsection{The boundary with at most one finite parameter}\label{sec:disp_finite}

\begin{definition}[Local conventions]\label{def:coll_base}
Work over $\overline{\mathbb F}_p$, $p>7$, with
coefficients as in Definition~\ref{def:prj_coeff}.
Let $\mathcal L(f)$ be the Artin--Schreier sheaf of $f$ for $e_p$.
Let $\mathcal X(f)$ be the quadratic Kummer sheaf, extended
by zero at $f=0$.
\end{definition}

\begin{definition}[Boundary stalk]\label{def:coll_stalk}
For an open immersion $j:U\to X$ and a constructible complex $\mathcal A$
on $U$ put $B_P(\mathcal A):=(Rj_*\mathcal A)_P$ at a geometric point
$P$ of $X\setminus U$. We work in the strict henselization at $P$.
An additive correction to a phase is regular if it extends there.
\end{definition}

\begin{lemma}[Local changes of space]\label{lem:coll_proper}
In Definition~\ref{def:coll_stalk} one may test vanishing after a proper map
finite \'etale and surjective over $U$, checking all points over $P$.
\end{lemma}
\begin{proof}
For such a map $\pi$ the unit followed by the trace on $U$ gives
multiplication by its degree on each component. Hence $\mathcal A$
is a direct summand of $R\pi_{U,*}\pi_U^*\mathcal A$.
By functoriality of direct images and Lemma~\ref{lem:prj_ext_change}, the boundary stalk of the latter is the
cohomology on $\pi^{-1}(P)$ of the boundary complex upstairs.
Vanishing of all its stalks proves the assertion.
\end{proof}

\begin{definition}[Translation in a phase]\label{def:coll_shear}
Let $\mathcal A=\mathcal A_0\otimes\mathcal L(f)$ in
Definitions~\ref{def:coll_base}--\ref{def:coll_stalk}.
Suppose a change of variables depending on $a\in\mathbb A^1$ is \'etale
along $\{P\}\times\mathbb A^1$, fixes this line, preserves $U$ and
preserves the pullback of $\mathcal A_0$.
\end{definition}

\begin{lemma}[Vanishing by translation]\label{lem:coll_translate}
In Definition~\ref{def:coll_shear}, if the phase difference is regular
and restricts to $ca$ on the line for $c\ne0$, then $B_P(\mathcal A)=0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:prj_ext_change}, projection to $X$
followed by restriction of the pulled back boundary complex to the line
gives the constant complex with fiber $B_P(\mathcal A)$.
The same is true using the change of variables before projection.
The second complex is the first tensored with $\mathcal L(ca)$ by the
projection formula for a lisse factor. Indeed at each finite level
one can trivialize the factor \'etale locally and commute $Rj_*$
with finite direct sums. This rank-one sheaf on the line is geometrically
nonconstant, since $z^p-z=ca$ is a connected cover.
Each cohomology sheaf of the constant complex therefore vanishes.
These base changes are local along the section. For a strict
henselization one can first work with torsion coefficients, using
the limit over \'etale neighborhoods for stalks. For adic coefficients
apply base change to the reductions of a stable lattice, pass to the
derived inverse limit and invert the coefficient prime.
The argument also works on \'etale neighborhoods with the given section
over the whole line. In particular one can extract roots of units of
order prime to $p$ there by taking the roots specializing to $1$.
\end{proof}

\begin{definition}[Separated phases]\label{def:coll_gauss}
Use $j:\{u\ne0\}\to\mathbb A^{1+k}$ with coordinates $u,z_1,\ldots,z_k$.
Take $\mathcal L((c+\sum_i z_i^{m_i})/u)$, with $c$ constant and
$1\le m_i\le5$. Allow $\mathcal X(u)^e$, $e\in\{0,1\}$.
One may restrict a linear variable to $z_i\ne0$ by extension
by zero, with optional factor $\mathcal X(z_i)$.
\end{definition}

\begin{definition}[Character products]\label{def:coll_products}
In Definition~\ref{def:coll_gauss} let $\chi$ be the quadratic character.
Multiply $\chi^e$ by one nontrivial character of order dividing $m_i$ for each
$m_i>1$ and by the chosen character for each restricted linear variable.
\end{definition}

\begin{lemma}[Test at the origin]\label{lem:coll_gauss_test}
In Definition~\ref{def:coll_gauss}, $B_0=0$ if $c\ne0$, a linear variable
is unrestricted or every product in Definition~\ref{def:coll_products} is nontrivial.
\end{lemma}
\begin{proof}
Compactify all $z_i$ separately to projective lines and extend by zero
at their infinities over $u\ne0$. On the fiber $u=0$ all boundary stalks
away from $z=0$ vanish. Indeed at any $z_i\ne0$, including infinity, use
$z_i\mapsto z_i(1+au/z_i^{m_i})^{1/m_i}$ in the chart at that point.
The extra factor is a unit restricting to $1$, so this preserves the
Kummer sheaf and all restrictions. The phase changes by $a$ and
Lemma~\ref{lem:coll_translate} applies. At infinity the phase comparison
is first made off infinity and then extended by zero.
By Lemma~\ref{lem:prj_ext_change} the stalk at the origin thus equals the stalk at
$u=0$ obtained by compactly integrating over all $z_i$ first and taking
the direct image from $u\ne0$.

By Lemma~\ref{lem:prj_ext_kunneth} this integration factors. For an unrestricted variable,
push forward under $z_i\mapsto w:=z_i^{m_i}$. The result before twisting
by $\mathcal L(w/u)$ is the constant sheaf and the nontrivial Kummer
summands for characters of order dividing $m_i$, extended by zero.
The constant summand integrates to zero since
$R\Gamma_c(\mathbb A^1,\mathcal L(w/u))=0$ for $u\ne0$.
Indeed the affine line covering $h^p-h=w/u$ has only the constant
character in compact cohomology, by translation invariance of its
top class. Thus an unrestricted linear variable suffices.
In every other summand substituting $w=uv$ leaves a constant complex
times the character of $u$ in question. The same substitution with
$w=z_i$ works for a restricted linear variable.
The resulting inertia representations are the indicated products
twisted by $\mathcal L(c/u)$. A nonzero $c$ gives a nontrivial wild
character, and for $c=0$ each nontrivial product is tame with no
invariants. Both have zero inertia cohomology. Indeed pro-$p$ inertia
has exact invariants, and for tame inertia a generator minus the identity
is invertible on a nontrivial character. This proves the test.
\end{proof}

\begin{definition}[Angular variables]\label{def:coll_ang}
For $k=5,6$ take $y_i\ne0$, $y_k=1$ and $\sum_{i=1}^k y_i=b$.
For units $h_i$ depending only on auxiliary parameters set
$F:=\sum_{i=1}^k h_i y_i^{-1/3}$, choosing local cube roots with
$y_k^{1/3}=1$. Critical points refer to variation at fixed $b,h_i$.
\end{definition}

\begin{lemma}[Angular critical points]\label{lem:coll_critical}
In Definition~\ref{def:coll_ang} a critical value is $h_k+(b-1)\lambda$,
$h_i y_i^{-4/3}=\lambda$ for $i<k$. For $b\ne1$ the Hessian is nonsingular.
\end{lemma}
\begin{proof}
At a critical point the first derivatives for $i<k$ agree, giving
the stated nonzero $\lambda$ and the value by summation.
The Hessian on $\sum_{i<k}dy_i=0$ is the restriction of the diagonal
form with coefficients $4\lambda/(9y_i)$. Its orthogonal complement
is spanned by $(y_i)_{i<k}$. Thus it is nonsingular if $b\ne1$.
\end{proof}

\begin{lemma}[Quadratic coordinates]\label{lem:coll_morse}
At a critical point of Lemma~\ref{lem:coll_critical} with $b\ne1$, one has
$F=F_{\rm crit}+\sum_{i=1}^{k-2}z_i^2$ in \'etale coordinates over
the auxiliary parameters and $b$.
\end{lemma}
\begin{proof}
The derivative equations have invertible Jacobian by
Lemma~\ref{lem:coll_critical}, so their solution gives a section after an
\'etale base change. Translate this section to the origin. The
difference from the value on it is a quadratic form in the translated
variables with coefficients in the local ring, since it lies in the
square of their ideal. The symmetric coefficient matrix is invertible
there. Diagonalize over the local ring by completing squares, starting
each step with a vector of unit norm. Extract square roots of the unit
diagonal entries \'etale locally. The resulting variables have invertible
linear part, as required.
\end{proof}

\begin{definition}[Collision]\label{def:coll_graph}
Use the cyclic equations $t_i(x_{i+1}-x_i)=a_i(x_i-d_i)(x_{i+1}-d_i)$
for $1\le i\le6$, $a_i\ne0$, with distinct $d_i$.
Let $j$ include the locus of finite $t_i$ and put
$\mathcal A:=\bigotimes_i{\rm Kl}_{3,!}(t_i)$, extended by zero at $t_i=0$.
\end{definition}

\begin{definition}[Differences]\label{def:coll_diff}
In Definition~\ref{def:coll_graph} with at most one finite $t_i$, let $x$ be the
common value of the $x_i$. Choose an affine coordinate containing $x$
and the $d_i$. Use $k=6$ if $x$ differs from the centers. Otherwise cyclically
arrange $x=d_6$ and use $k=5$. Put $\delta_i:=x_{i+1}-x_i$ for $i\le k$.
\end{definition}

\begin{lemma}[Cubic cover]\label{lem:coll_cover}
For Definition~\ref{def:coll_diff} one may test $B_P(\mathcal A)=0$ after
adjoining $q_i^3=\delta_i$, $i\le k$, with phase
$3\sum_{i\le k}(a_i(x_i-d_i)(x_{i+1}-d_i))^{1/3}/q_i$.
\end{lemma}
\begin{proof}
An infinite $t_i$ forces $x_i=x_{i+1}$, and the five equalities
give the common value. A finite parameter forces this value to be
its center, hence every $i\le k$ has $t_i=\infty$.
Projective changes of coordinate preserving finiteness of the marked
points change only the nonzero constants in the equations.
The factors $a_i(x_i-d_i)(x_{i+1}-d_i)$ are units for $i\le k$.
The indicated cover is finite \'etale and surjective above the open
part of this neighborhood, so Lemma~\ref{lem:coll_proper} applies.

Extend the finite field if necessary to contain the cube roots of
unity. By Lemma~\ref{lem:prj_ext_cubic}, at geometric infinity
the substitution $t_i=z^3$ gives the summands $\mathcal L(3\zeta z)$
for $\zeta^3=1$.
Apply this description on the punctured strict henselization of each
$t_i$-line. Each choice of cube roots in the assertion gives one
summand. The sixth factor is retained when $k=5$.
\end{proof}

\begin{definition}[Ratio charts]\label{def:coll_ratios}
On the cover of Lemma~\ref{lem:coll_cover} take the graph closure of all
ratios $[q_i:q_j]$ in projective lines. Choose $q_l$ so that all
$q_i/q_l$ are regular locally. Put $u:=q_l$ and $y_i:=(q_i/u)^3$.
\end{definition}

\begin{lemma}[Vanishing for unequal orders]\label{lem:coll_unequal}
At a point over $P$ in Definition~\ref{def:coll_ratios} where some $y_i$
vanishes, the boundary stalk is zero.
\end{lemma}
\begin{proof}
The graph closure is proper and unchanged on the open, as required by
Lemma~\ref{lem:coll_proper}. Each pair is comparable by divisibility in
these charts, so choose $i$ with $q_i/q_j$ regular for every $j$.
Then $q_i/u$ vanishes. Hold $x_1$ fixed and put
\[
 q_i':=\frac{q_i}{1+aq_i},\qquad
 (q_l')^3:=q_l^3+q_i^3-(q_i')^3.
\]
All other $q_j$ stay fixed. Take $q_l'/q_l$ specializing to $1$.
The sum of the differences is unchanged, preserving the cyclic equation
for $k=6$ and both endpoints of the sixth edge for $k=5$.
The multipliers of $q_i,q_l$ are units restricting to $1$, so they
act on every ratio by the corresponding quotient, fixing the given
point. The transformation with $-a$ is inverse there. Thus the maps
are \'etale along the parameter line with the prescribed root choices.

Each change in $x_j$ is divisible by $q_i^4$. Consequently the change
in each numerator of the phase in Lemma~\ref{lem:coll_cover} is divisible
by $q_i^4$ and gives zero on the parameter line after division by $q_j$.
The difference $1/q_l'-1/q_l$ is divisible by $(q_i/q_l)^4$.
The only surviving difference comes from $1/q_i'-1/q_i=a$,
with a nonzero coefficient. Apply Lemma~\ref{lem:coll_translate}.
\end{proof}

\begin{lemma}[Collision away from the centers]\label{lem:coll_away}
For $k=6$ in Definition~\ref{def:coll_diff}, $B_P(\mathcal A)=0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:coll_unequal} take all $y_i$ units and $l=6$.
The variables are $x_1,u$ and the ratios, subject to $y_6=1$
and $\sum y_i=0$. The ratios are \'etale over the $y_i$.
Since $x_i-x_1$ is divisible by $u^3$, we can replace every $x_i$
by $x_1$ in the numerators of Lemma~\ref{lem:coll_cover}. The change of
phase is regular and the extra lisse factor does not affect vanishing.
We now have $3F/u$ in Definition~\ref{def:coll_ang}, with $b=0$ and
$h_i^3=a_i(x_1-d_i)^2$.

If an angular derivative is nonzero, add $au$ to the corresponding
angular coordinate. The phase difference restricts to $a$ times
three times that derivative. Apply Lemma~\ref{lem:coll_translate}.
At a critical point use Lemma~\ref{lem:coll_morse} with four squares.
By Lemma~\ref{lem:coll_critical}, $F_{\rm crit}=h_6-\lambda$.
For $i<6$ set $\eta_i:=\lambda^{3/4}y_i$ on the critical section.
Then $\eta_i^4=h_i^3$ and $\sum_{i<6}\eta_i=-\lambda^{3/4}$.
If $F_{\rm crit}(x)=0$, choose a fourth root $\eta_6$ of $h_6^3$
agreeing with $\lambda^{3/4}$ at $x$. The order of $F_{\rm crit}$
equals that of $\sum_{i=1}^6\eta_i$, since the power maps involved
are \'etale on units.

Each $\eta_i$ is a constant times $(x_1-d_i)^{1/2}$.
The matrix of their derivatives of orders zero through five at $x$
is a Vandermonde matrix on $(x-d_i)^{-1}$ up to nonzero row and
column factors. Indeed the row factors are the falling factorials
of $1/2$, all nonzero for $p>7$. Thus $F_{\rm crit}$ has order
$m\le5$ if it vanishes. In a local \'etale coordinate $z$ the function
$3F_{\rm crit}$ is then $z^m$, by extracting an $m$th root of a unit.
If the critical value is nonzero, the change
$u\mapsto u/(1+au)$ already gives vanishing by
Lemma~\ref{lem:coll_translate}. In the zero case apply
Lemma~\ref{lem:coll_gauss_test} after absorbing constants into the squares.
The four quadratic characters have trivial product. For $m=1$ the last
variable is unrestricted linear, and for $m>1$ it contributes only
nontrivial characters. This proves the assertion by
Lemma~\ref{lem:coll_proper}.
\end{proof}

\begin{definition}[Collision at a center]\label{def:coll_center}
For $k=5$ in Definition~\ref{def:coll_diff}, translate $d_6$ to zero and
put $t:=x_1$. In the charts of Definition~\ref{def:coll_ratios} with all
$y_i$ units take $l=5$, $b:=\sum_{i=1}^5 y_i$, so $x_6=t+u^3b$.
\end{definition}

\begin{lemma}[Infinite parameter at the center]\label{lem:coll_inf}
At a collision of Definition~\ref{def:coll_center} with $t_6=\infty$,
$B_P(\mathcal A)=0$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:coll_unequal} to assume all $y_i$ units. Adjoin
$w^3=1/t_6$, so the last phase on each summand is $3\zeta/w$ with
$\zeta^3=1$ by Lemma~\ref{lem:coll_cover} and the same monodromy formula.
The last equation gives $x_6=t/(1+a_6tw^3)$. Set
$h:=t/(1+a_6tw^3)^{1/2}$, an \'etale parameter at $t=w=0$.
Then $u^3 b=-a_6h^2w^3$. On the open adjoin $C:=hw/u$ and take
the closure. This is finite since $C^3=-bh/a_6$, and it is unchanged
on the open. Thus $C$ vanishes over the collision.

Hold $u,y_i$ fixed and take the change of variables
\[
 w':=w/(1+aw),\qquad h':=h(1+aw)^{3/2},\qquad
 C':=C(1+aw)^{1/2}.
\]
These changes preserve the equations, fix the collision point and
are inverted by the same formulas with $-a$. The change in $t$ is
divisible by $hw$ since $t/h$ is a unit and the change in that
unit is divisible by $w$. All $x_i$ have this same change.
Each of the first five phase differences is therefore a multiple of
$C$ times a regular function since $q_i/u$ is a unit.
The last phase changes by $3\zeta a$.
Lemmas~\ref{lem:coll_translate} and~\ref{lem:coll_proper} prove vanishing.
\end{proof}

\begin{definition}[Finite parameter at the center]\label{def:coll_finite}
If $t_6$ is finite in Definition~\ref{def:coll_center}, put
$T:=-t_6/a_6+u^3 b/4$ and, on $u\ne0$, put $V:=(t+u^3 b/2)/u$.
Use $F$ of Definition~\ref{def:coll_ang} with $k=5$ and
$h_i^3=a_i d_i^2$.
\end{definition}

\begin{lemma}[Quadratic cover at the center]\label{lem:coll_double}
In Definition~\ref{def:coll_finite} it suffices to treat the phase $3F/u$
with factors $1,\mathcal X(ub)$ or $1_{b\ne0}$, separately.
\end{lemma}
\begin{proof}
The sixth equation is $-u^3bt_6=a_6t(t+u^3b)$.
Completing the square gives $V^2=ubT$. Adjoining $V$ gives a finite
map unchanged on the open. Its equation describes the graph closure
since it is monic in $V$ over the free variables $u,T,y_1,\ldots,y_4$,
hence has no $u$-torsion. Each $x_i$ is divisible by $u$ there.
In the numerators in Lemma~\ref{lem:coll_cover} one may consequently replace
$x_i$ by zero. The phase changes by a regular function, whose lisse
factor does not affect stalk vanishing by the projection formula.
The resulting phase is $3F/u$.

The finite projection forgetting $V$ has just one point over the
boundary point and pushes the constant sheaf to the sum of the
constant sheaf and $\mathcal X(ubT)$. Indeed the involution $V\mapsto-V$
gives the invariant and anti-invariant parts, and the second stalk
vanishes at the branch points. The other factor is
$\mathrm{Kl}_{3,!}(a_6(u^3b/4-T))$.
If $t_6$ is nonzero at the point, this factor is lisse and $T$ is
a unit. Lemma~\ref{lem:prj_ext_change} in the smooth variable $T$ leaves the factors $1,\mathcal X(ub)$.

Suppose $t_6=0$ there. By Lemma~\ref{lem:char_kl_ram},
the local inertia at zero is unipotent.
Filter this factor on the punctured strict henselization of the
$t_6$-line by constant quotients, extend by zero and pull back.
It suffices by the open-closed triangle to use the full $T$-line
and the section $T=u^3b/4$ separately for both summands.
For the full line the second summand has a separate factor
$\mathcal X(T)$, extended by zero, so its boundary stalk at $T=0$
vanishes. Indeed, pull back by the finite map
$T=z^2$ and take the anti-invariant summand. Lemma~\ref{lem:prj_ext_change}
for the free $z$ variable gives only invariants at zero.
The first summand just removes the smooth variable $T$.
On the section the second summand is $\mathcal X(u^4b^2/4)$,
which is the trivial sheaf on $b\ne0$ extended by zero,
since $u\ne0$ on the open. This proves the reduction.
\end{proof}

\begin{lemma}[Finite parameter at the center]\label{lem:coll_fin}
At a collision of Definition~\ref{def:coll_center} with $t_6$ finite,
$B_P(\mathcal A)=0$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:coll_unequal} and~\ref{lem:coll_double} it suffices to
test $3F/u$ with the three indicated factors.
If $b\ne0$ at the point, $y_1,\ldots,y_4$ are free unit variables.
The derivative in $y_1$ is nonzero for $F$ and the translation
$y_1\mapsto y_1+au$ preserves the Kummer factor up to a unit square.
Thus Lemma~\ref{lem:coll_translate} gives vanishing.

For $b=0$, use $b,y_1,y_2,y_3$ as coordinates.
If any angular derivative at fixed $b$ is nonzero, translate
that variable as above. At an angular critical point
Lemma~\ref{lem:coll_morse} gives three squares and a remaining function
$F_{\rm crit}(b)$. Its derivative at zero is $-\lambda/3\ne0$ by
Lemma~\ref{lem:coll_critical}, since $y_4=b-1-y_1-y_2-y_3$ and the
other derivatives vanish. Replace $b$ by the \'etale coordinate
$z:=3(F_{\rm crit}(b)-F_{\rm crit}(0))$. The ratio $z/b$ is a
unit square in the strict henselization. After scaling the squares
the phase has numerator $3F_{\rm crit}(0)+z+\sum_{i=1}^3 z_i^2$.
For the unrestricted linear variable Lemma~\ref{lem:coll_gauss_test}
applies immediately. For the factor $1_{z\ne0}$, the three quadratic
characters have nontrivial product. For $\mathcal X(uz)$ the two
additional quadratic characters cancel, again leaving nontrivial
product. Lemmas~\ref{lem:coll_gauss_test} and~\ref{lem:coll_proper} therefore
give $B_P(\mathcal A)=0$ in every case.
\end{proof}

\subsubsection{The remaining boundary and the trace}\label{sec:disp_boundary}

\begin{definition}[Paths]\label{def:prj_paths}
At a geometric point $P$ of $\bar Z\setminus Z$ put
$I:=\{i:t_i=\infty\}$, $s_i:=1/t_i$ for $i\in I$.
Use the paths consisting of the arrows in $I$, including isolated
vertices. An endpoint is marked if its value at $P$ is the center
of an incident finite arrow.
\end{definition}

\begin{lemma}[At least two finite parameters]\label{lem:prj_partial}
In Definition~\ref{def:prj_paths}, if $|I|\le4$, then $(Rj_*\mathcal A)_P=0$.
\end{lemma}
\begin{proof}
Each arrow in $I$ is a regular projective transformation depending on
$s_i$ near zero and is the identity there, by the formula in the
proof of Lemma~\ref{lem:prj_ordinary}. On each path keep one point
coordinate, eliminating all others by these transformations or
their inverses. At $P$ the points of a given path coincide.
The two finite arrows incident to the path have distinct centers.
Thus at most one endpoint is marked, even for a path with just
one vertex. Keep its coordinate if present.

For each finite arrow with unequal endpoints at $P$, solve for $t_i$.
If this arrow marks neither endpoint, its sheaf is lisse nearby.
Otherwise $t_i$ is the marked coordinate minus its center, times
a regular unit, by the equation in Definition~\ref{def:prj_graph}.
Replace these marked coordinates by the corresponding $t_i$.
The Jacobian in the replaced coordinates at $P$ is diagonal
with nonzero diagonal, so this is an \'etale change.

For each finite arrow with equal endpoints at $P$, both endpoints
are its center. They belong to different paths and both coordinates
were kept. In their centered coordinates $X,Y$, retain the surface
$t_i(Y-X)=a_iXY$. The surfaces involve disjoint variables.
Neither coordinate of such a surface was replaced by a parameter
of an unequal arrow. Thus the preceding \'etale change works over the
base of these surfaces, also at their singular points.

We now have the independent coordinates $s_i$ for $i\in I$,
and all other singular factors are independent of them.
Factors lisse on the whole neighborhood pass through $Rj_*$
by the projection formula. For one $i\in I$ take the finite
cover $s_i=u^3$, \'etale on the open part. Lemma~\ref{lem:prj_ext_cubic}
gives the summands $\mathcal L(3\zeta/u)$ for $\zeta^3=1$.
For each summand, $u\mapsto u/(1+au)$ changes the phase by
$3\zeta a$ and preserves every other singular factor.
Lemmas~\ref{lem:coll_translate} and~\ref{lem:coll_proper} give the claim.
\end{proof}

\begin{lemma}[Graph trace]\label{lem:prj_graphtrace}
In Definition~\ref{def:prj_finite},
$|\sum_{z\in Z(\mathbb F_p)}\operatorname{tr}(\mathrm{Frob}_z\mid\mathcal A_z)|\ll p^3$.
\end{lemma}
\begin{proof}
The cases of at most one finite parameter are
Lemmas~\ref{lem:coll_away}, \ref{lem:coll_inf} and~\ref{lem:coll_fin}.
Together with Lemma~\ref{lem:prj_partial} they show that
$j_!\mathcal A\to Rj_*\mathcal A$ is an isomorphism.
Since $\bar Z$ is proper, Lemma~\ref{lem:prj_ordinary} gives
$H_c^r(Z,\mathcal A)=H^r(Z,\mathcal A)=0$ for $r>6$.
By Lemma~\ref{lem:prj_sheaf} the coefficients have weights at most zero.
Lemma~\ref{lem:char_weights_push} for the map to a point therefore bounds
the eigenvalues on $H_c^r$ by $p^{r/2}\le p^3$ when this group is
nonzero. Apply Lemma~\ref{lem:prj_ext_trace} and the uniform dimension
bound of Lemma~\ref{lem:prj_betti}.
\end{proof}

\subsection{Completion on the projective line}\label{sec:disp_line}

\begin{definition}[Row coefficients]\label{def:prj_row}
Take a prime $p$, $a\in\mathbb F_p^\times$, $r,j,x\in\mathbb F_p$.
Put $U_{r,j}(x):=e_p(a/(rj+r^2x))$ at nonzero denominators,
$U_{0,j}(x):=e_p(-ax/j^2)$ for $j\ne0$,
and set the other entries to zero.
\end{definition}

\begin{definition}[Projective entries]\label{def:prj_matrix}
For $v=(\alpha,\beta)^{\mathsf T}\ne0$ and
$X,Y\in\mathbb P^1(\mathbb F_p)$ put $C_3(0):=1$ in
\[
 A_{a,v}(X,Y):=
 \begin{cases}
 p^{-3/2} C_3(a\det(v,X)\det(v,Y)/\det(X,Y)) & X\ne Y,\\
 -p^{-1/2}1_{\det(v,X)=0} & X=Y.
 \end{cases}
\]
\end{definition}

\begin{definition}[Zero frequency]\label{def:prj_zero}
Take $A_{a,0}$ with diagonal $(p-1)p^{-1/2}$ and off-diagonal
$-(p-1)p^{-3/2}$. Write $X_x:=[x:1]$.
In matrix entries use any column representatives of projective points.
\end{definition}

\begin{lemma}[Covariance]\label{lem:prj_cov}
For $g\in\mathrm{GL}_2(\mathbb F_p)$,
$A_{a,gv}(gX,gY)=A_{a\det g,v}(X,Y)$.
\end{lemma}
\begin{proof}
The fractions in Definition~\ref{def:prj_matrix} are unchanged by rescaling
either representative. Applying $g$ multiplies each determinant
by $\det g$ and preserves the diagonal and the vanishing tests.
The zero frequency is constant on each of the two cases in
Definition~\ref{def:prj_zero}.
\end{proof}

\begin{lemma}[Row sum]\label{lem:prj_augmented}
For $v=(\alpha,\beta)^{\mathsf T}$,
$\sum_{r,j} e_p(\alpha r+\beta j)U_{r,j}(x)\overline{U_{r,j}(y)}
=p^{3/2} A_{a,v}(X_x,X_y)$.
\end{lemma}
\begin{proof}
Take $h:=y-x\ne0$. For $r\ne0$ the variables
$Y:=j+rx$, $Y':=j+ry$ run over distinct units on the support.
The added rows of Definition~\ref{def:prj_row} supply $Y=Y'=j\ne0$.
The full sum is therefore
\[
 \sum_{Y,Y'\ne0} e_p(
 \frac{ah}{YY'}+
 \frac{(\beta y-\alpha)Y+(\alpha-\beta x)Y'}h).
\]
When both linear coefficients are nonzero, rescale $Y,Y'$ by
their respective coefficients. The product of the resulting
two variables and $ah/(YY')$ is
$a\det(v,X_x)\det(v,X_y)/\det(X_x,X_y)$.
This gives Definition~\ref{def:prj_matrix}. When one coefficient
vanishes, summing that variable gives $-1$. The remaining sum
is $-1$ if the other coefficient is nonzero and $p-1$ otherwise.
This gives one at a single vanishing and $-(p-1)$ at $v=0$.

For $h=0$ the sum is
$\sum_r e_p((\alpha-\beta x)r)\sum_{Y\ne0}e_p(\beta Y)$.
The first sum is $p1_{\alpha=\beta x}$, and the second is
$p1_{\beta=0}-1$. These are the required diagonal values.
\end{proof}

\begin{definition}[Main matrix]\label{def:prj_main}
For $v\ne0$ put $d:=[\alpha:\beta]$. Let $H_{a,v}$ agree
with $A_{a,v}$ off the row and column of $d$, setting this row
and column to zero. Write $\|\cdot\|_{S_b}$ for the $\ell^b$ norm
of the singular values and $\|\cdot\|_{\rm op}$ for their maximum.
\end{definition}

\begin{lemma}[Operator norms]\label{lem:prj_norm}
One has $\|A_{a,0}\|_{\rm op}\le\sqrt p$.
For $v\ne0$, $\|H_{a,v}\|_{\rm op}\le4$ and
$\|A_{a,v}-H_{a,v}\|_{S_1}\ll p^{-1/2}$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:prj_main}. At frequency zero the matrix is
$p^{-3/2}((p^2-1)I-(p-1)\mathbf1\mathbf1^*)$
on the $p+1$ points, proving the first bound.
The correction at $d$ has rank at most two.
It has a diagonal entry of magnitude $p^{-1/2}$ and
$p$ entries of magnitude $p^{-3/2}$ in each off-diagonal
part of the row and column. Its trace norm is at most twice
the square root of the sum of squared entries.

By Lemma~\ref{lem:prj_cov} we may arrange $v=(1,0)^{\mathsf T}$
after changing $a$ by a unit. On the finite points $H_{a,v}$
is now a convolution with kernel $p^{-3/2}C_3(a/h)$ at $h\ne0$,
zero at $h=0$. At frequency $s\ne0$ its multiplier, up to
the choice of Fourier sign, is $p^{-3/2}C_4(as)$ by taking
the fourth variable to be $sh$. At zero the three independent
unit sums give $-p^{-3/2}$. Lemma~\ref{lem:prj_sheaf} and Parseval
give the asserted bound.
\end{proof}

\begin{lemma}[Distinct directions]\label{lem:prj_distinct}
If $v_1,\ldots,v_6$ have pairwise distinct projective directions, then
$|\operatorname{tr}(\prod_{i=1}^6 A_{a,v_i})|\ll1$.
\end{lemma}
\begin{proof}
For $p\le7$ use Lemma~\ref{lem:prj_norm} and the bounded dimension.
For $p>7$ move the six directions away from infinity by a common
projective transformation, using Lemma~\ref{lem:prj_cov}.
Write $d_i:=\alpha_i/\beta_i$ and $a_i:=-a\beta_i^2$ with the
transformed parameters. For the graph of Definition~\ref{def:prj_graph}
put $K_i:=H_{a,v_i}-p^{-3/2}\mathbf e_{d_i}\mathbf e_{d_i}^*$,
where $\mathbf e_d$ denotes the coordinate vector at $d$.

Fix two successive points. At distinct points off the center the
unique $t_i$ gives $p^{-1/2}\mathrm{Kl}_3(t_i)$ equal to the
entry of $H_{a,v_i}$ by Definition~\ref{def:prj_matrix}.
The equality extends to a point at infinity by homogenization.
If precisely one point is the center, then $t_i=0$ and the
extension by zero gives zero. At equal points away from the center
there is no finite parameter. At two copies of the center every
finite $t_i$ occurs, giving $p^{-3/2}\sum_{t\ne0}C_3(t)=-p^{-3/2}$.
Thus summing the six parameters independently gives
\[
 \operatorname{tr}(\prod_i K_i)
 =p^{-3}\sum_{z\in Z(\mathbb F_p)}
 \operatorname{tr}(\mathrm{Frob}_z\mid\mathcal A_z).
\]
This is bounded by Lemma~\ref{lem:prj_graphtrace}.
By Lemma~\ref{lem:prj_norm}, replacing $K_i$ by $A_{a,v_i}$ one at a
time changes the trace by $O(p^{-1/2})$ using the trace norm for
the difference and the operator norm for the other five factors.
\end{proof}
\subsubsection{Sixth moments over a squarefree modulus}\label{sec:disp_sixth}

\begin{definition}[Product matrices]\label{def:prj_product}
Let $q$ be squarefree. For $p\mid q$ fix $a_p\in\mathbb F_p^\times$
and $g_p\in\mathrm{GL}_2(\mathbb F_p)$. For an integer column $v$ put
$A_v:=\bigotimes_{p\mid q}A_{a_p,g_p v}$. Use the scalar $1$ for an
empty product.
\end{definition}

\begin{definition}[Product rows]\label{def:prj_prodrows}
For $r,j,x\bmod q$ let $U_{r,j}(x)$ be the product of
Definition~\ref{def:prj_row} at $p\mid q$ using $a_p$.
For $v=(\alpha,\beta)^{\mathsf T}$ put
$B_v(x,y):=q^{-3/2}\sum_{r,j\bmod q}e_q(\alpha r+\beta j)
U_{r,j}(x)\overline{U_{r,j}(y)}$.
\end{definition}

\begin{lemma}[Chinese remaindering]\label{lem:prj_chinese}
Take $g_p=(q/p)^{-1}I\bmod p$ in Definition~\ref{def:prj_product}.
Then $B_v$ is the compression of $A_v$ to finite points in every component.
\end{lemma}
\begin{proof}
The additive character in Definition~\ref{def:prj_prodrows} splits into
$e_p$ with multiplier $(q/p)^{-1}$ at each $p$. The points $x\bmod q$ correspond to tuples of finite
points by the Chinese remainder theorem. Lemma~\ref{lem:prj_augmented}
therefore gives the required tensor product.
For the phase $e_q(a/(rj+r^2x))$ on unit denominators take
$a_p=(q/p)^{-1}a\bmod p$. When $r$ is a unit the product rows are
unchanged, with any nonunit denominator giving zero.
For $r$ a nonunit the original row was zero, so the added rows can
only increase the sum of squared row values with nonnegative weights.
\end{proof}

\begin{definition}[Frequency rectangles]\label{def:prj_box}
For $H,W\ge1$ put
$\mathcal R(H,W):=\{(u_1,u_2)^{\mathsf T}\in\mathbb Z^2:
0<|u_1|\le HW,\ 0<|u_2|\le H/W\}$.
Use $\mathcal R^*(H,W)$ for its vectors with $(u_1,u_2)=1$.
\end{definition}

\begin{lemma}[Primitive vectors]\label{lem:prj_lattice}
A sublattice of $\mathbb Z^2$ of index $D$ meets
$\mathcal R^*(H,W)$ in $O(1+H^2/D)$ points.
\end{lemma}
\begin{proof}
Rescale the two coordinates by $W^{-1},W$ respectively.
Determinants do not change. In the rescaled lattice choose a shortest
nonzero vector $w$ in the maximum norm, of length $s$. Assume $s\le H$,
since otherwise there are no points. For an eligible vector $u$ the
determinant $\det(w,u)$ is a multiple of $D$ of magnitude at most
$2sH$. At zero there are at most two points, since before rescaling
the vectors on the line must be primitive. For each of the
$O(sH/D)$ nonzero determinant values all points lie on one line
and have mutual distance at least $s$. There are $O(H/s)$ such
points per line, as required.
\end{proof}

\begin{definition}[Primitive moment]\label{def:prj_moment}
Put $X:=\sup_{|c_u|\le1}\|\sum_{u\in\mathcal R^*(H,W)}c_u A_u\|_{S_6}$.
Use Definitions~\ref{def:prj_product} and~\ref{def:prj_box}.
In the sixth power number the factors in the trace from one to six,
taking the adjoint at even positions.
\end{definition}

\begin{definition}[Patterns]\label{def:prj_pattern}
For $H\ge2$ label each $p\mid q$ by the first pair $ij$, $i<j$, in
lexicographic order with $[u_i]=[u_j]\bmod p$, or by zero if absent.
A pattern is the list of labels. Put $b_{ij}:=\prod_{p\text{ labelled }ij}p$
and $e_{ij}:=\log b_{ij}/\log H$ on edge $ij$.
\end{definition}

\begin{lemma}[Ordered vertices]\label{lem:prj_ordered}
For an ordered subset $S$ let $L_i$ be the total weight from $i$ to
its predecessors. At most $O(H^{2|S|-\sum_{i\in S}\min(2,L_i)})$
assignments on $S$ satisfy the internal equalities.
\end{lemma}
\begin{proof}
Choose the primitive vectors in order. At each prime assigned to
an edge joining $i$ to a predecessor the earlier vector is nonzero
modulo that prime. Thus the next vector must lie on a specified
line, an index-$p$ condition. The primes are disjoint across edges,
so the simultaneous lattice has index $H^{L_i}$ by the Chinese
remainder theorem. Lemma~\ref{lem:prj_lattice} gives $O(H^{2-\min(2,L_i)})$
choices. Multiply over the at most six positions.
\end{proof}

\begin{lemma}[Separated tests]\label{lem:prj_sign}
The indicator of one pattern is a sum of at most $2^{15\omega(q)}$
expectations of products of single-position weights bounded by one.
\end{lemma}
\begin{proof}
In Definition~\ref{def:prj_pattern} the selected pair at a prime must have equal directions, and the
earlier pairs must have unequal directions. For label zero all
fifteen pairs must have unequal directions. Expand each inequality
as one minus an equality. For each equality test use a fresh family
of independent fair signs $\xi_d$ indexed by projective directions
modulo $p$. The expectation of $\xi_{[u_i]}\xi_{[u_j]}$ is exactly
the equality indicator. Taking products and absorbing any minus
sign in one weight proves the claim.
\end{proof}

\begin{lemma}[Primitive sixth moment]\label{lem:prj_primitive}
In Definition~\ref{def:prj_moment},
$X\ll_\epsilon q^\epsilon(H^2+Hq^{1/6})$.
\end{lemma}
\begin{proof}
At any primitive vector, Lemma~\ref{lem:prj_norm} and the dimension give
$\|A_u\|_{S_6}\le C^{\omega(q)}q^{1/6}$ for an absolute $C$.
For $H<2$, Lemma~\ref{lem:prj_lattice} with $D=1$ therefore suffices.
Assume $H\ge2$ and expand the sixth power in
Definition~\ref{def:prj_moment}. The matrices are Hermitian by
$\overline{C_3(t)}=C_3(-t)$. The trace factors over the primes.
Fix one of the at most $16^{\omega(q)}$ patterns.

Suppose every nonempty induced subgraph on the six vertices has a
vertex of weighted degree at most two. Remove such vertices
successively and take reverse removal order. Each $L_i\le2$
and $H^{\sum_i L_i}=\prod_{i<j}b_{ij}=:b$.
By Lemma~\ref{lem:prj_ordered} there are $O(H^{12}/b)$ assignments.
At a prime labelled zero the trace is $O(1)$ by
Lemma~\ref{lem:prj_distinct}, since $g_p$ preserves distinctness.
At every remaining prime it is $O(p)$ by Lemma~\ref{lem:prj_norm}.
The total for this pattern is $O(C^{\omega(q)}H^{12})$.

Otherwise take an induced subgraph with vertex set $S$ of size
$s$ and every degree $d_i>2$. In a uniformly random order,
$\E[L_i]=d_i/2$ and $\min(2,L_i)\ge2L_i/d_i$.
Some order therefore has $\sum_{i\in S}\min(2,L_i)\ge s$.
Fix the vectors on $S$, with $O(H^s)$ choices by
Lemma~\ref{lem:prj_ordered}.

For each choice insert Lemma~\ref{lem:prj_sign} for the exact pattern.
Within each expectation sum the free positions before taking
absolute values. Each free matrix sum has $S_6$ norm at most $X$,
also at adjointed positions. Each fixed matrix has $S_6$ norm
at most $C^{\omega(q)}q^{1/6}$. Schatten H\"older applied to the
six factors bounds the trace by the product of these norms.
The pattern thus costs $O(C^{\omega(q)}(Hq^{1/6})^s X^{6-s})$,
increasing the absolute constant $C$.

Taking the supremum over coefficients and summing patterns gives
\[
 X^6\le C^{1+\omega(q)}
 (H^{12}+\sum_{s=2}^6 (Hq^{1/6})^s X^{6-s}).
\]
Compare with the largest term and use
$C^{\omega(q)}\ll_\epsilon q^\epsilon$ to finish.
\end{proof}

\begin{lemma}[Rectangular sixth moment]\label{lem:prj_crt}
If $K,W\ge1$ and $|c_v|\le1$,
$\|\sum_{v\in\mathcal R(K,W)}c_v A_v\|_{S_6}
\ll_\epsilon(qK)^\epsilon(K^2+Kq^{1/6})$.
\end{lemma}
\begin{proof}
Write $v=au$ with positive content $a$ and primitive $u$.
Both coordinates are nonzero, so $a\le K/W\le K$.
Set $h:=(a,q)$, $m:=q/h$ and $H:=K/a$.
For $p\mid h$ every matrix at this content has index zero and
$S_6$ norm $O(p^{2/3})$ by Lemma~\ref{lem:prj_norm}.
For $p\mid m$ replace $g_p$ by $ag_p$, still invertible.
By multiplicativity of the norm under tensor products and
Lemma~\ref{lem:prj_primitive} for modulus $m$, the norm $Y_a$ at this content satisfies
\[
 Y_a\ll_\epsilon q^\epsilon h^{2/3}(H^2+Hm^{1/6})
 =q^\epsilon(K^2 h^{2/3}/a^2+Kq^{1/6}h^{1/2}/a).
\]
The first weight sums to $O(1)$ since $h\le a$.
The second weight sums to at most
$(1+\log K)\sum_{h\mid q} h^{-1/2}$ by grouping multiples of $h$.
The triangle inequality and a renaming of $\epsilon$ prove the bound.
\end{proof}

\subsection{Averaging the completed matrices}\label{sec:disp_average}
\begin{definition}[Local parameters]\label{def:two_projective}
For $p\mid m$ use the projective matrices of Lemma~\ref{lem:prj_augmented}
with parameter $a/(m/p)$ and frequency $\nu/(m/p)$ modulo $p$.
Denote their tensor product by $A_\nu$.
View $F$ as a vector on $\prod_{p\mid m}\mathbb P^1(\mathbb F_p)$
by extending it by zero outside the finite coordinates.
\end{definition}

\begin{definition}[Dual window]\label{def:two_dual}
Take a fixed nonnegative Schwartz function $\psi_0$ on $\mathbb R^2$
majorizing the normalized row box of Definition~\ref{def:two_rows}, with
smooth compactly supported Fourier transform. Put $H:=m/\Delta$ and
$\mathcal M:=H^{-2}\sum_{\nu\in\mathbb Z^2\setminus\{0\}}\widehat\psi_0(\nu/H)A_\nu$.
\end{definition}

\begin{lemma}[Completion]\label{lem:two_complete}
One has $\mathcal W(F)\preccurlyeq \Delta^2\|F\|_2^2+
m^{3/2}|F^{\mathsf T}\mathcal M\overline F|$
and $\|\mathcal M\|_{\rm op}\preccurlyeq1$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:two_dual} use the squared modulus of the Fourier transform of a smooth
bump of integral one, dilated and multiplied by a constant.
Apply Lemmas~\ref{lem:prj_augmented} and~\ref{lem:prj_chinese} before expanding
the nonnegative window $\psi_0((e,j)/\Delta)$. Poisson summation in
each residue pair modulo $m$ gives the factor $H^{-2}$ at each frequency.
The unnormalized complete kernel is $m^{3/2}A_\nu$ on finite coordinates
by Definition~\ref{def:two_projective} and the Chinese remainder theorem. The zero frequency has operator norm
$\preccurlyeq\sqrt m$ after normalization, giving the first term.
This also holds with the empty tensor product when $m=1$.

For the remaining frequencies the operator norm of $A_\nu$ is
$\preccurlyeq(m,\nu_1,\nu_2)^{1/2}$. The sum of these bounds over the
nonzero vectors with $|\nu|\ll H$ is
$\preccurlyeq\sum_{h\mid m,\ h\ll H}\sqrt h(H/h)^2\ll H^2$,
by counting multiples of $h$. The claim follows.
\end{proof}

\begin{lemma}[Direct completion]\label{lem:two_base}
For Definition~\ref{def:two_data},
$\mathcal S_G^2\preccurlyeq (1+L)T(\Delta^2+Q^{3/2})/(\Delta N)$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:two_complete} and~\ref{lem:two_norm} in Lemma~\ref{lem:two_row_bound}.
Since $m\ll Q$ and $Y=T/(wb)$, the sum over $w,b,v$ costs at most a
product of three harmonic sums. Now $P/N^2=1/(\Delta N)$.
\end{proof}

\subsubsection{Overlaps of transformed fractions}\label{sec:disp_overlap}

\begin{definition}[Planar lattices]\label{def:amp_plane}
For a planar lattice $\Lambda$ let $\Delta_\Lambda$ be its covolume.
For a compact centrally symmetric convex body $K$ about zero with nonempty interior
let $\lambda_K$ be the least $r>0$ such that $rK$ contains a nonzero point of $\Lambda$.
\end{definition}

\begin{lemma}[Planar count]\label{lem:amp_planar}
In Definition~\ref{def:amp_plane},
$|\Lambda\cap K|\ll 1+\lambda_K^{-1}+\operatorname{area}(K)/\Delta_\Lambda$.
\end{lemma}
\begin{proof}
If $\lambda_K>1$ only the origin occurs.
Otherwise take $v\ne0$ in $\Lambda\cap\lambda_K K$.
For $w\in\Lambda\cap K$ the determinant $\det(v,w)$ is a multiple of
$\Delta_\Lambda$ of size $O(\lambda_K\operatorname{area}(K))$,
by the triangle with vertices $0,v/\lambda_K,w$.
For fixed determinant the points lie on a line parallel to $v$ and are
separated by at least $|v|$ by minimality. The difference of any two belongs
to $2K$, so each line contributes $O(1/\lambda_K)$ points.
Multiplying the bounds proves the claim.
\end{proof}

\begin{definition}[Two matrices]\label{def:amp_two}
Fix a prime $t$, $1\le W\le\sqrt t$, and integral two by two matrices $g,h$
of determinant $t$ and norm $\ll W\sqrt t$. Their images modulo $t$ are distinct
lines and neither second column vanishes modulo $t$. All scales and integers
in this subsection have at most polynomial growth in $x$.
\end{definition}

\begin{definition}[Bilinear form]\label{def:amp_form}
In Definition~\ref{def:amp_two} let $M$ have rows $(a,b),(c,d)$ and satisfy
$X^{\mathsf T}MZ=\det(gX,hZ)$ for all column vectors $X,Z$. For $1\le Y\le P$ put $D:=\max(|d|,tY/P)$.
Use integral $(u,k,v,l)$ with $0<|u|,|v|\ll Y$ and $|k|,|l|\ll P$.
\end{definition}

\begin{definition}[Representation counts]\label{def:amp_repr}
In Definition~\ref{def:amp_form} put $n:=auv+bul+ckv+dkl$ and
$L:=bu+cv+d(k+l)$. Let $R(n,L)$ count the representations of each pair
in the indicated box.
\end{definition}

\begin{definition}[Differences]\label{def:amp_diff}
In Definition~\ref{def:amp_repr} use the integer differences $(p,r,q,s')$ of two points
of equal $L$. Thus $bp+cq+d(r+s')=0$.
Put $e:=(aq+bs',cq+ds',ap+cr)$ and $z:=e_2$.
For $z\ne0$ put $\nu(e):=\gcd(e_1,e_2,e_3)$.
\end{definition}

\begin{lemma}[Difference lattice]\label{lem:amp_lattice}
In Definition~\ref{def:amp_diff}, $e$ determines the difference and lies in the
lattice $\Lambda:=\mathbb Z(b,d,-c)+t^2\mathbb Z^3$ of minimum length $\gg t/W^2$.
\end{lemma}
\begin{proof}
By Definitions~\ref{def:amp_two} and~\ref{def:amp_form},
$\det M=t^2$, $\|M\|\ll tW^2$, and $d$ is a unit modulo $t$ as
the determinant of the two second columns. In particular $(b,d)=(c,d)=1$.
The two matrix products are
$M(q,s')^{\mathsf T}=(e_1,z)^{\mathsf T}$ and
$M^{\mathsf T}(p,r)^{\mathsf T}=(e_3,-z)^{\mathsf T}$.
Inverting gives
\[
 t^2(q,s',p,r)=(de_1-bz,az-ce_1,de_3+cz,-az-be_3).
\]
The first and third coordinates show $e\in\Lambda$ since $d$ is a unit
modulo $t^2$. Conversely, for every $e\in\Lambda$ all four coordinates
on the right are divisible by $t^2$ by substitution of $(b,d,-c)$.
A nonzero $e$ therefore gives a nonzero integral difference of length
$O(W^2|e|/t)$, proving the lower bound.
\end{proof}

\begin{definition}[Plane minima]\label{def:amp_minima}
For $z\ne0$ in Definition~\ref{def:amp_diff} let $\lambda(e)$ be the minimum
of $\max(|i|,|j|,Y|H|/P)$ on nonzero integer triples $(i,H,j)$
perpendicular to $e$. Sums over $e$ count each distinct difference once.
\end{definition}

\begin{lemma}[Fixed middle coordinate]\label{lem:amp_div}
In Definition~\ref{def:amp_minima} each fixed $z$ gives $O((1+W^2Y/D)^2)$ differences.
Also $\sum_e\nu(e)/|z|\preccurlyeq P+W^4Y^2/D^2$.
\end{lemma}
\begin{proof}
For fixed $z$ the pair $(p,r)$
satisfies $bp+dr=-z$. Coprimality from Lemma~\ref{lem:amp_lattice}
gives $O(1+\min(Y/|d|,P/|b|))$ choices, with the second term in
the minimum ignored if $b=0$. This is $O(1+W^2 Y/D)$.
Indeed for $D=|d|$ use the first term. For $D=tY/P$ the same
term suffices when $|d|\ge c_0 t/W^2$ for a small absolute $c_0$.
Otherwise $|ad|\le t^2/2$ and $|bc|\ge t^2/2$, so $|b|,|c|\gg t/W^2$.
The equation $cq+ds'=z$ gives the same count.

For a fixed $\nu:=\nu(e)$ put $j_0:=(\nu,t^2)$.
The inverse formulas of Lemma~\ref{lem:amp_lattice} show that $\nu/j_0$
divides all four differences. After division, the count for fixed $z,\nu$
is $O((1+W^2Yj_0/(D\nu))^2)$. Also $\nu\ll Pj_0$ and $\nu\mid z$.
The sum of $\nu/|z|$ over nonzero multiples of $\nu$ is logarithmic.
Summing the count over $\nu/j_0\ll P$ and the three values of $j_0$
proves the second assertion.
\end{proof}

\begin{lemma}[Perpendicular vectors]\label{lem:amp_primitive}
In Definition~\ref{def:amp_minima},
$\sum_eY/\lambda(e)\preccurlyeq PY^2+W^4Y^4/D^2$.
\end{lemma}
\begin{proof}
For each $e$ choose a shortest vector $(i,H,j)$ in the indicated norm.
If $\lambda(e)>Y$ use the bound one. There are $O(PY^2)$ differences
since $p,q,r$ determine $s'$. For the others we have
\[
 0=d(e_1i+zH+e_3j)=t^2(qi+pj)+z(bi+dH-cj).
\]
The last step uses the inverse formulas of Lemma~\ref{lem:amp_lattice}.

Suppose first $qi+pj\ne0$. The nonzero integer $qi+pj$ is a multiple of
$|z|/(z,t^2)$ and its absolute value is at most $O(Y\lambda(e))$.
It follows that
\[
 \frac{Y}{\lambda(e)}\ll\frac{Y^2(z,t^2)}{|z|},\qquad
 \sum_{0<|z|\ll W^2DP}\frac{(z,t^2)}{|z|}
 \ll\sum_{h\mid t^2}\sum_{1\le k\ll W^2DP/h}\frac1k\preccurlyeq1.
\]
Here $z=cq+ds'$ gives the stated range and we used
$(z,t^2)\le\sum_{h\mid(z,t^2)}h$. The first assertion of
Lemma~\ref{lem:amp_div} now bounds this part by
$\preccurlyeq Y^2(1+W^2Y/D)^2$.

Suppose next $qi+pj=0$. Then $bi+dH-cj=0$ since $z\ne0$.
Every positive multiple of the shortest vector of norm at most $Y$
satisfies both equalities. There are at least $Y/(2\lambda(e))$
such multiples. For $(p,q)\ne(0,0)$ the number of pairs $i,j$
with $|i|,|j|\le Y$ and $qi+pj=0$ is
$O(1+Y(p,q)/\max(|p|,|q|))$. Summing over $|p|,|q|\ll Y$
costs $\preccurlyeq Y^2$, since for primitive pairs of maximum norm
$h$ there are $O(h)$ choices and $O(Y/h)$ multiples.
The pair $p=q=0$ costs $O(Y^2)$ as well.
Now $H$ is determined since $d\ne0$, and each of $O(P)$ choices of $r$
determines $s'$. Thus all these multiples cost $\preccurlyeq PY^2$,
which proves the result.
\end{proof}

\begin{lemma}[Energy bound]\label{lem:amp_energy}
In Definition~\ref{def:amp_repr},
$\sum_{n,L}R(n,L)^2\preccurlyeq Y^2P^2+W^4Y^4P/D^2$.
\end{lemma}
\begin{proof}
For each pair of representations let $(u_+,k_+,v_+,l_+)$ be their sum.
Polarizing $n$ gives $e\cdot(i,H,j)=0$, with $e$ from
Definition~\ref{def:amp_diff} and $(i,H,j):=(u_+,k_+-l_+,v_+)$.
Each such triple and $e$ give $O(P)$ pairs, by Lemma~\ref{lem:amp_lattice}
and the free choice of $k_+$. Zero difference costs $O(Y^2P^2)$.

For $z=0$ and nonzero difference we have $qi+pj=0$,
with $r,s'$ determined by $p,q$. The count of $(p,q,i,j)$ in
Lemma~\ref{lem:amp_primitive} gives $\preccurlyeq Y^2$ choices.
There are $O(P)$ choices of $H$, for a total $\preccurlyeq Y^2P^2$.
For $z\ne0$ projection onto $(i,j)$ gives the lattice
$e_1i+e_3j\equiv0\bmod |z|$ of index $|z|/\nu(e)$, with $H$ unique.
The projected norm ball of radius $Y$ in Definition~\ref{def:amp_minima}
has area $O(Y^2)$. Thus Lemma~\ref{lem:amp_planar} gives a triple count
\[
 \ll 1+Y/\lambda(e)+Y^2\nu(e)/|z|.
\]
There are $O(Y^2P)$ choices of $e$ since $p,q,r$ determine $s'$.
Lemma~\ref{lem:amp_primitive} bounds the middle sum.
The final sum is $\preccurlyeq Y^2(P+W^4Y^2/D^2)$ by Lemma~\ref{lem:amp_div}.
Multiplying by $O(P)$ proves the bound.
\end{proof}

\begin{definition}[Modulus tuples]\label{def:amp_family}
Fix positive integers $s_0\mid s$. Take squarefree $q=sm\asymp Q$ with
$m=r'm_1m_2$, $r_0:=s_0r'\asymp T_0$, $m_2\asymp M_2\ll Q/T_0$.
Use any subfamily of these tuples, each repeated $\preccurlyeq1$ times.
Let $\E$ denote their sum divided by $Q/s$.
\end{definition}

\begin{definition}[Shifted overlaps]\label{def:amp_shift}
In Definitions~\ref{def:amp_repr} and~\ref{def:amp_family} fix $0<|\ell|\ll P/T_0$.
Take $B\equiv0\bmod r'm_1$, $B\equiv\ell r_0\bmod m_2$.
Let $A$ count the representations with $m\mid n+BL+dB^2$.
Let $A'$ count those also satisfying $n(n+\ell r_0L+d\ell^2 r_0^2)\ne0$.
\end{definition}

\begin{lemma}[Exceptional pairs]\label{lem:amp_exception}
For the counts in Definition~\ref{def:amp_shift} we have $A-A'\preccurlyeq W^2 YP/\sqrt t$ and
$\E[A']\preccurlyeq (YP)^2/(Q/s)$.
\end{lemma}
\begin{proof}
The polynomial $n+BL+dB^2$ is the determinant of the vectors
$g(u,k+B)^{\mathsf T}$ and $h(v,l+B)^{\mathsf T}$.
Take either $B=0$ or $B=\ell r_0$ as an integer. In both cases the
shifted second coordinates have size $O(P)$. If the determinant is zero,
then
\[
 (bu+d(k+B))(cv+d(l+B))=-t^2 uv\ne0 .
\]
For each $u,v$ the divisor bound gives $\preccurlyeq1$ choices
of $k,l$ since $d\ne0$ by Lemma~\ref{lem:amp_lattice}.
This gives a count $\preccurlyeq Y^2$.

Alternatively, the two vectors are nonzero integral multiples
of a common primitive direction $v_0$. Each multiplier has size
$O(W\sqrt t P/|v_0|)$. It must be divisible by $t$ unless $v_0$
reduces to the corresponding image line in Definition~\ref{def:amp_two}.
Off the two lines both multipliers are divisible by $t$.
The sum of $|v_0|^{-2}$ over these directions is logarithmic
by counting in dyadic disks up to radius $O(W\sqrt t P)$.
Thus this part costs $\preccurlyeq W^2P^2/t$.

On either line at least one multiplier is divisible by $t$.
The full inverse image of the line in $\mathbb Z^2$ is $g\mathbb Z^2$
or $h\mathbb Z^2$, since both lattices have index $t$.
Their shortest lengths are $\gg\sqrt t/W$ by the inverse matrices.
Packing disks of half the shortest length shows that
the sum of $|v_0|^{-2}$ over these directions is $\preccurlyeq W^2/t$.
This part costs $\preccurlyeq W^4P^2/t$.
The geometric mean with the first count proves the exceptional bound.

For $A'$ we have $r'm_1\mid n\ne0$.
Given $(n,L)$ this determines $r',m_1$ up to a divisor factor.
It also fixes $r_0$. Then $m_2$ divides the nonzero integer
$n+\ell r_0L+d\ell^2r_0^2$, giving another divisor factor.
Summing over $O((YP)^2)$ representations and normalizing
proves the mean estimate.
\end{proof}

\begin{definition}[Overlap scale]\label{def:amp_oscale}
For the shifts of Definition~\ref{def:amp_shift} put
\[
 \mathcal J:=(Y^2P^2+t^2P^3)(1+M_2/(DP))/(Q/s)^2.
\]
\end{definition}

\begin{lemma}[Overlap]\label{lem:amp_overlap}
In Definition~\ref{def:amp_oscale},
$\E[(A/(YP))^2]\preccurlyeq W^4/t+W^8\mathcal J$.
\end{lemma}
\begin{proof}
Fix a tuple and put $j_0:=(m_2,\ell)$. For $A'$ both divisibility
conditions from Definition~\ref{def:amp_shift} imply $j_0 r'm_1\mid n$,
since $(m_2,r'm_1)=1$ and $j_0$ divides $n$.
By Definition~\ref{def:amp_form}, $|n|\ll W^2 DP^2$ and $|L|\ll W^2DP$.
There are $O(W^2 DP^2/(j_0 r'm_1))$ choices for the nonzero $n$.
For each, the congruence at $m_2$ determines $L$ modulo $m_2/j_0$
since $(r_0,m_2)=1$. Thus there are $O(1+W^2DP j_0/M_2)$ choices for $L$.
As $r'm_1\asymp (Q/s)/M_2$, the number of pairs $(n,L)$ is
\[
 \ll \frac{W^4 D^2 P^3}{Q/s}(1+M_2/(DP)).
\]
Apply Cauchy--Schwarz to the sum of $R(n,L)$ over these pairs.
Each pair occurs for $\preccurlyeq1$ tuples by the divisor argument
of Lemma~\ref{lem:amp_exception}. Lemma~\ref{lem:amp_energy} therefore gives
\[
 \E[(A')^2]\preccurlyeq
 \frac{W^4 D^2 P^3}{(Q/s)^2}(1+M_2/(DP))
 (Y^2P^2+W^4Y^4P/D^2)
 \ll W^8(YP)^2\mathcal J.
\]
The last step uses $D\ll tW^2$. Since every $m$ has $\preccurlyeq1$ factorizations,
$\E[1]\preccurlyeq1$.
Adding the squared exceptional bound of Lemma~\ref{lem:amp_exception}
and dividing by $(YP)^2$ proves the result.
\end{proof}

\subsubsection{Sublattices of prime index}\label{sec:disp_lattice}

\begin{definition}[Parameter of the amplification]\label{def:gain_parameters}
Put $R':=Q^{5/6}/\Delta$, $A_*:=\min(Q,(R')^2)$.
Suppose $A_*\gg1$, $L\ll1$ and $T_0\ll P$.
Put
$\Omega:=A_*^{-1/6}+((L^2+A_*^2P^3/Q^2)(1+P/T_0))^{1/6}$.
\end{definition}

\begin{definition}[Bases]\label{def:gain_bases}
For a prime $t\asymp A_*$ coprime to $m$, give each line modulo $t$
one oriented basis $g$ of its inverse image in $\mathbb Z^2$, as columns.
Use a shortest vector first and reduce the other column along it.
Group by the first length $\asymp\sqrt t/W$ for dyadic $1\le W\le\sqrt t$.
Write $\mathcal B_W$ for a group and $J_W:=t/W^2$.
\end{definition}

\begin{definition}[Change of input]\label{def:gain_input}
Put $S(u,v):=(v,u)$,
$g^\flat:=S\operatorname{adj}(g)S$ and $F_g(X):=F(gX)$ on the projective product.
Write $C(g,h)$ for the count of pairs of input points with equal images under
$g^{-1},h^{-1}$, using $0<|r|\ll Y$, $(r,m)=1$ and $|k|\ll P$ for the fractions $(k+B)/r$.
\end{definition}

\begin{lemma}[Sizes and multiplicities]\label{lem:gain_count}
One has $|\mathcal B_W|\ll J_W$ and $\|g\|\ll W\sqrt t$.
Each image line of $g^\flat$ modulo $t$ occurs $O(W^4)$ times.
\end{lemma}
\begin{proof}
Each lattice of Definition~\ref{def:gain_bases} has index $t$. A square of side $O(\sqrt t)$ contains
two distinct integral points of the same coset, so the shortest
nonzero vector has length $O(\sqrt t)$. It is primitive in the lattice
and extends to a basis by B\'ezout's identity. After reduction the
parallel component of the second vector is bounded by half the first
length and the perpendicular component equals $t$ divided by that length.
The first vector determines the line and has $O(t/W^2)$ possibilities,
absorbing bounded primes in the constants.

Two matrices $g^\flat,h^\flat$ with the same image generate the same lattice,
since both lattices have index $t$. Their transition matrix is integral
of determinant one and norm $O(W^2)$ by the inverse formula.
There are $O(Z^2)$ integral determinant-one matrices of norm $\ll Z$ for $Z\ge1$.
Indeed the first column is primitive. At dyadic length $z$ it has
$O(z^2)$ choices and the second column has $O(1+Z/z)$ choices by
the determinant equation. Summing proves the multiplicity assertion.
\end{proof}

\begin{definition}[Average at fixed common factors]\label{def:gain_average}
Fix $\ell,t$, the bases, $s$ and its factors in $r_0,q_1,q_2$. Put $\E_s[X]:=(Q/s)^{-1}\sum X$
over these tuples, allowing any further restriction. Write $r_0=s_0r'$ with
$s_0\mid s$. Put $m=r'm_1m_2$ by removing the fixed factors of $s$.
Use dyadic ranges $m_i\asymp M_i$.
\end{definition}

\begin{lemma}[Second moment of intersections]\label{lem:gain_moment}
For $g,h\in\mathcal B_W$ with different image lines of $g^\flat,h^\flat$
and $W\le c_0\sqrt t$ for sufficiently small $c_0$,
$\E_s[C(g,h)^2]\preccurlyeq W^{12}s^2(PY)^2\Omega^6$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:gain_input}. The two second columns of $g^\flat,h^\flat$ are nonzero modulo $t$
by the size bound and the choice of $c_0$. Swapping coordinates,
an input is $(r,k+B)^{\mathsf T}$. Thus equality of the transformed
projective points requires the determinant congruence of Lemma~\ref{lem:amp_overlap}
for the two matrices $g^\flat,h^\flat$. Here $B$ is zero modulo $r'm_1$
and $\ell s_0r'$ modulo $m_2$, and $|\ell|r_0\ll P$.
The multiplicity bound of Lemma~\ref{lem:disp_size} applies with the fixed factors
restored. Also $\E_s[1]\preccurlyeq1$.

The exceptional pairs with either integer determinant zero contribute
$\preccurlyeq W^2PY/\sqrt t$ pointwise by Lemma~\ref{lem:amp_exception}.
For the other pairs the first moment is $\preccurlyeq (PY)^2s/Q$.
If $PYt\le Q$, use $C(g,h)\preccurlyeq PY(1+PY/m)\ll sPY$
up to subpower factors by Cauchy--Schwarz and the proof of
Lemma~\ref{lem:two_norm} with all denominators, since $PY/Q\le L$.
The resulting second moment for these pairs is $\preccurlyeq s^2(PY)^2/t$.

If $PYt>Q$, use Lemma~\ref{lem:amp_overlap}. Its factor
$1+M_2/(DP)$ is $\ll1+P/T_0$ since $D\ge tY/P$, $tY>Q/P$ and
$M_2\ll Q/T_0$. This gives
\[
 \E_s[C(g,h)^2]\preccurlyeq
 W^8(PY)^2(t^{-1}+s^2(L^2+A_*^2P^3/Q^2)(1+P/T_0)),
\]
since $Y\le T$ and $t\asymp A_*$. The box conditions
$1\le Y\le P$ in Lemmas~\ref{lem:amp_exception} and~\ref{lem:amp_overlap}
allow fixed factors by enlarging the box by absolute constants.
Both bounds give the assertion.
\end{proof}

\begin{definition}[Average of rank one matrices]\label{def:gain_density}
For $|\xi_g|\le1$ put
$\rho:=J_W^{-1}\sum_{g\in\mathcal B_W}\xi_g\overline{F_g}F_g^{\mathsf T}$.
Let $D_W$ be the supremum of $\|\rho\|_{S_{6/5}}$ over these coefficients
and all inputs of Definition~\ref{def:two_frac} with the fixed $s$.
\end{definition}

\begin{lemma}[Schatten dual norm]\label{lem:gain_dual}
In Definitions~\ref{def:gain_average} and~\ref{def:gain_density},
$\E_s[D_W]\preccurlyeq W^2s^{1/3}PY\Omega$.
\end{lemma}
\begin{proof}
Since $L\ll1$, Lemmas~\ref{lem:two_norm} and~\ref{lem:gain_count} give
$\|\rho\|_{S_1}\preccurlyeq PY$. If $W>c_0\sqrt t$ this suffices
since $W^2\Omega\gg1$. Otherwise expand the squared Hilbert--Schmidt norm.
For each $g$, at most $O(W^4)$ indices $h$ have the same image line
for the two transformed matrices. Their inner products are bounded by
$\preccurlyeq PY$. For different lines we bound the absolute inner product
by $C(g,h)$ by expanding the entries of the two vectors. Consequently
\[
 \sup_{F,\xi}\|\rho\|_{S_2}^2
 \preccurlyeq \frac{W^4(PY)^2}{J_W}
 +\frac1{J_W^2}\sum_{g,h}^{\ne}C(g,h)^2,
\]
where the superscript selects different lines.
The average of this bound is $\preccurlyeq W^{12}s^2(PY)^2\Omega^6$
by Lemma~\ref{lem:gain_moment} and $W^4/J_W=W^6/t$.
H\"older on singular values gives
$\|\rho\|_{S_{6/5}}\le\|\rho\|_{S_1}^{2/3}\|\rho\|_{S_2}^{1/3}$.
H\"older in the tuples and $\E_s[1]\preccurlyeq1$ finish the proof.
\end{proof}

\begin{definition}[Dual lattice coordinates]\label{def:gain_freq}
For each $g$ use $\nu=gz$ with $z\in\mathbb Z^2$ and
$K:=H/\sqrt t$. Let $A_z^{(t)}$ be $A_z$ with the local phase parameters
multiplied by $t$. An axial vector has precisely one nonzero coordinate.
\end{definition}

\begin{lemma}[Decomposition over the lines]\label{lem:gain_split}
For $K\ge1$ and Definition~\ref{def:gain_freq},
$|F^{\mathsf T}\mathcal M\overline F|\preccurlyeq
 PY(t^{-1}+K^{-1})+(1+m^{1/6}/K)\sum_W W^{-2}D_W$.
\end{lemma}
\begin{proof}
Sum over the $t+1$ lines modulo $t$. Every $\nu\not\equiv0\bmod t$
occurs once. The other nonzero vectors occur $t$ extra times.
The cost after division by $H^2$ is $\preccurlyeq PY/t$ by
the operator estimate in Lemma~\ref{lem:two_complete} applied to $\nu/t$,
since $t$ is a unit modulo $m$. Here $\|F\|_2^2\preccurlyeq PY$.

For $\nu=gz$ the support of the weight requires
$|z_1|\ll KW$, $|z_2|\ll K/W$, by the lengths of the columns and the
inverse formula. On either axis $z=n e_i$ the operator norm costs
$\preccurlyeq(m,n)^{1/2}$ since $g$ is invertible modulo $m$.
Summing over $0<|n|\ll KW$ costs $\preccurlyeq KW$ by counting multiples
of divisors of $m$. By Lemma~\ref{lem:gain_count} the contribution to the
form after division by $H^2=tK^2$ is $\preccurlyeq PY/(WK)$ per group.

For the remaining vectors Lemma~\ref{lem:prj_cov} gives exactly
$F_g^{\mathsf T} A_z^{(t)}\overline{F_g}$ in the form.
The weight $\widehat\psi_0(gz/H)$ is a sum of products of bounded
weights in $g$ and $z$ with absolutely summable coefficients of bounded
total size. Indeed, as a function of $z_1/(KW),z_2W/K$, its derivatives
of every fixed order are uniformly bounded by the two column estimates.
Apply a compact cutoff equal to one on the common support and expand
in a Fourier series on a larger fixed box. For each separated term
the sum over $g,z$ is $J_W$ times the trace of the product of $\rho$
and the weighted sum of $A_z^{(t)}$. Schatten H\"older and
Lemma~\ref{lem:prj_crt} bound this by
$\preccurlyeq J_W D_W(K^2+Km^{1/6})$.
Division by $H^2$ gives the stated sum.
\end{proof}

\begin{lemma}[Averaged quadratic form]\label{lem:gain_form}
In Definition~\ref{def:gain_parameters},
$\E_s[\sup_{v,F,a}|F^{\mathsf T}\mathcal M\overline F|]
 \preccurlyeq PY s^{7/6}\Omega$ for the fixed $s$.
\end{lemma}
\begin{proof}
If $A_*\le(\log x)^3$, Lemmas~\ref{lem:two_complete} and~\ref{lem:two_norm}
suffice since $\Omega^{-1}\preccurlyeq1$.
Otherwise choose a list of $\lceil C\log x\rceil$ primes of size
$\asymp A_*$, for fixed sufficiently large $C$.
There are enough primes since $\binom{2n}{n}\ge4^n/(2n+1)$ and
the contribution of each prime to this binomial coefficient is at most
$2n$, by summing the differences of the floors over its powers.
Thus $\pi(X)\gg X/\log X$. Conversely the primes in $(n,2n]$ divide
$\binom{2n}{n}\le4^n$, giving $\pi(X)\ll X/\log X$ by dyadic summation.
Take the ratio of the endpoints of the prime interval sufficiently large.
Each $m$ has $O(\log x)$ prime divisors, so we may partition by the
first prime $t$ in the list not dividing $m$.

Now $K\gg Q^{1/6}/s$ since $t\ll(R')^2$. If $K<1$, use the same direct bound since
$s\gg Q^{1/6}$ and $\Omega\gg Q^{-1/6}$.
For $K\ge1$, combine Lemmas~\ref{lem:gain_split} and~\ref{lem:gain_dual}.
The two error terms are $\ll s\Omega$ after division by $PY$, since
$t^{-1}\ll\Omega$ and $K^{-1}\ll sQ^{-1/6}$.
The coefficient $1+m^{1/6}/K$ is $O(s^{5/6})$.
Summing over $W$ therefore gives the stated estimate.
\end{proof}

\begin{definition}[Completion factor]\label{def:gain_result}
For the data of Definition~\ref{def:two_data} put $R':=Q^{5/6}/\Delta$ and
\[
 \mathcal G:=\min(1,Q^{-1/6}+(R')^{-1/3}
 +(L^2P/T_0)^{1/6}+(R')^{2/3}(P^4/(Q^2T_0))^{1/6}).
\]
\end{definition}

\begin{lemma}[Two-variable completion]\label{lem:gain_conclusion}
In Definitions~\ref{def:two_data} and~\ref{def:gain_result},
$\mathcal S_G^2\preccurlyeq(1+L)T(\Delta^2+Q^{3/2}\mathcal G)/(\Delta N)$.
\end{lemma}
\begin{proof}
For a nonempty family $T_0\ll P$ because $1\le|\ell|\ll P/T_0$.
If $R'\le1$ or $L\ge1$ then $\mathcal G\gg1$, so use Lemma~\ref{lem:two_base}.
Otherwise Definition~\ref{def:gain_parameters} applies. We have
$\min(1,\Omega)\ll\mathcal G$, since $A_*^{-1/6}$ is the maximum
of $Q^{-1/6},(R')^{-1/3}$, $A_*^2\le(R')^4$ and $1+P/T_0\ll P/T_0$.
Here the sixth root of a sum of nonnegative terms is at most the sum
of their sixth roots.
Use Lemma~\ref{lem:two_row_bound} and split the two terms of Lemma~\ref{lem:two_complete}.
The zero term is bounded as in Lemma~\ref{lem:two_base}.

For fixed $w,b$ and tuple there are $\preccurlyeq1$ choices of $v$
by the argument of Lemma~\ref{lem:two_row_bound}. Group by $s=(q,v)$ and its
three factors, at divisor cost per $s$. For each fixed allocation
the average $\langle\cdot\rangle$ on the selected tuples is $s^{-1}\E_s$.
Lemma~\ref{lem:gain_form} bounds the sum of the nonzero terms at these $w,b$
by
\[
 \preccurlyeq\sum_{s\ll Q}s^{-1}(Q/s)^{3/2}PY s^{7/6}\Omega
 \ll Q^{3/2}PY\Omega .
\]
The last step uses $\sum_s s^{-4/3}<\infty$.
Sum $Y=T/(wb)$ harmonically and use $P/N^2=1/(\Delta N)$.
Taking also Lemma~\ref{lem:two_base} gives the minimum.
\end{proof}

\subsection{The smaller bilinear range}\label{sec:disp_margins}

\begin{definition}[Exponents]\label{def:apply_range}
Use Definition~\ref{def:disp_conventions}. Let $a$ denote the base level and $f$ the length gap.
Take $0.525858\le a\le0.544300$, $a\le\theta\le a+\eta/8$,
$4a-1.702490\le\gamma\le4a-1.6977$.
Take $\delta:=t(\Delta)\in[0.297121,0.297500]$ and
$f:=\gamma-\sigma\in[\eta/4,9\eta/4]$.
\end{definition}

\begin{definition}[Divisor sizes]\label{def:apply_div}
In Definitions~\ref{def:disp_factors} and~\ref{def:disp_blocks} suppose
$u-h\in[\eta/4,17\eta/4]$. Set $p:=\gamma-\delta$,
$\lambda:=2\theta-\sigma-\delta+u$, $\rho:=5\lambda/6-\delta$,
$l:=1-2\gamma-\epsilon_0$ and
$\omega:=\min(\lambda,2\rho,2l-f,2\lambda-3p-f-4\rho)/6$.
Allow fixed scale factors in the sizes, hence $O(1/\log x)$ in the exponents.
\end{definition}

\begin{lemma}[Margins]\label{lem:apply_margin}
In Definitions~\ref{def:apply_range} and~\ref{def:apply_div},
$p-h-u\ge3\eta/4$ and $\gamma+\delta-3\lambda/2-h-u+\omega\ge119\eta$
up to the scale errors.
\end{lemma}
\begin{proof}
Use units of $\eta$ and let $A:=a/\eta$, $B:=(\theta-a)/\eta$,
$C:=f/\eta$, $D:=\delta/\eta$, $E:=(u-h)/\eta$ and
$Z:=(\gamma-4a+1.702490)/\eta$. These variables run in the box
\[
 [525858,544300]\times[0,1/8]\times[1/4,9/4]\times
 [297121,297500]\times[1/4,17/4]\times[0,4790].
\]
In these units $\gamma$ is $4A-1702490+Z$, $h$ is
$2A+2B-10^6+C$ and $\lambda$ is
$702490+4B+2C+E-D-Z$. Each expression to be minimized is affine
after selecting one of the four branches. For each positive coefficient
use the lower endpoint of its interval and for each negative coefficient
use the upper endpoint. This gives $3/4$ for the first bound and, in
the order in Definition~\ref{def:apply_div}, the four minima
\[
 \frac{649409}{12},\qquad
 \frac{1072}{9},\qquad
 \frac{1024199999}{300000},\qquad
 \frac{51805}{9}.
\]
The smallest is greater than $119$.
The same substitutions give
$0.4009\le\sigma<0.4795$, $h<0.089$, $2\theta-\sigma<0.651$
and $l>0.0409$.
\end{proof}

\begin{lemma}[Bound on the completion average]\label{lem:apply_completion_average}
In Definitions~\ref{def:apply_range} and~\ref{def:apply_div}, for nonempty frequency ranges,
$\mathcal S_G^2\preccurlyeq c^2 x^{-7\eta/10}/(E^2 V)$.
\end{lemma}
\begin{proof}
Use the notation of Definitions~\ref{def:disp_unmatched}, \ref{def:disp_twins}
and~\ref{def:two_data}. We have
\[
 Q\ll\frac{x^\lambda}{E^2g^2V},\qquad
 T\ll\frac{cx^{h+u+\epsilon_0}}{E^2gV},\qquad
 L\asymp cg x^{-l},\qquad P/T_0\asymp x^f .
\]
The first two bounds use $U\ll x^u$ and $G\ge1$.
For the third, the common factor $U/G$ cancels and
$L=JN/(RZ)$. The last equality of scales uses $P/T_0=N/R$.
Since $c\le V$, Lemma~\ref{lem:apply_margin} gives $T\ll P$.
Nonempty ranges have $J\ge1$ and $G\ll U$, so $T\gg1$.

Multiply the four terms of Definition~\ref{def:gain_result} by $Q^{3/2}$.
After inserting $R'$ their respective powers of $Q$ are
$4/3,11/9,3/2,31/18$, keeping $L$ at its preceding scale.
They are all positive. In the third term
$(cg)^{1/3}\le(E^2g^2V)^{3/2}$. Substitution of the bound for $Q$
therefore gives $Q^{3/2}\mathcal G\ll x^{3\lambda/2-\omega}$.
By Lemma~\ref{lem:gain_conclusion} and $1+L\ll cg$ we obtain
\[
 \mathcal S_G^2\preccurlyeq\frac{c^2}{E^2 V}
 (x^{h+u+\epsilon_0-p}
 +x^{h+u+\epsilon_0+3\lambda/2-\omega-\gamma-\delta}).
\]
Both powers are at most $x^{-7\eta/10}$ up to constants by
Lemma~\ref{lem:apply_margin} and $\epsilon_0=10^{-5}\eta$.
\end{proof}

\begin{lemma}[Progression sum]\label{lem:apply_save}
In Definitions~\ref{def:disp_progression}--\ref{def:disp_cond},
with the sizes of Definitions~\ref{def:apply_range} and~\ref{def:apply_div}, $\mathcal D\ll_A x(\log x)^{-A}$ for every $A>0$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:apply_margin} and $f\ge\eta/4$ give the hypotheses of
Lemmas~\ref{lem:disp_small} and~\ref{lem:disp_reduction}.
The lower bound on $U$ in Lemma~\ref{lem:disp_size} gives
$J/U\ll cg x^{h-u+\epsilon_0}\ll cg x^{-0.24\eta}$.
Hence the sum of $H_G/G$ over the dyadic $G$ is
$\preccurlyeq cg x^{-0.24\eta}$ and the sum of $(1+H_G)/G$
is $\preccurlyeq cg$. Using Lemma~\ref{lem:apply_completion_average} for the second part
of Definition~\ref{def:disp_rem} gives
\[
 \mathcal R_E\preccurlyeq x^{-\eta/10}
 \sum_{g,v_1,v_2}\sum_{c\mid V}
 (\frac1{\sqrt c\,gV}+\frac1{\sqrt E\,gV^{5/4}})
 \preccurlyeq x^{-\eta/10}.
\]
The first bound takes square roots separately and weakens the
exponents $0.12\eta$ and $0.175\eta$ to $\eta/10$.
The second uses the divisor bound and harmonic summation.
Thus $\mathcal B_E\preccurlyeq x^{-\xi}$ since
$R/N=x^{-f}$ and $\xi=10^{-8}$. Lemma~\ref{lem:disp_first} and
the harmonic totient bound in Lemma~\ref{lem:disp_small} give
$|\mathcal D_+|/x\preccurlyeq x^{-\xi/2}$.
Adding the small conductors from that lemma proves the claim.
\end{proof}

\subsection{Divisor choices and mixed tests}\label{sec:dist_small}

\begin{definition}[Additional bilinear range]\label{def:pr_short_range}
Take mixed pairs of total length at most $T$ with $T_0\le T\le0.5443$
as in Definition~\ref{def:dist_levels}. Put $a_\flat(T):=4T-1.7024$ and
$a_\natural(T):=4T-1.702490$. For the second lift take
$a_\natural(T)\le\gamma\le4T-1.6977$ and $T<\theta\le T+\eta/8$.
\end{definition}

\begin{definition}[Four capacities]\label{def:pr_short_cap}
Put $d_1:=0.2975$ except for ordinary outer roots
with $C>0.2$ in Lemma~\ref{lem:ordinary_outer}. For these put $d_1:=0.297373$
if $C\le0.202625$ and $d_1:=0.297123$ otherwise.
Put $(d_2,d_3,d_4):=(\gamma-d_1-\eta/4,1/2-\gamma,\theta-1/2+\eta/4)$.
\end{definition}

\begin{definition}[Divisors for the second lift]\label{def:pr_short_div}
In Definition~\ref{def:pr_short_range} use $B=B_1B_2B_3B_4$ and $f:=\gamma-t(B_1B_2)$.
Require
\[
 t(B_1)\in[0.297121,0.2975],\quad f\in[\eta/4,9\eta/4],\quad
 2t(B_4)-2\theta+1-f\in[\eta/4,17\eta/4].
\]
\end{definition}

\begin{lemma}[Second lift]\label{lem:pr_short_pack}
For total length above $0.4999$, Lemmas~\ref{lem:dist_lift} and~\ref{lem:dist_mesh}
apply in Definition~\ref{def:pr_short_range}. The second lift gives the factors of Definition~\ref{def:pr_short_div}.
\end{lemma}
\begin{proof}
The original arguments use only $T\ge T_0$ on mixed pairs.
For the second lift take $Z:=x^{T+\eta/8}/q_0\ge x^{\eta/10}$
and $h:=\lceil32t(Z)/\eta\rceil$ in Lemma~\ref{lem:dist_lift}.
The new primes have lengths in $[\eta/64,\eta/32]$ since
$t(Z)/h\ge\eta/42$. The omitted multiples therefore cost
$(x/q_0)x^{-\eta/64+o(1)}$. The remaining estimates there are unchanged.
All primes added are below $x^{2\eta}$, so Lemma~\ref{lem:dist_tails}
continues to hold.

Definition~\ref{def:pr_short_cap} gives $d_2\ge0.10344175$.
Use $y_0$ of Lemmas~\ref{lem:outer_two} and~\ref{lem:ordinary_outer}.
First place the full union of the parent primes of length at least $y_0$,
assigning common primes to the outer parent.
For an exceptional outer root use Lemma~\ref{lem:cross_pack}
or~\ref{lem:many_pack} since
$d_2+d_3=0.20249975$. For ordinary ones proceed as follows.
For at most three such primes put up to two, largest first, in part one
since $2(0.14825)<d_1$. Put any third in part two as its length is at most $0.1$.

With at least four primes and $C>0.2$ take $u,v$ from Lemma~\ref{lem:ordinary_outer}.
If $v\le d_3$, put it in part three and the smallest inner length in part two.
The others total at most $0.14825+0.1975-0.04975<d_1$.
Otherwise $u<C-d_3<d_2$ since $d_2+d_3$ is $0.20262675$ or
$0.20287675$, respectively. Put $u$ in part two. The remaining total is
at most $0.1975+0.09975<0.297373$ in the first case. In the second,
$u>0.10525$ gives $v\le0.097375$ and $0.1975+0.097375<0.297123$.

For $C\le0.2$ we have $d_2+d_3=0.20249975$.
Put the smallest in part three if possible, the next smallest in part two
and the others in part one since $0.3975-2y_0=0.2975$. The second smallest
is at most $0.1$. Otherwise every length exceeds $d_3$.
If one parent has at least three primes, $d_3<0.2/3$,
so its two smallest sum to at most $0.4/3<d_2$ and the rest again fit in part one.
In the remaining case each parent gives two primes.
Put the larger from the outer parent in part two, since its length is
at most $0.2-d_3<d_2$. The others total at most $0.1975+0.1=d_1$.

Remove primes absent from $B$, which only frees space.
Insert primes longer than $2\eta$ still unassigned as in
Lemma~\ref{lem:dist_four}. A first failure would contradict
Lemma~\ref{lem:pr_tag_insert} since $\theta-d_4=0.49999975$.

Fill part one greedily to $d_1$ with the remaining primes, stopping before
overflow. Add its deficit to the capacity $d_2$ of part two.
Fill part two greedily to this new capacity, writing $e$ for its deficit.
Immediately after the transfer the remaining capacities sum to the length left. Hence both deficits lie in $[0,2\eta]$ and
$f=\eta/4+e$.
Now fill part three to $d_3+e/2$ in the same way. At this stage the unused
length covers the old deficit in part three plus $e$, so its new deficit
$w$ is at most $2\eta$. Put the rest in part four.
Then $t(B_4)=d_4+e/2+w$ and $2t(B_4)-2\theta+1-f=\eta/4+2w$.
\end{proof}

\begin{lemma}[Bilinear estimate at smaller lengths]\label{lem:pr_short_bilinear}
For the mixed pairs of Definition~\ref{def:pr_short_range}, the localized bilinear groups
of shorter length $\gamma\ge a_\natural(T)$ and property S have discrepancy $\mathcal E$.
\end{lemma}
\begin{proof}
Above $4T-1.6977$ use the two-divisor part of
Lemma~\ref{lem:dist_bilinear}.
For the remaining lengths take the shorter group as $\beta$ at scale
$N=x^\gamma$ and the other as $\alpha$ at scale $M=x/N$.
Their product scale is comparable to $x$, so this choice only affects
fixed support constants. The groups are independent of the modulus and
satisfy the bounds of Definition~\ref{def:disp_coeff}.
Use an interval $I$ containing both rescaled supports in
Definition~\ref{def:disp_conventions}. This keeps the shorter group intact
when applying property S.

First fix one unit at each prime. For original length sums at most
$0.4999$ the modulus is at most $x^{0.49995}$ for large $x$.
The proof of Lemma~\ref{lem:disp_small} then applies to all nonprincipal
characters, since every conductor is at most $x^{0.49995}$.
For larger sums use the second lift of Lemma~\ref{lem:pr_short_pack}.
Impose the congruence modulo the full $B$, including $W_0$, with
the chosen units. Its unit mean removes precisely the principal
character modulo $B$.

Choose one factorization per $B$ from that lemma. Take
$r=B_1B_2$, $s_0=B_3B_4$ and $z_0=B_4$ before squaring.
Group by $d_1$ and dyadic scales $R,\widehat D$ of $r,B_1$.
Within each block choose for every $r$ one of the occurring divisors
$B_1$ as $d$ for all its complements. Only $d\mid r$ and its size
are required in Definition~\ref{def:disp_factors}, so this leaves $z_0$
and every chosen split unchanged.

Here $T$ denotes the level of Definition~\ref{def:pr_short_range},
while the completion scale in Definition~\ref{def:two_data} is $\widehat T$.
In Definition~\ref{def:apply_range} take $a=T$, $\theta=T+\eta/8$,
$\sigma=t(R)$ and $\delta=t(\widehat D)$. Up to $O(1/\log x)$
we have $\delta\in[0.297121,0.297500]$ and
$f=\gamma-\sigma\in[\eta/4,9\eta/4]$.
The two copies of Definition~\ref{def:disp_blocks} share $r$.
Thus $u-h$ is the average of their two values of
$2t(B_4)-2t(B)+1-(\gamma-t(r))$ up to the same scale error,
where $h=2\theta-1+f$. Lemma~\ref{lem:pr_short_pack} puts this average
in $[\eta/4,17\eta/4]$, as required by Definition~\ref{def:apply_div}.
Taking $\lambda_B$ of modulus one to make each discrepancy nonnegative
and using Lemma~\ref{lem:apply_save} now gives every logarithmic saving
for the sum of absolute discrepancies. Each variable has $O(\log x)$ scales.

To pass to Definition~\ref{def:ext_prime_error}, write $\Lambda:=\log x$.
For either family of moduli the discrepancy in any one unit class is
$\ll (x/B)\Lambda^{O(1)}$. Indeed the convolution at $m\asymp x$
is bounded by $\Lambda^J\tau(m)^J$ for fixed $J$.
Group its prime factors of size at most $x^{0.1}$, with multiplicity,
greedily into products at most $x^{0.1}$. Two successive groups have
product above $x^{0.1}$, so there are boundedly many groups and
boundedly many larger primes. Submultiplicativity gives
$\tau(m)^J\ll\sum_{e\mid m,\,e\le x^{0.1}}\tau(e)^{J'}$
for fixed $J'$ by taking a group of maximal divisor count.
In a unit class multiples of $e$ cost $O(x/(eB))$ since $eB<x$.
The harmonic divisor bound of Lemma~\ref{lem:disp_small} applies to
the class and hence to its mean.

For $\tau(B)>\Lambda^K$ insert $\tau(B)\Lambda^{-K}$ into this
bound and sum with the prescribed divisor weight, choosing $K$
large by the same moment estimate. Otherwise choose independently
a uniform entry from each prime list of bounded size $C$.
A maximizing class is selected with probability at least
$C^{-\omega(B)}\ge\Lambda^{-K\log C/\log 2}$ since $B$ is squarefree.
Thus the coherent estimate absorbs the maximum and all fixed
divisor weights. This gives the bounded-list transfer of Lemma~\ref{lem:dist_transfer}.
For the second lift include one independent uniform
unit at each prime in the lists as in Lemma~\ref{lem:dist_lift}.
The averaging and removal of the added coprimality condition in
Lemma~\ref{lem:pr_short_pack} give the assertion on the original moduli.
\end{proof}

\begin{definition}[Layer list tests]\label{def:pr_layer_lists}
For $0\le\nu\le69$ use $T_\nu$ of Definition~\ref{def:dist_levels}
and set $a:=a'_\nu$ of Definition~\ref{def:pr_shift_test}, $b:=1-2a$.
In the tests at $171$ retain the prime and only those composite lists
with lengths at least $b$ and no subset sum in $[a,1-a]$.
Use the original bins, with $z:=0.255$, $r:=0.28$. On these lists use
the keys of Definition~\ref{def:prime_revised} at $171$, distinguishing all
sorted bin patterns even for subsets of size at least four. Set each key to zero elsewhere.
\end{definition}

\begin{lemma}[Replacements on layers]\label{lem:pr_layer_valid}
For any key $C$ of Definition~\ref{def:pr_layer_lists},
$g_i C\in\mathcal E$ for mixed pairs through $T_\nu$.
\end{lemma}
\begin{proof}
Here $0.400943\le a\le0.423479$ and $0.153042\le b\le0.198114$.
For the rough expansions and property S use Lemma~\ref{lem:pr_last_s}.
The retained lists belong to the original
support at $171$ since $a<171/400$. Low subsets there are still low at $a$. A sum below $171/400$ cannot be above $1-a$, so on the new support it is below $a$.
Conversely any sum below $a$ is below $171/400$.
Thus the same integer tests on the retained cells give the desired counts.

Take a single key on all lists, even those lying in cells with zero volume.
Apply the marked argument of Lemma~\ref{lem:dist_marks} at $T_\nu,a$.
The marks may be weighted by any fixed function of their bins.
For a high marked subset set aside one eligible mark below $z$ leaving a low sum.
For $K_{\rm tr}$ its smallest mark has length at most $a/2<z$.
At a first crossing use Lemma~\ref{lem:pr_short_bilinear}
since $a+b=1-a$. Without a crossing
the smooth length is at least $1-a-z-o(1)$. The margin
$1-a-z-(2(T_\nu+5\eta)-0.75+30\eta)$ is at least $8497\eta$
by taking $\nu=69$, so the one-factor proof of Lemma~\ref{lem:dist_ordinary}
applies with this $z$.

In the three-block argument of Lemma~\ref{lem:dist_partitions},
a nonempty distinguished block below $r$ is already a singleton since $2b>0.28$.
Use Lemma~\ref{lem:pr_short_bilinear} at first crossing for a low free pair and directly
for an intermediate pair. Otherwise adding the three lower bounds on
the free pair sums gives residual length at most $(3a-1)/2+o(1)$.
Since $a\le a_\nu$, this is within the three-factor allowance of Lemma~\ref{lem:dist_ordinary}
at $T_\nu$. The property S, strip and small-total arguments remain those
of Lemma~\ref{lem:dist_replace}.
\end{proof}

\begin{definition}[Layer slices]\label{def:pr_layer_slices}
On each composite cell at $171$ let $U_\nu^*$ be the minimum of
$B_n(h,n-1,h-200b+q_1)$ and all
$B_n(h,|J|,200a-s_J)$ for nonempty proper subsets with $s_J<86$,
using Definition~\ref{def:dhl33_slice_one}. For each row put
\[
 R_\nu:=\min(R_*,200U_\nu^*/(K'(n-1)!\prod_i q_i\prod_v m_v!)).
\]
Use $R_\nu:=R_*$ at the prime.
\end{definition}

\begin{definition}[Layer correction order]\label{def:pr_layer_order}
For row $j$ begin with the integers $f:=10^9 F_{171,j}$ on the original cells at $171$
and the weights $w:=\lceil10^{14}R_\nu\rceil$.
Use the extra key, then singleton keys in decreasing bin order,
then allowed subsets in increasing size and lexicographic bin order including the empty subset.
Denote each key's multiplicities on these cells by $v$.
\end{definition}

\begin{definition}[Layer prices]\label{def:pr_layer_prices}
Make $150$ passes in the order of Definition~\ref{def:pr_layer_order}.
For each key replace $f$ by $f-dv$ on every cell, with $d$ the nearest
integer to $\sum wvf/\sum wv^2$ over cells, rounding ties away from zero,
taking zero for a zero denominator. On the retained lists set $G_{\nu j}:=10^{-9}f$
using the resulting linear combination, and set it to zero elsewhere.
\end{definition}

\begin{definition}[Final layer prices]\label{def:pr_layer_final}
After the passes take $\Delta^+$ of Definition~\ref{def:pr_slot_delta}
and $K',X_*$ on the original cells at $171$. Put
\[
 10^8D^\star_{\nu j}:=\lceil10^{-24}\sum wf^2\rceil-
 \lfloor10^{-24}\sum\lfloor w\Delta^+/(K'+X_*+\Delta^+)\rfloor f^2\rfloor .
\]
\end{definition}

\begin{lemma}[Layer costs]\label{lem:pr_layer_costs}
For mixed pairs through $T_\nu$ one has $g_i(\pi-G_{\nu j})\in\mathcal E$.
For each row $m(G_{\nu j}^2/(K+\Delta^+))\le D^\star_{\nu j}$.
\end{lemma}
\begin{proof}
Each correction uses a constant coefficient for each key,
so Lemma~\ref{lem:pr_layer_valid} gives the first assertion, including the initial
linear combination. Cells of zero weight use the same coefficients.

In Definition~\ref{def:dhl33_slices} a subset with $s_J<86$ is low at $171$
on the retained lists by Lemma~\ref{lem:ext_prime_cells}, hence low at $a$.
This gives $x_J<200a-s_J$. At a position with bin $q_1$ the roughness condition
gives $x_1\ge200b-q_1$, or $\sum_{i\ne1}x_i\le h-200b+q_1$.
Equality costs zero volume. The retained region is symmetric in each group
of equal bins, so first pass to the unsorted slice with divisor $\prod_v m_v!$.
Each of the individual bounds holds on this whole region. Lemma~\ref{lem:dhl33_slice_subdivision} bounds the volume
by each of the displayed single-constraint volumes.
The estimate $K\ge K'$ and $f\le1$ for the density factor in
Lemma~\ref{lem:dhl33_slice_mass} give the second entry of the minimum
in Definition~\ref{def:pr_layer_slices}. The first follows from
Lemma~\ref{lem:pr_reciprocal} since the support only shrinks.

The two bounds just used remain valid with $K'+Z$ in place of $K$,
where $0\le Z\le X_*$ is the increment in Lemma~\ref{lem:pr_reciprocal}.
On each composite cell
\[
 \frac1{K+\Delta^+}\le\frac1{K'+Z+\Delta^+}
 \le\frac{K'+X_*}{K'+X_*+\Delta^+}\frac1{K'+Z},
\]
where the first step uses $K\ge K'+Z$ and the second uses $Z\le X_*$.
The prime is unchanged. The integer weight $w$ is an upper bound
in units of $10^{-14}$ before this factor. Thus subtracting
$\lfloor w\Delta^+/(K'+X_*+\Delta^+)\rfloor$ from $w$ is valid.
The final coefficients have units $10^{-9}$, and the final ceiling
and floor round the net cost up. As checks, taking the largest $s_J<86$ per size
in the single-constraint minimum and summing $10^8D^\star_{\nu j}$
over the $70$ layers gives, in row order,
\[
 (5230269,4330772,3894356,6506517,9999634).
\]
\end{proof}

\begin{definition}[Fractional singleton cutoffs]\label{def:pr_fractional}
For $173\le c\le179$ set
\[
 200000\widehat r_c:=55482,54076,52669,51263,49857,48451,47044
\]
in order. Write $p_c:=\lfloor200\widehat r_c\rfloor$ and
$\delta_c:=200\widehat r_c-p_c$. Divide bin $p_c$ at $\widehat r_c$.
Outside these seven levels take $\widehat r_c:=r$ with no division.
\end{definition}

\begin{lemma}[Extended singleton counts]\label{lem:pr_extended_keys}
Lemmas~\ref{lem:dist_marks} and~\ref{lem:dist_partitions} hold with the
singleton cutoff $\widehat r_c$ and individual bin parts of
Definition~\ref{def:pr_fractional}.
\end{lemma}
\begin{proof}
For $173\le c\le179$ we have $\widehat r_c<3b$ and $\widehat r_c-b<z$.
Thus the composite argument of Lemma~\ref{lem:dist_marks} still applies,
using the length of the whole distinguished block. For subset counts a
part of a bin is another fixed length interval for the mark.

In Lemma~\ref{lem:dist_partitions} the only new residual bound is
$\mu\le\widehat r_c-b+o(1)$ from the two high pairs incident with
the distinguished block. Put $m_*:=\widehat r_c-b$ in
Lemma~\ref{lem:dist_scale}. The four left sides there are at least
$0.03809,0.033104,0.0000025,0.0288765$, respectively, by substituting
$\theta=T_c^++4\eta,T_c^++5\eta$ and $\nu=0.4998,\theta$ for each of
the seven levels. Since $m_*\le0.14241$, the proof of
Lemma~\ref{lem:dist_application} now applies unchanged.
\end{proof}

\begin{definition}[Reciprocals on parts of cells]\label{def:pr_subcell}
Use the cells of Lemma~\ref{lem:pr_better_cells}, including the prime.
On a cell without division put $R_i:=R_*$. On a divided cell let $V_i$
be the volume of the full slice restricted just to part $i$ of
Definition~\ref{def:pr_fractional}. With $Q:=q_n$ and the original $q_i,m_v,K'$, set
\[
 R_i:=\min(R_*,\frac{200QV_i}{(Q+h)K'(n-1)!\prod_j q_j\prod_v m_v!}).
\]
\end{definition}

\begin{lemma}[Reciprocal bound after division]\label{lem:pr_subcell_bound}
The retained integral of $1/K$ on each part is at most $R_i$.
On a divided cell there is just one occurrence of $p_c$ and the two volumes
are $B_n(h,1,\delta_c)$ and $V_n(h)-B_n(h,1,\delta_c)$ in increasing order.
\end{lemma}
\begin{proof}
Two occurrences of $p_c$ would form a pair with bin sum in
$[A_c,200-A_c-2]$ at each of these levels, contrary to the discard rule of
Lemma~\ref{lem:pr_cellbound}. The volumes follow by the single constraint
formula of Lemma~\ref{lem:dhl33_slice_subdivision}. All original equal-bin
permutations preserve each part. On the full slice we have
$\prod_j(1+x_j/q_j)\ge1+\sum_j x_j/q_j\ge1+h/Q$.
Use this bound for the density in the proof of Lemma~\ref{lem:pr_reciprocal}
with $K\ge K'$ on the retained set. Dropping the remaining constraints
gives the second entry in the minimum. The first follows by positivity
from Lemma~\ref{lem:pr_reciprocal} on the whole cell.
\end{proof}

\begin{definition}[Refined keys]\label{def:pr_refined_keys}
Use the extra key of Definition~\ref{def:prime_revised} first when present.
Then use the distinguished singleton keys below $\widehat r_c$ in decreasing
length order. Finally use all permitted subset keys in increasing size and
then lexicographic order, including the empty subset. Use the original bins
for eligibility. For ordering and identifying subsets use their full bin lists
in increasing length order, then encode the lower part of $p_c$ by $p_c+200$ without reordering.
Write $v_{it}$ for the value of key $t$ on part $i$, including multiplicity.
\end{definition}

\begin{definition}[Successive integer corrections]\label{def:pr_integer_keys}
Set $w_i:=\lceil10^{14}R_i\rceil$ and initially $f_i:=10^9F_{cj}(i)$ on the
parts of Definition~\ref{def:pr_subcell}, using the original bins for $F_{cj}$.
Make $150$ passes over the keys of Definition~\ref{def:pr_refined_keys}.
At key $t$ take $d_t$ to be the nearest integer to
$\sum_i w_i v_{it}f_i/\sum_i w_i v_{it}^2$, rounding ties away from zero
and taking zero for a zero denominator. Replace $f_i$ by $f_i-d_tv_{it}$
for all $i$. Put $F'_{cj}(i):=10^{-9}f_i$ at the end.
\end{definition}

\begin{lemma}[Refined mixed costs]\label{lem:pr_integer_costs}
For each active pair $(c,j)$, $g_i(\pi-F'_{cj})\in\mathcal E$ on mixed pairs through
$T_c^+$ and $m((F'_{cj})^2/K)\le D''_{cj}\le D'_{cj}$.
\end{lemma}
\begin{proof}
Take the same linear combination of tests on all lists, including parts with
$w_i=0$, setting the counts to zero off the retained lists as before.
Each correction uses a key of Lemma~\ref{lem:pr_extended_keys}.
Adding them to Lemma~\ref{lem:prime_revised} proves the discrepancy assertion.

For the $16$ levels use the integer counts of Lemma~\ref{lem:pr_cellbound},
separating individual subset patterns also for sizes at least four.
Count each choice of positions once. Omit keys with zero weighted square.
Use the current residuals in the numerator before updating the next key.
The integer computations give
\[
 m((F'_{cj})^2/K)\le10^{-32}\sum_i w_i f_i^2\le D''_{cj},
 \qquad 10^8D''_{cj}:=\lceil10^{-24}\sum_i w_i f_i^2\rceil,
\]
where the first step follows from Lemma~\ref{lem:pr_subcell_bound} on each part and
the second from rounding the integer sum up after division by $10^{24}$.
Comparing the resulting integers with those of Lemma~\ref{lem:pr_better_cells}
gives the last assertion.
\end{proof}

\begin{definition}[Cutoffs at the upper endpoint]\label{def:pr_row_cut}
For $6449\le s\le6566$ let $c_0$ be the least index with $s\le s_{c_0}$.
Take $c:=172$ for $6460\le s\le6465$ and $c:=c_0$ otherwise.
Put $T:=\eta\lceil sd/\eta\rceil$. Take $a:=a_\flat(T)$ through $6465$ and $a:=a_\natural(T)+\eta$ thereafter.
Put $b:=1-2a$,
$\theta_0:=T+5\eta$, $\iota:=\ind_{6467\le s\le6500}$ and
$m:=\min((11-19\theta_0)/6,(9-15\theta_0)/7)-13\eta$.
Put $M:=m+21\iota\eta$, $\rho:=1/2-23(\theta_0-1/2)/8-(20-30\iota)\eta$.
Use $r_s:=r$ for $c\le172$ and otherwise put
\[
 r_s:=\lfloor200000\max(b+M-\eta,(b+\rho)/2)\rfloor/200000.
\]
Put $p:=\lfloor200r_s\rfloor$, $\delta:=200r_s-p$.
\end{definition}

\begin{definition}[Tests at the upper endpoint]\label{def:pr_row_keys}
Use the lists at $c$ restricted to the prime and the composites of lengths
at least $b$ without a subset sum in $[a,1-a]$.
Take $z_s:=z$ through $6465$, and for $6466\le s\le6566$ put
$z_s:=\lfloor200(1.75-a-2\theta_0-21\eta)\rfloor/200$.
Use the original bins and $z_s$ for subset eligibility, with
singleton cutoff $r_s$. Use Definition~\ref{def:pr_refined_keys} on this support,
dividing bin $p$ at $r_s$ and encoding its lower part by $p+200$.
Keep each key zero off this support. Use all rows $j$ except $j=1$
at $c>180$ and $j=2$ at $c>183$.
\end{definition}

\begin{definition}[Groups in subset keys]\label{def:pr_group_deletion}
For $6466\le s\le6566$ admit a marked subset $D$ in
Definition~\ref{def:pr_row_keys} whenever it contains $I$ with
$\sum_{i\in I}(q_i+1)\le200z_s$ and $\sum_{i\in D\setminus I}q_i<A_c$
in the original bins. Include the empty choice of $I$.
Count the subset once, regardless of how many choices work.
\end{definition}

\begin{definition}[Ordered pairs at the upper endpoint]\label{def:pr_ordered_pair}
For $6466\le s\le6566$ append the following keys after the subset keys.
Count ordered distinct prime positions in bins $u,v\ge200z$, the first
of length below $r_s$. Require $v<\min(A_c,400z_s)$, $u+v\ge A_c$ and
\[
 \min(r_s,(u+1)/200)+(v+1)/200\le 1-a+b.
\]
Use one key per $(u,\widehat v)$ in lexicographic order, where
$\widehat v$ uses the divided bin code of Definition~\ref{def:pr_row_keys}.
\end{definition}

\begin{lemma}[Three smooth factors at the upper endpoint]\label{lem:pr_row_cubic}
For the $T$ of Definition~\ref{def:pr_row_cut} or~\ref{def:pr_last_levels},
with $\theta_0,m$ given by Definition~\ref{def:pr_row_cut}, three smooth factors as in
Definition~\ref{def:dist_conductor} with residual length $\mu\le m+o(1)$
and divisor-bounded residual coefficients have discrepancy $\mathcal E$
on mixed pairs through $T$ above $0.4999$.
\end{lemma}
\begin{proof}
Write $m_0$ for the bound $m$ of Definition~\ref{def:pr_row_cut} and
use $M$ below for the actual residual scale. We have
$0.5315<\theta\le\theta_0<0.5443$ and $m_0<0.147$.
Use Lemma~\ref{lem:dist_small} through conductor length $0.4998$ as in
Lemma~\ref{lem:dist_application}. For larger conductors $f\asymp F_0$
fix $D$ and $l_1,l_2,l_3$ in Lemma~\ref{lem:dist_poisson}.
Put $\nu:=t(f)$, $U:=\theta-\nu$, $\tau:=t(l)$ and
$w_0:=\max(2\theta-1-(U+\tau)/3,U)$, so $0\le\tau\le3U$.
Use Lemma~\ref{lem:pr_short_pack} to choose one divisor of $B$ of length
in $w_0+[6,8]\eta$ and let $r$ be its gcd with $f$.
Writing $s':=t(r)$ we have
\[
 2\nu-1-\tau+2(U+\tau)/3+6\eta\le w_0+6\eta-U
 \le s'\le w_0+8\eta<0.089,
\]
where the first inequality uses the first argument of the maximum,
the second uses the discarded divisor of $D$, and the upper bounds
use the chosen interval and $\nu>0.4998$.
In particular $r>1$. On dyadic blocks $r\asymp R$, $f/r\asymp Q$ we have
$2s'+\mu,5s'/2+\mu/2<\nu$.

For $B_0$ of Definition~\ref{def:char_sums},
$t(B_0)\le2\nu-1+\tau+2\mu+s'+3\eta+o(1)$
by Lemma~\ref{lem:dist_poisson}. Put
$C_1:=1-\nu-2\mu-\tau-8s'/3$ and $C_2:=2-\nu-2\tau-7s'-7\mu$.
For $w_0=2\theta-1-(U+\tau)/3$ we have
\[
 C_1\ge14\eta/3+(17U-\tau)/9+o(1),\qquad
 C_2\ge35\eta+(10U+\tau)/3+o(1),
\]
where the first bound uses $\mu\le(11-19\theta)/6-13\eta+o(1)$
and the second uses $\mu\le(9-15\theta)/7-13\eta+o(1)$,
both with $s'\le w_0+8\eta$.
For $w_0=U$ the same substitutions and $\tau\le3U$ replace the two
fractions involving $U,\tau$ by $(16(\theta-1/2)-14U)/3$
and $14(\theta-1/2)-12U$, both positive since $U\le\theta-0.4998$.
Thus $C_1>3\eta$ and $C_2>6\eta$, giving both constraints involving $B_0$.

Include $W_0$ in $B$. With $D$ fixed, distribute its unit mask over
the factors. Separate the dependence on $f/F_0$ of the smooth weights
on $[1,2]$ by the fundamental theorem of calculus. A derivative acts on
one factor at a time and the interval indicator joins $b_{rq}$.
The remaining coefficients and three frequency weights are independent
of $r,q$ as in Lemma~\ref{lem:dist_application}.
The sign and $l^{-1}$ preserve coherence since $(l,f)=1$.
Put the choice of divisor, the block restrictions and the phases
realizing absolute values in $b_{rq}$. For the squared contribution
$E$ after dividing by $x/\varphi(D)$ we get
\[
 E\preccurlyeq\frac{F_0 RQ^2Z}{M^2l^2F_0^4}
 \ll\frac{x^{3\eta}F_0^2}{xRl}\preccurlyeq x^{-3\eta},
\]
where the first bound follows from Lemma~\ref{lem:char_weighted} at $\kappa=3$ with
the Poisson prefactor, the second follows from the bound on $Z$ and
$RQ\asymp F_0$, and the third follows from the lower bound on $s'$.
Sum as in Lemma~\ref{lem:dist_application} and apply the lift.
\end{proof}

\begin{lemma}[Absorbing a free factor]\label{lem:pr_pair_absorb}
In Lemma~\ref{lem:pr_row_cubic} take three smooth lengths at most $0.475+o(1)$.
If the residual length plus the first smooth length is at most
$\rho+o(1)$, where $\rho:=1/2-23(\theta_0-1/2)/8-20\eta$,
the same discrepancy conclusion holds without the bound by $m$.
\end{lemma}
\begin{proof}
Use $\theta,\nu,U$ as in Lemma~\ref{lem:pr_row_cubic}.
Retain all three factors through conductor length $0.4998$.
Lemma~\ref{lem:dist_small} gives cost $\preccurlyeq x^{0.9998}/\varphi(D)$
per scale at fixed $D$, since $\rho<0.41$.
For larger conductors absorb the first factor. Write $M$ with $\mu:=t(M)$
for the new scale. The coefficient is still divisor bounded since
the first factor has subpower size and the number of factorizations
of an integer is divisor bounded.

Fix $D$ and expand the masks by $l_i\mid D$ on the remaining
smooth factors of scales $N_i$, $i=1,2$. Write $l:=l_1l_2$.
For a primitive character $\chi$ modulo $f$, the sum on multiples
of $l_i$ with weight $w_i(n/N_i)$ is
\[
 \frac{N_i\chi(l_i)\tau_f(\chi)}{l_if}
 \sum_{h_i\ne0}\bar\chi(h_i)\widehat w_i(h_iN_i/(fl_i)),
\]
by Poisson summation, with zero mode absent since $f>1$.
We have $F_0/N_i\gg x^{0.019}$ for $f\asymp F_0$. Truncate smoothly
at $|h_i|\le x^\eta F_0l_i/N_i$ with negligible error by repeated
integration by parts. Split the signs and dyadic scales.
Separate $f/F_0$ by the fundamental theorem of calculus as in
Lemma~\ref{lem:pr_row_cubic}. The rescaled transforms have the required
derivative bounds by rapid decay, also after one scale derivative.
The factors $\bar\chi(a_f)\chi(m)$ from orthogonality and the
residual give $K_f^{(2)}(\pm a_f|h_1h_2|/(lm))$ after the character sum.
Since $N_1N_2\asymp x/M$, we have
\[
 Z\ll x^{2\eta}F_0^2 l M^2/x,\qquad
 \frac{N_1N_2\sqrt f}{\varphi(D)lf^2}
 \ll \frac{x}{\varphi(D)MlF_0^{3/2}}.
\]
Here the second expression bounds the prefactor after kernel normalization.
Use the divisor choice of
Lemma~\ref{lem:pr_row_cubic} with $0\le\tau:=t(l)\le2U$.
In particular, with $\Delta:=\theta-1/2$,
\[
 w_0:=\max(2\Delta-(U+\tau)/3,U),\qquad
 2\nu-1-\tau+2(U+\tau)/3+6\eta\le s'\le w_0+8\eta.
\]
Thus $s'<0.089$ and $2s'+\mu/2<\nu$.
For $B_0$ of Definition~\ref{def:char_sums},
$t(B_0)\le\nu-1+\tau+2\mu+s'+2\eta+o(1)$
by the bound on $Z$ and $t(Q)=\nu-s'+o(1)$.
Set $C:=1-2\mu-\tau-23s'/8$ and $E:=\nu-3s'/2-\mu$.
For the two choices attaining $w_0$, in order, we have
\[
\begin{aligned}
 C&\ge17\eta+
 \begin{cases}
 (23U-\tau)/24,\\
 23\Delta/4-39U/8,
 \end{cases}
 &E&\ge8\eta+
 \begin{cases}
 7\Delta/8-(U-\tau)/2,\\
 31\Delta/8-5U/2
 \end{cases}
\end{aligned}
\]
up to $o(1)$, where both bounds follow by substituting
$\mu\le1/2-23\Delta/8-20\eta+o(1)$ and $s'\le w_0+8\eta$,
using $\tau\le2U$ in the second bound for $C$.
Hence $C>2\eta$ and $E>0$ since $U\le\Delta+0.0002$ and
$\Delta>0.0315$. This proves all three scale conditions.

As in Lemma~\ref{lem:pr_row_cubic}, the mask at fixed $D$ distributes over
the factors, the unit changes by a fixed sign and the inverse of $l$,
and all choices of divisors and phases join the modulus coefficient.
After division by $x/\varphi(D)$ the squared cost $V$ satisfies
\[
 V\preccurlyeq\frac{F_0 RQ^2 Z}{M^2 l^2 F_0^3}
 \ll\frac{x^{2\eta}F_0^2}{xRl}\preccurlyeq x^{-4\eta},
\]
where the first bound uses Lemma~\ref{lem:char_weighted} at $\kappa=2$ with the Poisson
prefactor, the second uses $RQ\asymp F_0$ and the bound on $Z$, and
the third uses the lower bound on $s'$. Sum over $D$ and apply the
same lift as in Lemma~\ref{lem:pr_row_cubic}.
\end{proof}

\begin{lemma}[Shorter lift for two and three factors]\label{lem:pr_shorter_lift}
For $\iota=1$ the conclusions of
Lemmas~\ref{lem:pr_row_cubic} and~\ref{lem:pr_pair_absorb} hold with the enlarged
bounds $M$ and $\rho$ of Definition~\ref{def:pr_row_cut}, respectively.
\end{lemma}
\begin{proof}
Use the second lift of Lemma~\ref{lem:pr_short_pack} with $T<\theta\le T+\eta/8$.
Its added primes are shorter than $2\eta$, so the tail bounds and the
proof of Lemma~\ref{lem:dist_mesh} apply without change.
Through $\nu=0.4998$ keep the small conductor argument, since $\rho<0.41$.
For larger conductors let $j\in\{2,3\}$ count the remaining smooth factors.
Use the notation of the respective proofs with $0\le\tau\le jU$.
In each Poisson formula truncate at $x^{\eta/100}F_0l_i/N_i$ in place of
$x^\eta F_0l_i/N_i$. Repeated integration by parts gives a negligible tail
by Definition~\ref{def:tr_scale}, also after one scale derivative. If the
cutoff is below one the whole nonzero sum is negligible. Thus the loss
in the bound for $Z$ is now $x^{j\eta/100}$.
Choose the divisor in $w_0+[1,25]\eta/12$. Its gcd with $f$ satisfies
\[
 2\nu-1-\tau+2(U+\tau)/3+\eta/12\le s'\le w_0+25\eta/12,
\]
where the lower bound uses that the discarded part divides $D$ and
the upper bound uses the chosen interval. Also $s'\ge\eta/12$.

For $j=3$ we have
\[
 M\le\min((11-19\theta)/6,(9-15\theta)/7)-39\eta/16.
\]
Indeed $\theta_0-\theta\ge39\eta/8$ and $15(39/8)/7-8>39/16$.
For the first branch one has the stronger subtraction
$(19(39/8)/6-8)\eta>7\eta$ from $(11-19\theta)/6$.
In $C_1,C_2$ of Lemma~\ref{lem:pr_row_cubic} the same substitutions give
\[
 C_1\ge (14-8(25/12)/3)\eta+o(1),\qquad
 C_2\ge 7(39/16-25/12)\eta+o(1),
\]
where the first bound uses the stronger subtraction on the first branch
and the second uses the second branch. The remaining terms in $U,\tau$
or $\theta-1/2$ are nonnegative as there.
Both margins exceed $6\eta/100$. The two other size conditions hold
since $s'<0.089$, $M<0.147$ and $\nu>0.4998$.

For $j=2$ we have $\rho\le1/2-23(\theta-1/2)/8-4\eta$ since
$23(39/8)/8-10>4$. In Lemma~\ref{lem:pr_pair_absorb} this gives
$C\ge (8-23(25/12)/8)\eta+o(1)$ and
$E\ge (4-3(25/12)/2)\eta+o(1)$ with the same nonnegative remainders.
Thus $C>2\eta/100$ and $E>0$. Also $2s'+\mu/2<\nu$.

In both cases the final squared cost after normalization is
$\preccurlyeq x^{(j/100-1/12)\eta}$ by the lower bound on $s'$.
The separation and summation in the two proofs now apply.
\end{proof}

\begin{lemma}[Replacement at the upper endpoint]\label{lem:pr_row_valid}
For mixed pairs through $T$ in Definition~\ref{def:pr_row_cut} and each key $C$
of Definitions~\ref{def:pr_row_keys} and~\ref{def:pr_ordered_pair} one has $g_i C\in\mathcal E$.
\end{lemma}
\begin{proof}
For bilinear splits apply Lemma~\ref{lem:pr_short_bilinear}.
Use the lifts and divisor intervals of Lemma~\ref{lem:pr_short_pack}.
Here and in Lemmas~\ref{lem:pr_two_after_marks} and~\ref{lem:pr_plus_prime_valid}
use Lemma~\ref{lem:pr_shorter_lift} for the two and three smooth factor
bounds when $\iota=1$.
We have $0.075048\le b\le0.1522$ and $a\le c/400$, hence the new tests use a subset of the lists
at $c$ and also at $c_0$. On that subset low sums for $c/400$ are low for $a$
and conversely by exclusion of $[a,1-a]$. In particular the original bin rules apply.
By substitution $r_s-b<z\le z_s$ and
$1-a-z_s-(2\theta_0-0.75+20\eta)\ge\eta$.
Use Lemma~\ref{lem:dist_marks}, subtracting intermediate subsets before
expansion and testing the full distinguished length.
For Definition~\ref{def:pr_group_deletion} fix one witnessing set per bin list.
Impose the low condition on the remaining marks before expansion.
Set aside the entire chosen group, whose total is at most $z_s$.
Appending short pieces to the remaining marked sum either gives a
first crossing or leaves a free length at least $1-a-z_s-o(1)$.
For one smooth factor take parameter $4\eta$ in Lemma~\ref{lem:ext_prime_smooth}.
The divisor interval with upper endpoint $2\theta-1+12\eta$
in Lemma~\ref{lem:dist_mesh} lies inside $2\theta-1+[8,12]\eta$.

For the three free factors of Lemma~\ref{lem:dist_partitions},
suppose all three free pairs are high. For $s\le6465$ this bounds
the residual length by $(3a-1)/2+o(1)$. The largest $(3a-1)/2$
and smallest margin $M-(3a-1)/2$ occur at $6465$ with
$T=0.532894$, $a=0.429176$ and margin $76\eta/7$.
Use Lemma~\ref{lem:pr_row_cubic}. For larger $s$, write $v$ for the
first free length. Adding its two pair inequalities bounds the residual
length by $v-b+o(1)$. If $r_s\le b+M-\eta$, use the same lemma.
Otherwise the residual length plus $v$ is at most
$2r_s-b+o(1)\le\rho+o(1)$ and Lemma~\ref{lem:pr_pair_absorb} applies.
Keep the short factors unexpanded in both cases.
All other cases use the same first crossing and bilinear arguments,
since $a+b=1-a$.

For both the singleton and ordered pair keys, treat a composite
first block by ordering its primes increasingly. Separate the first
prime from the product of the rest. Each of the two groups is shorter
than $r_s-b<z$, so the marked argument of Lemma~\ref{lem:dist_marks}
applies once per increasing tuple.
For Definition~\ref{def:pr_ordered_pair} count three ordered nonempty low rough
blocks with the first two totals in the prescribed bins and parts,
subtracting the composite first blocks as just described.
Keep the order of the other two blocks throughout. The preceding
three-factor argument and this subtraction allow the extra interval
on the second total since all total cuts precede expansion.

Write $X,Y$ for the first two lengths, now with the first block prime.
If the second is composite, its smallest prime has length $h<z_s$
since $Y<2z_s$. On the retained support $h\ge b$ and
$X+Y-h<1-a$, so $X+Y-h<a$. Count the first two blocks together as
a marked subset, designating the first prime and ordering the primes
of the second block increasingly. Impose this last low test before
expanding the remaining rough cofactor and set aside the smallest
prime of the second block. The marked subset proof of
Lemma~\ref{lem:dist_marks} applies with the second total tested on the
marks. Subtracting this count leaves exactly the desired pair,
since $u+v\ge A_c$ makes the complementary block low and the first two
low blocks cannot exhaust the list.
\end{proof}

\begin{lemma}[Two blocks after marking]\label{lem:pr_two_after_marks}
On the retained lists for $6466\le s\le6566$ mark disjoint nonempty
sets of primes of total lengths $P,Q$. Let $H$ be the length of a subset of the marks. Count splits of
the remaining positions into two nonempty low blocks of lengths $Y,Z$ with
$\max(Y,Z)+H<a$. With fixed interval tests on the marks, multiplication
of this count by $g_i$ gives an element of $\mathcal E$ on the mixed pairs
through $T$ if $2P\le b+\rho$ and $Q\le\max(z_s,b+H)$.
\end{lemma}
\begin{proof}
Use the retained lists of Definition~\ref{def:pr_row_keys}, with zero count
elsewhere. Order the marks by increasing prime and take the two blocks ordered
with multiplier $1/2$. Use Lemma~\ref{lem:pr_row_valid} for short totals and
the removal of intermediate subsets. As there, localize the marked lengths
and the block totals before the rough expansions. Write $v,w$ for the
two free lengths, allowing $o(1)$ in all length comparisons.

If $Q\le z_s$, a free length at least $1-a-z_s$ permits the one-factor
estimate. In its absence both $v+Q,w+Q$ are below $1-a$. This last conclusion
also holds when $Q\le b+H$ since $v\le Y$, $w\le Z$ and $a+b=1-a$.
If either sum is intermediate, apply Lemma~\ref{lem:pr_short_bilinear}.
Suppose both are low. If $v+P$ is intermediate apply the same lemma.
If it is low append the short pieces up to $1-w-Q$, which is high.
The first crossing gives the bilinear split. Interchanging $v,w$ gives
the same alternatives for $w+P$.

In the remaining case $v+P,w+P$ are high and
\[
 1-v-w\le 2P-b+o(1)\le\rho+o(1),
\]
where the first step adds the two high inequalities and the second uses
the bound on $2P$.
Keep the complementary products unexpanded and include all marks in the
divisor-bounded residual. Apply Lemma~\ref{lem:pr_pair_absorb} with a first
smooth factor equal to one at the integer one and supported in $(1/2,3/2)$.
\end{proof}

\begin{definition}[Partitions with one extra prime]\label{def:pr_plus_prime}
For $6466\le s\le6566$ append one key per original bin pair $(u,v)$ lexicographically
after Definition~\ref{def:pr_ordered_pair}. Choose ordered distinct prime positions of lengths
$X,H$ in bins $u,v$, with $X<r_s$. Count partitions of the rest into two
nonempty unordered blocks of lengths $Y,Z$, requiring
\[
 \max(X,Y,Z)+H<a,\qquad
 \min(r_s,(u+1)/200)+2(v+1)/200-b\le\rho.
\]
Omit the second inequality when $2\min(r_s,(u+1)/200)\le b+\rho$.
Use zero off the retained lists.
\end{definition}

\begin{lemma}[Replacement with one extra prime]\label{lem:pr_plus_prime_valid}
On the mixed pairs through $T$ in Definition~\ref{def:pr_row_cut}, each key
$C$ of Definition~\ref{def:pr_plus_prime} satisfies $g_iC\in\mathcal E$.
\end{lemma}
\begin{proof}
When the second inequality is omitted take $P:=X$, $Q:=H$ in
Lemma~\ref{lem:pr_two_after_marks}, testing $X+H<a$ on the marks.
For the other cases first allow the prime of length $X$ to be any nonempty rough block.
Keep the prime of length $H$ marked and take the last two blocks
ordered with multiplier $1/2$. Use the short cases and intermediate
subset removal of Lemma~\ref{lem:pr_row_valid}. Each pair of full blocks
is high, since its complement consists of the third block and the mark.
Thus the free-pair and first-crossing splits of
Lemma~\ref{lem:dist_partitions} still apply. If all three free pairs
are high, the residual, including the mark, has length at most
$v_1-b+o(1)$ for first free length $v_1\le X+o(1)$, by adding
the two high inequalities involving $v_1$.
Use Lemma~\ref{lem:pr_row_cubic} for $r_s\le b+M-\eta$ and
Lemma~\ref{lem:pr_pair_absorb} otherwise, as in Lemma~\ref{lem:pr_row_valid}.

To subtract composite first blocks order their primes increasingly.
Let $p$ be the first length and $q:=X-p$. Both are shorter than $z$,
and $2p\le X$. After expanding the two other blocks write $v,w$ for
their free lengths. A free length at least $1-a-z-o(1)$ permits
the one-factor estimate as in Lemma~\ref{lem:pr_row_valid}.
Otherwise $v+p,w+p,v+q,w+q$ are below $1-a$ up to $o(1)$.
If any reaches $a$ use Lemma~\ref{lem:pr_short_bilinear}.
Suppose all four are low. If $v+p+H$ is intermediate use the same
bilinear estimate. If it is low, append the short pieces until the first
crossing, which exists since the final length is $1-w-q+o(1)$.
The same argument applies to $w+p+H$.

In the remaining case both augmented sums are high. Hence
\[
 1-v-w\le 2p+2H-b+o(1)\le X+2H-b+o(1)\le\rho+o(1),
\]
where the first bound adds the two high inequalities, the second uses
$2p\le X$, and the third is the bin condition.
Keep the complementary products unexpanded and include the marks in
the divisor-bounded residual. Apply Lemma~\ref{lem:pr_pair_absorb} with a
first smooth factor supported at the integer one, obtained from a smooth
function equal to one there and supported in $(1/2,3/2)$.
\end{proof}

\begin{definition}[Marks in several positions]\label{def:pr_many_marks}
For $6466\le s\le6566$ choose a low set $D$ of at least three positions,
then a subset $J\subseteq D$ of size one or two. Write $H$ for its length.
Use $L(I)$ for the sum of original bin lower endpoints on $I$ and $U(I)$
for the sum of upper endpoints after division at $r_s$. Require a split
$D=D_1\sqcup D_2$ into nonempty parts with
\[
 2U(D_1)\le b+\rho,\qquad U(D_2)\le\max(z_s,b+L(J)).
\]
\end{definition}

\begin{definition}[Additional keys]\label{def:pr_many_keys}
For each qualifying $(D,J)$ count unordered splits of the rest into nonempty
blocks of lengths $Y,Z$ with $\max(Y,Z)+H<a$. Count once irrespective of
the number of witnessing splits of $D$. Use zero off the retained lists.
Append these keys after Definition~\ref{def:pr_plus_prime}, ordered lexicographically
by the size of $D$, its bin list with the divided code, and the original bin
list of $J$. Both lists use increasing prime order before encoding.
\end{definition}

\begin{definition}[Inserted sums]\label{def:char_insert}
In Definition~\ref{def:char_matrix} take $\kappa=3$ and multiply $U,V$ by character sums
of lengths at most $A_1,A_2$ with the same normalizations.
Retain twists with $k>1$ for which both inserted sums are $\preccurlyeq1$ for all $\xi,\omega$.
Allow $z$ to vary with $k,\psi$.
\end{definition}

\begin{lemma}[Inserting short sums]\label{lem:pr_insert}
In Definition~\ref{def:char_insert} the bound of Lemma~\ref{lem:char_six} holds on
the retained twists with an extra factor $(A_1A_2)^{1/3}$.
\end{lemma}
\begin{proof}
Fix $k,\psi$. Take the direct sum over all units $z$ and write
$N_p$ for the Schatten norm of the resulting matrix divided by
$\varphi(D)^{1/p}$. Multiplying $z$ by $w^2$ multiplies the entry
at $(\xi,\beta)$ by $\xi(w)\bar\beta(w)$.
Thus the individual norms are constant on square classes, both before
and after insertion. There are at most $2^{\omega(D)}$ classes of equal size.

A pair of indices $m,n$ in the new sums acts by replacing $z$ by
$z/(m^3n)$ and multiplying row $\xi$ by $\xi(m/n)$, with the factor
$\bar\psi(m)\psi(n)$ in the coefficient. Omit nonunits modulo $D$.
The resulting linear map has $N_\infty$ norm $\preccurlyeq\sqrt{A_1A_2}$
by summing absolute coefficients. Its $N_2$ norm is $\preccurlyeq1$
by Fourier transformation in $z$ at each entry. Indeed in mode $\omega$
the multiplier is the product of the two new normalized sums.

Let $\mathcal T$ denote this map, extended to all matrices
by first discarding the off-diagonal blocks, a contraction at both endpoints.
Write $X=U_1|X|$, $Y=U_2|Y|$ with Schatten norms one at $6,6/5$
respectively. On $0\le\Re s\le1$ use the three-lines theorem on
\[
 \tr[|Y|^{(6/5)(1-s/2)}U_2^*\mathcal T(U_1|X|^{3s})],
\]
taking powers on the positive supports. The boundary bounds use duality
at $1,\infty$ and Cauchy--Schwarz at $2,2$. At $s=1/3$ this gives
norm $\preccurlyeq(A_1A_2)^{1/3}$ on $N_6$ by Schatten duality.
The maximum block norm is at most $2^{\omega(D)/6}N_6$.
Apply Lemma~\ref{lem:char_six} to one representative per class before
insertion, enlarging the sum of the original nonnegative norms
to the entire family only at this step. Sum over the representatives.
\end{proof}

\begin{definition}[Factored residual]\label{def:char_residual}
In Definition~\ref{def:char_sums} take $\kappa=3$ and $\alpha$ of Definition~\ref{def:tr_res}
with $k_0:=1$. In each of two copies select any subset of its three factors.
Let $A$ be the geometric mean of the two selected product lengths.
\end{definition}

\begin{lemma}[A factored cubic residual]\label{lem:pr_fact_cubic}
For Definition~\ref{def:char_residual} the conclusion of Lemma~\ref{lem:char_weighted} holds if
$R^4M+R^{2/3}A^{2/3}(B_0+(M/A)B_0^{2/3})\ll Q$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:tr_reduction} and~\ref{lem:tr_separate}.
The principal terms use only $R^4M\ll Q$ among the extra size bounds
of Definition~\ref{def:tr_range} in the proof of Lemma~\ref{lem:tr_principalbound}.
For terms nonprincipal on both frequencies take $j_0,c,k,K,r_1,r_2$
as in Definition~\ref{def:tr_conductor}. The $k=1$ cost is
$\preccurlyeq QZ'RM'\ll Q^2Z'$ as in Lemma~\ref{lem:tr_gain}.

For $k>1$ retain $(k,r)=1$. Separate any sharp product cutoff in $m$
before taking norms. Smooth it between successive integers at each endpoint
and invert in $\log m$. The transform is bounded by
$O(\min(1,1/|t|,M/t^2))$ by two integrations by parts, hence costs
only logarithms. Further integrations permit polynomial truncation.
Use the full coprimality expansion with divisors $d,d'$
on the respective pairs. Keep $(dd',gljr)=1$ until taking norms.
On the first residual side $\alpha(e_0ldm)$ split $e_0ld=a_1b_1$
by taking $a_1$ to be its gcd with the selected product.
After division impose coprimality with $b_1$ on this first quotient.
If the chosen scale is $A_1$, the resulting sums have scales
$A_1/a_1$ and $M/(A_1 b_1)$ with fixed unit restrictions.
Make the same split on the second side at $d'$ with $A_2$, so
$A^2=A_1A_2$. All choices cost divisor powers, and each sum divided
by the square root of its length is $\preccurlyeq1$ by
Lemma~\ref{lem:tr_single}, using unit factors at one and the nonprincipal
primitive twist coprime to $r$.

Put $D:=r_2$. In Definition~\ref{def:tr_expansion} use $\xi:=\bar\eta$,
$\omega:=\bar\chi$ at $p\mid D$. In Definition~\ref{def:tr_localdata}
the substitution $w=y(z-1)^3/C$ gives the coefficient
$p C_p(\xi,\omega)\omega(C)/(p-1)^2$ by Definition~\ref{def:char_matrixcoeff}.
The characters on $u,u',v,v'$ there are $\bar\xi,\xi\bar\omega^2,
\xi\bar\omega^3,\bar\xi\bar\omega$, respectively.
Division by $d,d'$ keeps $z$ fixed and multiplies $y$ by $(dd')^3$.
Thus summation at $D$ costs $D$ times the operator norm in
Definition~\ref{def:char_matrix} after insertion, on normalized sums.
Indeed the phases join its unit argument and the frequency vectors
have normalized norms $\preccurlyeq1$ by Lemma~\ref{lem:tr_freqbound}.
Fix the characters at $r_1$ as in Lemma~\ref{lem:tr_gain}, absorbing them
and the Fourier twists into the coefficients, independently of $k,\psi$.

After taking norms drop $(dd',k)=1$. Lemma~\ref{lem:pr_insert}
applies on the subfamily $(k,r)=1$ with $\sqrt{B_1B_2}\le M/A$.
Indeed only the factors at $r_1$ enter the fixed twists. The nonprincipal
part at $k$ therefore persists for every Fourier mode modulo $D$. Restoring the scales costs
$Z'/(dd')$ and summing the divisors costs only logarithms.
For fixed $j_0,c$ the cost is therefore
\[
 \preccurlyeq QZ'r_1D^{2/3}A^{2/3}(K+(M/A)K^{2/3})/c
\]
by Lemma~\ref{lem:tr_shared} and the factor $1/\varphi(ck)$.
Since $r_1\mid j_0$, $K=J/(j_0c)$ and $J\ll B_0$, summing gives
$\preccurlyeq Q^2Z'$ by the second hypothesis.
Finish as in Lemma~\ref{lem:tr_mean} and use Cauchy--Schwarz on the moduli.
\end{proof}

\begin{definition}[Three more intervals]\label{def:pr_three_windows}
At $s=6466$ call a position selected if its length belongs to
\[
 10^{-6}([288928,289568)\cup[292563,293844)\cup[420863,422144)).
\]
After Definition~\ref{def:pr_many_keys} append copies of the eligible subset keys
containing at least one selected position. Add $400$ to each selected code
before sorting numerically. Order these keys by size and then lexicographically.
\end{definition}

\begin{definition}[Additional partitions]\label{def:pr_window_keys}
Append the singleton partition counts with distinguished position selected,
ordered by increasing bin. Finally append the ordered pair counts of
Definition~\ref{def:pr_ordered_pair} with the first position selected in place
of the condition below $r_s$, using the upper endpoint of its interval in
place of $\min(r_s,(u+1)/200)$. Keep the other tests and ordering unchanged.
\end{definition}

\begin{lemma}[Replacement on three intervals]\label{lem:pr_window_valid}
For each additional key $C$ in Definitions~\ref{def:pr_three_windows}
and~\ref{def:pr_window_keys}, one has $g_iC\in\mathcal E$ on mixed pairs through
$T$ at $s=6466$.
\end{lemma}
\begin{proof}
Here $T=0.532976$, $a=0.429415$, $b=0.141170$.
Use Lemma~\ref{lem:pr_row_valid} with the new interval tests before expansion.
For subsets this suffices. For three blocks let $X$ be the selected total
of the first rough block before requiring it to be prime.
Only the case of three high free pairs with residual length $\mu>M$
needs a new estimate. Write $v$ for the first free length.
With $m_*:=(3a-1)/2$, $v_*:=(1-a)/2$, $D:=m_*-\mu$, one has
\[
 \mu\le\min(a-v,v-b)+o(1),\qquad
 D\ge-o(1),\qquad |v-v_*|\le D+o(1),
\]
where the first bound uses the pair excluding $v$ and the sum of the
two pairs containing $v$, and the other bounds follow from the first.

Use Lemma~\ref{lem:pr_fact_cubic} on the three unexpanded complementary products
as in Lemma~\ref{lem:dist_partitions}. In the first interval select
the first product in both copies. In the second select it in just one copy.
In the third select the other two products in just one copy.
Thus $u:=t(A)$ equals $X-v$, $(X-v)/2$ and $(\mu-X+v)/2$,
respectively, up to $o(1)$.
Use the conductor split of Lemma~\ref{lem:pr_row_cubic}.
Put $\lambda:=2\nu-1+\tau+2\mu+s'+3\eta$.
Up to $o(1)$ we have
\[
 \begin{aligned}
 \nu-s'-2s'/3-\lambda-2u/3&\ge\eta/3,\\
 \nu-s'-2s'/3-2\lambda/3-\mu+u/3&\ge\eta/4,\\
 \nu-5s'-\mu&\ge59008\eta .
 \end{aligned}
\]
For these bounds substitute endpoints of $\theta\in T+[4,5]\eta$,
$U\in[0,\theta-0.4998]$, $\tau\in[0,3U]$, $\mu\in[M,m_*]$,
$v\in[v_*-D,v_*+D]$ and the indicated interval of $X$.
Take $s'=2\theta-1-(U+\tau)/3+8\eta$ and $s'=U+8\eta$ in turn.
These endpoint tests suffice by affinity and decrease in $s'$.
Since $t(B_0)\le\lambda+o(1)$ this gives both hypotheses of
Lemma~\ref{lem:pr_fact_cubic}. The remaining bounds of Lemma~\ref{lem:pr_row_cubic}
are unchanged.

To subtract a composite first block use $X<3b$.
Order its two primes increasingly with lengths $p\le q$ and mark both.
For the other two free lengths $v,w$ use the one-factor test when either
reaches $1-a-z_s$, and the bilinear test on any intermediate
sum of one free length and one mark.
Otherwise $v+p,w+p$ are low since $p\le X/2<z_s$.
If $v+q$ is low, append the short pieces up to $1-w-p$, which is high.
The first crossing gives the bilinear test. The same holds for $w+q$.
If both are high then $1-p-q\ge v+w\ge2-2a-2q$ up to $o(1)$,
so $q\ge b+p-o(1)$, contradicting $X<3b$ with fixed margin.
The subtraction for a composite second block in an ordered pair
is now exactly that of Lemma~\ref{lem:pr_row_valid}.
\end{proof}

\begin{definition}[Two ordered intervals]\label{def:pr_thin_ranges}
For $6467\le s\le6485$ put $E:=b+m$, $D:=a-m$,
$t_*:=2\theta_0-1+8\eta$ and $S:=1-\theta_0-2m-8t_*/3-3\eta$.
Set $h_*:=\eta\lfloor3S/(34\eta)\rfloor$ and define
\[
 I:=[r_s,\eta\lfloor(E+h_*)/\eta\rfloor),\quad
 J:=[\eta\lceil(D+6h_*)/\eta\rceil,\eta\lfloor(D+3S-7h_*-\eta)/\eta\rfloor).
\]
\end{definition}

\begin{definition}[One additional pair count]\label{def:pr_thin_pair}
After Definition~\ref{def:pr_many_keys} append one key $C$ on the retained
lists of Definition~\ref{def:pr_row_keys} for $6467\le s\le6485$.
Count ordered distinct prime positions of lengths $X\in I$, $Y\in J$
using Definition~\ref{def:pr_thin_ranges}. Use zero elsewhere.
\end{definition}

\begin{lemma}[Replacement on the two ordered intervals]\label{lem:pr_thin_valid}
For Definition~\ref{def:pr_thin_pair}, $g_iC\in\mathcal E$ on mixed pairs
through $T$.
\end{lemma}
\begin{proof}
Substitution at the nineteen upper endpoints in Definition~\ref{def:pr_thin_ranges}
gives $h_*\ge60\eta$, $r_s\ge E$, $z<X<Y<\min(a,2z_s)$, $X-b<z$
and $1-a<X+Y\le 1-a+b$. Count the three ordered low rough blocks
of Lemma~\ref{lem:pr_row_valid} with the two cuts imposed before expansion.
The two composite subtractions apply unchanged by these inequalities.
We need only consider three high free pairs with residual length $\mu>m$.

Write $v_1,v_2,v_3$ for the free lengths and put $e:=\mu-m$.
Up to $o(1)$ we have
\[
 E+e\le v_1\le E+h_*,\qquad
 D-h_*\le v_2\le D-e.
\]
The bounds on $v_1$ follow from adding the two high inequalities
containing it and from $v_1\le X$. The lower bound on $v_2$ uses
$v_1+v_2\ge1-a$ and $D+E=1-a$. The upper bound uses $v_1+v_3\ge1-a$.
Thus $e\le h_*$ and the second complementary product has length $u:=Y-v_2$.
Apply Lemma~\ref{lem:pr_fact_cubic} to the unexpanded products as in
Lemma~\ref{lem:pr_window_valid}. If $Y\le D+13h_*$, select the second
product in both copies. Otherwise select it in just one. In the two cases
we have respectively
\[
 6h_*+e\le t(A)\le14h_*,\qquad
 (13h_*+e)/2\le t(A)\le(3S-6h_*-\eta)/2
\]
up to $o(1)$ by the bounds on $v_2$ and $Y$.

Use the original lift and divisor choice of Lemma~\ref{lem:pr_row_cubic}.
Put $w:=t(A)$ and $\lambda:=2\nu-1+\tau+2\mu+s'+3\eta$.
Up to $o(1)$,
\[
\begin{aligned}
 \nu-5s'/3-\lambda-2w/3&\ge\eta/3,\\
 \nu-5s'/3-2\lambda/3-\mu+w/3&\ge29\eta/3,\\
 \nu-5s'-\mu&\ge47000\eta.
\end{aligned}
\]
For each $s$ substitute the endpoints of $\theta\in T+[4,5]\eta$,
$U\in[0,\theta-0.4998]$, $\tau\in[0,3U]$, $e\in[0,h_*]$ and
both intervals for $w$, taking $s'=2\theta-1-(U+\tau)/3+8\eta$
and $s'=U+8\eta$ in turn. These tests suffice by affinity and
decrease in $s'$. This proves the required size conditions since
$t(B_0)\le\lambda+o(1)$. The remaining estimates follow as in
Lemma~\ref{lem:pr_window_valid}.
\end{proof}

\begin{definition}[Volumes after dividing a bin]\label{def:pr_row_volume}
In a composite cell of Lemma~\ref{lem:pr_better_cells} put $t:=m_p$. Use parts indexed
by the number $i$ of those $t$ positions in the lower part of bin $p$.
For $0\le i\le t$ let $w$ consist of $i$ copies of $\delta$,
$t-i$ of $1-\delta$ and $n-t$ of $1$. Put
\[
 V_i:=\binom ti\sum_{J\subseteq\{1,\dots,n\}}(-1)^{|J|}
 (h-(t-i)\delta-\sum_{u\in J}w_u)_+^{n-1}.
\]
\end{definition}

\begin{definition}[Reciprocal prices at the upper endpoint]\label{def:pr_row_recip}
On a composite cell let $U$ be the minimum in Definition~\ref{def:pr_layer_slices}
using $a,b$ of Definition~\ref{def:pr_row_cut} and $A_c$ in place of $86$.
For each part of Definition~\ref{def:pr_row_volume} put
\[
 R_i:=\min(R_*,\frac{200q_n\min(U,V_i)}{(q_n+h)K'(n-1)!\prod_j q_j\prod_v m_v!}).
\]
Use $R_i:=R_*$ at the prime.
\end{definition}

\begin{definition}[Singleton intervals]\label{def:pr_single_slots}
For $j=2,3,4,5$ let $I_j$ be $[51,67],[50,75],[51,74],[53,71]$, respectively.
Use singletons $(b)$ with $46\le b\le88$ and pairs $(a,b)$ with $34\le a\le47$, $a\le b\le49$.
For nonzero weights restrict to $b\in I_j$ on singletons and $34\le a\le45$ on pairs.
Use integer intervals throughout.
\end{definition}

\begin{definition}[Lower limits for pairs]\label{def:pr_pair_slots_2}
Let $L_j(a):=a$ for $a\ge38$. For $34\le a\le37$ take $L_j(a)$ to be entry $a-33$
of $(46,41,39,38)$ for $j=2$, $(40,38,36,37)$ for $j=3$ and
$(39,37,36,37)$ for $j=4,5$.
\end{definition}

\begin{definition}[Upper limits for pairs]\label{def:pr_pair_slots_4}
For $j=2,3,4,5$ in order take $B_j(a)$ to be entry $a-33$ of
\[
 \begin{gathered}
 (47,47,46,46,46,46,46,46,45,45,45,44),\\
 (46,46,45,45,46,46,46,47,47,47,46,45),\\
 (42,45,45,45,45,46,47,47,47,47,46,46),\\
 (41,44,45,45,45,46,46,46,47,47,46,45).
 \end{gathered}
\]
\end{definition}

\begin{definition}[Pair intervals]\label{def:pr_slot_intervals}
For $j$ and $a$ in Definition~\ref{def:pr_single_slots} take $L_j(a)\le b\le B_j(a)$.
Omit $(j,a,b)=(2,35,43),(2,38,45),(2,39,45),(3,34,43),(3,34,44)$.
\end{definition}

\begin{definition}[Extra slot weights]\label{def:pr_slot_rates}
In increasing $j$ take first the singleton interval and then the nonempty pair intervals in increasing $a$.
Read the differences below in this order, ignoring line labels. Within each interval, after omissions, order
by increasing $b$. For the $i$th list $P$ put $\sigma_P:=10^{-6}\sum_{v=1}^i d_v$,
where $d_v$ is difference $v$ in that interval. Set $\sigma_P:=0$ elsewhere, including row one.
\end{definition}
\hbox{W001 1321 2206 953 8377 3395 5311 5648 -1660 -1868 -2761 -3994 -3674 -3134 -2754}
\hbox{W002 -2018 -1742 -1873 1 1 5 9 -11 7 -3 -5 182 278 143 -115 -234 -160 -87 -2 304}
\hbox{W003 419 426 -78 -398 -350 -173 -148 3 467 947 195 -272 -557 -413 -194 -167 1057}
\hbox{W004 987 -453 -662 -471 -243 -202 1249 643 -749 -538 -266 -214 -116 1164 334 -523}
\hbox{W005 -88 -473 -409 1037 856 -682 -714 979 -99 -584 206 -139 730 11677 2845 2065}
\hbox{W006 7132 4493 4711 4014 -1292 -1389 -1791 -3097 -3815 -3521 -2985 -2086 -1782}
\hbox{W007 -2099 -2000 -1864 -1771 -1593 -1456 -1397 -1509 -1686 126 50 -61 -110 8 62 357}
\hbox{W008 368 38 -127 -312 -229 -98 -45 1 238 427 477 243 -99 -293 -453 -291 -177 408}
\hbox{W009 1048 396 93 -240 -458 -593 -363 -222 1118 1378 -57 -375 -591 -706 -412 -249}
\hbox{W010 -102 1592 1355 -507 -719 -798 -468 -279 -161 1763 1132 -837 -876 -474 -280}
\hbox{W011 -406 1753 808 -870 -363 -487 -762 -77 1590 1001 -694 -632 -794 -468 1498 680}
\hbox{W012 -454 -817 -837 1067 745 -1203 488 2045 2861 1752 5080 2756 2597 2372 -414 -449}
\hbox{W013 -779 -1646 -2062 -2046 -1693 -1080 -891 -1239 -1248 -1125 -999 -869 -836 -880}
\hbox{W014 -981 33 130 -13 -77 9 180 233 165 -51 -129 -231 -116 -35 19 297 243 286 29}
\hbox{W015 -127 -184 -304 -161 -82 286 645 217 -24 -157 -238 -377 -220 -115 680 763 -66}
\hbox{W016 -207 -299 -445 -255 -142 855 739 -237 -347 -495 -280 -139 -90 968 680 -417}
\hbox{W017 -545 -283 -123 -266 -13 1011 524 -554 -202 -204 -482 -91 903 552 -298 -215}
\hbox{W018 -479 -456 902 649 -164 -548 -699 831 623 -852 444 -433 1484 4195 2104 2277}
\hbox{W019 1662 -188 -175 -389 -865 -1199 -1326 -1060 -556 -463 -983 -1131 -1018 -928}
\hbox{W020 -822 25 56 -36 42 153 130 16 -36 -80 -168 -44 18 275 133 45 9 -22 -108 -215}
\hbox{W021 -94 -39 152 400 149 -4 -68 -155 -257 -153 -59 418 459 -37 -105 -188 -283 -169}
\hbox{W022 -80 528 493 -131 -219 -333 -193 -89 -53 613 451 -268 -350 -192 -74 -168 635}
\hbox{W023 306 -392 -102 -81 -302 508 332 -107 -91 -319 -320 563 420 38 -442 -508 572 434}
\hbox{W024 -621 289}

\begin{definition}[Extra squares]\label{def:pr_slot_square}
Put $Y_j^+:=(3250,3200,3140,3080,3015)_j$ and $l_P:=Y_j^+-25\sum_{a\in P}(a+1)$.
Use $y_P:=10^{-4}l_P$ and $c_P:=\sigma_P\prod_{a\in P}a$.
Let $n_P$ count ordered assignments of distinct prime factors of $m_i$
to slots in the given bins. With Definition~\ref{def:prime_new_linear} put
$D^+:=\sum_P c_P n_P L_i(y_P)^2/y_P$.
\end{definition}

\begin{definition}[Extra mass on a cell]\label{def:pr_slot_delta}
On a composite cell use its original bins $q_i$ for the assignment counts.
Set $h_P:=(l_P-\sum_i(l_P-50q_i)_+)_+$ and put
\[
 \Delta^+:=10^{-12}\sum_P\lfloor10^8c_P n_P h_P^2/l_P\rfloor,
 \qquad \rho^+:=\frac{K'+X_*}{K'+X_*+\Delta^+}.
\]
At the prime put $\Delta^+:=0$ and $\rho^+:=1$.
\end{definition}

\begin{definition}[Affine extra mass]\label{def:pr_slot_affine}
Put $x_e:=200u_e-q_e$ at each prime position $e$ of a composite list.
With $h_P,l_P,c_P,n_P$ of Definitions~\ref{def:pr_slot_square} and~\ref{def:pr_slot_delta} put
$d_P:=\lfloor10^8 c_P n_P h_P^2/l_P\rfloor$ and $b_{Pe}:=\min(50,(l_P-50q_e)_+)$.
Set $\Delta^\flat:=0$ at the prime and otherwise put
\[
 \Delta^\flat(x):=\Delta^++10^{-12}\sum_{P:d_P>0}\sum_e
 \lfloor 2\cdot10^8 c_P n_P h_P b_{Pe}/l_P\rfloor x_e .
\]
\end{definition}

\begin{lemma}[Values on the extra slots]\label{lem:pr_slot_bound}
On the lists of Definition~\ref{def:pr_row_keys}, $D^+\ge\Delta^\flat+o(1)$ uniformly, with $\Delta^\flat\ge\Delta^+$.
\end{lemma}
\begin{proof}
Every assigned prime is longer than $y_P$. Indeed $y_P\le0.2075<0.23$
for singletons and $y_P\le0.15<0.17$ for pairs.
Take $y:=y_P$ in each summand. Thus $\psi(y_P)=L_i(y_P)/\sqrt{y_P}$ for the constant profile in
Definition~\ref{def:prime_new_proj}. On squarefree lists its numerator
$L_i(y_P)$ is $\sum_{d'\mid m_i}\mu(d')(y_P-t(d'))_++o(1)$
by grouping the divisors by their common part with $m_i$ and using
Lemma~\ref{lem:pr_harmonic}. As $3\cdot0.07>\max_P y_P$, only single
primes can give negative terms. For $d_P>0$ one has
\[
 10^4 L_i(y_P)\ge l_P-\sum_e(l_P-50q_e-50x_e)_++o(1)
 \ge h_P+\sum_e b_{Pe}x_e+o(1),
\]
where the first step discards nonnegative terms and the second uses the upper
chord of each positive part on $[0,1]$, with $h_P>0$.
Squaring, dropping the square of the increment and multiplying by
$10^{-8}c_P n_P/y_P$ gives the claimed minorant after rounding down.
When $d_P=0$ use nonnegativity. The prime has no assignments.
For a repeated bin with multiplicity $e$ and $u$ available positions,
the count uses $u(u-1)\cdots(u-e+1)$, with value zero if $u<e$.
\end{proof}

\begin{definition}[A translated box]\label{def:pr_box_pos}
For $6466\le s\le6566$ and $2\le n\le7$ put $\widehat A:=\lceil200a\rceil$. Fix the first $i$ occurrences
of $p$ as lower positions in Definition~\ref{def:pr_row_volume}.
Intersect each $[0,1]$ with $x_j\ge200b-q_j$ and with $x_j\le200a-q_j$
for $q_j<\widehat A$ or $x_j\ge200(1-a)-q_j$ otherwise.
At occurrences of $p$ also impose $x_j\le\delta$ on lower positions
and $x_j\ge\delta$ on the others. Write $[\ell_j,\ell_j+w_j]$ for the intervals
and $H:=h-\sum_j\ell_j$. Discard boxes with a nonpositive width.
\end{definition}

\begin{definition}[Cap in a translated box]\label{def:pr_box_cap}
For every subset $I$ put $y_I:=(H-\sum_{j\in I} w_j)_+$.
For proper $J$ with $2\le k:=|J|\le\max(2,n-2)$ and $s_J<\widehat A$, set
$z_I:=\min(y_I,(200a-s_J-\sum_{j\in J}\ell_j-\sum_{j\in I\cap J}w_j)_+)$.
Use the minimum $U_i'$ of $\binom ti\sum_I(-1)^{|I|}y_I^{n-1}$
and all values
\[
 \binom ti\sum_I(-1)^{|I|}\sum_{\nu=k}^{n-1}
 \binom{n-1}\nu z_I^\nu(y_I-z_I)^{n-1-\nu},
\]
with $I$ ranging over all subsets and $t:=m_p$.
\end{definition}

\begin{lemma}[Volume in the translated box]\label{lem:pr_box_vol}
In Definition~\ref{def:pr_box_pos} the retained volume on part $i$ is at most $U_i'$.
\end{lemma}
\begin{proof}
Each retained coordinate is at least $b$ in length units and outside $[a,1-a]$.
For $s_J<\widehat A$ the length of the subset is strictly less than
$a+7/200<1-a$ since $a\le0.462387$ by Definition~\ref{def:pr_row_cut}. The exclusion of $[a,1-a]$ therefore gives
$x_J\le200a-s_J$. Apply this also to singletons, observing that
$q_j\ge\widehat A$ forces length at least $a$ and hence at least $1-a$.
Translate by the lower endpoints and impose the upper bounds by inclusion
and exclusion. A term $I$ translates once more by $w_j$ on $I$ and
has simplex height $y_I$, with cap on the $J$ sum given by $z_I$.
Integrating the two simplex volumes gives
\[
 \frac{(n-1)!}{(k-1)!(n-k-1)!}
 \int_0^{z_I}u^{k-1}(y_I-u)^{n-k-1}\d u
 =\sum_{\nu=k}^{n-1}\binom{n-1}\nu z_I^\nu(y_I-z_I)^{n-1-\nu}.
\]
Indeed both sides vanish at zero and have equal derivatives in $z_I$.
The full simplex gives $y_I^{n-1}$. Permuting positions of equal bins
preserves the retained set, so the same bound applies to each of the
$\binom ti$ choices before summing.
\end{proof}

\begin{definition}[Affine minorants]\label{def:pr_box_minor}
Use the full slice mean denoted by a bar. For each choice in
Definition~\ref{def:pr_other_bound} take $A_v$ from $0,L_v,-H_v$ of
Definition~\ref{def:pr_unsplit} with greatest mean, taking the first in a tie.
Put $\tau_v:=\bar A_v$. For the split component take
$A_f:=\operatorname{sgn}(\bar T)T-E$ with positive sign at zero,
$\tau_f:=[(\bar A_f)_+]_\downarrow$, using Definition~\ref{def:pr_split_bound}.
Omit this component in row one.
\end{definition}

\begin{definition}[Denominator at the vertices]\label{def:pr_box_den}
Use $b_f$ for the coefficient $b$ in Definition~\ref{def:pr_split_bound}.
With $\Phi(t,A):=2tA-t^2$, for each zero-one vector $v$ of sum $h$ put
\[
 Q_v:=\Delta^+
 +[b_f\Phi(\tau_f,A_f(v))]_\downarrow
 +[\sum_u [t_u M_u/y_u]_\downarrow\Phi(\tau_u,A_u(v))]_\downarrow .
\]
Here $u$ ranges over the other choices in Definition~\ref{def:pr_box_minor}.
For $6501\le s\le6566$ also use $Q^\flat_v:=Q_v+\Delta^\flat(v)-\Delta^+$.
\end{definition}

\begin{lemma}[Convex bound on the slice]\label{lem:pr_box_convex}
In Definition~\ref{def:pr_box_den}, if all $Q_v>0$, put $l_v:=[f(v)/Q_v]_\downarrow$,
$L:=\min_v l_v$ and $R:=1/P+\binom nh^{-1}\sum_v l_v$.
The integral of $1/(K+\Delta^\flat)$ on retained part $i$ in list measure is at most
\[
 B_i:=\frac{200(VR-(V-U_i')L)}{(n-1)!\prod_j q_j\prod_u m_u!}.
\]
Here $V:=V_n(h)$ and $f(x):=\prod_j(q_j/(q_j+x_j))$. The same bound
$B_i^\flat$ formed with $Q^\flat_v$ holds if all $Q^\flat_v>0$.
\end{lemma}
\begin{proof}
In either version omit the two outer roundings on the terms involving $\Phi$
and evaluate the resulting
affine function $Q$ on the full slice. On retained lists
$Q\le K+\Delta^\flat$ since $\Phi(t,A)\le Y^2$ whenever $A\le |Y|$
and $t\ge0$, by completing the square. The required lower affine bounds
on the absolute values follow from Definition~\ref{def:pr_unsplit} for the
other components and the pointwise estimate of Lemma~\ref{lem:pr_coupled} for the split component.
Rounding each nonnegative coefficient down is valid by first applying
that rounding to the actual square. The remaining term is $\Delta^+$
or $\Delta^\flat(x)$, both affine and at most $\Delta^\flat(x)$.

Each point $x$ on the slice is a convex combination of the vertices $v$.
Indeed move mass in both directions between two fractional coordinates
until a coordinate becomes integral and interpolate, then repeat.
This finite construction gives measurable coefficients, which we average
over the permutations of coordinates, transporting the vertices back.
The resulting coefficients $\lambda_v(x)$ are equivariant, hence each
has integral $V/\binom nh$ over the full slice by symmetry.
Since $Q(v)\ge Q_v>0$, $Q$ is positive throughout. The function $f/Q$
is log convex because its logarithm is a sum of negative logarithms of
positive affine functions and a constant. Thus on the retained part
\[
 \frac{f(x)}{K(x)+\Delta^\flat(x)}\le\frac{f(x)}{Q(x)}
 \le\sum_v\lambda_v(x)(l_v+1/P).
\]
The first bound uses the affine minorant. The second uses convexity
and the vertex roundings. The last expression integrates to $VR$ on
the full slice and is everywhere at least $L$. Use Lemma~\ref{lem:pr_box_vol}
to remove the complement and pass to list measure as in Lemma~\ref{lem:pr_reciprocal}.
\end{proof}

\begin{definition}[Halving the coordinate intervals]\label{def:pr_half_cells}
Take $6501\le s\le6522$, $2\le n\le4$ and all $Q_v^\flat>0$ in Definition~\ref{def:pr_box_den}.
For $b\in\{0,1\}^n$ set $e:=2h-\sum_i b_i$, retaining $0<e<n$.
Use each zero-one vector $u$ of sum $e$ and put $x:=(b+u)/2$.
Write $2x=v+w$ with zero-one $v,w$ of sum $h$, assigning the first half
of the odd entries of $2x$ to $v$ and the others to $w$.
\end{definition}

\begin{lemma}[Integral on the smaller boxes]\label{lem:pr_half_bound}
For Definition~\ref{def:pr_half_cells} put
$l_{bu}:=[2 f(x)/(Q_v^\flat+Q_w^\flat)]_\downarrow$ and
$p_{bu}:=V_n(e)/(2^{n-1}V_n(h)\binom ne)$.
The bound of Lemma~\ref{lem:pr_box_convex} also holds with
$L:=\min_{b,u}l_{bu}$ and $R:=1/P+\sum_{b,u}p_{bu}l_{bu}$.
Denote this bound by $B_i^\circ$.
\end{lemma}
\begin{proof}
In box $b$ write the variable as $(b+y)/2$ with $0\le y_i\le1$
and $\sum_i y_i=e$. Its relative volume in the full slice is
$V_n(e)/(2^{n-1}V_n(h))$ by scaling the first $n-1$ coordinates.
The affine denominator $Q$ for the second bound of Lemma~\ref{lem:pr_box_convex}
satisfies $Q((b+u)/2)\ge(Q_v^\flat+Q_w^\flat)/2$ by affinity.
Apply the same convex interpolation to $f/Q$ on this box, averaging
the vertex coefficients over permutations of the $y$ coordinates.
Each coefficient integrates to the box volume divided by $\binom ne$.
Thus the interpolated majorant from $l_{bu}+1/P$ has full-slice mean $R$
and is everywhere at least $L$. Removing the complement of the retained
part as in Lemma~\ref{lem:pr_box_convex} gives the claim.
\end{proof}

\begin{definition}[Adjusted integer weights]\label{def:pr_box_weight}
In the range of Definition~\ref{def:pr_box_pos}, replace $\min(U,V_i)$ by
$\min(U,V_i,U_i')$ in Definition~\ref{def:pr_row_recip}. Assign zero weight
to discarded parts and those with zero volume bound before any corrections. Take
\[
 w_i:=\min(\lceil\rho^+\lceil10^{14}R_i\rceil\rceil,\lceil10^{14}B_i\rceil)
\]
with the second entry omitted unless all $Q_v>0$. For $6501\le s\le6566$
also take the minimum with $\lceil10^{14}B_i^\flat\rceil$ if all $Q_v^\flat>0$.
Under Definition~\ref{def:pr_half_cells} include $\lceil10^{14}B_i^\circ\rceil$ in this minimum.
\end{definition}

\begin{definition}[Subdivision at the three intervals]\label{def:pr_window_box}
At $s=6466$ cut every occurrence of bins $57,58,84$ separately by both
endpoints of its interval in Definition~\ref{def:pr_three_windows}.
In Definition~\ref{def:pr_box_pos} intersect the coordinate interval with its
chosen piece in the same units. Use each resulting part separately in
Definitions~\ref{def:pr_box_cap} and~\ref{def:pr_box_weight}, keeping the same
$U,V_i$, full slice, multiplicity factorials and $\binom ti$.
\end{definition}

\begin{definition}[Subdivision for the pair count]\label{def:pr_thin_box}
For Definition~\ref{def:pr_thin_pair} divide each coordinate interval
of Definition~\ref{def:pr_box_pos} separately at the endpoints of $I,J$
in the corresponding units. If no resulting part with $U_i'>0$
has a positive pair count, retain the undivided part and use zero
for this key in the iteration only.
Otherwise use the resulting parts with their own intersections as in
Definition~\ref{def:pr_window_box}, keeping the original lower positions at $p$.
\end{definition}

\begin{definition}[Integer prices at the upper endpoint]\label{def:pr_row_prices}
Use Definition~\ref{def:pr_integer_keys} with keys of Definitions~\ref{def:pr_row_keys},
\ref{def:pr_group_deletion}, \ref{def:pr_ordered_pair}, \ref{def:pr_plus_prime}, \ref{def:pr_many_keys}
and at $6466$ Definitions~\ref{def:pr_three_windows} and~\ref{def:pr_window_keys}.
At $6467\le s\le6485$ include Definition~\ref{def:pr_thin_pair}.
Start at $10^9 F_{cj}$ on the original bins at $c$. With Definition~\ref{def:pr_row_recip}
take $w_i:=\lceil10^{14}R_i\rceil$ through $6465$ and
$w_i:=\lceil\rho^+\lceil10^{14}R_i\rceil\rceil$ thereafter, with the adjustments of Definitions~\ref{def:pr_box_weight}, \ref{def:pr_window_box} and~\ref{def:pr_thin_box}.
For $6466\le s\le6522$ multiply the quotient defining $d_t$ by $9/5$
before rounding for $1180$ passes. Elsewhere use $3/2$ for $430$ passes.
In both cases finish with $20$ passes at the original quotient. Put $G_{sj}^+:=10^{-9}f_i$
on this support and zero elsewhere.
\end{definition}

\begin{definition}[Final prices at the upper endpoint]\label{def:pr_row_final}
With the final coefficients of Definition~\ref{def:pr_row_prices} put
\[
 10^8D_{sj}^+:=\lceil10^{-24}\sum_i w_i f_i^2\rceil-
 \ind_{s\le6465}\lfloor10^{-24}\sum_i
 \lfloor w_i\Delta^+/(K'+X_*+\Delta^+)\rfloor f_i^2\rfloor .
\]
\end{definition}

\begin{lemma}[Mixed costs at the upper endpoint]\label{lem:pr_row_costs}
For each active $(c,j)$ at $6449\le s\le6566$, one has
$g_i(\pi-G_{sj}^{+})\in\mathcal E$ on mixed pairs through $sd$ and
$m((G_{sj}^{+})^2/(K+\Delta^\flat))\le D_{sj}^{+}\le D''_{c_0 j}$.
\end{lemma}
\begin{proof}
The initial singleton cutoff is at most $r_s$, so all initial keys on the
restricted support are sums of the permitted keys. Each correction uses
fixed coefficients also on zero weight parts. For Definition~\ref{def:pr_many_keys}
take the first witnessing split in increasing binary mask order of $D_1$,
using positions in increasing prime order. This choice uses only the marks.
Their group lengths satisfy $2P\le 2U(D_1)\le b+\rho$ and
$Q\le U(D_2)\le\max(z_s,b+H)$ since $L(J)\le H$.
Lemma~\ref{lem:pr_two_after_marks} therefore applies to each such count.
The remaining keys use Lemmas~\ref{lem:pr_row_valid}, \ref{lem:pr_plus_prime_valid}, \ref{lem:pr_window_valid} and~\ref{lem:pr_thin_valid}.

On the unsorted slice fix the $i$ lower positions and translate the other
$t-i$ positions of bin $p$ by subtracting $\delta$. The new height is
$h-(t-i)\delta$ and the upper bounds on the coordinates are the entries of
$w$. Inclusion and exclusion on the translated simplex, then summing over
the $\binom ti$ choices, gives $V_i$. If $\delta=0$ only $i=0$ has positive
volume. The union preserves all equal-bin permutations.
The restricted volume is also at most $U$ by the argument of
Lemma~\ref{lem:pr_layer_costs}. Using the density bound $q_n/(q_n+h)$ of
Lemma~\ref{lem:pr_subcell_bound} with $K\ge K'$ now gives the second bound
in the minimum defining $R_i$. Positivity gives the first from
Lemma~\ref{lem:pr_reciprocal}. Take $Z$ of that proof.
On each composite cell
\[
 \frac1{K+\Delta^\flat}\le\frac1{K'+Z+\Delta^+}
 \le\frac{\rho^+}{K'+Z}\le\frac{\rho^+}{K'},
\]
where the first step uses $K\ge K'+Z$ and $\Delta^\flat\ge\Delta^+$, the second uses
$Z\le X_*$ and the third uses $Z\ge0$. The integral estimate
for the middle bound follows from the proof of Lemma~\ref{lem:pr_reciprocal},
and the last gives the volume bound, both with factor $\rho^+$.
Through $6465$ apply the factor only after the passes, rounding the
subtraction down as in Lemma~\ref{lem:pr_layer_costs}. From $6466$ onward
Lemma~\ref{lem:pr_box_vol} supplies the additional bound $U_i'$ on the volume,
and Lemmas~\ref{lem:pr_box_convex} and~\ref{lem:pr_half_bound} supply the independent vertex bounds
directly for the denominator including $\Delta^\flat$.
The extra cuts at $6466$ partition the unsorted slice independently of
the positions in bin $56$. Summing all choices respects equal-bin permutations
since the added codes are sorted numerically and the counts use distinct positions.
Each piece retains the preceding volume bounds and uses the further
intersections for $U_i'$. There are $3730$ nonzero composite parts at $6466$.
For Definition~\ref{def:pr_thin_box} first fix the lower positions in bin $p$.
Their $\binom ti$ choices have equal contributions after summing over
all additional pieces, since the pair count depends only on the multiset
of lengths. Each piece is contained in the original part, so the original
upper bounds still apply on it. A positive count confined to parts with
$U_i'=0$ is immaterial for the integral. The prime is unchanged.
Rounding as in Lemma~\ref{lem:pr_integer_costs}
proves the integral bound.

For the comparisons enumerate $s$ in increasing order and use the
largest eligible bin sum per subset size in $U$. For $i$ lower positions
assign the first $i$ occurrences of $p$ the lower code before forming the keys.
The sums of $10^8D_{sj}^{+}$ over $s$ for the five rows, using zero for inactive entries, are
\[
 (1883737115,2994343850,4174403314,5192570928,6065948584).
\]
The least of the $521$ differences $10^8(D''_{c_0j}-D_{sj}^{+})$ is $200082$.
\end{proof}

\begin{lemma}[Eighth moment on rectangles]\label{lem:pr_eighth_rectangle}
For squarefree $q$ in Definition~\ref{def:prj_product}, $K,W\ge1$ and
$|c_v|\le1$ one has
\[
 \|\sum_{v\in\mathcal R(K,W)}c_v A_v\|_{S_8}
 \ll_\epsilon(qK)^\epsilon(K^2+Kq^{1/8}).
\]
\end{lemma}
\begin{proof}
First consider the trace at eight distinct directions over a prime field.
For $p\le11$ use Lemma~\ref{lem:prj_norm}. For $p>11$ move the eight
directions away from infinity by Lemma~\ref{lem:prj_cov}. Use the graph
of Definition~\ref{def:prj_graph} on eight vertices with the eightfold
external product of Definition~\ref{def:prj_coeff}.

The argument of Lemma~\ref{lem:prj_ordinary} gives vanishing above degree
eight. Indeed fixing the last six parameters determines the first two
on the identity locus, so the degree-two direct image has support of
dimension at most six. The proof of Lemma~\ref{lem:prj_betti} applies to
this fixed family with eight coordinate maps. At a boundary point with
at least two finite parameters use the paths of Lemma~\ref{lem:prj_partial}.
Their incident finite arrows have distinct centers, so each path has
at most one marked endpoint. The surfaces at finite arrows with equal
endpoints still use disjoint variables. Eliminating the other marked
coordinates leaves an independent inverse parameter at an infinite
arrow, giving vanishing by the same cubic cover and translation.

Otherwise at least seven equalities of adjacent points force a common
point. In Definitions~\ref{def:coll_diff} and~\ref{def:coll_ang} take $k=8$
away from the centers and $k=7$ at a center, putting that center last.
Use the covers and ratio charts of Lemmas~\ref{lem:coll_cover}
and~\ref{lem:coll_unequal} with all $k$ differences. The change of two
coordinates preserves their sum and, for $k=7$, both endpoints of
the last arrow. Each numerator changes by a multiple of $q_i^4$ for
the chosen $q_i$ divisible by all the others. Thus at unequal orders
only the nonzero translation from $1/q_i$ survives.

For equal orders the Hessian calculation of Lemma~\ref{lem:coll_critical}
on $\sum_{i<k}\d y_i=0$ at $b=0$ gives $k-2$ squares by the argument
of Lemma~\ref{lem:coll_morse}. Away from the centers use the reduction of
Lemma~\ref{lem:coll_away} with six squares. The eight functions $\eta_i$
there are constant multiples of $(x_1-d_i)^{1/2}$. Their derivatives of
orders zero through seven give an invertible matrix by the Vandermonde
determinant on $(x_1-d_i)^{-1}$, since the falling factorials of $1/2$
through order seven are nonzero for $p>11$. Hence a vanishing critical
value has order at most seven. The proof of Lemma~\ref{lem:coll_gauss_test}
works through degree seven since these powers are prime to $p$.
The six quadratic characters have trivial product and the last variable
is unrestricted linear or contributes a nontrivial character.
Noncritical points and nonzero critical values use the translations of
Lemma~\ref{lem:coll_away}.

At a center put $x_8:=t+u^3b$ in centered coordinates. For an infinite
last parameter the change of Lemma~\ref{lem:coll_inf} alters each of the
first seven phases by a multiple of $C$, leaving only $3\zeta a$ on
the line. For a finite last parameter the equation
$-u^3bt_8=a_8t(t+u^3b)$ gives the double cover of Lemma~\ref{lem:coll_double}
with six free angular variables before fixing $b$. For $b\ne0$ translate
a free variable as in Lemma~\ref{lem:coll_fin}. At $b=0$ use the coordinates
$b,y_1,\ldots,y_5$ and translate unless angularly critical. In that
case there are five squares and the derivative of the critical value
in $b$ is $-\lambda/3$. Of the three factors of Lemma~\ref{lem:coll_double},
the constant one gives an unrestricted linear variable. For the two
others the five quadratic characters have nontrivial product and the
two additional characters for $\mathcal X(ub)$ cancel. This proves
boundary vanishing in all cases.

The trace formula argument of Lemma~\ref{lem:prj_graphtrace} now gives
$O(p^4)$. Multiplication by $p^{-4}$ and the eight trace norm errors
of size $O(p^{-1/2})$ as in Lemma~\ref{lem:prj_distinct} prove the $O(1)$
trace bound.

For primitive vectors use $X$ of Definition~\ref{def:prj_moment} with $S_8$
and eight positions. There are at most $29^{\omega(q)}$ patterns, and
the expansion of Lemma~\ref{lem:prj_sign} has at most $2^{28\omega(q)}$
terms since there are $28$ pairs per prime. If every nonempty induced
subgraph has a vertex of weighted degree at most two, reverse the
removal order as in Lemma~\ref{lem:prj_primitive}. The lattice count of
Lemma~\ref{lem:prj_ordered} gives $O(H^{16}/b)$ assignments. Their traces
cost $O(C^{\omega(q)}b)$ each by the distinct direction bound and
Lemma~\ref{lem:prj_norm}. Otherwise on a subgraph of size $s$ and minimum
weighted degree above two the same random order argument gives $O(H^s)$
fixed choices. Separate the pattern and sum the free positions first.
Schatten H\"older on eight factors gives
\[
 X^8\le C^{1+\omega(q)}(H^{16}+\sum_{s=2}^8(Hq^{1/8})^s X^{8-s}),
\]
since each fixed matrix has $S_8$ norm at most $C^{\omega(q)}q^{1/8}$.
Comparison with the largest term gives the primitive estimate, using
Lemma~\ref{lem:prj_lattice} directly when $H<2$.
For content $a$ and $h:=(a,q)$ the zero frequency costs $O(p^{5/8})$
per prime dividing $h$ by Lemma~\ref{lem:prj_norm} and the dimension.
The two terms before summing contents are $K^2h^{5/8}/a^2$ and
$Kq^{1/8}h^{1/2}/a$ up to $O_\epsilon(q^\epsilon)$.
The first weight is summable since $h\le a$, and the second has the
same sum as in Lemma~\ref{lem:prj_crt}.
\end{proof}

\begin{lemma}[Completion with the eighth moment]\label{lem:pr_eighth_gain}
Lemma~\ref{lem:gain_conclusion} holds also with $R':=Q^{7/8}/\Delta$ and
\[
 \mathcal G:=\min(1,Q^{-1/8}+(R')^{-1/4}
  +(L^2P/T_0)^{1/8}+(R')^{1/2}(P^4/(Q^2T_0))^{1/8}).
\]
\end{lemma}
\begin{proof}
In Definition~\ref{def:gain_parameters} use this $R'$ and take
\[
 A_*:=\min(Q,(R')^2),\qquad
 \Omega:=A_*^{-1/8}+((L^2+A_*^2P^3/Q^2)(1+P/T_0))^{1/8}.
\]
In the nontrivial range $R'>1$, $L<1$, $T_0\ll P$ the proof
of Lemma~\ref{lem:gain_moment} gives
$\E_s[C(g,h)^2]\preccurlyeq W^{12}s^2(PY)^2\Omega^8$.
Indeed the two bounds there use only $t\asymp A_*$ and are
unchanged before taking the root. Define $D_W$ by
Definition~\ref{def:gain_density} with $S_{8/7}$. We have
\[
 \|\rho\|_{S_{8/7}}\le\|\rho\|_{S_1}^{3/4}\|\rho\|_{S_2}^{1/4},
 \qquad
 \E_s[D_W]\preccurlyeq W^{3/2}s^{1/4}PY\Omega,
\]
where the first bound is H\"older on the singular values and the
second follows by H\"older on the tuples with the trace norm bound
and the squared Hilbert--Schmidt bound of Lemma~\ref{lem:gain_dual},
using $\Omega^8$ in the latter. For $W>c_0\sqrt t$ the trace norm
alone suffices since $W^{3/2}\Omega\gg1$.

In Lemma~\ref{lem:gain_split} the axes and repeated vectors are
unchanged. For the separated terms apply Lemma~\ref{lem:pr_eighth_rectangle}
paired with $S_{8/7}$. The resulting bound is
\[
 PY(t^{-1}+K^{-1})+
 (1+m^{1/8}/K)\sum_W W^{-2}D_W
\]
up to subpower factors. Here $K\gg Q^{1/8}/s$ since $t\ll(R')^2$.
Thus $K^{-1}\ll s\Omega$ and $m^{1/8}/K\ll s^{7/8}$.
Summing $W^{-1/2}$ over dyadic $W$ in the argument of
Lemma~\ref{lem:gain_form} gives a bound $\preccurlyeq PYs^{9/8}\Omega$.
This includes $K<1$ where $s\Omega\gg1$ and $A_*\le(\log x)^3$
where $\Omega^{-1}\preccurlyeq1$, by the direct estimate in either case.
Since $9/8\le7/6$, the summation of Lemma~\ref{lem:gain_conclusion}
applies unchanged. Indeed $A_*^2\le(R')^4$ and
$A_*^{-1/8}=\max(Q^{-1/8},(R')^{-1/4})$. The complementary range
uses Lemma~\ref{lem:two_base}.
\end{proof}

\begin{lemma}[Placement at the transition]\label{lem:pr_balanced_place}
For a restricted pair of Definition~\ref{def:extra_balance} with total
above $0.4999$, take $y_0$ as in Lemma~\ref{lem:pr_short_pack}. Let $I,S$
be the inner and outer totals at or above $y_0$, with common primes
assigned to the outer parent. Use the capacities of Definition~\ref{def:pr_short_cap}
with $4T-\kappa\le\gamma\le a_\natural(T)$ and the following choices.
For $0.532958\le T\le0.538911$ put $\kappa:=1.702738$ and
$d_1:=0.297251$, changing $d_1$ to $0.297123$ for ordinary outer roots
with $S>0.202625$. For $0.538911<T\le0.5443$ put $\kappa:=1.702691$
and $d_1:=0.297298$. The distinct primes of length at least $y_0$
fit in the first three parts.
\end{lemma}
\begin{proof}
Both cuts apply since $0.4999-Y=0.2133$ and $0.4999-X>0.23698$.
Place the full union and remove absent primes afterwards.
By Definition~\ref{def:dist_support} and Lemmas~\ref{lem:outer_two}
and~\ref{lem:ordinary_outer}, $y_0\ge0.043375$, $I\le0.1975$ and
$S\le0.2155$. Each parent gives at most four lengths.
We have $d_2\ge0.13184275$, $d_2+d_3>0.1975$. In the first range
$d_2+d_3$ is $0.20274875$ or $0.20287675$, so it exceeds $S$ for
ordinary outer roots. In the second range $d_2>0.1556$.
Leave all unassigned lengths in part one. With at most three lengths
put any third largest in part two since it is at most $0.2155/2$ and
$2(0.14825)<0.297123$.

With at least three inner lengths put their smallest in part three
if possible. For three put the largest in part two, for four the two
middle lengths. Their total in part two is at most
$0.1975-2(0.043375)$ and the remaining inner length is at most
$\max((0.1975-0.043375)/2,0.1975-3(0.043375))$, so it fits with $S$.
If none fits in part three put all but the smallest in part two since
they total less than $I-d_3<d_2$. This leaves at most $S+I/3$.

Suppose there are at least three outer and at most two inner lengths.
If two inner lengths $t\ge w$ occur with $w\le d_3$, put $w$ in part
three. With at most one remaining inner length, put the largest of
three or the two largest of four outer lengths in part two, using at
most $0.2155-2(0.043375)$. The rest total at most $0.14825+2S/3$.
Otherwise $w>d_3$. Put $t$ in part two since $t\le I-w<d_2$.
If the smallest outer length fits in part three put it there, leaving
at most $I/2+S-0.043375$. If none fits and the outer root is exceptional,
then $w\le0.08175$ by restriction and $S+w\le0.29725\le d_1$.
For an ordinary outer root with at least three lengths we have $S\le0.2$
by Lemma~\ref{lem:ordinary_outer}. When none fits in part three put
all but the smallest outer length in part two instead of $t$.
Their total is below $S-d_3<d_2$ since $d_2+d_3\ge0.20270175$.
This leaves at most $I+S/3$.

There remain two lengths from each parent, $t\ge w$ and $u\ge v$,
respectively. If $w\le d_3$, put $w$ in part three and $v$ in part
two, leaving at most $2(0.14825)$. Otherwise $t<I-d_3<d_2$.
If $v\le d_3$, put $v$ in part three and $t$ in part two, leaving
at most $0.14825+I/2$. When $w\le0.08175$, putting $t$ in part two
suffices since $S+w\le0.29725$, or at most $0.284625$ when $d_1=0.297123$.
In the remaining case the outer root is ordinary and avoids the two
additional pairs of Definition~\ref{def:extra_balance}. Put $u$ in
part two since $u<S-d_3<d_2$ in the first range and $u\le0.14825$
in the second. We have $v\le0.09975$ by Lemma~\ref{lem:ordinary_outer}
for $S>0.2$ and by exclusion of the first pair otherwise. For
$d_1=0.297123$ we have $u>0.10525$ and $v\le0.097375$ as in
Lemma~\ref{lem:pr_short_pack}. Thus $I+v\le d_1$ in either case.
\end{proof}

\begin{lemma}[Bilinear range at the transition]\label{lem:pr_balanced_bilinear}
For restricted pairs through $T$ in Lemma~\ref{lem:pr_balanced_place}
the conclusion of Lemma~\ref{lem:pr_short_bilinear} holds down to
$\gamma=4T-\kappa$.
\end{lemma}
\begin{proof}
It suffices to cover the interval of Lemma~\ref{lem:pr_balanced_place}.
Use that placement in the second lift of Lemma~\ref{lem:pr_short_pack}.
The subsequent insertion uses $\theta-d_4=0.49999975$ and
Lemma~\ref{lem:pr_tag_insert}. The same greedy filling gives
$d_1-2\eta\le t(B_1)\le d_1$ and both remaining bounds of
Definition~\ref{def:pr_short_div}.

In the first range use Lemma~\ref{lem:pr_eighth_gain} in the proof of
Lemma~\ref{lem:apply_completion_average}. In Definition~\ref{def:apply_div} take
\[
 \rho:=7\lambda/8-\delta,\qquad
 \omega:=\min(\lambda,2\rho,2l-f,2\lambda-3p-f-4\rho)/8.
\]
After multiplication by $Q^{3/2}$ the respective powers of $Q$
are $11/8,41/32,3/2,27/16$, keeping $L$ at its original scale.
In the third term $(cg)^{1/4}\le(E^2g^2V)^{3/2}$.
Thus the same substitution gives the two powers of $x$ there
with this value of $\omega$.

In the substitutions of Lemma~\ref{lem:apply_margin} retain the intervals
for $B,C,E$ and take
\[
 A\in[532958,538911],\qquad D\in[297121,297251],\qquad Z\in[-248,0].
\]
The minimum of $(p-h-u)/\eta$ is $7/4$ and the
four minima of $(\gamma+\delta-3\lambda/2-h-u+\omega)/\eta$ are
\[
 1172405/32,\qquad 49263/128,\qquad 3792437499/400000,\qquad 1299/64.
\]
In the second range use the original sixth moment and take
\[
 A\in[538911,544300],\qquad D\in[297296,297298],\qquad Z\in[-201,0].
\]
The first minimum is again $7/4$ and the other four are
\[
 216227/4,\qquad 3,\qquad 1044899999/300000,\qquad 5990.
\]
In each case take the lower endpoint for each positive coefficient
and the upper endpoint for each negative one. Also $0.429<\sigma<0.475$,
$h<0.089$, $2\theta-\sigma<0.638$ and $l>0.05$ up to scale errors.
Both margins suffice for the saving $7\eta/10$ in Lemma~\ref{lem:apply_completion_average}
since $\epsilon_0=10^{-5}\eta$. The proof of Lemma~\ref{lem:apply_save}
and the modulus and unit transfer of Lemma~\ref{lem:pr_short_bilinear}
therefore apply, including the original short moduli.
\end{proof}

\begin{lemma}[Mixed costs at interior endpoints]\label{lem:pr_inside_bound}
For the tests of Definitions~\ref{def:pr_inside_tests} and~\ref{def:pr_inside_later}
on mixed pairs through $t_{sh}$, requiring restricted pairs
when $s=6466$ and $h\ne172$, one has
\[
 g_i(\pi-G_{sjh}^{\circ})\in\mathcal E,\qquad
 m((G_{sjh}^{\circ})^2/(K+\Delta^\flat))\le D_{sjh}^{\circ}.
\]
\end{lemma}
\begin{proof}
The length $T$ is between the rounded lengths for $s-1$ and $s$.
The proof of Lemma~\ref{lem:pr_short_bilinear} works throughout this closed interval.
Indeed the packing in Lemma~\ref{lem:pr_short_pack} uses the same lower bound on
$d_2$ and the same $d_2+d_3$. Lemma~\ref{lem:apply_margin} covers the full interval
with $a=T$. Above that range use the same
$u_0=0.3021$ and lower bound $4T-1.6977$ as in the bilinear proof.
The mesh and the proofs of Lemmas~\ref{lem:pr_row_cubic} and~\ref{lem:pr_pair_absorb}
use only the stated ranges of the lifted lengths and residuals.

First take $6450\le s\le6466$. Keep the index $c$ and the singleton cutoff
of row $s-1$, with $z=0.255$. Use the old $a$ through $6465$.
At $6466$ with $h=172$ one has $T=0.532914$ and $4T-1.702489=0.429167<0.429176$.
For the five additional tests the largest $t_{sh}$ is $6465d+e_{177}$
with ceiling $0.532958$ on the $\eta$ grid. Apply
Lemma~\ref{lem:pr_balanced_bilinear} with $a_0:=0.429103$ on these pairs.
In every other case set $a_0:=a_\natural(T)$.
Thus the new list restriction only removes composites. Put $\theta_0:=T+5\eta$.
Use $M$ of Definition~\ref{def:pr_row_cut} with $\iota:=0$ through $6465$
and $\iota:=1$ at $6466$ for this interior test. Take $z':=z$ through
$6465$ and $z':=0.25$ at $6466$. Substitution gives
\[
 a-a_0\ge\eta,\quad
 1-a-z'-(2\theta_0-0.75+15\eta)\ge469\eta,\quad
 M-(3a-1)/2\ge5\eta/2 .
\]
Indeed through $6465$ the rounded length increases by $20\eta$ from row $s-1$,
and the last two margins decrease to $469\eta$ and $4507\eta/7$ there.
At $6466$ and $h=172$ these margins are $4980\eta$ and $5\eta/2$.
For the five additional tests they are $4955\eta$ and $19\eta/7$
with $M=1005611\eta/7$.
For one smooth factor take $\nu:=3\eta$ in Lemma~\ref{lem:ext_prime_smooth}.
The mesh of Lemma~\ref{lem:dist_mesh} with upper endpoint $2\theta-1+9\eta$
gives a divisor length in $2\theta-1+[7,9]\eta$.
For three high free pairs the residual is at most $(3a-1)/2+o(1)$
by adding their inequalities. At $6466$ apply Lemma~\ref{lem:pr_shorter_lift}
since its second lift uses the same mesh and range of $\theta_0$.
The marked and singleton arguments of Lemmas~\ref{lem:dist_marks}
and~\ref{lem:pr_row_valid} apply with $z'$ since $a/2<z'$ and $r_{s-1}-b<z'$,
apart from the following subset counts.

At $6466$ keep the original eligibility test with $z=0.255$.
A high eligible subset has length at most $a+z\le0.684167$, since
removing a mark shorter than $z$ leaves a low subset. Removing its
smallest mark also leaves a low subset, since $a+z-b\le0.542501<1-a$
and intermediate sums are excluded. Use that mark if shorter than $z'$.
Otherwise there are exactly two marks of lengths $w\le v$ with
$0.25\le w<0.255$ and $1-a-w\le v<a$.
Both are low and their complement is nonempty and low.
Count three ordered nonempty low rough blocks with these first two
lengths and prescribed bins as in Lemma~\ref{lem:dist_partitions},
testing the total lengths before expansion. The first block is prime
since $w<2b$. Subtract composite second blocks as in
Lemma~\ref{lem:pr_row_valid}. Indeed their smallest prime has length
$h\le v/2<z'$ and $w+v-h\le a+z-b<1-a$, so the remaining marks are low.
The order is unique since $v>w$. This gives the original pair count.
For the retained lists the forbidden interval contains
$[c/400,1-c/400]$ and the singleton cutoff is unchanged.
The bin counts on the smaller support agree with the old ones since
the low and high decisions agree there and $r_{s-1}-b<z$.
The same linear combination therefore gives the discrepancy assertion.
Restricting its square can only decrease the integral in Lemma~\ref{lem:pr_row_costs}.

For $6467\le s\le6522$ substitute the four lengths in
Definition~\ref{def:pr_row_cut}. For $6523\le s\le6566$ use just $h=173$.
Here $s_{173}=6467$ and $e_{173}=(25823/57320)d$. The cut is already
in the subdivision since $3046\le l\le3179$ gives $3289\le6468-l\le3422$.
Taking $T:=\eta\lceil((s-1)d+e_{173})/\eta\rceil$ in these $44$ cases gives
\[
 0.537629\le T\le0.541173,\qquad 0.075594\le b\le0.103946,\qquad
 c/400-a\ge2797\eta.
\]
The same substitution gives $r_s-b\le z-47004\eta$, $z_s\ge z$ and
$1-a-z_s\ge2\theta_0-0.75+223\eta$.
Thus on both ranges
$0.075048\le b\le0.1522$, $a\le c/400$, $r_s-b<z\le z_s$ and
$1-a-z_s\ge2\theta_0-0.75+21\eta$.
With $s$ fixed the initial singleton cutoff still fits since $r_s$
is nonincreasing in $T$. For $6467\le s\le6500$ the bounds of
Lemma~\ref{lem:pr_shorter_lift} apply since the second lift uses only
the tail bounds, the mesh and the same range of $\theta_0$.
Thus the proofs of Lemmas~\ref{lem:pr_row_valid}, \ref{lem:pr_two_after_marks}
and~\ref{lem:pr_plus_prime_valid} apply, using $a+b=1-a$ at the first crossing.
For $6467\le s\le6485$ recompute Definition~\ref{def:pr_thin_ranges} at each
of the four lengths. Substitution in the $76$ cases gives the same
interval inequalities as in Lemma~\ref{lem:pr_thin_valid}. Its endpoint
test gives lower bounds $\eta/7$, $29\eta/3$ and $47000\eta$
up to $o(1)$, respectively. All are positive, so the same argument
applies to the additional pair count and its subdivision.
For the several marks use the same first witnessing split as in
Lemma~\ref{lem:pr_row_costs}. The translated simplex and box bounds in that
proof use the new cuts throughout, giving the claimed integral estimate
after rounding. For a check, summing $10^8D_{sjh}^{\circ}$ over these
$268$ choices of $(s,h)$ in row order, with zeros for inactive entries, gives
\[
 (7348369419,7774661891,8302037691,11070100638,13547037605).
\]
\end{proof}

\begin{lemma}[Reusing a test at a later endpoint]\label{lem:pr_later_bound}
For each test $G$ with source price $D$ in Definition~\ref{def:pr_later_test}
on restricted pairs through $kd+u$ one has
\[
 g_i(\pi-G)\in\mathcal E,\qquad m(G^2/(K+\Delta^\flat))\le D.
\]
\end{lemma}
\begin{proof}
Here $0.532975<T'\le0.541219$. Since $a=4T-1.702489$, the two bounds
on $T'-T$ give $a'\le a-72\eta$ and $a'\le a-57\eta$ in the respective
ranges. Hence $b'\ge b$ and the retained lists are a subset of the source
lists. Each low or high decision on them agrees with the source decision
since $[a',1-a']$ contains $[a,1-a]$. The source prime is unchanged.

For removing intermediate subsets and for the bilinear splits use
Lemma~\ref{lem:pr_balanced_bilinear} at $T'$, since $a'=4T'-\kappa+\eta$
and $a'+b'=1-a'$. For one smooth factor the test on $z_{s_0}$ gives
the required margin. For two and three smooth factors use $\rho',M'$
with the lift at $T'$. Lemma~\ref{lem:pr_shorter_lift} applies when
$s\le6500$ since $T'$ lies between the rounded endpoints for $s-1$ and $s$.

The singleton cutoff is unchanged. It satisfies $r_{s_0}-b'<z$ and
either $r_{s_0}\le b'+M'-\eta$ or $2r_{s_0}\le b'+\rho'$ by the source
bounds and the two comparisons of Definition~\ref{def:pr_later_test}.
The ordered pair test persists since $1-a'+b'\ge1-a+b$.
For Definition~\ref{def:pr_plus_prime} both sufficient bounds have $b+\rho$
on the right after moving $b$ there. For Definition~\ref{def:pr_many_marks}
keep the same witnessing split since $b'+\rho'\ge b+\rho$ and $b'\ge b$.
Thus the proofs of Lemmas~\ref{lem:pr_row_valid}, \ref{lem:pr_two_after_marks}
and~\ref{lem:pr_plus_prime_valid} give the replacements for these keys.

For the additional pair of Definition~\ref{def:pr_thin_pair} keep both
intervals. On the retained lists $X,Y<a'$ and $X+Y>1-a'$ by the
source tests and exclusion of intermediate sums. Also
$X+Y\le1-a'+b'$, $Y<2z_{s_0}$ and $X-b'<z$ by the inequalities of
Lemma~\ref{lem:pr_thin_valid} at the source, including the interior cases
of Lemma~\ref{lem:pr_inside_bound}. Hence both composite subtractions in
Lemma~\ref{lem:pr_row_valid} apply. For three high free pairs the residual
length is at most $X-b'+o(1)$ by adding the two high inequalities
involving the first free length. This is at most $M'-\eta+o(1)$ by
the test on $\sup I$, so the three-factor estimate suffices.
This proves the discrepancy assertion. Restriction only decreases
the integral of the source square, bounded in Lemmas~\ref{lem:pr_row_costs}
and~\ref{lem:pr_inside_bound}.
\end{proof}

\begin{definition}[Cells at the last levels]\label{def:pr_last_cells}
For $186\le c\le190$ use $3\le j\le5$ and the enumeration in
Lemma~\ref{lem:pr_cellbound}, with $q_i\ge200-c$, $A_c:=\lceil c/2\rceil$.
Use $K',X_*,S_*$ as in Definition~\ref{def:pr_z}. For a composite cell take
$U$ to be the minimum of $V_n(h)$ and the single constraint bounds
of Definition~\ref{def:dhl33_slice_one} for $s_J=A_c-1$.
\end{definition}

\begin{definition}[Last reciprocal bounds]\label{def:pr_last_recip}
Use $V,H$ of Lemma~\ref{lem:dhl33_slice_mass} with $U$ of
Definition~\ref{def:pr_last_cells}. Put $f_0:=\max(0,1-h/q_1)$,
$W_0':=\min(U,VH-(V-U)f_0)$. Take $R_i:=R_*$ of
Lemma~\ref{lem:pr_reciprocal} with these choices. At the prime put $R_i:=1/K'$.
\end{definition}

\begin{definition}[Last prices]\label{def:pr_last_prices}
Start with $10^9\pi$ minus the counts of Definition~\ref{def:pr_last_keys}
times the integer coefficients at $(186,j)$. For this lookup alone
raise bins below $14$ to $14$, group size four by size and use zero
for missing entries and the three appended families. Use the order of
Definition~\ref{def:pr_refined_keys} followed by the appended keys in their
given orders. Make $200$ passes as in Definition~\ref{def:pr_integer_keys},
multiplying the quotient by $3/2$ before rounding in the first $180$.
Put $F_{cj}^{\dagger}:=10^{-9}f_i$ here and zero elsewhere.
\end{definition}

\begin{definition}[Costs at the last levels]\label{def:pr_last_array}
For $186\le c\le190$ and $3\le j\le5$ put
\[
 10^8(D_{cj}^\dagger)_{c,j}:=
 \begin{pmatrix}
 136546459&116260210&111368278\\
 150824423&122845022&116103156\\
 165856307&129248829&120548818\\
 189210313&137617528&125711673\\
 212618908&146416017&132935596
 \end{pmatrix}.
\]
\end{definition}

\begin{lemma}[Costs for the last tests]\label{lem:pr_last_costs}
For Definition~\ref{def:pr_last_array} one has $B=K+o(1)$ uniformly
on the last cells, $K>5\cdot10^{-8}$ and $m((F_{cj}^\dagger)^2/K)\le D_{cj}^{\dagger}$.
\end{lemma}
\begin{proof}
For bin sum below $A_c$ a subset has at most nine positions.
Its length is below $(94+9)/200<1-a$, hence below $a$ on retained
lists. Conversely a low subset has bin sum below $A_c$.
Thus the two discards of Lemma~\ref{lem:pr_cellbound} are valid.
Twenty positions occur only on a null wall. On a composite slice
$1\le h<n$ off the null walls.
For each size $k$ occurring with bin sum $A_c-1$, the constraint is
$x_J<c/2-A_c+1$. Lemma~\ref{lem:dhl33_slice_subdivision} gives the
volume bound $U$. In Lemma~\ref{lem:dhl33_slice_mass} one still has
$f\ge1-h/q_1$ by the union bound and $f\ge0$ trivially, so the
choice of $f_0$ in Definition~\ref{def:pr_last_recip} is valid.

The calculation of Lemma~\ref{lem:pr_positive} extends to these lists.
Outside null walls at most $19$ omitted primes cost $O(x^{-0.05})$ after normalization
and the unweighted harmonics give $T_y$ by grouping divisors by the
common positions. The matched primes exceed the corresponding cutoff.
In the split term $k\le6$ for $w>0$ since $7(0.05)>0.314$.
At a crossing $w<0.03$ lies below all selected bins, so the
argument of Lemma~\ref{lem:pr_coupled} applies. For the other terms the
chords of Definition~\ref{def:pr_unsplit} apply also to five positions.
The affine extrema and means therefore give $K\ge K'+Z$,
$0\le Z\le X_*$ and $n\bar Z\ge S_*$ as in Lemma~\ref{lem:pr_reciprocal}.

After both discards the cell counts, including the prime, are
\[
 (168233,339525,399696,900498,1108995).
\]
For each affine expression add to its constant the sum of the $h$
smallest or largest coefficients for its extrema and $h/n$ times
the sum of all coefficients for its mean. The minima of $10^{12}K'$
over these cells, in order by $c$ and then by $j$, are
\[
 \begin{pmatrix}
 218229724&425755821&545141337\\
 114428455&225275061&209609586\\
 69183436&52308996&27355107\\
 55282&107921&138096\\
 55274&71885&53962
 \end{pmatrix}.
\]
In particular $K'>5\cdot10^{-8}$ even in cells with a length below
$0.0699$. Thus the integration in Lemma~\ref{lem:pr_reciprocal} is valid
with the stated $f_0,U$ and gives the bound $R_i$.
For each subset test the empty deletion and all deletions of at most
three positions by Definition~\ref{def:pr_group_deletion}, since
$4(201-c)>200z$. Use the singleton counts of Lemma~\ref{lem:pr_cellbound}.
For each choice of marks test low sums by bin sums below $A_c$.
For Definition~\ref{def:pr_many_marks} test all proper nonempty parts $D_1$
using $200U(I)=\sum_{i\in I}(q_i+1)$. Count unordered splits by putting the
first remaining position in the first block. Use distinct positions also
at equal bins. After the $200$ passes, direct summation gives
\[
 10^8D_{cj}^{\dagger}=\lceil10^{-24}\sum_i\lceil10^{14}R_i\rceil f_i^2\rceil,
\]
where both roundings are upwards, so these prices cover the integrals.
\end{proof}

\begin{definition}[Extra slots on the last cells]\label{def:pr_slot_last}
For a composite list with $q_1\ge15$ use all assignments of a slot list $P$
when $u:=\sum_{a\in P}a$, $v:=u+|P|$ satisfy
\[
 v\le92,\qquad v\le77\ \text{or}\ u+q_1\ge108.
\]
Use no others. Denote the sum in Definition~\ref{def:pr_slot_delta} restricted
to these assignments by $\Delta^\dagger$, keeping the factor $10^{-12}$.
\end{definition}

\begin{lemma}[Reduced last costs]\label{lem:pr_slot_last_bound}
On the last cells of Definition~\ref{def:pr_last_cells} one has
$m((F_{cj}^\dagger)^2/(K+\Delta^\dagger))\le\check D_{cj}^\dagger$
with the prices specified below.
\end{lemma}
\begin{proof}
With $w_i:=\lceil10^{14}R_i\rceil$ and the final $f_i$ of
Definition~\ref{def:pr_last_prices}, put
\[
 10^8\check D_{cj}^\dagger:=10^8D_{cj}^\dagger-
 \lfloor10^{-24}\sum_i
 \lfloor w_i\Delta^\dagger/(K'+X_*+\Delta^\dagger)\rfloor f_i^2\rfloor .
\]
On each composite cell
\[
 \frac1{K+\Delta^\dagger}\le\frac1{K'+Z+\Delta^\dagger}
 \le\frac{K'+X_*}{K'+X_*+\Delta^\dagger}\frac1{K'+Z},
\]
where the first step uses $K\ge K'+Z$ in Lemma~\ref{lem:pr_last_costs}
and the second uses $Z\le X_*$. The same proof bounds the integral
with denominator $K'+Z$ by $10^{-14}w_i$. At the prime the original
price applies. Both floors round the subtraction down. In the original
enumeration use the assignment multiplicities of Lemma~\ref{lem:pr_slot_bound},
omitting the entire slot list when either test fails. The resulting
integers in increasing order of $c$ and $j$ are
\[
 10^8(\check D_{cj}^\dagger)_{c,j}=
 \begin{pmatrix}
 108767127&103643359&104604769\\
 123470023&110636602&109671968\\
 140104311&117862305&114485024\\
 166088530&127477864&120022857\\
 189751036&136549992&127172022
 \end{pmatrix}.
\]
\end{proof}

\begin{lemma}[Use of the last tests]\label{lem:pr_last_pair}
For $X_c^\dagger$ in Definition~\ref{def:pr_last_groups} we have
$[Y_k,X_c^\dagger]_{\pi-F_{cj}^\dagger}=o(1)$.
In products with any inner array, a bounded piecewise continuous
list test at cutoff $0.05$ with the prescribed affine cuts has only
its diagonal mean against $X_c^\dagger$.
\end{lemma}
\begin{proof}
Each inner index here is at most $3179$, so the total for the
second assertion is at most $6368d<0.52498$.
Use Lemma~\ref{lem:pr_last_local} in the proofs of
Lemmas~\ref{lem:prime_mean} and~\ref{lem:prime_list}, taking
$\rho:=0.05$ and $y:=0.025$ for the rough moment.
This moment stays bounded also on $Y_k$ since $2(Y+0.025)<1$.

The full linear combination with the same coefficients on all
retained lists permits replacement by Lemma~\ref{lem:pr_last_rep} since
$(k+l)d\le n_cd\le T$ on every such piece.
The diagonal pairing with $Y_k$ vanishes by disjointness.
The only discrepancy from the cell rule is on null walls in the
limit, including possible composite bins of height zero.
For any fixed neighborhood of these walls, Cauchy--Schwarz bounds
the error by a fixed constant times the square root of its list
mass up to $o(1)$ by the second assertion and the rough moment
on $Y_k$. Let its width tend to zero.
\end{proof}

\begin{lemma}[Terminal costs]\label{lem:pr_better_terminal}
For $2\le j\le5$ we have $0.65077/(\lambda p_*)\le D'_{Aj}$, where
$10^8D'_{Aj}$ is $1267310198$, $586441131$, $296241444$ and $231840019$
in the order of the rows.
\end{lemma}
\begin{proof}
Use $y:=10^{-4}Y_j$. For the split component take the lower
endpoint of $y+\sum_q(\zeta_q-1)J_q(y)$ and the upper endpoint of
$y+\sum_q(\zeta_q^2-1)J_q(y)$ using Definition~\ref{def:pr_logs}.
The first endpoint is positive by substitution. Square it and divide by
the second, multiply by $\delta s_3$ and add the other three unmarked
shares times their cutoffs and $(1-\delta)s_3(0.276)$.
Multiplying by $\lambda$ and rounding down in units of $10^{-10}$ gives
$513504903$, $1109693652$, $2196755429$ and $2806978729$
as lower bounds for $10^{10}\lambda p_*$ by Definition~\ref{def:pr_mom}.
Taking the four reciprocals with their scales gives the claim.
\end{proof}

\begin{definition}[Merged prices]\label{def:pr_odd}
For $171\le c\le180$ use the partitions of Lemma~\ref{lem:ext_prime_merged}.
On $S_0$ sum the suprema of $F_{c1}^2/K$ on the merged lists with absolute
partition weights. Denote the sums for odd and even numbers of blocks by
$W_c^+$ and $W_c^-$, respectively.
\end{definition}

\begin{lemma}[Merged correction]\label{lem:pr_correction}
In Definition~\ref{def:pr_odd}, $3(64498W_c^++417W_c^-)/(24\cdot10^9)\le e_c$.
\end{lemma}
\begin{proof}
Take the seven possible block sizes
$(5),(4,1),(3,2),(3,1,1),(2,2,1),(2,1,1,1),(1,1,1,1,1)$.
For a type $(a_1,\ldots,a_n)$ with multiplicities $m_v$ the absolute
weights sum to $120/((\prod_i a_i)(\prod_v m_v!))$ since each factor
$(a_i-1)!$ cancels all but $a_i$ in the partition count.
Use the bins of Lemma~\ref{lem:pr_mergedbins} with $201-n\le\sum_iq_i\le200$
since the lengths sum to $1+o(1)$ from above. For $n=1$ use the prime.

Let $\ell$ count the singletons. Put
$(d_0,d_1,d_2,d_3,d_5):=10^{-6}(276000,192950,109900,26850,80000)$.
Since every pair exceeds $0.276$, only singleton lengths enter
$T_{0.276}=0.276-\sum_{\rm singletons}(0.276-u_i)$.
For $\ell\le3$ the lower endpoint in Lemma~\ref{lem:pr_mergedbins}
gives $T_{0.276}\ge d_\ell$. For five singletons use
$T_{0.276}=-0.104+o(1)$ to get $|T_{0.276}|\ge d_5$.
The share $s_3$ exceeds $0.96$ by Definition~\ref{def:ext_prime_weights}.
For each singleton pair use its two bins $i\le h$, taking absent weights as zero.
We have
\[
 K\ge\frac{0.96w_0d_\ell^2}{0.276\kappa}+
 \sum_{\rm singleton\ pairs}
 \frac{w_{(i,h)}}{u((i,h))}(1+\ind_{i=h})ihy_{(i,h)} .
\]
The bound follows by retaining the unmarked share and the indicated pairs.
The cutoff $y_{(i,h)}$ is at most $0.13$ and all positions exceed
$0.19$, so the matched square has value $y_{(i,h)}$.
The two orders count separately for equal bins.

For each type maximize $F_{c1}^2$ divided by this lower bound over its bin tuples,
using the counts in the proof of Lemma~\ref{lem:pr_cellbound}. Multiply by $10^6$
and round up before multiplying by the absolute weight sum of the type.
The sums over odd and even block counts give $O_c,N_c$,
respectively. Here $10^8e_c$ equals $\lceil3(64498O_c+417N_c)/(24\cdot10^7)\rceil$,
by Definition~\ref{def:pr_prices}, giving the claim.
\end{proof}

\begin{definition}[Lengths in a prefix]\label{def:prime_new_lengths}
In row $j$ take $m_1:=3189$ and $m_j:=3179$ for $j>1$.
Let $c_*$ be the least $171\le c\le186$ with $k+m_j\le s_c$, or $186$ if none exists.
For $k<3388$ put $h:=1-c_*/200$. Otherwise put $h:=1-\hat c/200$,
where $\hat c$ is the least $186\le c\le190$ with $k+3179\le n_c$
in Definition~\ref{def:pr_last_levels}, or $190$ if none exists.
Set $\xi:=10^{-4}$, $\eta:=10^{-6}$ and
$Z_r:=\lfloor5000(1.75-4rd-52\eta)\rfloor$ for $3191\le r\le k$.
Set $\alpha_r:=10^{-2}\lfloor10^6(0.875-2rd-26\eta)\rfloor-Z_r$
and $z_r^+:=\xi(Z_r+\alpha_r)$.
\end{definition}

\begin{definition}[Linear sums]\label{def:prime_new_linear}
For squarefree divisors coprime to $W_0$ write $\lambda_{b,i}:=\prod_{p\mid b}\lambda_{p,i}$.
Take a finite union ${\mathcal D}$ of intervals containing $(0,h)$, initially ${\mathcal D}:=(0,h)$.
Exclude assigned primes from both $u,v$. Use $u$ with prime lengths in ${\mathcal D}$
and $v$ with prime lengths outside ${\mathcal D}$.
Put $H(t):=\sum_{t(u)\le t}1/\varphi(u)$ and $\ell:=0.34925$.
Put $L_i(v):=b_1^{-1}\sum_{t(b)\le v}\lambda_{b,i}$ for $0\le v\le0.3549$
and $L_i:=L_i(\ell)$.
\end{definition}

\begin{definition}[Projection]\label{def:prime_new_proj}
For $z\ge y>0$ put
\[
 \psi(z):=\frac{1}{b_1\sqrt{N_f}}\sum_{t(v)\le y}f(v)\lambda_{v,i}
 \frac{H(y-t(v))}{H(z-t(v))}\sum_{t(u)\le z-t(v)}\lambda_{u,i}.
\]
Use $f:=1$, $N_f:=y$ except for the split component of Definition~\ref{def:pr_square},
which has ${\mathcal D}=(0,h)$ before Definition~\ref{def:pr_nest_projection} and no marks. In these sums all marks have length above $y$.
\end{definition}

\begin{lemma}[Values and diagonal cost]\label{lem:prime_new_value}
If all primes of $m_i$ with lengths in ${\mathcal D}$ are assigned marks, then $\psi(z)=\psi(y)$.
The normalized matched divisor sum for $\psi(z)^2$ is
\[
 M_x(y,z):=\frac1{N_fb_1}\sum_{t(v)\le y}
 \frac{f(v)^2H(y-t(v))^2}{\varphi(v)H(z-t(v))}.
\]
\end{lemma}
\begin{proof}
Every prime of $u$ is unassigned and has length in $\mathcal D$.
Thus $\lambda_{u,i}=1/\varphi(u)$ and the inner sum equals its normalizing
denominator on these integers, with the same exclusion of assigned primes in both sums.
For the split component $h\le0.145<y/2$, so $f(vu)=f(v)$ for $t(vu)\le y$.
At $z=y$ every divisor factors uniquely as $vu$ and its length excludes every
assigned prime, so $\psi(y)$ is the original linear factor. For a matched divisor $vu$
the local second moment is $1/\varphi(vu)$. Summing the $u$ part cancels one
copy of the denominator, proving the formula.
\end{proof}

\begin{lemma}[Mean of the extended products]\label{lem:prime_new_means}
In a retained product use intervals of indices $r,s$ in $V(3191),\ldots,V(k)$
or in $A',T'$. Insert two factors of Definitions~\ref{def:prime_new_linear}--\ref{def:prime_new_proj}
with marks as in Lemma~\ref{lem:prime_marks} coprime to both divisors.
Also allow three distinct marks of lengths at least $0.1431$ in a fixed polytope
enlarged by $O(1/\log x)$, each longer than $y$.
If the two length bounds plus the marked total are at most
$z_r^++z_s^++O(1/\log x)$ per assignment, with $z_i^+$ replaced by $\ell_i$ on $A',T'$,
the mean is given by matches up to $o(1)$.
\end{lemma}
\begin{proof}
Put $\theta_*:=\max(0.52005,(r+s)d+10\eta)$.
All indices are at least $3090$ since $6567-3477=3090$.
Each allowance at index $i$ is at most $0.3549$ and $0.875-2id-26\eta$
by Definition~\ref{def:pr_centerlengths} since $0.34925<0.875-6378d-26\eta$.
The sum is at most $0.7098+o(1)$ and at most $1.75-2\theta_*-32\eta+o(1)$,
since $0.7098<1.75-2(0.52005)-32\eta$.

Use the enlargements of Lemma~\ref{lem:prime_marks} with this $\theta_*$.
For $0.049\le u\le0.103375$ two outer parents give
$C(u)+u\le0.52575<6382d$ by the proof of Lemma~\ref{lem:prime_marks}.
If either is inner, use $0.1975+0.2155+0.103375<0.52005$.
Above $0.103375$ use $3(0.14825)$ by Lemma~\ref{lem:outer_two}.
For $0.046\le u<0.049$ use $2(0.2155)+0.049<0.52005$.
Below $0.046$ suppose one tail is at most $0.2155$.
For an outer index $r$ its contribution plus $u$ is at most
$0.2615<3191d\le rd$. For an inner index use
$0.2545<3090d$ if $u<0.039$, and $0.1975+0.046<3090d$
otherwise by the inner cutoff. Add the other index bound $sd$.
If both exceed $0.2155$, the low tests at $2\eta<v<\min(u,0.007)$ give
$C(u)\le(r+s)d-3v$, since $3090d>0.239258$ and $3191d>0.262938$
for the inner and outer indices respectively. This suffices through $0.021$.
Above $0.021$ and below $0.049$ the rounded conditions give
$C(u)+u\le0.545876-2u<0.504$. Hence the same divisor interval is available.

The complementary smooth length is at least $2\theta_*-0.75+32\eta-o(1)$.
Apply Lemma~\ref{lem:ext_prime_smooth} with parameter $6\eta$ and lift back
as in Lemma~\ref{lem:prime_marks}. Each divisor of the expanded product
has at most a fixed divisor power of assignments and the normalized
counting error is $x^{0.7098-1+o(1)}$. The local absolute sum bounds
there are unchanged up to fixed factors since the two coefficients are bounded
uniformly, including for lengths depending on the assigned primes.
The retained roots must match, so disjoint intervals contribute $o(1)$.
For matched intervals the retained norm multiplies the matched auxiliary
sum and the harmonic masses of the marks. Three ordered marks have bounded multiplicity
per product. Their limiting harmonic mass is the integral of $\prod_{a=1}^3(\d u_a/u_a)$
over their polytope by partial summation on boxes and approximation,
since its boundary has measure zero and collisions cost $O(\sum_{p\ge x^{0.1431}}p^{-2})$.
In the uses below $y$ is smaller
than every marked length. Neither $v$ nor $u$ contains a mark by construction. For $L_i$ there are no marks.
The harmonic calculation of Lemma~\ref{lem:pr_harmonic} with unit coefficients
extends through $0.3549$ by the same absolute sum bound,
so the diagonal multiplier of $L_i(\ell_r)^2$ is $\ell_r+o(1)$.
\end{proof}

\begin{definition}[Harmonic grid]\label{def:prime_new_grid}
Use this grid only for the projected exterior square. Put $Q:=10^{15}$,
$b:=h/\xi$, $m:=y/\xi$ and $n:=z/\xi$ at mesh points. For $1\le i\le3490$
let $e_i$ indicate that cell $((i-1)\xi,i\xi)$ lies in ${\mathcal D}$, using only mesh endpoints.
Put $c_i:=1-e_i$, multiplied by $\zeta_q^2$ on cells in $I_q$ in the split component.
For a vector $a$ put $a'_i:=\min(a_i,a_{i+1})$ for $1\le i<3490$.
\end{definition}

\begin{definition}[Cell masses]\label{def:prime_new_cells}
Set $R_0:=0$, $\Delta R_i:=R_i-R_{i-1}$ and $\Delta R_i:=Q$ for $1\le i\le b$.
For $b<i\le3490$ in the first formula and $1\le i\le m$ in the second, use
\[
 \Delta R_i:=\lfloor\sum_{j=1}^{i-1}e'_{i-j}\Delta R_j/(i-1)\rfloor,
 \qquad
 g_i:=\lfloor(Qc_i+\sum_{j=1}^{i-1}c'_{i-j}g_j)/i\rfloor .
\]
\end{definition}

\begin{definition}[Normalizer]\label{def:prime_normal}
Put $L_j(t):=\sum_{i=1}^j(-1)^{i-1}t^i/i$.
Take $M:=m$ in ordinary components.
In the split component set $u_q:=\min(50,m-50q)$, $v_q:=u_q/(50q)$ and
\[
 M:=m+\sum_q\max_{j\in\{8,9\}}(\zeta_q^2-1)(mL_j(v_q)-u_q).
\]
Round $M$ up to a multiple of $10^{-9}$.
\end{definition}

\begin{definition}[Saving]\label{def:prime_new_saving}
Put $J_0(a,b):=\lfloor ab/(a+b)\rfloor$ with $J_0(0,0):=0$.
Use $\Delta R_0:=Q$ and $R'_i:=\sum_{j=1}^i\min(\Delta R_{j-1},\Delta R_j)$.
At mesh points put $A_i:=J_0(R'_i,R'_{i+n-m}-R'_i)$ for $0\le i\le m$ and
\[
 S_{\mathcal D}(y,z):=\frac{A_m+\sum_{i=0}^{m-b-1}\lfloor(A_i+A_{i+1})g_{m-i}/(2Q)\rfloor}{MQ}.
\]
Interpolate linearly in $z$ between consecutive mesh points.
\end{definition}

\begin{lemma}[Saving on a matched interval]\label{lem:prime_new_save}
With Definitions~\ref{def:prime_new_grid}--\ref{def:prime_new_saving},
$0\le S_{\mathcal D}(y,z)<1$ and $M_x(y,z)\le1-S_{\mathcal D}(y,z)+o(1)$.
\end{lemma}
\begin{proof}
Give $t(u)$ mass $1/(b_1\varphi(u))$ and $t(v)$ mass $f(v)^2/\varphi(v)$
as in Definition~\ref{def:prime_new_proj}. On bounded ranges both masses are bounded
by the Euler products over the respective prime ranges and Mertens' theorem.
Excluding assigned primes changes either measure on a bounded interval by
$O(\sum_{p\ {\rm assigned}}1/p)=o(1)$ in total variation, uniformly by the fixed positive bin lengths.
For the second measure weight each prime multiplicatively by $c(t)$, the
step function with values $c_i$ in Definition~\ref{def:prime_new_grid}.
Through $y$ this is exactly the required weight since two selected primes
cannot both occur. Above $y$ take $c(t):=\ind_{t\notin {\mathcal D}}$.

For any subsequential limits, multiplication by length gives convolution
with Lebesgue measure restricted to ${\mathcal D}$ for the first measure and with
$c(t)\d t$ for the second. Indeed distinguish one prime with weight its length.
Partial summation gives these prime measures, and allowing the distinguished
prime to occur again costs $O(\sum_{p>w}p^{-2})=o(1)$ on compact intervals.
The first limit is Lebesgue measure below $h$ by Lemma~\ref{lem:ext_prime_mass}.
The second has a unit atom at zero and vanishes on $(0,h)$.
Away from zero the convolution identities give densities $\rho,g$ with
\[
 t\rho(t)=\int_0^t\ind_{\mathcal D}(t-v)\rho(v)\d v,\qquad
 tg(t)=c(t)+\int_0^t c(t-v)g(v)\d v.
\]
These determine both successively on intervals of width $h$. For the first,
the difference $F$ of two solutions satisfies $tF(t)=\int_{jh}^t F(v)\d v$
on the next interval with $j\ge1$, so the integral divided by $t$ is
constant and initially zero. For the second, only $v\le t-h$ is needed.
Consequently $H(t)/b_1$ converges uniformly on compact intervals to
$R(t):=\int_0^t\rho(v)\d v$ by continuity and monotonicity.

Factoring according to ${\mathcal D}$ gives $M_x(y,y)=1+o(1)$ by Lemma~\ref{lem:pr_harmonic}.
Put $A:=R(y-s)$ and $B:=R(z-s)-R(y-s)$ for $s\le y$. We have
\[
 \lim_x(M_x(y,y)-M_x(y,z))
 =\frac1{N_f}\int_{[0,y]}\frac{AB}{A+B}\d\mu(s),
 \qquad \mu:=\delta_0+g(s)\d s ,
\]
by uniform convergence in the integrand and weak convergence of the second measure,
extending the quotient by zero at $(0,0)$. Convergence is uniform for $y\le z\le0.349$
by continuity on the compact parameter set and monotonicity in $z$.
The limit is below one since
the atom retains $R(y)^2/(N_f R(z))>0$.

On cell $i$ the densities $\rho$ and $\xi g$ are bounded below almost everywhere by
$\Delta R_i/Q$ and $g_i/Q$, respectively. For a previous cell $j$,
$t-v$ belongs to one of cells $i-j,i-j+1$ up to endpoints, so the minima
of Definition~\ref{def:prime_new_grid} give lower bounds in both integrals.
Division by $i\xi$ gives the induction for $g$. For $\rho$ and $i>b$ let
$w$ be its essential infimum in cell $i$ and $E:=\sum_{j=1}^{i-1}e'_{i-j}\Delta R_j/Q$.
At $t=(i-1+r)\xi$, $0<r<1$, the current cell adds at least $r\xi w$
since $(0,\xi)\subset {\mathcal D}$. Thus $(i-1+r)\rho(t)\ge E+rw$ almost everywhere.
Taking points approaching the infimum proves $(i-1)w\ge E$.

Write $\rho_*$ for the lower step function and $\rho_-$ for the smaller one
with value $\min(\Delta R_{i-1},\Delta R_i)/Q$ on cell $i$.
At mesh points replace $\rho$ by $\rho_-$ in both $A$ and $B$.
The quotient is increasing in both entries and jointly concave, since
$AB/(A+B)=\min_{0\le v\le1}(v^2 A+(1-v)^2 B)$.
As $y-s$ varies from $i\xi$ to $(i+1)\xi$ the two replacements are affine.
At the endpoints the quotient is bounded below by $\xi A_i/Q,\xi A_{i+1}/Q$,
respectively. Integrating their chord against the density lower bound
and using $\xi A_m/Q$ at the atom gives the numerator of
Definition~\ref{def:prime_new_saving} times $\xi/Q$ after rounding down.
Finally $N_f\le\xi M$ since $J_q(y)/\xi=m\log(1+v_q)-u_q$ in the split component
and the alternating series encloses the logarithm between $L_8(v_q)$ and $L_9(v_q)$.
For $z=(n+\gamma)\xi$ with $0<\gamma<1$, write $t:=n\xi-s$.
The extra contribution to $B$ from increasing $z$ from $n\xi$ is at least
\[
 \gamma\int_0^\xi \rho_*(t+\gamma u)\d u
 \ \ge\ \gamma\int_0^\xi\rho_-(t+u)\d u .
\]
The first bound uses a change of variable and the density minorant. The second
holds since the two arguments lie in the same or adjacent cells almost everywhere.
Thus $B$ dominates the chord of its two endpoint replacements.
Monotonicity and concavity of the quotient give the interpolated saving.
\end{proof}

\begin{definition}[Projected assignments]\label{def:prime_new_slots}
Use Definition~\ref{def:pr_common}. For a list $P$ assign distinct prime divisors of $m_i$
in order to its slots $a=\lfloor200t(p)\rfloor$. Let $b$ index the component and assignment.
Write $c_b:=t_v\prod_{a\in P}a$ for its coefficient and $\phi_b:=\psi(y)$
for the original linear factor, so $B=\sum_b c_b\phi_b^2$.
Use a single empty assignment on an unmarked component.
\end{definition}

\begin{definition}[Lengths after marking]\label{def:prime_new_parts}
Ignore lists with any $a<200h$. Put $q:=|P|$, $d_*:=1$ for $q=1$ and $d_*:=5$ otherwise.
Split each slot $a$ into $N:=25/d_*$ equal parts numbered $i_a=0,\ldots,N-1$ from the right.
Put $d_a:=N(a+1)-i_a$, $a_*:=(1-h)/2$, $L_I:=2d_*\xi\sum_{a\in I}(d_a-1)$
and $U_I:=2d_*\xi\sum_{a\in I}d_a$ for subsets $I$ of slots.
Set $n_r:=Z_r-d_*\sum_{a\in P}d_a$.
\end{definition}

\begin{definition}[Excluded lengths]\label{def:prime_slotcut}
Discard a choice of parts if some $I$ satisfies $L_I\ge a_*$ and $U_I\le1-a_*$.
For each surviving choice adjoin to $(0,h)$ all intervals
$[a_*-L_I,1-a_*-U_I)\cap(0,0.35)$ for which $a_*-L_I<\xi n_{3191}$, obtaining $\mathcal D$.
For the actual assigned primes put $z_r:=z_r^+-\sum_{p\ {\rm assigned}}t(p)/2$.
Use $\phi_{b,r}:=\psi(z_r)$ with this $\mathcal D$ and the original $y,f$.
Set $\phi_{b,r}:=0$ on discarded choices and ignored lists.
\end{definition}

\begin{definition}[Singleton extensions]\label{def:pr_outer_single}
For $3191\le r,s\le3477$ set $T_{rs}:=\max(0.5394,(r+s)d)$,
$\delta(T):=\max(0,(0.545876-T)/2,1.085766-2T)$ and
\[
 A_{rs}:=\max(0.4655,4T_{rs}-1.699880+\delta(T_{rs})).
\]
\end{definition}

\begin{definition}[Length with one mark]\label{def:pr_outer_length}
For one assigned mark in a surviving part put $o:=d_a$, $v_r:=z_r^++\xi o$ and
\[
 D_r:=\max(0,\lfloor\min(v_r-A_{kr},1-A_{kr}-v_r)/\xi\rfloor).
\]
If some $D_r>0$ for $3191\le r\le k$, use $z_r:=z_r^++\xi(D_r-o)$
for this part throughout that range.
\end{definition}

\begin{definition}[Exterior placement]\label{def:pr_ext_place}
Take two unshifted exterior parents at indices $3191\le r,s\le k$. Either may be
an inner parent from interval $3127$ through $3189$ with assigned index $3191$.
Take $T:=T_{rs}$, $\delta:=\delta(T)$, $A_{rs}\le0.5$ and
$A_{rs}-\eta\le\gamma\le0.5$. Use the lift in Lemma~\ref{lem:dist_lift}
and the capacities of Definition~\ref{def:dist_cap} with $u_0:=0.300020$.
\end{definition}

\begin{lemma}[Initial exterior placement]\label{lem:pr_outer_initial}
In Definition~\ref{def:pr_ext_place}, use the cutoff $h$ specified below.
All primes of length at least $h$ fit into the first two parts of
capacities $d_1,d_2+\delta$ with total at most $d_1+d_2$.
At each occurring length $2\eta<y<h$, either $L(y)+2y\le0.49975$ or both
$L(y)+2y\le T$ and $L(y)+3y\le T+2\delta$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:dist_lift} applies since $q_0\le W_0x^T$.
An inner parent from interval $3127$ or later through $3189$ may also
use exterior index $3191$ throughout this argument. Its length is
at most $3191d$ and at least $3126d>0.23698$. Both inner tail tests
imply the ordinary outer ones and $0.239258<3191d$.
If either parent is exceptional take the initial cutoff $h:=0.03$.
For $2\eta<y<h$ use the excess threshold $0.2$ below $0.007$
and $0.2155$ thereafter. Two excesses give the same three-length
bounds as below. With one excess $L(y)+2y$ is at most
$0.2+0.2866+0.0035$ below $0.007$ and $0.2155+0.272938+h/2$
thereafter. With no excess use $2(0.2155)+2h$. Thus $L(y)+2y\le0.49975$ with no excess, or with one below $0.007$.
For the remaining one-excess bound add $h$ to obtain
$L(y)+3y\le0.533438<0.5394$.
For two ordinary parents use initial cutoff $0.047$.
For an occurring length $2\eta<y<0.047$ two tails exceeding $0.202875$ give
$L(y)+3y\le(r+s)d$ below $0.007$ and $L(y)+3y\le0.545876$ thereafter,
by the cuts in Lemma~\ref{lem:prime_support} with $3191d>0.262938$.
With one such excess, $L(y)+2y$ is at most $0.202875+0.2866+0.0035$
below $0.007$ or $0.202875+0.272938+0.0235$ thereafter.
With neither excess use $2(0.202875)+0.094=0.49975$.

With two excesses $L(y)+3y\le T+2\delta$ by Definition~\ref{def:pr_outer_single}.
Below $0.007$ one already has $L(y)+2y\le T$.
On $[0.007,0.0105]$ take the low tests approaching $0.007$ from below
to obtain $L(y)\le(r+s)d-0.021$. Above $0.0105$ use
$0.545876-0.0105<T$. This proves the alternatives.

We have $d_2\ge0.465499-0.300030=0.165469$ and
$d_2+\delta\ge4T-1.999911+2\delta\ge0.171621$.
First place the full union of primes at or above the initial cutoff,
then omit any absent from the modulus.
When an exceptional parent occurs, initially allow length up to
$0.17162$ in part two. The assigned total in the first two parts
is at most $0.2155+0.227938$ since $0.272938-1.5h=0.227938$.
If some exceptional parent has at least three lengths in Lemma~\ref{lem:outer_two},
put all but its smallest such length in part two, assigning shared primes
to this parent. Their sum is at most $0.1715$.
The remaining lengths fit in part one since $0.227938+0.2155/3<0.300020$.

Otherwise place the longest length $u$ of an exceptional parent
in part two, assigning shared primes to this parent. If both parents
are exceptional choose the larger of their longest lengths.
Let $S'$ be the other parent's assigned total.
Whenever $S'\le0.15+u/2$, the remaining lengths fit in part one since
$b(u)\le0.15+u/2$. In particular this suffices for two exceptional parents.
If the remaining total exceeds $0.300020$, we have
$S'>0.300020+u-b(u)>0.202875$. Thus the other parent is ordinary.
Its smallest assigned length $v$ satisfies $S'+1.5v\le0.272938$.
Put $v$ with $u$ in part two. Then
\[
 u+v<(0.272938-0.300020+b(u)+u/2)/1.5
 \le (0.272938-0.300020+0.2845)/1.5<0.17162,
\]
where the first step uses the strict bound on $S'$ and the second
uses each branch of Definition~\ref{def:cross_floor}.
The rest fit in part one since $b(u)-u+S'-v\le0.097125+0.227938-h<0.300020$.

For two ordinary parents each total
is at most $0.202875$ since $0.272938-1.5(0.047)<0.202875$.
Let $w$ be the total of the assigned lengths minus $d_1$, so $w\le0.105730$.
Put a subset of total in $[w,d_2]$ in part two and the rest in part one.
The empty subset works for $w\le0$, and any single length at least $w$
works since all are at most $0.14825$.

Otherwise suppose the smallest length $v$ is below $0.049$.
Pair it with the largest if possible, since $0.049+0.105730<d_2$.
If their sum is below $w$, all other lengths are below $w-v$.
The three smallest then total at most $2w-v\le0.16446<d_2$ and at least $0.141>w$.
There are at least three since $w>0$.
If all lengths are at least $0.049$ and the largest is $u$, each parent
contributes at most $\max(0.2,0.15+u/2)$ by the outer cutoff.
Thus $u\ge0.1$ would give $w<u$. For $u<0.1$ we have $w<0.1$.
Take the two smallest if their sum reaches $w$, since there are at
least five lengths when all are below $w$ and the total exceeds $0.3$
by $w+0.000020$. Their sum is then at most $2(0.4)/5<d_2$.
Otherwise use the smallest and largest if their sum reaches $w$.
Failing that all lengths are below $0.051$ and the three smallest work.
In both cases $d_1+d_2\ge0.465489$ covers the total.
\end{proof}

\begin{lemma}[Exterior bilinear groups]\label{lem:pr_outer_groups}
Under Definition~\ref{def:pr_ext_place}, localized bilinear factors
with property S and shorter length $\gamma$ admit the estimate
of Lemma~\ref{lem:dist_bilinear}.
\end{lemma}
\begin{proof}
Start with Lemma~\ref{lem:pr_outer_initial}. Let $U,V$ denote the
unused lengths at the nominal capacities $d_1,d_2$. Maintain
\[
 U\ge-\delta,\qquad V\ge-\delta,\qquad U+V\ge0.
\]
Insert the remaining lengths $y>2\eta$ in decreasing order into any
part respecting these inequalities and the capacities $d_3,d_4$.
Insertion into one of the first two parts is possible precisely when
$U+V\ge y$ and $\max(U,V)+\delta\ge y$.

Suppose the first failure is at $y$. The two last residual capacities
are then below $y$ each, and
$U+V<\max(y,2y-2\delta)$. Since the used length is at most $L(y)-y$,
\[
 \theta<L(y)+\max(2y,3y-2\delta),\qquad
 \theta-d_4<L(y)+2y .
\]
The first bound sums the used length and all four residuals.
The second omits part four and uses $U+V<2y$.
This contradicts Lemma~\ref{lem:pr_outer_initial} since
$\theta>T$ and $\theta-d_4=0.499991$.

Choose $e\in[-U,V]\cap[-\delta,\delta]$, which is nonempty by the
three maintained inequalities. Replace $u_0$ by $0.300020+e$.
The first two residuals become $U+e,V-e$, both nonnegative.
Finish the small lengths as in Lemma~\ref{lem:dist_four}.

Apply the proof of Lemma~\ref{lem:dist_bilinear}, grouping by the
dyadic divisor scales. In units of $\eta$ the five expressions there
are at most $-35,-4,-51,-200215,-397$ respectively. Also
$t(Q)<0.075$, $t(RQ^2)<0.615$, $t(RQ)>0.539$.
For these bounds substitute
\[
 T/\eta\in\{539400,539807,1625656/3,545876,549970\},
 \quad \gamma\in\{A_{rs}-\eta,0.5\},\quad e\in\{-\delta,\delta\}
\]
and both endpoints of the ranges for $f,u-u_0,v-2\theta+1,\theta-T$
in that proof. The expressions are affine between consecutive values
of $T$ after the other endpoints are selected, since the interior values
are the changes of branch of $A_{rs}$ or $\delta$.
\end{proof}

\begin{definition}[Placement with a shifted pair]\label{def:pair_place}
Let $r$ be the original exterior interval of a shifted root with
$i(r)\le k<3460$. Take an unshifted parent at $3191\le s\le k$ as in
Definition~\ref{def:pr_ext_place}, including the possible inner parent.
Take $A_{ks}-\eta\le\gamma\le0.5$, $T:=T_{rs}$, $\delta_0:=(0.545876-T)_+/2$
and $u_0:=0.3072$. Use the lift and capacities of that definition at
these new parameters.
\end{definition}

\begin{lemma}[Placement of the shifted pair]\label{lem:pair_place}
In Definition~\ref{def:pair_place} the placement and insertion bounds
of Lemma~\ref{lem:pr_outer_initial} hold with $h:=0.03$ and $\delta_0$
in place of $\delta$.
\end{lemma}
\begin{proof}
We have $\gamma\ge4(3425+3191)d-1.699880-\eta>0.481470$,
hence $d_2>0.17426$. Use the initial union of both lists as in
Lemma~\ref{lem:pr_outer_initial}. Its total is at most $0.2155+0.227938<d_1+d_2$.
If the other parent is exceptional with at least three lengths,
put all but its smallest length in part two, leaving at most
$0.2155+0.2155/3$ in part one by Lemma~\ref{lem:outer_two}.

Write $u\ge v$ for the shifted lengths. Against an exceptional pair
$u'\ge v'$ put $\max(u,u')$ in part two. Using $u'+v'\le0.15+u'/2$,
the rest total at most
\[
 0.15+v+u/2\le0.15+\max(0.211+0.103375,0.2155+0.09475)/2<0.3072,
\]
where the first bound follows from Definition~\ref{def:extra_pair}
and the second by addition.
Otherwise put $u$ in part two. Denote the ordinary parent's total by $S'$.
If $S'+v>0.3072$ then $S'>0.203825>0.202875$.
Its smallest length $q$ satisfies $S'+1.5q\le0.272938$ by the
ordinary cut there. Since $v\le0.2155-u$, we have
\[
 u+q<(0.272938-0.3072+0.2155+0.143375/2)/1.5<0.169.
\]
Thus $q$ fits beside $u$, leaving at most
$0.227938+0.103375-0.03<0.3072$ in part one.
In these placements ignore duplicate copies and omit absent primes.
Below $h$ the insertion estimates of Lemma~\ref{lem:pr_outer_initial}
use only $T\ge0.5394$, $T\ge(r+s)d$, $T+2\delta_0\ge0.545876$
and the same tail bounds, so still hold.
\end{proof}

\begin{lemma}[Bilinear estimate for a shifted pair]\label{lem:pair_groups}
Under Definition~\ref{def:pair_place} the conclusion of
Lemma~\ref{lem:pr_outer_groups} holds.
\end{lemma}
\begin{proof}
We have $\gamma\ge4T-1.692640+\delta_0$.
For $T=0.5394$ the right hand side is below $0.481470$.
Otherwise
\[
 A_{ks}\ge4T+4(k-r)d-1.699880>4T-1.692640+\delta_0+\eta,
\]
where the first step follows from Definition~\ref{def:pr_outer_single} and the second
from $4(k-r)d\ge128d>0.00724+0.003238+\eta$ by Definition~\ref{def:extra_index}.
Thus $T\le0.54816$.

Apply Lemma~\ref{lem:pair_place} and the insertion in the proof of
Lemma~\ref{lem:pr_outer_groups}, varying $u_0$ to $0.3072+e$ for
$|e|\le\delta_0$. The five expressions of Lemma~\ref{lem:dist_bilinear}
in units of $\eta$ are bounded by $-96$, $-4$, $-112$, $-229118$ and $-72502$, respectively.
Also $t(Q)<0.062$, $t(RQ^2)<0.605$ and $t(RQ)>0.539$.
For these bounds use the endpoint substitutions of Lemma~\ref{lem:pr_outer_groups}
with
\[
 T/\eta\in\{539400,543192,545876,548160\},\qquad
 \gamma\in\{\max(0.481470,4T-1.692640+\delta_0),0.5\}.
\]
These include both changes of affine branch.
\end{proof}

\begin{lemma}[Means with one long mark]\label{lem:pr_outer_mean}
The conclusion of Lemma~\ref{lem:prime_new_means} holds also for the
modified products in Definition~\ref{def:pr_outer_length}.
\end{lemma}
\begin{proof}
Let $p$ be the mark. A positive $D_r$ requires $v_r\ge0.4656$ for some $r$.
Since $z_{3191}^+=0.348922$, we have $o\ge1167$, so $t(p)\ge2\xi(o-1)\ge0.2332$.
When $D_r>0$, $z_r\le2z_r^+-A_{kr}\le0.232344$.
Otherwise $z_r\le0.348922-0.1167$ on a modified part.
All $D_r\le345$. At $k\ge3388,3403,3418$, respectively, substitution
of $r=3191$ gives $A_{kr}>0.47107,0.47539,0.47972$, respectively.
Here $A_{kr}$ is nondecreasing in each index since the three affine
branches of $4T-1.699880+\delta(T)$ are increasing.
In the ranges $3388$ through $3402$, $3403$ through $3417$ and
$3418$ onwards, respectively, $h\ge0.065,0.055,0.05$.
Below $3388$ use $h\ge0.07$ and $A_{kr}\ge0.4655$.
Hence $A_{kr}>a_*=(1-h)/2$ everywhere and
$2\xi D_r\le(1-2A_{kr})_+<h$.
Thus excluding $p$ in Definition~\ref{def:prime_new_linear} is automatic.

Expand each $\lambda_{d,i}$ as
$\varphi(d)^{-1}\sum_{e\mid d}\mu(e)e\ind_{e\mid m_i}$.
With $e_1,e_2$ the two divisors so selected put $g:=(e_1,e_2)$,
$b:=e_2/g$ and write $m_i=p e_1 b n$. Localize $p,e_1,g,b,n$ dyadically, with a smooth partition for $n$.
When $t(p e_1 b)\le z_r^++z_s^++\eta$ throughout the block,
put $\theta_*:=\max(0.52005,(r+s)d+10\eta)$.
The smooth argument of Lemma~\ref{lem:prime_new_means} applies since the
complementary length is at least $2\theta_*-0.75+31\eta-o(1)$.
Here the support bound is used on the selected divisor $p e_1 b$ only.
Otherwise throughout the block $t(p e_1 b)>z_r^++z_s^+$ for large $x$.
Rename the sides before localization so that $D_r\ge D_s$.
Then $D_r>0$ and
\[
 v_r-\xi D_s<t(p e_1)\le v_r+\xi D_r,\qquad
 t(g)\le\xi(D_r+D_s)\le0.069 .
\]
The lower bound uses $t(b)\le z_s$, the upper bound uses
$t(p)\le2\xi o$ and $t(e_1)\le z_r$, and the last estimate follows by
subtracting $t(p e_1 b)$ from $t(p e_1 e_2)$.
Thus $t(p e_1)\in[A_{kr},1-A_{kr}]$.
The factor $n$ has length at least $1-0.698-0.069-o(1)$.
Also $t(g)<h$ by the bound on $2\xi D_r$.

To separate $(p e_1)(b n)$ note that the projection cutoffs are
constant on the part and independent of $p$. Write the second original divisor as $g b u$
and fix the unused factor $u$ at cost $1/\varphi(u)$, summable up to
logarithmic powers. Enforce $(g,u)=(b,u)=1$ separately. All primes of $g$
have lengths below $h$, so the quotient involving $H$ and the lengths
outside $\mathcal D$ depend only on $b,u$. In the sum over $g\mid e_1$,
attach $\mu(g)g/\varphi(g)$ to the first side and $\mu(b)b/\varphi(b)$
to the second. The unused factor and the whole coefficient from the
first original divisor can be summed at fixed $e_1$ on the first side. Separate $g b u\le x^{z_s}$ by Fourier inversion in $\log(g b u)$.
Indeed round the cutoff in the product to a half integer, smoothing over
width $x^{-2}$ in the logarithm and cutting off smoothly outside $[-1,2\log x]$.
The first and second derivatives have integrals of absolute value $O(1)$ and
$O(x^2)$, giving Fourier norm $O(\log x)$ by two integrations by parts.
The resulting twists on $g,b$ have unit modulus.
Impose $(b,e_1)=1$ by M\"obius inversion. Common divisors above $(\log x)^C$
force a square factor of $m_i$ there, affecting $O(x/(\log x)^C)$ integers.
Use the sparse error estimate of Lemma~\ref{lem:dist_shortpairs} with $C$
sufficiently large, since all multiplicities are divisor bounded up to
logarithms. The remaining divisibility conditions separate.
The unused factor on the first side sums absolutely at logarithmic cost as well.

Separate $g_i$ in the logarithm of the product on the localized scales
by smooth Fourier inversion, truncating at a sufficiently large logarithmic
power by integration by parts. Now $p$ and $n$ supply respectively a prime
and a free factor with logarithmically bounded variation of their multipliers.
Thus Lemma~\ref{lem:pr_sw_factors} applies on both sides. The shorter length satisfies
Lemma~\ref{lem:pr_outer_groups} for unshifted parents since $A_{rs}\le A_{kr}$
and dyadic errors are $o(\eta)$. For any shifted parent the assigned
index $s\ge3425$ implies $A_{ks}\ge8(3425)d-1.699880>0.5$,
so $D_s=0$. Thus in this bilinear case only the parent opposite
the positive extension can be shifted. Every occupied exterior index $r$
is at least $3213$. Thus $k<3460$ in this case, since
$4(3460+3213)d-1.699880>0.5$ would give $D_r=0$.
Use Lemma~\ref{lem:pair_groups} with the original interval of this
shifted parent and the assigned extension index $r$.
This proves the discrepancy estimate. For the unit means the divisor
exponent is at most $0.698+0.069$ and the same local absolute bounds
and diagonal calculation as in Lemma~\ref{lem:prime_new_means} apply.
\end{proof}

\begin{definition}[Slot masses]\label{def:prime_slotmass}
Use $L_j$ of Definition~\ref{def:prime_normal}.
Put $u^+(P):=\prod_{a\in P}aL_7(1/a)$ and $w:=t_v\prod_{a\in P}aL_6(1/(d_a-1))$
on each choice of parts. Let $E$ be the sum of $w$ over discarded choices of nonignored lists.
Group surviving choices by $g:=(\mathcal D,f,y,n_r,q)$ and write $w_g$ for the sum of $w$ in the group.
\end{definition}

\begin{definition}[Averaged saving]\label{def:pr_slot_saving}
Put $[v]_b:=10^{-b}\lfloor10^b v\rfloor$, $\Lambda(v):=(1-|v|)_+$ and
\[
 \Omega_l:=d_*^{-q}\int_{[0,d_*]^q}\Lambda(\alpha_r+\sum u_i-l)\d\mathbf u,\qquad
 S_g:=\sum_{l=0}^{qd_*+1}[\Omega_l]_{10}
 [S_{\mathcal D}(y,\xi(n_r+l))]_{12}.
\]
Use a unit point mass for $q=0$.
\end{definition}

\begin{definition}[Saving at the extended length]\label{def:pr_outer_price}
On the modified singleton groups of Definition~\ref{def:pr_outer_length} put
\[
 S'_g:=(1-\alpha_r)[S_{\mathcal D}(y,\xi(n_r+D_r))]_{12}
 +\alpha_r[S_{\mathcal D}(y,\xi(n_r+D_r+1))]_{12}.
\]
Else put $S'_g:=S_g$. Write $\Delta_{kr}:=\sum_g[w_g]_{12}(S'_g-S_g)$.
\end{definition}

\begin{definition}[Projected coefficients]\label{def:prime_new_coeff}
With the first sum over nonignored components, define
\[
 U_*:=\min(1,\sum_v t_v u^+(P_v))-E,\qquad
 \chi^0_{kr}:=10^{-8}\lceil10^8(10^{-16}\lceil10^{16} U_*\rceil-\sum_g[w_g]_{12}S_g)\rceil .
\]
Put $\chi_{kr}:=\chi^0_{kr}-[\Delta_{kr}]_8$.
\end{definition}

\begin{lemma}[Projected exterior square]\label{lem:prime_new_outer}
On $Z\ne0$ in Definition~\ref{def:prime_prefix}, $\phi_{b,r}=\phi_b$ for active assignments.
Also $\sum_i\langle\sum_b c_b(\sum_{r\le k}y_{kr}\phi_{b,r}V(r))^2\rangle_x
\le\sum_r\chi_{kr}W_{kr}+o(1)$.
\end{lemma}
\begin{proof}
The original mixed groups have $c\le c_*$ since $l\le m_j$ there.
The transfers have $c=c_*$ by Definition~\ref{def:pr_transfer}.
Every list contributing to $Z_k^\star$ belongs to the retained support at
$171\le c_*$ by Definition~\ref{def:pr_layer_lists}. Thus these terms obey
the same restrictions as level $171$.
For $X_{ks}^{\circ}$ the assigned pieces meet the restrictions of the index $c_0$
of the right endpoint by Definition~\ref{def:pr_row_keys}. This includes
Definition~\ref{def:pr_inside_choice}, since the cutoff $a$ only decreases
and the minimum length $1-2a$ only increases on the new pieces.
For Definition~\ref{def:pr_later_test} the source index is at most $s$ and
the same two inequalities hold after restricting the source lists.
Here $c_0\le c_*$ since $l\le3179$ and $s\le6566$.
At $k\ge3388$ the additional terms use Definition~\ref{def:pr_last_levels},
with $c\le\hat c$ since $l\le3179$ and $n_{c-1}<k+l$.
For each original $c$ all keys including the added key use the retained lists
of Definition~\ref{def:dist_revised} with lengths $t(p)=\log_x p$.
Each nonprime list in $Z$ thus has prime lengths at least $h$
by Definitions~\ref{def:dist_original} and~\ref{def:dist_revised}.
Since $200h$ is integral, no ignored assignment occurs. On a composite in this support
every subset of prime lengths has sum outside $[a_*,1-a_*]$,
since the forbidden interval $[c/400,1-c/400]$ for each contributing test
contains $[a_*,1-a_*]$ since $a_*$ equals $c_*/400$ below $k=3388$
and $\hat c/400$ thereafter.
The total for $I$ lies between $L_I$ and $U_I$, so discarded choices cannot occur either.
A prime outside the assignment with length in an added interval would give a
forbidden sum upon adjoining it to $I$. At a prime only the empty assignment
occurs and its ${\mathcal D}$ is $(0,h)$ since $z_{3191}^+<0.349<a_*$.
In the base the four unmarked lengths are $0.0699,0.0999,0.2199,0.276$
before splitting. The marked cutoffs in units of $\xi$ are
$\min(999,2760-25\sum(a+1))$ in the base and
$\min(50\min P-1,Y_j-25\sum(a+1))$ in the additional components
by Definition~\ref{def:ext_prime_weights}. The minima of $Z_r$ by row are
$3258,3204,3141,3082,3017$. Hence $z_r\ge\xi n_r\ge y$ and every assigned prime
has length exceeding $y$ and at least $h$. This proves the assertion on $Z$
by Lemma~\ref{lem:prime_new_value}, also for the factor on the cofactor.

Use Lemma~\ref{lem:pr_outer_mean} on modified singletons. Else the divisor bounds
plus actual marked lengths sum to $z_r^++z_s^+$ and Lemma~\ref{lem:prime_new_means}
applies. Different intervals have no retained matches.
Before projection the exterior multiplier restricted to nonignored lists is
at most one up to $o(1)$ by Lemmas~\ref{lem:ext_prime_outer} and~\ref{lem:pr_exterior},
since $\lambda\kappa+\tau(1-w_0)=1$ and the split parts each have unit mass.
Its upper bound before discarding choices is also $\sum_v t_v u^+(P_v)+o(1)$
over nonignored components. Indeed the slot mass tends to $a\log(1+1/a)$
and its part has mass tending to $a\log(1+1/(d_a-1))$ by partial summation.
The alternating series gives the stated upper bound on the first and lower
bound on the second. These masses multiply even in repeated bins since
ordered assignments with a collision cost $O(\sum_{p\ge x^{0.1}}p^{-2})=o(1)$.
Each discarded choice saves its full mass, bounded below by $w+o(1)$.
On modified singletons $o=Z_r-n_r$ is fixed within each group and the length
is constant on each part. Lemma~\ref{lem:prime_new_save} at
$z_r/\xi=n_r+D_r+\alpha_r$ gives the saving $S'_g$ by interpolation.
On other surviving parts let $U$ be the upper endpoint of a marked interval.
The displacement $u$ below $U$ in units $2\xi$ has limiting density proportional to $1/(U-2\xi u)$
by partial summation. The displacements have product law since collisions are negligible.
Each density increases with displacement, so the distribution function is at most
the uniform one on $[0,d_*]$ by comparing the average on an initial segment
to that on the whole interval. The saving of Lemma~\ref{lem:prime_new_save} is
nondecreasing in $z_r$ by the grid formula, and $z_r/\xi$ equals $n_r+\alpha_r$
plus the sum of displacements. Thus replacing the displacements by independent
uniform variables gives a lower bound on the mean saving by successive integration.
Linear interpolation and rounding down give $S_g$ of Definition~\ref{def:pr_slot_saving}.
The matched costs converge uniformly, so the total saving is at least
$\sum_g[w_g]_{12}S_g+\Delta_{kr}+o(1)$ after the discarded parts are removed.
Rounding $\Delta_{kr}$ down therefore gives the asserted upper bound.

For the finite divisions put
\[
 H(l):=\frac{\sum_{t=0}^q(-1)^t\binom qt(\alpha_r+(q-t)d_*-l)_+^{q+1}}
 {d_*^q(q+1)!}.
\]
Then $\Omega_l=H(l-1)-2H(l)+H(l+1)$ by writing the tent as a second
difference of positive parts and integrating once per variable.
For each nonignored list enumerate its $N^q$ choices, including the empty one.
Sum by $g$ before rounding the weights. The $3629$ distinct triples $(j,h,r)$ give
$84815856\le10^8\chi^0_{kr}\le99089596$ with sum $333797896790$ in these units.
For the $41328$ pairs $(k,r)$ the modified divisions give
$77243674\le10^8\chi_{kr}\le99089646$ with sum $3739554190198$.
Before the omissions below, at $k=K_j$ the five pairs $10^8(\chi_{k,3191},\chi_{kk})$ are
\[
\begin{array}{rrr}
 (79590679,98235097)&(81699898,98651678)&(86221331,98709610)\\
 (92258129,98981762)&(94224205,99089646)&
\end{array}
\]
by the same divisions.
\end{proof}

\begin{definition}[Prime intervals for the exterior square]\label{def:pr_remove_bin}
Take $3191\le r\le k\le3364$ in row $j$ and an additional singleton $P=(a)$, $52\le a\le84$.
Use $A:=10^{-6}\lceil10^6 A_{kr}\rceil$, $l:=a/200$, $u:=(a+1)/200$,
$y:=10^{-4}Y_j-u/2$. Divide $[l,u)$ into five equal intervals $[l',u')$.
On each of them put $w_0':=(l'+u')/2$ and
\[
 D:=\min(1-A,0.93-u'),\quad z:=\max(z_r^+-l'/2,2z_r^+-A+10^{-6}).
\]
Omit $D\le A$. Put $L:=1-u'-D$, $H:=1-l'-A$.
These subdivisions only specify the omissions. Keep the original parts
in the projections.
\end{definition}

\begin{definition}[Lists to omit]\label{def:pr_remove_lists}
Use lengths in base $x$ and their limiting unit slice. At a prime assigned
to $P$ take squarefree lists with this prime of length $w\in[l',u')$,
a second prime of length $v\ge0.07$ and a remaining block of length $q$.
For a prime block take $q\in[A,D]$. For a pair take the smaller length
$t\in[b,b+e)$ with $e:=1/400$, $b\in e\mathbb Z$ and $b\ge0.07$.
Use $q\in[\max(A,2(b+e)),D]$. Take the union over the nonempty ranges.
\end{definition}

\begin{definition}[Initial interval for the projection]\label{def:pr_remove_h}
Take $h_0:=h$ in row one and $h_0:=\min(h,h_+)$ in row two, with
$h_+$ of Definition~\ref{def:pr_slot_support}.
Take $h':=h_0$ unless $(1-h_0)/2\le l+h_0$, when
$h':=\max(h_0,(1+h_0)/2-u)$.
Put
\[
 g(t):=t-\frac{(t-h')_+^2}{4}(1/h'+2/(t+h')),
 \qquad C_0:=\max(y,[g(z)]_6)
\]
with the rounding of Definition~\ref{def:pr_slot_saving}. For the main
projection put $h_1:=h$, and for the extra projection in row two put
$h_1:=h_+$. Set $a_1:=(1-h_1)/2$ and use the components $[v,w]$ of
$[h_1,z]\setminus[a_1-l',1-a_1-u')$, ignoring endpoints and empty intervals.
Put
\[
 M_0:=(1-10^{-6}\sum_{[v,w]}\lceil10^6(w-v)(w+v)/(2vw)\rceil)_+,
 \qquad C:=\max(C_0,[yz/(z-M_0(z-y))]_6).
\]
\end{definition}

\begin{definition}[Intervals for a block]\label{def:pr_remove_one}
For a prime block put $T:=0$, $M:=1$, $c:=C$ and $J':=[A,D]$.
For a pair put $T:=b+e$ and $c:=C-(z-b)_+$. If $b\ge h_1$ and
either $T\le a_1-u'$ or $b\ge1-a_1-l'$, replace $c$ by
$\max(c,C-10^{-6}\lceil10^6 C(y-b)_+/y\rceil)$. Divide its $q$ range
at $L+b,H+T$ when interior. For each resulting interval $J'$ put
\[
 n:=1+\ind_{\max(b,L)<\min(T,H)}+\ind_{L+b<q<H+T},\qquad M:=nT/e,
\]
using any interior $q$.
\end{definition}

\begin{definition}[Mass of a block]\label{def:pr_remove_two}
For each $J'$ of Definition~\ref{def:pr_remove_one} put
\[
 f(q):=(c-(z+u'+q-1)_+)_+^2,\qquad F:=\int_{J'} f(q)\d q,
 \qquad q_0:=[F^{-1}\int_{J'}q f(q)\d q]_6,
\]
omitting $F=0$. For $E_{kr}$ put $W:=[[w_P(y/C)^2]_{12}\tau/u(P)]_{12}$.
For $E^+_{kr}$ put $W:=[\sigma_P(y/C)^2]_{12}$ with
Definition~\ref{def:pr_slot_rates}. In either case put
\[
 B_{J'}:=\frac{aW(u'-l')F}{y w_0' M(q_0+10^{-6}-T)(1-w_0'-q_0)}.
\]
\end{definition}

\begin{definition}[Exterior deduction]\label{def:pr_remove_price}
For $k\le3364$ take $E_{kr},E^+_{kr}$ to be
$\lfloor10^{-6}\sum\lfloor10^{14}B_{J'}\rfloor\rfloor$ with their
respective weights. Sum over $a$, the five intervals, both block sizes,
the admissible bins for a pair and all $J'$. Else set both equal to zero.
\end{definition}

\begin{lemma}[Contraction of a divisor coefficient]\label{lem:pr_remove_contraction}
For a singleton in Definition~\ref{def:pr_remove_bin}, let $Z$ be its projection length in
Lemma~\ref{lem:prime_new_outer} or, in row two, Definition~\ref{def:pr_slot_cut}.
For $H$ in Definition~\ref{def:prime_new_linear}, $0\le s\le y$ and $d\ge0$ we have
\[
 \frac{H(y-s)}{H(Z-s)}(Z-d)_+\le\frac{y}{C}(z-d)_++o(1).
\]
\end{lemma}
\begin{proof}
Here $y+0.0004\le Z\le z$. The lower bound uses
$Z_r\ge3258,3204$ respectively, with the part ending at or before $u$.
Without extension the projection length is at most $z_r^+-l'/2$
since the actual mark has length at least $l'$ and the upper endpoint
of its part is no smaller. For $D_r>0$ use
$\xi D_r\le v_r-A_{kr}$, giving $Z\le2z_r^+-A_{kr}$.
Since $z_r^+\le0.348922$, $l\ge0.26$ and $A\ge0.4655$, we have $z\le0.232345$.

In both projections $\mathcal D$ contains $(0,h')$ up to endpoints.
Indeed the original cutoffs are at least $h_0$.
If $(1-h_0)/2\le l+h_0$, the interval forbidden by the assigned prime
starts at or below the original cutoff and ends at or above $(1+h_0)/2-u$.
In Definition~\ref{def:prime_slotcut} the start is then below $\xi n_{3191}$
since $(1-h)/2-l\le0.4575-l<0.3489-u/2$ for $l\ge0.26$.

Write $R_0$ for the limit of $H/b_1$ in Lemma~\ref{lem:prime_new_save}.
It is nondecreasing and $1$-Lipschitz by domination by the full harmonic sum.
For $t>h'$,
\[
 R_0(t)\ge t-\int_{h'}^t(t-u')\frac{\d u'}{u'}\ge g(t),
\]
where the first step subtracts once for every prime outside the initial interval
by partial summation and Lemma~\ref{lem:pr_harmonic}, and the second bounds the
convex integrand by its chords on the two equal halves.
For $0\le t\le h'$ equality $R_0(t)=g(t)=t$ holds.
First prove the bound with $C_0$ in place of $C$. If $C_0=y$ use
the trivial quotient bound. Otherwise $g(z)\ge C_0>y$
and $g(Z)/Z\ge g(z)/z$, since both $(t-h')_+/t$ and
$(t-h')_+(1/h'+2/(t+h'))$ increase weakly for $t>0$.
If $g(Z)>y$, the limiting quotient is bounded by
$(y-s)/(g(Z)-s)\le y/g(Z)$ by the Lipschitz bound.
For $0<g(Z)\le y$ the quotient is at most one.
Thus the limiting quotient is at most $y/g(Z)\le yz/(C_0Z)$.
Now $(Z-d)_+/Z\le(z-d)_+/z$ gives the result. The errors are uniform
since $Z-s\ge0.0004$.

Each interval $[l',u')$ consists of five whole singleton parts.
Thus $l'\le L_I<U_I\le u'$ for the assigned part. Up to endpoints,
$\mathcal D$ contains both $(0,h_1)$ and
$[a_1-l',1-a_1-u')\cap(0,z)$. For the main projection use
$a_1-L_I\le0.4575-l<0.3489-u/2\le\xi n_{3191}$, and for the extra
one use both cases of Definition~\ref{def:pr_slot_forbid} with $k\le3364$.
The assigned prime exceeds $z$. Every excluded prime of length at most
$z$ therefore belongs to the union in Definition~\ref{def:pr_remove_h}.

In the full harmonic sum on $(y-s,Z-s]$ count each excluded prime
once per multiple. After removing it the remaining length interval
has positive part of length at most $Z-y$. Thus the loss divided by
$b_1$ is at most $(Z-y)\sum_{[v,w]}\int_v^w\d t/t+o(1)$ by the uniform
harmonic estimate of Lemma~\ref{lem:prime_new_means} and partial summation.
Each integral is at most $(w-v)(w+v)/(2vw)$ by convexity. Hence
$H(Z-s)-H(y-s)\ge b_1(M_0(Z-y)+o(1))$ by nonnegativity and rounding.
We obtain
\[
\begin{aligned}
 \frac{H(y-s)}{H(Z-s)}(Z-d)_+
 &\le(1-M_0+M_0y/Z)(Z-d)_++o(1)\\
 &\le(1-M_0+M_0y/z)(z-d)_++o(1),
\end{aligned}
\]
where the first step uses the difference estimate with
$H(Z-s)/b_1\le Z+o(1)$ and the uniform positive lower bound, and the
second uses monotonicity of $(Z-d)_+$ and $(Z-d)_+/Z$ in $Z$.
Taking the better of the two bounds proves the claim.
\end{proof}

\begin{lemma}[Linear factors on the omitted lists]\label{lem:pr_remove_factor}
On the lists of Definition~\ref{def:pr_remove_lists}, the projected singleton factor
$\phi_{b',r}$ of Lemma~\ref{lem:prime_new_outer} and its counterpart in row two
of Definition~\ref{def:pr_slot_cut} have bounded piecewise continuous limits.
Their squared limits are at least
$y(c-(z+u'+q-1)_+)_+^2/C^2$ with $c,C$ for the corresponding
projection in Definitions~\ref{def:pr_remove_h} and~\ref{def:pr_remove_one}.
\end{lemma}
\begin{proof}
Here $b'$ indexes the component and its assigned prime. The part survives since
$h\le0.145$, $a_*\ge0.4275$ and $0.26\le l<u\le0.425$.
In row two also $h_+\le0.115$, so the extra part survives.
The length $y$ is the minimum in Lemma~\ref{lem:prime_new_outer}
since $y\le0.1925<l-\xi$, and equals $y_P$ for the extra singleton.
Use the actual length $Z$ of Lemma~\ref{lem:pr_remove_contraction}.
Write the sum in Definition~\ref{def:prime_new_proj} with $f=1$.
Group its divisors by their common prime positions with $m_i$.
The empty group gives $\sqrt y+o(1)$ since the sum on the first
divisor cancels the denominator $H(Z-t(v'))$ at each second divisor $v'$,
leaving the full harmonic sum through $y$. Excluding the list primes
costs $o(1)$ by Lemma~\ref{lem:prime_new_save} and its proof.
A group of selected total $d$ has sign given by its parity.
Its absolute contribution is at most
$\sqrt y(z-d)_+/C+o(1)$. Indeed the unselected part is
counted at most once per divisor by the unique split according to
$\mathcal D$ and has length at most $Z-d$.
Use the full harmonic sum through $0.3549$ in Lemma~\ref{lem:prime_new_means}
and Lemma~\ref{lem:pr_remove_contraction} with the largest quotient over $s$.
For the limit, split $d=d_1+d_2$ according to membership in
$\mathcal D$ and its complement, respectively.
At unselected second-divisor length $s$ the harmonic factor before
division by $\sqrt y$ is
\[
 \frac{H(y-s-d_2)H(Z-d-s)}{b_1 H(Z-s-d_2)}
 \qquad(0\le s\le y-d_2),
\]
with zero at negative arguments in the numerator. By the proof of
Lemma~\ref{lem:prime_new_save} the normalized harmonic functions converge
uniformly and the second-divisor measures converge weakly.
The normalized denominator stays positive since $Z-y\ge0.0004$
and $(0,h_0)\subseteq\mathcal D$. At the moving upper limit the first
normalized numerator tends to zero. Thus integration gives uniform
convergence on each piece by compactness, including the unit atom.
The remaining marks and interval boundaries give only finitely many
affine cuts.

The assigned prime is excluded. The block prime or the larger prime
of the pair has length at least $A/2\ge0.23275>Z$.
Thus only single occurrences of the other two primes can contribute
negatively. Use $v\ge1-u'-q+o(1)$ and $t\ge b$ in the two bounds above.
When the replacement of $c$ in Definition~\ref{def:pr_remove_one} applies,
the smaller block prime lies outside $\mathcal D$. Indeed any interval
added to $(0,h_1)$ is contained in $[a_1-u',1-a_1-l')$ up to endpoints,
including when the intervals merge. For the group selecting just this
prime of length $t$ it must divide the second divisor. After removing
it write the remaining divisor as $v'$. Bounding the first divisor sum
by $H(Z-t-t(v'))$ cancels the denominator. Before division by $\sqrt y$
the absolute contribution is at most
\[
 b_1^{-1}\sum_{t(v')\le y-t}\frac{H(y-t-t(v'))}{\varphi(v')}
 \le(y-t)_++o(1),
\]
where $v'$ has prime lengths outside $\mathcal D$ and the inequality
follows by the unique split of each divisor and the full harmonic sum.
Use the smaller of this bound and $y(z-b)_+/C$ and round the new
subtraction up as in Definition~\ref{def:pr_remove_one}.
Taking the positive part before squaring a lower bound gives the claim.
\end{proof}

\begin{lemma}[Removing exterior lists]\label{lem:pr_remove_square}
In Lemma~\ref{lem:prime_new_outer} set $\phi_{b',r}$ to zero on
Definition~\ref{def:pr_remove_lists} separately at each $r$ and assignment,
leaving all other factors unchanged. Both conclusions hold with
$\chi_{kr}$ replaced by $\chi_{kr}-10^{-8}E_{kr}$.
\end{lemma}
\begin{proof}
Every omitted block has length in $[A,1-A]$, contained in
$[a_*,1-a_*]$ since $a_*\le0.465$.
Thus no omitted list is on $Z\ne0$ by the proof of
Lemma~\ref{lem:prime_new_outer}. All centers on these marked components vanish.

For an omitted term at $r$ paired with any interval $s\le k$,
$A_{rs}\le A_{kr}\le A$ by monotonicity.
Here $k\le3364$ by Definition~\ref{def:pr_remove_bin}, hence both
parents are unshifted by Definition~\ref{def:extra_index}. Use the two parents in
Lemma~\ref{lem:pr_outer_groups}.
On each list cell group the block against its complement.
The shorter length is at least $A-o(1)$, leaving a margin of $\eta$
before localization. For a union of choices take the first witness in
increasing prime order. Each side is a product of primes of fixed
positive lengths with property S as in Lemma~\ref{lem:pr_last_s}.
Localize the cuts as in Lemma~\ref{lem:dist_marks}.
This gives the matched means of Lemma~\ref{lem:prime_mean} on each box,
including after intersection with the omitted cells for $s$.
The factors at $s$ have the same piecewise convergence as in
Lemma~\ref{lem:pr_remove_factor} by the harmonic argument there,
including all groups even if more primes can occur.
The rough second moment is bounded by the proof of Lemma~\ref{lem:prime_list}
since $2(Y+0.035)<1$. Uniform approximation now gives the same
means with the projected factors. Thus cross terms between different
intervals vanish up to $o(1)$, while each removed diagonal contributes
its list integral times $W_{kr}$.

At the fixed singleton assignment the coefficient is $a\tau w_P/u(P)$
by Definition~\ref{def:pr_common}, where $u(P)=1-1/(2a)+1/(3a^2)$ by
Definition~\ref{def:ext_prime_weights}. The values of $\tau$ in the first
two rows are $1$ and $822910000/803375994$, respectively. For the
extra square the coefficient is $a\sigma_P$.

Put $v:=1-w-q$ on the limiting slice. The mass of a prime block is
$\d w\,\d q/(w q v)$, since the assigned position and the two other
positions supply all orders in the symmetric list measure. For a pair
it is $\d w\,\d q\,\d t/(w v t(q-t))$ after taking the smaller length first.
Any choice of the distinguished remaining prime must have length in
$[L,H]$. Besides $v$, the length $t$ is possible only if $[b,T]$ meets
$[L,H]$ in positive length, and $q-t$ only if $L+b<q<H+T$, up to null
walls. Thus $n$ bounds the number of representations at this assignment
for each representation separately. The sum of their reciprocal weights
$1/n$ is at most one. For $t\le T\le q/2$ we have $t(q-t)\le T(q-T)$,
so integration in $t$ with this weight gives at least $1/(M(q-T))$.
The two block sizes have different list lengths.

By Lemma~\ref{lem:pr_remove_factor} the squared factor is at least $yf(q)/C^2$
in the limit. In both cases the remaining kernel is
$K(w,q):=1/(w(q-T)(1-w-q))$. It is convex since its logarithm is a sum
of negative logarithms of positive affine functions. Put
$\mu:=F^{-1}\int_{J'}q f(q)\d q$. We have
\[
\begin{aligned}
 \int_{l'}^{u'}\int_{J'} K(w,q) f(q)\d q\,\d w
 &\ge (u'-l')F K(w_0',\mu)\\
 &\ge\frac{(u'-l')F}{w_0'(q_0+10^{-6}-T)(1-w_0'-q_0)},
\end{aligned}
\]
where the first step follows by convexity with the uniform measure in $w$
and density $f/F$ in $q$, and the second from $q_0\le\mu<q_0+10^{-6}$.
Multiplying by $aW/(yM)$ gives $B_{J'}$ after rounding the weights down.

For the integer evaluation put $s:=1-u'-z$. For $q\le s$ use the constant
$c_+^2$ in the two integrals. For $c>0$ and $s\le q\le s+c$ put
$p:=s+c-q$. On a piece where $p$ decreases from $p_1$ to $p_2$ the
integrals of $f$ and $qf$ are respectively
\[
 (p_1^3-p_2^3)/3,\qquad (s+c)(p_1^3-p_2^3)/3-(p_1^4-p_2^4)/4.
\]
The remaining parts contribute zero. Summing the floors for
$3191\le r\le k\le3364$ gives $15225$ entries of $E_{kr}$ of total
$147536107571$, with minimum zero and maximum $14380908$.
The subtotal through $k=3331$ is $118436274825$.
\end{proof}

\begin{lemma}[Replacement at the bilinear cutoff]\label{lem:pr_shift_replace}
For $0\le i\le84$, mixed pairs through $T_i$ and any deletion $j$,
$g_j(\pi-E'_i)\in\mathcal E$.
\end{lemma}
\begin{proof}
Set $a:=a'_i$, $b:=1-2a$. Retain the prime and the lists with all lengths
at least $b$ and no subset sum in $[a,1-a]$. Use $H,P_3,K_{\rm tr}$ of
Definition~\ref{def:dist_original} with this cutoff, zero off the retained lists.
The product of $g_j$ with each count belongs to $\mathcal E$.
Indeed $0.400943\le a\le0.428427$ and $a\le a_i$ for $i\le69$.
Use Lemma~\ref{lem:pr_last_s} for the rough expansions and property S
since $0.143146\le b\le0.198114$.
For the low subsets and high triples repeat Lemma~\ref{lem:dist_marks}
with $z:=a/2$, setting aside the smallest mark of a high triple.
The intermediate splits and the first crossing use Lemma~\ref{lem:pr_short_bilinear}
since $a+b=1-a$. In the absence of a crossing the smooth length is
at least $1-3a/2-o(1)$. For $P_3$ use the three ordered low blocks of
Lemma~\ref{lem:dist_partitions} with multiplier $1/6$ and the same bilinear
estimate. If all three free pairs are high the remaining length is at most
$(3a-1)/2+o(1)$. Through $i=69$ Lemma~\ref{lem:dist_ordinary} suffices
in both smooth cases.

For $70\le i\le84$ take $s:=6379+i$ in Definition~\ref{def:pr_row_cut},
using its $M,\theta_0$ and keeping $a:=a'_i$. We have
\[
 1-3a/2-(2\theta_0-0.75+20\eta)>41871\eta,\qquad
 M-(3a-1)/2>1487\eta,
\]
where both minima occur at $i=84$ with $T_i=0.532729$ and $a=0.428427$.
Use the one-factor argument of Lemma~\ref{lem:pr_row_valid} and the three-factor
bound of Lemma~\ref{lem:pr_row_cubic}, respectively. The short cases and
strip estimates are unchanged from Lemma~\ref{lem:dist_replace}.

On the retained lists $H+2P_3-6K_{\rm tr}=\pi-E'_i$.
Indeed any triple has length at least $3b>a$, so complementary triples
exclude six or more factors. On a prime the count is one.
With a high singleton and at least two factors the low subsets are all
subsets of its complement and the three counts vanish.
With all singletons low, three factors give $(-2,1,0)$.
For four factors exactly three pairs are low by complementation.
They intersect pairwise and cannot share a single position of length $u$,
since $1+2u<3a$ would contradict $u\ge b$ and $7a<3$.
Thus they form a triangle and the counts are $(0,3,1)$.
For five factors all pairs are low, giving $(6,15,10)$.
Conversely any list in $S'_i$ is retained since two disjoint pairs leave
length above $b$ and every triple is high. This proves the identity.
\end{proof}

\begin{lemma}[Mass of a five-prime layer]\label{lem:pr_shift_mass}
For $0\le i\le84$ one has $0\le m(E'_i-E'_{i-1})\le M'_i$.
\end{lemma}
\begin{proof}
In the ordered lengths $u_1\le\cdots\le u_5$ summing to one, the measure
of Definition~\ref{def:ext_prime_lists} has density $1/\prod_j u_j$ in the first
four variables. Set $d_j:=u_{j+1}-u_j$ for $1\le j\le4$.
The absolute Jacobian from the gaps to the first four lengths is $1/5$,
by eliminating $u_1$ from $5u_1+4d_1+3d_2+2d_3+d_4=1$.
For $t:=\delta'_i$ the largest pair condition is
$2d_1+4d_2+6d_3+3d_4<5t$. The volume in the lengths is
$(5t)^4/(5\cdot24\cdot144)$ by scaling the four nonnegative gaps.

Concavity of $\sum_j\log u_j$ bounds the minimum product by checking the vertices.
Write $v:=0.2$. With only $d_j$ nonzero for $j\le3$ the last $5-j$ lengths
equal $v+t/2$, and the first $j$ equal their common value
$v-(5-j)t/(2j)$. These vertices are obtained by averaging the first $j$
coordinates of the vertex for $j=1$. With only $d_4$ nonzero the product
is $(v-t/3)^4(v+4t/3)$. It exceeds $(v-2t)(v+t/2)^4$ since the difference
has positive coefficients in degrees two through five and no other terms.
The origin gives $v^5$, also an upper bound for every product by the arithmetic mean.
Thus the product throughout is at least $(v-2t)(v+t/2)^4$.
Multiply the difference of the two nested volumes by $24$ and the reciprocal
of this lower bound to get $M'_i$.
\end{proof}

\begin{lemma}[Triple density]\label{lem:pr_triple_density}
In Definition~\ref{def:pr_triple_slices} let $u_1\le u_2\le u_3\le w(v)$ and
$u_1+u_2+u_3=0.6-v\delta'_i$, with $v_{n-1}\le v\le v_n$.
The integral of $24\prod_{a=1}^3(\d u_a/u_a)$ over this region is at most
$25(\delta'_i)^3(v_n^3-v_{n-1}^3)F_i(v_n)/6$.
\end{lemma}
\begin{proof}
Write $u_a=w(v)-s(v)x_a$ with $x_a\ge0$, $\sum x_a=1$.
Then $u_a\ge b(v)>0.1431$. Taking the total length as one coordinate
gives Jacobian $\delta'_i s(v)^2$ in $v,x_1,x_2$.
By symmetry the ordered region occupies one sixth of the simplex of area $1/2$.
At fixed $x$ the logarithm of $1/(u_1u_2u_3)$ is convex in $v$ with
derivative $5\delta'_i$ at zero, so it suffices to average this reciprocal at $v_n$.

Omit the argument $v_n$ and put $D:=u_1u_2u_3$.
Concavity of $\log D$ on the simplex gives $D\ge bw^2$ by checking the vertices.
The arithmetic mean gives $D\le c^3$. Thus
\[
 D^{-1}\le (1-(D-bw^2)/c^3)/(bw^2).
\]
On the simplex the averages of $x_1x_2$ and $x_1x_2x_3$ are $1/12$ and $1/60$
by integrating twice over $0\le x_1\le1$, $0\le x_2\le1-x_1$.
Expanding the product gives average $s^2(w/4-s/60)$ for $D-bw^2$,
so the mean reciprocal is at most $F_i(v_n)$. Integration of
$24\delta'_i s(v)^2/12$ from $v_{n-1}$ to $v_n$ proves the bound.
\end{proof}

\begin{lemma}[Three shortest factors]\label{lem:pr_triple_square}
For $0\le i\le84$ in Definition~\ref{def:pr_triple_prices},
\[
 [Y_k,Y_k]_{E'_i}\le\sum_r P_{ir}W_{kr}+o(1).
\]
\end{lemma}
\begin{proof}
On $S'_i$ take the three shortest lengths $u_1,u_2,u_3$ in base $m$.
Their total is at most $0.6$ by ordering and exceeds $1-a'_i$ by complementation.
Both remaining lengths are at least $u_3$, hence $u_3\le w(v)$ for
$v:=(0.6-u_1-u_2-u_3)/\delta'_i$. Thus some slice of Lemma~\ref{lem:pr_triple_density}
contains the triple. At each deletion count all increasing triples of prime divisors
whose base-$x$ lengths belong to that slice enlarged by $3/\log x$ in each coordinate,
for each slice. This includes the required triple since $t(m)=1+O(1/\log x)$
and $m\le 3x$. All marks have length at least $0.1431$ for large $x$.

For each such triple in slice $n$ take the square
\[
 24(\sum_r y_{kr} V(r) L_r)^2,\qquad
 L_r:=\frac{1}{H(z_{irn})}\sum_{t(u)\le z_{irn}}\lambda_{u,j}
\]
at deletion $j$, using $\mathcal D:=(0,0.1431)$ in Definition~\ref{def:prime_new_linear}.
Since $0.0017\le z_{irn}<0.064$, all primes of these divisors are shorter than
every factor on $S'_i$, so $L_r=1$ there. The squares therefore majorize $E'_iY_k^2$.
By Definition~\ref{def:pr_triple_prices} the two divisor lengths plus the marked total
are at most $\xi(Z_r+Z_s)+9/\log x$ on indices $r,s$.
Lemma~\ref{lem:prime_new_means} applies since $L_r$ is the projection at
$y=z=z_{irn}$ with $f=1$, scaled by $b_1\sqrt z/H(z)$.
Its matched cost is $b_1/H(z)=1/z+o(1)$ by Lemmas~\ref{lem:prime_new_value}
and~\ref{lem:ext_prime_mass}. The retained matches require $r=s$.
Applying Lemma~\ref{lem:pr_triple_density} and rounding up on each slice proves the claim.
\end{proof}

\begin{lemma}[First square]\label{lem:prime_first}
\[
 2[\sum_j U_j^\circ,Y_k]_\pi\ge-\sum_r a^{(1)}_{kr} W_{kr}
 -J^{-1}\sum_{6065\le k+l\le6379+I_k} B_{kl}^{(1)}u_{kl}^2\|U(l)\|_x^2+o(1).
\]
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:prime_alloc}, \ref{def:prime_first} and~\ref{def:prime_prefix}.
The original rows satisfy $t_*^0>0$, $h_0^0\ge\cdots\ge h_{69}^0>0$ by integer comparison.
Since $\iota_k$ is common to all layers at $k$, $f_0\le\cdots\le f_4$
and all factors are positive,
$t_*>0$ and $h_0\ge\cdots\ge h_{69}>0$.
The $p_j$ increase by direct comparison in Definition~\ref{def:ext_prime_pair}, hence $N_*>0$.
Definition~\ref{def:pr_additional_layers} keeps $H_0\ge\cdots\ge H_{I_k}>0$.
Let $R_i:=\sum_{j=i}^{I_k}U_j^\circ$.
By disjointness, Lemmas~\ref{lem:pr_shift_replace} and~\ref{lem:prime_mean}
replace $[U_j^\circ,Y_k]_\pi$ by $[U_j^\circ,Y_k]_{E'_j}$ up to $o(1)$.
Indeed $k+l\le6379+j$ and $(6379+j)d\le T_j$.
Sum by differences and apply $2uv\ge-u^2/H_i-H_iv^2$ to the pair $R_i,Y_k$
against the nonnegative $E'_i-E'_{i-1}$.

Sum the exterior squares by parts with $H_{I_k+1}=0$ and
apply Lemma~\ref{lem:pr_triple_square} at each level with coefficient
$H_i-H_{i+1}\ge0$. This gives precisely $a^{(1)}_{kr}$ for every $k$.

Put $\Delta_i:=E'_i-E'_{i-1}$ for this argument.
On each partition of five positions in Lemma~\ref{lem:prime_list}
the test $\Delta_i$ vanishes unless there are five blocks.
Hence $\ind_{S_0}\Phi_{\Delta_i}=\ind_{S_0}\Delta_i$, zero for $i>9$ since $a'_9=0.403699>a_0$.
Write $X_i$ for the part of $R_i$ with $l\ge3180$.
Pairs involving any other term have index sum at most $6368$, giving the diagonal mean.
The remaining pairs have sum at most $6378$ and meet the mixed supports
since the inner tests imply the outer tests. Thus Lemma~\ref{lem:prime_list}
and Lemma~\ref{lem:pr_shift_mass} give
\[
 [R_i,R_i]_{\Delta_i}\le M'_i\|R_i\|_x^2+
 [X_i,X_i]_{\ind_{S_0}\Delta_i}+o(1).
\]
Here we discarded the subtracted nonnegative mean on $X_i$.
For $k\ge3208$ all $X_i$ with $0\le i\le9$ coincide with $X_0$ since
$3208+3180=6379+9$. Thus the sum of the extra squares with weights
$1/H_i$ costs at most $[X_0,X_0]_E/H_9$ since $\ind_{S_0}\sum_{i=0}^9\Delta_i\le E$.
For smaller $k$ bound each separately by $[X_i,X_i]_E/H_9$.
Since $\|X_i\|_x\le\|X_0\|_x$ by disjointness, the proof of
Lemma~\ref{lem:prime_sign} bounds the total by
$64498\cdot10^{-9}(1+9\ind_{k<3208})\|X_0\|_x^2/H_9+o(1)$.
Disjointness gives $\|R_i\|_x^2=\sum_{j\ge i}\|U_j^\circ\|_x^2$.
Each piece thus contributes its original squared norm times $u_{kl}^2$
by Definitions~\ref{def:pr_overlap}--\ref{def:pr_shared_groups}. The interval
sum includes separate terms on all divided pieces.
Rounding each charge up as in Definition~\ref{def:prime_first} proves the claim.
\end{proof}

\begin{lemma}[Transferred list bounds]\label{lem:pr_transferred_lists}
Suppose $\epsilon_k=1$ and put $F:=F_{c_*j}$.
On the merged lists of $S_0$, in the order of block types in
the proof of Lemma~\ref{lem:pr_correction}, we have $|F|/\sqrt K\le v_t$
with $(v_1,\ldots,v_7):=(1,1,2,14,9,98,41)$.
\end{lemma}
\begin{proof}
For each of the six pairs $(c_*,j)$ of Definition~\ref{def:pr_transfer},
use the bins of Lemma~\ref{lem:pr_mergedbins} for each block size, retaining
all tuples with $201-n\le\sum_i q_i\le200$ for $n$ blocks.
At one block use the prime. Evaluate $10^9 F$ by the subset and singleton
counts of Lemma~\ref{lem:pr_cellbound}. Taking absolute values, maximizing
over the pairs and tuples of each type and rounding up in units of
$10^6$ gives
\[
 (180,84,389,367,952,1875,7078).
\]
For these tuples the split component alone gives
\[
 K\ge (\lambda\delta s_3/N_f)P^2,\qquad
 P:=G_1(y)-\sum_{\text{singleton }i}\zeta_{q_i}(y-u_i).
\]
Indeed every singleton is in a selected bin, while every larger block
and every pair exceeds $y$, so Definition~\ref{def:pr_limit} has no other
nonzero terms. By Definition~\ref{def:pr_logs}, taking the upper endpoint
for $N_f$ gives $\lambda\delta s_3/N_f>0.55$ in both rows.
Use the same logarithm bounds for $G_1(y)$ and both endpoints
$q_i/200,(q_i+1)/200$ for each $u_i$ in $P$. For each resulting interval
$[a,b]$ take $\max(0,a,-b)$ and minimize over the tuples and rows.
Lower bounds for $10^3|P|$ are
\[
 (290,160,290,36,160,26,240).
\]
Comparing the squared upper bounds with $0.55v_t^2$ times the squared lower bounds proves the assertion.
\end{proof}

\begin{definition}[Cross term after transfer]\label{def:pr_transfer_cross}
Use $F$ of Lemma~\ref{lem:pr_transferred_lists} and $\Lambda:=\lambda p_*$.
On retained lists put $L:=T_\ell$ of Definition~\ref{def:pr_values}.
Let $P_b,P'_b$ be the list and prime limits of the unmarked linear
factors $\phi_b$ of Definition~\ref{def:prime_new_slots}.
Put $M:=F^2/K$, $H:=F(\pi-L\sum_b c_b P_b P'_b/\Lambda)/K$
with the sum over unmarked terms. Extend by zero outside the retained lists.
\end{definition}

\begin{lemma}[Cost of the transfer]\label{lem:pr_transfer_cost}
If $\epsilon_k=1$, then for $X:=X^\dagger$ and $R:=T'$,
\[
 [X,X]_M-m(M)\|X\|_x^2+2[X,R]_H
 \le0.03\|X\|_x^2+0.008\|R\|_x^2+o(1).
\]
\end{lemma}
\begin{proof}
Both index sums are at most $6378$, with $6378d<T_0$, and inner roots
meet the outer conditions by Lemma~\ref{lem:prime_support}.
Lemma~\ref{lem:prime_list} applies since the quotients have finitely many
affine cuts and $K$ is bounded below by Lemma~\ref{lem:pr_positive}.
As $(X,R)_x=0$, only the merged terms remain.
The absolute partition weights of the seven types sum within each type to
$(w_t)_{t=1}^7:=(24,30,20,20,15,10,1)$ by the proof of Lemma~\ref{lem:pr_correction}.
The sign is positive for odd block counts $n_t$ and negative otherwise.
On $S_0$ the actual square costs at most $64498/(24\cdot10^9)$
times its norm squared up to $o(1)$ and the mass at most $417/(24\cdot10^9)$,
by the proof of Lemma~\ref{lem:prime_sign} since $E=24\ind_{S_0}$.
For $M$ retain the actual square for odd counts and the subtracted mean
with reversed sign for even counts. By Lemma~\ref{lem:pr_transferred_lists}
the resulting coefficient of $\|X\|_x^2$ is at most
\[
 \frac{\sum_t w_t v_t^2(64498\ind_{n_t\ {\rm odd}}+
                  417\ind_{n_t\ {\rm even}})}{24\cdot10^9}
 =0.02005253625.
\]

On the merged lists $L=\ell-\sum_{\text{singleton }i}(\ell-u_i)$
since two singletons already exceed $\ell$. With at most three
singletons Lemma~\ref{lem:pr_mergedbins} gives $|L|\le0.4$.
With five, $L=1-4\ell+o(1)$ gives the same bound.
By Cauchy--Schwarz $|\sum_b c_bP_bP'_b|\le\sqrt{K\Lambda}$
since the unmarked components give all of $\Lambda$ at the prime.
At one block $H=F(1-\ell)/\Lambda$.
Thus $|H|\le4.5v_t b_t$ for $b_t:=1$ at one block and $b_t:=0.4$
otherwise, since $\Lambda>0.051$ by the proof of Lemma~\ref{lem:pr_better_terminal}.
The subtracted mean of the cross term vanishes by disjointness.
By Cauchy--Schwarz in the actual $S_0$ measure and $2|uv|\le u^2+v^2$,
the cross term costs at most the following coefficient on each squared
norm up to $o(1)$
\[
 \frac{64498\cdot4.5}{24\cdot10^9}\sum_t w_t v_t b_t=0.0075752901.
\]
Adding the bounds proves the claim.
\end{proof}

\begin{definition}[Nested projections]\label{def:pr_nest_projection}
For $k\ge3395$ put $m:=200h$ in Definition~\ref{def:prime_new_lengths}.
For integers $m\le v\le15$ form $\phi_{b,r}^{(v)}$ by replacing $\mathcal D$ by
$\mathcal D\cup(0,v/200)$ in $\phi_{b,r}$, keeping all parts, groups, discards and lengths.
Write $Y^{(v)}_b:=\sum_r y_{kr}\phi^{(v)}_{b,r}V(r)$.
Use $\langle X,Y\rangle:=\sum_i\langle\sum_b c_bX_bY_b\rangle_x$
and $\|X\|^2:=\langle X,X\rangle$ in this argument.
\end{definition}

\begin{definition}[Projection costs]\label{def:pr_nest_savings}
For each original group let $S'_{gv}$ be $S'_g$ of Definition~\ref{def:pr_outer_price}
with the enlarged set of lengths in Definition~\ref{def:pr_nest_projection}.
Put
\[
 R_{krv}:=[\sum_g[w_g]_{12}(S'_{gv}-S'_g)]_8,\qquad
 \chi_{krv}:=\chi_{kr}-R_{krv}.
\]
\end{definition}

\begin{lemma}[Orthogonal increments]\label{lem:pr_nest_increments}
For integers $m\le v\le w\le15$ we have
$\langle Y^{(v)},Y^{(w)}\rangle=\|Y^{(w)}\|^2+o(1)$
and $\|Y^{(v)}\|^2\le\sum_r\chi_{krv}W_{kr}+o(1)$.
If $Z\ne0$ and every prime of $m_i$ has length at least $v/200$,
then $\phi^{(v)}_{b,r}=\phi_b$ on active assignments.
\end{lemma}
\begin{proof}
For the last assertion the extra intervals contain no prime of $m_i$.
Apply Lemma~\ref{lem:prime_new_value} as in Lemma~\ref{lem:prime_new_outer}.
The means of the mixed products still use only matches by
Lemmas~\ref{lem:prime_new_means} and~\ref{lem:pr_outer_mean}. In the latter
proof the common divisor still lies below both cutoffs.

For a matched assignment and index write $\mathcal D_v,\mathcal D_w$
for the nested sets and $H_v,H_w$ for their sums in
Definition~\ref{def:prime_new_linear}. In the $\lambda$ expansion
of Definition~\ref{def:prime_new_proj}, fix the part $e$ outside $\mathcal D_w$
and write the rest as $a b'$ with primes in $\mathcal D_w\setminus\mathcal D_v$
and $\mathcal D_v$, respectively. At $t(e)\le y$ the coefficient
for $w$ depends only on $e$. Sum the coefficient for $v$ with weight
$1/\varphi(a b')$ over $t(e a b')\le z_r$. Up to the common normalization
this gives
\[
 \sum_{t(ea)\le y} \frac{f(ea)}{\varphi(a)}
 \frac{H_v(y-t(ea))}{H_v(z_r-t(ea))}H_v(z_r-t(ea))
 = f(e)H_w(y-t(e)).
\]
Indeed $a$ has no prime in a selected bin since $w/200\le0.075$,
and decomposing the $\mathcal D_w$ factors gives the sum on the right.
It is also the corresponding sum of the coefficient for $w$.
Both coefficients vanish for $t(e)>y$. Multiplying by the coefficient
for $w$ and summing with weight $1/\varphi(e)$ proves the identity.

The argument for the exterior cost uses the same unprojected mass
and the saving $\sum_g[w_g]_{12}S'_{gv}$. The sets are still unions
of mesh intervals. Keeping the original groups when summing the savings
and rounding their total change down proves the bound.
As a check, for $v=11,12,13,14,15$ respectively, summing $10^8R_{krv}$
over $3395\le k\le3477$, $m<v$ and $3191\le r\le k$ gives
\[
 (3220917255,6563158457,9943580740,13342704451,16448462935).
\]
To compute these sums, keep every interval except that the initial
interval extends through $v/200$ and absorbs any intervals it reaches.
Use the same interpolations and divisions as in Lemma~\ref{lem:prime_new_outer}.
\end{proof}

\begin{definition}[Restricted charges]\label{def:pr_nest_small}
Let $I_v$ indicate that $m_i$ has a prime factor of length below $v/200$.
For the last cells put
\[
 E_{cjv}:=10^{-8}\lceil10^{-24}\sum_{i:\, q_1<v}
 \lceil10^{14}R_i\rceil f_i^2\rceil ,
\]
using the final $f_i$ of Definition~\ref{def:pr_last_prices} and omitting the prime.
\end{definition}

\begin{lemma}[Charges on shorter primes]\label{lem:pr_nest_charges}
For $m<v\le15$ and $k\ge3395$ one has
\[
 \sum_i\langle I_v Z^2/B\rangle_x
 \le\sum_{c=186}^{190} E_{cjv}\|X_c^\dagger\|_x^2+o(1).
\]
\end{lemma}
\begin{proof}
Here $v/200\le0.075$. The prime contributes zero. For $l\ge3180$,
$k+l\ge6575$ so no transfers occur. Every remaining original mixed
piece has $c\le185$ since at $6567$ both pieces use
$X_{186}^\dagger$. Its minimum length is at least $1-185/200=0.075$.
On the row pieces the minimum length is at least $0.075048$,
also at interior cuts. Thus only the disjoint last groups contribute. Apply Lemma~\ref{lem:pr_last_pair}
to their products with this further bin restriction. The argument of
Lemma~\ref{lem:pr_last_costs} bounds their diagonal terms after summing only
over $q_1<v$. For $v\le200-c$ the sum is empty. The other sums give
the following integers $10^8(E_{c3v},E_{c4v},E_{c5v})$.
\[
\begin{array}{cc|rrr}
 c&v&&&\\ \hline
186&15&271211&129527&120572\\
187&14&1004619&326933&194672\\
187&15&1754743&646694&438783\\
188&13&1615151&484779&238349\\
188&14&2750487&883850&476138\\
188&15&3709276&1277613&752145\\
189&12&2105458&736668&512307\\
189&13&3715638&1337111&878873\\
189&14&5217969&1899595&1218575\\
189&15&6609594&2424087&1568030\\
190&11&4379766&1801682&2033296\\
190&12&6883351&2725899&2778819\\
190&13&8835769&3409679&3233160\\
190&14&10679391&4063188&3643702\\
190&15&12409569&4693529&4068993
\end{array}
\]
\end{proof}

\begin{definition}[Weights for the increments]\label{def:pr_nest_rate}
For $k\ge3395$ set $t_m:=0$, $t_{16}:=1$ and $d_v:=1/t_v-1/t_{v+1}$ for $m<v\le15$.
Take $100t_v$ at the least endpoint at least $k$. Through $3430$ use
\[
\begin{array}{r|rrrrr|r|rrrrr}
 k&11&12&13&14&15&k&11&12&13&14&15\\\hline
3398&&&&21&35&3417&&16&27&41&50\\
3402&&&&44&56&3421&12&24&35&49&58\\
3409&&&14&26&35&3426&23&33&45&58&68\\
3413&&11&22&35&44&3430&32&42&54&68&77
\end{array}
\]
\end{definition}

\begin{definition}[Final increment weights]\label{def:pr_nest_rate_tail}
For $3431\le k\le3477$ complete Definition~\ref{def:pr_nest_rate} with
\[
\begin{array}{r|rrrrr|r|rrrrr}
 k&11&12&13&14&15&k&11&12&13&14&15\\\hline
3434&40&50&62&75&85&3462&54&54&61&62&74\\
3438&50&60&71&84&93&3468&57&58&65&66&77\\
3444&41&42&44&50&61&3473&60&61&68&70&81\\
3450&46&46&51&54&65&3477&62&64&71&73&83\\
3456&50&50&56&58&69&&&&&&
\end{array}
\]
\end{definition}

\begin{definition}[Prices after projection]\label{def:pr_nest_cost}
For $k\ge3395$ set
\[
 \widehat\chi_{kr}:=10^{-8}\lceil10^8\sum_{v=m}^{15}(t_{v+1}-t_v)\chi_{krv}\rceil,
 \quad
 \widehat D_{kcj}:=\check D_{cj}^\dagger+
 10^{-8}\lceil10^8\sum_{v=m+1}^{15}d_v E_{cjv}\rceil.
\]
Else put $\widehat\chi_{kr}:=\chi_{kr}-10^{-8}E_{kr}$ with
Definition~\ref{def:pr_remove_price} and $\widehat D_{kcj}:=\check D_{cj}^\dagger$.
\end{definition}

\begin{lemma}[Weighted comparison]\label{lem:pr_nest_compare}
Let $C$ be a vector supported on unmarked components with
$\langle C,Y^{(v)}\rangle=o(1)$ for $m\le v\le15$ and put $P_b:=\phi_b Z/(\sqrt\beta B)$ on $Z\ne0$, zero elsewhere.
For $k\ge3395$ we have
\[
 0\le\beta\sum_r\widehat\chi_{kr}W_{kr}+
 2\sum_i\langle Y_k Z\rangle_x+\|P-C\|^2+
 \sum_{v=m+1}^{15}d_v\|I_vP\|^2+o(1).
\]
\end{lemma}
\begin{proof}
Put $A:=\sqrt\beta Y^{(15)}$ and
$D_v:=\sqrt\beta(Y^{(v-1)}-Y^{(v)})$ for $m<v\le15$.
Lemma~\ref{lem:pr_nest_increments} gives pairwise orthogonality of
$A,D_v$ up to $o(1)$. Also $\langle D_u,I_vP\rangle=\langle D_u,P\rangle$
for $u\le v$, since off $I_v$ both factors defining $D_u$ agree on $Z\ne0$.
Consider
\[
 \|A+P-C+\sum_u t_uD_u\|^2+
 \sum_v d_v\|I_vP+\sum_{u\le v}t_uD_u\|^2\ge0 .
\]
For $D_u$ the total multiplier of $2\langle D_u,P\rangle$ is
$t_u(1+\sum_{v\ge u}d_v)=1$ by telescoping. The multiplier of
$\|D_u\|^2$ is therefore $t_u$. The mixed terms with $P$ sum to
$2\sqrt\beta\langle Y^{(m)},P\rangle=2\sum_i\langle Y_kZ\rangle_x$
by Lemma~\ref{lem:prime_new_outer}. Finally
\[
 \|A\|^2+\sum_u t_u\|D_u\|^2
 =\beta\sum_{v=m}^{15}(t_{v+1}-t_v)\|Y^{(v)}\|^2+o(1)
 \le\beta\sum_r\widehat\chi_{kr}W_{kr}+o(1),
\]
where the equality follows by orthogonality and summation by parts,
and the inequality uses Lemma~\ref{lem:pr_nest_increments} with nonnegative
weights. This gives the comparison.
\end{proof}

\begin{definition}[Support of an extra slot]\label{def:pr_slot_support}
For $k\ge3287$ put $s_*:=\min(k+3179,6566)$ and let $b_*$ be the
value of $b$ at $s_*$ in Definition~\ref{def:pr_row_cut}.
Put $h_+:=\lfloor200 b_*\rfloor/200$ and $a_+:=(1-h_+)/2$.
Take any singleton $46\le a\le88$ or ordered pair of bins $(a,a')$
with $34\le a\le47$, $a\le a'\le49$.
Use the parts of Definition~\ref{def:prime_new_parts} with $I$ the full slot set.
\end{definition}

\begin{definition}[Usable assignments]\label{def:pr_slot_usable}
In row one take no assignments. Otherwise take all assignments on lists
with every prime length at least $h_+$ and every subset sum outside
$[a_+,1-a_+]$. On other lists take only those of Definition~\ref{def:pr_slot_last}
if $k\ge3388$, and none if $k<3388$.
Let $J_b$ indicate a taken assignment. Use $\widetilde D,\widetilde\Delta$
for $D^+,\Delta^\flat$ restricted to these assignments.
\end{definition}

\begin{definition}[Share for the extra squares]\label{def:pr_slot_share}
Put $X^+:=Z_k^\star+\sum_s G_{sj}^+X_{ks}^\circ+
\sum_{c=186}^{190}F_{cj}^\dagger X_c^\dagger$.
On the union of these supports set
$\alpha^+:=\widetilde\Delta/(K+\widetilde\Delta)$,
using the original bins irrespective of the division at $r_s$.
Set $\alpha^+:=0$ elsewhere, $T^+:=\alpha^+X^+$ and $Z_0:=Z-T^+$.
Use zero for quotients by $\widetilde\Delta$ when it vanishes.
\end{definition}

\begin{definition}[Forbidden lengths for extra slots]\label{def:pr_slot_forbid}
Discard a part if $L_I\ge a_+$ and $U_I\le1-a_+$.
Otherwise take $\mathcal D:=(0,h_+)$.
If $L_I+h_+\ge a_+$, extend it to $(0,\max(h_+,1-a_+-U_I))$.
If $L_I+h_+<a_+$, put $a':=a_+$ below $k=3388$ and $a':=0.475$ thereafter.
In this case adjoin the separate interval
$[a'-L_I,1-a'-U_I)$ to $\mathcal D$.
\end{definition}

\begin{definition}[Auxiliary lengths for extra slots]\label{def:pr_slot_cut}
Use Definition~\ref{def:pr_slot_forbid} with $D_r$ of Definition~\ref{def:pr_outer_length}
on singletons and $D_r:=0$ on pairs. Put $m_r:=n_r+D_r$, $z_r:=\xi(m_r+\alpha_r)$
and $\phi_{b,r}^+:=\psi(z_r)$ with $y:=y_P$, $f:=1$, $N_f:=y_P$,
taking zero on discarded parts. Here $b$ indexes a slot list and an assignment.
\end{definition}

\begin{definition}[Projected cost of an extra slot]\label{def:pr_slot_cost}
Use Definition~\ref{def:prime_new_grid} with $h$ the length of the initial
interval in $\mathcal D$. Use $[v]_b$ of Definition~\ref{def:pr_slot_saving} and put
\[
 S^+_{r}:=[(1-\alpha_r)[S_{\mathcal D}(y_P,\xi m_r)]_{12}
 +\alpha_r[S_{\mathcal D}(y_P,\xi(m_r+1))]_{12}]_{12}.
\]
On each part take $w:=10^{-12}\lceil10^{12}\prod_{a\in P}\frac{a(2d_a-1)}{2d_a(d_a-1)}\rceil$.
Sum over surviving parts and take $\delta_{kr}^+:=0$ below $k=3287$.
\[
 C_{krP}:=\lceil10^8\sum w(1-S^+_r)\rceil,
 \qquad \delta_{kr}^+:=10^{-8}(\lceil\sum_P\sigma_P C_{krP}\rceil-E^+_{kr}) .
\]
\end{definition}

\begin{lemma}[Projection for the extra slots]\label{lem:pr_slot_ext}
In row two set $\phi_{b,r}^+:=0$ on the singleton lists of Definition~\ref{def:pr_remove_lists}.
For $k\ge3287$ put $Y_b^+:=\sum_{r=3191}^k y_{kr}\phi_{b,r}^+ V(r)$
and $\phi_b^+:=L_i(y_P)/\sqrt{y_P}$ for each assignment.
On the support of $T^+$ of Definition~\ref{def:pr_slot_share}, for $J_b=1$ we have
$Y_b^+=\phi_b^+Y_k$. Moreover,
\[
 \sum_i\langle\sum_b c_P(Y_b^+)^2\rangle_x
 \le\sum_r\delta_{kr}^+ W_{kr}+o(1).
\]
\end{lemma}
\begin{proof}
For the all-assignment case of Definition~\ref{def:pr_slot_usable}, no
discarded part occurs. If $L_I+h_+\ge a_+$, adjoining a further
prime of length in $[h_+,1-a_+-U_I)$ gives a forbidden sum.
For $L_I+h_+<a_+$, a prime in the separate interval would give
a sum in $[a',1-a']\subseteq[a_+,1-a_+]$. Thus $\mathcal D$
contains no unassigned prime length.

In the restricted case $k\ge3388$ gives $s_*=6566$, $200h_+=15$ and
$200a_+=92.5$. Now $200U_I\le v\le92$ excludes a discard, while
$q_1\ge15$ excludes unassigned primes below $h_+$.
If $L_I+h_+\ge a_+$ then $v>77$ and each unassigned prime
of length $t$ has $200(U_I+t)\ge u+q_1\ge108>200(1-a_+)$.
Otherwise the separate interval would force a subset sum in
$[0.475,0.525]$. A restricted list on the support of $T^+$ comes
from a last cell by Lemma~\ref{lem:pr_slot_three} and its proof.
Definition~\ref{def:pr_last_levels} forbids that sum since $c\le190$.

The row minima in Lemma~\ref{lem:prime_new_outer} give
$z_r\ge\xi n_r\ge y_P$.
Since $y_P$ lies below every assigned length, the identity follows
from Lemma~\ref{lem:prime_new_value}.

With $D_r=0$ on both sides, the marked length plus the two auxiliary
lengths is at most $z_r^++z_s^+$ for the exterior indices $r,s$.
Apply Lemma~\ref{lem:prime_new_means}. Its calculation uses only the
fixed multiplicity and positive lower bound for the one or two marks,
here $0.17$, with both divisors excluding them.
On singletons with a positive extension apply the proof of
Lemma~\ref{lem:pr_outer_mean}. The lengths are exactly
$z_r^++\xi(D_r-o)$ for singletons, as required there.
The common part has length at most $0.069<h_+$ and the cutoffs
are fixed on each part. Thus only equal retained intervals contribute.

On a match Lemma~\ref{lem:prime_new_save} and interpolation
at $z_r/\xi=m_r+\alpha_r$ bound the multiplier by $1-S^+_r+o(1)$.
The limiting mass of the part, including $\prod_{a\in P}a$,
is at most $\prod_{a\in P}a\log(d_a/(d_a-1))$ by partial summation
and dropping distinctness. It is at most $w$ since for $u=d_a-1$,
$u\log(1+1/u)=1-\int_0^1 t/(u+t)\,\d t\le1-1/(2u+2)$.
Summing over assignments and rounding up gives the price before omissions.

In row two $k\le3364$ so only the all-assignment case can give $J_b=1$.
Each omitted block has length in $[A,1-A]\subset[a_+,1-a_+]$
since $h_+\ge0.085$, hence does not occur there.
Apply the argument of Lemma~\ref{lem:pr_remove_square} at each of these singleton
assignments. The list limits and lower bounds apply by
Lemma~\ref{lem:pr_remove_factor}, and the same two-parent bilinear estimate
gives only equal retained intervals on omitted products.
The coefficient is $\sigma_P a$. Thus these separate squares save
at least $10^{-8}E^+_{kr}$ on the multiplier of $W_{kr}$.

For an arithmetic check take $3287\le k\le3477$, $3191\le r\le k$
and all $176$ slot lists in Definition~\ref{def:pr_slot_support}.
Put $G_i:=\sum_{j=1}^{\max(i,0)}g_j$. For $i>b$, begin the two sums in
Definition~\ref{def:prime_new_cells} with $R_{i-1}-R_{i-b}$ and $G_{i-b-1}$.
For a separate interval $[l\xi,u\xi)$ add
$R_{i-l-1}-R_{\max(0,i-u)}$ to the first if $i>l+1$,
and $G_{i-u-1}-G_{i-l}$ to the second. These corrections count the
adjacent cells contained in the interval and delete the pairs meeting it.
Summing the resulting $6454272$ integers $C_{krP}$ gives
$477794159621561$, with maximum $98401428$.
For the weights of Definition~\ref{def:pr_slot_rates} one obtains
$\sum_{k,r}E^+_{kr}=9893361902$ and
$\sum_{3191\le r\le k\le3477}10^8\delta_{kr}^+=805576634912$.
\end{proof}

\begin{lemma}[Shares on the three supports]\label{lem:pr_slot_three}
On the layer and row supports in $X^+$ of Definition~\ref{def:pr_slot_share} we have
$\widetilde\Delta=\Delta^\flat$. On the support of
$F_{cj}^\dagger X_c^\dagger$ we have $\widetilde\Delta\ge\Delta^\dagger$.
On $T^+\ne0$ one has $\widetilde D\ge\widetilde\Delta+o(1)$ uniformly.
\end{lemma}
\begin{proof}
Row one has zero rates and no last group. In the other rows $k\ge3332$,
so $6511\le s_*\le6566$. The endpoint values of $b$ are
$0.111498$ and $0.075226$ respectively. The cutoff $a$ increases
in Definition~\ref{def:pr_row_cut}, including at $6466$, so all row supports
with $s\le s_*$ have $a\le a_+$ and $b\ge h_+$.
For the layers also $a\le171/400<0.445\le a_+$, with $b=1-2a$.
These lists therefore use all assignments.
Each last group has $k+l\ge6567$, $l\le3179$, hence $k\ge3388$.
Both alternatives in Definition~\ref{def:pr_slot_usable} then include
all assignments of Definition~\ref{def:pr_slot_last}. Each retained summand
of $\Delta^\flat$ dominates its constant part.

In either case with $T^+\ne0$, every prime has length at least $0.075$.
The summand argument of Lemma~\ref{lem:pr_slot_bound} thus applies
on these lists. The selection keeps or removes all assignments of a
given slot list together, so the same lower bound holds for the two
restricted sums.
\end{proof}

\begin{lemma}[Comparison on the extra slots]\label{lem:pr_slot_pay}
For every prefix,
\[
 -2\sum_i\langle Y_k T^+\rangle_x
 \le\beta\sum_r\delta_{kr}^+ W_{kr}
 +\beta^{-1}\sum_i\langle (T^+)^2/\widetilde\Delta\rangle_x+o(1).
\]
\end{lemma}
\begin{proof}
In row one $T^+$ vanishes. Otherwise on $T^+\ne0$
we have $\widetilde\Delta>0$. Its positive values are at least $10^{-12}$ since every nonzero
increment has $d_P\ge1$.
Hence $\widetilde D>0$ there for large $x$ by Lemma~\ref{lem:pr_slot_three}.
For every assignment, including those with $J_b=0$, use the square
\[
 c_P(\sqrt\beta Y_b^++J_b\phi_b^+ T^+/(\sqrt\beta \widetilde D))^2
\]
with the fraction zero off $T^+\ne0$.
By Lemma~\ref{lem:pr_slot_ext} the mixed terms sum to $2Y_k T^+$
since $\sum_b c_P J_b(\phi_b^+)^2=\widetilde D$, and that lemma bounds the first
squares after averaging. The remaining squares sum to
$(T^+)^2/(\beta \widetilde D)$ on this support. Use
$1/\widetilde D\le1/\widetilde\Delta+o(1)$ there. The error contributes $o(1)$
by the bounded rough second moments of Lemma~\ref{lem:prime_list},
since the tests are bounded and supported on lists with minimum
prime length at least $0.07$.
\end{proof}

\begin{lemma}[An inner parent at a large prefix]\label{lem:dhl33_late_pair}
Let $3460\le k\le3477$. Pair a shifted exterior parent of assigned
index at most $k$ with an inner parent of index $3127$ through $3189$
outside the enlarged inner set of Definition~\ref{def:extra_balance}.
For $A_{k,3191}-\eta\le\gamma\le0.5$ the bilinear estimate of
Lemma~\ref{lem:pr_outer_groups} holds with $T:=T_{k,3191}$.
\end{lemma}
\begin{proof}
Use the capacities of Definition~\ref{def:pr_ext_place} at indices $k,3191$.
Here $0.54822<T<0.54997$, $\delta=0$ and
$d_2=\gamma-10\eta-0.300020>0.19298$ by Definition~\ref{def:pr_outer_single}.
Take $h:=0.03$. Write $u\ge v$ for the two shifted lengths and $S'$
for the sum of the inner lengths at least $h$. The inner test gives
$S'\le0.25292-1.5h=0.20792$. The combined sum is at most
$0.2155+0.20792<d_1+d_2$.

Place $u$ in part two. If $S'+v\le d_1$, place all remaining lengths
at least $h$ in part one. Otherwise the inner list has at least two such
lengths since $0.14825+0.103375<d_1$. Denote the smallest by $q$.
If $S'>0.1975$, the inner test at $\min(q,0.049)$ gives
$q<(0.25292-0.1975)/1.5<0.037$, so $u+q<0.143375+0.037$.
If $S'\le0.1975$, we have $v>0.10252$ and hence
$u\le0.211-v<0.10848$ by Definition~\ref{def:extra_pair}.
Also $q\le0.08175$ by Definition~\ref{def:extra_balance}.
In either case $u+q<d_2$, and the rest fit in part one since
$S'+v-q\le0.20792+0.103375-0.03<d_1$.
Omit duplicate primes and those absent from the modulus.

Below $h$ the estimates for an exceptional parent in
Lemma~\ref{lem:pr_outer_initial} use only the two tail tests and the
upper lengths $kd,3191d$. A shifted parent satisfies those bounds
with threshold $0.2155$ at and above $0.007$ by
Lemma~\ref{lem:prime_support}. The insertion and exponent checks in
Lemma~\ref{lem:pr_outer_groups} therefore apply with these indices.
\end{proof}

\begin{definition}[Semiprime cutoffs]\label{def:pr_semi_cut}
Use $A_{kr}$ of Definition~\ref{def:pr_outer_single}. Put
$h_{kr}:=(1/2-A_{kr})_+$ and $m^0_{kr}:=[4h_{kr}]_8$.
For $j\ge2$ put $m_{kr}:=m^0_{kr}$ and
$n_{kr}:=[4h_{kr}+16h_{kr}^3/3]_8$.
Let $I_{kr}$ indicate a product of two distinct primes with both lengths
in base $m_i$ at least $A_{kr}$. Let $J_{kr}$ indicate a product of
three distinct primes of lengths $q,p,1-q-p$ in the same base, where
$A_{kr}\le q\le1-A_{kr}$ and $0.07\le p\le(1-q)/2$.
In row one set $m_{kr},n_{kr},I_{kr},J_{kr}$ to zero.
\end{definition}

\begin{definition}[Deductions from the two squares]\label{def:pr_semi_prices}
In row order set
\[
\begin{aligned}
 10^{10}(c_j)_{j=1}^5&:=(0,513504903,1109693652,2196755429,2806978729),\\
 10^6(d^{\rm ext}_j)_{j=1}^5&:=(5887,31340,426808,315552,270222).
\end{aligned}
\]
Use the rounding of Definition~\ref{def:pr_slot_saving} and the parameters of
Definition~\ref{def:prime_second}. Put
\[
 \chi^\flat_{kr}:=\widehat\chi_{kr}-[c_jn_{kr}]_8,\qquad
 \ell_l^\flat:=\ell_l-e_l,\qquad
 \rho_{kr}:=[d^{\rm ext}_jm^0_{kr}]_8.
\]
\end{definition}

\begin{lemma}[Restriction of the exterior terms and the center]\label{lem:pr_semi_restrict}
In the second square use fixed real linear combinations of $U_g,U_b$
and of $V_{o,g},V_{o,b}$ from Definition~\ref{def:cross_arrays},
with at least one exceptional coefficient zero.
Delete the term at $r$ of each unmarked exterior component
on $I_{kr}=1$, including at every nested level. In the center delete
$L_i(\ell_l)R_l$ on $I_{k,3191}+J_{k,3191}=1$, where $R_l$ is the
interval part of $A'+T'$.
The exterior price $\widehat\chi_{kr}$ may then be replaced by $\chi^\flat_{kr}$
and the center square price $\ell_l$ by $\ell_l^\flat$.
\end{lemma}
\begin{proof}
Take $j\ge2$. The deleted lists miss the support of $Z$ by
Lemma~\ref{lem:prime_new_outer} since $A_{kr}>a_*$
by the proof of Lemma~\ref{lem:pr_outer_mean}.
On the semiprimes the unmarked projected factor at every level equals its
prime value. All their prime lengths exceed $0.35$ in base $x$ for large $x$,
so no prime of the list occurs in the projection divisors. Also
$L_i(\ell_l)=\ell_l+o(1)$ there by the harmonic sum.

Assign index $3191$ to the center terms. Their intervals satisfy $l\ge3127$
since $k+l>6603$ on $A'$ and $l\ge3180$ on $T'$.
For a deletion at index $r$ against any index $s\le k$,
group the two primes separately or the prime of length $q$ against its
complement on triples. The shorter group has length at least
$A_{kr}-o(1)\ge A_{rs}-o(1)$,
writing the larger index first in $A_{rs}$. Empty cuts require no estimate.
Use Lemma~\ref{lem:pr_outer_groups} on these groups for unshifted
parents. A shifted parent has $A_{ks}>0.5$ and cannot be deleted.
Against such a parent for $k<3460$ use Lemma~\ref{lem:pair_groups}
at its original interval with unshifted index $r$.
For $k\ge3460$ each occupied exterior index $r\ge3213$ has
$A_{kr}\ge4(3460+3213)d-1.699880>0.5$. Only a center deletion remains.
Every shifted exterior root belongs to $V_{o,b}$ by Lemma~\ref{lem:outer_two},
so its occurrence forces the coefficient of $U_b$ to vanish. Apply
Lemma~\ref{lem:dhl33_late_pair} to the center and that root.
This also covers all products needed after expanding the two deletions.
Property S follows from Lemmas~\ref{lem:pr_sw_one} and~\ref{lem:pr_last_s}.
Localize as in Lemma~\ref{lem:pr_remove_square}. On triples the largest
position $q$ is unique since $1-q-p\le0.4645<q$. For an unmarked
exterior factor at any level use Lemma~\ref{lem:prime_new_value}
if all positions miss the initial interval. Otherwise only $p$ can
belong to that interval. Indeed its endpoint is at most $0.105$ and
then $1-q-p\ge0.4655-0.105>0.348922$. Group divisors by their list
positions as in Lemma~\ref{lem:pr_remove_factor}. For the split component
the second divisor has the additional bounded weight $f$.
Its normalized measure has a weak limit by partial summation in each
selected bin as in Lemma~\ref{lem:pr_harmonic}, since at most one selected
prime occurs and the initial interval is below the bins. The normalized
denominator stays bounded away from zero since $\xi Z_r-y\ge0.0001$ by
the row minima in Lemma~\ref{lem:prime_new_outer}. This gives uniform
piecewise limits as in Lemma~\ref{lem:pr_remove_factor}. Thus the same rough
second moment and approximation give only equal retained intervals up to
$o(1)$, including intersections. In particular the center remains
orthogonal to every modified exterior vector.

On a semiprime match with $A_{kr}<1/2$ the multiplier satisfies
\[
 \int_{A_{kr}}^{1/2}\frac{\d u}{u(1-u)}
 \ge 4h_{kr}+16h_{kr}^3/3\ge n_{kr},
\]
where the first step follows by integrating $1/(1/4-s^2)\ge4+16s^2$
with $s:=1/2-u$, and the second by rounding down.
For $A_{kr}\ge1/2$ there is no deduction.

On a triple put $t:=1-q$ and $x_0:=0.07$. By the divisor expansion
of $L_i(\ell_l)$ its limit is $\min(p,t-\ell_l)$ since $p<\ell_l<t$
and $q>\ell_l$. Take $(L,c,s):=(0.3549,0.05853,0.6254)$ on $A'$ and
$(L,c,s):=(0.34925,0.06143,0.6224)$ on $T'$. Thus $L\ge\ell_l$ and
$x_0<t-L<t/2$. Put
\[
\begin{aligned}
 D(t)&:=\int_{x_0}^{t/2}\frac{\min(p,t-L)^2}{p(t-p)}\d p\\
 &=t\log((t-x_0)/L)-(t-L-x_0)+(t-L)^2\log(L/(t-L))/t,
\end{aligned}
\]
where the equality follows by splitting at $t-L$ and integrating.
For $H(t):=D(t)-2(1-t)(c+s(t-1/2))$ we have
$H(1/2)>0.000005$, $|H'(1/2)|<0.000009$ and
\[
 H''(t)=\frac{t-2x_0}{(t-x_0)^2}-\frac{t+2L}{t^2}
 +\frac{2L^2}{t^3}\log\frac L{t-L}+4s>0.53,
\]
where the equality follows by differentiation and the inequality by
using the right endpoints in the first and third terms and the left
endpoints in the second on $[0.4655,0.5]$ and $[0.5,0.5345]$.
Each of the three magnitudes decreases. For these comparisons use
$2\sum_{i=0}^6 z^{2i+1}/(2i+1)$ for $\log u$ with $z:=(u-1)/(u+1)$
and remainder between zero and $2z^{15}/(15(1-z^2))$.
The tangent at $1/2$ now gives $H(t)>0$ throughout. For $A:=A_{k,3191}<1/2$
the triple multiplier is at least
\[
 \int_A^{1-A}\frac{D(t)}{1-t}\d t\ge4c(1/2-A)\ge c m_{k,3191},
\]
where the integral uses the symmetric list measure ordered as above,
the first inequality follows by symmetry of the interval and the bound
on $H$, and the second by rounding down.

Consequently the center square loses at least
$\sum_l e_l\|R_l\|_x^2+o(1)$ before its common normalization.
The exterior square loses at least $\sum_r [c_jn_{kr}]_8 W_{kr}+o(1)$
since the sum of the weighted unmarked prime squares tends to
$\lambda p_*\ge c_j$ by Lemma~\ref{lem:pr_better_terminal}.
The omitted terms agree at all nested levels. Hence the differences
in Lemma~\ref{lem:pr_nest_compare} are unchanged, and the mixed products
between any two levels lose the same amount as each square.
The orthogonality of the increments is preserved and the weights
$t_{v+1}-t_v$ sum to one. This proves both deductions.
Direct substitution of the affine branches on $3191\le r\le k\le3477$
gives $\sum_{k,r}10^8[c_jn_{kr}]_8=6952696405$.
\end{proof}

\begin{definition}[Center on the terminal intervals]\label{def:pr_center_semi}
Put $R:=A'+T'$ and let $R_l$ be its part in interval $l$.
Set $C_i:=\sum_l a_l(1-I_{k,3191}-J_{k,3191})L_i(\ell_l)R_l$.
On unmarked components take $\phi'_b$ equal to $\phi_b$ at a prime
and $G_b:=\phi'_b C_i/(\beta\lambda p_x)$. Use $G_b:=0$ otherwise.
Put $P_b:=\phi_b Z_0/(\sqrt\beta B)$ on $Z_0\ne0$, zero elsewhere,
and $C_b:=\sqrt\beta G_b$.
\end{definition}

\begin{lemma}[Centered comparison]\label{lem:pr_center_step}
Use the arrays of Lemma~\ref{lem:pr_semi_restrict}.
With Definition~\ref{def:pr_center_semi} and the $v$ sum empty below $k=3395$,
\[
\begin{aligned}
 -2\sum_i\langle Y_k Z_0\rangle_x
 &\le\beta\sum_r\chi^\flat_{kr}W_{kr}
 +\sum_l a_l^2\ell_l^\flat\|R_l\|_x^2/(\beta\lambda p_x)\\
 &\quad+\sum_i\langle
  \frac{Z_0^2-2\beta Z_0\sum_b c_b\phi_b G_b}{\beta B}
  \rangle_x+\sum_v d_v\|I_v P\|^2+o(1).
\end{aligned}
\]
\end{lemma}
\begin{proof}
Write $Y_b:=\sum_r y_{kr}\phi_{b,r}V(r)$. Make the omissions of
Lemma~\ref{lem:pr_remove_square} through $k=3364$ and apply the unmarked
deletions of Lemma~\ref{lem:pr_semi_restrict} also at each nested level.
By Lemmas~\ref{lem:pr_positive} and~\ref{lem:pr_last_costs} the quotients are
well defined on the indicated supports. Use $Z_0$ of Definition~\ref{def:pr_slot_share}
in place of $Z$.
The support arguments of Lemmas~\ref{lem:prime_new_outer}
and~\ref{lem:pr_nest_increments} apply unchanged since only the list
multipliers of the same groups change.
The center is orthogonal up to $o(1)$ to all projected exterior vectors,
by disjointness of the retained intervals in Lemmas~\ref{lem:prime_new_means}
and~\ref{lem:pr_semi_restrict}, since only unmarked components have a center.
For $k\ge3395$ apply Lemma~\ref{lem:pr_nest_compare}.
For $k<3395$ use $\|\sqrt\beta Y+P-C\|^2\ge0$ and
Lemmas~\ref{lem:prime_new_outer} and~\ref{lem:pr_remove_square} in the same weighted norm.
The center square uses Lemmas~\ref{lem:prime_new_means} and~\ref{lem:pr_semi_restrict}
with $\sum c_b(\phi'_b)^2=\lambda p_x$ over unmarked terms.
Expanding $\|P-C\|^2$ with $B=\sum_b c_b\phi_b^2$ gives the fraction
in the assertion and completes the estimate.
\end{proof}

\begin{lemma}[Further exterior deductions]\label{lem:pr_extra_lists}
For the arrays of Lemma~\ref{lem:pr_semi_restrict}, in the sum of the bounds
of Lemmas~\ref{lem:pr_center_step} and~\ref{lem:pr_slot_pay} one may subtract
$\beta\sum_r\rho_{kr}W_{kr}$ from the right hand side.
\end{lemma}
\begin{proof}
For the center bound use the first square in the proof of
Lemma~\ref{lem:pr_nest_compare}, or the single square of Lemma~\ref{lem:pr_center_step}
below $k=3395$. Its exterior vector divided by $\sqrt\beta$ is the
combination of the projected vectors with nonnegative coefficients
$t_{v+1}-t_v$ summing to one, by telescoping. In the single square use
coefficient one. Also use the separate squares of Lemma~\ref{lem:pr_slot_pay}.

In each of these squares with vector $X'$ use
$\|X'\|^2\ge2\langle X',E\rangle-\|E\|^2$ with components
$E_b:=\sqrt\beta\sum_r y_{kr}V(r)L_{b,kr}$, keeping the component weights
of that square. The functions $L_{b,kr}$ are zero except on the squarefree
lists specified below. On unmarked components take the common limiting
factor at all levels, of either sign. On singleton components in rows three
through five take a nonnegative lower bound for the limiting factor when
the bound is positive, and zero otherwise.

Every chosen list has a subset of length $q\in[A_{kr},1-A_{kr}]$ on
the limiting slice. It misses the supports of $Z,Z_0,T^+$ up to null
walls by Lemma~\ref{lem:prime_new_outer} and Definition~\ref{def:pr_slot_share}.
These cells are disjoint from the earlier omissions on the same components.
For a nonempty band of positive width the index $r$ is unshifted since
$r\ge3425$ would imply $k+r\ge6850$. For a product with any partner
index $s\le k$, group the subset against its complement. Use the first
witness in increasing prime order. Each group has property S by
Lemma~\ref{lem:pr_last_s}. All lengths are at least $0.07$ and all cuts
are affine on finitely many pieces. The argument of
Lemma~\ref{lem:pr_semi_restrict} gives the matched means, including products
with the center and intersections of cells. For $k\ge3460$ there is no
occupied exterior index with a nonempty band. At unmarked positions
all lengths exceed the initial cutoff up to null walls, including at
every nested level, since the row bounds for $h$ are
$0.145,0.105,0.080,0.060,0.050$ and a nested cutoff is at most $0.075$.
Use Lemma~\ref{lem:prime_new_value}. For singleton positions the uniform
piecewise limits also hold at the partner index as in
Lemma~\ref{lem:pr_remove_factor}, since the row minima give $Z-y\ge0.0001$
for the projection length $Z$. Enlarging the initial interval preserves
the argument. Hence different retained intervals have zero pairing up to
$o(1)$. On a diagonal with projected limit $\phi$ and test value $L$ we
have $2L\phi-L^2\ge L^2$ by the choice of $L$. Thus the weighted list
integrals of $L^2$ give deductions with multiplier $\beta W_{kr}$.

For lower bounds $p_i$ on the individual lengths, write $K_0((p_i)_i)$
for the following sum over the four unmarked components and the split
component with their weights $\lambda\sigma_v$. For an ordinary cutoff
$y$ use the entry $(y-\sum_i(y-p_i)_+)_+^2/y$. For the split entry in
rows two through five put $y:=10^{-4}Y_j$. Take $G,N$ to be the lower
and upper bounds for $G_1(y),N_f$, respectively, of
Lemma~\ref{lem:pr_better_terminal}, rounding down and up to billionths.
The pairs in those units are
\[
\begin{array}{rr}
302120398&305898491\\
296203682&298424783\\
294484112&291806301\\
292026735&287398019
\end{array}
\]
using degrees $10,11$ in place of $22,23$ for the alternating sums of
Definition~\ref{def:pr_logs}.
Let $D(p)$ be the maximum of zero and
$\zeta_u(y-\max(p,u/200))_+$ over selected bins with $(u+1)/200>p$.
For $p$ below the first selected bin include also
$\max(1,\max_u\zeta_u)(y-p)_+$. Use $(G-\sum_i D(p_i))_+^2/N$ for
the split entry. These are lower bounds by Definition~\ref{def:pr_limit},
since $D$ bounds each singleton subtraction, including $G_1(y-t)$
for a length $t$ below the first bin. Every pair of actual lengths
on the following cells has sum at least the largest active cutoff.
In row one the split share is zero. A length above all cutoffs may be
omitted in $K_0$.

Divide all deductions below by $m^0_{kr}$ when positive. If it is zero
there is nothing to prove. In row one use also the semiprimes with both
lengths in the band. Their contribution after division is at least the
unmarked prime value $K_0()>0.00343990$ by the semiprime integral in
Lemma~\ref{lem:pr_semi_restrict}.

For triples take $q$ to be a single length and write the others as
$p,1-q-p$ with $p$ smaller. Split the band at $1/2$. On the two halves
use the respective enclosing intervals $[a,b]$ with
$(a,b)=(0.4655,0.5),(0.5,0.5345)$. Each half has length at least
$m^0_{kr}/4$. Use $p\in[p_0,p_1]:=[i/200,(i+1)/200]$ with
$i<\lfloor100(1-b)\rfloor$, starting at $29$ in row one, $21$ in row
two and $20$ thereafter. The largest position $q$ is unique.
Sum over both halves and these bins the lower bounds
\[
 \frac{K_0(p_0,1-b-p_1)}{800 a p_1(1-a-p_0)},
\]
where the denominator uses the bin length and the decrease of
$q(1-q-p)$ in $q$.

For four positions let $q\in[A_{kr},1/2]$ be the sum of one pair and
$1-q$ that of the other. For their smaller positions use the same
$p$ bins with $32\le i<46$ and $[t_0,t_1]:=[n/200,(n+1)/200]$ with
$32\le n<50$. Sum
\[
 \frac{K_0(p_0,0.4655-p_1,t_0,0.5-t_1)}
 {12\cdot200^2 p_1(0.5-p_0)t_1(0.5345-t_0)}.
\]
Indeed the four factors bound the four lengths from above and there
are at most three partitions into two unordered pairs. The smaller
pair total fixes their order off a null wall.

In rows three through five take the singletons $P=(a)$ for $52\le a\le84$
in both squares. Set $l:=a/200$, $u:=(a+1)/200$, $y:=10^{-4}Y_j-u/2$
and $\rho:=\tau w_P/u(P)+\sigma_P$. The mark survives both discards
since $u\le0.425$. Use the same halves of the band with endpoints now
called $b_0,b_1$ and omit $1-b_1-u<0.07$. For a prime or pair block of
length $q$ and one remaining prime take
\[
 z:=\max(0.348922-l/2,0.232344),\quad
 H_1:=y-(z+u+b_1-1)_+,\quad R:=\frac{a\rho}{800 b_0u(1-b_0-l)y}.
\]
The proof of Lemma~\ref{lem:pr_remove_factor} applies with $C=y$ since
$H(y-s)\le H(Z-s)$, $Z\le z\le0.232344$ and the larger block prime
has length at least $0.23275$. For a prime block use the deduction
$R(H_1)_+^2$. For a pair take $[t_0,t_1]=[i/200,(i+1)/200]$ with
$14\le i<\lfloor100b_0\rfloor$. Let $n$ be one plus the number of the
intervals $[t_0,t_1]$, $[b_0-t_1,b_1-t_0]$ meeting
$[1-0.5345-u,1-0.4655-l]$ in positive length. Add
\[
 \frac{R(H_1-(z-t_0)_+)_+^2 b_1}{200 n t_1(b_1-t_1)}.
\]
Indeed $q(1-q-w)\le b_0(1-b_0-l)$ at marked length $w$, and
$q/(t(q-t))\ge b_1/(t_1(b_1-t_1))$ at smaller length $t$.
Use the largest available nonnegative lower value for $L$ at each
assignment. Its square dominates the sum of the corresponding squares
weighted by $1/n$ by the counting argument of Lemma~\ref{lem:pr_remove_square}.

For an arithmetic check the unmarked triple and quadruple sums followed
by the two singleton sums, denoted by $U_3,U_4,S_3,S_4$ and rounded
down in millionths, are
\[
 \begin{array}{r|rrrr}
 j&U_3&U_4&S_3&S_4\\ \hline
 1&2386&61&0&0\\
 2&30837&502&0&0\\
 3&80899&1731&281639&62538\\
 4&169152&3640&118281&24478\\
 5&217763&4038&40746&7673
 \end{array}
\]
Adding the rational bounds before rounding down, including the semiprime
term in row one, gives $d^{\rm ext}_j$ of Definition~\ref{def:pr_semi_prices}.
Multiplication by $m^0_{kr}$ and downward rounding give $\rho_{kr}$.
Summing $10^8\rho_{kr}$ on $3191\le r\le k\le3477$ gives $15290230555$.
\end{proof}

\begin{lemma}[Second square]\label{lem:prime_second}
For the arrays of Lemma~\ref{lem:pr_semi_restrict} we have
\[
\begin{aligned}
 2\sum_i\langle Y_k Z\rangle_x
 &\ge-\beta\sum_r(\chi^\flat_{kr}+\delta_{kr}^+-\rho_{kr})W_{kr}-J^{-1}\sum_{k+l>6448}B_{kl}\|U^{(2)}(l)\|_x^2\\
 &\quad-J^{-1}\sum_{l\in\mathcal I_k}D_{kl}^*(1-u_{kl})^2\|U(l)\|_x^2+o(1).
\end{aligned}
\]
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:prime_prefix} and~\ref{def:pr_common}--\ref{def:pr_mom}.
The pieces in $\mathcal J_k$ all belong to row one and $6449\le k+l\le6463$.
Thus only $X_c$ and $X_{ks}^\circ$ have their retained coefficients multiplied
by $1-u_{kl}$ in Definition~\ref{def:pr_overlap_weights}. This is a fixed scalar
on each piece, so all disjointness and diagonal arguments apply to those
weighted pieces. At $l\ge3180$ there is no subdivision and the merged
estimate applies to the weighted sum on each range.

Apply Lemma~\ref{lem:pr_center_step} with Definition~\ref{def:pr_center_semi}.
At primes $Z_0=Z$, $B=\lambda p_x$ and $\beta\sum_b c_b\phi_b G_b=C_i$ with
$L_i(\ell_l)=\ell_l+o(1)$. On squarefree lists $L_i(\ell_l)$ tends
uniformly to $\sum_{d'\mid m_i}\mu(d')(\ell_l-t(d'))_+$ by grouping
its divisors by their common part with $m_i$ and applying the harmonic
sum through $0.3549$. The unmarked factors have the uniform limits
before squaring in Lemma~\ref{lem:pr_positive}. Replace these factors and
$1/B$ by their limits using the bounded rough second moments of
Lemmas~\ref{lem:prime_list} and~\ref{lem:pr_last_pair}, applying the same
harmonic argument at cutoff $0.05$ on the additional cells.
Products of $R$ with mixed groups have
index sum at most $6368$ except for $T'$ with $X^\dagger$.
The shorter products are $o(1)$ by those lemmas and disjointness.

At a prime the center multiplier on $R_l$ is $a_l\ell_l+o(1)$.
For the pure $R$ contribution to the fraction, every product involving
$A'$ has only its diagonal prime mean by Lemma~\ref{lem:prime_list},
since $6368d<0.52498$. On $T'$ the multiplier is constant. We have
$2a_l\ell_l<1$ since $0.34925\le\ell_l\le0.3549$, $m_{k,3191}\le0.138$
and $n_{k,3191}<0.139$. Thus we may use $\pi\le F_+$ on $T'$ with
$6378d<T_0$ and Lemmas~\ref{lem:dist_signs}, \ref{lem:ext_prime_signmass}
and~\ref{lem:prime_mean}. Including the center square, the numerator
of the coefficient of $\|R_l\|_x^2/(\beta\lambda p_x)$ is at most
\[
 1-2a_l\ell_l+a_l^2(\ell_l-e_l)
 +\ind_{T'}(1-2a_l\ell_l)64081\cdot10^{-9}.
\]
For $\epsilon_k=0$ this equals $b_l$ by Definition~\ref{def:prime_second}.
For $\epsilon_k=1$ one has $k\le3386$ and $k+3179<6603$, so no $A'$
remains by Definition~\ref{def:pr_last_groups}. Now $a_l=1$ and the bound
on $T'$ is at most $0.65077-e_l=b_l$ by substitution. The two deletions
miss the support of $Z$, so the center in the transfer calculation is
unchanged. Lemma~\ref{lem:pr_better_terminal} bounds both charges before
the transfer surcharge.

On products of the $X_c$ and $X_{ks}^{\circ}$ replace $B$ by $K$ by Lemma~\ref{lem:pr_positive}
and the bounded rough second moment in Lemma~\ref{lem:prime_list}.
The quotients are continuous on finitely many pieces with affine cuts,
using the prime value at the atom. Row one ends at $3331+3189=s_{180}$,
row two before transfer outside $T'$ at $3364+3179=s_{183}$ and $s_{186}=6566$.
The transfers use only levels $181$--$183$ in row two and $184$--$186$ in row three.
Hence only listed prices occur. Since $6369d<0.52498$, any pair with one
index at most $3179$ has only its diagonal mean by Lemma~\ref{lem:prime_list}.
In row one apply the merged formula of Lemma~\ref{lem:prime_list}
on the mixed square of the last ten intervals since $6378d<T_0$.
By disjointness the diagonal means together cost at most
$\sum_c(D''_{cj}\|X_c^-\|_x^2+D'_{cj}\|X_c^+\|_x^2)/\beta$
by Lemmas~\ref{lem:pr_integer_costs} and~\ref{lem:pr_better_cells}.

Add Lemma~\ref{lem:pr_slot_pay}, restoring the full left side with $Z$.
Apply Lemma~\ref{lem:pr_extra_lists} to the combined bound, subtracting
$\beta\sum_r\rho_{kr}W_{kr}$.
The terms of $X^+$ are disjoint from the remaining groups and from
one another. Their indices are at most $3179$, so only diagonal means
contribute by Lemmas~\ref{lem:prime_list} and~\ref{lem:pr_last_pair}.
The selection in Definition~\ref{def:pr_slot_usable} adds only finitely many
affine cuts, with all multipliers bounded and continuous on the pieces.
For each such term the two diagonal charges combine by
\[
 \frac{(1-\alpha^+)^2}{K}+\frac{(\alpha^+)^2}{\widetilde\Delta}
 =\frac1{K+\widetilde\Delta},
\]
where the equality follows by substitution, also when $\widetilde\Delta=0$.
Thus Lemmas~\ref{lem:pr_slot_three}, \ref{lem:pr_row_costs}, \ref{lem:pr_inside_bound} and~\ref{lem:pr_later_bound} bound the charge
on the row terms by $\sum_s D_{sj}^{+}\|X_{ks}^{\circ}\|_x^2/\beta$.

For $X_c^\dagger$ use the uniform replacement of Lemma~\ref{lem:pr_last_costs}.
Lemmas~\ref{lem:pr_slot_three} and~\ref{lem:pr_slot_last_bound} bound the combined
charge by $\check D_{cj}^\dagger\|X_c^\dagger\|_x^2/\beta$.
Since $T^+\ne0$ requires all lengths at least $0.075$, we have $I_vZ_0=I_vZ$
for $v\le15$. Thus $\|I_vP\|^2=\sum_i\langle I_v Z^2/B\rangle_x/\beta$.
Lemma~\ref{lem:pr_nest_charges} adds at most the increments allowed by
$\widehat D_{kcj}$ in Definition~\ref{def:pr_nest_cost}.

Every term in $Z_k^\star$ has $k+l\le6448$ and $l\le3179$.
It has a disjoint retained interval from every other such term,
from the mixed groups and from the terminal groups. Its list support
lies in the common support for $K>0$ by Definition~\ref{def:pr_layer_lists}.
Its products thus have only the diagonal mean by Lemma~\ref{lem:prime_list},
including in the presence of the center by the same uniform replacements.
By Lemmas~\ref{lem:pr_slot_three} and~\ref{lem:pr_layer_costs} each extra diagonal costs at most
$J^{-1}D_{kl}^*(1-u_{kl})^2\|U(l)\|_x^2$.
Only the original $F_{cj}$ occur in the merged terms, since every pair
containing a shared or refined piece has index sum at most $3179+3189=6368$.

If $\epsilon_k=1$ then $A'$ is empty and $X_{c_*}^+=X^\dagger$.
The uncounted terms for these last ten intervals are precisely those of
Lemma~\ref{lem:pr_transfer_cost} divided by $\beta$, since the $X^\dagger$
diagonal is already included and $C_i=L_iT'$ on the support of $Z$.
Its two charges give the surcharges of Definition~\ref{def:prime_second}.

In row one the tests for each partition combine into a square divided by the positive
$K$. Retain the actual square for odd block counts and the subtracted mean
with reversed sign for even counts. All omitted terms are nonpositive.
At most three ranges meet the last ten intervals since two successive full
widths sum to at least $14$. Cauchy--Schwarz thus costs a factor three.
On $S_0$ each square costs at most $64498\cdot10^{-9}/24$ times its norm squared
up to $o(1)$ by the proof of Lemma~\ref{lem:prime_sign}, and the mass is
at most $417\cdot10^{-9}/24$. Lemma~\ref{lem:pr_correction} therefore bounds
the extra coefficient by $e_c/\beta$ on each such range.
Rounding up as in Definition~\ref{def:prime_second} proves the claim.
\end{proof}

\begin{lemma}[Rectangular comparison]\label{lem:cross_rectangle}
In the following bound use arbitrary fixed real linear combinations
of $U_g,U_b$ and of $V_{o,g},V_{o,b}$ in place of $U,V_o$,
with at least one exceptional coefficient zero.
Then $2[U,V_o]_\pi\ge-(C_U U,U)_x-(C'_V V_o,V_o)_x+o(1)$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:prime_groups} and~\ref{def:prime_prefix}
for the substituted arrays, which remain bounded.
Exterior indices refer to Definition~\ref{def:extra_index}.
Group supports are disjoint and a group of index $r$ retains the upper
length bound $rd$, since each reassignment increases its index.
The lower bound $3190d$ holds on all groups. These bounds suffice
for the smooth replacements. For the bilinear replacements use the
assigned indices for unshifted parents and Lemmas~\ref{lem:pair_groups}
and~\ref{lem:dhl33_late_pair} for shifted parents as in
Lemmas~\ref{lem:pr_outer_mean} and~\ref{lem:pr_semi_restrict}.
For $k\le3364$ all occupied exterior groups are unshifted.
Every required inner by exterior replacement is on restricted pairs
by Definition~\ref{def:extra_balance}, since one coefficient of the
enlarged sets is zero. In particular these are mixed pairs.
Products of inner arrays still use the ordinary outer support on either
one when needed. An inner root above $0.23698$ cannot belong to the
enlarged outer set since its tail at $0.040625$ is at most $0.1975$.
The exterior estimates use the enlarged individual supports, including
when both roots are exceptional. Orthogonality of disjoint intervals
and the square estimates hold unchanged since they use only these
supports, boundedness and disjointness.
Through $k+l=6064$ the prime mean vanishes up to $o(1)$ by disjointness and
Lemmas~\ref{lem:dist_local} and~\ref{lem:prime_mean}, since $6064d<0.4999$.
For each $l\in\mathcal I_k$, $(k+l)d\le(6379+\nu_l)d\le T_{\nu_l}$,
so Lemma~\ref{lem:pr_layer_costs} permits the replacement by $G_{\nu_l j}$
in $Z_k^\star$ by the same disjointness.
On the original row pieces use Lemma~\ref{lem:pr_row_costs} through $sd$.
On a piece assigned at $t_{sh}$ the retained sum is at most
$kd+(t_{sh}-kd)=t_{sh}$, so use Lemma~\ref{lem:pr_inside_bound}.
Since $0<e_h<d$ and $t_{sh}-kd=T_h^+-(s_h+1-l)d$,
all these cuts already occur in the common subdivision of Definition~\ref{def:pr_cut}.
For Definition~\ref{def:pr_later_test} the retained total is at most $kd+u$,
so Lemma~\ref{lem:pr_later_bound} applies to these restricted pairs.
For $X_c$ the sum of the two retained lengths is at most $T_c^+$.
At an original interval this follows from $s_cd\le T_c^+$.
For an added piece it follows from $kd+(T_c^+-kd)=T_c^+$.
The right part keeps its original upper endpoint.
Lemmas~\ref{lem:prime_revised} and~\ref{lem:pr_integer_costs} therefore permit
replacement of $\pi$ by $F'_{cj}$ on $X_c^-$ and $F_{cj}$ on $X_c^+$
against $Y_k$ by the same disjointness.
Lemma~\ref{lem:pr_last_pair} permits $F_{cj}^\dagger$ on $X_c^\dagger$.
The remaining terminal and special groups retain $\pi$.
Before sharing, subdivision and transfers the counts for omitted, layer, mixed, terminal and special pairs
are $783510,107862,18316,4095,1460$ by intersecting each range with
$1\le l\le3189$ for each $k$, assigning $k\ge3332,l\ge3180$ before the mixed ranges.
The $2357$ splits of Definition~\ref{def:pr_cut} follow by summing
$\#\{k:3191\le k\le3477,\ 1\le s_c+1-k\le3179\}$ over $c$.
Before Definition~\ref{def:pr_inside_choice} each left part retains the right index, moves to the preceding index,
or moves from the terminal group to $X_{186}$.
In each of rows two and three, $20$ prefixes transfer $77$ intervals.
Indeed the three successive ranges of $k$ have sizes $(7,6,7)$ and
$(6,7,7)$ respectively, and $s_{c_*}-k-3179$ runs down to one in each.
The transferred intervals stay whole with $(k+l)d\le s_{c_*}d\le T_{c_*}^+$.
All prices are listed since $3331+3189=6520$ and $3364+3179=6543$.

The increments in Definition~\ref{def:rep_hgamma} give
$0<\gamma_{3191}\le\cdots\le\gamma_{3477}$.
At $k=3477$ substitution in Definition~\ref{def:dhl33_cost} gives
$\lfloor J\omega_{3477}\rfloor=551347615553815336$.
Thus $\omega_k\ge0$ since both normalizing sums in Definition~\ref{def:prime_alloc}
are positive. Before rounding, this choice multiplies the original ratios
$\omega_k/H_i$ for $0\le i\le69$ and $\omega_k/\beta$ by $1/\sigma_i$ and $1/\sigma_*$
respectively, by cancellation of $N_*$. Thus the two allocations can
vary separately at each prefix. The normalization of the mixed term
below uses their new values on both sides.
We have
\[
\begin{aligned}
 2[U,Y_k]_\pi&\ge-\sum_r a_{kr} W_{kr}-J^{-1}\sum_l \widehat B_{kl}\|U(l)\|_x^2+o(1),\\
 2[U,V-V_{\rm in}]_\pi&\ge-(C_U U,U)_x-(C'_V V,V)_x+o(1).
\end{aligned}
\]
The first step follows by adding Lemmas~\ref{lem:prime_first} and~\ref{lem:prime_second}.
Indeed the two shares restore each $U(l)$ exactly, and for $l\in\mathcal I_k$
we have $B_{kl}u_{kl}^2+D_{kl}^*(1-u_{kl})^2=B_{kl}u_{kl}\le\widehat B_{kl}$
by Definition~\ref{def:pr_sharing}. On each piece of $\mathcal J_k$,
\[
 B_{kl}^{(1)}u_{kl}^2+B_{kl}(1-u_{kl})^2
 =B_{kl}^{(1)}u_{kl}\le\widehat B_{kl}
\]
by Definition~\ref{def:pr_overlap}.
The last step follows by multiplying by $\omega_k$, summing and rounding the inner charges up.
For all $24395$ pairs $(i,r)$ the integer sum $\sum_{i,r}JP_{ir}$ is
$309986267939027540154268$ by Definition~\ref{def:pr_triple_prices}.
Substitution in Definition~\ref{def:prime_harmonic} gives $0<a_{kr}<1.9$
by integer comparison on $3191\le r\le k\le3477$.
Thus the denominators are positive since $a_{kr}\in(0,1.9)$
and $J\omega_{3477}>2$. For every $r$ the unrounded normalization gives
\[
 \sum_{k\ge r}\omega_k y_{kr}=1,\qquad
 \sum_{k\ge r}\omega_k a_{kr}y_{kr}^2
 =1/\sum_{k\ge r}(\omega_k/a_{kr})\le C_V(r).
\]
The identity on the left recovers the mixed coefficient exactly.
The equality on the right follows by cancellation and the inequality by
rounding down in the denominator before rounding the price up.
Thus the charged price on each exterior root is $C'_V$.
It is zero on $V_{\rm in}$. This gives the assertion.
\end{proof}

\subsection{The angular weight}\label{sec:angular_weight}

\begin{definition}[Angular data]\label{def:angular_family}
Use the angular and shared arrays of Definitions~\ref{def:rep_group_start} and~\ref{def:rep_group_end} from
Definition~\ref{def:ang_data} through Lemma~\ref{lem:ang_contrast_numbers}.
The probe lists, their coefficients and the direction of the correction
are parameters. Definition~\ref{def:ang_rk} specifies them for the final weight.
\end{definition}

\begin{definition}[Angular and radial arrays]\label{def:ang_data}
Use the angular arrays $V,U,H,\Gamma,W$ for $33$ shifts.
The $13$ rows of $V,U$ follow the factor order in Definition~\ref{def:ang_angular}.
For $3191\le k\le3477$, row $k$ of $H$ lists the residual height and the $70$ layer heights,
and row $k$ of $\Gamma$ gives $10^{20}\gamma_k$.
\end{definition}

\begin{definition}[Angular coefficients]\label{def:ang_angular}
Write $P_i^o$ for the factors of Definition~\ref{def:ext_coordinate} given in Definition~\ref{def:rep_cubic}.
For $j=0,1,2,3$ take the roots $x$ of the Legendre polynomial
of degree $36,32,32,32$, respectively, in increasing order.
In this order put $\lambda_\nu:=11.47548336031556 e^{2j+1+x}$,
where $1\le\nu\le132$. Take $q_{\nu k},a_{ik}$ from Basis and Factors
in units of $10^{-17}$, $0\le k\le3$, and put
$b_{i\nu}:=\sum_k a_{ik}q_{\nu k}$ and $m_\nu:=\max_i\sum_k|a_{ik}q_{\nu k}|$.
\end{definition}

\begin{definition}[Coordinate functions for this weight]\label{def:ang_coord}
Use $\ell_\nu:=\lambda_\nu-5$, $Q_k(t):=\sum_\nu q_{\nu k} e^{-\ell_\nu t}$ and
$P_i(t):=\sum_k a_{ik}Q_k(t)$ for this construction.
Form the densities, transforms and marked integrals in
Definitions~\ref{def:ext_mask_density}, \ref{def:ext_mask_spec} and~\ref{def:ext_mask_z}
with these $P_i$. Use the original factors $P_i^o$ only for the contrast tests.
\end{definition}

\begin{lemma}[Bounds for the coordinate functions]\label{lem:ang_coord}
Each $P_i$ decreases on $[0,\infty)$ from below $26.8$ to zero.
We have $\int_0^\infty P_i(t)^2\d t<1.04$ and $\int_0^\infty e^{-10t}P_i(t)^2\d t<0.987$.
Also $|P_i|,|Q_k|<194$ on $\Re t\ge-0.0014$.
\end{lemma}
\begin{proof}
Enclose the nodes and exponentials at $192$ bits, using bisection on
$[-1,1]$ for the simple roots, isolating by sign changes on the mesh $2^{-16}$.
For each row form partial sums $d_l:=\sum_{\nu\le l} b_{i\nu}\ell_\nu$.
They are all positive. Consequently
\[
 -P_i'(t)=\sum_{l<132}d_l(e^{-\ell_lt}-e^{-\ell_{l+1}t})+d_{132}e^{-\ell_{132}t}>0
\]
by summation by parts and the strict ordering of the rates.
Use the following finite checks in the order of Definition~\ref{def:ang_angular}.
For $c=0,5$ the respective maxima of
$\sum_{\mu,\nu}b_{i\mu}b_{i\nu}/(\ell_\mu+\ell_\nu+2c)$
are below $1.04,0.987$, which gives the integrals by termwise integration.
For each row the sums of $|b_{i\nu}|$, $\ell_\nu|b_{i\nu}|$ and
$e^{0.0014 \ell_\nu}|b_{i\nu}|$ are below $26.8,16006,194$.
For each column the sum of $e^{0.0014 \ell_\nu}|q_{\nu k}|$ is below $194$.
Also $\max_i\sum_k |a_{ik}|<1.701$ and $\sum_\nu m_\nu<45$ by summation.
The assertions follow from the triangle inequality and $\ell_\nu>6.5$.
\end{proof}

\begin{lemma}[Coordinate variation]\label{lem:ang_coord_var}
For Definition~\ref{def:ang_coord} one has $\|f_{ij}\|_1<1.06$,
$\|f_{ij}\|_\infty<900$ and $2\pi|m b_m|<1820T$.
\end{lemma}
\begin{proof}
Set $h:=P_iP_j$. By Lemma~\ref{lem:ang_coord},
$0<h(t)<(26.8)^2e^{-13t}$ and $\int_0^\infty h<1.04$ by Cauchy--Schwarz.
For $0\le t\le1$ we have $|\rho|\le1$. For $t>1$ use $|\rho(t)|<t/a$.
The tail integral is bounded by
$(26.8)^2e^{-13}(1/13+1/169)/a<0.001$ and its supremum is below one.
The function $h\rho$ is decreasing until $t=ae$.
Beyond that point the variation is bounded by
$\int_{ae}^\infty(-h'|\rho|+h/t)=2\int_{ae}^\infty h/t<6$
by integration by parts. Multiplication by $e^{-147t}$ costs at most
the same variation estimate there, applying the argument to $he^{-147t}$.
Integration by parts at frequency $2\pi m/T$ now gives the claim, counting
the value at zero and the variation on both intervals.
\end{proof}

\begin{lemma}[Primitive evaluation]\label{lem:ang_coord_prim}
The first two primitives of $P_i\rho$, both starting at zero, may be
evaluated on $[0,Y]$ with error below $3\cdot10^{-35}$ for the first and $8\cdot10^{-36}$ for the second.
\end{lemma}
\begin{proof}
Take mesh $h:=1/8000$ so $a=1186h$. On each interval beginning at
$x=jh$ expand $Q_k(x+hy)\rho(x+hy)$ at $y=0$ through degree $33$,
continuing the branch from inside the interval. Integrate twice in order,
multiplying by $h$ and inserting the preceding endpoint value at each step.
The term of degree $35$ in the second primitive may be dropped.
On the disk $|hy|\le0.0014$, each integrand is bounded by $4(194)$ by
Lemma~\ref{lem:ang_coord} and the convergent logarithm series where $x\ge a$.
Put $r:=h/0.0014$. The local errors for the basis primitives are at most
\[
 \frac{4(194) h r^{34}}{35(1-r)},\qquad \frac{4(194) h^2 r^{33}}{34\cdot35(1-r)}
\]
by Cauchy's estimate and integration over $0\le y\le1$.
Use outward arithmetic, allowing $10^{-42}$ per step in addition.
Sum through $2293$ steps, allowing $Y+h$ times the first total for
propagation to the second. The asserted accuracy follows since
$\max_i\sum_k|a_{ik}|<1.701$ by summation.
\end{proof}

\begin{definition}[Progression]\label{def:ang_progress}
Fix distinct admissible shifts $h_1,\ldots,h_{33}$. Fix a further shift $h_*:=h_1+m\prod_{p\le34}p$
distinct from them, with $m$ an integer. Choose $c\bmod W_0$ avoiding the negatives of all $34$
shifts at each prime of $W_0$ in Definition~\ref{def:ext_measure}. Write $m_i:=n+h_i$.
\end{definition}

\begin{definition}[Average]\label{def:ang_average}
Fix $0\le g\in C_c^\infty(1,2)$ of integral one. For Definition~\ref{def:ang_progress} put
$\langle f\rangle_x:=(W_0 b_1^{33}/x)\sum_{n\equiv c\bmod W_0}g(n/x)f(n)$,
$I_{p,j}:=\ind_{p\mid m_j}$ and $\lambda_{p,j}:=(1-pI_{p,j})/(p-1)$.
\end{definition}

\begin{definition}[Profiles]\label{def:ang_profile}
For $C=V,U$ linearly interpolate $10^{-15}C$ of Definition~\ref{def:ang_data}
at $t_k:=0.0599995+0.0021581k$ through $k=105,94$, respectively, and extend by zero.
Write $A_i^C$ for the rows and put $F_C(\mathbf r):=\sum_i A_i^C(s)\prod_{j=1}^{33}P_i(t(r_j))$
on the roots of Definition~\ref{def:ext_measure}.
\end{definition}

\begin{definition}[Quadratic forms]\label{def:ang_matrix}
Take $M$ from \texttt{D016} of Definition~\ref{def:rep_proj} in units of $10^{-14}$.
Fix a rational $E$ with five columns, first column $e_1$ and one row per list in Definition~\ref{def:ang_probe_data}.
Let $S$ be the $5\times5$ skew matrix with only $S_{24}=S_{35}=1$ nonzero above the diagonal.
Let $S_*$ have blocks $S,-S$ at $(1,2),(2,1)$ on the first ten positions and zeros elsewhere.
Put $d_1:=e_1-e_{11}$ and $d_2:=e_6-e_{12}$.
\end{definition}

\begin{definition}[Four entries of the vector]\label{def:ang_aux}
Put $I:=(1,6,11,12)$ and $M^0:=\operatorname{diag}(M,0_2)$.
Define $M^+$ by adding to $M^0$ on $I\times I$ the matrix
\[
 10^{-10}\begin{pmatrix}
 -66234948&22615256&-9933727577&99893169\\
22615256&-8626369&3099271123&19111313\\
-9933727577&3099271123&2378068966023&-1323284450640\\
99893169&19111313&-1323284450640&1982330496432
\end{pmatrix}.
\]
\end{definition}

\begin{definition}[Prime comparison coefficients]\label{def:ang_rebalance}
Put $\alpha_*:=0.996271$, $\beta_*:=0.002858$ and
\[
 B_*^{\rm mat}:=\alpha_*(d_1d_1^\top-d_2d_2^\top)
 -\beta_*(d_1-d_2)(d_1-d_2)^\top .
\]
\end{definition}

\begin{lemma}[Positivity]\label{lem:ang_matrix}
$S$ is skew-symmetric, the first column of $E$ is $e_1$ and $M$ is positive definite. Both $M^+$ and $M^+-S_*-B_*^{\rm mat}$ are positive definite.
The last two rows of $M^+$ vanish outside columns $1,6,11,12$.
\end{lemma}
\begin{proof}
Entrywise comparison gives the first column, the asserted zeros, $S^\top=-S$ and $M^\top=M$.
For each symmetric form in the assertion multiply by $10^{14}$ to obtain the integer matrix $C$.
Start at $\delta:=1$. For $k$ up to the dimension, starting at one, record $C_{kk}$, simultaneously replace
$C_{ij}$ for $i,j>k$ by $(C_{kk}C_{ij}-C_{ik}C_{kj})/\delta$ and set $\delta:=C_{kk}$.
The recorded entries are the leading principal minors, by the identity for the
determinant of a bordered Schur complement. For the two larger matrices the counts of positive,
zero and negative entries recorded are $(12,0,0)$, and each final entry has $118$
decimal digits. Their residues modulo $1000003$ are $459574$ and $595520$, respectively.
For the leading block of $M^0$ the same calculation gives $10$ positive
entries and final residue $735437$ with $102$ digits.
Sylvester's criterion gives all three positivity assertions.
\end{proof}

\begin{definition}[Rounded exclusion]\label{def:ang_round}
In Definition~\ref{def:ext_rounded} use $b:=0.1975$ for the inner constants only.
Use the same thresholds in Definition~\ref{def:ext_mask_rounded}.
Keep $b:=0.1798$ in the inner low test of Definition~\ref{def:ext_smalltest}.
For the finer test replace $\epsilon,y_j$ by $\epsilon':=1/8000$ and
$y'_j:=0.007+0.0005j$, $0\le j\le84$, with cutoffs $B'_j$
given by the same formula using $y'_{j+1}$ for $j<84$.
In this finer test only, for $X<s\le Y$ with largest prime length
$u\ge0.1005$ use $b:=\min(0.202875,0.15+u/2)$.
For $u>0.10575$ on this range take $b:=b(u)$ of Definition~\ref{def:cross_floor} instead.
On $X<s\le Y$ in the finer test use $b:=b_+$
when defined in Definition~\ref{def:cross_steps}.
For $X<s<3455d$ raise the floor to
$\max(b,b_\diamond)$ when $b_\diamond$ is defined.
\end{definition}

\begin{definition}[Root sums]\label{def:ang_roots}
Let $\mathcal R$ be failure of the low test of Definition~\ref{def:ext_smalltest}
or the original rounded test in Definition~\ref{def:ang_round}.
Let $\mathcal R'$ denote failure with the finer test in place of the original
rounded test and put $T_C:=\ind_{\mathcal R'}P_C$, $W_C:=G_C+T_C$ for $C=V,U$.
Put $D(F):=b_1^{-33}\sum_{\mathbf r}F(\mathbf r)\prod_j\prod_{p\mid r_j}\lambda_{p,j}$ and
$y:=(D(F_V),D(F_V-F_U))^\top$, $v:=(D(W_V),D(W_V-W_U))^\top$.
\end{definition}

\begin{definition}[Probe lists]\label{def:ang_probe_data}
Fix finitely many distinct nondecreasing lists with integer exponents $e_\ell$.
The first is empty with exponent zero. Each list has at most six entries in $\{0,\ldots,13\}$ of total length at most $0.213$.
Entries $r-1,r+6$ have length $u_r$ for $1\le r\le7$.
Use $g_m$ of Definition~\ref{def:ext_lists} for $m\le5$ and put $g_6:=834000$.
\end{definition}

\begin{definition}[Probes]\label{def:ang_probes}
For $\ell=(v_1,\ldots,v_m)$ in Definition~\ref{def:ang_probe_data}
put $B_j(v):=X_{j,v}-\chi_v$ and
\[
 \widehat b_\ell:=\frac{2^{-e_\ell}}{g_m}\sum_{j_1,\ldots,j_m\ {\rm distinct}}
  \prod_{l=1}^m B_{j_l}(v_l),\qquad b':=E^\top\widehat b.
\]
\end{definition}

\begin{definition}[Weight]\label{def:ang_weight}
Use Definitions~\ref{def:ang_matrix}, \ref{def:ang_roots} and~\ref{def:ang_probes}.
Put $z:=(y\otimes b',v)$ as a column and $w_x:=z^\top M^+z$.
Use subscript $0$ for quantities formed with $M^0$ in place of $M^+$
in Definition~\ref{def:ang_aux}.
\end{definition}

\begin{definition}[Residue laws]\label{def:ang_laws}
For $w<p\le x^a$ sample $n\bmod p$ independently and uniformly, with expectation $\E$.
Under $\E_*$ sample all $I_{p,j}$ independently with means $1/p$.
In $w_x^{(i)}$ set $I_{p,i}=0$ for every such $p$, including in the probes.
Keep the squarefree product condition under both laws.
\end{definition}

\begin{definition}[Means]\label{def:ang_means}
Put $D_x:=\langle w_x\rangle_x$ and set $A_x:=\langle w_x\sum_{i=1}^{33}\ind_{\mathbb P}(m_i)\rangle_x$
and $N_x:=b_1^{32}\sum_{i=1}^{33}\E[w_x^{(i)}]$.
Write $D,N$ for the limits of $D_x,N_x$ and $A:=\liminf_{x\to\infty} A_x$.
\end{definition}

\begin{definition}[Loss and budget]\label{def:ang_quot}
For $D>0$ in Definition~\ref{def:ang_means} put $P:=A/D$, $G:=N/D$, $B:=G-1$ and $L:=G-P$.
\end{definition}

\begin{lemma}[Sampling]\label{lem:ang_sample}
The progression exists. With either choice of matrix, $w_x\ge0$ and
$D_x=b_1^{33}\E[w_x]+o(1)$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:ang_progress}, $h_*$ repeats $h_1$ modulo all primes at most $34$.
At larger primes the $34$ exclusions leave a class. Use admissibility and the Chinese remainder theorem.
Lemma~\ref{lem:ang_matrix} gives nonnegativity.

Expand the two roots, the two lists and the numerators in Definition~\ref{def:ang_average}.
Each consistent system at primes above $w$ gives one residue class modulo their product.
Before the factor $b_1^{33}$, summation on that class gives its local probability
with error $O_g(W_0/x)$ by bounded variation. An inconsistent system contributes zero.
By Definition~\ref{def:ang_probe_data} each list has length at most $0.213$.
A selected prime in $H_j(r)$ has length at most $u_r$
with coefficient at most one. The product of the two roots and all probe divisors is at most $x^{2(Y+0.213)}=x^{0.9992}$
by Definitions~\ref{def:ang_probe_data} and~\ref{def:ang_profile}.
For a fixed product $m$ the choices of factors and the absolute coefficients together
cost $O(\tau(m)^C)$ for a fixed $C$, since each prime has boundedly many assignments
and $p/(p-1)\le2$. Thus the total error is at most
$W_0b_1^{33}x^{-0.0008+o(1)}=o(1)$.
\end{proof}

\begin{lemma}[Product limits for the angular data]\label{lem:angular_transfer}
Lemmas~\ref{lem:dhl33_bare}, \ref{lem:dhl33_hit_limit} and
\ref{lem:dhl33_hit_norm} apply to the profiles of Definition~\ref{def:ang_profile}.
\end{lemma}
\begin{proof}
The root supports and coprimality conditions are unchanged.
By Lemma~\ref{lem:ang_coord} the new factors are bounded and smooth on $[0,Y]$.
The radial functions have the same knots. The exclusion still uses finitely many
length cuts with null boundaries. These are the only profile properties in the
diagonal calculation of Lemma~\ref{lem:dhl33_bare}.
In the prime selections the one-site functions and the seven length intervals
are unchanged, so the distinct and coincident selections give the same measures
and variation bounds.
\end{proof}

\begin{lemma}[Products with probes]\label{lem:ang_product}
For the first ten coordinates both laws give the same limits. Each retained site uses
Definitions~\ref{def:ext_site} and~\ref{def:dhl33_hit_measure}, with centers
subtracted by linearity. Integrate the two erased coordinates separately.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:ang_profile}--\ref{def:ang_laws} and Lemma~\ref{lem:ang_sample}.
We allow any fixed compactly supported piecewise affine radial rows with positive jump locations
in the residue models. Extend the coordinate factors smoothly with compact support beyond the
range needed for these rows. Write $\mathcal L:=\log x$.

Smooth each radial row at scale $\mathcal L^{-D'}$ by a compactly supported smooth probability density.
After expansion a prime used in any factor costs $O(1/p)$ in absolute expectation,
including at an erased site. Thus the total absolute cost is $\mathcal L^{O(1)}$.
Away from jumps the change is $O(\mathcal L^{-D'})$. Near a jump $t_*>0$, fixing the product
$m$ on that side costs at most $\mathcal L^{O(1)}\tau_k(m)/m$ for a fixed ordered divisor count $\tau_k$.
On $|t(m)-t_*|\le\mathcal L^{-D'}$ one factor is at least $x^{t_*/(2k)}$.
Fixing the other factors and summing harmonically bounds the sum of $\tau_k(m)/m$ there by
$O_k(\mathcal L^{k-1}(\mathcal L^{1-D'}+x^{-t_*/(2k)}))$.
Choosing $D'$ sufficiently large makes the smoothing error $o(1)$.

Apply Fourier inversion to the radial and coordinate factors. For each $K_j(u)$ insert
$V(1+\mathrm iv)e^{u(1+\mathrm iv)}\d v/(2\pi(1+\mathrm iv)^2)$ integrated over $\mathbb R$,
by inversion of $t_+e^{-t}$ and expansion of Definition~\ref{def:ext_local}.
No prime above the cap occurs since $u<a$.
First separate the prime selections as in Lemma~\ref{lem:dhl33_hit_limit}.
Apply the following estimates to all remaining Euler factors, with the selected
primes omitted. The cost for restoring their local frequencies is bounded
uniformly, and their exact limits use that lemma.
At fixed frequencies, before normalization, each local factor is $1+O(1/p)$
off the hit residues and bounded on them. The constant and single-hit expectations agree.
Terms with two hits on different sites cost $O(p^{-2})$.
Removing a repeated prime on one side also costs $O(p^{-2})$,
since each unhit occurrence costs $1/(p-1)$.
The expected factors are $1+O(1/p)$ uniformly, so the relative error in separating
sites is $O(\sum_{p>w}p^{-2})$. At erasure the two separated factors have the form
$b_1^{-1}\prod_p(1+e^{\mathrm irt_p}/(p-1))$. Their moduli are $O(d_x(0))$.
Their tails beyond $H$ have mass $O(e^{-H})$ by inserting $e^{t_p}$ in the numerator,
since $\sum_{p\le x^a}(e^{t_p}-1)/p=O(1)$ by partial summation over primes.
Each factor equals $\E[Z(r)Z(0)]$ in Definition~\ref{def:ext_local} by the first two moments
of $\lambda_p$. Thus Lemma~\ref{lem:ext_kernel} gives its limit. Only $[0,Y]$ contributes to the original rows.
For a retained pair use Lemma~\ref{lem:ext_kernel}, with one $b_1^{-1}$ per pair.

To justify passage through the integrals, let $r,s$ be the radial frequencies and
$R:=1+\max(|r|,|s|)$. Each radial transform is
$O_j((1+|r|)^{-1}(1+|r|\mathcal L^{-D'})^{-j})$ by bounded variation and smoothing.
One may omit $R>\mathcal L^{2D'+20}$ and coordinate increments above $\mathcal L^{1/8}$
at cost $o(1)$ by rapid decay, since even the absolute local products cost $\mathcal L^{O(1)}$.
Use Definition~\ref{def:ext_localnorm}. At least $20$ retained sites have no probe. Keep one, whose paired product at frequency
$h$ is $O(d_x(h))$ by expansion. Bound the others by $\|Z\|_2=O(1)$
and the at most twelve probes by Cauchy--Schwarz and Lemma~\ref{lem:ext_freq}.
We have the following majorant after integrating the increments for $R\le\mathcal L^{1/8}$.
\[
 \frac{O(\log^{12}(2+R))}{(1+|r|)(1+|s|)(1+|r+s|)} .
\]
Indeed $1+|r+s|\le(1+|r+s+h'|)(1+|h'|)$ absorbs the shift $h'$ by rapid decay.
Above this range replace the numerator by $(\log\mathcal L)^{O(1)}$ and $1+|r+s|$ by $m(r+s)$.
On $B\le R<2B$ the three reciprocals integrate to
$O(\log(2B)/B+\log^2(2B)/\mathcal L)$, omitting the second term without saturation.
One variable has size comparable to $B$, as does either the other variable or the sum.
Integrate the remaining reciprocal logarithmically and use
$1/m(t)\le1/(1+|t|)+1/\mathcal L$.
Dyadic summation gives an integrable majorant below the split and $o(1)$ above it.
The untouched diagonal gives null mass to endpoints. This proves the limit formula.
\end{proof}

\begin{lemma}[Limits]\label{lem:ang_limits}
The means $D,N,D_0,N_0$ exist and $0\le A\le33D$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:ang_matrix} each term containing $v$ has only empty lists.
Apply Lemma~\ref{lem:dhl33_bare} to these terms and Lemma~\ref{lem:ang_product}
to the leading block, with Lemma~\ref{lem:ang_sample} for the progression.
Pointwise nonnegativity gives $0\le A_x\le33D_x$ by Definition~\ref{def:ang_means}.
Taking lower limits proves the inequalities.
\end{proof}

\begin{definition}[Inner roots]\label{def:ang_dist_support}
Use the inner condition of Definition~\ref{def:ext_prime_signs}, with total length below $3189d$.
Replace its threshold $0.1798$ by $0.1975$ only at and above $0.007$.
Keep the second support of Definition~\ref{def:ext_prime_signs}. In the outer support
of Definition~\ref{def:ext_prime_mixed} for $y\ge0.007$ raise $0.2$ to
$\min(0.202875,0.15+u/2)$ if the largest retained prime length $u$ is at least $0.1005$.
Call these outer roots ordinary. For $u>0.10575$ allow $b(u)$ instead
at $y\ge0.007$ as in Definition~\ref{def:cross_floor}.
At $y\ge0.007$ allow $b_+$ of Definition~\ref{def:cross_steps}
when defined for the retained lengths.
Below total $3455d$ also allow $b_\diamond$ when defined at $y\ge0.007$.
Call a retained root shifted if it needs this last increase.
\end{definition}

\begin{definition}[Insertions]\label{def:ang_insert}
Let $\mathcal I_i$ sum over $r_i=u$ against $1/(b_1\varphi(u))$ on the roots in Definition~\ref{def:ang_roots}.
Apply it to $(P_U,P_V)$ and $(P_U-T_U,P_V-T_V)$, obtaining $(\widetilde U,\widetilde V)$ and $(U,V)$, respectively.
Use $D_i(R),(R,S)_x,[R,S]_P$ of Definition~\ref{def:ext_prime_forms}
with factor $b_1^{-32}$ in $D_i$ and the inner product, summing over $33$ deletions.
\end{definition}

\begin{definition}[Interior endpoints]\label{def:pr_ang_inside_cut}
For $l\le3179$, $6450\le s=k+l\le6522$, put $H_s:=\{172\}$ through $6465$,
$H_{6466}:=\{171,172,173,175,182\}$ and $H_s:=\{172,173,175,177\}$ thereafter.
For $h\in H_s$ put $e_h:=T_h^+-s_hd$ and $t_{sh}:=(s-1)d+e_h$.
When $3191\le s_h+1-l\le3477$ allow the test at $t_{sh}$ on the part of
$U(l)$ through $t_{sh}-kd$.
\end{definition}

\begin{definition}[Tests on the interior pieces]\label{def:pr_ang_inside_tests}
Write $T:=\eta\lceil t_{sh}/\eta\rceil$ in Definition~\ref{def:pr_ang_inside_cut}.
Through $s=6466$ take $(G_{sjh}^{\circ},D_{sjh}^{\circ}):=(G_{s-1,j}^+,D_{s-1,j}^+)$
of Definitions~\ref{def:pr_row_prices} and~\ref{def:pr_row_final}.
At $6466$ retain the prime and only the composites of
Definition~\ref{def:pr_row_keys} with $c:=172$ and $b:=1-2a$,
keeping the coefficients and price. Use $a:=0.429167$ for $h=172$.
For the other four tests there use $T:=0.532951$, $a:=0.429114$
on restricted pairs of Definition~\ref{def:extra_balance}.
\end{definition}

\begin{definition}[Later interior prices]\label{def:pr_ang_inside_later}
For $6467\le s\le6522$ use $(G_{sjh}^{\circ},D_{sjh}^{\circ})$ given by the
rules for $(G_{sj}^+,D_{sj}^+)$ starting at Definition~\ref{def:pr_row_cut}
with $T$ from Definition~\ref{def:pr_ang_inside_tests}. Keep $s,c_0,c,j$ and the initial
coefficients. Include Definitions~\ref{def:pr_thin_pair} and~\ref{def:pr_thin_box}
through $6485$. Recompute the cutoffs, keys, divided bins, translated boxes,
weights and all passes at this $T$.
\end{definition}

\begin{definition}[Choice on each piece]\label{def:pr_ang_inside_choice}
On the common subdivision use the least of the price already assigned
and the allowed $D_{sjh}^{\circ}$, preferring the old choice and then smaller $h$
in ties. Move each newly assigned piece into $X_{ks}^{\circ}$, removing it from
$X_c$ if necessary. In all products and charges on $X_{ks}^{\circ}$ sum
separately over its pieces, replacing $G_{sj}^+,D_{sj}^+$ on the new ones
by the chosen test and price before any sharing.
\end{definition}

\begin{definition}[Allocation]\label{def:ang_prime_alloc}
Put $J:=10^{20}$, $p_{-1}:=0$. Use $\mathfrak m_j,p_j$ of Definition~\ref{def:ext_prime_pair}
as given in Definition~\ref{def:rep_lrows}.
For row $(k,t_*^0,h_0^0,\ldots,h_{69}^0)$ of $H$ in Definition~\ref{def:ang_data}
put $N_*^0:=t_*^0+\sum_{i=0}^{69}(p_i-p_{i-1})h_i^0$.
Take $h_i:=\sigma_i h_i^0$, $t_*:=\sigma_*t_*^0$ from Definition~\ref{def:pr_scales} and set
$N_*:=t_*+\sum_{j=0}^{69}(p_j-p_{j-1})h_j$, $H_j:=h_j/N_*$ and $\beta:=t_*/N_*$.
\end{definition}

\begin{definition}[Prices]\label{def:ang_prime_second}
For $s>6448$ in Definition~\ref{def:prime_groups} use Definitions~\ref{def:pr_prices} and~\ref{def:pr_price_sums}.
On $X_c$ in Definition~\ref{def:pr_cut} use $D_l:=D''_{cj}$ of Lemma~\ref{lem:pr_integer_costs}
for $l\le3179$ and $D_l:=D'_{cj}+\ind_{j=1}e_c+0.03\epsilon_k$ for $l\ge3180$.
On $X_{ks}^{\circ}$ use $D_l:=D_{sj}^{+}$ with Definition~\ref{def:pr_ang_inside_choice}.
\end{definition}

\begin{definition}[Prices on the two remaining groups]\label{def:angular_two_groups}
Put $b_l:=1-\ell_l$ on $A'$ and $b_l:=0.65077$ on $T'$. Use
\[
 D_l:=10^{-8}\lceil10^8D'_{Aj}(b_l-m_{k,3191}\ell_l^2)/0.65077\rceil
 +0.008\epsilon_k\ind_{T'}
\]
with $m_{kr}$ of Definition~\ref{def:pr_ang_semi_cut}.
Use Lemmas~\ref{lem:pr_better_cells} and~\ref{lem:pr_better_terminal} for the primed prices.
Set $B_{kl}:=\lceil JD_l/\beta\rceil$.
\end{definition}

\begin{definition}[Exterior multipliers]\label{def:ang_prime_harmonic}
Use $Z_r$ and $\chi^\flat_{kr}$ of Definitions~\ref{def:prime_new_lengths}
and~\ref{def:pr_ang_semi_prices}. Take $\delta_{kr}^+$ from Definition~\ref{def:pr_slot_cost}.
With Definition~\ref{def:pr_additional_layers} put $\beta_k:=\beta$ and
\[
 a^{(1)}_{kr}:=\sum_{i=0}^{I_k}(H_i-H_{i+1})P_{ir},\qquad
 a_{kr}:=a^{(1)}_{kr}+\beta_k(\chi^\flat_{kr}+\delta_{kr}^+).
\]
\end{definition}

\begin{definition}[Charges]\label{def:ang_cost}
With Definitions~\ref{def:prime_first}, \ref{def:ang_prime_second} and~\ref{def:pr_sharing} put $1/\gamma_{3478}:=0$,
$\omega_k:=(N_*^0/N_*)(1/\gamma_k-1/\gamma_{k+1})$,
$C_U(l):=J^{-1}\sum_{k=3191}^{3477}\lceil\omega_k \widehat B_{kl}\rceil$. For $3191\le r\le3477$ put
\[
 C_V(r):=J^{-1}\lceil J^2/\sum_{k\ge r}\lfloor J\omega_k/a_{kr}\rfloor\rceil,\qquad
 y_{kr}:=\frac{1/a_{kr}}{\sum_{i\ge r}\omega_i/a_{ir}}.
\]
Extend each price by zero off its intervals.
\end{definition}

\begin{definition}[Charged form]\label{def:ang_prime_charged}
With Definitions~\ref{def:ang_insert} and~\ref{def:ang_cost} set
$Q_P(R,S):=2[R,S]_P-[R,R]_P$, $Q(R,S):=2(R,S)_x-\|R\|_x^2$ and
$Q_c(R,S):=Q(R,S)-(C_U R,R)_x-(C_V S,S)_x$.
\end{definition}

\begin{lemma}[Prime evaluation]\label{lem:ang_prime_support}
$A_x\ge\alpha_*Q_\pi(U,V)-\beta_*[U,U]_\pi$. The arrays $U,V$ meet the individual inner and outer supports
of Definition~\ref{def:ang_dist_support}.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:ang_progress}--\ref{def:ang_means} and~\ref{def:ang_prime_charged}.
At $m_i$ prime, the local factor at each inserted prime $p$ is $1/(p-1)$ since
$p\le x^a<m_i$. Together with $b_1^{-1}$ this gives precisely the insertion measure.
By Definition~\ref{def:ang_matrix}, the first column of $E$ selects the empty list, so $d_j^\top z=y_j-v_j$.
Also $z^\top S_*z=2y_1y_2(b')^\top S b'=0$ by skew symmetry.
Thus $w_x\ge z^\top B_*^{\rm mat} z$ by Lemma~\ref{lem:ang_matrix}.
Since $F_C-W_C=P_C-T_C$ for $C=V,U$, on this event the two differences
are $D_i(V)$ and $D_i(V-U)$. Expanding the two squares and the square
of their difference and summing gives the assertion.

Lemma~\ref{lem:ext_prime_mass} bounds every insertion uniformly. A retained total is at most
the full total. Below $0.007$ Definition~\ref{def:ext_smalltest} imposes the tests at every deletion.
On $[y'_j,y'_{j+1})$ the retained tail is at most the full finer rounded length at $y'_j$,
which is bounded by the threshold at $y'_{j+1}$ by Definition~\ref{def:ang_round}.
The last such bound continues to hold above $0.049$ by monotonicity.
On the inner range the thresholds are unchanged, so $U$ also meets
the second support as required for the signed inner squares.
When using $b_\diamond$, removing either prime leaves at most
$0.143375$ at and above $0.03$, and below $0.03$ that floor
does not increase any threshold. If both primes remain, the floor
is still available since the total has not increased.
If the largest prime used for the long prime cutoff is removed at deletion,
the retained total is at most $Y-0.1005<0.2$.
It then meets the original outer cuts.
If a full root uses $b_+>0.212$ and a prime of length
at least $0.03$ is removed, the retained tail at $0.03$ is at most
$0.1715+y'_j-y'_j<0.2$ by the full cut at $y'_j$, since
the tails at $0.03$ and $y'_j$ agree and $0.272938-1.5y'_j<0.212$.
For $0.007\le y<0.03$ the ordinary threshold is above $0.2155$.
If no such length is removed the same floor remains available.
For $b_+=0.212$ and a deletion removing a prime of length
at least $0.0405$, the retained tail for $y\ge0.0405$ is
at most $0.212-0.0405<0.2$ by the full finer cut at $y'_{67}=0.0405$.
For $0.007\le y<0.0405$ the ordinary threshold is at least
$0.272938-1.5(0.0405)>0.212$. Hence loss of the third prime
leaves an ordinary outer root on the active range.
The inner thresholds imply the outer thresholds. Above $X$ we have $b_e=d_e=0$,
so $P_U$ vanishes. Since $X<3189d$,
this gives the supports in Definition~\ref{def:ang_dist_support}.
\end{proof}

\begin{definition}[Tail arrays]\label{def:ang_prime_tail}
Let $V_{\rm in}$ be $V$ through interval $3190$.
Use $U_h,V_h$ for $U,V_{\rm in}$ from interval $2875$ onward.
Let $U^\sharp$ be $U$ from interval $3185$ onward.
\end{definition}

\begin{lemma}[Use of the mixed tests]\label{lem:angular_tests}
The mixed tests of Lemma~\ref{lem:prime_revised} apply under
Definition~\ref{def:ang_dist_support}. The retained and marked means
of Lemmas~\ref{lem:prime_mean} and~\ref{lem:prime_marks} hold with the angular data.
\end{lemma}
\begin{proof}
The only reduction of the individual supports is to disallow the additional
two-prime floor from total $3455d$ onwards. It creates no new pair of
admissible roots. The localization used to test either support allows an
extra cut at this total, since the cut depends only on the total length and
its boundary has measure zero. Thus the same factorizations and capacities work.
The new coefficients are uniformly bounded finite sums of continuous products
on each of the same types of cells. The retained and marked means use only
this boundedness, the lengths, and the residue computation of
Lemma~\ref{lem:ang_sample}. In particular the coefficients of the functions
at a selected prime do not enter the estimates for the remainder.
\end{proof}

\begin{lemma}[Tail bounds]\label{lem:ang_prime_tail}
For the arrays $U_h,V_h,U^\sharp$ the respective squared norms are at most
$0.019146$, $0.036405$ and $0.0000002144$ up to $o(1)$.
\end{lemma}
\begin{proof}
Use the unrestricted products of Lemma~\ref{lem:ang_charged_value}
and the masses of Lemma~\ref{lem:ang_updated_masses}.
Neither calculation uses the signed comparison.
For $C=U,V$ take $b=X,Y$ and $m_C=u_*,v_*$ respectively.
For $\Delta_C:=\widetilde C-C$ we have
\[
 \limsup_x\|\Delta_C\|_x^2
 \le(b+33(0.002))\log(1+b/0.002)m_C .
\]
Indeed apply Cauchy--Schwarz at the inserted length $t$ with weights
$t+0.002$ and their reciprocals. The first sum over deletions is
at most $b+33(0.002)$ on each full root, and the limiting reciprocal
integral is bounded by the logarithm by Lemma~\ref{lem:ext_mask_coordinate}.
On $U^\sharp$ the inserted length is at most $X-3184d$.
There constant weights instead give $33(X-3184d)u_*$.
The triangle inequality now gives the three upper bounds since
\[
\begin{aligned}
 (\sqrt{0.01908075}+\sqrt{1.607(34)10^{-9}})^2&<0.019146,\\
 (\sqrt{0.03609820}+\sqrt{1.754(368)10^{-9}})^2&<0.036405,\\
 (\sqrt{0.00000019492}+\sqrt{33(X-3184d)(34)10^{-9}})^2&<0.0000002144.
\end{aligned}
\]
Here $1.607,1.754$ bound the displayed logarithmic factors including their
prefactors by substitution at $X,Y$.
\end{proof}

\begin{definition}[Exterior indices for pairs]\label{def:ang_extra_index}
An exterior shifted root of interval $r$ uses the index
\[
 i(r):=\begin{cases}\max(3425,r+39)&3191\le r\le3431,\\
 r+22&3432\le r\le3455.\end{cases}
\]
Other exterior indices are unchanged. In exterior comparisons group
$V(r)$ by assigned index. Let $C'_V$ equal $C_V$ there and vanish elsewhere.
\end{definition}

\begin{definition}[Restricted arrays]\label{def:ang_cross_arrays}
Write $U_b,V_b$ for restriction to the respective enlarged sets
of Definition~\ref{def:extra_balance}, and $U_g,V_g$ for their complements.
Apply the same subscripts to interval restrictions, writing $U_{h,b}$
and $V_{h,b}$ for the exceptional parts of $U_h,V_h$.
Put $V_o:=V-V_{\rm in}$. Use nonnegative $\Lambda_U,\Lambda_V$ given by
$\Lambda_U^2:=(C_U U_b,U_b)_x$ and $\Lambda_V^2:=(C'_V V_b,V_b)_x$.
\end{definition}

\begin{lemma}[Exceptional prime squares]\label{lem:ang_cross_upper}
We have $[U_b,U_b]_\pi\le1.000064081\|U_b\|_x^2+o(1)$
and $[V_b,V_b]_\pi\le5\|V_b\|_x^2+o(1)$.
The latter bound also holds for any bounded retained array of outer length at most $Y$.
\end{lemma}
\begin{proof}
For the inner square use $\pi\le F_+$ and
Lemmas~\ref{lem:dist_signs}, \ref{lem:ext_prime_signmass} and~\ref{lem:prime_mean},
since inner roots meet the second support.
For the outer square use the auxiliary sum in the proof of
Lemma~\ref{lem:prime_list}, now up to $x^{0.2}$.
On primes its normalized value is $0.2+o(1)$ by Lemma~\ref{lem:ext_prime_mass}.
The mean against its square is $0.2\|R\|_x^2+o(1)$ for a bounded array $R$,
since $2(Y+0.2)<1$ permits the same congruence count.
Indeed matching the two auxiliary divisors contributes their harmonic
sum divided by $b_1$, and shared matches and mismatches cost
$O(\sum_{p>w}p^{-2})=o(1)$ as in Lemma~\ref{lem:prime_marks}.
Divide by the squared prime value and discard the nonnegative composite terms.
\end{proof}

\begin{lemma}[Exceptional mixed product]\label{lem:ang_exceptional_gram}
For the restrictions of Definition~\ref{def:ang_cross_arrays},
\[
 |[U_b,V_b]_\pi|\le1.469\|U_b\|_x\|V_b\|_x+o(1).
\]
\end{lemma}
\begin{proof}
At deletion $i$ set $y_U:=0.3492$, $y_V:=0.3017$ and
\[
 L_C:=\frac{1}{y_C b_1}\sum_{u\le x^{y_C},\,(u,W_0)=1}
 \mu^2(u)\prod_{p\mid u}\lambda_{p,i},\qquad C\in\{U,V\}.
\]
These multipliers are $1+o(1)$ on primes by Lemma~\ref{lem:ext_prime_mass}.
Consider the ordinary Gram matrix of $D_i(U_b)L_U,D_i(V_b)L_V$,
summing over deletions. The two supports are disjoint by
Lemma~\ref{lem:outer_two} and Definition~\ref{def:extra_balance},
since the outer tail at $0.040625$ is at least $0.1995$
and the inner tail there is at most $0.1975$.

For $UU,UV,VV$ use the proof of Lemma~\ref{lem:prime_marks} without marks.
The enlarged exponents $\theta_*$ are respectively
$0.52577,0.549471,0.573210$, exceeding $2X,X+Y,2Y$
by at least $10\eta$ for $\eta:=10^{-6}$.
For $UV,VV$ the divisor construction there applies unchanged, using
$X$ for the inner total in the low test.
For $UU$ and $2\eta<u<0.007$ the two low tests give
$C(u)+u\le\max(0.1798+X+0.007,2X-2u)$ in that notation.
For $0.007\le u<0.039$ use $2(0.24242)+0.039$, and through
$0.103375$ thereafter use $2(0.1975)+0.103375$ by
Lemma~\ref{lem:ang_prime_support}. Above this range use $3a$ since
each root has at most one such prime. Each bound is below
$\theta_*-\eta$, so the same divisor interval is available.

The two auxiliary lengths sum to at most $0.6984,0.6509,0.6034$,
respectively. Subtracting from one gives at least
$2\theta_*-0.75+60\eta$ in each case. Thus the application of
Lemma~\ref{lem:ext_prime_smooth} with $\nu:=6\eta$, lifting and local
matching proceed as in Lemma~\ref{lem:prime_marks}.
The matched multiplier at $CC$ contributes $1/y_C+o(1)$
by the harmonic sum, and $UV$ has no retained match.

Pass to any subsequence with converging ordinary norms and prime
Gram entries, bounded by Lemma~\ref{lem:ang_cross_upper}.
If a norm tends to zero the assertion follows by Cauchy--Schwarz.
Otherwise normalize both rows by their norms and denote the limiting
prime Gram entries in upper triangular order by $a_0,c_0,b_0$.
Dropping the composite part of the ordinary Gram matrix gives
\[
 0\preceq\begin{pmatrix}a_0&c_0\\c_0&b_0\end{pmatrix}
 \preceq\operatorname{diag}(1/y_U,1/y_V).
\]
The two determinant inequalities bound $c_0^2$ by the smaller of
$a_0 b_0$ and $(1/y_U-a_0)(1/y_V-b_0)$.
Taking their weighted average with weights $1-y_Ua_0,y_Ua_0$
gives $c_0^2\le a_0(1-y_Ua_0)/y_V$.
This increases for $0\le a_0\le1.000064081$ and is below $1.469^2$
at the right endpoint. Lemma~\ref{lem:ang_cross_upper} and the
subsequence criterion prove the claim.
\end{proof}

\begin{lemma}[Signed block]\label{lem:ang_prime_sign}
We have
\[
 Q_\pi(U,V_{\rm in})\ge Q(U,V)-0.00000001187
 +2[U_b,V_{{\rm in},b}]_\pi-2[U_{h,b},V_{h,b}]_{E'_0}+o(1).
\]
\end{lemma}
\begin{proof}
Every pair outside the two high ranges of Definition~\ref{def:ang_prime_tail}
has sum at most $6064d<0.4999$. Lemmas~\ref{lem:dist_local} and~\ref{lem:prime_mean}
give its diagonal prime mean. Also $Q(U,V_{\rm in})=Q(U,V)$ by disjointness.
The high pairs have sum at most $6379d<T_0$.
At retained outer total at most $0.23698$ the local mean applies
since $3189d+0.23698<0.4999$. For all others except $U_{h,b}$ against
$V_{h,b}$ the mixed conditions follow from Lemma~\ref{lem:ang_prime_support}
and Definition~\ref{def:cross_exception}, since inner roots also meet
the ordinary outer tests. The omitted pair has zero ordinary product
since the outer tail at $0.040625$ is at least $0.1995$ by
Lemma~\ref{lem:outer_two} and Definition~\ref{def:extra_balance},
whereas the inner tail is at most $0.1975$.
Set $e':=m(E'_0)$. By Lemmas~\ref{lem:pr_shift_replace} and~\ref{lem:prime_mean},
the $\pi-E'_0$ term contributes $(1-e')Q(U_h,V_h)$ plus
$2[U_b,V_{{\rm in},b}]_\pi-2[U_{h,b},V_{h,b}]_{E'_0}+o(1)$.
Indeed the low exceptional products against $\pi$ vanish up to $o(1)$
by the same disjointness and the local mean.
Lemma~\ref{lem:pr_shift_mass} gives $e'\le M'_0<2.15\cdot10^{-9}$.
Subtracting $F_-$ from $F_+$ by Lemmas~\ref{lem:dist_signs},
\ref{lem:ext_prime_signmass} and~\ref{lem:prime_mean} and dropping the
nonnegative four-prime part gives
$[R,R]_E\le64498\cdot10^{-9}\|R\|_x^2+o(1)$ on any inner square.

For $U_h-U^\sharp$ both indices are at most $3184$,
so Lemma~\ref{lem:prime_list} gives the factor $e'$ for its $E'_0$ square.
For $U^\sharp$ use $E'_0\le E$.
The proof of Lemma~\ref{lem:pr_triple_square} with one interval and multiplier one gives
\[
 [V_h,V_h]_{E'_0}\le P_{0,3191}\|V_h\|_x^2+o(1),\qquad
 JP_{0,3191}=889896429714034.
\]
Indeed use $r=s=3191$ in the proof of Lemma~\ref{lem:prime_new_means}.
The length upper bound $3191d$ still holds. Each full root has length
at least $2874d>0.2133$, so the rounded outer bounds at $u\ge0.007$
hold by the proof of Lemma~\ref{lem:ang_prime_support}. This includes the
enlarged $0.2155$ threshold since $0.2615<3191d$.
For a retained length at most $0.23698$ the low tail bound used there holds
directly since $0.23698+1.5(0.007)<3191d$.
Thus the enlargement and matched calculation apply unchanged.
The integer follows by the $1000$ ceilings in Definition~\ref{def:pr_triple_prices}.

At each site use $u:=D_i(U_h)$ and $v:=D_i(V_h)$.
The identity $2uv-u^2=(66u+v)^2/66-67u^2-v^2/66$ allows us to drop the
first square against $E'_0\ge0$.
Take $u_0:=0.019146$, $v_0:=0.036405$ and $u_1:=0.0000002144$. We obtain
\[
\begin{aligned}
 &\limsup_x(Q(U,V)-Q_\pi(U,V_{\rm in})\\
 &\quad+2[U_b,V_{{\rm in},b}]_\pi-2[U_{h,b},V_{h,b}]_{E'_0})\\
 &\le 10^{-9}(2.15v_0+67(\sqrt{2.15u_0}+\sqrt{64498u_1})^2+8899v_0/66)\\
 &<0.00000001187,
\end{aligned}
\]
where the first step follows from $Q(U_h,V_h)=\|V_h\|_x^2-\|V_h-U_h\|_x^2\le\|V_h\|_x^2$,
the triangle inequality in the measure of $E'_0$ and Lemma~\ref{lem:ang_prime_tail},
and the second follows by rounding the square roots up to multiples of $10^{-12}$.
\end{proof}

\begin{lemma}[Placement at the transition]\label{lem:pr_ang_balanced_place}
For a restricted pair of Definition~\ref{def:extra_balance} of length
sum above $0.4999$, use $y_0$ of Lemma~\ref{lem:pr_short_pack}.
The distinct primes of length at least $y_0$ fit in capacities
$0.297298,0.131814,0.070686$.
\end{lemma}
\begin{proof}
Both cuts apply since $0.4999-Y=0.2133$ and $0.4999-X>0.23698$.
Count the full union with priority to
the outer parent. Remove absent primes after placement.
Write $I,S$ for the inner and outer totals at or above $y_0$.
We have $y_0\ge0.043375$, $I\le0.1975$ and $S\le0.2155$
by Definition~\ref{def:ang_dist_support} and Lemmas~\ref{lem:outer_two}
and~\ref{lem:ordinary_outer}. Each parent thus has at most four such
primes. Leave all lengths not assigned below in the first part.
With at most three lengths put the third largest, if present, in
part two, since $2(0.14825)<0.297298$ and the third is at most $0.103375$.

With at least three inner lengths put the smallest in part three.
For three put the largest in part two, since it is at most
$0.1975-2(0.043375)=0.11075$. The remaining inner length is at most
$(0.1975-0.043375)/2$, so it fits with $S$ in part one.
For four put the two middle lengths in part two. Their sum is at most
$0.1975-2(0.043375)$, leaving at most $0.1975-3(0.043375)$ with $S$.

Suppose there are at most two inner lengths and at least three
outer lengths. First take two inner lengths $t\ge w>0.070686$.
Put $t$ in part two since
$t\le0.1975-w$. Put the smallest outer length in part three if it fits.
This leaves at most $0.1975/2+0.2155-0.043375$.
Otherwise $S>3(0.070686)$ forces an exceptional outer root.
Then $w\le0.08175$ so $S+w\le0.29725$. This settles $w>0.070686$.

In the other cases with at least three outer lengths put the smaller
of two inner lengths in part three when both occur. At most one
inner length remains unassigned.
For three outer lengths put the largest in part two since
$0.2155-2(0.043375)<0.131814$. For four put the two largest there by
the same bound. The remainder is at most $0.14825+2(0.2155)/3$.

There remain two lengths from each parent, $t\ge w$ and $u\ge v$,
respectively. If $w\le0.070686$, put $w$ in part three and $v$ in part
two. Indeed $v\le0.2155/2$ and $t+u\le2(0.14825)$.
Otherwise $t<0.1975-0.070686$. If $v\le0.070686$, put $v$ in part
three and $t$ in part two, leaving at most $0.14825+0.1975/2$.
If $w\le0.08175$, putting $t$ in part two suffices by $S+w\le0.29725$.
In the remaining case the outer root is ordinary and avoids both
additional pairs in Definition~\ref{def:extra_balance}. Thus $u\le0.131814$
since otherwise $v>0.070686$ and $u+v\le0.202875$ give the second pair.
Also $v\le0.09975$ by Lemma~\ref{lem:ordinary_outer} for $S>0.2$ and by
exclusion of the first pair for $S\le0.2$. Put $u$ in part two, leaving
$I+v\le0.29725$.
\end{proof}

\begin{lemma}[Bilinear range at the transition]\label{lem:pr_ang_balanced_bilinear}
For restricted pairs through $T:=0.532951$ the conclusion of
Lemma~\ref{lem:pr_short_bilinear} holds down to $\gamma=0.429113$.
\end{lemma}
\begin{proof}
It suffices to cover $0.429113\le\gamma\le0.429314=a_\natural(T)$.
Use the second lift of Lemma~\ref{lem:pr_short_pack} with $d_1:=0.297298$.
Here $d_2\ge0.13181475$ and $d_3\ge0.070686$.
Use Lemma~\ref{lem:pr_ang_balanced_place} for the initial placement.
The subsequent insertion uses the unchanged $\theta-d_4=0.49999975$
and Lemma~\ref{lem:pr_tag_insert}. The same greedy filling gives
$0.297296\le t(B_1)\le0.297298$ and both remaining bounds of
Definition~\ref{def:pr_short_div}.

Repeat the affine substitutions in Lemma~\ref{lem:apply_margin} with
$A:=532951$, $D\in[297296,297298]$, $Z\in[-201,0]$ and unchanged
$B,C,E$. The minimum of $(p-h-u)/\eta$ is $7/4$ and the four minima of
$(\gamma+\delta-3\lambda/2-h-u+\omega)/\eta$ are
\[
 216227/4,\qquad 3,\qquad 10124099999/300000,\qquad 28688 .
\]
These follow by taking the lower endpoint for each positive coefficient
and the upper endpoint for each negative one. Also $0.4291<\sigma<0.4294$,
$h<0.066$, $2\theta-\sigma<0.637$ and $l>0.1413$ up to scale errors.
Both margins suffice for the saving $7\eta/10$ in Lemma~\ref{lem:apply_completion_average}
since $\epsilon_0=10^{-5}\eta$. The proof of Lemma~\ref{lem:apply_save}
and the modulus and unit transfer of Lemma~\ref{lem:pr_short_bilinear}
therefore apply, including the original short moduli.
\end{proof}

\begin{lemma}[Mixed costs at interior endpoints]\label{lem:pr_ang_inside_bound}
For the tests of Definitions~\ref{def:pr_ang_inside_tests} and~\ref{def:pr_ang_inside_later}
on mixed pairs through $t_{sh}$, requiring restricted pairs
when $s=6466$ and $h\ne172$, one has
\[
 g_i(\pi-G_{sjh}^{\circ})\in\mathcal E,\qquad
 m((G_{sjh}^{\circ})^2/(K+\Delta^\flat))\le D_{sjh}^{\circ}.
\]
\end{lemma}
\begin{proof}
Except at $6466$ with $h\ne172$ these tests coincide with those in
Lemma~\ref{lem:pr_inside_bound}, on the same or smaller sets.
In the four exceptional cases $t_{sh}\le6465d+e_{182}$, so take
$T:=0.532951$, $a:=0.429114$, $a_0:=0.429113$, $b:=1-2a$,
$z:=0.255$, $z':=0.25$ and $\theta_0:=T+5\eta$.
Lemma~\ref{lem:pr_ang_balanced_bilinear} supplies the bilinear estimate.
The shorter lift and the mesh in Lemma~\ref{lem:pr_inside_bound}
use only the range of $\theta_0$ and the following margins.
For $M$ of Definition~\ref{def:pr_row_cut} with $\iota:=1$ we have
\[
 a-a_0=\eta,\quad
 1-a-z'-(2\theta_0-0.75+15\eta)=4959\eta,\quad
 M-(3a-1)/2=19\eta/7,
\]
where $M=1005716\eta/7$ by substitution.
For the marked argument $a/2<z'$, $r_{6465}-b<z'$,
$a+z\le0.684167$, $a+z-b\le0.542501<1-a$ and $z<2b$.
Thus the two-mark case with shorter mark in $[z',z)$ has the same
ordered low blocks and composite subtraction as in that proof.
The singleton cutoff is unchanged and $[a,1-a]$ contains $[0.43,0.57]$.
The original bin tests therefore agree on the retained support, and
restricting the square cannot increase the integral.
\end{proof}

\begin{definition}[Placement with a shifted pair]\label{def:ang_pair_place}
Let $r$ be the original exterior interval of a shifted root with
$i(r)\le k$. Take an unshifted parent at $3191\le s\le k$ as in
Definition~\ref{def:pr_ext_place}, including the possible inner parent.
Take $A_{ks}-\eta\le\gamma\le0.5$, $T:=T_{rs}$, $\delta_0:=(0.545876-T)_+/2$
and $u_0:=0.3072$. Use the lift and capacities of that definition at
these new parameters.
\end{definition}

\begin{lemma}[Placement of the shifted pair]\label{lem:ang_pair_place}
In Definition~\ref{def:ang_pair_place} the placement and insertion bounds
of Lemma~\ref{lem:pr_outer_initial} hold with $h:=0.03$ and $\delta_0$
in place of $\delta$.
\end{lemma}
\begin{proof}
We have $\gamma\ge4(3425+3191)d-1.699880-\eta>0.481470$,
hence $d_2>0.17426$. Use the initial union of both lists as in
Lemma~\ref{lem:pr_outer_initial}. Its total is at most $0.2155+0.227938<d_1+d_2$.
If the other parent is exceptional with at least three lengths,
put all but its smallest length in part two, leaving at most
$0.2155+0.2155/3$ in part one by Lemma~\ref{lem:outer_two}.

Write $u\ge v$ for the shifted lengths. Against an exceptional pair
$u'\ge v'$ put $\max(u,u')$ in part two. Using $u'+v'\le0.15+u'/2$,
the rest total at most
\[
 0.15+v+u/2\le0.15+\max(0.211+0.103375,0.2155+0.09475)/2<0.3072,
\]
where the first bound follows from Definition~\ref{def:extra_pair}
and the second by addition.
Otherwise put $u$ in part two. Denote the ordinary parent's total by $S'$.
If $S'+v>0.3072$ then $S'>0.203825>0.202875$.
Its smallest length $q$ satisfies $S'+1.5q\le0.272938$ by the
ordinary cut there. Since $v\le0.2155-u$, we have
\[
 u+q<(0.272938-0.3072+0.2155+0.143375/2)/1.5<0.169.
\]
Thus $q$ fits beside $u$, leaving at most
$0.227938+0.103375-0.03<0.3072$ in part one.
In these placements ignore duplicate copies and omit absent primes.
Below $h$ the insertion estimates of Lemma~\ref{lem:pr_outer_initial}
use only $T\ge0.5394$, $T\ge(r+s)d$, $T+2\delta_0\ge0.545876$
and the same tail bounds, so still hold.
\end{proof}

\begin{lemma}[Bilinear estimate for a shifted pair]\label{lem:ang_pair_groups}
Under Definition~\ref{def:ang_pair_place} the conclusion of
Lemma~\ref{lem:pr_outer_groups} holds.
\end{lemma}
\begin{proof}
We have $\gamma\ge4T-1.692640+\delta_0$.
For $T=0.5394$ the right hand side is below $0.481470$.
Otherwise $A_{ks}\ge4T+4(k-r)d-1.699880$.
Through $r=3431$, $4(k-r)d\ge156d>0.00724+0.003238+\eta$.
For $r\ge3432$, $T\ge6623d>0.545876$ and
$4(k-r)d\ge88d>0.00724+\eta$.
Thus $T\le0.54816$.

Apply Lemma~\ref{lem:ang_pair_place} and the insertion in the proof of
Lemma~\ref{lem:pr_outer_groups}, varying $u_0$ to $0.3072+e$ for
$|e|\le\delta_0$. The five expressions of Lemma~\ref{lem:dist_bilinear}
in units of $\eta$ are bounded by $-96$, $-4$, $-112$, $-229118$ and $-72502$, respectively.
Also $t(Q)<0.062$, $t(RQ^2)<0.605$ and $t(RQ)>0.539$.
For these bounds use the endpoint substitutions of Lemma~\ref{lem:pr_outer_groups}
with
\[
 T/\eta\in\{539400,543192,545876,548160\},\qquad
 \gamma\in\{\max(0.481470,4T-1.692640+\delta_0),0.5\}.
\]
These include both changes of affine branch.
\end{proof}

\begin{lemma}[Means with one long mark]\label{lem:pr_ang_outer_mean}
The conclusion of Lemma~\ref{lem:prime_new_means} holds also for the
modified products in Definition~\ref{def:pr_outer_length}.
\end{lemma}
\begin{proof}
Let $p$ be the mark. A positive $D_r$ requires $v_r\ge0.4656$ for some $r$.
Since $z_{3191}^+=0.348922$, we have $o\ge1167$, so $t(p)\ge2\xi(o-1)\ge0.2332$.
When $D_r>0$, $z_r\le2z_r^+-A_{kr}\le0.232344$.
Otherwise $z_r\le0.348922-0.1167$ on a modified part.
All $D_r\le345$. At $k\ge3388,3403,3418$, respectively, substitution
of $r=3191$ gives $A_{kr}>0.47107,0.47539,0.47972$, respectively.
Here $A_{kr}$ is nondecreasing in each index since the three affine
branches of $4T-1.699880+\delta(T)$ are increasing.
In the ranges $3388$ through $3402$, $3403$ through $3417$ and
$3418$ onwards, respectively, $h\ge0.065,0.055,0.05$.
Below $3388$ use $h\ge0.07$ and $A_{kr}\ge0.4655$.
Hence $A_{kr}>a_*=(1-h)/2$ everywhere and
$2\xi D_r\le(1-2A_{kr})_+<h$.
Thus excluding $p$ in Definition~\ref{def:prime_new_linear} is automatic.

Expand each $\lambda_{d,i}$ as
$\varphi(d)^{-1}\sum_{e\mid d}\mu(e)e\ind_{e\mid m_i}$.
With $e_1,e_2$ the two divisors so selected put $g:=(e_1,e_2)$,
$b:=e_2/g$ and write $m_i=p e_1 b n$. Localize $p,e_1,g,b,n$ dyadically, with a smooth partition for $n$.
When $t(p e_1 b)\le z_r^++z_s^++\eta$ throughout the block,
put $\theta_*:=\max(0.52005,(r+s)d+10\eta)$.
The smooth argument of Lemma~\ref{lem:prime_new_means} applies since the
complementary length is at least $2\theta_*-0.75+31\eta-o(1)$.
Here the support bound is used on the selected divisor $p e_1 b$ only.
Otherwise throughout the block $t(p e_1 b)>z_r^++z_s^+$ for large $x$.
Rename the sides before localization so that $D_r\ge D_s$.
Then $D_r>0$ and
\[
 v_r-\xi D_s<t(p e_1)\le v_r+\xi D_r,\qquad
 t(g)\le\xi(D_r+D_s)\le0.069 .
\]
The lower bound uses $t(b)\le z_s$, the upper bound uses
$t(p)\le2\xi o$ and $t(e_1)\le z_r$, and the last estimate follows by
subtracting $t(p e_1 b)$ from $t(p e_1 e_2)$.
Thus $t(p e_1)\in[A_{kr},1-A_{kr}]$.
The factor $n$ has length at least $1-0.698-0.069-o(1)$.
Also $t(g)<h$ by the bound on $2\xi D_r$.

To separate $(p e_1)(b n)$ note that the projection cutoffs are
constant on the part and independent of $p$. Write the second original divisor as $g b u$
and fix the unused factor $u$ at cost $1/\varphi(u)$, summable up to
logarithmic powers. Enforce $(g,u)=(b,u)=1$ separately. All primes of $g$
have lengths below $h$, so the quotient involving $H$ and the lengths
outside $\mathcal D$ depend only on $b,u$. In the sum over $g\mid e_1$,
attach $\mu(g)g/\varphi(g)$ to the first side and $\mu(b)b/\varphi(b)$
to the second. The unused factor and the whole coefficient from the
first original divisor can be summed at fixed $e_1$ on the first side. Separate $g b u\le x^{z_s}$ by Fourier inversion in $\log(g b u)$.
Indeed round the cutoff in the product to a half integer, smoothing over
width $x^{-2}$ in the logarithm and cutting off smoothly outside $[-1,2\log x]$.
The first and second derivatives have integrals of absolute value $O(1)$ and
$O(x^2)$, giving Fourier norm $O(\log x)$ by two integrations by parts.
The resulting twists on $g,b$ have unit modulus.
Impose $(b,e_1)=1$ by M\"obius inversion. Common divisors above $(\log x)^C$
force a square factor of $m_i$ there, affecting $O(x/(\log x)^C)$ integers.
Use the sparse error estimate of Lemma~\ref{lem:dist_shortpairs} with $C$
sufficiently large, since all multiplicities are divisor bounded up to
logarithms. The remaining divisibility conditions separate.
The unused factor on the first side sums absolutely at logarithmic cost as well.

Separate $g_i$ in the logarithm of the product on the localized scales
by smooth Fourier inversion, truncating at a sufficiently large logarithmic
power by integration by parts. Now $p$ and $n$ supply respectively a prime
and a free factor with logarithmically bounded variation of their multipliers.
Thus Lemma~\ref{lem:pr_sw_factors} applies on both sides. The shorter length satisfies
Lemma~\ref{lem:pr_outer_groups} for unshifted parents since $A_{rs}\le A_{kr}$
and dyadic errors are $o(\eta)$. For any shifted parent the assigned
index $s\ge3425$ implies $A_{ks}\ge8(3425)d-1.699880>0.5$,
so $D_s=0$. Thus in this bilinear case only the parent opposite
the positive extension can be shifted. Use Lemma~\ref{lem:ang_pair_groups}
with the original interval of this shifted parent and the extension
index $r$ as the unshifted index.
This proves the discrepancy estimate. For the unit means the divisor
exponent is at most $0.698+0.069$ and the same local absolute bounds
and diagonal calculation as in Lemma~\ref{lem:prime_new_means} apply.
\end{proof}

\begin{definition}[Prime intervals for the exterior square]\label{def:pr_ang_remove_bin}
Take $3191\le r\le k\le3364$ in row $j$ and an additional singleton $P=(a)$, $52\le a\le84$.
Use $A:=10^{-6}\lceil10^6 A_{kr}\rceil$, $l:=a/200$, $u:=(a+1)/200$,
$y:=10^{-4}Y_j-u/2$, $D:=\min(1-A,0.93-u)$ and
$z:=\max(z_r^+-l/2,2z_r^+-A+10^{-6})$.
Omit $D\le A$. Put $L:=1-u-D$, $H:=1-l-A$.
\end{definition}

\begin{definition}[Lists to omit]\label{def:pr_ang_remove_lists}
Use lengths in base $x$ and their limiting unit slice.
Divide $[A,D]$ from $A$ at step $1/400$, shortening the final interval.
For a prime assigned to $P$ take squarefree lists with this prime of length
$w\in[l,u)$, a second prime of length $v\ge0.07$ and a remaining block
of length $q$ in a piece $[B,T]$. The block is a prime or a pair of primes
with smaller length $t$ in $[b,b+e)$, where $e:=1/200$,
$b\in e\mathbb Z$ and $0.07\le b\le B/2-e$. Take the union over all pieces.
\end{definition}

\begin{definition}[Initial interval for the projection]\label{def:pr_ang_remove_h}
Take $h_0:=h$ in row one and $h_0:=\min(h,h_+)$ in row two, with
$h_+$ of Definition~\ref{def:pr_slot_support}.
Take $h':=h_0$ unless $(1-h_0)/2\le l+h_0$, when
$h':=\max(h_0,(1+h_0)/2-u)$.
Put
\[
 g(t):=t-\frac{(t-h')_+^2}{4}(1/h'+2/(t+h')),
 \qquad C:=\max(y,[g(z)]_6)
\]
with the rounding of Definition~\ref{def:pr_slot_saving}.
\end{definition}

\begin{definition}[Mass with one remaining prime]\label{def:pr_ang_remove_one}
On $[B,T]$ of Definition~\ref{def:pr_ang_remove_lists}, for $\rho\ge0$ put
\[
 F(c):=\int_B^T(c-(z+u+q-1)_+)_+^2\d q,\qquad
 R:=\frac{[\rho(y/C)^2]_{12} a}{(a+1)y B(1-l-B)} .
\]
For one remaining prime put $B_0:=RF(C)$.
\end{definition}

\begin{definition}[Mass with two remaining primes]\label{def:pr_ang_remove_two}
For each $b$ in Definition~\ref{def:pr_ang_remove_lists} let $n_b$ be one plus the number of
intervals $[b,b+e]$, $[B-b-e,T-b]$ meeting $[L,H]$ in positive length.
Put
\[
 B_b:=R F(C-(z-b)_+)\frac{e T}{n_b(b+e)(T-b-e)} .
\]
\end{definition}

\begin{definition}[Exterior deduction]\label{def:pr_ang_remove_price}
For $k\le3364$ set
\[
 E_{kr}:=\lfloor10^{-6}\sum_a\sum_{[B,T]}(\lfloor10^{14}B_0\rfloor+
 \sum_b\lfloor10^{14}B_b\rfloor)\rfloor
\]
with $\rho:=w_P$ in Definitions~\ref{def:pr_ang_remove_bin}--\ref{def:pr_ang_remove_two}.
Use $E^+_{kr}$ for the same expression with $\rho:=\sigma_P$ of
Definition~\ref{def:pr_slot_rates}. Else set both equal to zero.
\end{definition}

\begin{lemma}[Contraction of a divisor coefficient]\label{lem:pr_ang_remove_contraction}
For a singleton in Definition~\ref{def:pr_ang_remove_bin}, let $Z$ be its projection length in
Lemma~\ref{lem:prime_new_outer} or, in row two, Definition~\ref{def:pr_slot_cut}.
For $H$ in Definition~\ref{def:prime_new_linear}, $0\le s\le y$ and $d\ge0$ we have
\[
 \frac{H(y-s)}{H(Z-s)}(Z-d)_+\le\frac{y}{C}(z-d)_++o(1).
\]
\end{lemma}
\begin{proof}
Here $y+0.0004\le Z\le z$. The lower bound uses
$Z_r\ge3258,3204$ respectively, with the part ending at or before $u$.
The upper bound without extension uses $z_r^+-l/2$. For $D_r>0$ use
$\xi D_r\le v_r-A_{kr}$, giving $Z\le2z_r^+-A_{kr}$.
Since $z_r^+\le0.348922$, $l\ge0.26$ and $A\ge0.4655$, we have $z\le0.232345$.

In both projections $\mathcal D$ contains $(0,h')$ up to endpoints.
Indeed the original cutoffs are at least $h_0$.
If $(1-h_0)/2\le l+h_0$, the interval forbidden by the assigned prime
starts at or below the original cutoff and ends at or above $(1+h_0)/2-u$.
In Definition~\ref{def:prime_slotcut} the start is then below $\xi n_{3191}$
since $(1-h)/2-l\le0.4575-l<0.3489-u/2$ for $l\ge0.26$.

Write $R_0$ for the limit of $H/b_1$ in Lemma~\ref{lem:prime_new_save}.
It is nondecreasing and $1$-Lipschitz by domination by the full harmonic sum.
For $t>h'$,
\[
 R_0(t)\ge t-\int_{h'}^t(t-u')\frac{\d u'}{u'}\ge g(t),
\]
where the first step subtracts once for every prime outside the initial interval
by partial summation and Lemma~\ref{lem:pr_harmonic}, and the second bounds the
convex integrand by its chords on the two equal halves.
For $0\le t\le h'$ equality $R_0(t)=g(t)=t$ holds.
If $C=y$ use the trivial quotient bound. Otherwise $g(z)\ge C>y$
and $g(Z)/Z\ge g(z)/z$, since both $(t-h')_+/t$ and
$(t-h')_+(1/h'+2/(t+h'))$ increase weakly for $t>0$.
If $g(Z)>y$, the limiting quotient is bounded by
$(y-s)/(g(Z)-s)\le y/g(Z)$ by the Lipschitz bound.
For $0<g(Z)\le y$ the quotient is at most one.
Thus the limiting quotient is at most $y/g(Z)\le yz/(CZ)$.
Now $(Z-d)_+/Z\le(z-d)_+/z$ gives the result. The errors are uniform
since $Z-s\ge0.0004$.
\end{proof}

\begin{lemma}[Linear factors on the omitted lists]\label{lem:pr_ang_remove_factor}
On the lists of Definition~\ref{def:pr_ang_remove_lists}, the projected singleton factor
$\phi_{b',r}$ of Lemma~\ref{lem:prime_new_outer} and its counterpart in row two
of Definition~\ref{def:pr_slot_cut} have bounded piecewise continuous limits.
Their squared limits are at least
$y(C-(z+u+q-1)_+-(z-b)_+)_+^2/C^2$ for a pair in bin $b$.
Omit $(z-b)_+$ for a prime block.
\end{lemma}
\begin{proof}
Here $b'$ indexes the component and its assigned prime. The part survives since
$h\le0.145$, $a_*\ge0.4275$ and $0.26\le l<u\le0.425$.
In row two also $h_+\le0.115$, so the extra part survives.
The length $y$ is the minimum in Lemma~\ref{lem:prime_new_outer}
since $y\le0.1925<l-\xi$, and equals $y_P$ for the extra singleton.
Use the actual length $Z$ of Lemma~\ref{lem:pr_ang_remove_contraction}.
Write the sum in Definition~\ref{def:prime_new_proj} with $f=1$.
Group its divisors by their common prime positions with $m_i$.
The empty group gives $\sqrt y+o(1)$ since the sum on the first
divisor cancels the denominator $H(Z-t(v'))$ at each second divisor $v'$,
leaving the full harmonic sum through $y$. Excluding the list primes
costs $o(1)$ by Lemma~\ref{lem:prime_new_save} and its proof.
A group of selected total $d$ has sign given by its parity.
Its absolute contribution is at most
$\sqrt y(z-d)_+/C+o(1)$. Indeed the unselected part is
counted at most once per divisor by the unique split according to
$\mathcal D$ and has length at most $Z-d$.
Use the full harmonic sum through $0.3549$ in Lemma~\ref{lem:prime_new_means}
and Lemma~\ref{lem:pr_ang_remove_contraction} with the largest quotient over $s$.
For the limit, split $d=d_1+d_2$ according to membership in
$\mathcal D$ and its complement, respectively.
At unselected second-divisor length $s$ the harmonic factor before
division by $\sqrt y$ is
\[
 \frac{H(y-s-d_2)H(Z-d-s)}{b_1 H(Z-s-d_2)}
 \qquad(0\le s\le y-d_2),
\]
with zero at negative arguments in the numerator. By the proof of
Lemma~\ref{lem:prime_new_save} the normalized harmonic functions converge
uniformly and the second-divisor measures converge weakly.
The normalized denominator stays positive since $Z-y\ge0.0004$
and $(0,h_0)\subseteq\mathcal D$. At the moving upper limit the first
normalized numerator tends to zero. Thus integration gives uniform
convergence on each piece by compactness, including the unit atom.
The remaining marks and interval boundaries give only finitely many
affine cuts.

The assigned prime is excluded. The block prime or the larger prime
of the pair has length at least $A/2\ge0.23275>Z$.
Thus only single occurrences of the other two primes can contribute
negatively. Use $v\ge1-u-q+o(1)$ and $t\ge b$ in the two bounds above.
Taking the positive part before squaring a lower bound gives the claim.
\end{proof}

\begin{lemma}[Removing exterior lists]\label{lem:pr_ang_remove_square}
In Lemma~\ref{lem:prime_new_outer} set $\phi_{b',r}$ to zero on
Definition~\ref{def:pr_ang_remove_lists} separately at each $r$ and assignment,
leaving all other factors unchanged. Both conclusions hold with
$\chi_{kr}$ replaced by $\chi_{kr}-10^{-8}E_{kr}$.
\end{lemma}
\begin{proof}
Every omitted block has length in $[A,1-A]$, contained in
$[a_*,1-a_*]$ since $a_*\le0.465$.
Thus no omitted list is on $Z\ne0$ by the proof of
Lemma~\ref{lem:prime_new_outer}. All centers on these marked components vanish.

For an omitted term at $r$ paired with any interval $s\le k$,
$A_{rs}\le A_{kr}\le A$ by monotonicity.
Here $k\le3364$ by Definition~\ref{def:pr_ang_remove_bin}, hence both
parents are unshifted by Definition~\ref{def:ang_extra_index}. Use the two parents in
Lemma~\ref{lem:pr_outer_groups}.
On each list cell group the block against its complement.
The shorter length is at least $A-o(1)$, leaving a margin of $\eta$
before localization. For a union of choices take the first witness in
increasing prime order. Each side is a product of primes of fixed
positive lengths with property S as in Lemma~\ref{lem:pr_last_s}.
Localize the cuts as in Lemma~\ref{lem:dist_marks}.
This gives the matched means of Lemma~\ref{lem:prime_mean} on each box,
including after intersection with the omitted cells for $s$.
The factors at $s$ have the same piecewise convergence as in
Lemma~\ref{lem:pr_ang_remove_factor} by the harmonic argument there,
including all groups even if more primes can occur.
The rough second moment is bounded by the proof of Lemma~\ref{lem:prime_list}
since $2(Y+0.035)<1$. Uniform approximation now gives the same
means with the projected factors. Thus cross terms between different
intervals vanish up to $o(1)$, while each removed diagonal contributes
its list integral times $W_{kr}$.

At a singleton position the coefficient is at least $w_P a$
since $\tau\ge1$ and $u(P)=1-1/(2a)+1/(3a^2)\le1$
by Definitions~\ref{def:pr_common} and~\ref{def:ext_prime_weights}.
Indeed in row two $\alpha=0.17709<0.196624006=w_0$, and in row one
$\alpha=w_0$.
The mass for a prime block is $\d w\,\d q/(w q v)$
with $v=1-w-q$. The two designated positions and this remaining prime
supply all orders in the symmetric list measure.
Here $qv\le B(1-l-B)$ since $q\ge B>(1-l)/2$ and $w\ge l$.
Integration over $w$ gives at least $1/(a+1)$ in logarithmic measure.
Thus Lemma~\ref{lem:pr_ang_remove_factor} gives $B_0$ as a lower bound.

For two primes the density has the further factor $q\d t/(t(q-t))$
after taking the smaller length first. The other prime has length in
$[B-b-e,T-b]$. Each possible choice of the distinguished remaining
prime must have length in $[L,H]$. Thus the number of representations
at this assignment is at most $n_b$ outside null walls, for each
representation counted. Dividing by $n_b$ therefore counts the union
with weight at most one. Since $t\le b+e\le B/2$ and $q\le T$,
$q/(t(q-t))\ge T/((b+e)(T-b-e))$. This proves the lower bound $B_b$.
The two block sizes have different list lengths, so their deductions add.

For the integer evaluation take
$P_c(x):=x_+^3-(x-c)_+^3-3c(x-c)_+^2$ for $c>0$.
Then
\[
 3F(c)=P_c(c+1-u-z-B)-P_c(c+1-u-z-T)
\]
by integrating on either side of the two breakpoints. Use $F(c)=0$
for $c\le0$. Summing the floors for $3191\le r\le k\le3364$
gives $15225$ entries of total $127561846422$, with minimum zero and
maximum $13302382$. The subtotal through $k=3331$ is $104934823348$.
\end{proof}

\begin{lemma}[Projection for the extra slots]\label{lem:pr_ang_slot_ext}
In row two set $\phi_{b,r}^+:=0$ on the singleton lists of Definition~\ref{def:pr_ang_remove_lists}.
For $k\ge3287$ put $Y_b^+:=\sum_{r=3191}^k y_{kr}\phi_{b,r}^+ V(r)$
and $\phi_b^+:=L_i(y_P)/\sqrt{y_P}$ for each assignment.
On the support of $T^+$ of Definition~\ref{def:pr_slot_share}, for $J_b=1$ we have
$Y_b^+=\phi_b^+Y_k$. Moreover,
\[
 \sum_i\langle\sum_b c_P(Y_b^+)^2\rangle_x
 \le\sum_r\delta_{kr}^+ W_{kr}+o(1).
\]
\end{lemma}
\begin{proof}
For the all-assignment case of Definition~\ref{def:pr_slot_usable}, no
discarded part occurs. If $L_I+h_+\ge a_+$, adjoining a further
prime of length in $[h_+,1-a_+-U_I)$ gives a forbidden sum.
For $L_I+h_+<a_+$, a prime in the separate interval would give
a sum in $[a',1-a']\subseteq[a_+,1-a_+]$. Thus $\mathcal D$
contains no unassigned prime length.

In the restricted case $k\ge3388$ gives $s_*=6566$, $200h_+=15$ and
$200a_+=92.5$. Now $200U_I\le v\le92$ excludes a discard, while
$q_1\ge15$ excludes unassigned primes below $h_+$.
If $L_I+h_+\ge a_+$ then $v>77$ and each unassigned prime
of length $t$ has $200(U_I+t)\ge u+q_1\ge108>200(1-a_+)$.
Otherwise the separate interval would force a subset sum in
$[0.475,0.525]$. A restricted list on the support of $T^+$ comes
from a last cell by Lemma~\ref{lem:pr_slot_three} and its proof.
Definition~\ref{def:pr_last_levels} forbids that sum since $c\le190$.

The row minima in Lemma~\ref{lem:prime_new_outer} give
$z_r\ge\xi n_r\ge y_P$.
Since $y_P$ lies below every assigned length, the identity follows
from Lemma~\ref{lem:prime_new_value}.

With $D_r=0$ on both sides, the marked length plus the two auxiliary
lengths is at most $z_r^++z_s^+$ for the exterior indices $r,s$.
Apply Lemma~\ref{lem:prime_new_means}. Its calculation uses only the
fixed multiplicity and positive lower bound for the one or two marks,
here $0.17$, with both divisors excluding them.
On singletons with a positive extension apply the proof of
Lemma~\ref{lem:pr_ang_outer_mean}. The lengths are exactly
$z_r^++\xi(D_r-o)$ for singletons, as required there.
The common part has length at most $0.069<h_+$ and the cutoffs
are fixed on each part. Thus only equal retained intervals contribute.

On a match Lemma~\ref{lem:prime_new_save} and interpolation
at $z_r/\xi=m_r+\alpha_r$ bound the multiplier by $1-S^+_r+o(1)$.
The limiting mass of the part, including $\prod_{a\in P}a$,
is at most $\prod_{a\in P}a\log(d_a/(d_a-1))$ by partial summation
and dropping distinctness. It is at most $w$ since for $u=d_a-1$,
$u\log(1+1/u)=1-\int_0^1 t/(u+t)\,\d t\le1-1/(2u+2)$.
Summing over assignments and rounding up gives the price before omissions.

In row two $k\le3364$ so only the all-assignment case can give $J_b=1$.
Each omitted block has length in $[A,1-A]\subset[a_+,1-a_+]$
since $h_+\ge0.085$, hence does not occur there.
Apply the argument of Lemma~\ref{lem:pr_ang_remove_square} at each of these singleton
assignments. The list limits and lower bounds apply by
Lemma~\ref{lem:pr_ang_remove_factor}, and the same two-parent bilinear estimate
gives only equal retained intervals on omitted products.
The coefficient is $\sigma_P a$. Thus these separate squares save
at least $10^{-8}E^+_{kr}$ on the multiplier of $W_{kr}$.

For an arithmetic check take $3287\le k\le3477$, $3191\le r\le k$
and all $176$ slot lists in Definition~\ref{def:pr_slot_support}.
Put $G_i:=\sum_{j=1}^{\max(i,0)}g_j$. For $i>b$, begin the two sums in
Definition~\ref{def:prime_new_cells} with $R_{i-1}-R_{i-b}$ and $G_{i-b-1}$.
For a separate interval $[l\xi,u\xi)$ add
$R_{i-l-1}-R_{\max(0,i-u)}$ to the first if $i>l+1$,
and $G_{i-u-1}-G_{i-l}$ to the second. These corrections count the
adjacent cells contained in the interval and delete the pairs meeting it.
Summing the resulting $6454272$ integers $C_{krP}$ gives
$477794159621561$, with maximum $98401428$.
For the weights of Definition~\ref{def:pr_slot_rates} one obtains
$\sum_{k,r}E^+_{kr}=8205842280$ and
$\sum_{3191\le r\le k\le3477}10^8\delta_{kr}^+=807264154534$.
\end{proof}

\begin{definition}[Semiprime cutoffs]\label{def:pr_ang_semi_cut}
For $j\ge2$ use $A_{kr}$ of Definition~\ref{def:pr_outer_single}.
Let $I_{kr}$ indicate a product of two distinct primes with both lengths
in base $m_i$ at least $A_{kr}$. Put $m_{kr}:=[4(1/2-A_{kr})_+]_8$.
For $j=1$ set both equal to zero.
\end{definition}

\begin{definition}[Two deductions]\label{def:pr_ang_semi_prices}
In row order set
\[
 10^{10}c_j:=0,513504903,1109693652,2196755429,2806978729.
\]
Use the rounding of Definition~\ref{def:pr_slot_saving}. Put
\[
 \chi^\flat_{kr}:=\widehat\chi_{kr}-[c_jm_{kr}]_8,\qquad
 \ell_l^\flat:=\ell_l-m_{k,3191}\ell_l^2.
\]
\end{definition}

\begin{lemma}[Semiprime restriction]\label{lem:pr_ang_semi_restrict}
In the second square delete the term at $r$ of each unmarked exterior component
on $I_{kr}=1$, including at every nested level. In the center delete
$L_i(\ell_l)R_l$ on $I_{k,3191}=1$ for $R_l$ the interval part of $A'+T'$.
The exterior price $\widehat\chi_{kr}$ may then be replaced by $\chi^\flat_{kr}$
and the center square price $\ell_l$ by $\ell_l^\flat$.
\end{lemma}
\begin{proof}
Take $j\ge2$. The deleted lists miss the support of $Z$ by
Lemma~\ref{lem:prime_new_outer} since $A_{kr}>a_*$
by the proof of Lemma~\ref{lem:pr_ang_outer_mean}.
On these lists the unmarked projected factor at every level equals its
prime value. All prime lengths exceed $0.35$ in base $x$ for large $x$,
so no prime of the list occurs in the projection divisors. Also
$L_i(\ell_l)=\ell_l+o(1)$ there by the harmonic sum.

Assign index $3191$ to the center terms. Their intervals satisfy $l\ge3127$
since $k+l>6603$ on $A'$ and $l\ge3180$ on $T'$.
For a deletion at index $r$ against any index $s\le k$,
the shorter prime length is at least $A_{kr}-o(1)\ge A_{rs}-o(1)$,
writing the larger index first in $A_{rs}$. Empty cuts require no estimate.
Use Lemma~\ref{lem:pr_outer_groups} on these two primes for unshifted
parents. A shifted parent has $A_{ks}>0.5$ and cannot be deleted.
Against such a parent use Lemma~\ref{lem:ang_pair_groups} at the original
interval of that parent with unshifted index $r$. This covers
intersections of two deletions as well.
Property S follows from Lemma~\ref{lem:pr_sw_one}. Localize as in
Lemma~\ref{lem:pr_ang_remove_square}. Thus only equal retained intervals contribute
to a removed product, up to $o(1)$. In particular the center remains orthogonal
to every modified exterior vector. On a matched interval the multiplier is
\[
 \int_{A_{kr}}^{1/2}\frac{\d u}{u(1-u)}\ge m_{kr}
\]
when $A_{kr}<1/2$, by ordering the primes and using $u(1-u)\le1/4$.
For $A_{kr}\ge1/2$ there is no deduction.

Consequently the center square loses at least
$\sum_l m_{k,3191}\ell_l^2\|R_l\|_x^2+o(1)$ before its common normalization.
The exterior square loses at least $\sum_r [c_jm_{kr}]_8 W_{kr}+o(1)$
since the sum of the weighted unmarked prime squares tends to
$\lambda p_*\ge c_j$ by Lemma~\ref{lem:pr_better_terminal}.
The omitted terms agree at all nested levels. Hence the differences
in Lemma~\ref{lem:pr_nest_compare} are unchanged, and the mixed products
between any two levels lose the same amount as each square.
The orthogonality of the increments is preserved and the weights
$t_{v+1}-t_v$ sum to one. This proves both deductions.
Direct substitution of the affine branches on $3191\le r\le k\le3477$
gives $\sum_{k,r}10^8[c_jm_{kr}]_8=6948517540$.
\end{proof}

\begin{definition}[Center on the terminal intervals]\label{def:pr_ang_center_semi}
Put $R:=A'+T'$ and let $R_l$ be its part in interval $l$.
Set $C_i:=\sum_l(1-I_{k,3191})L_i(\ell_l)R_l$.
On unmarked components take $\phi'_b$ equal to $\phi_b$ at a prime
and $G_b:=\phi'_b C_i/(\beta\lambda p_x)$. Use $G_b:=0$ otherwise.
Put $P_b:=\phi_b Z_0/(\sqrt\beta B)$ on $Z_0\ne0$, zero elsewhere,
and $C_b:=\sqrt\beta G_b$.
\end{definition}

\begin{lemma}[Centered comparison]\label{lem:pr_ang_center_step}
With Definition~\ref{def:pr_ang_center_semi} and the $v$ sum empty below $k=3395$,
\[
\begin{aligned}
 -2\sum_i\langle Y_k Z_0\rangle_x
 &\le\beta\sum_r\chi^\flat_{kr}W_{kr}
 +\sum_l\ell_l^\flat\|R_l\|_x^2/(\beta\lambda p_x)\\
 &\quad+\sum_i\langle
  \frac{Z_0^2-2\beta Z_0\sum_b c_b\phi_b G_b}{\beta B}
  \rangle_x+\sum_v d_v\|I_v P\|^2+o(1).
\end{aligned}
\]
\end{lemma}
\begin{proof}
Write $Y_b:=\sum_r y_{kr}\phi_{b,r}V(r)$. Make the omissions of
Lemma~\ref{lem:pr_ang_remove_square} through $k=3364$ and apply the unmarked
deletions of Lemma~\ref{lem:pr_ang_semi_restrict} also at each nested level.
By Lemmas~\ref{lem:pr_positive} and~\ref{lem:pr_last_costs} the quotients are
well defined on the indicated supports. Use $Z_0$ of Definition~\ref{def:pr_slot_share}
in place of $Z$.
The support arguments of Lemmas~\ref{lem:prime_new_outer}
and~\ref{lem:pr_nest_increments} apply unchanged since only the list
multipliers of the same groups change.
The center is orthogonal up to $o(1)$ to all projected exterior vectors,
by disjointness of the retained intervals in Lemmas~\ref{lem:prime_new_means}
and~\ref{lem:pr_ang_semi_restrict}, since only unmarked components have a center.
For $k\ge3395$ apply Lemma~\ref{lem:pr_nest_compare}.
For $k<3395$ use $\|\sqrt\beta Y+P-C\|^2\ge0$ and
Lemmas~\ref{lem:prime_new_outer} and~\ref{lem:pr_ang_remove_square} in the same weighted norm.
The center square uses Lemmas~\ref{lem:prime_new_means} and~\ref{lem:pr_ang_semi_restrict}
with $\sum c_b(\phi'_b)^2=\lambda p_x$ over unmarked terms.
Expanding $\|P-C\|^2$ with $B=\sum_b c_b\phi_b^2$ gives the fraction
in the assertion and completes the estimate.
\end{proof}

\begin{lemma}[Second square]\label{lem:ang_prime_second}
\[
\begin{aligned}
 2\sum_i\langle Y_k Z\rangle_x
 &\ge-\beta\sum_r(\chi^\flat_{kr}+\delta_{kr}^+)W_{kr}-J^{-1}\sum_{k+l>6448}B_{kl}\|U^{(2)}(l)\|_x^2\\
 &\quad-J^{-1}\sum_{l\in\mathcal I_k}D_{kl}^*(1-u_{kl})^2\|U(l)\|_x^2+o(1).
\end{aligned}
\]
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:prime_prefix} and~\ref{def:pr_common}--\ref{def:pr_mom}.
The pieces in $\mathcal J_k$ all belong to row one and $6449\le k+l\le6463$.
Thus only $X_c$ and $X_{ks}^\circ$ have their retained coefficients multiplied
by $1-u_{kl}$ in Definition~\ref{def:pr_overlap_weights}. This is a fixed scalar
on each piece, so all disjointness and diagonal arguments apply to those
weighted pieces. At $l\ge3180$ there is no subdivision and the merged
estimate applies to the weighted sum on each range.

Apply Lemma~\ref{lem:pr_ang_center_step} with Definition~\ref{def:pr_ang_center_semi}.
At primes $Z_0=Z$, $B=\lambda p_x$ and $\beta\sum_b c_b\phi_b G_b=C_i$ with
$L_i(\ell_l)=\ell_l+o(1)$. On squarefree lists $L_i(\ell_l)$ tends
uniformly to $\sum_{d'\mid m_i}\mu(d')(\ell_l-t(d'))_+$ by grouping
its divisors by their common part with $m_i$ and applying the harmonic
sum through $0.3549$. The unmarked factors have the uniform limits
before squaring in Lemma~\ref{lem:pr_positive}. Replace these factors and
$1/B$ by their limits using the bounded rough second moments of
Lemmas~\ref{lem:prime_list} and~\ref{lem:pr_last_pair}, applying the same
harmonic argument at cutoff $0.05$ on the additional cells.
Products of $R$ with mixed groups have
index sum at most $6368$ except for $T'$ with $X^\dagger$.
The shorter products are $o(1)$ by those lemmas and disjointness.

For the pure $R$ contribution to the fraction, every product involving
$A'$ has only its diagonal prime mean by Lemma~\ref{lem:prime_list},
since $6368d<0.52498$. Each $A'$ piece therefore costs
$(1-2\ell_l)\|R_l\|_x^2/(\beta\lambda p_x)+o(1)$, giving numerator
$1-\ell_l-m_{k,3191}\ell_l^2$ after adding its center. On $T'$ use $\pi\le F_+$,
$6378d<T_0$ and Lemmas~\ref{lem:dist_signs}, \ref{lem:ext_prime_signmass}
and~\ref{lem:prime_mean}. The corresponding numerator with center is at most
$1-\ell-m_{k,3191}\ell^2+(1-2\ell)64081\cdot10^{-9}<0.65077-m_{k,3191}\ell^2$.
Lemma~\ref{lem:pr_better_terminal} bounds both charges before the transfer surcharge.

On products of the $X_c$ and $X_{ks}^{\circ}$ replace $B$ by $K$ by Lemma~\ref{lem:pr_positive}
and the bounded rough second moment in Lemma~\ref{lem:prime_list}.
The quotients are continuous on finitely many pieces with affine cuts,
using the prime value at the atom. Row one ends at $3331+3189=s_{180}$,
row two before transfer outside $T'$ at $3364+3179=s_{183}$ and $s_{186}=6566$.
The transfers use only levels $181$--$183$ in row two and $184$--$186$ in row three.
Hence only listed prices occur. Since $6369d<0.52498$, any pair with one
index at most $3179$ has only its diagonal mean by Lemma~\ref{lem:prime_list}.
In row one apply the merged formula of Lemma~\ref{lem:prime_list}
on the mixed square of the last ten intervals since $6378d<T_0$.
By disjointness the diagonal means together cost at most
$\sum_c(D''_{cj}\|X_c^-\|_x^2+D'_{cj}\|X_c^+\|_x^2)/\beta$
by Lemmas~\ref{lem:pr_integer_costs} and~\ref{lem:pr_better_cells}.

Add Lemma~\ref{lem:pr_slot_pay}, restoring the full left side with $Z$.
The terms of $X^+$ are disjoint from the remaining groups and from
one another. Their indices are at most $3179$, so only diagonal means
contribute by Lemmas~\ref{lem:prime_list} and~\ref{lem:pr_last_pair}.
The selection in Definition~\ref{def:pr_slot_usable} adds only finitely many
affine cuts, with all multipliers bounded and continuous on the pieces.
For each such term the two diagonal charges combine by
\[
 \frac{(1-\alpha^+)^2}{K}+\frac{(\alpha^+)^2}{\widetilde\Delta}
 =\frac1{K+\widetilde\Delta},
\]
where the equality follows by substitution, also when $\widetilde\Delta=0$.
Thus Lemmas~\ref{lem:pr_slot_three}, \ref{lem:pr_row_costs} and~\ref{lem:pr_ang_inside_bound} bound the charge
on the row terms by $\sum_s D_{sj}^{+}\|X_{ks}^{\circ}\|_x^2/\beta$.

For $X_c^\dagger$ use the uniform replacement of Lemma~\ref{lem:pr_last_costs}.
Lemmas~\ref{lem:pr_slot_three} and~\ref{lem:pr_slot_last_bound} bound the combined
charge by $\check D_{cj}^\dagger\|X_c^\dagger\|_x^2/\beta$.
Since $T^+\ne0$ requires all lengths at least $0.075$, we have $I_vZ_0=I_vZ$
for $v\le15$. Thus $\|I_vP\|^2=\sum_i\langle I_v Z^2/B\rangle_x/\beta$.
Lemma~\ref{lem:pr_nest_charges} adds at most the increments allowed by
$\widehat D_{kcj}$ in Definition~\ref{def:pr_nest_cost}.

Every term in $Z_k^\star$ has $k+l\le6448$ and $l\le3179$.
It has a disjoint retained interval from every other such term,
from the mixed groups and from the terminal groups. Its list support
lies in the common support for $K>0$ by Definition~\ref{def:pr_layer_lists}.
Its products thus have only the diagonal mean by Lemma~\ref{lem:prime_list},
including in the presence of the center by the same uniform replacements.
By Lemmas~\ref{lem:pr_slot_three} and~\ref{lem:pr_layer_costs} each extra diagonal costs at most
$J^{-1}D_{kl}^*(1-u_{kl})^2\|U(l)\|_x^2$.
Only the original $F_{cj}$ occur in the merged terms, since every pair
containing a shared or refined piece has index sum at most $3179+3189=6368$.

If $\epsilon_k=1$ then $A'$ is empty and $X_{c_*}^+=X^\dagger$.
The uncounted terms for these last ten intervals are precisely those of
Lemma~\ref{lem:pr_transfer_cost} divided by $\beta$, since the $X^\dagger$
diagonal is already included and $C_i=L_iT'$ on the support of $Z$.
Its two charges give the surcharges of Definition~\ref{def:ang_prime_second}.

In row one the tests for each partition combine into a square divided by the positive
$K$. Retain the actual square for odd block counts and the subtracted mean
with reversed sign for even counts. All omitted terms are nonpositive.
At most three ranges meet the last ten intervals since two successive full
widths sum to at least $14$. Cauchy--Schwarz thus costs a factor three.
On $S_0$ each square costs at most $64498\cdot10^{-9}/24$ times its norm squared
up to $o(1)$ by the proof of Lemma~\ref{lem:ang_prime_sign}, and the mass is
at most $417\cdot10^{-9}/24$. Lemma~\ref{lem:pr_correction} therefore bounds
the extra coefficient by $e_c/\beta$ on each such range.
Rounding up as in Definition~\ref{def:ang_prime_second} proves the claim.
\end{proof}

\begin{lemma}[Rectangular comparison]\label{lem:ang_cross_rectangle}
In the following bound use arbitrary fixed real linear combinations
of $U_g,U_b$ and of $V_{o,g},V_{o,b}$ in place of $U,V_o$,
with at least one exceptional coefficient zero.
Then $2[U,V_o]_\pi\ge-(C_U U,U)_x-(C'_V V_o,V_o)_x+o(1)$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:prime_groups} and~\ref{def:prime_prefix}
for the substituted arrays, which remain bounded.
Exterior indices refer to Definition~\ref{def:ang_extra_index}.
Group supports are disjoint and a group of index $r$ retains the upper
length bound $rd$, since each reassignment increases its index.
The lower bound $3190d$ holds on all groups. These bounds suffice
for the smooth replacements. The bilinear replacements are at the
original lengths as in Lemma~\ref{lem:ang_pair_groups}. For $k\le3364$
there are no reassignments within the prefix.
Every required inner by exterior replacement is on restricted pairs
by Definition~\ref{def:extra_balance}, since one coefficient of the
enlarged sets is zero. In particular these are mixed pairs.
Products of inner arrays still use the ordinary outer support on either
one when needed. An inner root above $0.23698$ cannot belong to the
enlarged outer set since its tail at $0.040625$ is at most $0.1975$.
The exterior estimates use the enlarged individual supports, including
when both roots are exceptional. Orthogonality of disjoint intervals
and the square estimates hold unchanged since they use only these
supports, boundedness and disjointness.
Through $k+l=6064$ the prime mean vanishes up to $o(1)$ by disjointness and
Lemmas~\ref{lem:dist_local} and~\ref{lem:prime_mean}, since $6064d<0.4999$.
For each $l\in\mathcal I_k$, $(k+l)d\le(6379+\nu_l)d\le T_{\nu_l}$,
so Lemma~\ref{lem:pr_layer_costs} permits the replacement by $G_{\nu_l j}$
in $Z_k^\star$ by the same disjointness.
On the original row pieces use Lemma~\ref{lem:pr_row_costs} through $sd$.
On a piece assigned at $t_{sh}$ the retained sum is at most
$kd+(t_{sh}-kd)=t_{sh}$, so use Lemma~\ref{lem:pr_ang_inside_bound}.
Since $0<e_h<d$ and $t_{sh}-kd=T_h^+-(s_h+1-l)d$,
all these cuts already occur in the common subdivision of Definition~\ref{def:pr_cut}.
For $X_c$ the sum of the two retained lengths is at most $T_c^+$.
At an original interval this follows from $s_cd\le T_c^+$.
For an added piece it follows from $kd+(T_c^+-kd)=T_c^+$.
The right part keeps its original upper endpoint.
Lemmas~\ref{lem:prime_revised} and~\ref{lem:pr_integer_costs} therefore permit
replacement of $\pi$ by $F'_{cj}$ on $X_c^-$ and $F_{cj}$ on $X_c^+$
against $Y_k$ by the same disjointness.
Lemma~\ref{lem:pr_last_pair} permits $F_{cj}^\dagger$ on $X_c^\dagger$.
The remaining terminal and special groups retain $\pi$.
Before sharing, subdivision and transfers the counts for omitted, layer, mixed, terminal and special pairs
are $783510,107862,18316,4095,1460$ by intersecting each range with
$1\le l\le3189$ for each $k$, assigning $k\ge3332,l\ge3180$ before the mixed ranges.
The $2357$ splits of Definition~\ref{def:pr_cut} follow by summing
$\#\{k:3191\le k\le3477,\ 1\le s_c+1-k\le3179\}$ over $c$.
Before Definition~\ref{def:pr_ang_inside_choice} each left part retains the right index, moves to the preceding index,
or moves from the terminal group to $X_{186}$.
In each of rows two and three, $20$ prefixes transfer $77$ intervals.
Indeed the three successive ranges of $k$ have sizes $(7,6,7)$ and
$(6,7,7)$ respectively, and $s_{c_*}-k-3179$ runs down to one in each.
The transferred intervals stay whole with $(k+l)d\le s_{c_*}d\le T_{c_*}^+$.
All prices are listed since $3331+3189=6520$ and $3364+3179=6543$.

Integer comparison gives $0<\gamma_{3191}\le\cdots\le\gamma_{3477}$.
Thus $\omega_k\ge0$ since both normalizing sums in Definition~\ref{def:ang_prime_alloc}
are positive. Before rounding, this choice multiplies the original ratios
$\omega_k/H_i$ for $0\le i\le69$ and $\omega_k/\beta$ by $1/\sigma_i$ and $1/\sigma_*$
respectively, by cancellation of $N_*$. Thus the two allocations can
vary separately at each prefix. The normalization of the mixed term
below uses their new values on both sides.
We have
\[
\begin{aligned}
 2[U,Y_k]_\pi&\ge-\sum_r a_{kr} W_{kr}-J^{-1}\sum_l \widehat B_{kl}\|U(l)\|_x^2+o(1),\\
 2[U,V-V_{\rm in}]_\pi&\ge-(C_U U,U)_x-(C'_V V,V)_x+o(1).
\end{aligned}
\]
The first step follows by adding Lemmas~\ref{lem:prime_first} and~\ref{lem:ang_prime_second}.
Indeed the two shares restore each $U(l)$ exactly, and for $l\in\mathcal I_k$
we have $B_{kl}u_{kl}^2+D_{kl}^*(1-u_{kl})^2=B_{kl}u_{kl}\le\widehat B_{kl}$
by Definition~\ref{def:pr_sharing}. On each piece of $\mathcal J_k$,
\[
 B_{kl}^{(1)}u_{kl}^2+B_{kl}(1-u_{kl})^2
 =B_{kl}^{(1)}u_{kl}\le\widehat B_{kl}
\]
by Definition~\ref{def:pr_overlap}.
The last step follows by multiplying by $\omega_k$, summing and rounding the inner charges up.
For all $24395$ pairs $(i,r)$ the integer sum $\sum_{i,r}JP_{ir}$ is
$309986267939027540154268$ by Definition~\ref{def:pr_triple_prices}.
Substitution in Definition~\ref{def:ang_prime_harmonic} gives $0<a_{kr}<1.9$
by integer comparison on $3191\le r\le k\le3477$.
Thus the denominators are positive since $a_{kr}\in(0,1.9)$
and $J\omega_{3477}>2$. For every $r$ the unrounded normalization gives
\[
 \sum_{k\ge r}\omega_k y_{kr}=1,\qquad
 \sum_{k\ge r}\omega_k a_{kr}y_{kr}^2
 =1/\sum_{k\ge r}(\omega_k/a_{kr})\le C_V(r).
\]
The identity on the left recovers the mixed coefficient exactly.
The equality on the right follows by cancellation and the inequality by
rounding down in the denominator before rounding the price up.
Thus the charged price on each exterior root is $C'_V$.
It is zero on $V_{\rm in}$. This gives the assertion.
\end{proof}

\begin{lemma}[Unaltered inner comparisons]\label{lem:angular_inner}
The first square and the transfer of shared groups in
Lemmas~\ref{lem:prime_first} and~\ref{lem:pr_transfer_cost}
apply with the arrays and multipliers of the angular data.
\end{lemma}
\begin{proof}
The interior groups, layer endpoints and overlap fractions are unchanged.
The replacements in the first square use the same pair supports or their
restrictions by Definition~\ref{def:ang_dist_support}. For the exceptional terms
of both proofs use the diagonal bounds in the proof of
Lemma~\ref{lem:ang_prime_sign}, in particular the inner factor
$64498\cdot10^{-9}$. No mixed charge evaluated for another weight enters.
For the projected exterior square and its orthogonal increments in
Lemmas~\ref{lem:prime_new_outer} and~\ref{lem:pr_nest_increments}, apply
Lemma~\ref{lem:pr_ang_outer_mean} on the modified singletons.
Omit the later tests of Definition~\ref{def:pr_later_test} throughout.
On the four restricted pieces at $6466$, $1-2a$ is still at least
the minimum for the original row.
The identities on the remaining components and the comparison in
Lemma~\ref{lem:pr_nest_compare} use the same one-site multipliers.
Apply Lemma~\ref{lem:pr_ang_slot_ext} for the extra slots of Lemma~\ref{lem:pr_slot_pay}.
\end{proof}

\begin{lemma}[Completion of the missing product]\label{lem:ang_cross_complete}
For the full arrays,
\[
 2[U,V_o]_\pi\ge-(C_U U,U)_x-(C'_V V_o,V_o)_x
 -2\Lambda_U\Lambda_V+2[U_b,V_{o,b}]_\pi+o(1).
\]
\end{lemma}
\begin{proof}
Pass to a subsequence where all four prices of the component squares
and all prime products have limits. These quantities are bounded by
the fixed prices, bounded insertions and Lemma~\ref{lem:ang_cross_upper}.
In the order $g,b$ on each side divide each of the three known limiting
prime products by the square roots of the two limiting prices.
If either price is zero the corresponding product vanishes by scaling that side in
Lemma~\ref{lem:ang_cross_rectangle}. Use zero for such quotients.
Write $a,b$ for the normalized first row and $a,c$ for the first column.
Applying that lemma to every fixed linear combination and minimizing
over the scalar on the opposite side gives $a^2+b^2\le1$ and $a^2+c^2\le1$.
Here the two prices on each side add on disjoint supports.

For $h:=\sqrt{1-a^2}>0$ the matrix
\[
 \begin{pmatrix}1&0\\0&c/h\end{pmatrix}
 \begin{pmatrix}a&h\\h&-a\end{pmatrix}
 \begin{pmatrix}1&0\\0&b/h\end{pmatrix}
\]
is a contraction with these entries since the middle factor is orthogonal
and the other two have norm at most one. For $h=0$ take the diagonal
matrix with entries $a,0$.
Pair the vectors of square roots of the two prices on the two sides
through this contraction. Twice the result is at least minus the sum
of all four prices by Cauchy--Schwarz and the arithmetic mean inequality.
Removing the completed entry costs at most twice the product of the
two exceptional square roots. Restore the actual exceptional term.
This holds on every such subsequence, proving the assertion.
\end{proof}

\begin{definition}[Prices before deletion]\label{def:ang_retained_prices}
For $C=U,V$ take $(E_C,a_C):=(X,0.1635),(Y,0.1995)$ respectively.
Write $j$ for the interval of the full total. Put
\[
 \begin{aligned}
 B_{Cj}&:=\max_{0\le s<jd} C_C(s)(E_C-s)_+,\\
 W_{Cj}&:=0.32432(32(E_C-(j-1)d+10^{-6})+7(jd-a_C)).
 \end{aligned}
\]
Here $C_C(s)$ is the price in Definition~\ref{def:ang_cost}.
\end{definition}

\begin{definition}[Additional price before deletion]\label{def:ang_shift_price}
For $3191\le j\le3455$ put
\[
 G_j:=\frac{3(jd-a_V)}{32}
 +\max_{3191\le r\le j}(C_V(i(r))(3456-r)d-3(j-r-1)_+d)_+ .
\]
Use the index in Definition~\ref{def:ang_extra_index} and put $G_j:=0$ elsewhere.
\end{definition}

\begin{lemma}[Deletion with a variable weight]\label{lem:ang_shift_price}
For $C=U,V$ the squared norm of $C_b$ is bounded up to $o(1)$ by the
full mass of $P_C^2$ weighted by $W_{Cj}$ on contributing roots.
For $(C_C C_b,C_b)_x$ use $32B_{Cj}$ instead.
For $((C'_V-C_V)V,V)_x$ use $32G_j$ on full roots contributing
to shifted exterior roots only.
\end{lemma}
\begin{proof}
Write $E:=E_C$, $a:=a_C$. At full total $s$ consider only deletions
contributing to the indicated restricted array. For $U_b$ each preserves
the same two primes of lengths above $0.04741$ with sum exceeding
$0.1635$ by Definitions~\ref{def:cross_exception} and~\ref{def:extra_balance}.
A third length at least $0.0465$ would violate the finer inner test there.
For $V_b$ the preserved primes above $0.040625$ total at least
$0.1995$ by Lemma~\ref{lem:outer_two} and Definition~\ref{def:extra_balance}.
Any additional length at least $0.0405$ violates the finer outer test there.
These tests hold on contributing roots by Definition~\ref{def:ang_insert}.
Thus at most $32$ sites may be deleted and the sum of their lengths is at most $s-a$.

Write $t$ for the retained total and $z:=s-t$ for the deleted length.
In Cauchy--Schwarz for insertion at $t$ take the weight
$0.32432(E-t+6z+10^{-6})$. The reciprocal sum is at most $1+o(1)$
uniformly by Lemma~\ref{lem:ext_mask_coordinate}, since
\[
 \int_0^{E-t}\frac{\d z}{E-t+6z+10^{-6}}\le\frac{\log 7}6<0.32432,
\]
where the first step follows by integration and the second from
the logarithm series at $3/4$ through degree $99$ with the geometric remainder.
The fixed positive offset permits uniform partial summation.
On the full root the sum of weights is bounded by $W_{Cj}$ since
$E-t+6z=E-s+7z$. With unit weights the insertion mass is at most
$E-t+o(1)$, giving $32B_{Cj}$ after inserting the price.

For shifted exterior roots each contributing full root has total below
$3455d$ by Lemma~\ref{lem:ang_prime_support}. In original interval $r$
the insertion mass is at most $(3456-r)d+o(1)$.
Charge the entire new price. Each such deletion has
$z\ge(j-r-1)_+d$ and $3191\le r\le j$, so subtracting $3z$
leaves at most the maximum in Definition~\ref{def:ang_shift_price}
up to $o(1)$. Restoring all subtractions costs at most $3(jd-a_V)$.
This proves the third bound.
\end{proof}

\begin{lemma}[Prime bound]\label{lem:ang_prime}
With Definition~\ref{def:ang_prime_charged}, $Q_\pi(U,V)\ge Q_c(U,V)-0.00000202399+o(1)$.
\end{lemma}
\begin{proof}
Put $p_R:=5.909\cdot10^{-9}$. By Lemmas~\ref{lem:ang_shift_price} and~\ref{lem:ang_cross_mass},
\[
 \begin{aligned}
 \|U_b\|_x^2&\le183.904\cdot10^{-9}+o(1),&
 \|V_b\|_x^2&\le836.495\cdot10^{-9}+o(1),\\
 \Lambda_U^2&\le32(4.076)10^{-9}+o(1),&
 \Lambda_V^2&\le32(21.033\cdot10^{-9}+p_R)+o(1).
 \end{aligned}
\]
Indeed all shifted exterior roots lie in the enlarged outer set.
The extra price on these roots gives
$(C'_V V,V)_x\le(C_V V,V)_x+32p_R+o(1)$.
The $E'_0$ bounds for $U_{h,b},V_{h,b}$ are respectively
$64498\cdot10^{-9}$ and $8899\cdot10^{-9}$ times the corresponding
squared norms up to $o(1)$ by the proof of Lemma~\ref{lem:ang_prime_sign}.
The same cutoffs and length bounds apply on the restricted supports.

Put $H:=1.469+10^{-9}\sqrt{64498\cdot8899}$.
We have
\[
\begin{aligned}
 &Q_c(U,V)-Q_\pi(U,V)\\
 &\le 0.00000001187+32p_R+2\Lambda_U\Lambda_V
     -2[U_b,V_b]_\pi+2[U_{h,b},V_{h,b}]_{E'_0}+o(1)\\
 &\le 0.00000001187+32p_R+2H\sqrt{183.904}\sqrt{836.495}\cdot10^{-9}\\
 &\qquad +64\sqrt{4.076}\sqrt{21.033+5.909}\cdot10^{-9}+o(1)\\
 &<0.00000202399+o(1),
\end{aligned}
\]
where the first step adds Lemmas~\ref{lem:ang_prime_sign} and~\ref{lem:ang_cross_complete},
the second uses Lemma~\ref{lem:ang_exceptional_gram} for $\pi$
and Cauchy--Schwarz for $E'_0$ with the bounds above, and the third
rounds the square roots up in units of $10^{-19}$.
The term beyond $0.00000001187$ is less than $2012.118$ billionths.
\end{proof}

\subsection{Deletions and numerical bounds}\label{sec:ang_deletion}

\begin{definition}[Weights for deletions]\label{def:ang_deletion_weight}
On a failure of the coarse rounded test of Definition~\ref{def:ang_round} take the first failing index $j$
for the applicable range. Let $m_i$ be the mark of site $i$ at $y_j$
in Definition~\ref{def:ext_mask_rounded} and put
$w_i:=33(10+m_i)/(330+B_{j-1})$. On all remaining roots put $w_i:=1$.
\end{definition}

\begin{definition}[Discarded masses]\label{def:ang_mass}
Let $v_*,u_*,f_*$ be the limiting squared norms of $T_V,T_U,T_V-T_U$ under $\mu_{x,33}$
in Definition~\ref{def:ang_roots}. For a retained array $R$ let $\Pi_b(R)$ be the limiting
integral over $\mathcal R\cap\{s\le b\}$ of $\sum_i R_i(\mathbf r_{\ne i})^2/w_i$ under the same measure.
\end{definition}

\begin{definition}[Projections]\label{def:ang_projections}
Using Definitions~\ref{def:ang_cost}, \ref{def:ang_insert} and~\ref{def:ang_mass}, put
$p_*:=\Pi_Y(\widetilde U-C_V\widetilde V)$ and $q_*:=\Pi_X(\widetilde V-(1+C_U)\widetilde U)$.
\end{definition}

\begin{definition}[Two further projections]\label{def:ang_cross}
Put $R:=\begin{pmatrix}1&0\\1&-1\end{pmatrix}$,
and denote by $H_*,T_*,T_*^\top,Z_*$ in reading order the blocks of
$\operatorname{diag}(R,R)^\top C\operatorname{diag}(R,R)$,
where $C$ is the four by four update of Definition~\ref{def:ang_aux}.
For each deletion $i$ take the two entries of
$T_*^\top\mathcal I_i\mathbf F+Z_*\mathcal I_i\mathbf G$.
Let $p',q'$ be $\Pi_Y$ of the first array and $\Pi_X$ of the second.
\end{definition}

\begin{definition}[Change before exclusions]\label{def:ang_change}
For columns $f,g$ put $\mathcal H(f,g):=f^\top H_*f+2f^\top T_*g+g^\top Z_*g$. Set
\[
 d_G:=\lim_x\int\mathcal H(\mathbf F,\mathbf G)\d\mu_{x,33},\quad
 n_G:=\lim_x\sum_i\int\mathcal H(\mathcal I_i\mathbf F,\mathcal I_i\mathbf G)\d\mu_{x,32}.
\]
\end{definition}

\begin{lemma}[Unrestricted comparison]\label{lem:ang_charged_value}
The changes satisfy $d_G<-0.00526674830$ and $n_G>-0.00518886781$.
The limiting squared norms of
$\widetilde U,\widetilde V,\widetilde U$ on the three respective ranges of
Definition~\ref{def:ang_prime_tail} are bounded respectively by $0.01908075$, $0.03609820$ and $0.00000019492$ with strict inequalities.
\end{lemma}
\begin{proof}
For a component $B$ of $\mathbf F,\mathbf G,\mathbf P$ use its affine
rows $A_i^B$ from Definitions~\ref{def:ang_profile} and~\ref{def:dhl33_adjust}.
On each open knot interval apply the indicated matrix to the two original
rows, keeping the two one-sided values at a jump separate. Put
$E_i^B(s):=\int_0^Y A_i^B(s+t)P_i(t)\rho(t)\d t$.
The limiting full inner product of $B,B'$ is
$\sum_{i,j}\int_0^Y A_i^B A_j^{B'}g_{ij,33}$ by convolution.
By Lemma~\ref{lem:ext_mask_coordinate}, the limiting inner product of unrestricted insertions $B,B'$
on an interval $I$ is $33\sum_{i,j}\int_I E_i^B E_j^{B'}g_{ij,32}$.
Indeed the two insertions are independent given the $32$ retained lengths.
By Lemma~\ref{lem:dhl33_bare} the collision error is $O(\sum_{p>w}(p-1)^{-2})=o(1)$.
The capped distribution functions converge uniformly since the limit is continuous,
and the translated interpolants have bounded variation uniformly in $s$.

For Definition~\ref{def:ext_mask_spec} take $n=32,33$, $M_1:=6400$, $N_1:=32768$,
$R_0:=0.0012$, $\theta:=d/(2R_0)$ and $r_0:=e^{-147T}$.
For $|m|\le M_1$ integrate to $2T$ on panels of width $T/16384$, cutting also
at $a$, by the $32$-node Gauss rule with outward intervals.
Write $\alpha:=T/(32768R_0)$ and $\kappa:=147+2\pi M_1/T$.
The absolute error per coefficient, apart from rounding, is at most
\[
 1.06 e^{-294T}+4T\cdot4(2000)^2 e^{\kappa R_0}\alpha^{64}/(1-\alpha)<10^{-72},
\]
where the first term follows from Lemma~\ref{lem:ang_coord_var} and the second
from Taylor expansion on the midpoint disk of radius $R_0$ and exactness through
degree $63$. Indeed on each disk the relevant branch of $\rho$ has modulus
below $4$ and $|P_i|<2000$ by Lemma~\ref{lem:ang_coord}.
The tail of the Taylor series costs its uniform bound once in the integral
and once in the positive quadrature. One may group the nodes of equal offset
on the uncut mesh by the discrete Fourier transform, omitting the cut panel
and adding its two parts separately.

The periodization of $e^{-147s}g_{ij,n}(s)$ has Fourier coefficients $b_m^n/T$.
Truncate at $|m|\le M_1$ and interpolate on the $N_1$-point periodic grid with the $16$ nearest nodes on each side. Let $E_n$ be the error in $g_{ij,n}$ after restoring $e^{147s}$ on $[0,Y]$.
We have
\[
 |E_n|\le 900(1.06)^{n-1}\frac{r_0}{1-r_0}
 +\frac{e^{147Y}}T(
 \frac{2M_1}{n-1}(\frac{1820T}{2\pi M_1})^n
 +33\sum_{|m|\le M_1}|b_m|^n(\pi|m|/N_1)^{32})<10^{-29}.
\]
The first step uses Lemma~\ref{lem:ang_coord_var}.
Use the sup norm of one factor and the integral norms of the others for translates.
For omitted frequencies integrate $t^{-n}$ from $M_1$ to infinity.
For interpolation the product of node distances in mesh units divided by $32!$
is at most $(16!)^2/32!\le33/2^{32}$.
The last step follows by outward interval summation for both powers and all $91$ unordered pairs.

Split the $3477$ intervals at the $2357$ cuts of Definition~\ref{def:pr_cut},
the knots, their translates by $-a$ and $0.2133$.
The one-sided knot moduli are below $11$ and the changes within each piece below $3.3$.
On disks of radius $R_0$ about panel midpoints the affine pieces have modulus
below $20$. To continue $E_i^B$ integrate in $s+t$ along the real knot intervals
and move the lower endpoints $s,s+a$ by straight segments.
The factor $P_i$ has modulus below $2000$, the logarithm below $2$ and
each path length below $0.29$, giving $|E_i^B|<40000$.
The finite transform has modulus below $10^{16}$ by summing
$|b_m|^ne^{147(Y+R_0)+2\pi|m|R_0/T}/T$.
At real nodes use Lemma~\ref{lem:ang_coord_prim}. The real bound
$|E_i^B|\le11\sqrt{1.04Y}<11$ follows from Lemma~\ref{lem:ang_coord}
by Cauchy--Schwarz. Evaluate $E_i^B$ by pairing the first primitive with the left minus right jumps and the second with the right minus left slope changes at arguments $t_j-s$, zero for negative arguments. This follows by integrating each affine piece twice by parts. With $20$ Gauss nodes per panel,
the error per basic product per interval is below
\[
 66\cdot169d(121\cdot10^{-29}+23\cdot5900\cdot 3.5\cdot10^{-30}
 +2(40000)^2 10^{16}\theta^{40}/(1-\theta))<10^{-24},
\]
where the first term follows from interpolation, the second from the primitive
errors and the third from exactness through degree $39$.
Indeed each density is bounded by $900(1.06)^{32}<5900$
by successive convolution and Lemma~\ref{lem:ang_coord_var}.
The error in each $E_i^B$ is below
$210(11\cdot 3\cdot10^{-35}+(3.3/0.002)8\cdot10^{-36})<3.5\cdot10^{-30}$
by taking both endpoints of each knot interval in Lemma~\ref{lem:ang_coord_prim}.
Add this allowance at both ends and round outward in units of $10^{-26}$.
Summing on the three indicated ranges for $P_U,P_V,P_U$ gives upper sums
$0.01908074252,0.03609819160,0.000000194918$, respectively.
Contracting the full and inserted products with $H_*,2T_*,Z_*$ as in
Definition~\ref{def:ang_change} gives
\[
 -0.00526674831<d_G<-0.00526674830,\qquad
 -0.00518886781<n_G<-0.00518886780 .
\]
\end{proof}

\begin{lemma}[Charged comparison]\label{lem:ang_charges}
We have $\lim_x Q_c(\widetilde U,\widetilde V)>0.56428946835$.
The prices satisfy $C_U(s)(X-s)_+<0.017320$ and $C_V(s)(Y-s)_+<0.017104$.
\end{lemma}
\begin{proof}
Use the interval products in Lemma~\ref{lem:ang_charged_value} for $P_U,P_V$.
Twice the mixed lower sum exceeds $1.23402991181$.
The inner square upper sum is below $0.66475687878$.
Multiplying the square upper endpoints by $C_U,C_V$ and summing
costs less than $0.00249159742$ and $0.00249196726$, respectively.
In units of $1/J$, the $5547$ inner prices through interval $3190$,
including the zero prices, sum to $505313709553847158702032$.
The $287$ outer prices sum to $77635587729919574980482$ in the same units.
These integers follow by summing Definition~\ref{def:ang_cost} once per interval
on the grid of Definition~\ref{def:pr_cut}, taking the minimum in
Definition~\ref{def:pr_ang_inside_choice} on each piece before forming the prices.
At the left endpoint $s$ of each interval multiply its price by
$(X-s)_+$ or $(Y-s)_+$ respectively. The maxima are below
$0.01731901$ and $0.01710385$, respectively, by integer comparison.
These bound the products throughout the intervals since the prices are
constant and nonnegative there.
Subtract the three upper sums from the mixed lower sum in
Definition~\ref{def:ang_prime_charged}.
\end{proof}

\begin{lemma}[Weighted deletion]\label{lem:ang_weighted_lift}
We have $\sum_i w_i\le33$. For $C=V,U$ and $b=Y,X$, respectively,
the limiting absolute pairing of $\widetilde C-C$ with a corresponding
retained row $R$ is at most $\sqrt{33\delta_C\Pi_b(R)}$, where
$\delta_V:=v_*$ and $\delta_U:=u_*$.
\end{lemma}
\begin{proof}
At the first failure the sum of marks lies in $I_j$ by monotonicity.
For $j=0$ use $15Y/(14\epsilon)<615$ since every marked prime has length
at least $14\epsilon$. Thus Definition~\ref{def:ang_deletion_weight}
gives the asserted sum bound, also when only the low test fails.
We have $\mathcal R'\subseteq\mathcal R$ since each fine threshold interval
lies in a coarse one. Its left endpoint omits no fewer small primes,
its upward rounding of lengths only decreases since $\epsilon=4\epsilon'$,
and its unrounded cutoff at the right endpoint is at least the coarse cutoff
before rounding. The increase of $b$ at a long prime also preserves this inclusion.
Lift the insertion in Definition~\ref{def:ang_insert} to the full measure.
Since $\mathcal R'\subseteq\mathcal R$, at deletion $i$ the two factors are $\sqrt{w_i}T_C$ and
$\ind_{\mathcal R}\ind_{s\le b}R_i/\sqrt{w_i}$. Cauchy--Schwarz on the sum
of the $33$ integrals gives the bound. The limits follow from
Lemmas~\ref{lem:ext_split} and~\ref{lem:dhl33_bare} since the marks introduce
only finitely many additional cuts in the prime lengths. For the projections replace each insertion of $B$ by its rows $E^B$ from the proof of
Lemma~\ref{lem:ang_charged_value}. This follows from the uniform
convergence and collision estimate in
Lemma~\ref{lem:ang_charged_value}, since $1/w_i\le945/330$.
\end{proof}

\begin{lemma}[Low failures on full roots]\label{lem:ang_low_full}
On failures of Definition~\ref{def:ext_smalltest}, the limiting full squares
of $F_V,F_U,F_V-F_U$ are bounded in billionths by $4.76,1.79,4.99$.
\end{lemma}
\begin{proof}
For a violation at $y'\in[y,27y/25]$ with $y$ from Definition~\ref{def:ext_mask_low},
write $u,t$ for the lengths below and at least $y$ in a coordinate.
On the $32$ sites left by the failing deletion,
$\sum u<1.62y$ and $\sum t>0.239258-1.62y$ by Definition~\ref{def:ext_smalltest}.

After removing the upper prime cap in Lemma~\ref{lem:ext_split}, the list length
has an atom of mass one at zero and density $g_y(t)$ for $t\ge y$.
Distinguishing one prime with weight its length gives
$t g_y(t)=1+\int_y^{t-y}g_y(r)\d r$ with empty integrals zero.
Through $2y$ this gives $g_y(t)=1/t$. Put $z:=t/y$. For $2\le z\le3$ we get
$y g_y(t)=(1+\log(z-1))/z\le0.568$ since the maximum over $z>1$ of
$1+\log(z-1)-0.568z$ is $-\log(0.568)-0.568<0$.
The last sign follows by taking the exponential series through degree five.
For $t\ge3y$ induction in intervals of length $y$ gives
$t g_y(t)\le1+\log 2+0.568(t/y-3)\le0.568t/y$.
Put $r_0:=e^{-1}$ and
\[
 \Phi_i(t):=(1-r_0)\sum_{j=0}^2 r_0^jP_i(t+jy/15)^2+r_0^3P_i(t+y/5)^2 .
\]
For $u+t\le Y$ an upper integral for $e^{-15u/y+16t}P_i(u+t)^2$ is
\[
 M_i':=\int_0^Y e^{-15u/y}P_i(u)^2\d u+
 \frac1{15}\int_y^Y e^{16t}\max(y/t,0.568)\Phi_i(t)\d t.
\]
The atom gives the first term since $\rho_y\le1$. For the rest split $u$
at $y/15,2y/15,y/5$. Bound $P_i(t+u)^2$ on each nonempty piece by its
left value and integrate the exponential over the whole piece, extending
the last to infinity. The four masses divided by $y/15$ give the displayed
weights. For a left endpoint beyond $Y-t$ use the nonnegative square from
the same formula for $P_i$ continued past $Y$.

Use the absolute knot maxima $b_i$ of the corresponding affine rows,
including both one-sided values. The triangle inequality in the weighted
square norm and Lemma~\ref{lem:ang_coord} on the omitted site give
\[
 33\sum_y e^{24.3-16(0.239258-1.62y)}1.04(\sum_i b_i(M_i')^{16})^2
\]
as an upper bound, with the factor $33$ for the choices of deletion.
For the first integral use left values of $P_i^2$ on $1000$ steps of length $y/1500$,
integrate the exponential exactly and add $900ye^{-10}/15$.
For the second take full steps of ratio $1.005$ from $y$ until reaching $Y$,
using left values for decreasing factors and right values for the exponential.
Outward addition at $160$ bits gives upper sums in billionths of
$4.75622,1.78191,4.98968$.
\end{proof}

\begin{definition}[Price limits]\label{def:ang_icap}
For $1\le l\le3190$ let $\bar C_U(l)$ be the largest price of
Definition~\ref{def:ang_cost} among the pieces of interval $l$.
For $3191\le r\le3477$ put $\bar C_V(r):=C_V(r)$.
Extend both limits by zero outside the respective intervals.
\end{definition}

\begin{definition}[Five projection rows]\label{def:dhl33_proj5}
Use the four rows of Definitions~\ref{def:ang_projections} and~\ref{def:ang_cross}
in order with the corresponding $E^B$ in place of each insertion
and $\bar C_U,\bar C_V$ as prices. Append the row
$\ind_{\bar C_U>0}(E^{P_V}-E^{P_U})$. Use $b=Y$ for rows one and three,
$b=X$ for the others in Definition~\ref{def:ang_mass}.
\end{definition}

\begin{lemma}[Reduction to five rows]\label{lem:ang_five}
For $0\le C_U\le\bar C_U$ and $0\le C_V\le\bar C_V$ the projections
$p_*,q_*,p',q'$ are bounded by the respective first four projections of
Definition~\ref{def:dhl33_proj5}, adding the fifth to the second.
\end{lemma}
\begin{proof}
On the support of $\bar C_V$ the retained total exceeds $X$,
so the insertion of $U$ vanishes. Hence the first square increases
with the outer price. The second square is convex in the inner price.
When $\bar C_U>0$ its maximum is at an endpoint, and is therefore at
most the sum of the two endpoint squares. The other rows are unchanged.
\end{proof}

\begin{lemma}[Low projected failures]\label{lem:ang_low_mass}
On failures of the low test alone, the five projections of
Definition~\ref{def:dhl33_proj5} are bounded in billionths by
$45.933,11.057,1.042,0.053,0.701$.
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:ang_low_full}. Take $M_i^0$ given
by the formula for $M_i'$ with $16$ replaced by zero in the exponential.
For each of the five rows use component bounds $b_i$ in units of $0.01$ as follows.
\[
\begin{array}{rrrrrrrrrrrrr}
140&60&59&58&74&169&84&209&96&335&280&306&128\\
29&24&44&36&25&25&40&33&31&45&132&163&33\\
29&4&29&12&9&17&7&21&15&38&44&38&19\\
10&2&8&2&2&4&7&3&4&9&6&10&13\\
28&4&23&7&2&10&13&12&10&24&30&39&30
\end{array}
\]
To verify the bounds use the $20$ Gauss nodes on each panel of
Lemma~\ref{lem:ang_charged_value}. The distance to a node is below
$0.0385d$ by the roots of the Legendre polynomial.
Each $E_i^C$ has Lipschitz constant at most $2\cdot30\cdot11$ by translating the
decreasing kernel extended by zero, whose total variation is at most $60$.
For each panel take component maxima at its nodes, adding
$0.002178$ times $1+\bar C_V,2+\bar C_U,1,1,2$ respectively.
Indeed $0.0385d\cdot660<0.002178$ and the two radial rows of
$(A^V,A^U)T_*+(A^{G_V},A^{G_U})Z_*$ have moduli below $11$ on each
affine piece by their endpoint values. The translated kernel is common to both summands for a fixed $i$.

Put $R_a:=\sum_i b_i(M_i^0)^a$. The projection on low failures alone is bounded by
\[
 33\sum_y e^{24.3}(YR_{16}^2+32(1.04)(y+Y)R_{15.5}^2/15).
\]
Indeed $w_i=1$ here. Use just $\sum u<1.62y$ on the $32$ sites left by the
failing deletion. A projection omitting the same site costs $Y$ there.
Each of the other $32$ projections has one untilted site of cost at most
$1.04$, one tilted mass of cost at most $(y+Y)/15$ by Lemma~\ref{lem:ext_mask_tilt}
and $31$ tilted profile factors. Apply the triangle inequality in the weighted
square norm. Summing as in Lemma~\ref{lem:ang_low_full} gives the bounds.
\end{proof}

\begin{definition}[Subdivision of a prime interval]\label{def:dhl33_bin_shift}
Use $m,k,r,b_{mk},\omega,\nu,\tau$ of Definition~\ref{def:ext_mask_marked}.
Put $\delta:=\epsilon/8$ and $a_{kh}:=[z^h](0.16+0.12\sum_{l=1}^7z^l)^k$.
For each row pair form $Z'_p(m)$ by replacing each summand of $Z_p(m)$ in
Definition~\ref{def:ext_mask_z} by the sum over $0\le h\le7k$ with
$r$ replaced by $r+h\delta$ and $b_{mk}$ by $b_{mk}a_{kh}e^{-\nu h\delta}$.
Omit starts at or beyond $0.287$.
\end{definition}

\begin{lemma}[Density after subdivision]\label{lem:dhl33_bin_shift}
For a coordinate of mark $m$ its limiting length measure through $Y$ is bounded by
$\sum_{k,h}\beta_{mk}a_{kh}\ind_{t\ge r+h\delta}\d t$.
The bound on $\sum_m|Z_p(m)|$ in Lemma~\ref{lem:ext_mask_l1} holds also for $Z'_p$.
\end{lemma}
\begin{proof}
Complete the last prime bin before applying Lemma~\ref{lem:ext_split}.
In a bin $((l-1)\epsilon,l\epsilon]$, $l\ge15$, each eighth has at least $0.12$
of the logarithmic mass. Indeed its mass is at least $1/(8l)$, and
$l\log(l/(l-1))\le15\log(15/14)<1/0.96$ by differentiation and the logarithm series.
Move $0.12$ of the total mass of the bin from each eighth to its left endpoint
and the remaining $0.04$ to the left endpoint of the bin.
This only decreases each length. After bounding the residual density by one,
a list contributes its mass times the indicator that its sum is at most $t$.
The moved lengths thus give an upper bound. Multiplication of the $k$ independent
bin polynomials proves the assertion, including the empty list.

For the transform, integration by parts at a start $r'$ costs at most
$2P_i(r')P_{i'}(r')/(|p|\omega)$ for $p\ne0$ by monotonicity.
The bound decreases as the start increases, and the new coefficients for
fixed $m,k$ sum to at most $b_{mk}$. The estimate
$\sum_{m,k} b_{mk}P_i(r)^2<750$ follows by expanding the powers in
Definition~\ref{def:ext_mask_rounded} at $j=0$ up to $15k\le615$.
Indeed, omitting the shorter bins only decreases the coefficients.
For $j=0$ start with $\beta_{m0}=\ind_{m=0}$ and take negative subscripts as zero.
Multiplication by the bin polynomial gives
\[
 (k+1)\beta_{m,k+1}=\sum_{l=15}^{297}\log(l/(l-1))\beta_{m-l,k}.
\]
Summing with $r<0.287$ and the factors of Definition~\ref{def:ang_coord}
at $192$ bits with outward rounding gives a maximum below $699.111$.
Cauchy--Schwarz in $m,k$ gives $1500/(|p|\omega)$.
\end{proof}

\begin{lemma}[Length available at a deletion]\label{lem:ang_window}
Put $f(u):=0.016+0.37\cos^{32}(\pi(u-0.007)/\tau)$.
For every real $u$ we have $u_+\le e^{\nu u} f(u)/\nu$.
\end{lemma}
\begin{proof}
For $u\le0$ use positivity. For $u\ge0.05$ the function $\nu u e^{-\nu u}$
decreases from below $0.002$. On $[0,0.05]$ use the $5000$ intervals
$[j,j+1]/10^5$, $0\le j<5000$. Set $t:=\nu j/10^5$ and
$v:=22\max(|j-700|,|j-699|)/(7\cdot16000)$.
On each interval $v<1$ bounds the absolute cosine argument by $\pi<22/7$.
Direct rational comparison gives
\[
 0.016+0.37(1-v^2/2+v^4/24-v^6/720)^{32}
 -\frac{t+0.00177}{\sum_{i=0}^{40}t^i/i!}>0.0022.
\]
The alternating series bounds the cosine from below and the exponential
partial sum bounds $e^t$ from below. This proves the claim.
\end{proof}

\begin{definition}[Omitted coordinate]\label{def:dhl33_omit}
For $E=X,Y$ and index $j$ use the inner and outer cutoffs respectively.
With $s$ the retained total, put
\[
 W_{E,j}(m,s):=\frac{330+B_{j-1}}{330+33m}
 \sum_k\frac{b_{mk}}\nu f(E-s-r)
\]
with the unshifted $r$ and ranges of Definition~\ref{def:ext_mask_marked}.
\end{definition}

\begin{definition}[Marked series]\label{def:dhl33_mark_sum}
For the coarse rounded test of Definition~\ref{def:ang_round}, at each $j$ write $Z'_p:=\sum_m Z'_p(m)z^m$. Set $V_{33}:=1$ and
$V_{32}:=\sum_m W_{E,j}(m,s)z^m$. For each row pair and $n\in\{32,33\}$ put
\[
 K_{n,E}(s):=\frac1\tau\sum_{p\in\mathbb Z}e^{\mathrm i p\omega s}
 \sum_{j=0}^{27}\sum_{m\in I_j}e^{\nu(E-m\epsilon)}[z^m](Z'_p)^n V_n ,
\]
where coefficient extraction is modulo $z^{1024}-1$.
\end{definition}

\begin{lemma}[Rounded failures]\label{lem:ang_rounded_lift}
For a profile or projection row $b$ set $J_X:=(0.2133,X]$,
$J_Y:=(X,Y]$. The contribution on rounded failures is at most
$\sum_E\int_{J_E}e^{\nu(s-E)}b^\top K_{33,E}(s)b\d s$ for a full square and
$33\sum_E\int_0^E b^\top K_{32,E}(s)b\d s$ for a projection.
For the second, fourth and fifth projections retain only $E=X$.
\end{lemma}
\begin{proof}
Split at the first rounded failure as in Lemma~\ref{lem:ang_weighted_lift}.
Apply Lemma~\ref{lem:dhl33_bin_shift} to the nonnegative square before expanding
in the rows, and tilt a coordinate of length $t$ and mark $m$ by
$e^{-\nu(t-m\epsilon)}$. Its transform is $Z'_p(m)$.
Products give the convolution of the length densities, with marks added.
At fixed lengths each row-pair matrix is a nonnegative multiple of an outer
product. Thus all translates added by periodizing lengths modulo $\tau$ and
marks modulo $1024$ contribute nonnegative squares. Fourier inversion is
absolute by Lemma~\ref{lem:dhl33_bin_shift}. For full squares the restoring
factor is $e^{\nu(s-m\epsilon)}$ for total mark $m$.

For the omitted coordinate of mark $m_i$ use Lemma~\ref{lem:ext_mask_majorant}.
Its available length is at most $(E-s-r)_+$ at the unshifted start
$r=(m_i-k)\epsilon$. Apply Lemma~\ref{lem:ang_window}. For total mark $m$
the two exponential factors combine as
\[
 e^{\nu(s-(m-m_i)\epsilon)} e^{\nu(E-s-r)}
 =e^{\nu(E-m\epsilon)} e^{\nu k\epsilon}.
\]
The first factor on the left undoes the tilt on the retained sites.
The factor $1/w_i$ gives precisely the prefactor in Definition~\ref{def:dhl33_omit}.
The omitted polynomial is nonnegative coefficientwise for real $s$, so
periodization again gives an upper bound. Summing the $33$ choices proves the claim.
\end{proof}

\begin{lemma}[Finite weighted comparisons]\label{lem:ang_projection}
For prices as in Lemma~\ref{lem:ang_five}, in billionths
\[
 (p_*,q_*,p',q')\le(3075,583,588,52)
\]
componentwise. Also $C_U(s)(X-s)_+<0.017320$ and $C_V(s)(Y-s)_+<0.017104$.
\end{lemma}
\begin{proof}
The two price maxima with the length factors are below $0.01731901$ and
$0.01710385$ respectively by integer division at the left endpoints in
Definition~\ref{def:ang_icap}. Both price
limits are below $210$.
Use Lemma~\ref{lem:ang_rounded_lift}. Truncate the index $p$ at $|p|\le256$
before expanding $f$. For one entry of $K_{n,E}$ the omitted tail is at most
\[
 \frac{2\cdot28\cdot160e^{0.087\nu}}\tau
 \frac{256}{n-1}(\frac{1500}{256\omega})^n
 (\frac{945}{330}\frac{27}{177}\cdot0.386)^{33-n}<1.4\cdot10^{-15},
\]
where the factors use $|I_j|\le160$, $E-m\epsilon<0.087$, the integral bound
for $\sum_{p>256}p^{-n}$, Lemma~\ref{lem:dhl33_bin_shift} and the bound on
$\sum_m W(m)$ in Lemma~\ref{lem:ext_mask_l1}, respectively.

For a direct enclosure split $[0,0.287]$ into $4592$ cells of length $\delta$.
Integrate on each cell by the $32$-node rule with exponential based at its left endpoint.
Form integrals from each start by backward addition with ratio
$e^{-(\nu+\mathrm i p\omega)\delta}$ before applying the initial phase.
On a disk of radius $0.0012$ about a cell midpoint the integrand has modulus
below $10^{12}$ by substitution in Lemma~\ref{lem:ang_coord}. The error
per cell is below $2\delta\cdot10^{12}(\delta/0.0024)^{64}/(1-\delta/0.0024)<10^{-84}$
by the Taylor remainder and exactness through degree $63$.

For each of the $91$ unordered row pairs take the $1024$ roots of unity,
square the values five times and multiply once more by $Z'_p$ for the full square.
Invert with the opposite phase and a single factor $1/1024$.
For a projection multiply the retained power by the omitted polynomial with
cyclic convolution. In $f(u)$ the coefficient of $e^{\mathrm i l\omega u}$ for
$|l|\le16$ is
$0.016\ind_{l=0}+0.37\binom{32}{16+l}2^{-32}e^{-0.007\mathrm i l\omega}$.
Thus a term of index $p$ contributes at $p-l$, with extra phase
$e^{\mathrm i l\omega(E-r)}$. Collect signed frequencies through $272$.
The maximum transform modulus before raising to powers is below $0.861$.
The sums of absolute Fourier coefficients per entry for $(33,X),(33,Y),(32,X),(32,Y)$
are below $0.011,0.235,0.00017,0.00095$, respectively.

For the first and third projections extend the $E=X$ term to $Y$
by positivity before truncation.
Evaluate the series at the $20$ Gauss nodes per panel of
Lemma~\ref{lem:ang_charged_value} with the additional cut at $X$.
For each row multiply by $b_i b_{i'}$ and double off the diagonal.
Use the primitive formula there for $E_i^B$.
For the five projections of Definition~\ref{def:dhl33_proj5} the finite upper
sums in billionths are $3027.901,498.699,585.898,50.871,70.136$, respectively.
For reproduction use outward arithmetic with $192$ binary digits, adding the
cell error before summation. For the primitives use Lemma~\ref{lem:ang_coord_prim}.

On the complex panel disks of Lemma~\ref{lem:ang_charged_value} the rows are
bounded by $4\cdot10^7$ and the finite series including the exponential by
$e^{(272\omega+\nu)R_0}$. With $R_0:=0.0012$, $\theta:=d/(2R_0)$, the
quadrature error is below
$4\cdot33Y\cdot169(4\cdot10^7)^2 e^{(272\omega+\nu)R_0}\theta^{40}/(1-\theta)<10^{-16}$.
On real panels the sums of absolute row entries are below $57$ for the three full squares by the knot maxima
and $30$ for projections by the component bounds of Lemma~\ref{lem:ang_low_mass}.
Even allowing $4\cdot10^{-14}$ per series entry for all errors including the tail,
$2Y\max(57^2,33\cdot30^2)\cdot4\cdot10^{-14}+10^{-16}<10^{-9}$.
Add one billionth per projection and the low bounds from
Lemma~\ref{lem:ang_low_mass}. Then use Lemma~\ref{lem:ang_five}.
\end{proof}

\begin{definition}[Fine marks]\label{def:dhl33_fine_marks}
For the upper sum use the cutoffs of Definition~\ref{def:ang_round}
with $b:=0.2$ for all outer roots. Put $B'_{-1}:=2336$ and
$I'_j:=\{B'_j+1,\ldots,B'_{j-1}\}$ at each $y'_j$. In Definitions~\ref{def:ext_mask_rounded}--\ref{def:ext_mask_z}
use $\epsilon'$, prime bins $57+4j\le l\le1186$, $m\le2336$ and $k\le40$.
Set $\delta:=1/16000$ and $a_{kh}:=[z^h](0.51+0.49z)^k$.
Omit starts at or beyond $0.287$.
\end{definition}

\begin{definition}[Integration within a bin]\label{def:bin_fraction}
For $k=1,2$ form $Z'_p(m)$ by multiplying the integrand in the $k$ term
of $Z_p(m)$ by $\Psi_k((t-r)/\epsilon')$, where $a_0:=0.01$, $b_0:=0.99$ and
\[
 \Psi_1(v):=a_0+b_0v,\qquad
 \Psi_2(v):=a_0^2+2a_0b_0v+b_0^2v^2/2 \quad(0\le v\le1).
\]
Use $\Psi_2(v):=1-b_0^2(2-v)^2/2$ on $[1,2]$ and $\Psi_k(v):=1$ for $v\ge k$.
For $k=0$ or $k\ge3$ sum the term over $0\le h\le k$, replacing $r$ by
$r+h\delta$ and $b_{mk}$ by $b_{mk}a_{kh}e^{-\nu h\delta}$.
\end{definition}

\begin{lemma}[Full squares after subdivision]\label{lem:ang_finer}
For finer rounded failures the full square bound of Lemma~\ref{lem:ang_rounded_lift}
holds with Definitions~\ref{def:dhl33_fine_marks} and~\ref{def:bin_fraction},
$0\le j<84$, $I'_j$, $Z'_p$ and reduction modulo $z^{4096}-1$.
\end{lemma}
\begin{proof}
Every marked prime has length at least $56\epsilon'$, so the number before rounding
is at most $\lfloor Y/0.007\rfloor=40$ and the sum of marks is at most
$57Y/(56\epsilon')<2336$. At the first failure the mark therefore lies in $I'_j$
by monotonicity. Raising the outer floor by a root-dependent
amount can only shrink these intervals, since for that root each
endpoint cutoff is the maximum of the old one and the same new floor.
The prime cap is $1186\epsilon'$.
Endpoints of prime bins are null in the limit by Lemma~\ref{lem:ext_split}.
In a bin indexed by $l\ge57$, scale the length from its left endpoint
in units of $\epsilon'$. The normalized logarithmic density on $[0,1]$
is at least $1/(l\log(l/(l-1)))>0.99$ by monotonicity in $l$
and the logarithm series at $57$. For one or two primes in a site retain
$0.99$ of uniform mass per bin and move the remaining mass to zero
in these units. The distribution functions of the resulting offset
and the sum of two independent offsets are $\Psi_1,\Psi_2$, respectively,
by integration on the unit interval and square.
For at least three primes, move $0.49$ of the total mass from the upper
half to the midpoint and all other mass to the left endpoint.
This gives the coefficients $a_{kh}$ by multiplication.

After bounding the residual density by one, the list contributes its mass
times the indicator that its length is at most $t$. All the moves decrease
lengths, so averaging this indicator gives an upper bound with exactly the
integrands in Definition~\ref{def:bin_fraction}.

For each row $i$, $\sum_{m,k} b_{mk}P_i(r)^2<735$. Indeed the sum decreases
with $j$, and at $j=0$ multiplication by
$\sum_{l=57}^{1186}z^l e^{177/8000}\log(l/(l-1))/(k+1)$
from power $k$ to $k+1$, starting at one, gives a maximum below $697.0$
by outward summation at $192$ bits. Keep $m\le2336$ and use only $m-k<2296$
in evaluating the sum. At a start $r'$ integration by parts costs at most
$2P_i(r')P_{i'}(r')/(|p|\omega)$ for $p\ne0$ by monotonicity. Increasing the start
decreases this bound. Averaging over offsets $v\ge0$ with $r'=r+v\epsilon'$ adds the
factor $e^{-\nu v\epsilon'}\le1$ to the shifted integral. Thus the
total coefficient is at most $b_{mk}$, so
Cauchy--Schwarz gives $\sum_m|Z'_p(m)|<1500/(|p|\omega)$.
Periodize the positive squares as in Lemma~\ref{lem:ang_rounded_lift},
using the specified mark period.
\end{proof}

\begin{definition}[Marked assignments]\label{def:outer_pair}
For an ordered tuple $D$ of $k\le3$ bin indices put $m:=\sum_{h\in D}h$.
Write $Z_p[D]$ for the $k$ term of $Z'_p(m)$ with $\beta_{mk}$ replaced by
$\prod_{h\in D}\log(h/(h-1))$. For partitions $\pi$ of the positions of $D$,
write $D_B$ for the subtuple on $B$ and put
\[
 C_p(D):=\sum_\pi (33)_{|\pi|}Z_p[\varnothing]^{33-|\pi|}\prod_{B\in\pi}Z_p[D_B].
\]
\end{definition}

\begin{definition}[Outer pairs]\label{def:outer_lengths}
For $1\le h,j\le1186$ put $m:=h+j$ and $v:=\max(h,j)$.
On $1601\le m\le1696$ let $\mathcal P_0$ consist of the ordered pairs with
$v\ge\max(805,2m-2399)$. Require also $m\le1670$ if $v>1160$
and $m\le1647$ if $v>1174$.
Let $\mathcal P_1$ contain all remaining pairs in this range.
\end{definition}

\begin{definition}[Sums for two primes]\label{def:cross_pairs}
For ordered pairs $1\le h,j\le1186$ set $m:=h+j$ and $l:=\min(h,j)$.
Take $\mathcal A_X$ to consist of those with $m\le1580$ and either $l\ge655$
or all four bounds $l\ge380$, $m-l\ge1070$, $m\ge1484$, $m+2l\ge2312$. Put $\mathcal A_Y:=\mathcal P_1$.
Use Definition~\ref{def:outer_pair} to put
\[
 R_p(E):=\frac1{2\tau}\sum_{(h,j)\in\mathcal A_E}
 e^{\nu(E-(h+j)\epsilon')}C_p((h,j)),\qquad E=X,Y .
\]
\end{definition}

\begin{definition}[Two additional outer ranges]\label{def:extra_bin}
Write $R_p^*$ for the sum defining $R_p(Y)$ in
Definition~\ref{def:cross_pairs} over the ordered pairs with
$798\le h,j\le802$ or with $565\le\min(h,j)\le569$
and $1054\le\max(h,j)\le1058$.
\end{definition}

\begin{definition}[Outer coefficients]\label{def:cross_cut}
In the full square sum of Lemma~\ref{lem:ang_finer} at $E=Y$ with
$b=0.2$ write $D_p^-$ for the coefficients restricted to $m\le1696$
and $D_p^+$ for those at $m>1696$. Use the same reduction modulo
$z^{4096}-1$ and the factor $e^{\nu(Y-m\epsilon')}/\tau$ in both.
\end{definition}

\begin{definition}[Outer assignments at higher marks]\label{def:cross_step_coeff}
For $68\le j\le74$ take $1697+4(j-68)\le m\le1700+4(j-68)$.
Form $H_p$ by summing the terms of $D_p^+$ at these marks with the
minimum prime bin replaced by $57+4j$. Before summing, remove all
two-prime assignments of mark $m$ as in Definition~\ref{def:cross_pairs}.
Use $D_p^+-H_p$ and $D_p^-+H_p$ for the two resulting coefficient sums.
\end{definition}

\begin{definition}[Marked pairs on shorter panels]\label{def:ang_pair_delta}
Use the ordered pairs of Definition~\ref{def:outer_lengths}
with $1601\le m\le1724$, $v\le1147$ and $m-v\le827$.
If $m>1688$ require $m-v\le758$. Remove $\mathcal P_0$.
Let $R_p^\diamond$ denote the sum defining $R_p(Y)$ with these
pairs in place of $\mathcal A_Y$ on panels within $(X,3455d)$.
Put $R_p^\diamond:=0$ on the remaining panels.
\end{definition}

\begin{lemma}[Outer first failures]\label{lem:ang_outer_pair}
In the full square sum for finer rounded failures at $E=Y$
on $(X,Y]$ use $D_p^+-H_p+R_p(Y)-R_p^\diamond$.
\end{lemma}
\begin{proof}
At $1601\le m\le1696$ the original outer index lies between $67$ and $83$
since $B'_{66}=1697$ and $B'_{83}=1600$.
All marked lengths are at least $y'_{67}=0.0405$.
There are at least two since $m>1186$. Three or more would
give $b\ge0.212$ by Definition~\ref{def:ang_round}, precluding
a first failure at $m\le1696$.

For two, both indices are at least $1601-1186=415>57+4(83)$.
Their lengths total more than $1599/8000$ outside null endpoints,
so every other prime has length below $Y-1599/8000<0.087$.
Hence the larger index $v$ contains the largest prime.
If the pair belongs to $\mathcal P_0$, then
$u>(v-1)/8000\ge\max(0.1005,2m/8000-0.3)$ outside null endpoints.
Thus $8000(0.15+u/2)\ge m$. Through $v=1160$ the cutoff
is at least $m/8000$, since $u\le0.10575$ gives $0.15+u/2\le0.202875$.
For $1160<v\le1174$ and for $v>1174$, respectively,
the other two branches give $8000b(u)=1670,1647$, both
covering $m$ by Definition~\ref{def:outer_lengths}.

This leaves $\mathcal P_1$. Each pair has $33$ assignments
to one site and $1056$ to two distinct sites. Division by two
accounts for ordering, giving exactly $R_p(Y)$ before summing
the profile. For $1697\le m\le1724$ the original index is at most $67$
and above $46$ since $y'_{46}=0.03$ and $B'_{46}>1724$.
Thus the assignments in $H_p$ are present. The two-prime terms
removed when forming $H_p$ have both indices at least $1697-1186>57+4(74)$.
A first failure here cannot have any unmarked prime of length at least
$0.03$, since the mark at $0.03$ would be at least $1697+240>B'_{46}$,
also above any raised floor.
Hence with at least three marked primes all in bins $57+4j$ or higher
as in Definition~\ref{def:cross_step_coeff}, the floor is at least
$0.1715+y'_j\ge m/8000$. This precludes a first failure at that mark.
Thus $H_p$ can be omitted.
The pairs of Definition~\ref{def:ang_pair_delta} occur in the remaining
sum since both bin indices exceed $57+4(83)$. A first failure
with any such pair cannot have another prime of length at least
$0.03$, as $1601+240>B'_{46}$ and $B'_{46}>1724$.
Both lengths exceed $0.05$ since $m-v\ge454$.
Thus below $3455d$ the pair gives $8000b_\diamond\ge m$ by
Definition~\ref{def:extra_pair}. This precludes the failure and permits
removal of $R_p^\diamond$.
The terms of $H_p$ with marks increased by a positive
multiple of $4096$ from the cyclic product are extraneous since true marks
are below $2336$. All other periodized terms give nonnegative squares.
\end{proof}

\begin{lemma}[Exceptional families]\label{lem:ang_cross_family}
For full roots contributing to $U_b,V_b$, respectively, the upper
sums for full squares on $(0.2133,X]$ and $(X,Y]$ may use
$R_p(X)$ and $D_p^-+H_p-R_p(Y)+R_p^\diamond+R_p^*$ as their coefficients.
For shifted exterior roots alone one may use $R_p^\diamond$.
\end{lemma}
\begin{proof}
For $U_b$ the full total exceeds $0.2133$ and is at most $X$.
The two primes from Definition~\ref{def:extra_balance} remain present
in the full root. Their bin sum is at most $1580$ by the finer inner test
at $y'_{79}=0.0465$. The threshold $w>0.08175$ gives $l\ge655$.
In the other case of Definition~\ref{def:cross_exception} multiply the four strict inequalities
by $8000$ and round the lengths up to bin indices. This gives lower
bounds $1070,380,1484,2312$, respectively. Thus both orders lie in $\mathcal A_X$.

For the added ordinary roots of Definition~\ref{def:extra_balance}
both prime lengths exceed $0.0405$ and sum to at least $0.1995$.
This forces full total above $X$ by the finer inner test there.
The first range has both bins between $798$ and $802$.
In the second, $v\le0.071125$ and $u\le0.13225$ by subtraction.
Their bins lie in $[565,569]$ and $[1054,1058]$ respectively,
so $R_p^*$ covers both cases. Overlap with other assignments only
adds nonnegative squares.
For the other roots of $V_b$ choose a violation of the ordinary outer cut at $y>0.040625$
and mark the primes in its tail from Lemma~\ref{lem:outer_two}.
Their summed length exceeds $0.2$, forcing full total above $X$
by the finer inner test at $y'_{67}=0.0405$. Their bin sum $m$
is between $1601$ and $1724$ by the finer outer test at $0.0405$.
No other prime on the full root reaches $0.03$, since the total
at $0.03$ would exceed $0.23>0.272938-1.5(0.03)>0.2155$.
Consider first two primes when the additional floor applies to the
full root and $m\le8000b_\diamond$. The bin bounds are then
$v\le1147$, $m-v\le827$, and $m-v\le758$ if $m>1688$.
Thus the pair occurs either in $\mathcal P_0$ or in $R_p^\diamond$.
For a shifted exterior root this second possibility is necessary.
Indeed without the additional floor on the full root the retained
root would satisfy the previous cuts by Lemma~\ref{lem:ang_prime_support}.
Only the two marked lengths can reach $0.03$, and the additional
floor makes no change below $0.03$. Membership in $\mathcal P_0$
would already cover $m$ by the proof of Lemma~\ref{lem:ang_outer_pair}.
Hence a shifted exterior root requires full total below $3455d$
and is covered by $R_p^\diamond$.

For the remaining cases use the previous floors.
For $m>1696$ the finer floor must be at least $m/8000$
by the test at $0.0405$ using $B'_{67}<1696$.
Hence there are at least three primes with minimum length at least $y'_j$
for the index in Definition~\ref{def:cross_step_coeff}. These assignments occur in $H_p$.

For $m\le1696$ let $j$ be the original outer index with $m\in I'_j$.
Every marked prime belongs to a bin at least $57+4j$.
Indeed at $y'_j$ the ordinary threshold is at least
$B'_{j-1}\epsilon'\ge m\epsilon'$, so the violation must have $y>y'_j$.
If there are two primes their lengths total more than $0.202875$.
No other prime in the full root reaches $0.0405$ since otherwise the
finer cut at $0.0405$ would fail. These two lengths exceed $0.054625$.
Thus $1624\le m\le8000b(u)$ by the final finer test,
so $v=\lceil8000u\rceil\ge 2m-2399$ outside null endpoints since
$b(u)\le0.15+u/2$. The other two cuts in Definition~\ref{def:outer_lengths}
follow from Definition~\ref{def:cross_floor}. Thus the pair belongs to $\mathcal P_0$.

Count the indicated primes and allow all other factors subject only to
the individual prime cutoff $a$. Their remaining coordinate densities
are bounded by one by Lemma~\ref{lem:ext_mask_coordinate}, and each
specified prime contributes $\d u/u$ by partial summation on its bin.
The offset majorants of Lemma~\ref{lem:ang_finer} still apply.
In the inner case each unordered pair occurs in the sum defining
$R_p(X)$. In the outer case the marked assignments occur in $D_p^-+H_p$
with their factorials at each site. The removed terms $R_p(Y)$
are precisely the assignments for pairs in $\mathcal P_1$.
Those needed from this set are restored by $R_p^\diamond$, which
also supplies the additional two-prime terms with $m>1696$. The remaining terms give nonnegative
squares on each translate, proving the bounds.
\end{proof}

\begin{lemma}[Finer discarded masses]\label{lem:ang_separate}
Let $v_F,u_F,f_F$ denote the masses in Definition~\ref{def:ang_mass}
with $\ind_{\mathcal R'}F_C$ replacing $T_C$. Componentwise,
\[
 (v_F,u_F,f_F)\le 10^{-9}(365.95,32.92,352.72).
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:ang_finer}. For each entry the omitted frequencies
$|p|>256$ cost at most
\[
 \frac{2\cdot2336e^{0.087\nu}}\tau\frac{256}{32}
 (\frac{1500}{256\omega})^{33}<7\cdot10^{-16},
\]
where disjointness of the $I'_j$ bounds their total size, the smallest cutoff
gives $E-m\epsilon'<0.087$, and integration bounds the tail of $p^{-33}$.

Use $4592$ cells of length $\delta$ and $32$ Gauss nodes per cell.
For each row pair, $p$ and $j$, evaluate the marked polynomial on the
$4096$ roots of unity and raise to power $33$ by five squarings and one
multiplication. Invert with the opposite phase and factor $1/4096$.
Multiply coefficients of indices $m\in I'_j$ by $e^{\nu(E-m\epsilon')}/\tau$
and sum over $m,j$. The transform modulus before powering is below $0.858$,
and each entry has sum of absolute Fourier coefficients below $0.215$.
Use $20$ nodes per panel, cutting at multiples of $d$, the knots, their translates
by $-a$ and $0.2133$. Use outward arithmetic at $192$ bits.

On a disk of radius $0.0012$ about a cell midpoint the monomial integrands
with exponential based at the left endpoint have modulus below $10^{12}$
before multiplication by $\Psi_k$, by Lemma~\ref{lem:ang_coord}.
All breaks of $\Psi_k$ are cell boundaries. Its polynomial pieces have
modulus below $10^3$ there since $|v|<12$ on disks for the nonconstant
pieces. The error per cell is below
$2\delta\cdot10^{15}(\delta/0.0024)^{64}/(1-\delta/0.0024)<10^{-84}$
by exactness through degree $63$. Thus even after $4592$ cells, summing
the coefficients $b_{mk}$ of total below $21$ and combining monomials with absolute
coefficient sum below $3$, the error before powering is below $10^{-77}$.
The difference of powers, the tail and the panel estimate of
Lemma~\ref{lem:ang_projection} permit $4\cdot10^{-14}$ per series entry
and $10^{-16}$ for the final quadrature. Per square per range the error in billionths
is below $0.01$ since the range length is below $0.05$, the sums of absolute row
maxima are below $51$ and $0.05\cdot51^2\cdot4\cdot10^{-14}+10^{-16}<10^{-11}$.

On $(0.2133,X]$ with factor $e^{177(s-X)}$ the upper
sums are $28.190,31.111,14.737$ in billionths. On $(X,Y]$ with factor $e^{177(s-Y)}$
use Lemma~\ref{lem:ang_outer_pair}. For $m$ increasing from $1601$ to $1696$
loop over $m-1186\le h\le1186$ and $j:=m-h$.
There are $69552$ ordered pairs. Definition~\ref{def:outer_lengths} removes
$16648$ through $m=1623$ and $36932$ thereafter, leaving $15972$.
For $R_p(Y)$ divide by two and use factors $33,1056$ for the two
partitions. The sum of absolute coefficients per entry through
$|p|\le256$ is below $0.017772$ for $R_p(Y)$,
$0.034983$ for $D_p^+-H_p+R_p(Y)$ and $0.184498$ for $D_p^-+H_p-R_p(Y)$.
The same frequency and cell bounds apply to each since the estimates
before truncating sum absolute bounds over assignments, and the
subtractions remove only specified assignments. For $H_p$ evaluate the
same polynomials with the higher minimum bin and subtract the two-prime
sum using $m-1186\le h\le1186$ for $1697\le m\le1724$.
The absolute coefficient sum for $H_p$ is below $0.005342$.

For $R_p^\diamond$ the same loop through $m=1724$ with
Definition~\ref{def:ang_pair_delta} gives $23051$ ordered pairs.
The absolute coefficient sum is below $0.017866$ for this term.
On the shorter range it is below $0.020760$ for the failure sum
and $0.202350$ for the exceptional sum after the transfer.
For $F_V^2$ the panel sums for failures, exceptional roots and the
additional pairs alone are below $332.966,3123.790,193.918$ in billionths,
respectively, with the split at $3455d$. The same holds for
$(F_V-F_U)^2$ since $F_U$ vanishes here.
Adding $0.01$ gives upper bounds $332.98,3123.81,193.93$ respectively.
The inner contributions together with all low failures
are bounded by $32.97,32.92,19.74$ by adding $0.01$ and
Lemma~\ref{lem:ang_low_full}. Addition proves the assertion.
\end{proof}

\begin{lemma}[Discarded corrections]\label{lem:ang_updated_masses}
We have $(v_*,u_*,f_*)\le10^{-9}(368,34,354)$ componentwise and
$D-D_0-d_G<0.000065697$.
\end{lemma}
\begin{proof}
Write $L_e:=I_2-J_e$ and $K_*:=T_*+T_*^\top+Z_*$.
On a discarded root the last two entries in the $V,U$ basis are
$\mathbf G+\mathbf P=\mathbf F$. Elsewhere they equal $\mathbf G$.
The update acts only on empty lists. Lemma~\ref{lem:dhl33_bare} gives
the difference $D-D_0-d_G$ as the limiting integral over discarded roots
of $\mathbf F^\top B_e\mathbf F$, with
\[
 B_e:=K_*-T_*J_e^\top-J_eT_*^\top-J_eZ_*J_e^\top .
\]
Indeed the $H_*$ terms cancel by Definition~\ref{def:ang_change}.
For a symmetric matrix with entries $b,h,h,c$ in reading order, put
$\sigma:=(b+h,c+h,-h)$, the coefficients after expansion in the squares
of $F_V,F_U,F_V-F_U$. For the masses use
$L_ezz^\top L_e^\top$ with $z:=(1,0)^\top$, $(0,1)^\top$ and $(1,-1)^\top$, respectively.
The coordinatewise maxima of $10^{10}\sigma$ over the $26$ rows of
Definition~\ref{def:dhl33_adjust} for these matrices are
\[
 \begin{pmatrix}
 10072075904&29932890&79091105\\
 29597336&10008100518&899775\\
 15022500&11082573&10093919360
 \end{pmatrix}.
\]
For $B_e$ the maxima of $10^8\sigma$ rounded up are
$(10381351570,13201600424,6622894435)$ by the same integer multiplications.

After rescaling, multiply each row by the column $(32.97,32.92,19.74)^\top$ in Lemma~\ref{lem:ang_separate}.
For the remaining outer contribution, $F_U=P_U=0$. At the eleven
outer rows, $(1-10^{-5}a_e)^2\le1.00300225$ and the upper left
entry of $B_e$ is at most $170.04097$ by substitution.
Thus the extra bounds in billionths are
\[
 332.98(1.00300225,0,1.00300225,170.04097).
\]
Adding gives entries below $367.442,33.047,353.992,65696.301$.
\end{proof}

\begin{lemma}[Cost of the exceptional families]\label{lem:ang_cross_mass}
For the two families in Lemma~\ref{lem:ang_cross_family}, the limiting
full masses for $P_U^2,P_V^2$ in billionths are below $183.904,836.495$
with the weights $W_{Cj}$, and below $4.076,21.033$ with $B_{Cj}$.
For shifted exterior roots the full mass for $P_V^2$ with weight $G_j$
is below $5.909$ in billionths.
\end{lemma}
\begin{proof}
Use the same sums as in Lemma~\ref{lem:ang_separate} with
Lemma~\ref{lem:ang_cross_family}. The ordered counts in the two disjoint
inner cases are $271(272)/2=36856$ and $13512$. The latter count equals
\[
 2\sum_{m=1484}^{1580}(\min(1186,m-\max(380,\lceil(2312-m)/2\rceil))-1069)
\]
by ranging the larger index from $1070$ to the stated minimum.
For $R_p^*$ there are $5^2+2(5^2)=75$ ordered choices.
Divide by two before summation. The absolute coefficient sums per entry
for $R_p(X),R_p^*$ are below $0.179165,0.000279$ respectively.
Since $X-1310/8000<0.100$, using $0.100$ in place of $0.087$
in the frequency bound of Lemma~\ref{lem:ang_separate} gives
an error below $7\cdot10^{-15}$. The bounds at $j=0$ include
all indicated assignments of each range. For the outer additions use
$m\ge1596$, so $Y-m/8000\le0.0871$, and the same frequency bound.
The series error allowance $4\cdot10^{-14}$ still covers these errors.

On each panel of the full sum insert the weight at its interval $j$.
For $B_{Cj}$ use all price pieces with left endpoint below $jd$,
evaluating the product there. For $G_j$ use all integers from $3191$
through $j$ in Definition~\ref{def:ang_shift_price} when it applies.
The maxima of $W_{Uj},W_{Vj},B_{Uj},B_{Vj},G_j$ on the respective
ranges are below $0.63,0.4,0.022,0.027,0.067$.
The unrounded quadrature sums in billionths for the inner squares
$F_V^2,F_U^2,(F_V-F_U)^2$ are bounded by
\[
 \begin{array}{c|rrr}
 W_{Uj}&52.305&183.582&124.143\\
 B_{Uj}&2.030&4.066&2.439
 \end{array}
\]
and for $F_V^2$ on the outer ranges by $833.987,20.969,5.890$
with $W_{Vj},B_{Vj},G_j$ respectively. For $G_j$ use $R_p^\diamond$
alone. All weights are constant on each panel, so add $0.01$ times
the corresponding weight maximum to every entry by the error estimate
of Lemma~\ref{lem:ang_separate}.
Multiply the inner rows by the second row of
Lemma~\ref{lem:ang_updated_masses} scaled by $10^{-10}$ and the
outer entries by $1.00300225$. This gives the five asserted bounds.
\end{proof}

\begin{lemma}[Lengths before deletion]\label{lem:ang_before_delete}
Put $\delta_C:=\widetilde C-C$ for $C=U,V$ in Definition~\ref{def:ang_insert}.
For $0\le C_V\le\bar C_V$ one has
\[
 \limsup_x(C_V\delta_V,\delta_V)_x\le33(2.831)10^{-9}.
\]
\end{lemma}
\begin{proof}
Let $s'$ be the retained total and $s$ the full total in interval $j$.
Cauchy--Schwarz in the omitted coordinate costs at most $(Y-s')_++o(1)$
uniformly by Lemma~\ref{lem:ext_mask_coordinate}. Since $s'\le s$,
with $M_j:=\max(\{0\}\cup\{\bar C_V(r)(3478-r)d:3191\le r\le j\})$
we have $C_V(s')(Y-s')_+\le M_j$. Lifting back to the full measure
and summing over the $33$ deletions reduces the estimate to the
limiting integral of $M_j T_V^2$.

Here $M_j=0$ through $3190$ and $M_j<0.017104$ everywhere.
Repeat the finite sum for $F_V^2$ on $(X,Y]$ of
Lemma~\ref{lem:ang_separate}, multiplying each panel by $M_j$
at its index $j$. Use $D_p^+-H_p+R_p(Y)-R_p^\diamond$ by
Lemma~\ref{lem:ang_outer_pair}, including the subtraction on the panels
below $3455d$ and setting $R_p^\diamond:=0$ thereafter.
The upper sum in billionths is below $2.740$.
As all bin boundaries are panel endpoints, the combined error allowance
is multiplied by at most $0.017104$.
Adding low failures by Lemma~\ref{lem:ang_low_full} gives
$2.740+0.017104(0.01+4.76)<2.822$ for the original profile.
On $(X,Y]$ we have $|P_V|\le1.00150|F_V|$ by Definition~\ref{def:dhl33_adjust}.
Thus the new bound follows from $1.00150^2(2.822)<2.831$.
\end{proof}

\begin{definition}[Residual matrix]\label{def:ang_residual}
Use $I,M^+$ of Definition~\ref{def:ang_aux} and $R$ of Definition~\ref{def:ang_cross}.
Put $K:=M^+-S_*-B_*^{\rm mat}$, $J:=I^c$, $H:=\operatorname{diag}(R,R)$ and
\[
 C_*:=H^\top(K_{II}-K_{IJ}K_{JJ}^{-1}K_{JI})H,\qquad
 Q_*:=\begin{pmatrix}0&\alpha_*\\\alpha_*&-\alpha_*-\beta_*\end{pmatrix}.
\]
For columns use $(u,v)_{x,C}:=\sum_{j,k}C_{jk}(u_j,v_k)_x$ and similarly $[u,v]_{P,C}$.
\end{definition}

\begin{definition}[Short retained roots]\label{def:ang_short_square}
At deletion $i$ put $\mathcal F:=\mathcal I_i\mathbf F$, $\mathcal G:=\mathcal I_i\mathbf G$,
$\Gamma:=(\mathcal F^\top,\mathcal G^\top)^\top$ and
$\Delta:=(\widetilde V-V,\widetilde U-U)^\top$.
Let $L_0$ indicate retained total strictly below $2587d$.
Set
\[
 \mathcal Z:=\alpha_*^{-1}(T_*^\top\mathcal F+Z_*\mathcal G)
 +(\widetilde U,\widetilde V-\widetilde U)^\top,\qquad
 J_x:=(L_0\Gamma,L_0\Gamma)_{x,C_*}+2\alpha_*(\Delta,L_0\mathcal Z)_x .
\]
\end{definition}

\begin{lemma}[Inner prime square]\label{lem:ang_inner_prime}
For $\Delta_U:=\widetilde U-U$ put
$I_x^*:=[U,U]_\pi+2(\Delta_U,L_0\widetilde U)_x$.
Then $\limsup_x I_x^*<0.66476188$.
\end{lemma}
\begin{proof}
Off the square of $U_h$ each pair has index sum at most $2874+3189=6063$.
Lemmas~\ref{lem:dist_local} and~\ref{lem:prime_mean} give its ordinary inner product.
On the high square use $\pi\le F_+$, the support of Lemma~\ref{lem:ang_prime_support}
and Lemmas~\ref{lem:dist_signs}, \ref{lem:ext_prime_signmass} and~\ref{lem:prime_mean}.
Since $X<3190d$, the price $C_V$ vanishes at retained totals arising from
full totals at most $X$. Hence $\Pi_X((1-L_0)\widetilde U)\le p_*$.
We have
\[
\begin{aligned}
 \limsup_x I_x^*
 &\le\limsup_x(\|U\|_x^2+2(\Delta_U,L_0\widetilde U)_x+64081\cdot10^{-9}\|U_h\|_x^2)\\
 &\le 0.66475687878
 \\
 &\quad +10^{-9}(2\sqrt{33\cdot34\cdot3075}+1.607\cdot34+64081\cdot0.019146)\\
 &<0.66476188,
\end{aligned}
\]
where the first step combines the two ranges. In the second step
expand $\|\widetilde U-\Delta_U\|_x^2$ so that the remaining linear
term is $-2(\Delta_U,(1-L_0)\widetilde U)_x$. Use Lemma~\ref{lem:ang_charges}
on the first square, Lemmas~\ref{lem:ang_weighted_lift} and~\ref{lem:ang_projection}
on the pairing and the insertion bound in the proof of Lemma~\ref{lem:ang_prime_tail}
on the second square, with $u_*\le34\cdot10^{-9}$ by Lemma~\ref{lem:ang_updated_masses}.
Lemma~\ref{lem:ang_prime_tail} bounds the high square. The third step follows
by rounding the square root up to $1858$.
\end{proof}

\begin{lemma}[Retention of the short square]\label{lem:ang_short_square}
We have
\[
 A\ge\liminf_x(\alpha_*Q_c(U,V)+J_x)-\alpha_*\,0.00000202399-\beta_*\,0.66476188 .
\]
\end{lemma}
\begin{proof}
Write $\bar\Gamma:=(\mathcal F^\top,(\mathcal G+\Delta)^\top)^\top$.
On the prime event at site $i$, $z_I=H D_i(\bar\Gamma)$, with $D_i$ acting
componentwise, by the empty lists and the insertion identity in the proof
of Lemma~\ref{lem:ang_prime_support}. Lemma~\ref{lem:ang_matrix} gives $K>0$.
Minimizing $z^\top Kz$ over $z_J$ gives the value
$D_i(\bar\Gamma)^\top C_*D_i(\bar\Gamma)$ at $z_J=-K_{JJ}^{-1}K_{JI}z_I$.
In particular $C_*>0$. Hence
\[
\begin{aligned}
 A_x-\alpha_*Q_\pi(U,V)+\beta_*[U,U]_\pi&\ge [\bar\Gamma,\bar\Gamma]_{\pi,C_*}\\
 &\ge 2[L_0\Gamma,\bar\Gamma]_{\pi,C_*}
       -[L_0\Gamma,L_0\Gamma]_{\pi,C_*}\\
 &=2(L_0\Gamma,\bar\Gamma)_{x,C_*}
       -(L_0\Gamma,L_0\Gamma)_{x,C_*}+o(1),
\end{aligned}
\]
where the first step follows from the minimum since $z^\top S_*z=0$,
the second follows by discarding the square of $\bar\Gamma-L_0\Gamma$,
and the third follows from Lemmas~\ref{lem:dist_local} and~\ref{lem:prime_mean}.
Indeed $2587d+Y<0.4999$ and Lemma~\ref{lem:ext_prime_mass} bounds the insertions,
so no tail cuts are needed on these pairs.

The last two rows of $K$ vanish on $J$. Hence the last two rows of $C_*$
are $(T_*^\top+Q_*,Z_*-Q_*)$ by multiplication. Applied to $\Gamma$
they give $\alpha_*\mathcal Z-\beta_*(0,\widetilde U)^\top$ since
$\mathcal F-\mathcal G=(\widetilde V,\widetilde U)^\top$.
The ordinary product is diagonal in the retained roots, so $L_0^2=L_0$
reduces the last expression to $J_x-2\beta_*(\Delta_U,L_0\widetilde U)_x+o(1)$.
Rearrange and apply Lemmas~\ref{lem:ang_prime} and~\ref{lem:ang_inner_prime}
before taking the lower limit.
\end{proof}

\begin{lemma}[Size of the short square]\label{lem:ang_short_mass}
We have $\lim_x(L_0\Gamma,L_0\Gamma)_{x,C_*}>0.00018200665$.
\end{lemma}
\begin{proof}
Form $C_*$ by rational elimination in Definition~\ref{def:ang_residual}.
The sum of the absolute entries is below $512$. Form the Gram matrix
of $L_0\Gamma$ by the inserted products in Lemma~\ref{lem:ang_charged_value},
stopping at $2587d$. Use $E_i^B$ in the order $F_V,F_U,G_V,G_U$.
In units of $10^{-15}$ each entry differs by less than two from the
corresponding entry of the symmetric matrix with upper triangle
\[
\begin{pmatrix}
467867909355951&513785341756213&554652924226&189389262273\\
 &564665934944192&609675221737&209145730727\\
 & &664443689&226753979\\
 & & &79853089
\end{pmatrix}.
\]
For reproduction sum the $20$-node products over the first $2724$
panels with the factor $33$ and the error $10^{-24}+10^{-26}$ per panel
as in that lemma. Round down after summing. Contracting the displayed
entries with $C_*$ and restoring the scale gives more than
$0.000182006654$ before subtracting $1024\cdot10^{-15}$.
\end{proof}

\begin{definition}[Rows after retaining the square]\label{def:ang_switch}
Put $(R_V,R_U)^\top:=(\widetilde U-C_V\widetilde V,
\widetilde V-(1+C_U)\widetilde U)^\top-L_0\mathcal Z$.
Write $\widehat p:=\Pi_Y(R_V)$ and $\widehat q:=\Pi_X(R_U)$.
\end{definition}

\begin{lemma}[Switched projections]\label{lem:ang_switch}
For the prices of Lemma~\ref{lem:ang_five} we have
$10^9\widehat p<1695$ and $10^9\widehat q<322$.
\end{lemma}
\begin{proof}
On $L_0=1$ both prices vanish since $k+l\le3477+2587=6064$
and the outer price starts at interval $3191$. Here
$\mathcal F-\mathcal G=(\widetilde V,\widetilde U)^\top$,
so the two rows are $-1/\alpha_*$ times those in Definition~\ref{def:ang_cross}.
On the complement apply Lemma~\ref{lem:ang_five} pointwise before integration.

Repeat the finite sums in Lemma~\ref{lem:ang_projection} in billionths,
using the retained total at the Gauss node to split the panels.
Below $2587d$ rows three and four have upper sums $160.442,42.204$ before division by $\alpha_*^2$.
On the remaining panels rows one, two and five have upper sums
$1484.838,194.881,70.136$. The switch is at a panel boundary.
The row bound $30$ on both pieces permits one allowance per combined row
and one for the fifth row. Thus
\[
\begin{aligned}
 10^9\widehat p&\le(160.442+1.042)/\alpha_*^2+1484.838+1+45.933<1695,\\
 10^9\widehat q&\le(42.204+0.053)/\alpha_*^2+194.881+70.136+2+11.057+0.701<322,
\end{aligned}
\]
where the first step in each line adds the series and integration errors
of Lemma~\ref{lem:ang_projection} and the full low failure bounds
of Lemma~\ref{lem:ang_low_mass}, and the second follows by addition.
\end{proof}

\begin{lemma}[Insertions on two total ranges]\label{lem:ang_insert_two}
Let $\mathcal I$ collect the $33$ insertions in Definition~\ref{def:ang_insert}.
Take bounded profiles $f,g$ supported respectively on $s\le X$ and $X<s\le Y$,
with limiting full squared norms $m_f,m_g$.
Then $\limsup_x\|\mathcal I f\|_x^2\le(33X/32)(\log 33)m_f$
and $\limsup_x|(\mathcal I f,\mathcal I g)_x|
\le\sqrt{0.14407m_fm_g}$.
\end{lemma}
\begin{proof}
At retained total $s'\le X$ and inserted length $t$ put
$w:=t+(X-s')/32+\epsilon$ for fixed $\epsilon>0$.
Apply Cauchy--Schwarz to the insertion of $f$ with weights $w,1/w$.
By Lemma~\ref{lem:ext_mask_coordinate} the reciprocal mass is at most
\[
 \int_0^{X-s'}\frac{\d t}{t+(X-s')/32+\epsilon}+o(1)
 \le\log 33+o(1).
\]
The error is uniform in $s'$ since the cumulative measures converge
uniformly to a continuous limit and the integrands have uniformly
bounded variation for fixed $\epsilon$. Omitting coprimality constraints
only increases these positive masses. Summing the other weights on
each full root gives $33X/32+33\epsilon$ since its lengths sum to $s$.
Take the upper limit and then let $\epsilon$ decrease to zero.

For the mixed bound set $r:=X-s'$, $d':=Y-X$.
Use weights $t+d'$ for the inner insertion and $t+\epsilon$ for the
outer one. At $r>0$ the two reciprocal masses have product at most
\[
 \int_0^r\frac{\d t}{t+d'}\int_r^{r+d'}\frac{\d t}{t+\epsilon}+o(1)
 \le \log(1+r/d')\log(1+d'/r)+o(1)
 \le (\log 2)^2+o(1),
\]
where the first step uses the coordinate estimate above, the second
integrates after dropping $\epsilon$, and the third uses concavity of
$z\mapsto\log\log(1+e^z)$ at $\pm\log(r/d')$.
Indeed its derivative $v/((1+v)\log(1+v))$ for $v:=e^z$ decreases
since $\log(1+v)<v$. At $r=0$ the first mass is $o(1)$ uniformly for fixed $\epsilon$.
Apply Cauchy--Schwarz first in each insertion, then across retained roots
and deletion indices. Summing the weights gives at most $X+33d'$ and
$Y+33\epsilon$ on each respective full root.
Take the upper limit and then let $\epsilon$ decrease to zero.
Now $(X+33d')Y(\log 2)^2<0.14407$ since $\log 2<0.69315$ by the
exponential series through degree nine.
\end{proof}

\begin{lemma}[Common exclusion]\label{lem:ang_exclusion}
We have $A>0.5604549086$, $D<D_0-0.00520105130$ and $N>N_0-0.00519469581$.
\end{lemma}
\begin{proof}
Put $\Delta_B:=\widetilde B-B$ for $B=V,U$ in Definition~\ref{def:ang_insert},
and $J(p,q):=2\sqrt{33v_*p}+2\sqrt{33u_*q}$ using Definition~\ref{def:ang_mass}.
In Definition~\ref{def:ang_prime_charged} the linear part of $Q_c(\widetilde U,\widetilde V)-Q_c(U,V)$ pairs
$2\Delta_V,2\Delta_U$ with $\widetilde U-C_V\widetilde V$ and
$\widetilde V-(1+C_U)\widetilde U$, respectively.
Subtracting $2(\Delta,L_0\mathcal Z)_x$ changes these two rows to
$R_V,R_U$ in Definition~\ref{def:ang_switch}.
We have $0\le C_U\le\bar C_U$ and $0\le C_V\le\bar C_V$
on each piece by Definition~\ref{def:ang_icap}.
Lift each pairing to the discarded full roots by inserting the omitted coordinate.
Lemma~\ref{lem:ang_weighted_lift} bounds the limiting linear part
by $J(\widehat p,\widehat q)$.

Put $R:=\Delta_U-\Delta_V$. The quadratic part is
\[
 2(R,\Delta_U)_x-\|\Delta_U\|_x^2+
 (C_U\Delta_U,\Delta_U)_x+(C_V\Delta_V,\Delta_V)_x .
\]
Split $T_V$ into $T_{\rm in}$ through full total $X$ and $T_{\rm out}$ above it.
Set $R_0:=\mathcal I(T_U-T_{\rm in})$. The first two terms are
\[
 \|R_0\|_x^2-\|\mathcal I T_{\rm in}\|_x^2
 -2(\Delta_U,\mathcal I T_{\rm out})_x
\]
by expansion. In billionths let $m,n$ be the full squared norms
of $T_U-T_{\rm in},T_{\rm out}$. We have $m\le m_0:=20.012$
and $m+n\le m_0+n_0$ for $n_0:=333.980$
by the third row of the inner calculation and the first outer multiplier
in Lemma~\ref{lem:ang_updated_masses}. The first bound counts all low
failures, including any above $X$, and the second counts them once.
Thus the expression in billionths is bounded by
\[
 0.948m+2\sqrt{0.14407(33.047)n}
 \le 0.948m_0+2\sqrt{0.14407(33.047)n_0}
 <0.948m_0+79.753,
\]
where the initial bound uses Lemma~\ref{lem:ang_insert_two}
and $\log 33<3.497$ by the exponential sum through degree thirteen.
The first step substitutes $n\le m_0+n_0-m$ and maximizes in $m$,
since $0.14407(33.047)<0.948^2n_0$ makes the derivative positive.
The second rounds upward.
For the inner price term use the limiting insertion mass at most
$(X-s)_+$ at retained total $s$ with Lemma~\ref{lem:ang_charges}. Apply Lemma~\ref{lem:ang_before_delete}
to the outer price term. Put
$E_c:=\limsup_x(Q_c(\widetilde U,\widetilde V)-Q_c(U,V)-2(\Delta,L_0\mathcal Z)_x)$.
We have
\[
 10^9 E_c\le 10252.226+0.948(20.012)+79.753+33(0.017320)(33.047)+33(2.831)<10464.
\]
Here $10^9J(\widehat p,\widehat q)<10252.226$ by
Lemmas~\ref{lem:ang_switch} and~\ref{lem:ang_updated_masses}
using $10^9(v_*,u_*)\le(367.442,33.047)$
and rounding square roots up in units of $10^{-19}$.
We have
\[
 \begin{aligned}
 A&>\alpha_*(0.56428946835-0.000010464-0.00000202399)\\
  &\qquad +0.00018200665-\beta_*\,0.66476188\\
  &>0.5604549086,
 \end{aligned}
\]
where the first step follows from Lemma~\ref{lem:ang_short_square}
by inserting the charged lower bound of Lemma~\ref{lem:ang_charges},
the estimate on $E_c$ and Lemma~\ref{lem:ang_short_mass}.
The second step follows by substitution of Definition~\ref{def:ang_rebalance}.

For the ordinary mean combine Lemmas~\ref{lem:ang_charged_value}
and~\ref{lem:ang_updated_masses} to obtain
$D-D_0<-0.00526674830+0.000065697=-0.00520105130$.
After erasure the second argument of $\mathcal H$ changes from
$\mathcal I_i\mathbf G$ to $\mathcal I_i\mathbf G+(\Delta_V,\Delta_U)^\top$
by Lemma~\ref{lem:dhl33_bare}. The quadratic increment uses the positive
matrix $Z_*$ by Lemma~\ref{lem:ang_matrix}. The two linear pairings
use precisely the rows defining $p',q'$. Hence
\[
 N-N_0\ge n_G-J(p',q')>-0.00518886781-0.000005828=-0.00519469581,
\]
where the first step follows from Lemma~\ref{lem:ang_weighted_lift}
after dropping the quadratic increment, and the second follows from
Lemmas~\ref{lem:ang_charged_value}, \ref{lem:ang_projection}
and~\ref{lem:ang_updated_masses}.
\end{proof}

\subsection{The erased mean}\label{sec:erased_mean}

\begin{definition}[Erased radial rows]\label{def:ang_erased_rows}
With $\rho$ of Definition~\ref{def:ext_mask_density}, for $C=V,U$ and $s\ge0$ put
$H_i^C(s):=\int_0^Y A_i^C(s+u)P_i(u)\rho(u)\d u$.
Continue linearly from zero at $-0.05$ to $H_i^C(0)$ and set the row to zero further left.
Use $H_i^V,H_i^V-H_i^U$ in block order.
\end{definition}

\begin{definition}[Site polynomials]\label{def:ang_poly}
For $j,k\in\{0,1\}$ form $P_{jk}$ by expanding block $(j,k)$ of $w_{x,0}$ in Definition~\ref{def:ang_weight}.
Use a variable $b,U_u,U_{uv}$ per site for no probe, a centered single or a centered pair.
Use $\mathcal M:=(I_2\otimes E)M(I_2\otimes E)^\top$ on the lists
and include both list divisors and scales. A matching on $r$ active sites
has multiplicity $(33)_r:=33!/(33-r)!$.
\end{definition}

\begin{lemma}[Deletion]\label{lem:ang_delete}
For $N_0$ use the rows of Definition~\ref{def:ang_erased_rows} and the derivatives of $P_{jk}$
in direction $(1,h_u,h_uh_v)$, where $h_v:=(5/2)\ind_{v<7}-\chi_v$
for a probe index $v$.
\end{lemma}
\begin{proof}
At an erased site only divisor one survives in Definition~\ref{def:ang_probes},
so $K_i(u)=u$ and $H_i(r)=0$. In Definition~\ref{def:ang_poly} a product with $r$ active sites
can lose any of the $33-r$ untouched factors or any one active factor.
The product rule gives precisely this sum with repeated factors counted.
The resulting polynomial has degree $32$. Lemmas~\ref{lem:dhl33_bare} and~\ref{lem:ang_product}
give separate insertions. Lemma~\ref{lem:ext_mask_coordinate} integrates each against
$\rho$ since the row vanishes above $Y$. Only nonnegative retained totals occur here.
\end{proof}

\begin{definition}[Fourier data]\label{def:ang_fourier}
Use $\beta,\tau,\sigma_p$ from Definition~\ref{def:ext_fourier_sites}, $z_\pm:=c+\mathrm i(\beta\pm\tau)$
and $\widehat R(z):=\int_\mathbb R R(s)e^{zs}\d s$.
Let $V_{il}$ be the centered site values obtained by integrating
$P_i(x)P_l(y)e^{-z_+x-z_-y}$ against
Definitions~\ref{def:ext_site} and~\ref{def:dhl33_hit_measure}.
\end{definition}

\begin{definition}[Fourier sums]\label{def:ang_series}
Sum $\sigma_p\Re\sum_{i,l,j,k}\widehat R_{ij}(z_+)\widehat R_{lk}(z_-)P_{jk}(V_{il})$ over $p,q\ge0$.
For $S^D$ use $(R_{i0},R_{i1}):=(A_i^V,A_i^V-A_i^U)$, $T=0.8$ and $c=5$.
For $S_c$ replace the rows and polynomials as in Lemma~\ref{lem:ang_delete}
and use $T=0.8$, $c=5,8$.
\end{definition}

\begin{lemma}[Translated forms]\label{lem:ang_translate}
Each series of Definition~\ref{def:ang_series} equals $\sum_{m\ge0}e^{-1.6cm}J_m$
with $J_m\ge0$ independent of $c$ for each choice of rows. Its $J_0$ is $D_0$ or $N_0$, respectively.
\end{lemma}
\begin{proof}
For $c\ge5$ the original active entries before centering have moduli
at most $3.5,480$ by Lemmas~\ref{lem:ext_variation} and~\ref{lem:ang_coord},
and for additional entries use the constants of Lemma~\ref{lem:dhl33_hit_norm},
absorbing $e^{-(c-5)x}$ into each coordinate function. On the untouched diagonal
the density times $P_iP_l e^{-2ct}$ decreases from at most $900$ to zero
by Lemmas~\ref{lem:ext_kernel} and~\ref{lem:ang_coord}.
Integration by parts at frequency $2\beta$ gives $900/\beta<230/p$ for $p>0$.
Centering preserves boundedness. At least $20$ untouched factors remain.
For each $p$, Parseval on an interval of length $T$ gives
$\sum_{q\in\mathbb Z}|\widehat R(z_\pm)|^2=T\int R(s)^2e^{2cs}\d s$.
Cauchy--Schwarz in $q$ and summation in $p$ give absolute convergence.

For two totals $s,t$ use coordinates $((s+t)/2,s-t)$ with absolute Jacobian one.
Periodize the damped row product $e^{c(s+t)}R_{ij}(s)R_{lk}(t)$ in the first
coordinate with period $0.8$ and antiperiodize in the second with step $T$.
The coefficient with frequencies $2\beta,\tau$ is the product of transforms in
Definition~\ref{def:ang_fourier} divided by $0.8T$ under the positive transform convention.
Pair its Fourier series with the convolved site measures multiplied by
$e^{-c(s+t)}$ and the coordinate factors. Rectangular Cesàro means converge at continuity
points and are uniformly bounded, by the positive Fejér kernels on the two periods
$0.8,2T$. The untouched diagonal gives zero mass to the countably many endpoint lines.
Lemmas~\ref{lem:ext_variation} and~\ref{lem:dhl33_hit_norm} permit bounded convergence.
Reflection interchanges the two rows and frequencies, preserving the sum by symmetry of $M^0$.
Together with conjugation this gives precisely $\sigma_p$.

The one- and two-probe kernels of Definition~\ref{def:ext_site} have $|x-y|\le u,u+v$,
respectively, by their convolution supports.
For the new entries use Lemma~\ref{lem:dhl33_hit_norm}. Thus $|s-t|\le2(0.213)=0.426$.
The two radial support widths are at most $Y-0.0599995$ and $Y+0.05$.
Adding $0.426$ gives less than the corresponding $T$, so no nonzero
difference translate meets the support. The only terms use rows evaluated at
$s-0.8m,t-0.8m$ with $m\ge0$ since $Y<0.8$.
Their damping factor is $e^{-1.6cm}$.

Let $J_m$ be the resulting undamped form for these translated rows.
Lemma~\ref{lem:ang_product} realizes it for piecewise affine rows as a limit of
nonnegative quadratic forms under $\E_*$, by Lemma~\ref{lem:ang_matrix}.
For the derivative polynomial use $32$ sites and sum over the possible deleted
positions, fixing the missing probes as in Lemma~\ref{lem:ang_delete}.
The continuous erased rows are uniform limits of piecewise affine rows on each
fixed translated support, so Lemmas~\ref{lem:ext_variation} and~\ref{lem:dhl33_hit_norm}
preserve nonnegativity in the limit.
The unshifted forms give $D_0,N_0$ by Lemmas~\ref{lem:ang_limits} and~\ref{lem:ang_delete}.
\end{proof}

\begin{lemma}[Two dampings]\label{lem:ang_damp}
For $r:=0.00823$ we have $D_0\le S^D$ and $N_0\ge(S_8-rS_5)/(1-r)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:ang_translate} gives the first bound by retaining $m=0$.
For the erased forms we have $r\sum_{j=0}^{19}4.8^j/j!>1$, so $e^{-4.8m}<r$ for $m\ge1$.
We have
\[
 S_8-rS_5=(1-r)N_0+\sum_{m\ge1}e^{-8m}(e^{-4.8m}-r)J_m
 \le(1-r)N_0.
\]
The first step follows from Lemma~\ref{lem:ang_translate} with the same $J_m$ at both dampings.
The last step follows from $J_m\ge0$ and the sign of each coefficient. Divide by $1-r>0$.
\end{proof}

\subsection{Numerical bounds for the Fourier sums}\label{sec:fourier_bounds}

\begin{definition}[Transforms]\label{def:ang_transform}
For $H=H_i^C$ of Definition~\ref{def:ang_erased_rows} put $W_i:=P_i\rho$ on $[0,Y]$.
At $z:=c+5\pi\mathrm i k/4$ for $k\in\mathbb Z$ and $c=5,8$ set
$F_i(t):=\int_0^t W_i(u)e^{z(t-u)}\d u$.
Use the transform of Definition~\ref{def:ang_fourier}.
\end{definition}

\begin{lemma}[Transform identity]\label{lem:ang_identity}
For $R:=A_i^C$, jumps $e_j,f_j$ of Definition~\ref{def:ext_fourier_knots} and $I_i:=\int_0^Y R'_{\rm reg}W_i$,
$z^2\widehat H(z)=\sum_j(ze_j+f_j)F_i(t_j)+I_i+20H(0)(e^{-0.05z}-1)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:ang_transform}, $F_i'=zF_i+W_i$.
The ordinary slopes constitute $R'_{\rm reg}$.
We have
\[
\begin{aligned}
 z\int_0^\infty H(s)e^{zs}\d s
 &= z\int_0^Y RF_i
 =\sum_j e_jF_i(t_j)-\int_0^Y R'_{\rm reg}F_i-H(0),\\
 z\int_0^Y R'_{\rm reg}F_i&=-\sum_j f_jF_i(t_j)-I_i .
\end{aligned}
\]
The first step follows by exchanging the integrals in Definition~\ref{def:ang_erased_rows}.
The second step follows by integrating $RF_i'$ on each cell and using $\int RW_i=H(0)$.
The last step follows by the same integration with the constant slopes.
The negative half-line contributes $H(0)(z^{-1}+20(e^{-0.05z}-1)z^{-2})$ by direct integration.
Combining the two parts cancels the terms in $H(0)/z$.
\end{proof}

\begin{lemma}[Oscillatory endpoint bound]\label{lem:ang_endpoint}
At every radial knot $t$ and $|k|\ge19700$ in Definition~\ref{def:ang_transform},
\[
 |zF_i(t)|\le e^{ct}(W_i(0)+0.64)+P_i(t).
\]
\end{lemma}
\begin{proof}
The derivative of $P_i$ has modulus and total variation at most $16006$
on $[0,\infty)$ by summing the differentiated exponentials with absolute
coefficients, as in Lemma~\ref{lem:ang_coord}. Since $\rho$ is
nonnegative and decreasing on $[0,Y]$, both $P_i$ and $\rho$ attain
their maxima at zero. The derivative of $\rho$ is zero before $a$ and
$-1/t$ after $a$. Hence $|W_i'|\le16006+26.8/a$ on each smooth piece and
\[
 \operatorname{Var}(W_i')\le16006+4(26.8)/a .
\]
Indeed $\int|\rho P_i''|\le16006$ and
$2\int|\rho'P_i'|\le2(26.8)/a$, while the smooth part and jump of
$\rho'$ contribute together at most $2(26.8)/a$.
Integrating by parts gives
\[
 zF_i(t)=e^{zt}W_i(0)-W_i(t)+\int_0^t W_i'(u)e^{z(t-u)}\d u.
\]
A second integration on the smooth pieces bounds the integral by
$e^{ct}(3(16006)+6(26.8)/a)/(19700\cdot3.92698)<0.64e^{ct}$.
Since $W_i(t)\le P_i(t)$ the assertion follows.
\end{proof}

\begin{lemma}[Transform bounds]\label{lem:ang_transform}
For $|k|\ge19700$, the sums of the absolute erased transforms over rows,
multiplied by $(5\pi k/4)^2$, are bounded in block order by
$(3770,5060)$ at $c=5$ and $(8740,11550)$ at $c=8$.
\end{lemma}
\begin{proof}
Take $R=A_i^V,A_i^V-A_i^U$ in turn with corresponding erased row $H$.
Put $\Omega:=19700(3.92698)$ and $m:=105$.
Use $v_j,w_j$ for the one-sided endpoint values on $(t_j,t_{j+1})$.
Define $B_{ij}:=e^{ct_j}(W_i(0)+0.64)+P_i(t_j)$.
We have
\[
\begin{aligned}
 (5\pi k/4)^2|\widehat H(z)|
 &\le \sum_{j=0}^m B_{ij}(|e_j|+|f_j|/\Omega)\\
 &\quad+\sum_{j=0}^{m-1}P_i(t_j)(|w_j-v_j|+
 40(t_{j+1}-t_j)\max(|v_j|,|w_j|)).
\end{aligned}
\]
The first sum bounds the knot terms of Lemma~\ref{lem:ang_identity}
by Lemma~\ref{lem:ang_endpoint} and $|z|\ge\Omega$.
The second bounds $|I_i|+40|H(0)|$ cell by cell, since $W_i$
decreases by Lemma~\ref{lem:ang_coord}.

For $e^{ct_j}$ sum the exponential series to degree $30$, allowing
$2(8Y)^{31}/31!$ for the tail by the term ratios.
Enclose $P_i(t_j)$ by Definition~\ref{def:ang_angular} at $192$ bits.
Summing the first terms over rows gives upper bounds
$3739.09$, $5020.50$, $8703.71$ and $11510.01$ in the stated order.
The second terms sum to less than $29.19,38.27$ in block order at either damping.
Addition proves the bounds.
\end{proof}

\begin{lemma}[Finite transforms]\label{lem:ang_finite_transform}
For $|k|\le22599$ each ordinary or erased transform in block order can
be evaluated with absolute error at most $10^{-20}+2\cdot10^{-16}|v|$
at the resulting binary64 value $v$.
\end{lemma}
\begin{proof}
Use conjugation for negative $k$. Split at every knot and $a$, adding endpoints
$l+(l+b)/12$ starting at $l=0$ while below $t_0$, where $b:=Y/164$.
On each of the $151$ cells use $t=m+hy$, $|y|\le1$.
Direct substitution gives $18h<0.8(m+b)$.
Expand $W_i$ in the four functions $Q_k\rho$ from
Definition~\ref{def:ang_coord}. The absolute coefficient sum is below $1.701$.
On the disk of radius $0.8(m+b)$ around $m$ each basis function
extends holomorphically from its cell and has modulus below $10^4$.
Indeed $\Re t>-0.0014$, so $|Q_k(t)|<194$ by Lemma~\ref{lem:ang_coord}.
On a logarithmic cell $\Re t>0.028$ and $|t|<0.518$, so $|1-\log(t/a)|<5$.
Cauchy's estimate bounds the degree $26$ remainder by
$10^4\,18^{-27}/(1-1/18)<10^{-29}=:\epsilon_0$.

Integrate the Taylor polynomials and their first moments using
$\int_{-1}^1 y^j\d y=(1+(-1)^j)/(j+1)$, adding $2\epsilon_0$ per moment
before scaling by the cell width factor. This encloses $H(0)$ and $I_i$.
For $w':=zh$ and $E:=e^{2w'}$ set $B_j:=\int_{-1}^1y^j e^{w'(1-y)}\d y$.
Integration by parts gives $B_0=(E-1)/w'$ and
$B_j=((-1)^jE-1+jB_{j-1})/w'$ for $j\ge1$.
For each basis polynomial $\sum b_jy^j$, multiply the cumulative integral by $E$
and add $h\sum b_jB_j$. The error at a knot after combining the bases is bounded by
$2Ye^{8Y}\epsilon_0<16\epsilon_0$. Add the latter radius to each component.

For reproduction use outward intervals with $740$ binary digits for the
cell coefficients, and at least $650,510,390,264$ digits in the
recurrence on successive ranges beginning at $0,10,100,500$.
Enclose the polynomial integrals at the knots within $2^{-95}$ per
real component of each basis. The total error in each $F_i$, including
the Taylor tail, is below $3\cdot10^{-28}$.
One can round $H(0),I_i$ to absolute errors below $10^{-24}$,
since $|R|\le22$ and the absolute slope is below $22000$.
Use Lemmas~\ref{lem:ext_fourier_radial} and~\ref{lem:ang_identity}.
The sum of $|e_j|+|f_j|/5$ is below $60000$ on any row by
summing the rational jumps. As $|z|\ge5$, propagation through these
identities costs less than $5\cdot10^{-24}$. This leaves more than
$9\cdot10^{-21}$ before binary conversion for evaluating the identities,
which suffices even with $2^{-100}$ absolute errors per product and
phase, rescaling $f_j$ by $1/256$ and $z^{-2}$ by $256$.
Round both components to nearest to obtain the assertion.
\end{proof}

\begin{definition}[Direct frequencies]\label{def:ang_frequencies}
Retain $0\le p<204$ and $0\le q<Q_c(p)$.
For $S^D,S_5$ take $Q_5$ equal to $3200,1200,768,512$ on ranges
starting at $0,100,125,160$, respectively.
For $S_8$ take $Q_8$ equal to $10850,4352,2350,1400,768,480$
on ranges starting at $0,24,40,56,76,116$, respectively.
\end{definition}

\begin{definition}[Exponential parameters]\label{def:ang_parameters}
With Definition~\ref{def:ang_angular} put
$r_\nu:=\lambda_\nu+c-5$, $s:=r_\nu+\mathrm i(\beta+\tau)$,
$t:=r_\mu+\mathrm i(\beta-\tau)$.
Use $h,d,W$ of Definition~\ref{def:ext_fourier_sites} and put
$H:=1/h$, $D':=1/d$, $S:=1/s$, $T':=1/t$.
Write $\sum_{\rm sym}$ for addition of the term with $s,t$ interchanged.
\end{definition}

\begin{definition}[Partial fractions]\label{def:dhl33_fractions}
Write $D'$ as $d_1$ and set
\[
\begin{aligned}
 L&:=Hd_1-HS,& R&:=(HS^2+H^2S)/2,\\
 A&:=-R+(3H^2d_1+H^3)/4,&
 B&:=R+(d_1^3-Hd_1^2)/4-H^2d_1,\\
 C&:=(-d_1^3+Hd_1^2+H^2d_1-H^3)/4,&
 E&:=(d_1^2-H^2)/4.
\end{aligned}
\]
\end{definition}

\begin{lemma}[Site formulas]\label{lem:ang_sites}
For $u\le v$ the unnormalized entries  are the sums
with coefficients $b_{i\nu}b_{l\mu}W(h)$ over $\nu,\mu$ of
\[
 H,\quad H(S+T')+\sum_{\rm sym}Le^{-su},\quad
 uH(S+T')+\sum_{\rm sym}(Ae^{-s(v-u)}+Be^{-s(v+u)}+(C+uE)e^{-sv-tu}).
\]
\end{lemma}
\begin{proof}
Apply Definition~\ref{def:ext_site} to the two exponentials.
After removing $W(h)$ the constant parts are $1/h$, $1/(st)$
and $u/(st)$. The coefficients of the exponentials in order are
\[
 \frac{t}{hsd},\qquad \frac{t^2(2s+t)}{2h^3s^2d},\qquad
 \frac{t^2(2s-t)}{2hs^2d^3},\qquad
 -\frac{2st^2}{h^3d^3}+u\frac{st}{h^2d^2}.
\]
Substituting $h=s+t,d=s-t$ in Definition~\ref{def:dhl33_fractions}
and clearing denominators gives these four expressions.
In particular $C=-A-B$. Use $1/(st)=H(S+T')$ for the constant terms.
For the normalized entries divide by $0.4$ times each length as in
Definition~\ref{def:ext_site}. The expansion in
Definition~\ref{def:ang_coord} is exact at both dampings.
\end{proof}

\begin{definition}[Residue interpolation]\label{def:ang_grid}
For $p<80$ write $q:=3200+r+800m$ with $0\le r<800$ and $m\ge0$.
Put $\Omega:=8000\pi$, $x:=\Omega/\tau$ and $x_l:=(1+\cos((2l+1)\pi/16))/2$
for $0\le l<8$. Use the Lagrange basis $\ell_l$ at the $x_l$.
At each node use $\tau=\Omega/x_l$ for rational factors and keep all
site phases fixed at $q=3200+r$.
\end{definition}

\begin{definition}[Integrals on a prime interval]\label{def:dhl33_hit_integral}
For $l:=l_r$, $u:=u_r$, use
\[
 E_r(z):=(e^{-zl}-e^{-zu})/z,\qquad
 E_r^{(1)}(z):=(l e^{-zl}-u e^{-zu}+E_r(z))/z .
\]
At zero take $\delta_r,(u^2-l^2)/2$, respectively.
Define $A_r:=\delta_r+E_r(h)-E_r(s)-E_r(t)$ and $A_r^{(1)}$ by
replacing the four terms with $E_r^{(1)}$ at $0,h,s,t$ in the same order.
\end{definition}

\begin{definition}[An overlapping cutoff]\label{def:dhl33_hit_shift}
For a probe length $v\ge u_r$ write $b_z:=e^{-s(v-z)}$ and set
\[
 X_r(s,t;v):=S(b_{u_r}-b_{l_r})-e^{-sv}(\delta_r-E_r(t))
   -d_1(b_{u_r}e^{-tu_r}-b_{l_r}e^{-tl_r}).
\]
For $v<u_r$ put $X_r(s,t;v):=0$.
\end{definition}

\begin{lemma}[Site formulas]\label{lem:dhl33_hit_form}
Sum with multipliers $b_{i\nu}b_{l\mu}W(h)H$ as in Definition~\ref{def:ang_parameters}.
For Definition~\ref{def:dhl33_hit_measure} the three summands are
\[
\begin{gathered}
 A_r/u_r,\qquad (A_rA_k+\ind_{r=k}A_r^{(1)})/(u_ru_k),\\
 \frac{\ind_{v<u_r}(S+T')A_r+
 \sum_{\rm sym}(d_1-S)(e^{-sv}A_r-X_r(s,t;v))}{0.4vu_r}.
\end{gathered}
\]
\end{lemma}
\begin{proof}
A simultaneous difference at $z$ gives the multiplier
$D_z:=(1-e^{-sz})(1-e^{-tz})$. Its first two integrals
against $\d z,z\d z$ on $I_r$ are $A_r,A_r^{(1)}$ by
Definition~\ref{def:dhl33_hit_integral}.
This gives the first two formulas, including selection of a single prime twice.
For the last entry the transform of $\kappa_v$ divided by $W(h)H$ is
$S+T'+\sum_{\rm sym}(d_1-S)e^{-sv}$ by Lemma~\ref{lem:ang_sites}.
If $v<u_r$ then $v\le l_r$, so $\kappa_{v-z}$ is zero throughout the interval.
Otherwise subtract the expression at $v-z$. The constant terms then cancel.
We have
\[
 \int_{I_r}e^{-s(v-z)}D_z\,\d z
 =e^{-sv}\int_{I_r}(e^{sz}-1-e^{(s-t)z}+e^{-tz})\d z
 =X_r(s,t;v),
\]
where the first step expands the two factors and the second integrates
the four exponentials. The lengths are integer multiples of $10^{-3}$,
so every phase is fixed on the same residue classes as in
Definition~\ref{def:ang_grid}.
\end{proof}

\begin{definition}[List recurrence]\label{def:dhl33_rec}
For lists $I,J$ on $n$ sites write $K_n(I,J)$ for the sum of their
site products over injections of each list, with centered entries.
Use $K_n(\varnothing,\varnothing):=b^n$ and symmetry in $I,J$.
For a chosen occurrence $u$ let $I-u$ delete just that occurrence.
\end{definition}

\begin{lemma}[Evaluation by deletion]\label{lem:dhl33_rec}
For each $u\in I$,
$K_n(I,J)=nU_u K_{n-1}(I-u,J)+n\sum_{v\in J}U_{uv}K_{n-1}(I-u,J-v)$,
counting repeated occurrences. Differentiate for erasure.
\end{lemma}
\begin{proof}
Choose the site of $u$ in $n$ ways. Either it has no partner or it
has precisely one specified partner from $J$. Multiply its site value
by the sum for the remaining occurrences. Apply Lemma~\ref{lem:ang_delete}
and the product rule for the second assertion.

For a block use $n=33$ and sum with the matrix coefficients of
Definition~\ref{def:ang_poly}, including both list scales.
By symmetry one may combine the two orders for distinct lists.
Thus $h$ lists give $h(h+1)/2$ terms per block. By symmetry of the full matrix
the two mixed blocks give the same polynomial, including after differentiation.
\end{proof}

\begin{definition}[Probe offsets]\label{def:dhl33_offsets}
For $1\le r\le7$ put
\[
 \eta_r:=\delta_r/u_r+10^{-3}a_r,\qquad
 (a_1,\ldots,a_7):=(100,33,12,6,3,0,0).
\]
For parameters $\theta,\omega$ put $\mu_{r-1}:=\theta \chi_{r-1}$,
$\mu_{r+6}:=\omega\eta_r$ and $B_j^\mu(v):=X_{j,v}-\mu_v$.
\end{definition}

\begin{definition}[Centers for the direct sums]\label{def:ang_recenter}
Take $\omega:=1-\theta$. For the direct sums take $\theta:=1$
except when $p<p_*$ and $6\le q<Q'$, where $p_*:=28$ for $q<400$
and $18$ thereafter, $Q':=3200$ for $c=5$ and $Q':=750$ for $c=8$.
On this range use $\theta:=1/2,1/4,0$ on the successive intervals
beginning at $6,14,32$. For interpolation take $\theta:=0$ when $p<13$
and $\theta:=1$ otherwise.
\end{definition}

\begin{lemma}[Accuracy at finite sites]\label{lem:ang_siteerrors}
On the ranges of Definitions~\ref{def:ang_frequencies} and~\ref{def:ang_grid}
the sites at any center of Definition~\ref{def:ang_recenter} can be computed with absolute errors below $10^{-19}$
on untouched and $6\cdot10^{-17}$ on active entries before conversion to binary64.
At the interpolation nodes this refers to the exponential representation.
\end{lemma}
\begin{proof}
For Definition~\ref{def:ang_parameters}, direct summation at $192$ bits gives
\[
 11.5<r_\nu<34118,\qquad
 \max_{\nu,k}|q_{\nu k}|<4.75,\qquad
 \max_i\sum_\nu|b_{i\nu}|<26.8,\qquad \sum_\nu m_\nu<45.
\]
Use $|W(h)|\le\exp(e^{-a\Re h}/(a\Re h))<1.011$.
Form the phases from $e^{-\pi\mathrm i j/800}$ by reducing the integer
$(p\pm(2q+1))1000u$ modulo $1600$. This is unchanged along each
residue progression. Take $W$ from the exponential integral, setting it
to one for $\Re h\ge540$ at cost below $10^{-35}$. Enclose the other values
and real decays with outward intervals to $2^{-110}$ per component,
increasing precision as needed.

For clarity one may use fixed point arithmetic of step $\eta:=2^{-110}$
for Lemmas~\ref{lem:ang_sites} and~\ref{lem:dhl33_hit_form}. Allow $2\eta$ per real product and input
component. Take the four inverses with relative error below $1.1\cdot10^{-23}$.
For example, give their denominators to absolute error $410\cdot2^{-96}$
or less, using $2^{-96}$ for the common frequency unit and $\tau$.
Check that a first reciprocal has residual below $2.1\cdot10^{-15}$,
then multiply it by one plus its residual $1-z/z_{\rm app}$, where
$1/z_{\rm app}$ denotes that first reciprocal of $z$. With residual
evaluation error below $10^{-23}$ this suffices by squaring the initial
residual and using $|z|>7.85$.

Use $|H|\le1/23$, $|S|,|T'|\le1/11.5$, $|d_1|<1/7.85$.
Taking absolute monomials, with $|C|$ bounded via $A,B$, gives sums
below $32,3200,182000$ respectively, after multiplying by
$1.011(26.8)^2$ and the normalizers. Here the lengths lie in
$[0.015,0.148]$ and the exponentials have modulus at most one.
Thus the inverses cost at most $3.4\cdot10^{-23}$ times these bounds
since the degree is at most three.

For Lemma~\ref{lem:dhl33_hit_form} the sums of absolute terms
for $A_r,A_r^{(1)},X_r$ are below $0.471,0.12,0.641$,
respectively, by substitution. After multiplying by
$1.011(26.8)^2|H|$ and dividing by the normalizers,
the absolute sums are below $210000$ in all three formulas.
The same inverse error factor suffices since the degree is still
at most three. Equivalently one may expand first, using
$d_1 T'=S(d_1+T')$ and $d_1H=S(d_1+H)/2$;
for these versions use $260000$ instead.
The first rewrite affects at most eight terms and the second four
over both orders, adding at most
$1.011(26.8)^2(8+4)/(23(0.4)(0.015)^2(11.5)^2)$
to the absolute sum.

First sum over the $132$ nodes on each side in the four basis
coordinates, then contract with the two rows.
Per basis entry before normalization allow $132^2\cdot10^7\eta$ for
the original formulas and $132^2\cdot10^7\eta$ for the additional ones.
Indeed expansion gives fewer than $120$ terms per node pair, with
at most $30$ factors or products per term. Each local error costs
at most $8\eta$ times a remaining product of modulus below $32$,
including both $q$ factors. Addition on the fixed grid is exact.
These bounds also allow distributing a common factor over a partial sum.
The row sums are below $1.752$ and the largest normalizers are $27778$
for the original pairs and $11112$ for the new ones.
For the latter formulas one can store normalized basis entries to
step $2^{-59}$ before contraction, at cost below $4\cdot10^{-18}$
after contraction. The center moduli are below $1.66$, so the
centering adds at most $1.66^2$ times the untouched error and
$3.32$ times the single error. For a single entry the largest
normalizer is $1/(0.4\cdot0.015)$ and the absolute sum is below $3200$
for both types, using $1.011(26.8)^2(0.471)/(23\cdot0.015)<1000$ for a prime interval.
The single error is therefore below $4.3\cdot10^{-18}$, including storage.
For a pair the total including centering is below
\[
 260000(3.4\cdot10^{-23})+132^2\cdot10^7\eta(1.752)^2(27778)
 +4\cdot10^{-18}+1.66^2\cdot10^{-19}+3.32(4.3\cdot10^{-18})
 <6\cdot10^{-17}.
\]
The first two terms cover the inverse and fixed point errors respectively,
the third covers storage and the remaining terms cover centering.
\end{proof}

\begin{definition}[List expansion]\label{def:dhl33_rebase}
For each list $I$ and each subset of positions giving sublist $J$ set
\[
 a(J,I):=\frac{2^{-e_I}(33-|J|)!}{g_{|I|}(33-|I|)!}
 \prod_{v\in I\setminus J}(\mu_v-\chi_v).
\]
Use positions with multiplicity, including the empty subset.
Put $T_{JI}$ equal to the sum over all occurrences of $J$ in $I$.
\end{definition}

\begin{lemma}[Change of center]\label{lem:dhl33_recenter}
Replacing $\mathcal M_{jk}$ by $T\mathcal M_{jk}T^\top$ and using
unscaled sums with $B^\mu_j$ preserves the polynomial and its erased value
after changing the sites and erasure direction.
\end{lemma}
\begin{proof}
Expand each $B_j(v)$ as $B_j^\mu(v)+\mu_v-\chi_v$.
Each injection on the selected sublist has $(33-|J|)!/(33-|I|)!$
extensions. The two sides extend independently, so this is a polynomial
identity in the site values. At erasure use
$h_v:=(5/2)\ind_{v<7}-\mu_v$ in Lemma~\ref{lem:ang_delete}.

For $\theta=1,\omega=0$ use the original lists in the given order.
Otherwise sort the entries within each list and keep sublists with
nonzero multiplier in order of first occurrence. Process the original lists
in order and within each list the masks of omitted positions in increasing
binary order with the first position least significant.
\end{proof}

\begin{definition}[Positive polynomials]\label{def:dhl33_positive}
After Lemma~\ref{lem:dhl33_recenter} combine the two orders in each
block for distinct sublists, then take absolute coefficients.
Use Lemma~\ref{lem:dhl33_rec} with positive site arguments, differentiating
in the absolute direction for erasure. Denote the resulting polynomial by
$G_{jk}$, using $(\theta,\omega):=(0,1)$ for $p<204$ and
$(\theta,\omega):=(0,0)$ otherwise.
\end{definition}

\begin{lemma}[Absolute evaluation]\label{lem:dhl33_positive}
The polynomials $G_{jk}$ evaluated on upper bounds for the moduli
of the recentered sites bound the absolute block values.
Each monomial contains at least $20$ untouched factors.
\end{lemma}
\begin{proof}
Apply the triangle inequality to the recurrence and to its derivative
in Lemma~\ref{lem:dhl33_rec}.
Both lists together occupy at most twelve sites. At most one
further factor is removed by differentiation.
\end{proof}

\begin{definition}[Absolute recurrence]\label{def:dhl33_abs_rec}
Use Definition~\ref{def:ang_recenter} in Lemma~\ref{lem:dhl33_recenter}.
In Lemma~\ref{lem:dhl33_rec} replace the binary64 site entries by their
moduli with floors $10^{-4}$ for $b$ and $0.01$ for the others. Use
absolute coefficients after combining list orders and the moduli of
the direction entries. Write $C_{jk}$ for
the resulting positive evaluation, differentiating for erasure.
\end{definition}

\begin{lemma}[Sites at the interpolation nodes]\label{lem:ang_frozen_sites}
At the nodes of Definition~\ref{def:ang_grid}, every site at the
centers of Definition~\ref{def:ang_recenter} has modulus below $115$.
\end{lemma}
\begin{proof}
With $r_\nu$ as in Definition~\ref{def:ang_parameters}, we have
\[
 \max_i\sum_{\nu,\mu}
 \frac{|b_{i\nu}b_{i\mu}|}{\lambda_\nu+\lambda_\mu}<1.392 .
\]
Use the same double sum and root enclosures as in Lemma~\ref{lem:ang_coord},
taking absolute coefficients at $c=5$. By Cauchy--Schwarz on the
exponential sums with absolute coefficients the same bound holds for
two different rows. Thus the sum of the moduli of the multipliers
$b_{i\nu}b_{l\mu}W(h)H$ is below $1.011(1.392)$.

By Lemma~\ref{lem:ang_siteerrors} we have $11.5<r_\nu<34118$. Thus $|S|,|T'|<0.000041$, $|d_1|<0.000020$,
$|H|\le1/23$ and $|h|<69000$, since $\tau\ge8000\pi$ and $p<80$.
The phases have modulus one, and the real exponential factors have modulus at most one. Using $u,v\ge0.015$ and $u\le v$ in
Lemma~\ref{lem:ang_sites} gives bounds $0.048,87$ for the uncentered
single and pair. For the pair divide $A,B,C,E$ in
Definition~\ref{def:dhl33_fractions} by $H$ before substituting
these bounds, and cancel $u$ in every term containing it.

In Lemma~\ref{lem:dhl33_hit_form} we have
$|A_r|/u_r<2.011$, $|A_r^{(1)}|/u_r^2<2.012$ and
$|X_r|/u_r<1.014$ by the same reciprocal bounds. Substitution gives
bounds $3,9,1$ on the three entries in order. Centering now costs
at most $2(1.66)3+(1.66)^2(1.011)(1.392)$ in addition to the
uncentered bound. This proves the claim.
\end{proof}

\begin{lemma}[Block rounding]\label{lem:ang_block_round}
With at most $299925$ unordered pairs per center and combined
coefficient moduli at most $1.28$, the binary64 block error is below $1.6\cdot10^{-13}C_{jk}+10^{-120}$.
\end{lemma}
\begin{proof}
Consider the direct and interpolated inputs. The coefficient bound
applies after recentering and combining the two list orders, before
restoring the factor $33!$ below. Use nearest rounding with $u_0:=2^{-53}$.
Convert each combined coefficient directly from its rational value. Each nonzero direction
entry can be given to relative error $4u_0$ and zeros are exact.
By Lemma~\ref{lem:ang_siteerrors} and the floors, before
rounding the positive evaluation, the errors relative to the floored
moduli are at most $1.12\cdot10^{-15}$ and $6.12\cdot10^{-15}$
on untouched and active sites respectively, including conversion.
Each product has at most $12$ active sites. Its perturbation is bounded,
in units of the corresponding positive product, by
\[
 (1+1.12\cdot10^{-15})^{21}(1+6.12\cdot10^{-15})^{12}-1
 <9.7\cdot10^{-14}.
\]
Deletion cannot increase this bound.

For each recurrence store $K_n/n!$ and its derivative. Use successive
multiplication by $b/j$ for the empty pair through $j=33$,
forming the product with $b$ before multiplying by $1/j$.
The derivative for index $j>0$ is the preceding value.
For nonempty lists the factor $n$ disappears. Group equal partners
and restore $33!$ in the final coefficients. Use the upper triangle
by rows starting at zero, sum in $2048$ classes by index modulo $2048$,
then add in pairs. The final sum takes at most
$\lceil299925/2048\rceil+11=158$ additions on any path.

On any expanded path there are at most $33$ complex multiplications,
$80$ other products or conversions, $100$ additions in the recurrence
including the product rule, and $158$ final additions.
Indeed, with $a,b$ occurrences left, deleting a chosen occurrence
reduces $ab$ by at least the length of the opposite list.
Thus the number of recurrence additions is at most $2ab+a+b$ even
for the derivative. The empty product uses at most two real operations
per factor besides complex multiplication, including conversion of $1/j$.
Other factors use at most one multiplicity each.
A complex multiplication costs at most $4u_0$ times the product of
the moduli by componentwise rounding, including fused products.
Put $\gamma_j:=ju_0/(1-ju_0)$. The signed arithmetic costs at most
$\gamma_{560}$ times the exact positive evaluation, since
$4(33)+80+100+158+4<560$. For the positive computation
$\gamma_{1200}$ suffices, allowing four extra operations per modulus
for squares, addition and square root. Hence the relative allowance is
\[
 (9.7\cdot10^{-14}+\gamma_{560})/(1-\gamma_{1200})<1.6\cdot10^{-13}
\]
in units of the computed positive evaluation by summing over paths.
Underflow costs less than $10^{-120}$
in all. Indeed each operation costs at most $10^{-307}$ additionally,
the sites have modulus below $500$ by Lemmas~\ref{lem:ext_variation},
\ref{lem:ang_coord} and~\ref{lem:dhl33_hit_norm} with centering
and by Lemma~\ref{lem:ang_frozen_sites} at the interpolation nodes,
and $10^{10}(500)^{33}33!(33)^{12}$ bounds the accumulated amplification,
including the list sums. Adding the errors proves the claim.
\end{proof}

\begin{lemma}[Direct sums]\label{lem:ang_finite}
Under the hypotheses of Lemma~\ref{lem:ang_block_round}, the error for
each direct sum in Definition~\ref{def:ang_frequencies} is at most
$1.6\cdot10^{-13}U+10^{-12}V+10^{-12}$ with the positive sums below.
\end{lemma}
\begin{proof}
For each $q$ run from $p=0$ until $Q_c(p)\le q$ or $p=204$.
The counts for $c=5,8$ are $399408,468592$.
Use Lemmas~\ref{lem:ang_sites}, \ref{lem:dhl33_hit_form} and~\ref{lem:dhl33_rec} for the
$169$ row pairs. For the two transform indices use
$p+2q+1,p-2q-1$ with conjugation at negative indices.
Multiply the real sum by $3.125$ for $p=0$ and $6.25$ otherwise.
In the sum of Definition~\ref{def:ang_series} form two additional
positive sums $U,V$. In both put the modulus of each transform with
floor $10^{-6}$. For $U$ replace the block by $C_{jk}$ of
Definition~\ref{def:dhl33_abs_rec}, and for $V$ use its computed
modulus without replacing the sites by moduli.

Use the summation of Lemma~\ref{lem:ang_block_round}, adding over
row pairs within each block and then summing the modes in pairs.
For reproduction the successive operations at each
mode are to initialize the empty list powers and their derivatives,
delete the last letter of the shorter sorted nonempty list with ties
settled lexicographically, and apply each of the three block coefficient
vectors to the same list products. Include both orders of the mixed
block in all three sums.

The absolute error per sum is at most
\[
 1.6\cdot10^{-13}U+10^{-12}V+10^{-12},
\]
where the first term follows from Lemma~\ref{lem:ang_block_round}
and the second covers the transform errors, multiplication and summation.
Indeed each transform costs at most $1.03\cdot10^{-14}$ times its
floored modulus by Lemma~\ref{lem:ang_finite_transform}, and fewer
than $1000$ real roundings occur on each remaining path.
The last term covers printing and absolute underflow errors.
\end{proof}

\begin{definition}[Knot phases]\label{def:dhl33_mom}
Put $\delta:=0.0021581$, $a_r:=4+(r+1/2)/800$, $x_m':=4/(m+a_r)$,
$\zeta_n:=e^{2\pi\mathrm i n(1581/10000)}$, $\tau_r:=\pi(6401+2r)/0.8$.
For $|n|\le105$ put
\[
 M_{rnl}:=e^{\mathrm i\tau_r n\delta}
 \sum_{m\ge0}\zeta_n^m(x_m')^2\ell_l(x_m').
\]
\end{definition}

\begin{lemma}[Residue sums]\label{lem:dhl33_mom}
The coefficients of Definition~\ref{def:dhl33_mom} have modulus below $1.30$
and can be evaluated to absolute error below $10^{-14}$.
\end{lemma}
\begin{proof}
Use conjugation for $n<0$. For the first $4096$ terms form powers
by reducing $1581nm$ modulo $10000$, evaluating $\ell_l$ in product form.
For the rest expand $x^2\ell_l(x)$ in the powers $x^j$, $2\le j\le9$.
The absolute coefficient sum is below $10^6$ by the eight products.
For $n=0$ each remaining power sum is $4^j\zeta(j,4096+a_r)$,
where $\zeta(s,t):=\sum_{m\ge0}(m+t)^{-s}$.

For $n\ne0$ we have $|1-\zeta_n|>0.024$ by checking the $105$ residues.
Let $f(m):=(4/(m+a_r))^j$, $M:=4096$, $\Delta f(m):=f(m+1)-f(m)$.
The tail of this power is
\[
 \frac{\zeta_n^M}{1-\zeta_n}
 \sum_{k=0}^{43}(\frac{\zeta_n}{1-\zeta_n})^k\Delta^k f(M)
 +\mathcal R,\qquad
 |\mathcal R|\le\frac{4^j j(j+1)\cdots(j+42)}
 {0.024^{44}(M+a_r)^{j+43}}<2.2\cdot10^{-36}.
\]
The identity follows by subtracting the shifted sum $44$ times.
The absolute sum of $\Delta^{44}f$ telescopes to $|\Delta^{43}f(M)|$
since the differences alternate in sign by integrating the derivatives
on unit cubes. Bounding that integral by its left value proves the inequality.

Use outward intervals at $520$ bits for the tail and roots, and sum
the initial products at step $2^{-110}$ with errors below twice this step
per real product and input component. Since $|x_m'-x_l|\le1$ and
the reciprocal basis denominators are below $4096$ in modulus, even
$10^7$ steps per summand cover propagation over the nine factors,
the root and the phase. The total error before conversion is below
$10^{-21}$. Maximizing over $800\cdot106\cdot8$ values gives a modulus
below $1.297$, yielding both claims after conversion.
\end{proof}

\begin{definition}[Site bounds]\label{def:dhl33_sitebounds}
For fixed $p$ and $Q$ put $\Omega:=2\pi Q/0.8>\beta$ and $x:=\Omega/\tau$.
Use polynomials in $y$ through degree eight, coefficient $j$ bounding
the modulus of the $j$th derivative in $x$ divided by $j!$ on $[0,1]$.
For $x/(\pm\mathrm i\omega+zx)$ use
$v+\omega v^2\sum_{j=1}^8(|z|v)^{j-1}y^j$, $v:=1/(\omega-|\Im z|)$.
\end{definition}

\begin{definition}[Active entries]\label{def:dhl33_active}
In Lemma~\ref{lem:ang_sites} keep phases fixed and bound coefficients
absolutely as in Definition~\ref{def:dhl33_sitebounds}.
For $S,T'$ take $\omega=\Omega$, $z=r_\nu+\mathrm i\beta,r_\mu+\mathrm i\beta$
respectively, and for $d_1$ take $\omega=2\Omega$, $z=r_\nu-r_\mu$.
Use $|H|$, the real decays and $1.011m_\nu m_\mu$, retaining the
normalizers and the four terms of $C$ in Definition~\ref{def:dhl33_fractions}.
\end{definition}

\begin{definition}[Tail entries for prime divisors]\label{def:dhl33_newtay}
In Definition~\ref{def:dhl33_hit_integral} write
\[
 B_r:=\delta_r-\eta_r u_r+E_r(h),\qquad
 C_r:=(u_r^2-l_r^2)/2+E_r^{(1)}(h),\qquad
 D_r:=E_r(s)+E_r(t).
\]
Use $D_r^{(1)}:=E_r^{(1)}(s)+E_r^{(1)}(t)$.
\end{definition}

\begin{definition}[Constant contributions]\label{def:dhl33_newcon}
For $H$ and $HH$ use respectively
\[
 (B_r-D_r)/u_r,\qquad
 ((B_r-D_r)(B_k-D_k)+\ind_{r=k}(C_r-D_r^{(1)}))/(u_ru_k)
\]
in Lemma~\ref{lem:dhl33_hit_form}. For terms containing no $D_r,D_r^{(1)}$
of any index sum first over $\nu,\mu$ with the complex multipliers of
that lemma, then take the maximum modulus over $i,l$ and add $10^{-9}$.
\end{definition}

\begin{definition}[Overlapping contributions]\label{def:dhl33_newov}
For $HK$ replace $A_r$ in both terms of the last numerator in
Lemma~\ref{lem:dhl33_hit_form} by $B_r-D_r$. Include also
$-\ind_{v\ge u_r}\eta_r u_r(S+T')$ in that numerator.
For all these terms and the remaining terms in Definition~\ref{def:dhl33_newcon}
take absolute coefficients as in Definition~\ref{def:dhl33_active}.
Keep $|B_r|,|H|$ and the real decays, using $1.011m_\nu m_\mu$.
\end{definition}

\begin{lemma}[Bounds at the new centers]\label{lem:ang_newtay}
Definitions~\ref{def:dhl33_newcon} and~\ref{def:dhl33_newov} give
Taylor bounds for the additional entries at $(\theta,\omega)=(0,1)$.
For each such coefficient use $1.000001$ times this bound plus $10^{-12}$.
The constant terms also cover the exact sites.
\end{lemma}
\begin{proof}
Expansion at the offset $\eta_r$ replaces $A_r$ by
$A_r-\eta_ru_r=B_r-D_r$ in a single factor. With two selections it
does this in each factor separately, leaving the equal-prime term unchanged.
For $HK$ subtract $\eta_r$ times the single $K$ entry.
Its two exponentials are accounted for by the change to $A_r$,
as is its constant term when $v<u_r$. When $v\ge u_r$ the latter
term is precisely the additional subtraction in
Definition~\ref{def:dhl33_newov}. The terms without $D_r,D_r^{(1)}$
in Definition~\ref{def:dhl33_newcon} depend only on $p$ and the damping.
For the rest apply the product rule with Definition~\ref{def:dhl33_sitebounds}
to each product, first expanding the definitions of $E_r$ and
$E_r^{(1)}$ at $s,t$. The exponentials are constant at fixed phases.
For the complex sums use the precision of Lemma~\ref{lem:ang_siteerrors}
before taking moduli. Their absolute error is below $10^{-12}$
by the same product counts. For the positive sums the relative allowance
covers two sums of length $132$ and the products of polynomials
with at most nine terms in each coefficient.
\end{proof}

\begin{definition}[Polynomial arguments]\label{def:ang_arguments}
For $p<204$ take $Q:=Q_c(p)$ and use Definition~\ref{def:dhl33_active}
plus $10^{-15}$ per coefficient for original uncentered active entries.
Use Lemma~\ref{lem:ang_newtay} for sites containing a prime selection.
For $b$ use the maximum modulus of its exponential evaluation over $i,l$
plus $10^{-10}$, independent of $x$. Write $V_p$ for the vector so obtained
and $G_{jk,p}:=G_{jk}(V_p)$ with Definition~\ref{def:dhl33_positive}.
\end{definition}

\begin{lemma}[Tail polynomials]\label{lem:ang_tailpoly}
For fixed phases $G_{jk,p}$ bounds the Taylor coefficients of the
block with exponential entries. Its constant term also bounds the exact
block modulus on $q\ge Q_c(p)$.
\end{lemma}
\begin{proof}
For the reciprocal factor of Definition~\ref{def:dhl33_sitebounds}
the $j$th derivative divided by $j!$, $j\ge1$, is
$\pm\mathrm i\omega(-z)^{j-1}/(\pm\mathrm i\omega+zx)^{j+1}$.
Use the imaginary part to bound the denominator.
The product rule gives multiplication of the positive polynomials.
Now apply Lemmas~\ref{lem:ang_sites}, \ref{lem:ang_newtay} and~\ref{lem:dhl33_positive}.

Use the rational coefficients of the three blocks $00,01,11$
from Lemma~\ref{lem:dhl33_recenter}. Compute $G_{jk}$ by the
recurrence in Definition~\ref{def:dhl33_positive}, truncating
every product through degree eight. Use degree zero only where indicated.
All these sums are positive.
Under the coefficient and pair bounds of Lemma~\ref{lem:ang_block_round}
an upward factor $1.001$ on final positive sums suffices even with
binary64 and nearest rounding. Indeed the elementary inputs can be
enclosed first at $192$ bits. For $b$ use Lemma~\ref{lem:ang_siteerrors}
at $q=0$. With the real differences formed before conversion,
fewer than $10^8$ relative errors of size $2^{-52}$ occur on a product
path, including the two node sums, at most $299925$ list pairs and the
frequency sums. Bounds through degree eight involve at most $33$ site
factors and nine terms per convolution coefficient. Real decays below
$10^{-100}$ can instead be replaced by $10^{-100}$, with cost below
$10^{-60}$ per site coefficient by substitution. In the bounds below
the factor $1.001$ is applied after the separate sums.
\end{proof}

\begin{definition}[Scaled knot sums]\label{def:dhl33_scaled}
For $c=5$ put $w:=|5+\mathrm i\beta|/\Omega$, $g:=1/(1-w)$,
$J:=g\sum_{j=0}^8(gw y)^j$. Let $E_b,F_b$ be the sums over rows and
knots of $e^{5t_j}|e_j|,e^{5t_j}|f_j|$ for block $b$.
Put $Y_b:=E_bJ+F_b(1+y)J^2/\Omega$ and
$Z_p:=\sigma_p Q_5(p)\sum_{b,d=0}^1Y_bY_dG_{bd,p}/\Omega^2$.
\end{definition}

\begin{definition}[Interpolated contribution]\label{def:ang_interp}
For $p<80$ expand both ordinary transforms by Lemma~\ref{lem:ext_fourier_radial}.
For knots $t_j,t_k$ put $n:=j-k$. Remove the factor
$e^{\mathrm i\tau n\delta}/\tau^2$. Use the exponential site entries.
Sum the values at the eight nodes of Definition~\ref{def:ang_grid}
with weights $M_{rnl}/\Omega^2$, taking the real part and including
$\sigma_p$ as in Definition~\ref{def:ang_series}. Denote the total by $I$.
\end{definition}

\begin{lemma}[Ordinary transverse tail]\label{lem:ang_ordinary_transverse_tail}
For $p<204$, $q\ge Q_5(p)$ the ordinary sum differs from $I$
by at most $2^{-15}\sum_{p<80}[y^8]Z_p+\sum_{80\le p<204} Z_p(0)$.
\end{lemma}
\begin{proof}
For each residue the removed phase is
$e^{\mathrm i\tau_r n\delta}\zeta_n^m$ since $1000\delta=2.1581$.
The remaining knot factors for each row are
\[
 e^{(5+\mathrm i\beta)t_j}
 (e_j\tau/z_\pm+f_j\tau/z_\pm^2).
\]
Their Taylor bounds summed over each block are $Y_b$ by differentiating
$1/(\pm\mathrm i+(5+\mathrm i\beta)x/\Omega)$ and using $x/\Omega=1/\tau$.
Here $w<1$ throughout. Also
$\sum_{q\ge Q}\tau^{-2}\le Q/\Omega^2$
by integrating the convex function $t^{-2}$ over the unit intervals
about $q+1/2$. Consequently Lemma~\ref{lem:ang_tailpoly} gives
$Z_p$ for the bounds after summing in $q$.

For interpolation the product of distances to the eight nodes has
modulus at most $2^{-15}$ since it is the monic shifted Chebyshev
polynomial. The interpolation remainder for the real part, after
multiplication by the fixed phase of each summand, is bounded by this
factor times the eighth derivative bound divided by $8!$. On summing
the interpolants the weights are exactly those of Definition~\ref{def:dhl33_mom}
since $\Omega/\tau=x_m'$.
For $p\ge80$ simply use the constant coefficient.

Summing the knot jumps in Definition~\ref{def:dhl33_scaled}
gives $E_0<152.62$, $E_1<203.24$, $F_0<92130$ and $F_1<112508$.
The two ranges contribute at most $2^{-15}\sum_{p<80}[y^8]Z_p$
and $\sum_{80\le p<204}Z_p(0)$, respectively.
\end{proof}

\begin{lemma}[Erased transverse tails]\label{lem:ang_erased_transverse_tails}
For $p<204$, $q\ge Q_c(p)$, the absolute errors in $S_5,S_8$
are bounded by the two sums of transform products below.
\end{lemma}
\begin{proof}
For either block $b$ write $T_b(k)$ for the sum over $i$ of the
absolute erased transforms at $c+5\pi\mathrm i k/4$.
Up to $q=11099$ use Lemma~\ref{lem:ang_finite_transform},
multiplying each computed modulus by $1+10^{-14}$ and adding $10^{-18}$.
Sum
\[
 \sum_{p=0}^{203}\sigma_p\sum_{q=Q_c(p)}^{11099}
 \sum_{b,d=0}^1G_{bd,p}(0)T_b(2q+1+p)T_d(2q+1-p).
\]
This bounds the finite part by Lemma~\ref{lem:ang_tailpoly}
and conjugation.

For the remaining $q$ put $w:=22201-p$. Both indices are at least
$w>19700$. For each $p,b,d$ replace the sum of the two-transform
products by
\[
 \frac{K_bK_d}{3.92698^4}(w^{-4}+1/(6w^3)),
\]
where $K_b,K_d$ are the two applicable constants of
Lemma~\ref{lem:ang_transform}. This follows from that lemma for
the first term and integration with step two for the rest.
\end{proof}

\begin{lemma}[Norms of the rows]\label{lem:ang_radnorm}
The sums over $i$ of $\|e^{cs}R_{ib}\|_2$ for $b=0,1$ are bounded by
$(22.14,23.07)$ for the ordinary rows and by $(2.15,2.17),(4.32,4.47)$
for the erased rows at $c=5,8$, respectively.
\end{lemma}
\begin{proof}
For ordinary rows bound $e^{10s}$ on each knot interval by its chord.
With endpoint values $v,w$ of a row, the two chord coefficients
in the integral of its square are
$\delta(3v^2+2vw+w^2)/12$ and $\delta(v^2+2vw+3w^2)/12$
by integrating the cubic. After summing cells, taking square roots
and summing rows the bounds are $22.14,23.07$.

For erased rows, Parseval gives $0.8$ times the squared norm as
the sum of squared transform moduli over even integers $k$.
Use the individual bounds of Lemma~\ref{lem:ang_erased_transverse_tails} for
$|k|\le22599$. For the rest, on each row let $K$ be the ceiling
of the sum of its two bounds in the proof of Lemma~\ref{lem:ang_transform}.
Add $2K^2/(3\cdot3.92698^4\cdot22599^3)$ by integrating $t^{-4}$
over the whole positive tail and using symmetry.
Dividing by $0.8$ and summing the square roots gives upper bounds
$2.15,2.17$ at $c=5$ and $4.32,4.47$ at $c=8$.
\end{proof}

\begin{lemma}[Translated one-site norms]\label{lem:ang_far_tau}
For $1\le r\le7$ the $L^2$ norm of $e^{-5t}P_i(t)$ on $t\ge l_r$
is at most $\tau_r$, with
\[
 (\tau_1,\ldots,\tau_7):=(0.64,0.39,0.29,0.22,0.17,0.12,0.09).
\]
\end{lemma}
\begin{proof}
Use monotonicity from Lemma~\ref{lem:ang_coord}.
For $j=10^4l_r,\ldots,12960$ add
$10^{-4}e^{-j/1000}P_i(j/10^4)^2$.
The remaining squared norm is at most $1.04e^{-12.96}$ by
Lemma~\ref{lem:ang_coord}. Add this quantity and take the
square root. With the thirteen rows of Definition~\ref{def:ang_coord}
and outward arithmetic at $160$ bits, the maxima are below
\[
 0.63025,\quad0.38536,\quad0.28075,\quad0.21425,\quad
 0.16337,\quad0.11626,\quad0.08171 .
\]
The sums dominate the integrals by the left endpoint bound.
\end{proof}

\begin{definition}[First-index majorants]\label{def:ang_far_entries}
For an untouched bound $b$ put $w_r:=\delta_r/u_r$,
$A_r:=(1.02+\tau_r)^2-1.02^2+b$ and
$A_{rk}:=(1.02+\tau_r+\tau_k+\min(\tau_r,\tau_k))^2-1.02^2+b$.
Use for $H,HH,HK$, in order,
\[
 w_r A_r,\quad w_r w_k A_{rk}+\ind_{r=k}(1-l_r^2/u_r^2)A_r/2,\quad
 3w_r(1.02+\tau_r)^2\min(1,(l_r+u_r)/(2v)).
\]
\end{definition}

\begin{lemma}[Large-index entries with prime divisors]\label{lem:ang_far_entries}
Definition~\ref{def:ang_far_entries} bounds the additional uncentered
entries at either damping, uniformly in $q$.
\end{lemma}
\begin{proof}
The diagonal has density at most one by Lemma~\ref{lem:ext_kernel}.
The unshifted factor has norm below $1.02$ by Lemma~\ref{lem:ang_coord}.
By Lemma~\ref{lem:ang_far_tau} a factor shifted by $z\in I_r$
has norm at most $\tau_r$, and with a further shift in $I_k$ at most
$\min(\tau_r,\tau_k)$. Expand the differences in
Definition~\ref{def:dhl33_hit_measure}. Keep the bound $b$ for the
unshifted product and apply Cauchy--Schwarz to every other term.
This gives $A_r,A_{rk}$ for one and two differences.
Integration of $1/u_r$ and of $z/u_r^2$ gives the two multipliers
in the first two entries.

For $HK$ use the kernel of Lemma~\ref{lem:dhl33_hit_norm}.
For each common translation $t$ one can first extract $e^{-10t}$
since the remaining profiles decrease in modulus.
Thus for each $z$ the cost before division by $0.4vu_r$ is bounded
by $1.2\min(z,v)(1.02+\tau_r)^2$.
Integrate the minimum using the smaller of the integrals of its
two arguments to obtain the stated bound.
\end{proof}

\begin{definition}[Shifted exponential bounds]\label{def:ang_far_exp}
Set $R:=1.011/(2\beta)$ for $p\ge204$ and
\[
 (q_1,\ldots,q_7):=(8.74,3.06,1.75,1.21,0.89,0.62,0.43).
\]
Set $F(t):=b+Rt(53.6+t)$. In Definition~\ref{def:ang_far_entries}
also allow $A_r:=F(q_r)$ and $A_{rk}:=F(q_r+q_k+\min(q_r,q_k))$.
For $HK$ also allow $7.5w_rR(26.8+q_r)^2$. Take the smaller
bound for each entry, including the full diagonal contribution for $HH$.
\end{definition}

\begin{lemma}[Decay in the first index]\label{lem:ang_far_exp}
The alternate bounds in Definition~\ref{def:ang_far_exp} hold uniformly
over the second index and both dampings.
\end{lemma}
\begin{proof}
Write $B_i(z):=\sum_\nu|b_{i\nu}|e^{-\lambda_\nu z}$.
Summation as in Lemma~\ref{lem:ang_coord} at $192$ bits gives
$B_i(l_r)<q_r$ for all $13$ rows and $7$ endpoints, and $B_i(0)<26.8$.
For shifts $z,w\ge0$ we have
\[
 |\sum_{\nu,\mu}b_{i\nu}b_{j\mu}W(h)He^{-sz-tw}|
 \le R B_i(z)B_j(w),
\]
by $|W(h)|<1.011$, $|\Im h|=2\beta$ and $c\ge5$.
In one difference the two shifts on each side are $0,z$.
With two differences these are $0,z,w,z+w$ where $z\in I_r,w\in I_k$.
In both cases retain $b$ for the unshifted product.
Summing the other bounds gives the indicated $F$.
Integration as in Lemma~\ref{lem:ang_far_entries} includes the single
selection in $HH$.

For the mixed entry, after removing $W(h)H$ the kernel at $v$ has transform
\[
 \int_0^v(e^{-sx}+e^{-tx}-e^{-sx-t(v-x)})\d x
\]
by Lemma~\ref{lem:ang_sites}. Subtract the transform at $v-z$,
taken as zero for $v\le z$. The modulus of the difference is at most $3v$.
Indeed for $v>z$ the first two terms cost at most $2z$ together,
and the last integrals cost at most $v+(v-z)$.
Expand the two shifted factors and apply the preceding absolute estimates
to bound the result before integration by $3vR(26.8+q_r)^2$.
Integration and division by $0.4vu_r$ complete the proof.
\end{proof}

\begin{definition}[Transform products]\label{def:dhl33_far_rows}
For $204\le p<800$ write $T_b(k)$ for the sum over rows of absolute
transform values in block $b$ at $c+5\pi\mathrm i k/4$, with the
ordinary or erased rows as appropriate. Set $v_p:=21701-p$ and put
\[
 J_{bd,p}:=6.25\sum_{q=0}^{10849}
 T_b(2q+1+p)T_d(|2q+1-p|).
\]
Use the modulus allowances of Lemma~\ref{lem:ang_erased_transverse_tails}.
\end{definition}

\begin{lemma}[Paired transforms]\label{lem:ang_far_rows}
Set $h:=1$ for ordinary rows and $2$ for erased rows. The bound
in Definition~\ref{def:dhl33_far_rows} extends to every $q\ge0$
on adding
\[
 6.25 K_bK_d( v_p^{-2h}+v_p^{1-2h}/(4h-2))/3.92698^{2h}.
\]
Here $K_b$ is specified in the proof.
\end{lemma}
\begin{proof}
For erased rows take the constants of Lemma~\ref{lem:ang_transform}.
For ordinary rows put
\[
 (K_0,K_1):=(152.62,203.24)+(92130,112508)/(3.92698\cdot20902).
\]
Indeed both indices for $q\ge10850$ are at least $v_p\ge20902$.
By the knot sums of Lemma~\ref{lem:ang_ordinary_transverse_tail} and the transform
formula of Lemma~\ref{lem:ext_fourier_radial} in the ordinary case, or
by Lemma~\ref{lem:ang_transform} in the erased case,
$T_b(k)\le K_b/(3.92698|k|)^h$ there.
Sum the first term and integrate the rest with step two.
For the finite sum the largest index is $21699+799<22599$.
\end{proof}

\begin{lemma}[Uniform bounds at large first indices]\label{lem:ang_pair_large}
For $p\ge800$ and both dampings the normalized uncentered entries
with one and two $K$ probes have modulus below $0.875$ and $12$, respectively.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:ang_sites}. Put $w:=v-u\ge0$, $X_s:=e^{-sw}$,
$Z:=e^{-hu}$, $Y_s:=e^{-du}$ and $r:=1/(2\beta)$.
Then $|H|\le r$. In the one-probe expression remove the factor $H$.
The remainder is
\[
 S(1-e^{-su})+T'(1-e^{-tu})+d_1(e^{-su}-e^{-tu}).
\]
Each term is bounded by $u$ by integrating $e^{-sx}$, $e^{-tx}$ or
$-e^{-sx-t(u-x)}$ over $[0,u]$. This gives $7.5r$ after normalization
and restoration of $H$.

In the pair expression write the summand, including $uHS$, as
\[
\begin{aligned}
 &uHS-X_sR(1-e^{-2su})\\
 &+X_s(3H^2d_1+H^3)(1-Z)/4-H^2X_s Z(d_1(Y_s-1)+u/4)\\
 &-Hd_1^2X_s Z(Y_s-1)/4+d_1^3X_s Z(Y_s-1+du)/4.
\end{aligned}
\]
This identity follows from $A+B+C=0$ and $ZY_s=e^{-2su}$.
Add its interchange, replacing $d$ by $-d$.
For the first line use
\[
 |1-X_s(1-e^{-2su})/(2su)|
 \le (2u)^{-1}\int_0^{2u}|s|(w+x)\d x=|s|v,
\]
where the inequality follows by averaging $1-e^{-s(w+x)}$
and the equality by integration. Thus the first line costs at most
$2uvr+2ur^2$ including the interchange.

We have $|X_s-X_t|\le |d|w$ and $|1-Z|\le u|h|$ by integration.
In the Taylor expansion of $Y_s$ through order $j-1$, the remainder
after multiplication by $Z$ is bounded by $e^{-22u}|du|^j/j!$.
Indeed $\Re s,\Re t>11$ by the node rates in
Definition~\ref{def:ang_angular}, and $|Ze^{-d x}|\le e^{-22u}$
for $0\le x\le u$. These estimates also hold with $s,t$ interchanged.
Hence the second line costs at most $3uwr/4+3ur^2$.
For the two terms of the third line retain respectively the linear
and quadratic Taylor terms after the displayed cancellations.
In each case these terms combine with the interchange through $X_s-X_t$.
The two bounds including remainders are
\[
 r(uw+u^2)/4,\qquad e^{-22u}(u^2w/8+u^3/12).
\]
Thus after division by $0.16uv$ the bound is
$(3r+5r^2/0.015+1/(176e))/0.16$, since $ue^{-22u}\le1/(22e)$.
For both entries multiply by $1.011(26.8)^2$ as in
Lemma~\ref{lem:ang_siteerrors}. Taking $r\le1/(2000\pi)$ proves both bounds.
\end{proof}

\begin{definition}[Longitudinal ranges]\label{def:ang_long}
For $204\le p<800$ use the untouched and $K$ entries of
Lemma~\ref{lem:ang_sites} on $0\le q<640$.
Take the maximum modulus over $q,i,l$ separately for each entry.
For $b$ add $10^{-7}$. For the other entries add $0.01$ and take
the larger of this bound and the constant term of
Definition~\ref{def:dhl33_active} for $Q=640$ plus $10^{-15}$.
Append the bounds of Definition~\ref{def:ang_far_exp} with the same
untouched bound and denote the resulting vector by $V_p$.
\end{definition}

\begin{lemma}[Large first indices]\label{lem:ang_long}
For $p\ge204$ the absolute sum over $q$ is bounded by
$\sum_{b,d}G_{bd}(V_p)$ weighted by the enlarged $J_{bd,p}$ for
$p<800$ and by $5M_bM_d$ otherwise.
\end{lemma}
\begin{proof}
For $204\le p<800$ use Definition~\ref{def:ang_long}.
The larger transverse indices are covered as in Lemma~\ref{lem:ang_tailpoly}.
For reproduction of the smaller indices, $|ah|>237$.
In $W(h)$ evaluate the integral by
\[
 \frac{e^{-ah}}{ah}\sum_{j=0}^7\frac{(-1)^jj!}{(ah)^j}
\]
with absolute error at most $8!e^{-a\Re h}/(a\Re h\,|ah|^8)$ by
eight integrations by parts. The displayed quantity has modulus
below $0.00015$. Use the exponential series through degree four.
The total error in $W$ is below $10^{-14}$.
Evaluate phases by integer reduction as in Lemma~\ref{lem:ang_siteerrors},
using $e^{-593\pi\mathrm i p/1600}$ for the phase of $e^{-ah}$.

For example, binary64 summation over one node index at a time suffices.
In the absolute estimates of Lemma~\ref{lem:ang_siteerrors} replace
$26.8$ by $45$ for the uncontracted coefficients. This bounds the
absolute sums by $90$ for the untouched entry and $520000$ for either
active entry. Form the imaginary parts directly from the integer
frequencies and form $d$ by subtracting just the real rates and adding
$2\mathrm i\tau$. Its relative error is below $2\cdot10^{-12}$
since the real rates are below $34118$ and $2\tau>7.85$.
Allow $10^{-10}$ times each absolute sum for arithmetic. This covers
three inverse errors and fewer than $2000$ real operations on each
product path, including the two sums of length $132$.
This costs less than the two additions in Definition~\ref{def:ang_long}.

For $p\ge800$ use $93/p$ on the untouched entry. Indeed at zero shifts
Lemma~\ref{lem:ang_far_exp} gives $1.011(26.8)^2/(2\beta)<93/p$
since $\beta=\pi p/0.8$.

For $p\ge800$ use $0.875,12$ on the $K$ entries by
Lemma~\ref{lem:ang_pair_large}. Use Lemma~\ref{lem:ang_far_exp} throughout.
Let $M_b$ be the applicable norm bound of Lemma~\ref{lem:ang_radnorm}.
For $204\le p<800$ use $\sum_{b,d}G_{bd}(V_p)$ with each summand
multiplied by the corresponding $J_{bd,p}$ enlarged as in
Lemma~\ref{lem:ang_far_rows}. The largest enlarged factors
are below $139.5181,0.1256,0.6384$, respectively.
For each $p\ge800$ the bound after summing over $q$ is
$5\sum_{b,d}M_bM_dG_{bd}(V_p)$ by Lemma~\ref{lem:dhl33_positive},
Cauchy--Schwarz and Parseval with $\sigma_p T=5$.
At $p_0=800,5000$ multiply the first term by $1+p_0/19$
to cover the corresponding range, integrating the power $-20$.
Indeed even after treating the active bounds as constant at $p_0$,
at least $20$ untouched factors remain. All active bounds used for $p\ge800$ are nonincreasing in $p$.

Use degree zero in Lemma~\ref{lem:ang_tailpoly} for these evaluations.
\end{proof}

\begin{lemma}[Value of the interpolation]\label{lem:ang_interp}
Under the hypotheses of Lemma~\ref{lem:ang_block_round} the error in
$I$ of Definition~\ref{def:ang_interp} is at most
$10^{-11}R+2.1\cdot10^{-13}C+10^{-12}$ with $R,C$ below.
\end{lemma}
\begin{proof}
For each $p,l$ use $\tau=\Omega/x_l$.
For every row in each block and sign form the knot coefficients
\[
 J^{\pm}_{ibj}:=e^{(5+\mathrm i\beta)t_j}
 (e_j\tau/z_\pm+f_j\tau/z_\pm^2).
\]
Use the jumps of the indicated row. For each $n$ convolve $J^+_{ibj}$
and $J^-_{hdk}$ over $j-k=n$, then multiply by $M_{rnl}$ from
Lemma~\ref{lem:dhl33_mom} and sum over $n$.
Multiply by the block value of Lemma~\ref{lem:dhl33_rec} for $i,h$
at this node and residue, sum over the rows and blocks, and take the
real part times $\sigma_p/\Omega^2$. This gives $I$ after summation
over $800$ residues, $80$ indices and eight nodes, since the knot phases
have been included in $M_{rnl}$.

For the error calculation let $J_b^\pm$ be the sum over $i,j$ of the two
absolute terms of $J^\pm_{ibj}$. For each $p,l,r,b,d$ take
$\sigma_p J_b^+J_d^-/\Omega^2$ times the maximum over $i,h$ of the
computed block modulus or its bound $C_{bd}$ of Definition~\ref{def:dhl33_abs_rec}.
Denote the sums by $R$ and $C$ respectively.
Use the same order of evaluation as for Lemma~\ref{lem:ang_finite}.

The error is at most $10^{-11}R+2.1\cdot10^{-13}C+10^{-12}$.
Indeed the $C$ term follows from Lemma~\ref{lem:ang_block_round}
and $|M_{rnl}|<1.30$. The $R$ term includes Lemma~\ref{lem:dhl33_mom}
and the remaining conversions and products. Form the jumps from
rational endpoints and give the complex exponential and the two
rational factors to relative error below $10^{-15}$.
Within each $p,l$ there are at most $106$ additions per convolution,
$211$ per moment sum, $169$ per row sum and $2400$ additions over
residues and the three distinct blocks. Even $10000$ rounding errors
of size $2^{-52}$ per path suffice, including the final summation.
The final $10^{-12}$ covers printing. Adding gives the claimed bound.
\end{proof}

\subsection{The contrast correction}\label{sec:angular_contrast}

\begin{definition}[Cumulative projections]\label{def:ang_contrast}
Put $T_l:=l/1000$ for $0\le l\le124$.
On an individual site take the discrete measure giving mass
$1/(b_1\varphi(r))$ to $t(r)$ for each one-site root of Definition~\ref{def:ext_measure}.
Write $\Pi_l f$ for the restriction of $f$ to $[0,T_l]$ minus its mean there, extended by zero
outside that interval. Put $\Pi_0 f:=0$ and $\Delta_l:=\Pi_l-\Pi_{l-1}$.
For the limiting projections use Lebesgue measure on $[0,T_{124}]$.
\end{definition}

\begin{definition}[Contrast rows]\label{def:ang_contrast_row}
Set $\xi:=2\pi/0.8$. Use the $500$ pairs $(m_j,r_j)$ in Definition~\ref{def:rep_contrast_types}.
For now let $c'_j$ be arbitrary complex numbers. Put $\phi_j(t):=P^o_{1+r_j}(t)e^{(9+\mathrm i\xi m_j)t}$,
numbering the factors from one. Define the discrete product
\[
 F_j^\circ(\mathbf r):=\sum_{l_1+\cdots+l_{33}\le499}
 \prod_{i=1}^{33}(\Delta_{l_i}\phi_j)(t(r_i)),\qquad 1\le l_i\le124 .
\]
\end{definition}

\begin{definition}[Correction sum]\label{def:ang_correction_sum}
In $D(F)$ of Definition~\ref{def:ang_roots} let $D^\circ(F)$ allow
the $33$ one-site roots independently, including common prime factors.
Put $T_x:=2\Re\sum_j c_j'D^\circ(F_j^\circ)$ and $\tau_*:=0.89818$.
For each list $I$ put
$d_I^\circ:=(33)_{|I|}2^{-e_I}/g_{|I|}$.
\end{definition}

\begin{definition}[Corrected weight]\label{def:ang_corrected_weight}
Take any fixed nonzero rational vector for the first ten entries of $b$
and choose its final two entries
so the last two entries of $u^\circ:=M^+b$ vanish.
Put $\zeta:=b^\top M^+b$, $Y_x^\circ:=(u^\circ)^\top z$ and
$w_x^\circ:=(z-\tau_*bT_x)^\top M^+(z-\tau_*bT_x)$.
Use superscript $\circ$ for the means, score, budget and loss of
Definitions~\ref{def:ang_means} and~\ref{def:ang_quot} for this weight.
\end{definition}

\begin{lemma}[Preservation of prime and erased means]\label{lem:ang_preserve}
The corrected weight exists and is nonnegative.
We have $A^\circ=A$, $N^\circ=N$ and
\[
 D_x^\circ=D_x-2\tau_*\langle T_xY_x^\circ\rangle_x+\tau_*^2\zeta\langle T_x^2\rangle_x.
\]
For both new products the sampling identity of Lemma~\ref{lem:ang_sample} holds.
\end{lemma}
\begin{proof}
The final principal block of $M^+$ is invertible by Lemma~\ref{lem:ang_matrix},
which also proves nonnegativity. Expanding the quadratic form gives the identity.
On erasure of site $i$, every factor $\lambda_{p,i}$ equals $1/(p-1)$.
The sum on that site of each product in Definition~\ref{def:ang_contrast_row}
is therefore the discrete integral of $\Delta_{l_i}\phi_j$, which is zero.
The independence of the root choices in Definition~\ref{def:ang_correction_sum}
is essential here. The same argument applies when $m_i$ is prime, since
$m_i>x^a$ on the support of the average for all sufficiently large $x$.
This proves the two assertions about the means already before passage to the limit.

The new product lengths in the proof of Lemma~\ref{lem:ang_sample} are at most
$x^{2(0.499)}$ and $x^{0.499+Y+0.213}$, respectively, since the last two
entries of $u^\circ$ vanish. Both exponents are below one.
The mean subtractions have uniformly bounded coefficients.
Even at a repeated prime, expansion of the indicators and their complements
has bounded coefficients and only boundedly many choices per prime.
Thus the same divisor bound and progression count apply.
\end{proof}

\begin{lemma}[Product limits]\label{lem:ang_contrast_limit}
For the two new products of Lemma~\ref{lem:ang_preserve},
take limits using the projections of Definition~\ref{def:ang_contrast}.
Pair sites by Definitions~\ref{def:ext_site} and~\ref{def:dhl33_hit_measure}.
For $T_x^2$ these are the ordinary bilinear integrals on $[0,T_{124}]$.
\end{lemma}
\begin{proof}
The one-site measures in Definition~\ref{def:ang_contrast}
converge on this interval to Lebesgue measure by Lemma~\ref{lem:ext_mask_coordinate},
since $T_{124}<a$. Each fixed discrete mean thus converges.
For the product of two correction sums, expand as in Lemma~\ref{lem:dhl33_bare}.
A prime present at two different sites costs $O(p^{-2})$, including
when it occurs on both sides at either site. Indeed a hit at one site has
probability $1/p$ and leaves a factor $1/(p-1)$ at every other occupied
site. Without a hit there are at least two such factors.
Consequently the local absolute sum is $1+33/(p-1)+O(p^{-2})$.
After normalization the terms with a repeated prime across sites cost
$O(\sum_{p>w}p^{-2})=o(1)$. Only the diagonal remains.
This argument also gives $o(1)$ for the normalized squared norm
of the part of $T_x$ with a repeated prime.

Discard it in the mixed term by Cauchy--Schwarz, since
$(Y_x^\circ)^2\le\zeta w_x$ by Lemma~\ref{lem:ang_matrix}.
One may replace each remaining test factor by a smooth function of
compact support with arbitrarily small limiting square error. Indeed
the factors have only finitely many discontinuities, and the diagonal
calculation just given bounds the cost after expanding the difference
one site at a time. For smooth factors use the proof of
Lemma~\ref{lem:ang_product} with a smooth radial cutoff equal to one
on the test support. The test coordinate transforms decay rapidly
and at least $27$ sites have no probe. Thus the same majorant applies.
Pass to the original factors by Cauchy--Schwarz and
Lemmas~\ref{lem:ext_variation} and~\ref{lem:dhl33_hit_norm} on bounded supports. All sums over test rows
and length indices are finite.
\end{proof}

\begin{definition}[Single-site integration]\label{def:ang_marginal}
For a continuous $f$ on $[0,T_{124}+0.148]$ set
$F(v):=\int_0^v f(|t|)\d t$, using oriented integration.
On $[0,T_{124}]$ put
\[
 g_0(f)(v):=f(v),\qquad
 g_u(f)(v):=\frac{F(u+v)+F(u-v)}{0.8u}
\]
for each positive probe length $u$.
\end{definition}

\begin{lemma}[Marginal at a contrast site]\label{lem:ang_marginal}
Against $f$ on the ordinary side, the marginal on the test side
through $T_{124}$ has density $g_0(f)$ without a probe and $g_u(f)$
for one uncentered normalized probe of length $u$.
\end{lemma}
\begin{proof}
First take $f(t)=e^{-st}$ with $s>0$ and use the formula on the entire
half-line. For $t>0$, $t\ne s$, integration gives
\[
 0.4u\int_0^\infty e^{-tv}g_u(f)(v)\d v
 =\frac1{st}+\frac{t e^{-su}}{s(s+t)(s-t)}
 +\frac{s e^{-tu}}{t(s+t)(t-s)}.
\]
Indeed split at $u$, using $F(v)=(1-e^{-sv})/s$ for $v\ge0$
and oddness for negative arguments. Without a probe the transform
is $1/(s+t)$. These are the transforms of Lemma~\ref{lem:ang_sites}
before multiplication by $W(s+t)$ and normalization. The identities
for a single pair of exponentials hold at all positive rates by
the same integration in Definition~\ref{def:ext_site}.

The inverse Laplace transform of $W(s+t)$ acts by convolution in both variables by a
common translation $v$ with measure
\[
 \sum_{j\ge0}\frac{(-1)^j}{j!}\eta^{*j},
 \qquad \eta(\d v):=\ind_{v\ge a}\d v/v ,
\]
where the zeroth power is unit mass at zero. This follows by expansion
of Definition~\ref{def:ext_fourier_sites}, absolutely after positive exponential
damping. By uniqueness of the Laplace transform only the zeroth term
acts on the region with test coordinate below $a$.
The unshifted measures there are supported on $|x-v|\le u$ for
ordinary coordinate $x$, as is also immediate from the two oriented integrals.
The measure identity therefore applies to every stated $f$.
\end{proof}

\begin{definition}[Marginal for a selected prime]\label{def:dhl33_marginal_h}
In Definition~\ref{def:ang_marginal}, put $F_+(v):=F(\max(v,0))$.
For $l:=l_r$ and $u:=u_r$ define
\[
\begin{aligned}
 u g^H_r(f)(v)&:=(\delta_r+\min(\delta_r,(v-l)_+))f(v)\\
 &\quad -F(v+u)+F(v+l)-F_+(v-l)+F_+(v-u).
\end{aligned}
\]
\end{definition}

\begin{lemma}[Integration against a selected prime]\label{lem:ang_marginal_h}
For a site carrying $H(r)$ on the ordinary side the test density on
$[0,T_{124}]$ is $g^H_r(f)$ of Definition~\ref{def:dhl33_marginal_h}.
\end{lemma}
\begin{proof}
In Definition~\ref{def:dhl33_hit_measure} the initial diagonal point
is at most the test coordinate $v$ and hence below $a$. Its density
is one by the convolution in Lemma~\ref{lem:ang_marginal}.
For a shift $z$ the four terms of $\mathcal D_z$ give
\[
 f(v)-f(v+z)-\ind_{v\ge z}f(v-z)+\ind_{v\ge z}f(v).
\]
Integration over $(l_r,u_r]$ and division by $u_r$ give the formula.
In particular the ordinary coordinate differs from $v$ by at most $u_r$.
\end{proof}

\begin{definition}[Shell polynomial]\label{def:dhl33_shell_poly}
Use bilinear integration without conjugation. For $f,g$ on $[0,T_{124}]$ put
\[
 H(f,g;z):=\sum_{l=1}^{124}z^{l-1}
 \int_0^{T_{124}}(\Delta_l f)(v)g(v)\d v,
 \qquad [Q]_*:=\sum_{s=0}^{466}[z^s]Q(z).
\]
Here $\Delta_l$ uses Lebesgue measure.
\end{definition}

\begin{definition}[Row transforms for the correction]\label{def:dhl33_contrast_rows}
Write $R_{i0}:=A_i^V$, $R_{i1}:=A_i^V-A_i^U$.
Set $s_k:=5+\mathrm i\xi k$, $f_{ik}(t):=e^{-s_kt}P_i(t)$ and
$R_{idk}:=\widehat R_{id}(s_k)$ with Definition~\ref{def:ang_fourier}.
With $\phi_j$ of Definition~\ref{def:ang_contrast_row} and $H$ of
Definition~\ref{def:dhl33_shell_poly}, put $h_0:=H(\phi_j,f_{ik};z)$.
Take $h[r-1],h[r+6]$ with second arguments $g_{u_r}(f_{ik}),g^H_r(f_{ik})$
in place of $f_{ik}$, respectively.
\end{definition}

\begin{definition}[List polynomial]\label{def:ang_contrast_poly}
Let $u^\circ_{dI}$ be the entry in block $d$ and position $I$ of
$(I_2\otimes E)(u^\circ_1,\ldots,u^\circ_{10})^\top$.
For a variable $h_0$ and fourteen variables $h[v]$ put
\[
 \mathcal P_d(h):=\sum_I u^\circ_{dI} d_I^\circ h_0^{33-|I|}
 \prod_{v\in I}(h[v]-\chi_v h_0).
\]
Collect equal monomials before evaluation.
\end{definition}

\begin{lemma}[Two correction sums]\label{lem:ang_contrast_formula}
Use the transforms of Definition~\ref{def:dhl33_contrast_rows}.
Write $G_T:=\lim_x\zeta\langle T_x^2\rangle_x$ and $C:=\lim_x\langle T_xY_x^\circ\rangle_x$.
Then
\[
\begin{aligned}
 G_T&=2\zeta\Re\sum_{j,l} c_j'
 [c_l'H(\phi_j,\phi_l;z)^{33}+\overline{c_l'}H(\phi_j,\overline{\phi_l};z)^{33}]_*,\\
 C&=2.5\Re\sum_{j,k,i,d} c_j' R_{idk}[\mathcal P_d(h)]_*,
 \qquad k\in\mathbb Z.
\end{aligned}
\]
\end{lemma}
\begin{proof}
The ranges of $\Pi_l$ are nested and each $\Pi_l$ is an orthogonal
projection. Thus two different increments pair to zero and the same
increment can be removed from one factor. The length condition is
$\sum(l_i-1)\le499-33=466$. Expand the two real parts in the
square, pairing conjugates, and apply Lemma~\ref{lem:ang_contrast_limit}.
This gives the formula for $G_T$.

On the ordinary side expand $e^{5s}R_{id}(s)$ periodically with period
$0.8$. The ordinary total in the pairing is nonnegative and at most
$0.499+0.213=0.712$ by Lemmas~\ref{lem:ang_marginal}
and~\ref{lem:ang_marginal_h}.
Thus only the original row contributes. Use the Fej\'er means,
which are uniformly bounded and converge off the finitely many jumps.
Each jump has zero measure by any untouched site. Apply dominated
convergence, using the finite variation on compact sets in
Lemmas~\ref{lem:ext_variation} and~\ref{lem:dhl33_hit_norm}.
On a fixed Fourier mode the $33$ ordinary
factors are $f_{ik}$. At each selected site centering subtracts
$\chi_v h_0$ and each list has $(33)_{|I|}$ ordered placements.
This gives the stated polynomial and the factor $2/0.8$.
Absolute convergence follows by homogeneity from the tail estimate
of Lemma~\ref{lem:ang_contrast_tail} below, applied after scaling
the sum of the coefficient moduli to at most $1/2$.
\end{proof}

\begin{definition}[Real coordinates for the correction]\label{def:choice_data}
For $v\in\mathbb R^{1000}$ put $a_j(v):=v_j-\mathrm i v_{500+j}$ for $1\le j\le500$.
In Lemma~\ref{lem:ang_contrast_formula} with $c'_j:=a_j(v)$ write $v^\top Qv$
for the square and $d^\top v$ for the mixed sum restricted to $|k|\le6000$.
Take $Q$ symmetric.
\end{definition}

\begin{definition}[Choice of multipliers]\label{def:choice_multiplier}
Put $\eta:=10^{-9}$ and $u(t):=(Q+(\eta+t)I)^{-1}d$.
Take $t=0$ when $\|u(0)\|_2\le1/50$. Otherwise take $t>0$ with
$\|u(t)\|_2=1/50$. Set $u_*:=u(t)$ and $c'_j:=a_j(u_*)/\tau_*$
in Definition~\ref{def:ang_correction_sum}.
\end{definition}

\begin{lemma}[Choice of the correction]\label{lem:k_choice}
For $Q\succeq0$, Definition~\ref{def:choice_multiplier} gives a unique $u_*$.
If $\|v\|_2\le1/50$, then
$2d^\top u_*-u_*^\top Qu_*\ge 2d^\top v-v^\top Qv-4\cdot10^{-13}$.
\end{lemma}
\begin{proof}
Diagonalizing $Q$ shows that $\|u(t)\|_2$ decreases strictly to zero
when $d\ne0$. The case $d=0$ gives $u_*=0$.
Write $w:=u_*-v$. Using $d=(Q+(\eta+t)I)u_*$ gives
\[
 (2d^\top u_*-u_*^\top Qu_*)-(2d^\top v-v^\top Qv)
 =w^\top(Q+(\eta+t)I)w+(\eta+t)(\|u_*\|_2^2-\|v\|_2^2).
\]
The first term on the right is nonnegative. The second is at least $-\eta/2500$,
since $t>0$ implies $\|u_*\|_2=1/50$.
\end{proof}

\begin{definition}[Cell integrals]\label{def:dhl33_contrast_cell}
Write $I_l:=(T_{l-1},T_l]$, $\Phi_j(t):=\int_0^t\phi_j(v)\d v$,
$\mu_l:=\Phi_j(T_l)/T_l$ for $l>0$, and $\mu_0:=0$.
For $H(\phi_j,g;z)$ put $(p,q):=(\phi_j,1)$, $b':=g$
except for an active $g=g_u(f_{ik})$, when we put
\[
 (p(t),q(t)):=(\Phi_j(t),t),\qquad b'(t):=(f_{ik}(|u-t|)-f_{ik}(u+t))/(0.8u).
\]
\end{definition}

\begin{definition}[Cell integrals for $H(r)$]\label{def:dhl33_contrast_h_cell}
Put $u:=u_r$, $l:=l_r$ and $f:=f_{ik}$. Use the sum of two
instances of Definition~\ref{def:dhl33_contrast_cell} divided by $u$.
For $(p,q):=(\phi_j,1)$ use $b'(t):=(\delta_r+\min(\delta_r,(t-l)_+))f(t)$.
For $(p,q):=(\Phi_j,t)$ use
\[
 b'(t):=f(t+u)-f(t+l)+\ind_{t>l} f(t-l)-\ind_{t>u}f(t-u).
\]
\end{definition}

\begin{lemma}[Calculation of one coefficient]\label{lem:dhl33_contrast_cell}
For Definitions~\ref{def:dhl33_contrast_cell} and~\ref{def:dhl33_contrast_h_cell}
the contribution of each instance to the coefficient
of $z^{l-1}$ in $H(\phi_j,g;z)$ is
\[
 \int_{I_l}pb'-\mu_l\int_{I_l}qb'
 +(\mu_{l-1}-\mu_l)\int_0^{T_{l-1}}qb'.
\]
\end{lemma}
\begin{proof}
With $\Pi_l$ in place of $\Delta_l$ the integral is
$\int_0^{T_l}(p-\mu_lq)b'$. For a primitive term this follows
by integration by parts, since $b'$ is the negative derivative of
the corresponding term of the marginal and
$\Phi_j(t)-\mu_l t$ vanishes at both endpoints. Subtract at
consecutive indices. For the square one may equivalently use
$\int_{I_l}\phi_jg$ minus the consecutive difference of
$T_l\mu_l\mu_l(g)$, where $\mu_l(g)$ denotes the mean of $g$.
\end{proof}

\begin{definition}[Integration rule]\label{def:dhl33_contrast_quad}
Use the $96$-point Gauss--Legendre rule on intervals of length
$1/1000$. For $\Phi_j$ inside a cell add the preceding full integrals
to the integral of the degree $95$ interpolant there.
For the site calculations use $|k|\le6000$. In phases reduce
integer multiples of $2\pi/800$ modulo $2\pi$.
\end{definition}

\begin{lemma}[Cell accuracy]\label{lem:ang_contrast_quad}
In exact arithmetic the rule of Definition~\ref{def:dhl33_contrast_quad}
costs less than $10^{-25}$ in the sum of absolute errors of the
coefficients of any one shell polynomial.
\end{lemma}
\begin{proof}
On the disk of radius $0.0015$ about a cell midpoint the corresponding
analytic branches of $P_i$ and $P^o_{1+r_j}$ have modulus below $2000$
by Lemma~\ref{lem:ang_coord} and Definition~\ref{def:ext_coordinate},
respectively. This holds also at the shifted
arguments since $u$ is a grid point and the real parts are at least
$-0.001$. Thus $|\phi_j|<10^{12}$ there, as $22\le m_j\le1479$.
The primitive continued from the midpoint has modulus below $10^{10}$.
For the exact integrands, including the normalizers, the modulus is
below $10^{50}$ by $|k|\le6000$ and $|\Im t|\le0.0015$.
The quadrature error per cell is at most
$0.002\cdot10^{50}3^{-192}/(1-1/3)<10^{-43}$ by Taylor expansion
through degree $191$ and positivity of the rule.

For the partial integral the interpolant of data of modulus at most
one has squared norm at most $0.001$ by exactness on the squared
modulus. Thus each partial integral has modulus at most $0.001$
by Cauchy--Schwarz. Subtract the Taylor polynomial through degree $95$
to bound the additional error by $0.002\cdot10^{12}3^{-96}/(1-1/3)<10^{-36}$.
Every added shift and every change of linear multiplier lies on the same
grid. The bounds on the analytic branches also cover these integrands.
On real cells $|P_i|,|P^o_{1+r_j}|\le27$ by Lemma~\ref{lem:ang_coord}
and monotonicity below. The sum of normalized $|b'|$ is below $7300$ for each entry.
Even adding the errors on all cells, dividing by $T_l\ge0.001$
in the means and differencing the primitives gives the assertion.
\end{proof}

\begin{lemma}[One-site bounds]\label{lem:ang_contrast_size}
We have $\|\phi_j\|_2<1.12$ on $[0,T_{124}]$ and $\|f_{ik}\|_2<1$
on $[0,0.272]$. The sums of coefficient moduli of $h_0,h[v]$ for
a $K$ index are bounded by $1.12,3$, respectively, and the latter is
at most $700/|k|$ for $k\ne0$. For an $H$ index the sum is below $3.3$.
\end{lemma}
\begin{proof}
Write $P^o_i=e^{-6.475483360315560t}U_i/V$ with
$V:=(t+0.01)^3(1+164t/Y)(1+t/2.866)$.
For all thirteen rows the coefficients of $U_i$ and
$U_iV'-U_i'V$ are nonnegative, by multiplying the four Legendre terms
by the common denominator. Thus $e^{4t}P_i^o$ decreases from a value
below $26.8$. With Definition~\ref{def:dhl33_contrast_quad} the two
squared test norms are below $1.1623,1.2374$ by summing $e^{18t}(P_i^o)^2$
on the test interval at the nodes with $160$-bit outward arithmetic.
The squared ordinary norms are below $0.987$ by Lemma~\ref{lem:ang_coord}.
The same disk estimate as in Lemma~\ref{lem:ang_contrast_quad}
bounds the total quadrature error by $10^{-37}$.

The sum of coefficient moduli of $H(f,g;z)$ is at most
$\|f\|_2\|g\|_2$ by orthogonality of the increments and
Cauchy--Schwarz. For $g_u$ extend $f_{ik}$ evenly by reflection
and by zero beyond $0.272$. Then $g_u$ is convolution with
$\ind_{[-u,u]}/(0.8u)$ on the positive test interval. Its norm
there is at most $2.5$ by the integral triangle inequality and evenness.
For $k\ne0$ the primitive of $f_{ik}$ is bounded by
$2P_i(0)/(\xi|k|)$ by integration by parts against the decreasing
amplitude. Thus the coefficient sum is also bounded by
$1.12\sqrt{0.124}\,4(26.8)/(0.8u\xi|k|)<700/|k|$.
Each of the four terms at fixed $z$ in Lemma~\ref{lem:ang_marginal_h}
has norm at most one by translation and restriction. Thus the corresponding
coefficient sum is at most $4(1.12)\delta_r/u_r\le4(1.12)(11/15)<3.3$.
\end{proof}

\begin{definition}[Polynomial majorant]\label{def:ang_contrast_major}
Let $c_j$ bound the sum of absolute coefficients of active degree $j$
in the collected polynomials of Definition~\ref{def:ang_contrast_poly}.
For bounds $s,t$ on the untouched and active moduli put
$M(s,t):=\sum_{j=0}^6 c_j s^{33-j}t^j$.
\end{definition}

\begin{lemma}[Absolute coefficients]\label{lem:ang_contrast_major}
The sum of the monomial moduli in both blocks is at most $M(s,t)$.
In Definition~\ref{def:choice_multiplier} we have $\zeta>0$, $Q\succeq0$ and $\sum_j |c'_j|<1/2$.
\end{lemma}
\begin{proof}
Since $M^+$ is positive definite by Lemma~\ref{lem:ang_matrix} and $b\ne0$, we have $\zeta>0$.
For each list $I$ enumerate the $2^{|I|}$ masks. Multiply
$u^\circ_{dI}d_I^\circ$ by the product of $-\chi_v$ over omitted positions.
Add by sorted retained sublist, keeping the empty list and also
zero coefficients for use in multiplication. The triangle inequality
by active degree gives the assertion.
The square identity of Lemma~\ref{lem:ang_contrast_formula} expresses
$v^\top Qv$ as a limit of nonnegative means since $\zeta>0$.
It uses only orthogonality and Lemma~\ref{lem:ang_contrast_limit}. Lemma~\ref{lem:k_choice} and
Cauchy--Schwarz give $\sum_j |c'_j|\le\sqrt{500}/(50\tau_*)<1/2$.
\end{proof}

\begin{lemma}[Tail for the mixed sum]\label{lem:ang_contrast_tail}
For $\sum_j |c'_j|\le1/2$ in Lemma~\ref{lem:ang_contrast_formula},
the contribution of $|k|>6000$ to $C$ has modulus at most
$2.5(0.5)13(30)(12000/26)M(1/6,3.3)$.
\end{lemma}
\begin{proof}
Put $A_i(t):=e^{-5t}P_i(t)$ and $B_{ij}(t):=e^{4t}P_i(t)P^o_{1+r_j}(t)$.
Both decrease by Lemmas~\ref{lem:ang_coord} and~\ref{lem:ang_contrast_size}.
Write $\mu_l$ for the means of $\phi_j$.
The coefficient sum for $h_0$ is bounded by
\[
 \frac2{\xi}\sum_{l=1}^{124}
 (\frac{B_{ij}(T_{l-1})}{|k-m_j|}
 +\frac{|\mu_l|A_i(T_{l-1})+\ind_{l>1}|\mu_{l-1}-\mu_l| A_i(0)}{|k|})
 <\frac{358}{|k-m_j|}+\frac{517}{|k|},
\]
where the first bound follows by integrating each term of
Lemma~\ref{lem:dhl33_contrast_cell} by parts, and the second follows
by summing the two numerators with $2/\xi$ over the cells.
For reproduction take both test rows for the first sum and
all $500$ frequencies with their assigned rows for the second, for each
of the thirteen ordinary rows. Using the rule for the means with
$160$-bit outward arithmetic gives maxima below $357.17,516.89$.
Lemma~\ref{lem:ang_contrast_quad} permits an error below $10^{-20}$
in these bounds.

Thus the untouched coefficient sum is below $1000/|k|$ for $|k|>6000$
since $m_j\le1479$. Each $|R_{idk}|<30$ by integration of $22e^{5s}$
through $Y$. The tail is bounded by
\[
 2.5(0.5)13(30)\frac{12000}{26} M(1/6,3.3),
\]
where the bound uses Lemmas~\ref{lem:ang_contrast_size}
and~\ref{lem:ang_contrast_major}, submultiplicativity of the
coefficient sum and integration of $(6000/x)^{27}$.
\end{proof}

\begin{definition}[Extraction on the unit circle]\label{def:ang_contrast_fft}
Let $\omega:=e^{-2\pi\mathrm i/4096}$ and
$\mathcal W_s:=4096^{-1}\sum_{v=0}^{466}\omega^{-vs}$ for $0\le s<4096$.
Evaluate each shell polynomial at $\omega^s$ by twelve radix-two stages
with zero padding. Use $\sum_s \mathcal W_s Q(\omega^s)$ for $[Q]_*$.
\end{definition}

\begin{lemma}[Extraction and error of a shell]\label{lem:ang_contrast_fft}
The extraction is exact before rounding, and $\sum_s|\mathcal W_s|<3.5$.
In binary64 the error in each transformed value can be bounded by
$10^{-12}$ for the untouched and square entries, and by $12\cdot10^{-12}$
for any active entry.
\end{lemma}
\begin{proof}
Each degree is at most $33(123)=4059<4096$, so orthogonality proves
the identity. Use $\mathcal W_0=467/4096$ and
$\mathcal W_s=(1-\omega^{-467s})/(4096(1-\omega^{-s}))$ otherwise.
Summing moduli with $160$-bit intervals gives less than $3.482$.

Set $u_0:=2^{-53}$. Use nearest rounding. Precompute the node
amplitudes including quadrature weights, phases, roots, means, differences
of means and primitive values to absolute error $10^{-27}$ before
conversion. For example use $340$-bit intervals for the Legendre
roots and the integrated interpolation matrix. Its entry at upper
node $x$ and sample node $y$ in $[-1,1]$ with weight $w_y$ is
\[
 \frac{w_y}{4000}
 (1+x+\sum_{a=1}^{95}(L_{a+1}(x)-L_{a-1}(x))L_a(y)),
\]
where $L_a$ is the Legendre polynomial normalized at one.
This follows by discrete orthogonality and integration of $L_a$.
For the remaining precomputations use outward intervals with at
least $200$ bits, increasing precision to meet the stated error.

At a cell first form the phase at its left endpoint and the phases
at the offsets. At a reflected argument reverse the node order.
For $\phi_j f_{ik}$ one can use the single frequency $m_j-k$.
On $l<t<u$ integrate $tf_{ik}$ and $lf_{ik}$ separately in the term
with $t-l$ of Definition~\ref{def:dhl33_contrast_h_cell}.
Add the $96$ products in pairs, and the full cell integrals for
a prefix in increasing order. In Lemma~\ref{lem:dhl33_contrast_cell}
each expanded path uses at most sixteen complex products, seven
additions for the rule, $124$ additions for the prefix and sixteen other
additions. The error is at most $320u_0$ times the sum of absolute
terms. Indeed each complex product costs at most $4u_0$ times the
product of moduli and each addition at most $u_0$ times their sum,
leaving room for twenty input conversions and higher orders.
The absolute input errors cost less than $10^{-15}$ in total per
polynomial, since the means and tests have modulus below $40$,
the normalizer is below $84$ and the weighted amplitudes are below one.

Write $H:=\sum_{l=1}^{124}1/l<6$. Use the discrete square norms
at the quadrature nodes, which satisfy the same bounds as in
Lemma~\ref{lem:ang_contrast_size}. For $h_0$ the absolute sums
of the three terms in Lemma~\ref{lem:dhl33_contrast_cell} together
are at most
\[
 1.12(1+2\sqrt H+H)<14.
\]
Indeed the first term costs $1.12$ by Cauchy--Schwarz.
For the second use $|\mu_l|\le1.12/\sqrt{T_l}$.
For the third use
$T_l|\mu_{l-1}-\mu_l|\le0.001|\mu_{l-1}|+\int_{I_l}|\phi_j|$
and $\int_0^{T_{l-1}}|f_{ik}|\le\sqrt{T_{l-1}}$.
The two contributions cost $1.12H$ and $1.12\sqrt H$ by summation
and Cauchy--Schwarz, respectively.

For a $K$ entry the sum of the absolute shifted amplitudes divided
by $0.8u$ has square norm below $(1+\sqrt2)/0.012<202$,
since a reflected cell is used at most twice. The corresponding
absolute sum is at most
$202(0.124)1.12(3+\sqrt H)<160$.
For the first two terms use $|\Phi_j(v)|,v|\mu_l|\le1.12\sqrt{T_l}$
on $I_l$. For the third use
$\sum_l T_l|\mu_{l-1}-\mu_l|\le1.12\sqrt{0.124}(1+\sqrt H)$
and bound the prefix integral of $|b'|$ by $202\sqrt{0.124}$.
The same inequalities for the quadrature sums hold with an
additional $10^{-20}$ by the preceding integration bounds,
using the quadrature sums of $\phi_j$ in the means.

For an $H$ entry the four translations each have square norm at most
one by restriction to whole grid cells. Use $4/0.015<267$
in place of $202$ above. For the unshifted contribution the sum of
absolute linear multipliers after division by $u$ is at most three,
also when computing $t-l$ by separate integrations.
The total is therefore at most
$267(0.124)1.12(3+\sqrt H)+3(14)<246$.

For the square use the consecutive difference formula of
Lemma~\ref{lem:dhl33_contrast_cell}. Each mean product multiplied
by $T_l$ is bounded by $1.25$, so their errors cost at most
$248(1.25)12u_0$ and the integrals cost at most $1.25(40u_0)$.
Finally the twelve stages cost at most $100u_0$ times the sum of
coefficient moduli, below $3.31$ after rounding. Adding proves
the stated errors, including Lemma~\ref{lem:ang_contrast_quad}.
\end{proof}

\begin{definition}[Omissions in the mixed sum]\label{def:dhl33_contrast_omit}
At each $(j,k,i)$ use $s,t$ as in Definition~\ref{def:ang_contrast_major}.
Start with the untouched coefficient sum for $s$ and $3.3$ for $t$. Allow replacement by the maximum over the transform,
the active coefficient sums or the node moduli as applicable.
Add $10^{-6}$ to each computed modulus bound.
Omit a node or a group only when $M(s,t)<5\cdot10^{-12}$.
\end{definition}

\begin{definition}[Positive sum for the mixed calculation]\label{def:ang_contrast_abs}
At each retained $(j,k,i,s)$ put $V_{jki,s}$ equal to the sum of the
monomial moduli of the two collected polynomials $\mathcal P_d(h)$
after flooring every shell modulus at $0.05$ at $\omega^s$.
Denote by $C_+$ the sum of
\[
 2.5|c'_j|\,|\mathcal W_s|\max(10^{-6},|R_{i0k}|,|R_{i1k}|) V_{jki,s}.
\]
\end{definition}

\begin{definition}[Matrix of the square]\label{def:trial_assembly}
Write $A_{jl},B_{jl}$ for the extracted coefficients of the two powers
of $H$ in Lemma~\ref{lem:ang_contrast_formula}, in order. To form
$Q,d$ of Definition~\ref{def:choice_data} use
\[
 Q=2\zeta\begin{pmatrix}
 \Re(A+B)&\Im(A-B)\\ \Im(A+B)&\Re(B-A)
 \end{pmatrix}.
\]
For $d_j,d_{500+j}$ take the real and imaginary parts of the mixed
coefficient of $c'_j$, including $2.5$.
\end{definition}

\begin{definition}[Numerical trial]\label{def:trial_real}
Use the finite sums of Lemma~\ref{lem:ang_contrast_numbers} below.
In Definition~\ref{def:trial_assembly} round the computed symmetric matrix
and column to the nearest $10^{-10}$ and $10^{-12}$ respectively,
obtaining $\bar Q,\bar d$. For $\gamma>0$ solve
$(\bar Q+\gamma I)v=\bar d$ and round each answer to the nearest $10^{-12}$.
Use even last digits at ties.
\end{definition}

\begin{definition}[Test of a trial vector]\label{def:trial_bounds}
For a trial $v$, use $c'_j=a_j(v)$ in both finite sums before the
rounding of Definition~\ref{def:trial_real}. Write $X_v$ for the computed mixed sum,
$Y_v$ for the computed square, $F_v:=2X_v-Y_v$ and $L_v:=\sum_j|a_j(v)|$.
Use these moduli in $C_+$ of Definition~\ref{def:ang_contrast_abs}.
\end{definition}

\begin{lemma}[Finite contrast calculation]\label{lem:ang_contrast_numbers}
For $\zeta<1.000001$ the error in $Y_v$ of Definition~\ref{def:trial_bounds}
is at most $14.000014L_v^2(33(1.24)^{32}10^{-12}+(1.24)^{33}10^{-11})$.
\end{lemma}
\begin{proof}
For $G_T$ take $j\le l$ in the given order, using multiplicity
two off the diagonal after taking the real part. For both signs
in the second frequency evaluate the square coefficients of
Lemma~\ref{lem:dhl33_contrast_cell}. Raise each transformed value
to power $33$ by five squarings and a multiplication and sum
with $\mathcal W_s$. Multiply by the two row coefficients with the same
conjugation as on the factors, take the real part and multiply
by $2\zeta$. The error is below
\[
 4(1.000001)L_v^2(3.5)
 (33(1.24)^{32}10^{-12}+(1.24)^{33}10^{-11}).
\]
Indeed the shell moduli are below $1.24$ by orthogonality and the
squared norms in Lemma~\ref{lem:ang_contrast_size}. The first
term uses Lemma~\ref{lem:ang_contrast_fft} and the second allows
the powering and remaining products and additions in pairs.
There are fewer than $1000$ real rounding errors on each product path.

For $C$ loop over $-6000\le k\le6000$, the thirteen rows and the
$500$ tests. Use Lemma~\ref{lem:ang_finite_transform} with index $2k$.
The sum over $i,k$ of the two transform moduli with floors $10^{-6}$
is below $711$ by direct addition. To reproduce the omissions first
use the untouched coefficient sum and then the largest transformed
untouched modulus, each with the analytic active bound of
Definition~\ref{def:dhl33_contrast_omit}. Next use that largest
modulus with the largest active coefficient sum, then the untouched
node modulus with that sum, and finally both node bounds.
For each retained node form the monomials in order of
increasing active degree, removing the last active index of each
sorted sublist to get its predecessor. Multiply by the corresponding
power of $h_0$ and contract with the two collected coefficient lists
of Lemma~\ref{lem:ang_contrast_major}. Multiply by $R_{idk}$ in
each block, add the blocks, and sum with $\mathcal W_s$.
Multiply by $2.5c'_j$ and add the real parts.

For $\gamma:=0.0001$ in Definition~\ref{def:trial_real}, put
$H:=\bar Q+(\gamma-0.001)I$. Round its lower Cholesky factor,
when it exists, to the nearest $10^{-10}$ to give $R$. If the maximum absolute
row sum of $H-RR^\top$ is below $10^{-6}$, the trial matrix has
least eigenvalue above $0.000999$.

Evaluate the positive polynomial to relative error below $0.01$ by
outward arithmetic, treating zeros exactly. Then
the omission error in $d^\top v$ is at most
$2.5L_v\,711(3.5)(5.1)10^{-12}$
by Lemmas~\ref{lem:ang_contrast_major} and~\ref{lem:ang_contrast_fft}.
Here $10^{-6}$ dominates all shell and modulus summation errors,
and $5.1$ allows rounding the positive polynomial.
\end{proof}

\subsection{Prime estimates for the angular weight}\label{sec:ang_prime_prices}

\begin{definition}[Additional angular tests]\label{def:ang_extend_rows}
In Definition~\ref{def:ang_prime_second} take the minimum of
Definition~\ref{def:pr_inside_choice} in place of Definition~\ref{def:pr_ang_inside_choice}.
Use the allocation of Definition~\ref{def:ang_prime_alloc} throughout.
Write $C_U^*$ for the resulting inner price of Definition~\ref{def:ang_cost}
and $Q_c^*$ for the form of Definition~\ref{def:ang_prime_charged} with
prices $C_U^*,C_V$.
\end{definition}

\begin{lemma}[Angular comparison on the finer pieces]\label{lem:ang_extend_rows}
We have $0\le C_U^*\le C_U$ and
$Q_\pi(U,V)\ge Q_c^*(U,V)-0.00000202399+o(1)$.
\end{lemma}
\begin{proof}
The prices previously available remain among the candidates.
At $s=6466$ the four tests with changed cutoff keep the same price
$D_{6465,j}^+$. All changes have $l\le3179$ and $k+l\ge6466$.
Neither overlap in Definitions~\ref{def:pr_sharing} and~\ref{def:pr_overlap}
meets this range since $6379+I_k\le6463$. Both roundings in the
inner price preserve order.

Use the substitutions of Lemma~\ref{lem:ang_cross_rectangle}.
Every inner by exterior pair then satisfies the restriction of
Definition~\ref{def:extra_balance}. The angular support only removes
pairs and the assigned exterior index $k$ still bounds the length by
$kd$, as in Lemmas~\ref{lem:angular_tests} and~\ref{lem:ang_cross_rectangle}.
On a piece with right endpoint $u$ the sum of the lengths is at most
$kd+u$. For an interior choice this is at most $t_{sh}$.
Thus Lemmas~\ref{lem:pr_inside_bound} and~\ref{lem:pr_later_bound} give both the
prime replacement and the diagonal bound with the chosen price.
The cut at $6466$ retains only lists with minimum length at least
that of the original row. For the later choices the source index
is at most $s$ and the additional restrictions only remove lists.
In particular the minimum length and forbidden subset interval of
the original row are preserved, as in Lemma~\ref{lem:cross_rectangle}.
The extra slots of Lemma~\ref{lem:pr_ang_slot_ext} still apply.

In the second square of Lemma~\ref{lem:ang_prime_second} these terms
are disjoint on retained pieces. They have no merged terms since
$3179+3189<6449$. The first square, the terminal groups and the transfers
in Lemma~\ref{lem:angular_inner} are unchanged. This gives the rectangular
bound with $C_U^*$ and the original exterior price. Completing the missing
entry as in Lemma~\ref{lem:ang_cross_complete} only decreases the bound
for $\Lambda_U^2$. The costs of the exceptional terms in the proof of
Lemma~\ref{lem:ang_prime} therefore still suffice.
\end{proof}

\begin{lemma}[Angular charge on the finer pieces]\label{lem:ang_extend_charge}
We have $\lim_x Q_c^*(\widetilde U,\widetilde V)>0.56430959605$.
\end{lemma}
\begin{proof}
Start with the $5547$ prices of Lemma~\ref{lem:ang_charges}.
Use the pieces of Definition~\ref{def:pr_cut}. For $6523\le s\le6566$
run over $s-3179\le k\le3477$ and put $l:=s-k$. Compare the two
prices on each side of $(l-1)d+e_{173}$. At $s=6466$ also include
$h=177$ for $3287\le k\le3445$. For $6467\le s\le6566$ use
each eligible $k$ of Definition~\ref{def:pr_later_test}, splitting interval $l$
at every $(l-1)d+e_h$ with $171\le h\le186$ and $3191\le s_h+1-l\le3477$.
Write $D,D'$ for the old and new row prices on each piece.
Subtract from $JC_U$ on that piece
\[
 \lceil\omega_k\lceil JD/\beta_k\rceil\rceil
 -\lceil\omega_k\lceil JD'/\beta_k\rceil\rceil
\]
with $\omega_k$ of Definition~\ref{def:ang_cost} since there is no sharing
there. The $4950$ choices at $h=173$ for $6523\le s\le6566$ give the
intermediate integer sum $504758817960462275584904$. Adding $h=177$
at $6466$ and minimizing also over Definition~\ref{def:pr_later_test} gives
$501043630702478267203728$. In all, $2523$ of the inner prices decrease.
On each panel of Lemma~\ref{lem:ang_charged_value} multiply the upper
endpoint for the inserted inner square by the price of its containing
piece. The sum with the same outward rounding is below $0.00247146972$.
Thus
\[
 \begin{aligned}
 \lim_x Q_c^*(\widetilde U,\widetilde V)
 &>1.23402991181-0.66475687878\\
 &\qquad-0.00247146972-0.00249196726\\
 &=0.56430959605,
 \end{aligned}
\]
where the first step uses the new inner sum and the other three bounds
in the proof of Lemma~\ref{lem:ang_charges}, and the second is subtraction.
\end{proof}

\begin{lemma}[Improved angular comparison]\label{lem:ang_extend_ratio}
For the weight of Definition~\ref{def:ang_corrected_weight} we have $A^\circ>0.5604749613$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:ang_extend_rows} in the proof of
Lemma~\ref{lem:ang_short_square}. The short square is unchanged.
The price limits of Definition~\ref{def:ang_icap} still hold, so
Lemmas~\ref{lem:ang_five} and~\ref{lem:ang_switch} give the same linear
bound in Lemma~\ref{lem:ang_exclusion}. The quadratic price terms there
only decrease. Thus the bound $10^9 E_c<10464$ holds for $Q_c^*$.
We have
\[
 \begin{aligned}
 A^\circ&=A\\
 &>\alpha_*(0.56430959605-0.000010464-0.00000202399)\\
 &\qquad+0.00018200665-\beta_*\,0.66476188\\
 &>0.5604749613,
 \end{aligned}
\]
where the first step follows from Lemma~\ref{lem:ang_preserve}, the
second from the preceding exclusion bound and Lemmas~\ref{lem:ang_extend_charge}
and~\ref{lem:ang_short_mass}, and the third by substitution from
Definition~\ref{def:ang_rebalance}.
\end{proof}

\begin{lemma}[An additional bound on the amplification]\label{lem:ang_cap_gain}
Lemma~\ref{lem:gain_conclusion} holds with $R':=Q^{7/8}/\Delta$ and
\[
 \mathcal G:=\min(1,Q^{-1/8}+(R')^{-1/4}
 +(L^2P/T_0)^{1/8}+(P^4/(Q^2T_0))^{1/24}).
\]
\end{lemma}
\begin{proof}
For a nonempty family $T_0\ll P$ as in Lemma~\ref{lem:gain_conclusion}.
Use Lemma~\ref{lem:two_base} if $R'\le1$, $L\ge1$ or $Q^2T_0\le P^4$.
Otherwise put
\[
 A_*:=\min(Q,(R')^2,(Q^2T_0/P^4)^{1/3}),\qquad
 \Omega:=A_*^{-1/8}+((L^2+A_*^2P^3/Q^2)(1+P/T_0))^{1/8}.
\]
The proof of Lemma~\ref{lem:pr_eighth_gain} through summation over $s$
continues to hold. Indeed Lemma~\ref{lem:gain_moment} uses $t\asymp A_*$
in both estimates before taking roots. The separation with
Lemma~\ref{lem:pr_eighth_rectangle} uses $t\ll(R')^2$ to give
$K\gg Q^{1/8}/s$. The direct estimate for $A_*\le(\log x)^3$
still suffices since $\Omega^{-1}\preccurlyeq1$. We have
\[
 (A_*^2P^3/Q^2)(1+P/T_0)\ll A_*^2P^4/(Q^2T_0)\le1/A_*,
\]
where the first step uses $T_0\ll P$ and the second uses the third
bound on $A_*$. The inverse eighth root of $A_*$ is the maximum of
the first, second and fourth summands defining the new factor.
Thus $\min(1,\Omega)\ll\mathcal G$, proving the claim.
\end{proof}

\begin{definition}[Further angular restrictions]\label{def:ang_cap_pairs}
Keep the total length conditions and both exceptional sets in
Definition~\ref{def:extra_balance}. Add inner roots with $w>0.081625$.
Add ordinary outer roots with two lengths $u\ge v$ satisfying either
\[
 0.099625<v\le u\le0.10075\qquad\text{or}\qquad
 u\ge0.126,\quad 0.2027<u+v\le0.202875.
\]
In the following comparison require at most one of the two roots to
belong to these enlarged sets. For $531657\le A\le541219$ put
\[
 j(A):=\max(202,\min(375,250+\lfloor3(540072-A)/29\rfloor)).
\]
\end{definition}

\begin{lemma}[Placement with the additional restrictions]\label{lem:ang_cap_place}
Let $T:=A\eta$ in Definition~\ref{def:ang_cap_pairs} and $j:=j(A)$.
For such a pair above total $0.4999$ use the capacities of
Definition~\ref{def:pr_short_cap} with $d_1:=(297500-j)\eta$ and
$4T-1.702490-j\eta\le\gamma\le a_\natural(T)$.
The distinct primes of length at least $y_0$ in Lemma~\ref{lem:pr_short_pack}
fit in the first three parts.
\end{lemma}
\begin{proof}
Here $d_1\ge0.297125$, $d_2\ge0.12663775$ and
$d_2+d_3\ge0.20270175$ by substitution. Both cuts apply since
$0.4999-Y=0.2133$ and $0.4999-X>0.23698$.
Use the full union, assigning common primes to the outer parent.
Remove absent primes after placement. The inner and outer totals $I,S$
in this union satisfy $I\le0.1975$, $S\le0.2155$ and $y_0\ge0.043375$
by Definition~\ref{def:ang_dist_support} and Lemmas~\ref{lem:outer_two}
and~\ref{lem:ordinary_outer}. Each parent gives at most four lengths.
Leave all unassigned lengths in part one. With at most three lengths
put the third largest, if present, in part two since it is at most
$0.2155/2$ and $2(0.14825)<d_1$.

With at least three inner lengths put the smallest in part three
if possible. For three put the largest in part two, and for four
the middle two. These use at most $0.1975-2(0.043375)$ in part two,
leaving at most $\max((0.1975-0.043375)/2,0.1975-3(0.043375))$ beside $S$.
If none fits in part three put all but the smallest inner length in
part two since they total less than $I-d_3<d_2$. This leaves at most $S+I/3$.

Suppose there are at least three outer and at most two inner lengths.
First take two inner lengths $t\ge w>d_3$. Then $t<I-d_3<d_2$.
For an exceptional outer root of Definition~\ref{def:cross_exception}
put $t$ in part two since $w\le0.081625$ and $S+w\le0.297125$.
For an ordinary outer root $S\le0.2$ by Lemma~\ref{lem:ordinary_outer}.
If the smallest outer length fits in part three put it there and $t$
in part two, leaving at most $0.1975/2+0.2-0.043375$.
Otherwise put all but the smallest outer length in part two since
they total less than $S-d_3<d_2$. This leaves at most $I+S/3$.

In the remaining cases with at least three outer lengths put the smaller
of two inner lengths in part three when both occur. For four outer lengths
put the two smallest in part two since their sum is at most $0.2155/2$,
leaving at most $0.14825+0.2155-2(0.043375)$. For three put the largest
in part two if it fits, leaving at most $0.14825+2(0.2155)/3$.
If it does not fit, put the other two there since $0.2155-d_2<d_2$,
leaving at most $2(0.14825)$.

There remain two lengths from each parent, $t\ge w$ and $u\ge v$.
For $w\le d_3$ put $w$ in part three and $v$ in part two, leaving at most
$2(0.14825)$. Otherwise $t<I-d_3<d_2$. For $v\le d_3$ put $v$ in part
three and $t$ in part two, leaving $u+w\le0.14825+0.1975/2$.
If $w\le0.081625$, putting $t$ in part two suffices since $S+w\le0.297125$.
Otherwise the outer root is ordinary and avoids both additional ranges.
If $u>d_2$ then $S>d_2+d_3>0.2027$ and $u>0.126$, an exclusion since
$S\le0.202875$ by Lemma~\ref{lem:ordinary_outer}. If $v>0.099625$
then $u<0.100375$ for $S\le0.2$, and $u\le0.3-2v<0.10075$ otherwise
by the ordinary cutoff $S\le0.15+u/2$. This is also excluded.
Put $u$ in part two, leaving $I+v\le0.297125$.
\end{proof}

\begin{lemma}[A longer bilinear interval]\label{lem:ang_cap_bilinear}
With the restrictions of Definition~\ref{def:ang_cap_pairs} and $T:=A\eta$,
Lemma~\ref{lem:pr_short_bilinear} holds down to
$\gamma=4T-1.702490-j(A)\eta$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:pr_short_bilinear} above $a_\natural(T)$. For the remaining
interval use Lemma~\ref{lem:ang_cap_place} in the second lift of
Lemma~\ref{lem:pr_short_pack}.
With $j:=j(A)$ the unchanged $\theta-d_4=0.49999975$ permits the
same insertion and greedy filling. Thus $D:=t(B_1)/\eta$ lies in
$[297498-j,297500-j]$ and both gap intervals of
Definition~\ref{def:pr_short_div} remain valid.

Use the substitutions of Lemma~\ref{lem:apply_margin} with its $B,C,E$
and $-j\le Z\le0$. For $j=202$ keep the sixth moment. On the full
range of $A$ the minimum of $(p-h-u)/\eta$ is $3/4$, and the four
minima of $(\gamma+\delta-3\lambda/2-h-u+\omega)/\eta$ are
\[
 648653/12,\qquad7/9,\qquad3509149999/300000,\qquad109348/9.
\]
For $203\le j\le375$ use Lemma~\ref{lem:ang_cap_gain} with
\[
 \rho:=7\lambda/8-\delta,\qquad
 \omega:=\min(\lambda,2\rho,2l-f,(2\lambda-3p-f)/3)/8.
\]
In Lemma~\ref{lem:apply_completion_average} the powers of $Q$ after multiplication by $Q^{3/2}$
are $11/8,41/32,3/2,17/12$. The last follows from the exponent $1/24$
and $P/T_0\asymp x^f$. In the third term $(cg)^{1/4}\le(E^2g^2V)^{3/2}$.
Thus the same substitution gives the two powers of $x$ there with this
$\omega$. On $531657\le A\le540072+29(250-j)/3$ the first minimum is
$3/4$ and the four others are
\[
 1162905/32,\qquad12699/128,\qquad8130512497/1200000,\qquad101/96.
\]
For both calculations substitute both endpoints for each of $A,B,C,D,E,Z$.
In the second calculation then substitute both endpoints for $j$, since
each resulting branch is affine in $j$. In both ranges $0.4237<\sigma<0.4624$,
$h<0.083$, $2\theta-\sigma<0.64$ and $l>0.0752$ up to scale errors.
Both margins suffice for the saving $7\eta/10$ since $\epsilon_0=10^{-5}\eta$.
Apply Lemma~\ref{lem:apply_save} and the modulus and unit transfer of
Lemma~\ref{lem:pr_short_bilinear}, including the original short moduli.
\end{proof}

\begin{definition}[Earlier rows]\label{def:ang_cap_early}
For $l\le3179$ and $s:=k+l$ let $u$ be the right endpoint of a piece
of Definition~\ref{def:pr_cut}. Write $T':=\eta\lceil(kd+u)/\eta\rceil$ and
$T_i:=\eta\lceil id/\eta\rceil$ for the rounded row endpoints.
Use the same active row index in every candidate.
For $6450\le s\le6465$ allow the upper endpoint test of row $s-1$.
For $6451\le s\le6466$ allow also that of row $s-2$ if
$T'-T_{s-2}\le116\eta$. In both cases keep the source price and test.
For $s=6466$ and for $s=6467$ with $T'\le0.532979$ allow the price of
row $6465$ with the restriction of Definition~\ref{def:pr_inside_tests}
at $c=172$, $a:=0.429052$, $b:=1-2a$.
\end{definition}

\begin{lemma}[Tests from the earlier rows]\label{lem:ang_cap_early}
On pairs of Definition~\ref{def:ang_cap_pairs} through $kd+u$ the tests
in Definition~\ref{def:ang_cap_early} satisfy both bounds of
Lemma~\ref{lem:pr_inside_bound} with their source prices.
\end{lemma}
\begin{proof}
Use $T:=T_s$ for the first choice, $T:=T'$ for the second and
$T:=0.532979$ for the last. In each case $531657\eta\le T\le532979\eta$.
Take $a_0:=4T-1.702865$ in Lemma~\ref{lem:ang_cap_bilinear}.
Write $a$ for the cutoff in the chosen test. Put $\theta_0:=T+5\eta$.
In the proof of Lemma~\ref{lem:pr_inside_bound} use $z':=0.255$, $\iota:=0$
for the first two choices and $z':=0.25$, $\iota:=1$ for the last.
The three margins
\[
 (a-a_0,\quad 1-a-z'-(2\theta_0-0.75+15\eta),\quad M-(3a-1)/2)
\]
are at least $(133,343,3562/7)\eta$, $(13,285,3127/7)\eta$ and
$(1,4965,250/7)\eta$, respectively. For the first substitute the
sixteen successive $T_s$. For the second the eligible offsets $u-(l-1)d$
are among $e_h$ with $h=171,172,174,176,178,181,183,186$.
Substitute all eight for each of the sixteen $s$, using $a=4T_{s-2}-1.7024$.
For the last $M=1005296\eta/7$. These bounds give the bilinear,
one-factor and three-factor estimates in that order.

For the last choice keep the eligibility test at $z=0.255$.
Here $a+z-b=0.542156<1-a$ and $z<2b$, so the ordered two-mark
argument of Lemma~\ref{lem:pr_inside_bound} applies when the smaller
mark is in $[0.25,0.255)$. In all three choices $a/2<z'$ and the
source singleton cutoff minus $b$ is less than $z'$. Thus the other
marked and singleton arguments apply unchanged. The last choice only
removes composites from the source support, so its square costs at most
the source price.
\end{proof}

\begin{definition}[Additional endpoint choices]\label{def:ang_cap_late}
For $l\le3179$ and $6467\le s\le6566$ use $u,T'$ of Definition~\ref{def:ang_cap_early}.
Put $j_*:=j(T'/\eta)$, $a':=4T'-1.702489-j_*\eta$ and $b':=1-2a'$.
Take $\theta'_0,M',\rho'$ at $T'$ in Definition~\ref{def:pr_row_cut}
with $\iota:=1$.

Take $s_0\in\{s-1,s\}$ with $s_0\ge6467$. At this source consider
the upper endpoint test and every test of Definition~\ref{def:pr_inside_later}
at the same row index, irrespective of the location of the source cut.
Write $T,a,b,\rho,z_{s_0},r_{s_0}$ for the source parameters and put
$r:=r_{s_0}$. Write $[x]_v:=v\lfloor x/v\rfloor$ and put
\[
 L_*:=\begin{cases}
 2r&2r\le b+\rho,\\
 \max([b+\rho]_{5000\eta},r+[b+\rho-r]_{10000\eta})&2r>b+\rho.
 \end{cases}
\]
Require
\[
 0<4(T'-T)<j_*\eta,\qquad 1-a'-z_{s_0}\ge2\theta'_0-0.75+21\eta,
 \qquad L_*\le b'+\rho',
\]
and either $r\le b'+M'-\eta$ or $2r\le b'+\rho'$.
For $s_0\le6485$ require also $T'-T\le70\eta$.
Retain the source prime, coefficients, divided bins, keys, marked intervals
and price. On composite lists require all lengths at least $b'$ and no
subset sum in $[a',1-a']$. Set the test to zero off this support.
\end{definition}

\begin{lemma}[Later tests with the additional restrictions]\label{lem:ang_cap_late}
On pairs of Definition~\ref{def:ang_cap_pairs} through $kd+u$ each
choice in Definition~\ref{def:ang_cap_late} satisfies the two bounds
of Lemma~\ref{lem:pr_later_bound} with its source price.
\end{lemma}
\begin{proof}
The new support is contained in the source support since $a'<a$ and
$b'>b$. For every subset the low and high decisions agree on this
support by exclusion of the enlarged intermediate interval.
For the removal of intermediate subsets and the bilinear splits use
Lemma~\ref{lem:ang_cap_bilinear} at $T'$. Here $a'$ exceeds the lower
endpoint by $\eta$ and $a'+b'=1-a'$. The condition on $z_{s_0}$ gives
the one-factor estimate. The ordered pair test persists since
$1-a'+b'>1-a+b$ and $r-b'<z$.

Use the proof of Lemma~\ref{lem:pr_shorter_lift} at every target.
Indeed $0.532958\le T'\le0.541219$, so $\rho'<0.41$, $M'<0.147$,
$\theta-1/2>0.0315$, $\theta'_0-\theta\ge39\eta/8$ and $s'<0.089$
in that proof. These are the same inequalities for both conductor ranges.
With three high free pairs and first free length at most $r+o(1)$,
the residual is at most $r-b'+o(1)$. The two alternatives on $r$
therefore suffice as in Lemma~\ref{lem:pr_row_valid}.

For Definition~\ref{def:pr_many_marks} the upper endpoints are multiples
of $5000\eta$ or equal to $r$. If $2r\le b+\rho$ then $r$ is the
greatest multiple of $5\eta$ at most $(b+\rho)/2$ by
Definition~\ref{def:pr_row_cut}. Thus $2U(D_1)\le2r=L_*$ in every
witnessing split. Otherwise $U(D_1)$ cannot include $r$, so
$2U(D_1)\le[b+\rho]_{5000\eta}$. The other condition on the split
persists since $b'>b$. In Definition~\ref{def:pr_plus_prime} the test
for omitting the inequality uses twice a single upper endpoint, with
the same bound. The remaining test occurs only when $2r>b+\rho$.
After moving $b$ to the right its left side is a multiple of $5000\eta$
or $r$ plus a multiple of $10000\eta$. Hence it too is at most $L_*$.
This gives the two-factor bounds of Lemmas~\ref{lem:pr_two_after_marks}
and~\ref{lem:pr_plus_prime_valid} at the target.

For the additional key of Definition~\ref{def:pr_thin_pair} retain both
intervals $I,J$. On the retained lists $X+Y>1-a'$ since $X+Y>1-a$
and intermediate sums are excluded. Also $X+Y\le1-a'+b'$, $Y<2z_{s_0}$
and $X-b'<z$ by the source tests. The composite subtractions of
Lemma~\ref{lem:pr_thin_valid} therefore apply. It remains to treat three
high free pairs with residual length $\mu>M'$. Put
\[
 E':=b'+M',\quad D':=a'-M',\quad H:=\sup I-E',\quad e:=\mu-M'.
\]
For the free lengths $v_1,v_2,v_3$ we have up to $o(1)$
\[
 0\le e\le H,\qquad E'+e\le v_1\le E'+H,\qquad D'-H\le v_2\le D'-e,
\]
where the bounds for $v_1$ follow from adding the high inequalities
containing it and from $v_1\le X$, the lower bound for $v_2$ uses
$v_1+v_2\ge1-a'$ and the upper bound uses $v_1+v_3\ge1-a'$.
For $H\le0$ the shorter lift suffices since $\mu\le M'+o(1)$.

For $H>0$ put $y:=Y-D'$. Select the second complementary product
in both copies when $y\le13H$ and in just one copy otherwise.
Put $c:=1,1/2$ respectively. The logarithmic length $w$ of the geometric
mean of the selected products lies in $c[y+e,y+H]$ up to $o(1)$
by the bounds on $v_2$. Use the divisor and frequency truncation of
Lemma~\ref{lem:pr_shorter_lift}, so $t(B_0)\le\lambda+o(1)$ with
$\lambda:=2\nu-1+\tau+2\mu+s'+3\eta/100$. The three margins satisfy
\[
 \begin{aligned}
 \nu-5s'/3-\lambda-2w/3&\ge32921\eta/1800,\\
 \nu-5s'/3-2\lambda/3-\mu+w/3&\ge1489\eta/1800,\\
 \nu-5s'-\mu&\ge1173947\eta/24
 \end{aligned}
\]
up to $o(1)$. To reproduce these bounds use the offsets $d$ and each
$e_h$ with $171\le h\le186$, $3191\le s_h+1-l\le3477$, for some
$s-3477\le l\le3179$. Count each $s$, offset, source row and source
test once. Of the $1375$ choices passing the tests with $s_0\le6485$,
exactly $312$ have $H>0$. For each intersect $\overline J-D'$ with
the two ranges cut at $13H$, skipping empty intersections. Take their
endpoints for $y$ and both endpoints of
\[
 e\in[0,H],\quad w\in c[y+e,y+H],\quad \theta\in[T',T'+\eta/8],
 \quad U\in[0,\theta-0.4998],\quad\tau\in[0,3U].
\]
Use $\nu:=\theta-U$ and substitute $s':=2\theta-1-(U+\tau)/3+25\eta/12$
and $s':=U+25\eta/12$ in turn. These substitutions suffice by affinity
and decrease in $s'$. Thus Lemma~\ref{lem:pr_fact_cubic} applies with the
remaining summation as in Lemma~\ref{lem:pr_shorter_lift}. This proves
the discrepancy estimate. Restricting the square of the source test
only decreases its integral.
\end{proof}

\begin{lemma}[Costs with the further angular restrictions]\label{lem:ang_cap_mass}
Use the sets of Definition~\ref{def:ang_cap_pairs} in
Definition~\ref{def:ang_cross_arrays}. For $C=U,V$ use respectively
$a_C:=0.16325,0.19925$ in $W_{Cj}$ of Definition~\ref{def:ang_retained_prices}.
Keep the original $B_{Cj}$ and $G_j$. The bounds in billionths of
Lemma~\ref{lem:ang_cross_mass} hold with $192.943,838.968$ for the two
$W$ weights, $4.246,21.050$ for the two $B$ weights and $5.909$ for $G$.
\end{lemma}
\begin{proof}
The preserved inner pair has sum above $0.16325$. For the outer roots
the marked tail at $0.040625$ has sum at least $0.19925$.
No further prime can reach $0.0465$ or $0.0405$, respectively, since
$0.16325+0.0465>0.1975$ and $0.19925+0.0405>0.2155$ in the finer tests.
Thus Lemma~\ref{lem:ang_shift_price} applies with the indicated $W$ weights.
The shifted roots are unchanged and have marked sum above $0.2$, so
$G_j$ retains $0.1995$ in Definition~\ref{def:ang_shift_price}.

In Lemma~\ref{lem:ang_cross_family} change $l\ge655$ to $l\ge654$
in Definition~\ref{def:cross_pairs} since $8000(0.081625)=653$.
In Definition~\ref{def:extra_bin} change the first range to
$798\le h,j\le806$. This covers the first new outer range.
In the other new range $v>0.2027-0.14825=0.05445$. The bin sum $m$
lies in $[1622,1624]$ and the larger bin is at least $1008$,
exceeding $\max(805,2m-2399)$. The two further bounds on $m$
in Definition~\ref{def:outer_lengths} hold as well. Both bins exceed
$57+4(83)$. Hence both orders are in $\mathcal P_0$, occur in $D_p^-$
and survive subtraction of $R_p(Y)$. In both new ranges the full total
exceeds $X$ since the marked sum exceeds $0.1975$ at $0.0405$.
The other assignments and all failure sums are unchanged.

In the calculation of Lemma~\ref{lem:ang_cross_mass} the two disjoint
ordered counts for $R_p(X)$ are $273(274)/2=37401$ and $13512$.
For $R_p^*$ the count is $9^2+2(5^2)=131$. Divide by two before summation.
With the same cells and outward arithmetic the sums of absolute coefficients
per entry for these two series are below $0.188252$ and $0.000525$,
respectively. For the outer exceptional sum including both additions the
bound is $0.202829$. Thus the allowance $0.215$ of Lemma~\ref{lem:ang_separate}
suffices. As $X-1308/8000<0.100$, the frequency estimate is unchanged.

Insert the weights on each panel as in Lemma~\ref{lem:ang_cross_mass}.
The respective maxima of $W_U$, $W_V$, $B_U$, $B_V$ and $G$ are below
$0.63$, $0.40$, $0.022$, $0.027$ and $0.067$. For the three inner squares
$F_V^2$, $F_U^2$ and $(F_V-F_U)^2$ the upper sums in billionths are
\[
 \begin{array}{c|rrr}
 W_{Uj}&54.703&192.607&129.337\\
 B_{Uj}&2.110&4.235&2.530
 \end{array}
\]
and for $F_V^2$ on the outer panels they are $836.452,20.986,5.890$
with $W_{Vj},B_{Vj},G_j$, respectively. Add $0.01$ times the corresponding
weight maximum to each entry by Lemma~\ref{lem:ang_separate}.
Multiply each inner row by the second row in the proof of
Lemma~\ref{lem:ang_updated_masses} scaled by $10^{-10}$, and each outer
entry by $1.00300225$. This gives the stated bounds.
\end{proof}

\begin{definition}[Choice with the further restrictions]\label{def:ang_cap_cost}
Start with Definition~\ref{def:ang_prime_second}. For $l\le3179$ include
before sharing the test at $h=173$ of Definition~\ref{def:pr_inside_later}
for $6523\le s\le6566$ on its allowed pieces. Include the choices in
Definitions~\ref{def:ang_cap_early} and~\ref{def:ang_cap_late}.
Minimize the price separately on each piece, preferring the original
test and then increasing source index and source length in ties.
Assign new choices to $X_{ks}^\circ$ as in Definition~\ref{def:pr_ang_inside_choice}.
Use Definitions~\ref{def:pr_overlap} and~\ref{def:pr_overlap_weights} with the
resulting prices. Keep all other choices. Denote the new inner price by
$C_U^+$ and use $Q_c^+$ for the form with prices $C_U^+,C_V$.
\end{definition}

\begin{lemma}[Comparison with the new choices]\label{lem:ang_cap_prime}
We have $0\le C_U^+\le C_U$ and
$Q_\pi(U,V)\ge Q_c^+(U,V)-0.00000206777+o(1)$.
\end{lemma}
\begin{proof}
On $\mathcal J_k$ the shared price before rounding is
$B_{kl}^{(1)}B_{kl}/(B_{kl}^{(1)}+B_{kl})$, increasing in $B_{kl}$.
Elsewhere the changes involve only the second price. All roundings
preserve order. In the proof of Lemma~\ref{lem:ang_cross_rectangle}
use the two exceptional sets of Definition~\ref{def:ang_cap_pairs}.
When one exceptional coefficient vanishes, every mixed replacement
uses a pair from that definition. Lemmas~\ref{lem:pr_inside_bound},
\ref{lem:ang_cap_early} and~\ref{lem:ang_cap_late} give the replacements
and diagonal bounds through $kd+u$ on every changed piece.

The source index never exceeds $s$, the cutoff $a$ only decreases from
the original upper endpoint and the minimum prime length only increases.
Thus Lemmas~\ref{lem:pr_slot_three} and~\ref{lem:pr_ang_slot_ext} apply as in
Lemma~\ref{lem:ang_extend_rows}. On $\mathcal J_k$ both squares take the
new fractions on each piece. The first square in Lemma~\ref{lem:angular_inner}
and the second in Lemma~\ref{lem:ang_prime_second} use only disjointness
and constancy of these fractions on the pieces. Their combined diagonal
charge is bounded by the shared price above after rounding.
The other layers, the merged terms and the transfers are unchanged.
This proves the rectangular bound and hence the completed bound of
Lemma~\ref{lem:ang_cross_complete} with these prices and sets.

The disjointness in Lemmas~\ref{lem:ang_exceptional_gram} and
\ref{lem:ang_prime_sign} holds since $0.19925>0.1975$.
Only pairs outside the new exceptional product are needed for
the mixed estimates there. Put $H:=1.469+10^{-9}\sqrt{64498\cdot8899}$.
In the proof of Lemma~\ref{lem:ang_prime} the additional cost beyond
$11.87$ billionths is bounded in billionths by
\[
 \begin{aligned}
 &32(5.909)+2H\sqrt{192.943}\sqrt{838.968}\\
 &\qquad +64\sqrt{4.246}\sqrt{21.050+5.909}<2055.900,
 \end{aligned}
\]
where the bound uses Lemma~\ref{lem:ang_cap_mass} and the inequality
follows by rounding square roots up in units of $10^{-19}$.
\end{proof}

\begin{lemma}[New angular charge]\label{lem:ang_cap_charge}
We have $\lim_x Q_c^+(\widetilde U,\widetilde V)>0.56433156862$.
\end{lemma}
\begin{proof}
Use the $5547$ prices of Lemma~\ref{lem:ang_charges}. For a row price
$D$ set $q:=\lceil JD/\beta_k\rceil$. The contribution to the integer
sum on a piece is
\[
 \begin{cases}
 \lceil\omega_k\lceil B_{kl}^{(1)}q/(B_{kl}^{(1)}+q)\rceil\rceil&l\in\mathcal J_k,\\
 \lceil\omega_k q\rceil&l\notin\mathcal J_k
 \end{cases}
\]
for all changed choices by Definition~\ref{def:ang_cap_cost}.
For each $s,k$ and piece subtract the old contribution and add the new one.
Start with the intermediate sum of Lemma~\ref{lem:ang_extend_charge}
after the $4950$ interior choices at $h=173$.
Then enumerate the endpoints as in Lemma~\ref{lem:ang_cap_late} over
all $6467\le s\le6566$. There are $5049$ eligible choices counting
each quadruple once and $211481$ strict price decreases before rounding
when counting individual pieces with their $s,k$. This gives the sum
\[
 \begin{aligned}
 &504758817960462275584904-6108128759804657360691\\
 &\qquad=498650689200657618224213.
 \end{aligned}
\]

Include the source $6465$ on $s=6466$ and the first two offsets
$e_{186},e_{174}$ of $s=6467$ when present. The resulting sum is
$496410414469923565060532$. The other two choices in
Definition~\ref{def:ang_cap_early} decrease this by $211528804559769103696$,
including $89131205158545356107$ from the second choice after the first.
Thus the final sum is $496198885665363795956836$, with $2564$ inner prices
below their original values. Multiplying the upper endpoints on the
panels of Lemma~\ref{lem:ang_charged_value} by these prices as in
Lemma~\ref{lem:ang_extend_charge} gives an inner cost below $0.00244949715$.
The mixed term, the inner square and the outer cost are unchanged. Thus
\[
 \begin{aligned}
 \lim_x Q_c^+(\widetilde U,\widetilde V)
 &>1.23402991181-0.66475687878\\
 &\qquad-0.00244949715-0.00249196726\\
 &=0.56433156862,
 \end{aligned}
\]
where the first step uses the new cost and the three unchanged estimates
of Lemma~\ref{lem:ang_charges}, and the second is subtraction.
\end{proof}

\begin{definition}[Choice of three marked primes]\label{def:ang_triples}
Take $3191\le r\le k\le3477$, $0\le i\le84$ and put
$g:=\delta'_i$, $z_r:=\xi Z_r-0.3$, $q_n:=ng/1000$ for $0\le n\le1000$.
Use Definitions~\ref{def:pr_shift_test}, \ref{def:prime_new_lengths}
and~\ref{def:pr_triple_prices}. For $1\le j\le25$ use the forty slices
$40(j-1)<n\le40j$. Put $L:=q_{40(j-1)}$, $R:=q_{40j}$ and $c:=0.2-L/3$.
If $4z_k>3R$, for $a\in\{0,1/16,\ldots,7/16\}$ put
\[
 \begin{aligned}
 D_1(a)&:=(0.2-(1+2a)R)(0.2+aR)^2,\\
 D_2(a)&:=(0.2+aL)^2(0.2+(1-a)L),\\
 b_j(a)&:=\frac{4(1+3a)^2c^3}{25D_1(a)}
 +\frac{6(1-2a)^2c^3}{25D_2(a)}\frac{4z_k+2R}{4z_k-3R}.
 \end{aligned}
\]
Set $b_j:=\min(1,10^{-6}\lceil10^6\min_a b_j(a)\rceil)$,
using $b_j:=1$ when $4z_k\le3R$. Take the smallest minimizing $a$
when $b_j<1$. Write $b_j^*:=\max_{t\le j}b_t$.
\end{definition}

\begin{definition}[Triple multipliers]\label{def:ang_triple_f}
For $1\le n\le1000$ use Definition~\ref{def:pr_triple_slices} and put
\[
 d_n:=n^3-(n-1)^3,\qquad j_n:=\lceil n/40\rceil,\qquad
 w_n:=\lfloor10^6F_i(n/1000)\rfloor.
\]
Set
\[
 f_{ki}:=\min(1,10^{-6}\lceil10^6
 \frac{\sum_n d_n(w_n+1)b^*_{j_n}}{\sum_n d_n w_n}\rceil),
 \qquad P^*_{kir}:=J^{-1}\lceil Jf_{ki}P_{ir}\rceil.
\]
\end{definition}

\begin{lemma}[Marking either end of the ordered list]\label{lem:ang_triple_split}
In Lemma~\ref{lem:pr_triple_square} one may use $P^*_{kir}$ in place of $P_{ir}$.
\end{lemma}
\begin{proof}
On $S'_i$ write the five lengths in base $m$ as
$t_1\le t_2\le p\le u\le v$. Put $q:=u+v-0.4$ and $w:=p-0.2$.
The largest two have average at least $0.2$ and their sum is below
$a'_i$. Also $3p\ge0.6-q$ and $2p\le0.4+q$. Hence
$0\le q\le g$ and $-q/3\le w\le q/2$.
In the slice $q_{n-1}\le q\le q_n$ take $j:=j_n$.
For $b_j=1$ use the three shortest primes as in Lemma~\ref{lem:pr_triple_square}.
Otherwise use the following two regions.

For $w\le aq$ mark $t_1,t_2,p$. Then $q=0.6-t_1-t_2-p$ and
$0.2-(q+w)/2\le t_2\le0.2+w$. The coordinates $q,w,t_2$ have
absolute Jacobian one. At fixed $q$ the area is
\[
 \int_{-q/3}^{aq}(q+3w)/2\,\d w=(1+3a)^2q^2/12.
\]
The three lengths are at most $0.2+aq$ with sum $0.6-q$.
Their product is at least $(0.2-(1+2a)q)(0.2+aq)^2$ by minimizing
the concave log product at the vertices. This decreases with $q$,
so the product is at least $D_1(a)$. Use the auxiliary lengths
$z_r+q_{n-1}/2$ of Lemma~\ref{lem:pr_triple_square}.

For $w>aq$ mark $p,u,v$. Here $0.2+w\le u\le0.2+q/2$ and
the coordinates $q,w,u$ have absolute Jacobian one. The area is
\[
 \int_{aq}^{q/2}(q/2-w)\,\d w=(1-2a)^2q^2/8.
\]
As $u\ge0.2+aq$ and $u+v=0.4+q$, the product $uv$ is at least
$(0.2+aq)(0.2+(1-a)q)$. Thus $puv\ge D_2(a)$.
The marked total is at most $0.6+3q_n/2$. Use auxiliary lengths
$z_r-3q_n/4$, positive since $z_r\ge z_k>3R/4$.

In each region the marked lengths determine $q,w$. Enlarge these fixed
polytopes by $3/\log x$ in each coordinate in passing to base $x$.
As in Lemma~\ref{lem:pr_triple_square}, sum the nonnegative squares
$24(\sum_r y_{kr}V(r)L_r)^2$ over all increasing triples in the
respective regions. No condition on the remaining factors is needed
in these sums. Overlap can only increase the majorant. Indeed all five
lengths on $S'_i$ are at least $0.2-2g$ since the other four split into two pairs, and $g\le0.028427$.
The regions themselves impose the same lower bound $0.2-2g$ before
enlargement, so all marks exceed $0.1431$ for sufficiently large $x$. The auxiliary lengths are fixed in $(0,0.064)$,
so $L_r=1$ on $S'_i$. In either region the marked total plus the two
auxiliary lengths at $r,s$ is at most $\xi(Z_r+Z_s)+9/\log x$.
Lemmas~\ref{lem:angular_tests}, \ref{lem:prime_new_means}
and~\ref{lem:prime_new_value} give the same diagonal rule as in
Lemma~\ref{lem:pr_triple_square}, with the reciprocal auxiliary length
multiplying the marked mass.

Divide each marked mass, including the factor $24$, by $q_n^3-q_{n-1}^3$.
Integrating the two area bounds in $q$ gives respective upper bounds
\[
 \frac{24(1+3a)^2}{36D_1(a)},\qquad \frac{24(1-2a)^2}{24D_2(a)}.
\]
The original bound after division is $25F_i(n/1000)/6$.
Here $F_i(n/1000)\ge1/c^3$ since it bounds the simplex mean of the
reciprocal product at $q_n$ in the proof of Lemma~\ref{lem:pr_triple_density},
and every product there is at most $(0.2-q_n/3)^3\le c^3$ by the
arithmetic mean inequality. Also
\[
 \frac{z_r+q_{n-1}/2}{z_r-3q_n/4}\le\frac{4z_k+2R}{4z_k-3R}
\]
when the second region is used, since $z_r\ge z_k$ and $q_n\le R$.
Thus the new slice bound is at most $b^*_{j_n}$ times the original
unrounded bound, including when the original slice is used.

Put $p_n:=d_nF_i(n/1000)$, $e_n:=1/(z_r+q_{n-1}/2)$ and $b'_n:=b^*_{j_n}$.
The original unrounded prices are proportional to $p_ne_n$. We have
\[
 (\sum_n p_n)(\sum_n p_ne_nb'_n)-(\sum_n p_ne_n)(\sum_n p_nb'_n)
 =\sum_{m<n}p_mp_n(e_m-e_n)(b'_m-b'_n)\le0,
\]
where the equality follows by expansion and the inequality from opposite
monotonicity. The ratio of the sums is therefore at most
$\sum_n p_nb'_n/\sum_n p_n$. This is at most one, and replacing
$10^6 F_i$ by $w_n+1$ above and $w_n$ below bounds the ratio by $f_{ki}$.
Rounding the original prices up now gives the bound $f_{ki}P_{ir}$,
which is at most $P^*_{kir}$.
\end{proof}

\begin{definition}[Layer heights for the two choices of marks]\label{def:ang_triple_height}
With the original $H_i$ of Definition~\ref{def:pr_additional_layers} put
\[
 s_{ki}:=10^{-4}\lfloor10^4/\sqrt{f_{ki}}\rfloor,\qquad
 H^\#_{ki}:=\sum_{t=i}^{I_k}s_{kt}(H_t-H_{t+1}).
\]
In the first square only use $H^\#_{ki}$ for $H_i$, including in
Definitions~\ref{def:prime_first} and~\ref{def:pr_overlap}.
Keep $N_*,\beta,\omega_k$ unchanged. Starting with
Definition~\ref{def:ang_cap_cost}, recompute the sharing fractions
and prices in Definitions~\ref{def:pr_sharing} and~\ref{def:pr_overlap} with
the weights of Definition~\ref{def:pr_overlap_weights}.
\end{definition}

\begin{definition}[Revised angular prices]\label{def:ang_triple_price}
In Definition~\ref{def:ang_prime_harmonic} replace the first term by
\[
 a^{(1),\#}_{kr}:=J^{-1}\sum_{i=0}^{I_k}(H_i-H_{i+1})
 \lceil J s_{ki} f_{ki}P_{ir}\rceil.
\]
In the second term use Definitions~\ref{def:pr_remove_bin}--\ref{def:pr_remove_price}
in place of Definitions~\ref{def:pr_ang_remove_bin}--\ref{def:pr_ang_remove_price}
for the two deductions $E_{kr},E^+_{kr}$ only. Keep the semiprime
prices of Definition~\ref{def:pr_ang_semi_prices}. Denote the resulting
multiplier by $a^\#_{kr}$. Use it in Definition~\ref{def:ang_cost},
including in $y_{kr}$. Write $C_U^\#,C_V^\#$ for the resulting prices
and $Q_c^\#$ for the corresponding charged form.
\end{definition}

\begin{lemma}[Comparison with the revised prices]\label{lem:ang_triple_prime}
We have $0\le C_U^\#\le C_U^+$, $0\le C_V^\#\le C_V$ and
\[
 Q_\pi(U,V)\ge Q_c^\#(U,V)-0.00000206777+o(1).
\]
\end{lemma}
\begin{proof}
Since $0<f_{ki}\le1$, we have $s_{ki}\ge1$ and $s_{ki}f_{ki}\le1$.
By the nonnegative differences in Lemma~\ref{lem:prime_first}, the new
heights decrease weakly and $H^\#_{ki}\ge H_i$ for $i\le I_k$.
In the first square of Lemma~\ref{lem:angular_inner} apply
$2uv\ge-u^2/H-Hv^2$ at $H:=H^\#_{ki}$. The extra squares for $i\le9$
are bounded using $1/H^\#_{k9}$ exactly as in Lemma~\ref{lem:prime_first}.
The replacements, supports and groups do not depend on the heights.
After summation by parts the exterior coefficient is
$s_{ki}(H_i-H_{i+1})$. Apply the bound $f_{ki}P_{ir}$ in the proof
of Lemma~\ref{lem:ang_triple_split} before rounding the product with
$s_{ki}$. This gives $a^{(1),\#}_{kr}\le a^{(1)}_{kr}$ since $JP_{ir}$
is an integer. The inner first prices also decrease weakly. Both
sharing rules on their respective overlaps minimize $Bu^2+D(1-u)^2$ for the two prices $B,D$,
so their combined prices cannot increase. The new fractions are
constant on the same pieces as before.

For the singleton deductions we have $k\le3364$. Both parents are
unshifted by Definition~\ref{def:ang_extra_index}. The five subintervals
of Definition~\ref{def:pr_remove_bin} change only the omissions. The projection
lengths, weights and lower endpoints for the blocks are those in
Lemmas~\ref{lem:pr_remove_contraction} and~\ref{lem:pr_remove_factor}.
Each omitted block lies in $[A,1-A]$ with $A\ge A_{kr}\ge A_{rs}$
for $s\le k$. Thus the grouping against its complement and the
vanishing on the required supports in Lemmas~\ref{lem:pr_remove_square}
and~\ref{lem:pr_slot_ext} apply with the angular coefficients by
Lemmas~\ref{lem:angular_tests} and~\ref{lem:pr_ang_outer_mean}.
In particular, as in Lemmas~\ref{lem:pr_ang_remove_square} and~\ref{lem:pr_ang_slot_ext},
unequal intervals give zero up to $o(1)$ and the removed diagonal
is the same list integral times $W_{kr}$. The centers on these marked
components vanish. No unmarked component is changed.

For the $15225$ pairs, evaluate the two pieces of each integral
as in Lemma~\ref{lem:pr_ang_remove_square}. Neither deduction decreases.
The respective sums of $E_{kr},E^+_{kr}$
change from $127561846422,8205842280$ to $147536107571,9893361902$,
respectively. Substitution in Definition~\ref{def:ang_triple_price}
gives $0<a^\#_{kr}<1.9$ by rational comparison for every $r\le k$.
Thus $a^\#_{kr}\le a_{kr}$ and the harmonic prices decrease weakly
by Definition~\ref{def:ang_cost}. The new $y_{kr}$ still satisfy
$\sum_{k\ge r}\omega_k y_{kr}=1$.

Apply the proof of Lemma~\ref{lem:ang_cap_prime} with these fractions
and multipliers. The exceptional products and the signed estimate
are unchanged. Keep the original $B_{Cj},G_j$ in the proof of
Lemma~\ref{lem:ang_shift_price}. For the price difference on shifted
roots use $C_V^\#(i(r))-C_V^\#(r)\le C_V(i(r))$ before applying
Definition~\ref{def:ang_shift_price}. Hence the same exceptional cost
suffices.
\end{proof}

\begin{lemma}[Cost after changing the marks]\label{lem:ang_triple_charge}
We have $\lim_x Q_c^\#(\widetilde U,\widetilde V)>0.56433828074$.
\end{lemma}
\begin{proof}
For each $3191\le k\le3477$ and $0\le i\le84$ form the $25$ successive
maxima of Definition~\ref{def:ang_triples} and sum the $1000$ terms of
Definition~\ref{def:ang_triple_f}. Compute $10^4s_{ki}$ as the largest
integer $m$ with $m^2 f_{ki}\le10^8$. Including unused indices, the
minimum and maximum of $10^6 f_{ki}$ are $402861,999980$, respectively,
and the integer sums are
\[
 \begin{aligned}
 \sum_{k,i}10^6 f_{ki}&=14723638678,\\
 \sum_{k,i}10^4s_{ki}&=324488715,\\
 \sum_{k,i}\lceil J s_{ki}f_{ki}P_{ik}\rceil&=273171798540101463164565.
 \end{aligned}
\]
Sum the new heights backwards from $I_k$ and the rounded first prices
forwards through $\max(0,k+l-6379)$ for $6065\le k+l\le6379+I_k$.
Include the extra term at $l\ge3180$. On each piece use the second
price of Definition~\ref{def:ang_cap_cost} before sharing. For $r\le k$
form both terms of $a^\#_{kr}$ and sum the floors in
Definition~\ref{def:ang_cost}. In units of $1/J$ the sums over the
$5547$ inner pieces and the $287$ exterior intervals are respectively
\[
 494324174224932850930346,\qquad 77629820953038235189365.
\]
There are $2959$ inner and $287$ exterior strict decreases from the
prices in Lemma~\ref{lem:ang_cap_charge}. Multiplying the square upper
endpoints of Lemma~\ref{lem:ang_charged_value} by their respective prices
and summing gives costs below $0.00244711477$ and $0.00248763752$.
Thus
\[
 \begin{aligned}
 \lim_x Q_c^\#(\widetilde U,\widetilde V)
 &>1.23402991181-0.66475687878\\
 &\qquad-0.00244711477-0.00248763752\\
 &=0.56433828074,
 \end{aligned}
\]
where the first step uses the two costs above with the bounds in
Lemma~\ref{lem:ang_charges} for the mixed term and inner square,
and the second follows by subtraction.
\end{proof}

\begin{definition}[Lengths at the terminal indices]\label{def:ang_term_l}
Use the groups of Definitions~\ref{def:pr_transfer} and~\ref{def:pr_last_groups}.
For $R:=A'+T'$ write $R_l$ for its part in interval $l$. Put
$L_0:=0.34925$ and $L_1:=0.3549$ in this calculation. Set
\[
 \ell_l:=\begin{cases}
 L_0&\text{on }T'\text{ if }\epsilon_k=1,\\
 \min(L_1,0.875-2ld-26\eta)&\text{otherwise}.
 \end{cases}
\]
Extend $T_{rs},A_{rs}$ of Definition~\ref{def:pr_outer_single} to
$3127\le r,s\le3477$ by the same formulas. Use $h_{kl},m_{kl},n_{kl}$
of Definition~\ref{def:pr_semi_cut} also at these terminal indices.
At deletion $i$ and index $l$ omit the lists of $I_{kl}$ and $J_{kl}$
in that definition and the lists of four distinct primes with lengths
at least $0.07$ and a subset of sum in $[A_{kl},1-A_{kl}]$.
Use lengths in base $m_i$. Write $O_{kl}$ for the indicator of the union.
\end{definition}

\begin{definition}[Terminal center]\label{def:ang_term_b}
With Definition~\ref{def:ang_term_l} put
\[
 \begin{aligned}
 c_l'&:=\begin{cases}0.07853&A',\\0.08143-0.58(\ell_l-L_0)&T',\end{cases}\\
 e_l&:=n_{kl}\ell_l^2+c_l'm_{kl},\qquad
 e_*:=n_{k,3189}L_0^2+0.08143m_{k,3189},\\
 a_l&:=\begin{cases}\ell_l/(\ell_l-e_l)&A',\\
 L_0^2/(\ell_l(L_0-e_*))&T',\end{cases}\\
 b_l&:=1-2a_l\ell_l+a_l^2(\ell_l-e_l)
 +\ind_{T'}(1-2a_l\ell_l)64081\cdot10^{-9}.
 \end{aligned}
\]
In Definition~\ref{def:pr_ang_center_semi} use the center
$C_i:=\sum_l a_l(1-O_{kl})L_i(\ell_l)R_l$.
For $\epsilon_k=1$ put $a_T:=L_0/(L_0-e_*)$.
\end{definition}

\begin{lemma}[A split at the terminal index]\label{lem:ang_term_place}
Use the arrays of Lemma~\ref{lem:ang_cross_rectangle} with at least
one exceptional coefficient zero for Definition~\ref{def:ang_cap_pairs}.
Against any contributing partner in the prefix, the split given by
an omitted list at $l$ in Definition~\ref{def:ang_term_l} admits the
bilinear estimate of Lemma~\ref{lem:pr_outer_groups}.
\end{lemma}
\begin{proof}
Write $A:=A_{kl}$. On $A'$ one has $k+l\ge6604$ and on $T'$ one has
$l\ge3180$. In particular $l\ge3127$. On $A'$ we have
$A\ge A_{3477,3127}>0.47828>a_*$. On $T'$ substitute the first occupied
$l$ for each $k$ in Definitions~\ref{def:pr_transfer} and~\ref{def:prime_new_lengths}.
In rows two through five the lower bounds on $A-a_*$ are respectively
$0.00799,0.00241,0.00155,0.00328$. Thus the omissions miss the
support of $Z$ up to null walls by Lemma~\ref{lem:prime_new_outer}.
Take the first witnessing subset in increasing prime order and group
it against the complement. Both groups have property S by
Lemmas~\ref{lem:pr_sw_one} and~\ref{lem:pr_last_s}. The shorter length is at
least $A-o(1)$, allowing a margin $\eta$ for localization.

For an unshifted partner use its actual index $s$ and $A\ge A_{sl}$.
The proof of Lemma~\ref{lem:pr_outer_initial} works with the actual
indices of either or both inner parents. The inner tests imply
the ordinary outer cuts. For an inner parent of retained total $t$
the low test uses $\max(t,0.239258)\le ld$ since $3127d>0.239258$.
Thus the two excesses below $0.007$ give the same bound with the
actual indices, also in the limit from below at $0.007$.
The other estimates there use only $T\ge0.5394$ and the original
tail bounds. The exponent comparisons in Lemma~\ref{lem:pr_outer_groups}
use the same interval for $T$.

For a shifted partner $k\ge3425$ and $k+l\ge6604$ on both groups.
Use the capacities of Definition~\ref{def:pr_ext_place} with
$T:=T_{kl}$ and $\gamma\ge A-\eta$. We have $0.54435<T<0.54997$ and
$d_2=\gamma-10\eta-0.300020>0.17825$ by substitution at $6604d$.
The shifted root is exceptional, so the inner exceptional coefficient
vanishes. In particular the second inner length is at most $0.08175$.
Use cutoff $0.03$. Write $u\ge v$ for the shifted pair and $S'$ for
the sum of the inner lengths at least the cutoff.
We have $S'\le0.20792$ by the inner test and $u+v\le0.2155$,
so the total is below $d_1+d_2$.

If $S'+v\le d_1=0.300020$, put $u$ in part two and the others
in part one. Otherwise there are at least two inner lengths and
$v>0.0921$. Write $q$ for the smallest inner length at the cutoff.
For $S'>0.1975$ the inner test at $\min(q,0.049)$ gives $q<0.037$.
Then $u<0.1234$, so put $u,q$ in part two. For $S'\le0.1975$ we
have $v>0.10252$, hence $u<0.10848$ by Definition~\ref{def:extra_pair}.
With at least three inner lengths put $u,q$ in part two since
$q\le0.1975/3$. Both placements leave at most
$0.20792+0.103375-0.03<d_1$. With just two in the latter case
put the larger inner length in part two, leaving at most
$0.08175+0.2155<d_1$. Remove duplicates and absent primes.
Below the cutoff use the exceptional case of Lemma~\ref{lem:pr_outer_initial}
with $kd,ld$ since $kd>0.262938$ and the assigned index bounds the
original one. Lemma~\ref{lem:pr_outer_groups} now applies as above.
\end{proof}

\begin{lemma}[Omitted center mass]\label{lem:ang_term_mass}
For each terminal $l$ the limiting list integral of the square of
$L_i(\ell_l)$ on $O_{kl}=1$ is at least $e_l$.
\end{lemma}
\begin{proof}
Write $A:=A_{kl}$, $h:=h_{kl}$ and $L:=\ell_l$. We may take $h>0$.
The proof of Lemma~\ref{lem:pr_semi_restrict} gives $n_{kl}L^2$ from two
positions and $0.05853m_{kl}$ from three on $A'$. On $T'$ use the
triple integral $D(t)$ there at $L_0$. Vary its parameter from $L_0$
to $L$ and write $z:=(t-L)/t$ at the current parameter. Then
\[
 -\partial_L D(t)=2z\log((1-z)/z)\le4/7,
\]
where the equality follows by differentiation and the bound from the
tangent at $2/9$ to the concave function on the right. The tangent has
intercept $4/7$ and negative slope since $\log(7/2)<9/7$ by the series
in Lemma~\ref{lem:pr_semi_restrict}. We have
\[
 \int_A^{1-A}\frac{\d t}{1-t}=\int_0^h\frac{\d u}{1/4-u^2}
 \le 4h/(1-4h^2),
\]
where the equality pairs the two halves and the bound uses the endpoint.
Since $h\le0.0345$, the loss from $4h\cdot0.06143$ is at most
$4h\cdot0.58(L-L_0)$. Round $4h$ down after this subtraction.

For four positions let $T_L$ be the limiting signed divisor sum,
namely $\sum_J(-1)^{|J|}(L-\sum_{i\in J}u_i)_+$ at lengths $u_i$.
First suppose a prime has length $q\in[A,1-A]$. The other lengths
$p\le v\le r$ total $t:=1-q$. This prime is unique and no pair witnesses
the band since $0.5345-0.07<0.4655$. With $x:=t-L$ we have
\[
 \begin{aligned}
 -T_L&=x-\sum_{u=p,v,r}(x-u)_++\sum_{u=p,v,r}(u-L)_+\\
 &=\max(0,\min(x,p,p+v-x,2L-t)),
 \end{aligned}
\]
where the first step expands the divisor sum. For the second, crossing
$p,v,r$ in order gives the four entries of the minimum before the
last sum. Only $r$ can exceed $L$, in which case its excess cancels
the negative value $p+v-x$.

Otherwise take pairs $p\le r$, $v\le s$ with $q:=p+r\in[A,1/2]$ and
$v+s=1-q$. All triples exceed $L$. Expanding gives
\[
 -T_L=3L-1+\sum_i(u_i-L)_+-\sum_{i<j}(L-u_i-u_j)_+.
\]
This is nondecreasing in $L$ on $[L_0,L_1]$. At most two lengths
exceed $L$ and at most two pairs are shorter than $L$, since the two
displayed pairs exceed $L$ and complementary pairs cannot both be short.
When two lengths exceed $L$ only the pair omitting both can be short.
All slopes are therefore nonnegative. Use the positive part at $L_0$
as a lower bound on $|T_L|$.

For a strip $q\in[a,b]$ take bins $[p,P],[v,V]$ of width $e:=0.001$
with lower endpoints in $e\mathbb Z$ at least $0.07$, now denoting
lengths by their bins. In the first case put $z:=1-b$, $Z:=1-a$.
Require $3P\le z$, $P\le v$, $P+2V\le z$ and set
\[
 \begin{aligned}
 H&:=(\min(z-L_1,p,p+v-Z+L_0,2L_0-Z))_+,\\
 D&:=bPV(Z-p-v).
 \end{aligned}
\]
In the second case require $2P\le a$, $2V\le1-b$. Put
\[
 \begin{aligned}
 r&:=a-P,\quad R:=b-p,\quad s:=1-b-V,\quad S:=1-a-v,\\
 H&:=(3L_0-1+(r-L_0)_++(s-L_0)_+\\
 &\qquad -(L_0-p-v)_+-(L_0-p-s)_+-(L_0-r-v)_+)_+,\\
 D&:=nPRVS.
 \end{aligned}
\]
Here $n$ is one plus the number of the intervals $[p+v,P+V]$,
$[p+s,P+S]$ meeting $[0.4655,0.5345]$ in positive length. Each other
partition must use one of these two sums. Thus weighting by $1/n$
counts each list at most once off null walls. The two larger positions
total at least $1/2$, so their pair contributes no subtraction.

In each case sum $\lfloor10^{14}e^2H^2/D\rfloor$ over the indicated bins.
For each fixed $q$ in the strip the integer divided by $10^{14}$ bounds
the integral from below, since $H\le|T_L|$ and $D$ bounds the product
of lengths times the multiplicity. The ordered unit slice in $q,p,v$
has Jacobian one. For $i=0,\ldots,68$ put $a:=1/2-(i+1)/2000$ and
$b:=a+1/2000$. Add the first sums on $[a,b]$ and $[1-b,1-a]$ and the
second sum on $[a,b]$. The minimum of the $69$ integers is
$8008942509101$ at $i=68$, exceeding $0.08\cdot10^{14}$.
Integrating the paired bound from $A$ to $1/2$ includes any partial
strip and gives at least $0.08h\ge0.020m_{kl}$. Adding the three
disjoint contributions proves the lemma.
\end{proof}

\begin{lemma}[Transfer with a rescaled center]\label{lem:ang_term_transfer}
For $\epsilon_k=1$ and the arrays of Lemma~\ref{lem:ang_term_place},
replace $L$ by $a_TL$ in $H$ of Definition~\ref{def:pr_transfer_cross}.
The bound of Lemma~\ref{lem:pr_transfer_cost} holds with coefficients
$0.02106,0.00126$ on the two squared norms, respectively.
\end{lemma}
\begin{proof}
By $m_{kl}\le0.138$ and $n_{kl}<0.139$ we have $1\le a_T<1.1$.
Use the weights $w_t$, block counts $n_t$ and bounds $v_t$ of
Lemmas~\ref{lem:pr_transfer_cost} and~\ref{lem:pr_transferred_lists}. Put
\[
 (b_t')_{t=1}^7:=10^{-4}(6510,2255,3850,671,2255,1419,4367).
\]
On each merged list $|H|\le4.5b_t'\sqrt M$. At one block use
$0<1-a_T L_0\le0.651$. Otherwise use Cauchy--Schwarz on the unmarked
components as in Lemma~\ref{lem:pr_transfer_cost}. Each singleton belongs
to $[0.19,0.205]$ up to $o(1)$ by the pair cutoff on $S_0$.
Substituting in $L=L_0-\sum_{\rm singleton}(L_0-u_i)$ gives the
stated factors for at most three singletons. For five use $L=1-4L_0$
in the limit.

Keep the odd actual squares and the reversed even means of
Lemma~\ref{lem:pr_transfer_cost}, costing at most $0.02005253625$ on the
first norm squared. At even counts use the remaining actual square
with the cross term. At evaluated retained values $x,y$ we have
\[
 -Mx^2-2Hxy\le (4.5b_t')^2y^2
\]
by completing the square, including $M=0$ since then $H=0$.
At odd counts the cross term is at most $4.5v_tb_t'(x^2+y^2)$.
The subtracted cross means vanish by disjointness. Put
\[
 B:=\frac{64498}{24\cdot10^9}\sum_{n_t\ {\rm odd}}4.5w_tv_tb_t',\qquad
 C:=\frac{64498}{24\cdot10^9}\sum_{n_t\ {\rm even}}w_t(4.5b_t')^2.
\]
By the actual square bound on $S_0$ in Lemma~\ref{lem:pr_transfer_cost}
the two coefficients are at most $0.02005253625+B$ and $B+C$.
Their values are $0.0210533742903$ and $0.001256142927042675$,
respectively, by substitution.
\end{proof}

\begin{definition}[Prices with the terminal center]\label{def:ang_term_cost}
Start with Definition~\ref{def:ang_triple_price}. On $A',T'$ take
\[
 D_l:=10^{-8}\lceil10^8D'_{Aj}b_l/0.65077\rceil
 +0.00126\epsilon_k\ind_{T'}
\]
in place of Definition~\ref{def:angular_two_groups}. On $X^\dagger$
replace the surcharge $0.03$ by $0.02106$ in
Definition~\ref{def:ang_prime_second}. For the exterior multipliers put
\[
 a^{\rm t}_{kr}:=a^{(1),\#}_{kr}+
 \beta(\widehat\chi_{kr}-[c_j n_{kr}]_8+\delta_{kr}^+-\rho_{kr})
\]
where Definitions~\ref{def:pr_semi_cut} and~\ref{def:pr_semi_prices} give
$c_j,n_{kr},\rho_{kr}$. Retain both singleton deductions of
Definition~\ref{def:ang_triple_price}. Recompute $y_{kr}$ in
Definition~\ref{def:ang_cost}. Denote the new prices by $C_U^{\rm t}$
and $C_V^{\rm t}$ and the new form by $Q_c^{\rm t}$.
\end{definition}

\begin{lemma}[Terminal bound]\label{lem:ang_term_second}
Use the arrays of Lemma~\ref{lem:ang_term_place}. Then
Lemma~\ref{lem:ang_prime_second} holds with the new prices on the
terminal and transferred intervals of Definition~\ref{def:ang_term_cost}
and with exterior coefficient
\[
 \beta(\widehat\chi_{kr}-[c_j n_{kr}]_8+\delta_{kr}^+-\rho_{kr}).
\]
\end{lemma}
\begin{proof}
Use Definition~\ref{def:ang_term_b} in Lemma~\ref{lem:pr_ang_center_step}.
The full center means still obey Lemma~\ref{lem:prime_new_means}
since $\ell_l\le0.3549$ and $\ell_l\le0.875-2ld-26\eta$.
For terms containing a center omission apply Lemma~\ref{lem:ang_term_place}
with localization as in Lemma~\ref{lem:pr_semi_restrict}, including on
intersections of omissions. Center factors have the finite divisor
expansion in Lemma~\ref{lem:ang_prime_second}.

For an unmarked projection group its divisors by the selected list
positions as in Lemma~\ref{lem:pr_remove_factor}. With selected lengths
$d_1,d_2$ in the two divisors and unselected second length $s$,
the harmonic quotient there uses $H(y-s-d_2)$, $H(Z-s-d_1-d_2)$
and $H(Z-s-d_2)$, where $Z$ denotes the projection length.
The normalized denominator is bounded away from zero by $Z-y\ge0.0001$
from Lemma~\ref{lem:prime_new_outer}. For the split component include
$f$ on the second divisor. Its prime lengths are bounded below by the
initial cutoff, and at most one prime lies in the selected bins since
these start at or above $y/2$. Partial summation on the remaining
positions as in Lemma~\ref{lem:pr_harmonic} gives the weak limit, using
the product of harmonic measures divided by the factorial of the
number of remaining positions. Coincidences cost $o(1)$, the nonempty
products give zero mass to bin and length boundaries, and the empty
product is kept separately. The first normalized numerator vanishes
in the limit at the moving upper endpoint. Thus the compactness argument
of Lemma~\ref{lem:pr_remove_factor} gives uniform convergence on each piece.
The rough second moment in Lemma~\ref{lem:prime_list} now gives the
matched means by approximation. In particular the center stays orthogonal
to the exterior vector at each level, up to $o(1)$.

On the exterior use the semiprime integral of Lemma~\ref{lem:pr_semi_restrict}
for the common omission in Lemma~\ref{lem:pr_ang_semi_restrict}.
It saves $[c_j n_{kr}]_8$ and leaves the nested differences unchanged.
In the sum with Lemma~\ref{lem:pr_slot_pay} use also the tests of
Lemma~\ref{lem:pr_extra_lists}. Their supports miss $Z_0,T^+$ and the
previous exterior omissions on the same components. A nonempty band
requires an unshifted index $r$ since $k+r\ge6850$ for $r\ge3425$.
Against an unshifted partner use Lemma~\ref{lem:pr_outer_groups}, allowing
index $3191$ for a center partner. Against a shifted exterior partner
use Lemma~\ref{lem:ang_pair_groups} with its original index and the
unshifted index $r$ for all $k$, including $k\ge3460$. These estimates
also apply on intersections with the center omissions. Hence the
componentwise squares and list integrals in Lemma~\ref{lem:pr_extra_lists}
give the same $\rho_{kr}$ with these arrays. The center has zero
pairing with the tests by disjointness of retained intervals.

The center square now costs $a_l^2(\ell_l-e_l)$ before the common
normalization by Lemma~\ref{lem:ang_term_mass}. At primes its multiplier
is $a_l\ell_l$, constant on $T'$. We have $2a_l\ell_l<1$ by substitution
of $L_0\le\ell_l\le L_1$, $m_{kl}\le0.138$ and $n_{kl}<0.139$.
Thus the pure $R$ terms in Lemma~\ref{lem:ang_prime_second} give
$1-2a_l\ell_l$ on $A'$ and at most
$(1-2a_l\ell_l)(1+64081\cdot10^{-9})$ on $T'$ by the same prime
majorant. Adding the center gives $b_l$. For $\epsilon_k=1$, $A'$ is
empty and the center equals $a_T L_i(L_0)T'$ on the required support
up to boundary errors. Apply Lemma~\ref{lem:ang_term_transfer}.
The other products of $R$ with the mixed groups have index sum at most $6368$ and
vanish up to $o(1)$ by disjointness. All remaining terms in the
second square are unchanged.
\end{proof}

\begin{lemma}[Charges with the terminal center]\label{lem:ang_term_charge}
We have $0\le C_U^{\rm t}\le C_U^\#$, $0\le C_V^{\rm t}\le C_V^\#$ and
\[
 \begin{aligned}
 Q_\pi(U,V)&\ge Q_c^{\rm t}(U,V)-0.00000206777+o(1),\\
 \lim_x Q_c^{\rm t}(\widetilde U,\widetilde V)&>0.56434061276.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
For $3332\le k\le3477$ enumerate $3127\le l\le3189$ with $k+l\ge6604$
or $l\ge3180$, treating the transferred intervals separately.
The counts on $A',T',X^\dagger$ are $1431,1306,154$, respectively.
The sums of $10^8D_l$ including surcharges on these three groups are
$329100719120,668376653862,21316663774$, respectively. Each $D_l$
decreases weakly by rational comparison. Neither sharing rule applies.
Subtract $\lceil\omega_k\lceil JD_l/\beta\rceil\rceil$ with the old
price and add it with the new one on every piece of the interval.
For $3191\le r\le k\le3477$ the sums of $10^8[c_jn_{kr}]_8$ and
$10^8\rho_{kr}$ are $6952696405$ and $15290230555$, respectively.
Substitution gives $0<a^{\rm t}_{kr}\le a^\#_{kr}$ throughout.

Thus both price bounds hold by Definition~\ref{def:ang_cost}.
Use Lemma~\ref{lem:ang_term_second} in the rectangular comparison in
Lemma~\ref{lem:ang_triple_prime}. The new multipliers still give
$\sum_{k\ge r}\omega_k y_{kr}=1$ and the original price limits still
apply to the exceptional terms. This proves the prime bound.

Summing in units of $1/J$ as in Lemma~\ref{lem:ang_triple_charge}
gives respectively
\[
 493103225520053118152681,\qquad 77629680510686902424999,
\]
with strict decreases on $911$ inner pieces and $141$ exterior intervals.
The corresponding upper products of Lemma~\ref{lem:ang_charged_value}
sum to less than $0.00244487733$ and $0.00248754294$ respectively. Hence
\[
 \begin{aligned}
 \lim_x Q_c^{\rm t}(\widetilde U,\widetilde V)
 &>1.23402991181-0.66475687878\\
 &\qquad-0.00244487733-0.00248754294\\
 &=0.56434061276,
 \end{aligned}
\]
where the first step uses the two costs with the mixed and inner square
bounds of Lemma~\ref{lem:ang_charges}, and the second is subtraction.
\end{proof}

\begin{definition}[Restrictions for two further ranges]\label{def:ang_final_pairs}
Keep both exceptional sets of Definition~\ref{def:ang_cap_pairs} and the
same conditions on total length. Add inner roots with $w>0.08161$ and
ordinary outer roots with two lengths $u\ge v$ satisfying either
\[
 0.09961<v\le u\le0.10078\qquad\text{or}\qquad
 u\ge0.10650,\quad 0.2027<u+v\le0.202875.
\]
Require at most one root in the enlarged sets.
\end{definition}

\begin{lemma}[Two further bilinear ranges]\label{lem:ang_final_range}
On pairs of Definition~\ref{def:ang_final_pairs}, with $T:=A\eta$,
Lemma~\ref{lem:pr_short_bilinear} holds down to $4T-1.702865$ for
$526629\le A\le532729$ and down to $4T-1.702875$ for $A=532985$.
\end{lemma}
\begin{proof}
Above $a_\natural(T)$ use Lemma~\ref{lem:pr_short_bilinear}.
On the two remaining ranges use Definition~\ref{def:pr_short_cap} with
$d_1:=0.297125,0.297110$, respectively. In the first range
$d_2\ge0.10652575$ and $d_2+d_3=0.20287475$. In the second
$d_2\ge0.13195475$ and $d_2+d_3=0.20288975$.

For the second lift above total $0.4999$ use $I,S,y_0$ and the union
in Lemma~\ref{lem:ang_cap_place}. Leave all unassigned lengths in part one.
With at most three lengths the third largest, if present, is at most
$0.103375$ by Lemma~\ref{lem:outer_two}, so fits in part two.
In part one two lengths use at most $2(0.14825)<d_1$.

With at least three inner lengths and none fitting in part three,
put all but the smallest inner length in part two as in
Lemma~\ref{lem:ang_cap_place}. Otherwise put the smallest in part three.
For four, put the middle two in part two since their sum is at most
$2(0.1975-0.043375)/3=0.10275$. This leaves at most
$0.2155+0.1975-3(0.043375)$ in part one. For three, if the largest
fits in part two, put it there, leaving at most $0.2155+(0.1975-0.043375)/2$.
If it exceeds $d_2$, put both smaller inner lengths in part three
since $I<d_2+d_3$. With at least two outer lengths put the smallest
of them in part two by the bound $0.103375$. This leaves at most
$0.2155+0.11075-0.043375$ in part one. Otherwise only two lengths remain.

Suppose there are at least three outer and at most two inner lengths.
For two inner lengths $t\ge w>d_3$ the placement in
Lemma~\ref{lem:ang_cap_place} still applies. Indeed $t<I-d_3<d_2$,
and for an exceptional outer root $S+w\le0.2155+0.08161\le d_1$.
For an ordinary outer root the same alternatives leave at most
$0.1975/2+0.2-0.043375$ or $I+S/3$ in part one.

Otherwise write $t\ge w$ for the inner lengths, padding with zeros,
and put $w$ in part three. For three outer lengths put the largest in
part two if it fits, leaving at most $0.14825+2(0.2155)/3$.
In the other cases put the two smallest outer lengths together in part
two if possible, leaving at most $0.14825+0.2155-2(0.043375)$.
If this fails then $S>2d_2>0.213$, since for three the largest exceeds
$d_2$. Thus the outer root is exceptional by Lemma~\ref{lem:ordinary_outer},
$d_2<0.10775$ and $d_3>0.0949$.
Let $z$ be the smallest outer length and $L$ the second largest of three
or the largest of four. Then $z+L>d_2$ and
\[
 0.053262875<L\le0.085375<d_3,\qquad z\le0.054488.
\]
Indeed for three use $z\le(S-d_2)/2$ and $L<S-d_2-y_0$.
For four use $z\le S/4$ and $L\le S-3y_0$.
Put $L$ in part two if $t+S-L\le d_1$. Otherwise
$t>0.297110-0.2155+0.053262875=0.134872875$. The inner root is
nonexceptional. We have
\[
 w\le\max(0.04741,0.18544-t,(0.28888-t)/3)<0.05134,
\]
where the first step follows from Definition~\ref{def:cross_exception}
and the second from the lower bound on $t$. Put $z,w$ in part two
since $0.054488+0.05134<d_2$, and $L$ in part three. This leaves
less than $0.14825+0.2155-d_2$ in part one.

For two lengths $t\ge w$ and $u\ge v$ from the respective parents,
use Lemma~\ref{lem:ang_cap_place} when $w\le d_3$ or $v\le d_3$,
since $v\le0.103375$. Otherwise $t<I-d_3<d_2$. If $w\le0.08161$,
put $t$ in part two since $S+w\le d_1$. In the remaining case the
outer root is ordinary. If $u>d_2$ then $u>0.10650$ and
$0.2027<d_2+d_3<S\le0.202875$, excluded by Definition~\ref{def:ang_final_pairs}.
If $v>0.09961$, then $u<0.10039$ for $S\le0.2$, and
$u\le0.3-2v<0.10078$ otherwise by the ordinary cutoff in
Lemma~\ref{lem:ang_cap_place}. This too is excluded. Put $u$ in part
two since $I+v\le0.1975+0.09961\le d_1$.

Remove absent primes. The insertion of Lemma~\ref{lem:pr_tag_insert}
and greedy filling of Lemma~\ref{lem:pr_short_pack} apply since
$\theta-d_4=0.49999975$. Keep both gaps in Definition~\ref{def:pr_short_div}.
For that definition and Definition~\ref{def:apply_range} put $D:=t(B_1)/\eta$.
In Lemma~\ref{lem:apply_margin} retain the ranges of $B,C,E$. The new ranges
for $(D,Z)$ in the two cases are respectively
\[
 [297123,297125]\times[-375,0],\qquad [297108,297110]\times[-385,0].
\]
Take $\rho,\omega$ from the eighth moment calculation in
Lemma~\ref{lem:ang_cap_bilinear}. In units of $\eta$ the minimum of
$p-h-u$ and the four minima of $\gamma+\delta-3\lambda/2-h-u+\omega$
give the two rows
\[
 \begin{gathered}
 (3/4,1162905/32,12699/128,8638437499/400000,294565/96),\\
 (23/4,1161005/32,5879/128,8410637499/400000,92139/32).
 \end{gathered}
\]
For each branch substitute the lower endpoint of each variable with
positive coefficient and the upper endpoint for negative coefficient.
The same substitutions give $0.4036<\sigma<0.4295$, $h<0.066$,
$2\theta-\sigma<0.650$ and $l>0.1410$ up to scale errors.
Thus Lemma~\ref{lem:ang_cap_gain} in the proof of Lemma~\ref{lem:apply_completion_average}
gives the saving $7\eta/10$ since the smallest margin is $3\eta/4$
and $\epsilon_0=10^{-5}\eta$. The proof of Lemma~\ref{lem:apply_save},
the small moduli and the transfer in Lemma~\ref{lem:pr_short_bilinear}
now give the assertion.
\end{proof}

\begin{definition}[Reuse of earlier layers]\label{def:ang_final_layers}
Start with Definition~\ref{def:ang_term_cost}. Use the partition of
Definition~\ref{def:ang_final_pairs} in Lemma~\ref{lem:ang_cross_rectangle}.
In this rectangular comparison put $\nu(i):=i-\ind_{i\ge10}$ for
$0\le i\le84$. Keep $I_k$ of Definition~\ref{def:pr_additional_layers} and
$s_{ki},H^\#_{ki}$ of Definition~\ref{def:ang_triple_height}.
In the first square use $E'_{\nu(i)}$ for $E'_i$ and
$M'_{\nu(i)}\ind_{i\ne10}$ for $M'_i$. In $a^{(1),\#}_{kr}$ of
Definition~\ref{def:ang_triple_price} replace the ceiling by
\[
 \lceil J s_{ki} f_{k,\nu(i)}P_{\nu(i),r}\rceil.
\]
Denote the resulting total multiplier in Definition~\ref{def:ang_term_cost}
by $a^{\rm f}_{kr}$.

In the second square on $\mathcal I_k$ use $G_{\nu(i),j}$ at price
$D^\star_{\nu(i),j}$ with $i:=\nu_l$ of Definition~\ref{def:pr_sharing}.
For $s:=k+l=6449$ and $l\le3179$ use $G_{69,j}$ at price $D^\star_{69,j}$
on the whole interval before sharing. Include its second square term
in $X^+$ of Definition~\ref{def:pr_slot_share}.

For $s=6467$, $l\le3179$ and $u$ of Definition~\ref{def:ang_cap_early}
with $e_{174}<u-(l-1)d\le e_{181}$, allow also the price of row $6465$
with its coefficients and the restriction of Definition~\ref{def:pr_inside_tests}
at $c=172$, $a:=0.429066$, $b:=1-2a$. Here $e_h:=T_h^+-s_hd$
as in Definition~\ref{def:pr_inside_cut}. Include this choice in the minimum
of Definition~\ref{def:ang_cap_cost}. Recompute the fractions and combined
prices in Definitions~\ref{def:pr_sharing}, \ref{def:pr_overlap} and~\ref{def:pr_overlap_weights}.
\end{definition}

\begin{lemma}[Bounds for the earlier layers]\label{lem:ang_final_layers}
For the arrays of Lemma~\ref{lem:ang_cross_rectangle} with the partition
of Definition~\ref{def:ang_final_pairs} and at least one exceptional
coefficient zero, both prefix square estimates hold with the replacements
and prices of Definition~\ref{def:ang_final_layers}.
\end{lemma}
\begin{proof}
Use $T_i$ of Definitions~\ref{def:dist_levels} and~\ref{def:pr_additional_layers}.
For $10\le i\le84$ put $a:=a'_{i-1}$ and $b:=1-2a$.
Here $0.526629\le T_i\le0.532729$ and
\[
 a-(4T_i-1.702865)=376\eta-4(T_i-T_{i-1})\ge44\eta,
\]
where the first step follows from Definition~\ref{def:pr_shift_test} and
the second from $T_i-T_{i-1}\le83\eta$.
Thus Lemma~\ref{lem:ang_final_range} gives the bilinear estimate at the
new target $T_i$ with the earlier cutoff. In Lemma~\ref{lem:pr_shift_replace}
keep all tests at this $a,b$. Through $i=69$ the smooth estimates of
Lemma~\ref{lem:dist_ordinary} apply since $a\le a'_i\le a_i$.
For $70\le i\le84$ the two smooth margins there increase on decreasing
$a$ at fixed $T_i$. This proves the replacement by $E'_{i-1}$.

In the differences of Lemma~\ref{lem:prime_first} the term at $10$
vanishes. From $11$ onwards each difference is the preceding original
one. Hence Lemma~\ref{lem:pr_shift_mass} gives the indicated masses.
On $S_0$ all these later differences vanish since $a'_9=0.403699>a_0$.
The signed correction through $9$ and its bound with $H^\#_{k9}$ are
unchanged. After summation by parts the coefficient at $i$ is still
$s_{ki}(H_i-H_{i+1})$. Apply the proof of Lemma~\ref{lem:ang_triple_split}
at $\nu(i)$ before rounding as in Lemma~\ref{lem:ang_triple_prime}.
This gives the stated first price, including at the repeated index.

For $10\le i\le70$ apply the proof of Lemma~\ref{lem:pr_layer_valid}
with the keys at $i-1$, $z:=0.255$ and target $T_i$. We have $2b>0.28$
and $1-a-z-(2(T_i+5\eta)-0.75+30\eta)\ge8331\eta$ by taking $i=70$.
The three-factor allowance through $69$ follows as above. At $70$ use
Lemma~\ref{lem:pr_row_cubic} at $s=6449$, $T_{70}=0.531575$ and $\iota=0$,
since $m-(3a-1)/2=159359\eta/14$. All keys and retained supports remain
those at the source. Thus the diagonal bound of Lemma~\ref{lem:pr_layer_costs}
is unchanged. The layer at $6449$ satisfies the same slot conditions as
the earlier layers in Lemma~\ref{lem:pr_slot_three}. The denominator there
is at least $K+\Delta^+$ by Lemma~\ref{lem:pr_slot_bound}.

On the additional pieces at $6467$ we have $kd+u\le6466d+e_{181}$,
with ceiling $T:=0.532985$ on the $\eta$ grid. Use
Lemma~\ref{lem:ang_final_range} at $a_0:=0.429065$. In the last case of
Lemma~\ref{lem:ang_cap_early} keep $z:=0.255$, $z':=0.25$, $\iota:=1$.
Here $M=1005206\eta/7$ and the three margins there are
$(1,4939,13/7)\eta$. We have $a+z-b=0.542198<1-a$, $z<2b$,
$a/2<z'$ and $r_{6465}-b<z'$. Hence the ordered two-mark and singleton
arguments there still apply. Since $a<0.429176$ the restriction only
removes composites from the source, so its square has at most the
source price. The pieces lie outside both overlaps since $6379+I_k\le6463$.

The changed layer and row terms have $l\le3179$ in the second square.
Their supports remain disjoint by interval, and no new term enters a
merged product since $3179+3189<6449$. The terminal bounds and exterior
deductions of Lemma~\ref{lem:ang_term_second} therefore apply. On each
overlap the two squares use the same revised fraction and its complement,
so the combined price follows by minimizing $Bu^2+D(1-u)^2$ as in
Lemma~\ref{lem:ang_triple_prime}.
\end{proof}

\begin{lemma}[Masses for the enlarged sets]\label{lem:ang_final_mass}
Use Definition~\ref{def:ang_final_pairs} in Definition~\ref{def:ang_cross_arrays}.
Take $a_U:=0.16322$ and $a_V:=0.19922$ in $W_{Cj}$ of
Definition~\ref{def:ang_retained_prices} only. Keep the original $B_{Cj},G_j$.
In Lemma~\ref{lem:ang_cross_mass} the bounds in billionths for
$W_U,W_V,B_U,B_V,G$, in that order, may be taken as
\[
 202.061,\qquad839.699,\qquad4.421,\qquad21.063,\qquad5.909.
\]
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:ang_shift_price} the preserved inner pair has sum above
$0.16322$ and the preserved outer primes above $0.040625$ have sum at
least $0.19922$. The restrictions on additional primes still follow since
$0.16322+0.0465>0.1975$ and $0.19922+0.0405>0.2155$. No additional root
is shifted, so $G_j$ retains the value $0.1995$ for $a_V$.

In Lemma~\ref{lem:ang_cross_family} use $l\ge653$ in the first range of
Definition~\ref{def:cross_pairs}, since $8000(0.08161)=652.88$.
Take $797\le h,j\le807$ in the first range of Definition~\ref{def:extra_bin}
to cover $0.09961<v\le u\le0.10078$. In the other new range
$v>0.2027-0.14825=0.05445$, so both bins exceed $57+4(83)$.
Their sum $m$ lies in $[1622,1624]$ and the larger bin is at least
$852>849\ge\max(805,2m-2399)$. Thus both orders belong to
$\mathcal P_0$ of Definition~\ref{def:outer_lengths}. As in
Lemma~\ref{lem:ang_cap_mass} they occur in $D_p^-$ and survive subtraction
of $R_p(Y)$. In both new ranges the full total exceeds $X$ by the
finer inner test since $0.19922>0.1975$. The failure sums are unchanged.

The two ordered counts for $R_p(X)$ are $275(276)/2=37950$ and $13512$.
For $R_p^*$ the count is $11^2+2(5^2)=171$. Divide by two before summation.
In the cells of Lemma~\ref{lem:ang_cross_mass} the sums of absolute
coefficients per entry for these two series are below $0.198159$ and
$0.000712$. The outer exceptional series including both additions has
bound $0.202991$. The allowance $0.215$ of Lemma~\ref{lem:ang_separate}
suffices. Use the same frequency bound since $X-1306/8000<0.100$ and
$Y-1594/8000<0.0874$.

On the panels of Lemma~\ref{lem:ang_cross_mass} the unweighted outer
sum including $0.01$ for the error is less than $3128.28$ in billionths.
For $F_V^2,F_U^2,(F_V-F_U)^2$ the inner sums in the same units are bounded by
\[
 \begin{array}{c|rrr}
 W_{Uj}&57.113&201.710&134.503\\
 B_{Uj}&2.192&4.410&2.625
 \end{array}
\]
and for $F_V^2$ the outer bounds with $W_{Vj},B_{Vj},G_j$ are
$837.181,20.999,5.890$. Add $0.01$ times the respective weight maxima
$0.63,0.40,0.022,0.027,0.067$ in the order of the statement. Multiply
the inner rows by the second row in the proof of
Lemma~\ref{lem:ang_updated_masses} scaled by $10^{-10}$ and the outer
entries by $1.00300225$. This gives the stated bounds.
\end{proof}

\begin{definition}[Direct choice of the prefix weights]\label{def:ang_final_cost}
In Definition~\ref{def:ang_cost} take $a^{\rm f}_{kr}$ and the combined
prices of Definition~\ref{def:ang_final_layers}. Replace $\omega_k$ by
$\omega'_k:=10^{-10}w_k$ in both prices and in $y_{kr}$, keeping
$N_*,\beta$ and the heights unchanged. Write $y'_{kr}$ for the new
coefficient, $C_U^{\rm f},C_V^{\rm f}$ for the new prices and $Q_c^{\rm f}$
for the resulting form of Definition~\ref{def:ang_prime_charged}.
For $k$ increasing from $3191$ to $3477$ the integers $w_k$ are
\begin{gather*}
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 458455058367,\\
483656878122,\quad 416786323011,\quad 387335737464,\quad 382801801828,\quad 424389008532,\\
418056469286,\quad 435606245906,\quad 467737064035,\quad 464353271213,\quad 483065176038,\\
478682064206,\quad 483796978072,\quad 494528838983,\quad 466101008662,\quad 453573841451,\\
430393497650,\quad 424667648550,\quad 411442938262,\quad 397376257295,\quad 378543527372,\\
368802506514,\quad 352059894984,\quad 336806214934,\quad 319383021713,\quad 307117265036,\\
295046741655,\quad 275784109211,\quad 264215757549,\quad 255524570916,\quad 236566375861,\\
228334717869,\quad 217266970875,\quad 207831784877,\quad 191856444894,\quad 187768504728,\\
177318112788,\quad 161149030428,\quad 167547897614,\quad 151112252521,\quad 142301514555,\\
140464888161,\quad 126906555510,\quad 127162011644,\quad 116579646635,\quad 110151522454,\\
109664311932,\quad 101050026918,\quad 93127007139,\quad 177140013459,\quad 80149297977,\\
94945725579,\quad 83612510984,\quad 75728263145,\quad 71866983058,\quad 81939707657,\\
68920881861,\quad 62381355653,\quad 63136009425,\quad 28790742317,\quad 67145079275,\\
100302727261,\quad 108834433962,\quad 135210422079,\quad 232721349598,\quad 179085391347,\\
166319096883,\quad 0,\quad 5764613331,\quad 5890791272,\quad 72187328498,\\
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 58207605176,\quad 13207891992,\quad 0,\quad 19340132021,\\
11796216433,\quad 10420046050,\quad 9775687837,\quad 8173421873,\quad 9263448406,\\
0,\quad 0,\quad 9892599758,\quad 5847290929,\quad 5950157482,\\
4831698309,\quad 4597660401,\quad 1960731557,\quad 3501617062,\quad 4182026546,\\
3804130643,\quad 3569546014,\quad 3550268307,\quad 3101978574,\quad 5146946809,\\
0,\quad 574127745,\quad 2498235219,\quad 2429934773,\quad 2372453028,\\
2405020565,\quad 2124316669,\quad 1076639376,\quad 1892375528,\quad 1921845404,\\
1852962314,\quad 1811797518,\quad 1777944099,\quad 1623987901,\quad 1699405795,\\
831869100,\quad 1478990702,\quad 1416916674,\quad 1374601838,\quad 1361317348,\\
8760958989,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 6441705647,\quad 598225322,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 5003094827,\\
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 4156861272,\quad 1243875876,\quad 1251882435,\quad 1003449634,\\
378203618,\quad 222379027,\quad 0,\quad 0,\quad 65556985,\\
628038362,\quad 5518,\quad 5474,\quad 0,\quad 0,\\
0,\quad 2832902440,\quad 595235365,\quad 679393552,\quad 400922888,\\
88235287,\quad 0,\quad 0,\quad 0,\quad 1732495888,\\
525264807,\quad 543357162,\quad 535369354,\quad 530005170,\quad 522395239,\\
268686470,\quad 0,\quad 15582617,\quad 353842402,\quad 346519048,\\
337721302,\quad 327767986,\quad 304169167,\quad 361675330,\quad 308647693,\\
313653360,\quad 301309221,\quad 269208186,\quad 307252151,\quad 277452934,\\
279511943,\quad 2380778188,\quad 0,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 65645078,\quad 149629507,\quad 167468181,\quad 172249069,\\
139160893,\quad 171715729,\quad 132741839,\quad 144097186,\quad 148712461,\\
100181643,\quad 159021692,\quad 133132840,\quad 192421863,\quad 136308787,\\
114313993,\quad 152672558,\quad 129638722,\quad 129772702,\quad 116201001,\\
135208312,\quad 123588651,\quad 124166355,\quad 118442421,\quad 119869658,\\
118726672,\quad 115477726,\quad 721497102,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 11203410,\\
89460874,\quad 89944206,\quad 89769720,\quad 88574145,\quad 84249798,\\
90205957,\quad 84567063,\quad 74498439,\quad 100264700,\quad 82118510,\\
84422474,\quad 87162879,\quad 85043326,\quad 85613802,\quad 86264050,\\
85292118,\quad 85639531,\quad 87103851,\quad 93745671,\quad 78903109,\\
88121020,\quad 88522573,\quad 92487122,\quad 87670958,\quad 91487425,\\
96998846,\quad 89528677,\quad 95210844,\quad 96964751,\quad 98187431,\\
96177798,\quad 59303763.
\end{gather*}
\end{definition}

\begin{lemma}[Charges with the new prefix weights]\label{lem:ang_final_charge}
We have $0\le C_U^{\rm f}\le C_U$, $0\le C_V^{\rm f}\le C_V$ and
\[
 \begin{aligned}
 Q_\pi(U,V)&\ge Q_c^{\rm f}(U,V)-0.00000211005+o(1),\\
 \lim_x Q_c^{\rm f}(\widetilde U,\widetilde V)&>0.56434453130.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
For $3191\le r\le k\le3477$ substitution in
Definition~\ref{def:ang_final_layers} gives $0<a^{\rm f}_{kr}<1.9$
by rational comparison. Of the nonnegative $w_k$ exactly $211$ are
positive. Their sum is $17257518232234$ and $w_{3477}=59303763$, so
$J\omega'_{3477}>2$. In particular all denominators are positive.
For each $r$ put $S_r:=\sum_{k\ge r}\omega'_k/a^{\rm f}_{kr}$. We have
\[
 \sum_{k\ge r}\omega'_k y'_{kr}=1,\qquad
 \sum_{k\ge r}\omega'_k a^{\rm f}_{kr}(y'_{kr})^2=1/S_r\le C_V^{\rm f}(r),
\]
where the two equalities follow from $y'_{kr}=1/(a^{\rm f}_{kr}S_r)$
and the inequality follows by rounding down each denominator summand
and rounding the reciprocal up in Definition~\ref{def:ang_cost}.
Thus multiplying the prefix bounds of Lemma~\ref{lem:ang_final_layers}
by $\omega'_k$ and summing recovers the entire mixed coefficient in
Lemma~\ref{lem:ang_cross_rectangle}. The inner price rounds up separately
for each $k$. No ordering of the $\omega'_k$ is needed.

For the numerical comparison use the grid of Lemma~\ref{lem:ang_charges}.
For each $k$ form the first price by summing the ceilings through
$\max(0,k+l-6379)$ when the first square occurs. In the second square
use $\lceil JD/\beta\rceil$ for the selected price $D$. At $6467$ the
additional choice changes $128$ pieces with $3288\le k\le3415$ and
$l=6467-k$. Indeed $s_{174}=6475$, $s_{181}=6528$ and the two cuts occur
together through $3477+6466-6528=3415$. On these pieces the previous
minimum is attained at $h=172$ by comparison of the row prices.
Where both squares occur take the ceiling of the product of the two
integer prices divided by their sum. With the original $\omega_k$ and
the revised multipliers the sums of the inner and exterior prices in
units of $1/J$ are respectively
\[
 492422411868189953073917,\qquad 77629185217629408844896.
\]
Repeat the two sums of Definition~\ref{def:ang_cost} with $\omega'_k$.
The $5547$ inner prices and the $287$ exterior prices in these units
now sum respectively to
\[
 497805462807129483974855,\qquad 75325384517309563424986.
\]
Comparing the integers piece by piece with Definition~\ref{def:ang_cost}
gives strict decreases on all $2959$ positive inner prices and all $287$
exterior prices. The zero prices stay zero. In particular the original
limits of Definition~\ref{def:ang_icap} still apply.

Apply Lemma~\ref{lem:ang_cross_complete} with the new rectangular bound.
The disjointness in Lemmas~\ref{lem:ang_exceptional_gram} and~\ref{lem:ang_prime_sign}
holds since $0.19922>0.1975$. In Lemma~\ref{lem:ang_shift_price} charge
at most $C_V(i(r))$ on a shifted root since
$C_V^{\rm f}(i(r))-C_V^{\rm f}(r)\le C_V(i(r))$. Put
$H:=1.469+10^{-9}\sqrt{64498\cdot8899}$. In the proof of
Lemma~\ref{lem:ang_cap_prime} the additional cost beyond $11.87$
billionths is bounded in billionths by
\[
 \begin{aligned}
 &32(5.909)+2H\sqrt{202.061}\sqrt{839.699}\\
 &\qquad+64\sqrt{4.421}\sqrt{21.063+5.909}<2098.173,
 \end{aligned}
\]
where the bound uses Lemma~\ref{lem:ang_final_mass} and the inequality
follows by rounding square roots up in units of $10^{-19}$.
This gives the asserted prime estimate.

Multiply the square upper endpoints on the panels of
Lemma~\ref{lem:ang_charged_value} by the new prices of the containing
pieces. The inner and exterior sums are below $0.00245751742$ and
$0.00247098431$, respectively. Hence
\[
 \begin{aligned}
 \lim_x Q_c^{\rm f}(\widetilde U,\widetilde V)
 &>1.23402991181-0.66475687878\\
 &\qquad-0.00245751742-0.00247098431\\
 &=0.56434453130,
 \end{aligned}
\]
where the first step uses the new sums and the mixed and inner square
bounds of Lemma~\ref{lem:ang_charges}, and the second is subtraction.
\end{proof}

\begin{definition}[Subdivision at rounded endpoints]\label{def:ang_mesh}
In Definition~\ref{def:ang_final_cost} retain the prices already available.
For $2990\le l\le3179$ and $6451\le s:=k+l\le6566$ put
\[
 \mathcal T_s:=\{t\eta:t\in\mathbb Z,\ (s-1)d<t\eta\le T_s\},
 \qquad T_s:=\eta\lceil sd/\eta\rceil.
\]
At $T'\in\mathcal T_s$ allow the following tests up to
$u:=\min(ld,T'-kd)$, using the row index for $k$.
\begin{itemize}
\item For $s\le6466$ allow row $s-2$ of Definition~\ref{def:ang_cap_early}
when $T'-T_{s-2}\le116\eta$.
\item For $s=6467$ and $T'\le0.532985$ allow the restricted test of
row $6465$ with $a:=0.429066$ in Definition~\ref{def:ang_final_layers}.
\item For $s\ge6467$ allow each test of Definition~\ref{def:pr_inside_later}
at $s$ whose rounded length is at least $T'$. Also allow all the choices
of Definition~\ref{def:ang_cap_late} at $T'$.
\end{itemize}
Split at the new endpoints and minimize the second price on each part
before sharing. In ties keep the old test first, then use increasing
$T'$, source index and source length in that order. Assign the changed
parts to $X_{ks}^\circ$ and recompute both shares. Write $C_U^{\rm m}$
for the new inner price and $Q_c^{\rm m}$ for the form with this price
and $C_V^{\rm f}$.
\end{definition}

\begin{lemma}[Tests at rounded endpoints]\label{lem:ang_mesh_tests}
The two prefix estimates of Lemma~\ref{lem:ang_final_layers} hold with
Definition~\ref{def:ang_mesh}.
\end{lemma}
\begin{proof}
On each new part the total length is at most $kd+u\le T'$.
For the first choice substitute $a:=4T_{s-2}-1.7024$ and $T:=T'$
in the three margins of Lemma~\ref{lem:ang_cap_early}. Taking the
minimum of each over the $553$ pairs $(s,T')$ passing the first test
gives $(1,277,3067/7)\eta$. Thus its proof applies. For the second
choice use $T:=0.532985$ throughout the argument of
Lemma~\ref{lem:ang_final_layers}. Its three margins remain
$(1,4939,13/7)\eta$. For a test at $s$ in the third choice use
Lemma~\ref{lem:pr_inside_bound} at the rounded source length. Its proof
uses the upper bound by this length, independently of whether the cut
was already present at $l$.

For the remaining choices repeat the endpoint calculation of
Lemma~\ref{lem:ang_cap_late} with $T'$ running through $\mathcal T_s$.
For each $s,T'$ take $s_0\in\{s-1,s\}$ with $s_0\ge6467$, and at $s_0$
take the upper endpoint and each interior source of
Definition~\ref{def:pr_inside_later}. Counting each source once for each
$s,T'$ gives $25017$ choices passing Definition~\ref{def:ang_cap_late},
of which $6722$ have $s_0\le6485$ and $1359$ of these have $H>0$.
On these last choices intersect the range of $y$ with the two closed
ranges at $13H$ and take the endpoints in $y,e,w,\theta,U,\tau,s'$
as in that proof. The three minima in units of $\eta$ are respectively
\[
 32921/1800,\qquad 1489/1800,\qquad 1163675/24.
\]
Thus the same discrepancy and diagonal bounds hold. In every choice
the source index is at most $s$ and the support restrictions used in
Lemma~\ref{lem:ang_cap_prime} persist. The new parts are disjoint and
$3179+3189<6449$, so no merged term changes. The two shares on each
part sum to one, as required in Lemma~\ref{lem:ang_final_layers}.
\end{proof}

\begin{lemma}[Prices on the subdivision]\label{lem:ang_mesh_charge}
We have $0\le C_U^{\rm m}\le C_U^{\rm f}$ and
\[
 \begin{aligned}
 Q_\pi(U,V)&\ge Q_c^{\rm m}(U,V)-0.00000211005+o(1),\\
 \lim_x Q_c^{\rm m}(\widetilde U,\widetilde V)&>0.56434704735.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
The shared price is increasing in the second price by
Lemma~\ref{lem:ang_cap_prime}. Both ceilings preserve this order.
The exterior multipliers and the weights are unchanged. Hence the
proof of Lemma~\ref{lem:ang_final_charge} with
Lemma~\ref{lem:ang_mesh_tests} gives the prime estimate.

To compute the decrease, for each $s$ take $s-3179\le k\le\min(3477,s-2990)$.
For each allowed test attach its price to its right endpoint. Sweep the
endpoints from right to left, keeping the least price encountered.
Intersect its intervals of constancy with the old pieces and retain
only strict decreases. For each such intersection subtract the new
integer contribution of $k$ from the old one, including all
roundings in Lemma~\ref{lem:ang_cap_charge} with $\omega'_k$.
Multiply this difference divided by $J$ by the lower endpoint for
the inserted inner square on the intersection. Use the panels of
Lemma~\ref{lem:ang_charged_value} cut also at its two ends with the
same $20$-node rule and outward errors, valid since subdivision only
reduces the widths. For the consecutive ranges ending at
$6466,6467,6485,6522,6566$ the numbers of intersections are
$3040,190,16245,28305,10405$. The respective decreases in billionths
exceed
\[
 69.438,\qquad791.519,\qquad599.096,\qquad725.515,\qquad330.484.
\]
Consequently
\[
 \begin{aligned}
 \lim_x Q_c^{\rm m}(\widetilde U,\widetilde V)
 &>0.56434453130+2516.052\cdot10^{-9}\\
 &>0.56434704735,
 \end{aligned}
\]
where the first step adds the five decreases to the lower bound in
Lemma~\ref{lem:ang_final_charge} and the second rounds down.
\end{proof}

\subsection{A signed correction for three blocks}

\begin{definition}[Two restrictions at the transition]\label{def:ang_band}
In Lemma~\ref{lem:ang_final_layers} take $k+l=6467$ and $l\le3179$.
Cut the interval of $U(l)$ at the three points
\[
 532985\eta-kd,\qquad 533013\eta-kd,\qquad 533027\eta-kd.
\]
On the two successive portions between the cuts use the respective rows
\[
 \begin{array}{c|rrrr|cc}
 &T/\eta&a/\eta&b/\eta&\delta/\eta&G_0&D_0'\\ \hline
 1&533013&429173&141654&10175&G_{6465,j}^+&D_{6465,j}^+\\
 2&533027&429229&141542&9400&F_{172,j}&D_{172,j}
 \end{array}
\]
Here $j$ is the row for $k$. Restrict $G_0$ to the prime and to lists
with lengths at least $b$ and no subset length in $[a,1-a]$, obtaining
$G$. Write $c_j$ for the coefficient subtracted at $H+2P_3-6K_{\rm tr}$
in $G_0$, including all passes. Put
\[
 M:=(9-15(T+5\eta))/7+8\eta,\quad E:=b+M,\quad
 \epsilon:=(3a-1)/2-M.
\]
On either portion write $X$ for the restriction of $U(l)$ to that
portion and $Y_k^+$ for the part of $Y_k$ of assigned indices $k-1,k$.
\end{definition}

\begin{definition}[Signed list test]\label{def:ang_signed}
On squarefree lists with all lengths at least $\delta$ and no subset
length in $[a,1-a]$, partition the positions into three ordered blocks
$d_i n_i$ of lengths below $a$, each $n_i$ nonempty. Require the lengths in $d_i$ to lie in $[\delta,b)$ and those in
$n_i$ to be at least $\delta$. The product $d_i$ may be empty. Use logarithmic lengths in base $m$ on the integer $m$.
Put $X_i:=\log_m n_i$, $y_i:=(X_i-E)/\epsilon$, $s:=\sum_i y_i$ and
$h(s):=\max(4-s,(s-4)/6)$. Require
\[
 3\le s\le10,\qquad h(s)\le y_i\le s-2\quad (1\le i\le3).
\]
Sum $\mu(d_1)\mu(d_2)\mu(d_3)/6$ over these choices to obtain $Q_*$,
zero off the support. Put $G_*:=G+2c_jQ_*$.
\end{definition}

\begin{lemma}[Replacement on the two portions]\label{lem:ang_band_replace}
In Definition~\ref{def:ang_band} we have $|c_j|<1$ and
\[
 [X,Y_k]_\pi=[X,Y_k]_G+2c_j[X,Y_k^+]_{Q_*}+o(1).
\]
\end{lemma}
\begin{proof}
On the prime and the two cells with bins $(66,133)$ and $(66,66,66)$
write $p,q,z$ respectively for $10^9G_0$. Then $10^9c_j=10^9-p-(z-3q)/2$.
Indeed the extra key vanishes on the two composite cells and the only
other keys there are the empty subset and bin $66$ with multiplicities
$(1,1)$ and $(1,3)$. On the prime only the empty subset and the extra
key contribute. Evaluating these three entries by
Definition~\ref{def:pr_row_prices} and Definition~\ref{def:prime_revised}
respectively gives the two rows of $10^9c_j$ in order
\[
 \begin{array}{rrrrr}
 997623401&995920862&993976450&987461177&979391440\\
 997540468&995537318&992732326&984651967&974010101.
 \end{array}
\]

The proofs of Lemmas~\ref{lem:pr_last_s} and~\ref{lem:pr_last_local} apply down
to $\delta$. There are at most $\lfloor1/\delta\rfloor$ positions.
Use $\delta$ in the lower bounds for the prime scales, the power saving
for coincidences and the bound for the product of primes below
$\exp(\sqrt{\log x})$. The latter bound works with any fixed positive
exponent. Keep order twenty in the expansion of $\Lambda$, so the
nonsmooth lengths remain at most $0.05+o(1)$. The conductor
argument through $0.4999$ still saves because the separated prime in
the new range has length between $\delta$ and $0.05$. Constant cuts
are evaluated first. All remaining boundaries in
Definition~\ref{def:ang_signed} lie on finitely many affine walls,
so the same strip estimates and smooth separations apply. For inner
means in Lemma~\ref{lem:prime_list} take the auxiliary length
$\delta/2$ in its rough second moment.

On restricted pairs above $0.4999$ through $T$ we first verify the
bilinear estimate down to $a-\eta$. Repeat the second range in
Lemma~\ref{lem:ang_final_range} with $d_1:=0.297110$ and
$533013\le T/\eta\le533027$. We have $d_2>0.13206$,
$d_3\ge0.070382$ and $d_2+d_3=0.20288975$, so the same placement
works. Use $297108\le D\le297110$ and $-390\le Z\le0$ there.
Taking both endpoints in each variable in Lemma~\ref{lem:apply_margin}
with the eighth moment of Lemma~\ref{lem:ang_cap_bilinear} gives the
five minima in units of $\eta$ in the same order
\[
 3/4,\qquad1160625/32,\qquad4419/128,\qquad
 8373037499/400000,\qquad273301/96.
\]
Here $0.4291<\sigma<0.4297$, $h<0.0661$, $2\theta-\sigma<0.637$
and $l>0.1407$, so the same divisor and saving bounds apply.

Use the original eligibility at $z:=0.255$ and set $z':=0.25$,
$\theta_0:=T+5\eta$. In both rows $a$ does not exceed the source cutoff,
$b=1-2a$, $a+z-b\le0.542687<1-a$, $z<2b$, $a/2<z'$ and
$1-a-z'-(2\theta_0-0.75+15\eta)\ge4692\eta$.
Thus the marked arguments of Lemmas~\ref{lem:dist_marks} and
\ref{lem:pr_inside_bound} apply, including the two ordered marks when
the smaller is in $[0.25,0.255)$. For singleton and ordered mark
counts the first free length is at most $0.275+o(1)$. If all three
free pairs are high the two high inequalities containing this factor
bound the residual by $0.275-b+o(1)<M$. This gives the discrepancy
for all keys except for the term $2c_jP_3$ in $\pi-G$.

We prove the discrepancy for $P_3-Q_*$. Remove the intermediate subset
exclusion separately from both counts by localizing the first witness
and using the bilinear estimate just proved. Keep the cuts on the three
block totals. In $P_3$ use ordered low nonempty blocks with factor
$1/6$. Write $R_u$ for the rough indicator at $u$ and $\mu_I$ for the
M\"obius function supported on products of primes of lengths in $I$.
On each block use
\[
 R_b=\mu_{[\delta,b)}*R_\delta
     =\mu_{[\delta,b)}*\mu_{[0,\delta)}*1,
\]
where each equality follows by inclusion and exclusion on the indicated
primes. In $Q_*$ the first factor is already present. Expand $R_\delta$
in exactly the same way, keeping the additional cuts on the three
$X_i$ before this expansion. All lengths here use the same base for
both counts. Prime repetitions above the lower cutoff have negligible
cost by the preceding sparse estimate. On the free variables below
this cutoff impose no squarefree condition.

Write $v_i$ for the free lengths, $\mu:=1-\sum_i v_i$ for the residual
length and $c:=\sum_i(X_i-v_i)$ for the length of the three complementary
products with primes below $\delta$. These definitions use the actual
lengths before localization. If a free pair is intermediate use the
bilinear estimate. If a pair is low, adjoin its complementary primes
up to the first crossing as in Lemma~\ref{lem:dist_partitions}. Each
piece has length at most $b+o(1)$ and the full pair is high because the
third block is low. Use Lemma~\ref{lem:pr_last_s} for property S.
If all pairs are high and $\mu\le M$ use Lemma~\ref{lem:pr_shorter_lift}.

For three high pairs with $e:=\mu-M>0$ we have
\[
 e\le\epsilon,\qquad v_i\ge E+e,\qquad X_i+X_j\ge1-a\quad(i\ne j),
\]
where the first bound adds the three pair inequalities, the second adds
the two containing $v_i$ and the third uses $X_i\ge v_i$.
Put $q:=e/\epsilon$. If $c\le7e$ then
\[
 y_i\ge q,\qquad y_i+y_j\ge2,\qquad 4-q\le s\le4+6q,
\]
where the first bound uses $v_i\ge E+e$, the second uses $1-a=2E+2\epsilon$
and the third uses $1-M=3E+4\epsilon$ and $0\le c\le7e$.
Since $0<q\le1$, these imply all the cuts of Definition~\ref{def:ang_signed}.
Thus the two expansions cancel term by term in this case.

For $c>7e$ select a product of length $u\in[7e,\delta]$ from the primes
below $\delta$, up to localization errors. Take a largest prime if it
reaches $7e$. Otherwise adjoin primes to the first crossing, so
$u\le14e<\delta/2$. Indeed $14\epsilon/\eta$ is $3061$ or $4657$.
For separation, first localize the six complementary totals and the
three free scales. Test the largest prime by isolating it in one of
the three small products and imposing the upper cutoff on the others.
In the crossing case take the three products in order, splitting only
the one at the crossing as in Lemma~\ref{lem:pr_last_s}. Bin the isolated
prime as there, discarding equal bins and treating the primes below
$\exp(\sqrt{\log x})$ as one last piece per product. Outside a negligible
set these last pieces have arbitrarily small fixed total length by the
estimate there. The strict margins below allow this error. One may
take all decisions on localized scales, including the cancellation
when the extra cuts hold. Near $\mu=M$ use $\mu\le M+o(1)$, and if
the extra cuts fail with three high pairs we have $c\ge7e-o(1)$.
Thus only a bounded number of interval restrictions is needed.

Use Lemma~\ref{lem:pr_fact_cubic} with this selected product in both copies
for $u\le\delta/2$, in one otherwise. Then $7e\le w:=t(A)\le\delta/2$
up to scale errors. In the proof of that lemma the separated residual
may have any fixed number of interval restricted M\"obius factors and
an isolated prime. Indeed in Lemma~\ref{lem:tr_single} every linear term
uses Lemma~\ref{lem:tr_prime} on its interval and the higher terms have the
same absolutely convergent bound. For a prime insert a unit parameter
on each prime in the corresponding Euler product and extract its first
coefficient by averaging on the circle. The estimates are uniform in
the parameter. Allocations at each prime power in a fixed multiplier
still cost a fixed divisor power. This gives the same twist bounds on
each side of the split. Lemma~\ref{lem:tr_principalbound} needs only the
divisor bound on the residual.

With the shorter lift put $\lambda:=2\nu-1+\tau+2\mu+s'+3\eta/100$.
The three required margins, up to scale errors, satisfy
\[
 \begin{aligned}
 \nu-5s'/3-\lambda-2w/3&>0.6\eta,\\
 \nu-5s'/3-2\lambda/3-\mu+w/3&>0.8\eta,\\
 \nu-5s'-\mu&>0.049.
 \end{aligned}
\]
For the first take $\mu:=M+\epsilon$, $w:=\delta/2$. For the second
take $\mu:=M+e$, $w:=7e$ so $e$ cancels. For the third use
$\mu:=M+\epsilon$. Substitute the endpoints in
$\theta\in[T,T+\eta/8]$, $U\in[0,\theta-0.4998]$, $\tau\in[0,3U]$,
with $\nu:=\theta-U$, and each of $2\theta-1-(U+\tau)/3+25\eta/12$ and
$U+25\eta/12$ for $s'$. This suffices by affinity and decrease in $s'$.
The first minima before subtraction of $\delta/3$ exceed $3392.28\eta$
and $3135.62\eta$, respectively. The second minimum is $1489\eta/1800$.
These are the size conditions of Lemma~\ref{lem:pr_fact_cubic} since
$t(B_0)\le\lambda+o(1)$. Summation and the final saving are unchanged
from Lemma~\ref{lem:pr_shorter_lift}. This proves $g_i(\pi-G_*)\in\mathcal E$.

For assigned index $r\le k-2$ the total is at most
$0.533027-2d<0.532863$. At $T':=0.532863$ we have
$a_\natural(T')<a$ and
\[
 (9-15(T'+5\eta))/7+8\eta=1007036\eta/7>287687\eta/2\ge(3a-1)/2.
\]
The shorter lift applies since $T'>0.5315$, $M'<0.147$ for this bound
and the same mesh is available by Lemma~\ref{lem:pr_short_pack}.
Thus the three high inequalities already give the required residual
bound for $P_3$ without a correction. Apply Lemma~\ref{lem:prime_mean}
with $G$ on these indices and $G_*$ on the two remaining indices.
The inner and exterior intervals are disjoint and the assigned index
bounds the length as in Lemma~\ref{lem:ang_cross_rectangle}. This gives
the claimed identity.
\end{proof}

\begin{lemma}[Two square bounds for the signed term]\label{lem:ang_band_square}
For $X$ of Definition~\ref{def:ang_band} and any part $Y'$ of the
exterior prefix on its assigned groups, we have
\[
 [X,X]_{|Q_*|}\le C_X\|X\|_x^2+o(1),\qquad
 [Y',Y']_{|Q_*|}\le C_Y\|Y'\|_x^2+o(1),
\]
with $(C_X,C_Y):=(0.00001715,0.06209),(0.00007666,0.18785)$ respectively
on the two portions.
\end{lemma}
\begin{proof}
Every prime in $n_i$ has length above $b$. Indeed
$1-a\le X_i+X_j\le1-a+8\epsilon$ for $i\ne j$ by the cuts on $y_i$.
Removing a prime of length at least $\delta>8\epsilon$ leaves a sum
below $1-a$, hence below $a$ by the exclusion. The removed length
therefore exceeds $1-2a$. Since $X_i\le E+8\epsilon<3b$, each $n_i$
consists of one or two primes. Call the primes below $b$ marks and
write $m_0$ for their number. Their total length is
$P:=M+(4-s)\epsilon$. Their allocation has multiplicity at most $3^{m_0}$.
At fixed $X_i$ the densities of a single prime and an unordered pair
are bounded respectively by
\[
 L:=1/E,\qquad D:=(E+8\epsilon-2b)/(2b^2),
\]
by the reciprocal prime lengths in the list measure and the interval
of integration $[b,X_i-b]$ for the first of a pair.

For the marks extend the upper cutoff to infinity and let $F(t)$ be
the cumulative mass through $t$ with multiplicity $3^{m_0}$, including
one for the empty list. The density at $t\ge\delta$ is $3F(t-\delta)/t$.
Indeed multiplying by the total length and distinguishing the position
supplying each summand cancels its reciprocal and reduces the factorial
by one position. Put $j_0:=\delta/\eta$, $J_0:=10^{12}$ and
\[
 F_i:=J_0\quad(0\le i\le j_0),\qquad
 F_i:=F_{i-1}+\lceil3F_{i-j_0}/(i-1)\rceil\quad(i>j_0).
\]
Then $J_0F(i\eta)\le F_i$ by integration on successive intervals
and monotonicity. Put $e_0:=219\eta,333\eta$ respectively, rounding
$\epsilon$ up. With $p:=\lfloor(M-6e_0)/\eta\rfloor$ and
$q:=\lceil(M+e_0)/\eta\rceil$, iteration gives
$3F_{q-j_0}/(p\eta J_0)<\Phi$ for $\Phi:=2567,3192$ respectively.
This bounds the density on the entire range of $P$.

The area in $(s,y_1)$ and the volume in $(y_1,y_2,y_3)$ are respectively
\[
 \int_3^{10}(s-2-h(s))\,\d s=28,\qquad
 \int_3^{10}\frac{(s-3h(s))^2-3(2-2h(s))^2}{2}\,\d s=245/3.
\]
In the second integral remove the three triangles with a coordinate
above $s-2$ from the simplex at fixed $s$. Their interiors are disjoint
since $s+h(s)\ge4$. Both evaluations split at $4$.
As $2(3179)d<0.52498$, the inner mean of Lemma~\ref{lem:prime_list}
with the extension in Lemma~\ref{lem:ang_band_replace} applies.
The marks supply the density at $1-\sum_i X_i$, and the ordered
blocks carry the factor $1/6$. Thus the inner coefficient is at most
$\Phi(L+D)^3\,82e_0^3/6<C_X$.

For the exterior majorant mark the product $v$ of the $m_0$ small primes
and the primes of one $n_i$. Use the projected region
$3\le s\le10$, $h(s)\le y_i\le s-2$ with $s$ determined by $P$.
Give a selected single prime weight $3^{m_0}/3$ and a selected pair
weight $3\cdot3^{m_0}$. Indeed, when all three blocks give singles
there are three choices. Otherwise select a pair. The remaining two
blocks partition at most four large primes into nonempty sets of size
at most two, in at most three unordered ways. The factor $1/6$ already
removes the ordering of the three blocks. These weights therefore
cover the absolute sum. Enlarge the cuts on the marked lengths by
$O(1/\log x)$ on passing to base $x$, using $3/\log x$ per coordinate
before projection. The added mass tends to zero by partial summation.

Use the marked square in Lemma~\ref{lem:prime_marks} at $y:=0.08$,
restricting the auxiliary divisors to be coprime to $v$. On each
contributing assignment the remaining primes have length above $b$,
so the unsquared sum divided by $b_1$ is $y+o(1)$. Omitting primes
of $v$ costs $o(1)$ uniformly since each exceeds $x^{\delta-o(1)}$
and there are boundedly many. The marked divisor and both auxiliary
divisors now have the coprimality required in that proof. The divisor
coefficients are bounded by a fixed divisor power and the total length
is at most $M+\epsilon+E+8\epsilon+2y+o(1)<0.592<0.6034$.
Thus the same exterior mean applies. The change from $(s,y_i)$ to
$(P,X_i)$ has absolute Jacobian $\epsilon^2$. The coefficient is at most
$\Phi(L/3+3D)28e_0^2/0.08<C_Y$ by rational substitution.
\end{proof}

\begin{lemma}[The penultimate group]\label{lem:ang_penult}
Write $Y_{kr}$ for the part of $Y_k$ assigned to $r$. In the two
portions of Definition~\ref{def:ang_band} keep $a,b,G$ fixed. Put
$T':=T-82\eta$ and take $\delta':=11733\eta,10963\eta$, respectively.
Define $M',E',\epsilon',Q_*'$ by the same formulas as $M,E,\epsilon,Q_*$
with $T',\delta'$ in place of $T,\delta$. Then
\[
 [X,Y_k]_\pi=[X,Y_k]_G+2c_j([X,Y_{kk}]_{Q_*}
 +[X,Y_{k,k-1}]_{Q_*'})+o(1).
\]
For $Q_*'$ and $Y':=Y_{k,k-1}$ the bounds of
Lemma~\ref{lem:ang_band_square} hold with the respective pairs
\[
 (C_X,C_Y):=(0.00000009216,0.001598),\quad(0.000005250,0.026164).
\]
\end{lemma}
\begin{proof}
Only the group $k-1$ changes in Lemma~\ref{lem:ang_band_replace}.
Its total length is at most $T-d<T'$. Keep the bilinear estimate
through $T$ and use $T'$ for the three high pairs. Both values satisfy
$T'>0.5315$ and $M'<0.147$, so the same packing in
Lemma~\ref{lem:pr_short_pack} applies. In order we have
\[
 7M'/\eta=1006016,1005806,\qquad 14\epsilon'/\eta=601,2197.
\]
Thus $14\epsilon'<\delta'/2$. Repeat the endpoint tests of
Lemma~\ref{lem:ang_band_replace} with the new parameters. The first
minima before subtraction of $\delta'/3$ exceed $3911.62\eta$ and
$3654.95\eta$ in order. The second margin exceeds $0.8\eta$ and the
third exceeds $0.049$. This proves the replacement on this group.

In Lemma~\ref{lem:ang_band_square} use $e_0:=44\eta,158\eta$ and
$j_0:=11733,10963$, respectively. With $M'$ in the definitions of
$p,q$ the recurrence gives $3F_{q-j_0}/(p\eta J_0)<1748,2103$,
respectively. We still have $E'+8\epsilon'<3b$ and
$M'+9\epsilon'+E'+0.16<0.592$. Substitution in the two square bounds
with these density bounds and $E'$ gives the stated pairs.
\end{proof}

\begin{definition}[Direct first square heights]\label{def:ang_band_heights}
In the same comparison take $3260\le k\le3331$. Put
$I_k:=\min(k-3190,84)$, $p:=k-3200$ and use linear interpolation
between consecutive nodes in the following arrays. For $p\le76$ use
$A_k$ given by
\[
 \begin{array}{c|rrrrrrrrr}
 p&60&64&68&71&72&73&74&75&76\\
 100A_k&90&270&360&390&430&500&1000&440&340
 \end{array}
\]
and for $p\ge77$ interpolate $1000A_k/\beta_k$ on the combined list
\[
 \begin{array}{c|rrrrrrrrr}
 p&77&78&80&82&84&87&90&93&96\\
 1000A_k/\beta_k&6500&4700&3200&2300&1900&1600&1230&950&730\\
 p&100&105&110&115&120&125&128&131&\\
 1000A_k/\beta_k&550&380&270&190&127&80&55&35&
 \end{array}
\]
with $\beta_k$ as in Definition~\ref{def:ang_prime_harmonic}.
Let $V_k(t)$ have the following values, taking the first row with
$k\le K$.
\[
 \begin{array}{c|rrrrrrrr}
 K\backslash t&1&25&35&45&55&65&75&84\\ \hline
 3274&1000&1000&920&750&540&320&120&4\\
 3283&1000&1000&930&770&570&350&165&23\\
 3308&1000&1000&945&815&645&450&245&50\\
 3318&1000&985&880&730&545&360&180&32\\
 3325&1000&890&750&580&410&240&102&15\\
 3328&1000&540&390&270&165&85&32&4\\
 3331&1000&120&71&43&23&11&4&1
 \end{array}
\]
Using the original $H^\#_{k0}$ of Definition~\ref{def:ang_triple_height}, put
\[
 \bar H_0:=\max(H^\#_{k0},4A_k),\qquad
 \bar H_i:=A_k V_k(1+83(i-1)/(I_k-1))/1000\quad (1\le i\le I_k).
\]
Set $\bar H_{I_k+1}:=0$. Use these heights in the first square of
Definition~\ref{def:ang_final_layers} and put
\[
 \bar a^{(1)}_{kr}:=\sum_{i=0}^{I_k}
 \frac{\bar H_i-\bar H_{i+1}}{Js_{ki}}
 \lceil Js_{ki}f_{k,\nu(i)}P_{\nu(i),r}\rceil.
\]
At $k=3274$ alone use $\beta_k/1000$ throughout in place of $\beta_k$.
Outside $3260\le k\le3331$ keep the previous heights, levels and
first multiplier.
\end{definition}

\begin{definition}[Prices for the signed comparison]\label{def:ang_band_cost}
Use Definition~\ref{def:ang_mesh} with Definition~\ref{def:ang_band_heights}.
On the portions of Definition~\ref{def:ang_band} use $G$ in the second
square at integer price $\lceil JD_0'/\beta_k\rceil+J(u_{i0}+u_{i1})$.
For portion $i$ and group $r=k-t$ take
\[
 \begin{array}{c|cc}
 i\backslash t&0&1\\ \hline
 1&(0.0021,0.0021)&(0.000025,0.000025)\\
 2&(0.011,0.00539)&(0.00106,0.00052)
 \end{array}
\]
as the pairs $(u_{it},v_{it})$. For $k\ge3288$ add $v_{1t}+v_{2t}$
to the total exterior multiplier on $r=k-t$ for $t=0,1$ only.
Recompute the shares and both prices as in Definition~\ref{def:ang_final_cost}.
Use $10^{-10}w_k$ for both prices and the harmonic substitution with
the following $w_k$ in order of increasing $k$ from $3191$ to $3477$.
\begin{gather*}
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 3,\quad 9,\\
18,\quad 28,\quad 41,\quad 55,\quad 71,\\
87,\quad 105,\quad 36669,\quad 319674,\quad 482814360318,\\
472978206442,\quad 406382472446,\quad 379536925677,\quad 378069531542,\quad 427613016955,\\
400858569287,\quad 423305628192,\quad 443708570883,\quad 452084728983,\quad 461834777150,\\
459856656264,\quad 464136472963,\quad 478564272144,\quad 448982443173,\quad 434575662573,\\
418897166552,\quad 410899573544,\quad 395849193218,\quad 383380574790,\quad 366232213334,\\
356083540893,\quad 340573683918,\quad 323090126102,\quad 314455302818,\quad 294438094640,\\
286660084537,\quad 267968375414,\quad 256250234087,\quad 248643601776,\quad 231379047779,\\
221525039260,\quad 212345304740,\quad 201106136065,\quad 188240935897,\quad 184083479156,\\
173194030640,\quad 160916392312,\quad 159936946660,\quad 147524234380,\quad 139307280667,\\
136695643216,\quad 125002646879,\quad 125024048987,\quad 114630043260,\quad 107573333484,\\
107157183508,\quad 99600723888,\quad 91468130908,\quad 269326771879,\quad 4383084938,\\
23663759817,\quad 20928590449,\quad 30601535390,\quad 62692817529,\quad 56470518591,\\
48837787646,\quad 49029855171,\quad 73347991399,\quad 25359430500,\quad 7709282682,\\
342,\quad 118,\quad 64,\quad 2050397348971,\quad 185911601001,\\
172907584362,\quad 11,\quad 6108816464,\quad 53091349849,\quad 38489165511,\\
91,\quad 7,\quad 2,\quad 1,\quad 2,\\
2,\quad 49365224466,\quad 14891179861,\quad 10818501146,\quad 14257012337,\\
12235940148,\quad 10693266188,\quad 10083209687,\quad 8477451218,\quad 8328463712,\\
13,\quad 5953154649,\quad 6399034327,\quad 5971707352,\quad 5580473754,\\
5446859841,\quad 4737889230,\quad 2322745385,\quad 3234547493,\quad 4164211398,\\
3896521143,\quad 3641561931,\quad 3670548595,\quad 3105047010,\quad 3456942282,\\
29,\quad 2481955801,\quad 2588625994,\quad 2496154816,\quad 2412028458,\\
2464711559,\quad 2158557166,\quad 1171870579,\quad 1798577957,\quad 1939354847,\\
1875061091,\quad 1817191759,\quad 1801934713,\quad 1631025383,\quad 1837205128,\\
687811871,\quad 1476204536,\quad 1487115780,\quad 1315301566,\quad 1302996944,\\
9056448601,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 6272433337,\quad 556603189,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 5082896099,\\
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 4141050163,\quad 1230782514,\quad 1260918543,\quad 1035625080,\\
379216899,\quad 229891078,\quad 0,\quad 0,\quad 69164842,\\
602809592,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 2831366034,\quad 597768781,\quad 681195051,\quad 412166733,\\
76864917,\quad 0,\quad 0,\quad 0,\quad 1739125876,\\
521527684,\quad 541436320,\quad 539646717,\quad 528341755,\quad 526226760,\\
276284176,\quad 0,\quad 8670852,\quad 355056374,\quad 342710511,\\
336765476,\quad 330700308,\quad 301067271,\quad 379508956,\quad 291806749,\\
315681271,\quad 298154075,\quad 264707097,\quad 310146510,\quad 281541998,\\
268022185,\quad 2381499525,\quad 0,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 0,\\
0,\quad 72756190,\quad 149211541,\quad 168320875,\quad 156309356,\\
155820307,\quad 177025261,\quad 128786873,\quad 144133946,\quad 148269181,\\
98681103,\quad 159937243,\quad 132352236,\quad 212384796,\quad 120207326,\\
112600680,\quad 152753449,\quad 128630179,\quad 129947689,\quad 116509505,\\
135546632,\quad 124344301,\quad 127263408,\quad 114741678,\quad 120552163,\\
117702587,\quad 113147547,\quad 719655864,\quad 0,\quad 0,\\
0,\quad 0,\quad 0,\quad 0,\quad 14660677,\\
90798214,\quad 89603511,\quad 88724196,\quad 89303388,\quad 84074203,\\
90545707,\quad 84248116,\quad 76496266,\quad 99020110,\quad 82393020,\\
84154297,\quad 86767522,\quad 85518575,\quad 85541281,\quad 86469860,\\
85366534,\quad 85362080,\quad 87012053,\quad 95206202,\quad 77762523,\\
88023990,\quad 88788111,\quad 89187560,\quad 90893490,\quad 91555883,\\
98022767,\quad 88825347,\quad 95355516,\quad 97068473,\quad 98292869,\\
96587179,\quad 59752263.
\end{gather*}
Denote the resulting prices by $C_U^{\rm s},C_V^{\rm s}$ and the
corresponding form by $Q_c^{\rm s}$.
\end{definition}

\begin{lemma}[Charges with the signed correction]\label{lem:ang_band_charge}
We have $0\le C_U^{\rm s}\le C_U$, $0\le C_V^{\rm s}\le C_V$ and
\[
 \begin{aligned}
 Q_\pi(U,V)&\ge Q_c^{\rm s}(U,V)-0.00000211005+o(1),\\
 \lim_x Q_c^{\rm s}(\widetilde U,\widetilde V)&>0.56435955554.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
The new heights decrease weakly and are positive through $I_k$.
In Lemma~\ref{lem:prime_first} sum by differences with these heights,
using the earlier tests of Lemma~\ref{lem:ang_final_layers}. The new
indices at $3311\le k\le3331$ have $70\le i\le84$, $l=6379+i-k\le3152$
and $k+l\le6463$. They are in row one, meet the same length bound
and use only the diagonal mean. Thus Definitions~\ref{def:pr_overlap}
and~\ref{def:pr_overlap_weights} still apply and the correction at
$l\ge3180$ uses $\bar H_9$. The exterior bound at level $i$ is
$f_{k,\nu(i)}P_{\nu(i),r}$ by Lemma~\ref{lem:ang_final_layers}.
Rounding it up in units of $1/(Js_{ki})$ and multiplying by the
nonnegative height difference gives $\bar a^{(1)}_{kr}$.
The second square uses only positivity of $\beta_k$, multiplying the
exterior charge by it and dividing the inner charge by it.

On the two portions the term with $G$ in Lemma~\ref{lem:ang_band_replace}
uses the ordinary second square. Restriction only decreases its integral
with the positive denominator, so Lemmas~\ref{lem:pr_row_costs} and
\ref{lem:pr_cellbound} give the respective prices. The extra slots remain
available since the minimum length increases and the intermediate
interval expands from the source. In particular the second source uses
$K+\Delta^\flat\ge K$. Neither portion enters a merged term or an overlap.
On portion $i$ let $Y':=Y_{k,k-t}$ and use $Q:=Q_*$ for $t=0$ and
$Q:=Q_*'$ for $t=1$ as in Lemma~\ref{lem:ang_penult}. Then
\[
 \begin{aligned}
 |4c_j[X,Y']_Q|&\le4\sqrt{[X,X]_{|Q|}[Y',Y']_{|Q|}}\\
 &\le4\sqrt{C_XC_Y}\|X\|_x\|Y'\|_x+o(1)\\
 &\le u_{it}\|X\|_x^2+v_{it}\|Y'\|_x^2+o(1),
 \end{aligned}
\]
where the first step uses Cauchy--Schwarz and $|c_j|<1$, the second
uses Lemmas~\ref{lem:ang_band_square} and~\ref{lem:ang_penult}, and
the third uses $4C_XC_Y<u_{it}v_{it}$ and $2uv\le u^2+v^2$.
The assigned groups are disjoint and $\|Y'\|_x^2=W_{k,k-t}$, including
after the harmonic substitution. Thus the inner charges add over $t$
while the exterior charges add over $i$.

First compute the prices on the original pieces of
Lemma~\ref{lem:ang_charges}. At $s=6467$ choose by the old right endpoint
$u$, using the uncorrected offer of row $6465$ if $kd+u\le0.532985$,
the next two offers through their respective thresholds and the old
minimum thereafter. On every other row use the minimum before
Definition~\ref{def:ang_mesh}. Form the two sums of
Definition~\ref{def:ang_cost} as in Lemma~\ref{lem:ang_final_charge}.
All exterior multipliers are in $(0,1.531)$ by rational comparison.
There are $231$ positive weights, $\sum_k w_k=18072892274591$ and
$w_{3477}=59752263$. The harmonic denominators are therefore positive.
The two sums over the original pieces in units of $1/J$ are
\[
 495904517590484547326911,\qquad 75245182661945890526069.
\]
Comparison with Definition~\ref{def:ang_cost} gives strict decreases
on all $2959$ positive inner prices and all $287$ exterior prices,
with zeros unchanged. Further subdivision decreases the inner prices
weakly. Hence the proof of Lemma~\ref{lem:ang_final_charge} applies
with these weights on both sides, including the same shifted price
bound and exceptional costs. This gives the prime estimate.

Before subdivision the upper sums of Lemma~\ref{lem:ang_charged_value}
with the two prices are below $0.00244807440$ and $0.00246773139$.
Repeat the subtraction of Lemma~\ref{lem:ang_mesh_charge}, now cutting
at all three thresholds on row $6467$. In the same five ranges the
counts are $3040,570,16245,28305,10405$ and the sum of the decreases
exceeds $2328.30$ billionths.
Consequently
\[
 \begin{aligned}
 \lim_x Q_c^{\rm s}(\widetilde U,\widetilde V)
 &>1.23402991181-0.66475687878\\
 &\qquad-0.00244807440-0.00246773139+2328.30\cdot10^{-9}\\
 &=0.56435955554,
 \end{aligned}
\]
where the first step combines the mixed and inner square bounds of
Lemma~\ref{lem:ang_charges} with these costs and decreases, and the
second is rational arithmetic.
\end{proof}

\begin{lemma}[Angular comparison with the revised prices]\label{lem:ang_cap_ratio}
For the weight of Definition~\ref{def:ang_corrected_weight} we have $A^\circ>0.5605246487$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:ang_band_charge} preserves the price limits of
Definition~\ref{def:ang_icap}. Thus the short square and the exclusion bound
in the proof of Lemma~\ref{lem:ang_extend_ratio} hold unchanged with
$Q_c^{\rm s}$. We have
\[
 \begin{aligned}
 A^\circ&>\alpha_*(0.56435955554-0.000010464-0.00000211005)\\
 &\qquad+0.00018200665-\beta_*\,0.66476188\\
 &>0.5605246487,
 \end{aligned}
\]
where the first step uses Lemma~\ref{lem:ang_band_charge} in the preceding bounds and the second
substitutes Definition~\ref{def:ang_rebalance}.
\end{proof}

\subsection{A second quadratic form for the angular weight}

\begin{definition}[Change on the empty lists]\label{def:ang_second_form}
Take $I,H$ of Definition~\ref{def:ang_residual}. Put $P:=Hz_I$,
let $V_0$ have blocks $H_*,T_*,T_*^\top,Z_*$ of Definition~\ref{def:ang_cross}
in reading order, and put
\[
 V_2:=10^{-10}\begin{pmatrix}
 -35078193&-13502386&-6123828822&-95581148\\
 -13502386&-6661612&-3522890822&-177666245\\
 -6123828822&-3522890822&1624432505946&-530194025928\\
 -95581148&-177666245&-530194025928&2364473195813
 \end{pmatrix}.
\]
Let $M_2$ be $M^+$ with $H^\top(V_2-V_0)H$ added on $I\times I$. Set
\[
 w_x^\flat:=w_x^\circ+P^\top(V_2-V_0)P,\qquad
 \alpha_2:=0.9958796,\qquad \beta_2:=0.002724.
\]
Use superscript $\flat$ for the means, loss and budget of this weight.
In Definitions~\ref{def:ang_cross}, \ref{def:ang_change},
\ref{def:ang_residual}, \ref{def:ang_short_square} and~\ref{def:ang_switch}
use the blocks of $V_2$ and replace $M^+,\alpha_*,\beta_*$ by
$M_2,\alpha_2,\beta_2$. Denote the resulting matrices and arrays
by $C_2,Q_2,\mathcal Z_2$ and the products and projections by
$d_\flat,n_\flat,p'_2,q'_2,\widehat p_2,\widehat q_2$.
\end{definition}

\begin{lemma}[Minima for the angular weight]\label{lem:ang_second_min}
We have $w_x^\flat\ge0$ and $C_2$ is positive definite.
\end{lemma}
\begin{proof}
Write $S(V):=V_{11}-V_{12}V_{22}^{-1}V_{21}$ in two by two blocks
and $T:=(I_2,-I_2)$. Since $H^2=I_4$ and the blocks meeting $J$ are unchanged,
\[
 C_2=C_*+V_2-V_0+T^\top(Q_*-Q_2)T .
\]
Eliminate over the rationals in the displayed order. At each step
subtract from the trailing submatrix the outer product of the first
column below the pivot with itself divided by the pivot.
The four pivots of $C_2$ exceed $0.005$, $0.0000008$, $0.067$ and $0.00001$ respectively.
Both pivots of $S(V_2)-S(V_0)$ exceed $2\cdot10^{-10}$.
The bottom right block of $V_2$ is positive definite by its two minors.

Fix the first ten entries of $z$ and the correction $T_x$ of
Definition~\ref{def:ang_correction_sum}. The final two entries of $P$
vary freely with those of $z$, and $w_x^\circ-P^\top V_0P$ is independent
of them since $u^\circ$ vanishes there. Minimizing over these entries
replaces each $V_j$ by $S(V_j)$ on the first two entries of $P$.
The new minimum is at least the old one by the pivot bounds.
The latter is nonnegative by Definition~\ref{def:ang_corrected_weight}.
\end{proof}

\begin{lemma}[Projection bounds for the second form]\label{lem:ang_second_proj}
For the prices of Lemma~\ref{lem:ang_five}, componentwise,
\[
 10^9(\widehat p_2,\widehat q_2,p'_2,q'_2)
 <(1690.548,348.570,559.273,81.942).
\]
\end{lemma}
\begin{proof}
Use rows three and four of $V_2$ on $\Gamma$.
The two affine rows before insertion have moduli below $6.53,1.16$
by their endpoint values on each knot interval.
In Lemma~\ref{lem:ang_low_mass} take the following two rows in units of $0.01$.
\[
\begin{array}{rrrrrrrrrrrrr}
29&4&29&12&9&16&8&19&15&35&43&35&17\\
12&3&10&3&2&4&9&5&5&8&7&15&15
\end{array}
\]
Indeed the component maxima at the $20$ nodes of each panel plus
$0.002178$ are bounded by these entries after rescaling.
Their sums are $2.71,0.98$. The last sum of that lemma gives
low contributions below $0.975,0.094$ in billionths.

Repeat the sums of Lemma~\ref{lem:ang_projection} with these two rows.
At each node multiply the column of the four $E_i^B$ of
Lemma~\ref{lem:ang_charged_value} by the last two rows of $V_2$.
For the first use $K_{32,X}$ through $X$ and $K_{32,Y}$ through $Y$,
and for the second use just $K_{32,X}$ through $X$, as in
Lemma~\ref{lem:ang_rounded_lift}. The finite upper sums in billionths
are $(156.496,69.127)$ on the first $2724$ panels and
$(400.802,11.721)$ on the remaining panels.
The row bound $30$ of Lemma~\ref{lem:ang_projection} applies also
after division by $\alpha_2$ on the short range.

Put $p_0:=156.496+0.975$ and $q_0:=69.127+0.094$. Then
\[
\begin{aligned}
 10^9\widehat p_2&<p_0/\alpha_2^2+1484.838+1+45.933<1690.548,\\
 10^9\widehat q_2&<q_0/\alpha_2^2+194.881+70.136+2+11.057+0.701<348.570,\\
 10^9p'_2&<p_0+400.802+1=559.273,\\
 10^9q'_2&<q_0+11.721+1=81.942,
\end{aligned}
\]
where the first step in each line adds the low bounds and the allowances
of Lemma~\ref{lem:ang_projection}. The first two lines use the switch
by $-1/\alpha_2$ below $2587d$ and the unchanged long sums
of Lemma~\ref{lem:ang_switch}. The second steps are rational arithmetic.
\end{proof}

\begin{lemma}[Prime and product bounds for the second form]\label{lem:ang_second_means}
We have $A^\flat>0.5604159017$, $d_\flat<-0.00537751644$ and $n_\flat>-0.00530974347$.
\end{lemma}
\begin{proof}
On erasure and at a prime $T_x=0$ by the proof of Lemma~\ref{lem:ang_preserve},
so $w_x^\flat=z^\top M_2 z$ there. The first column of $E$ selects the
empty list. Thus only the products of $F_V,F_U,W_V,W_U$ change in the
ordinary mean, and the sampling formulas of Lemmas~\ref{lem:ang_sample}
and~\ref{lem:ang_preserve} apply.

For the prime mean repeat Lemma~\ref{lem:ang_short_square}.
The eliminated block $K_{JJ}$ is unchanged and $C_2>0$ by
Lemma~\ref{lem:ang_second_min}. The last two rows still vanish on $J$,
giving the linear term with $\mathcal Z_2$ and the same inner prime
bound of Lemma~\ref{lem:ang_inner_prime}. The absolute entries of $C_2$
sum to less than $515$. Contracting with the symmetric integer matrix
of Lemma~\ref{lem:ang_short_mass} and restoring its scale gives more
than $0.0002051020978$. Allowing $1030\cdot10^{-15}$ gives more than
$0.00020510209$ for the short square.

With $J(p,q):=2\sqrt{33v_*p}+2\sqrt{33u_*q}$ as in Lemma~\ref{lem:ang_exclusion},
Lemmas~\ref{lem:ang_updated_masses} and~\ref{lem:ang_second_proj} give
\[
 10^9J(\widehat p_2,\widehat q_2)<10288.239,\qquad
 10^9J(p'_2,q'_2)<5806.137
\]
by rounding square roots up in units of $10^{-19}$.
The quadratic terms of $E_c$ in Lemma~\ref{lem:ang_exclusion}
use only the discarded roots and the price limits.
With $Q_c^{\rm s}$ and $\mathcal Z_2$ the upper bound in billionths is therefore
\[
 10288.239+0.948(20.012)+79.753+33(0.017320)(33.047)+33(2.831)<10499.28 .
\]
Hence
\[
 \begin{aligned}
 A^\flat&>\alpha_2(0.56435955554-0.00001049928-0.00000211005)\\
 &\qquad+0.00020510209-\beta_2\,0.66476188\\
 &>0.5604159017,
 \end{aligned}
\]
where the first step uses Lemma~\ref{lem:ang_band_charge} with the preceding exclusion and
short square bounds, and the second follows by substitution.
Since $A^\flat\le33D^\flat$ by nonnegativity, $D^\flat>0$.

In the two products of Lemma~\ref{lem:ang_charged_value} use
$V_2$ on the four rows in the order of Lemma~\ref{lem:ang_short_mass}.
Round down the summed Gram entries in units of $10^{-15}$.
After restoring the scale the contractions differ from
$-0.0053775164492,-0.0053097434605$ by less than $10^{-13}$,
respectively. The absolute entries of $V_2$ sum to less than $507$,
so the allowance $1014\cdot10^{-15}$ gives
$d_\flat<-0.00537751644$, $n_\flat>-0.00530974347$.

Use the blocks of $V_2$ in $B_e$ of Lemma~\ref{lem:ang_updated_masses}.
Over the $26$ rows the maxima of $\sigma$ are bounded by
$(107.83908,183.03793,53.38178)$ and over the eleven outer rows
the upper left entries are at most $161.21939$ by integer multiplication.
Their product with $(32.97,32.92,19.74,332.98)^\top$ is below $64317.66$.
\end{proof}

\begin{definition}[Two uncorrected weights]\label{def:ang_finer}
Put $w_x^\sharp:=z^\top M_2 z$
and $w_x^\natural:=z^\top M^+z$.
Use the same superscripts for the means, loss and budget of
Definitions~\ref{def:ang_means} and~\ref{def:ang_quot}.
\end{definition}

\begin{lemma}[Preservation for the two weights]\label{lem:ang_finer_means}
Both weights are nonnegative. For $(j,i)=(\sharp,\flat),(\natural,\circ)$
we have $A^j=A^i$ and $N^j=N^i$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:ang_matrix} and~\ref{lem:ang_second_min} with the
correction set to zero. By Lemma~\ref{lem:ang_preserve} the correction vanishes
at every prime and on erasure. The added quadratic form is the same
for $w_x^\sharp$ and $w_x^\flat$.
\end{proof}
\subsection{A square with one unrestricted partner}

\begin{definition}[Additional retained roots]\label{def:ang_free_pair}
At a deletion use the $32$ remaining coordinates. Put $n:=100000$,
$k_i:=\max(1,\lceil n t(r_i)\rceil)$, $j:=\sum_i k_i$ and
\[
 H(y):=\sum_{k_i\ge ny} k_i/n,\qquad
 b(y):=0.23838-y-\min(y,0.013385)-\min(y,0.024994).
\]
Let $L_1$ indicate
\[
 21356\le j\le23837,\qquad
 H(k/n)\le b(k/n)\quad\text{for each occurring }k.
\]
Put $L_*:=L_0+L_1$ with $L_0$ of Definition~\ref{def:ang_short_square}.
\end{definition}

\begin{lemma}[One unrestricted partner]\label{lem:ang_free_pair}
For a retained root with $L_*=1$ paired with any retained root of
total at most $Y$, we have $g_i\pi\in\mathcal E$ on the paired moduli.
\end{lemma}
\begin{proof}
The retained total $s$ on $L_1=1$ lies in $[(j-32)/n,j/n]\subset[2587d,2892d]$,
so the indicators are disjoint. Through combined total $0.4999$
use Lemma~\ref{lem:dist_local}, which covers $L_0=1$.
Otherwise use the enlargement of Lemma~\ref{lem:dist_lift} with
$T:=0.52498$, since $0.23838+Y=T$. Its proof uses only the size
and unit lists. Assign shared primes to the unrestricted partner.
For $y>2\eta$ the sum of lengths at least $y$ from the first root
is at most $H(y)$ since each such prime belongs to a coordinate
of length at least $y$. When $H(y)>0$ use the least occurring
$k\ge ny$ and monotonicity to obtain $H(y)\le b(y)$.

For the four capacities of Definition~\ref{def:dist_cap} at this $T$,
put all primes longer than $2\eta$ from the unrestricted partner
in part one. Their total $u$ satisfies $u\le Y<d_1$.
Place the remaining primes longer than $2\eta$ in decreasing order
wherever they fit. At a first failure of length $y$ the used length
is at most $u+H(y)-y$. All four deficits are below $y$. Thus
\[
 \begin{aligned}
 \theta&<u+H(y)+y+\min(y,d_1-u)+\min(y,d_4)\\
 &\le Y+H(y)+y+\min(y,0.013385)+\min(y,0.024994)\\
 &\le T,
 \end{aligned}
\]
where the first step sums the used length and deficits, the second
uses $u+\min(y,d_1-u)=\min(u+y,d_1)$ and $d_4\le0.024994$,
and the third uses $H(y)\le b(y)$. This contradicts $\theta>T$.
Finish with the primes of length at most $2\eta$ as in
Lemma~\ref{lem:dist_four}.

For each occurring prime length $y>2\eta$ the combined tail plus $y$
is below $\theta$. Indeed it is at most $Y+H(y)+y\le T$ when
$H(y)>0$, and otherwise at most $Y+0.14825$. Thus the interval
argument of Lemma~\ref{lem:dist_mesh} gives the same dense divisibility.
In the proof of Lemma~\ref{lem:dist_shortpairs} the grouped case
now uses this placement in Lemma~\ref{lem:dist_bilinear}, and the
three smooth factors use this mesh in Lemma~\ref{lem:dist_short}.
The localization and the long smooth factor use no further parent
condition. Take the regular box consisting of the prime.
\end{proof}

\begin{lemma}[Additional square]\label{lem:ang_free_mass}
With Definition~\ref{def:ang_second_form} we have
\[
 \lim_x (L_1\Gamma,L_1\Gamma)_{x,C_2}>0.000008250 .
\]
\end{lemma}
\begin{proof}
Use the $13$ by $4$ matrix $E(s)$ of the insertion rows $E_i^B(s)$
in Lemma~\ref{lem:ang_charged_value}, in the order $F_V,F_U,G_V,G_U$.
The same limiting integral applies with the additional cuts since
the coordinate walls are null. On these roots every coordinate has
length at most $0.1$ by $k/n\le b(k/n)$ at the largest $k$.
Also $Y-s<0.14825$. Hence $\rho=1$ for both the retained and
inserted lengths. For a lower bound keep just the cells in which
the multiplicity of $k$ is at most $r_k$, taking
\[
 r_k:=12,5,3,2,1\quad\text{on successive ranges ending at }
 123,370,1111,3333,10000.
\]
This restriction discards nonnegative squares.

For each pair $i,i'$ of profile rows set
$h_k:=\int_{(k-1)/n}^{k/n}P_i(t)P_{i'}(t)\d t$.
Start with $p_{0,0}:=1$ and all other entries zero.
For $k$ from $10000$ down to $1$ replace the array simultaneously by
\[
 p'_{m,l}:=\ind_{l\le nb(k/n)}
 \sum_{a=0}^{\min(m,r_k)}\binom ma h_k^a p_{m-a,l-ak},
 \qquad 0\le m\le32,\quad 0\le l\le23837 ,
\]
using zero for missing entries. Define $G_j(i,i'):=p_{32,j}$.
Indeed choosing $a$ of the $m$ labeled sites gives the binomial
factor and the accumulated index at this stage is $nH(k/n)$.
The extra tests at unoccupied bins follow by monotonicity.
Thus $G_j$ is the Gram matrix of the thirteen products on the
kept cells with index $j$.

Write $[Z]_j:=\tr[C_2 Z^\top G_jZ]$, $s_j:=(j-16)/n$,
$\delta:=16/n$, and sum over $21356\le j\le23837$. Put
\[
 S_0:=33\sum_j[E(s_j)]_j,\qquad
 S_1:=33\delta\sum_j\int_{s_j-\delta}^{s_j+\delta}[E'(v)]_j\d v .
\]
The insertions are continuous and piecewise smooth. Replacing $E(s)$
by $E(s_j)$ costs at most $\sqrt{S_1}$ in the square norm.
Indeed at each retained point integrate the derivative against the
fixed thirteen products from $s_j$ to $s$, apply Cauchy--Schwarz
on this segment of length at most $\delta$, then extend the integral
of the square to the indicated interval. Integration over the retained
points gives the claim.

Here are details for reproducing the bounds
$10^6S_0>8.449$ and $10^6S_1<0.001176$.
Use the nodes and rates in Lemma~\ref{lem:ang_coord} and outward
arithmetic with $130$ binary digits. For $h_k$ use eight Gauss nodes.
On midpoint disks of radius $0.0014$ use $|P_i|<194$, so with
$r:=1/280$ the error is at most
$2(194)^2r^{16}/(n(1-r))$ by exactness through degree fifteen.
The entries $h_k$ exceed $10^{-7}$. The recurrence may use them
with relative error below $10^{-12}$ and round positive operations
to nearest with $53$ binary digits. Enclose each nonzero final entry
by relative radius $10^{-9}$. Indeed each contributing product has
$32$ input factors and fewer than $10^6$ roundings along its expansion,
since a step uses at most $12$ powers, $13$ summands and exact binomial
coefficients. Positivity and
$(1+10^{-12})^{32}(1+2^{-53})^{10^6}<1+2\cdot10^{-10}$
suffice for this allowance.

For each rate $\ell$ and affine row $A$ of slope $m$ on a knot
interval ending at $z$, evaluate its insertion with this exponential as
\[
 F(s):=A(s)/\ell+m/\ell^2+
 e^{-\ell(z-s)}(F(z)-A(z^-)/\ell-m/\ell^2).
\]
This follows by integration from $s$ to $z$, starting the backward
recursion at $F(Y)=0$. Multiply by $b_{i\nu}$ and sum in $\nu$
for $E$, differentiating inside each piece for $E'$.
For $S_1$ cut at multiples of $1/n$ and at the knots, using nine
Gauss nodes per piece. One may sum the active $G_j$ before contraction.
On the same disks each derivative entry has modulus below $10^6$
by the formula, since $|A|<11$ on the real pieces by their endpoints,
$|m|<10200$, $|F(z)|\le11/\ell$ and
$\sum_\nu |b_{i\nu}|e^{0.0014\ell_\nu}<194$.
Every entry of the active sum is at most $1.04^{32}<4$ by
Lemma~\ref{lem:ang_coord}. Thus the quadrature error is at most
\[
 2\cdot33\delta(0.026)\cdot4\cdot169\cdot515\cdot10^{12}
 r^{18}/(1-r)<10^{-21}
\]
by exactness through degree seventeen and the entry sum for $C_2$
in Lemma~\ref{lem:ang_second_means}. Consequently
\[
 10^6\lim_x(L_1\Gamma,L_1\Gamma)_{x,C_2}
 \ge10^6(\sqrt{S_0}-\sqrt{S_1})^2
 >(\sqrt{8.449}-\sqrt{0.001176})^2>8.250 ,
\]
where the first step uses the triangle inequality on the kept cells,
the second uses the two bounds and the third follows by squaring.
\end{proof}

\subsection{A square supported off the exclusions}

\begin{definition}[Tests on the retained primes]\label{def:ang_clear}
At a deletion put $a_0:=0.21324$, $a_1:=0.23838$, $q:=0.026$ and
$(z_1,z_2,z_3,z_4):=(0.1,0.06,0.04,0.03)$.
Let $\mathscr T$ indicate the following conditions on the $32$ retained
coordinates of total $s$. Require $a_0\le s\le a_1$. The list of
prime lengths at least $q$ must be empty or have size $m\le4$ with
all entries at most $z_m$.

Write $S_y$ for the sum of prime lengths strictly below $y$.
Require $S_y\ge c(s)$ in each of the following tests.
\begin{itemize}
\item For $1\le j\le12$ divide $[0.007\cdot 2^{-j},0.014\cdot 2^{-j}]$
into three equal intervals $[y,u]$. Set $c(s):=3u$. Omit one retained
coordinate from $S_y$, testing each of the $32$ choices.
\item For $y:=j/2000$, $14\le j\le51$, set $u:=y+0.0005$ and
\[
 c(s):=\max(0.013662+1.5u+0.000035825/y,s-b(u)),
\]
with $b$ of Definition~\ref{def:ang_free_pair}. Use all retained coordinates.
\end{itemize}
\end{definition}

\begin{lemma}[An additional term in the prime mean]\label{lem:ang_clear_pair}
In the lower bounds for $A^\flat,A^\circ$ used in
Lemmas~\ref{lem:ang_second_means} and~\ref{lem:ang_cap_ratio} one may add
$\liminf_x(\mathscr T\Gamma,\mathscr T\Gamma)_{x,C}$
with $C=C_2,C_*$ respectively.
\end{lemma}
\begin{proof}
Insert any coordinate up to full total $E$, taking $E=X$ in the inner
range and $E=Y$ in the outer range. After any subsequent deletion
the small sum below $v$ is at least $1.5v$ for $2\eta\le v<0.007$,
by the first group of tests with $y\le v\le u$. This suffices in
Definition~\ref{def:ext_smalltest}. At the fine cutoffs from $0.007$
through $0.0255$ the rounding cost is at most $0.000125Y/y$.
Thus the full rounded tail in length units is at most
$E-0.013662-1.5u$, which is at most $\min(c_*-1.5u,e_*-3u)$
by Definition~\ref{def:ext_test}. At the remaining cutoffs it is at most
$0.12+Y-a_0+0.000035825/q<0.1975$, below both floors.
Definitions~\ref{def:ext_rounded}, \ref{def:ang_round} and~\ref{def:ang_roots}
therefore give $\mathscr T\Delta=0$.

For $2\eta\le v<q$ the retained prime tail is at most $b(v)$
since $s-S_y\le b(u)$ on the interval containing $v$.
Through $0.06$ above this range the tail is at most $0.12<b(0.06)$.
A nonempty tail above $0.06$ is at most $0.1<b(0.1)$ and requires
$v\le0.1$. Thus the proof of Lemma~\ref{lem:ang_free_pair} applies
with the actual retained prime tail in place of $H(v)$.
Indeed $s+Y\le0.52498$, and after assigning shared primes to the
unrestricted partner the tail can only decrease. This gives both
the four capacities and the divisor mesh required in the proof
of Lemma~\ref{lem:dist_shortpairs}.

Only in the completed square of Lemmas~\ref{lem:ang_short_square}
and~\ref{lem:ang_second_means} replace $L_0\Gamma$ by
$Z:=(L_0+\mathscr T)\Gamma$. Both products involving $Z$ pass to
ordinary products by the preceding comparison, Lemma~\ref{lem:dist_local}
for $L_0$ and Lemma~\ref{lem:prime_mean}. The insertions are bounded
by Lemma~\ref{lem:ext_prime_mass}. Now $2587d<a_0$, so $L_0\mathscr T=0$.
By diagonality the change apart from $o(1)$ is
\[
 2(\mathscr T\Gamma,\bar\Gamma)_{x,C}
 -(\mathscr T\Gamma,\mathscr T\Gamma)_{x,C}
 =(\mathscr T\Gamma,\mathscr T\Gamma)_{x,C},
\]
since $\mathscr T\bar\Gamma=\mathscr T\Gamma$.
Thus the linear term, the switching estimates and the inner prime
bound are unchanged. This calculation starts with $L_0$ alone.
\end{proof}

\begin{lemma}[Mass on the retained prime tests]\label{lem:ang_clear_mass}
In the order $C_2,C_*$ the limits of
$(\mathscr T\Gamma,\mathscr T\Gamma)_{x,C}$ are greater than
$0.0000091477,0.0000074129$, respectively.
\end{lemma}
\begin{proof}
Let $E(s)$ have entries $E_i^B(s)$ from Lemma~\ref{lem:ang_charged_value}.
Index its rows by $F_V,F_U,G_V,G_U$ in this order and its columns by $i$.
Set $z_i:=\prod_{l=1}^{32}P_i(t_l)$, with $t_l$ the retained lengths.
Integrate $33z^\top E(s)^\top C E(s)z$ over the indicated roots
with $s=\sum_l t_l$. This gives the limit by the insertion
calculation in that lemma and Lemma~\ref{lem:ext_split} at the smallest cutoff.
The cuts have null boundaries by the densities and the repeated-prime
error is $o(1)$ by Lemma~\ref{lem:dhl33_bare}.

We give the transform of the measure with only the list restriction.
Use the extension of the small-prime density $\rho_y$ to $t\ge0$
given by convolution of Lebesgue measure on the half-line with
$\sum_{j\ge0}(-1)^j(\ind_{v\ge y}\d v/v)^{*j}/j!$.
The term at zero is the unit atom. This locally finite formula holds
through $Y$ by inclusion and exclusion of primes of length at least
$y$ from Lemma~\ref{lem:ext_prime_mass}. In each fixed selection the
residual factor contributes Lebesgue measure, the selected primes
contribute $\d v/v$ as in Lemma~\ref{lem:ext_split}, and repeated primes
have negligible mass. Equivalently one may first remove primes above
$a$ and then apply that lemma to the capped coordinate.
Multiplying by $t$ and distributing the length over the convolution
factors gives
\[
 t\rho_y(t)=\int_{\max(0,t-y)}^t\rho_y(v)\d v.
\]
Indeed a distinguished prime cancels the part through $t-y$ of the
integral from the Lebesgue factor. Thus $\rho_y$ is one through $y$,
positive by the integral identity and decreasing thereafter by
differentiation. Iteration gives $\rho_y(t)\le1/\lfloor t/y\rfloor!$.

Put $I(w):=\int_0^1(1-e^{-wv})\d v/v$,
$J_{b,c}(w):=\log(c/b)+I(bw)-I(cw)$ and
$K(w):=\int_1^\infty e^{-wv}\d v/v$ for $\Re w>0$ in the last integral.
Set $\gamma:=I(1)-K(1)$. We have
\[
 \mathcal D_y(w):=\int_0^\infty e^{-wt}\rho_y(t)\d t
 =e^{-K(yw)}/w=y\exp(\gamma-I(yw)),
\]
where the first equality after the definition uses the convolution
series for $\Re w>0$ and the second follows by differentiation and
evaluation at $yw=1$. The final expression holds everywhere by the
factorial bound. Also $J_{b,c}(w)=\int_b^c e^{-wv}\d v/v$.

Fix $i,j$ and a parameter $\lambda$. At site $l$ put
$w_{\mu\nu}:=\lambda+\ell_\mu+\ell_\nu$ with the rates of
Definition~\ref{def:ang_coord}. For $1\le m\le4$ form the polynomial
\[
 H_{l,m}(v):=\sum_{\mu,\nu}b_{i\mu}b_{j\nu}
 \mathcal D_y(w_{\mu\nu}+h_l)e^{J_{y,q}(w_{\mu\nu})}
 \sum_{r=0}^m\frac{v^r J_{q,z_m}(w_{\mu\nu})^r}{r!}.
\]
Form the matrix $W$ entrywise by
\[
 W_{ij}:=\prod_l H_{l,1}(0)+\sum_{m=1}^4[v^m]\prod_l H_{l,m}(v).
\]
This integrates $z_i z_j$ with factor
$\exp(-\lambda s-\sum_l h_l S_{y,l})$ over the extended measure,
where $S_{y,l}$ is the contribution of site $l$ to $S_y$.
Indeed the exponential in $J_{y,q}$ accounts for primes in $[y,q)$,
and the coefficient counts exactly $m$ primes in $[q,z_m]$ and none
higher. In particular two marks at the same site carry the factorial
denominator. Removing the list restriction and summing over all primes
above $y$ would give Lebesgue measure at each site by convolution
inversion. Thus the extended measure is positive and dominated in the
length variables by product Lebesgue measure.

For the mass before the small-sum tests take $y=q$ and $h_l=0$.
Write $W_k$ for $W$ at $\lambda_k:=128+8\pi\mathrm i k$ and put
\[
 R(s):=4\sum_{|k|\le256}e^{\lambda_k s}W_k .
\]
Integrate $33\sum_{i,j}(E^\top C E)_{ij}R_{ij}$ from $a_0$ to $a_1$.
The full series gives the density with period $1/4$ after damping
and restoring the exponential. This follows by the Fourier coefficient
formula and absolute convergence below. Since $a_1<1/4$, the other
translates cost at most $2500/(e^{32}-1)$ per entry. Indeed the
undamped density is bounded by $729(1.04)^{31}<2500$ by
Lemma~\ref{lem:ang_coord} and convolution.

For $|k|>256$ integration by parts bounds $|K(qw_{\mu\nu})|$ by
$2/(8\pi q|k|)$. Thus coefficient $r$ in $H_{l,m}$ is bounded by
$0.115(256/|k|)\log(z_m/q)^r/r!$ by the bound $27$ for each
absolute row sum in Lemma~\ref{lem:ang_coord}.
The multiplier after taking products is at most
$1+\sum_{m=1}^4(32\log(z_m/q))^m/m!<900$.
The omitted series therefore costs at most
$8e^{128a_1}900(0.115)^{32}256/31<10^{-12}$ per entry by integral
comparison.

To charge one failed test choose $h>0$, $\beta>0$, take
$\lambda:=-\beta$ and use $h_l:=h$ except at an omitted site where
$h_l:=0$. Let $f$ interpolate $c$ linearly at $a_0,a_1$ and the
profile knots between them. Then $f\ge c$ by convexity. Put
\[
 U(v):=\exp((h(f(v)-f(a_1))-\beta v)/2)E(v),\qquad
 p(V):=33\sum_{i,j}W_{ij}(V^\top C V)_{ij}.
\]
Divide each interpolation interval into eight equal panels $I$.
An upper bound for the charge is
\[
 n e^{hf(a_1)}\{\frac{p(U(a_0))+p(U(a_1))}{2}
 +\sum_I\sqrt{\int_I p(U(v))\d v\int_I p(U'(v))\d v}\},
\]
with $n:=32$ for the first group and $n:=1$ for the second.
Indeed on a failure multiply the integrand by $e^{h(f(s)-S_y)}\ge1$.
After extracting the weight of $W$ the remaining square apart from
$e^{hf(a_1)}$ is $F(s)$ for $F(v):=33\|U(v)z\|_C^2$.
For each fixed $z$ we have
\[
 2F(s)\le F(a_0)+F(a_1)+\int_{a_0}^{a_1}|F'(v)|\d v
\]
by integrating from each endpoint to $s$ and adding. Here $F$ is
continuous and piecewise smooth. Remove the restriction on $s$ on
the right. Cauchy--Schwarz on each panel in $v$ and the tilted
measure gives the stated charge, with a union over omitted sites.

Use $(h,\beta):=(5/y,40)$ in the first group. In the second take
$(h,\beta)$ from the first triple $(j_*,h,\beta)$ with $j\le j_*$ in
\[
 \begin{aligned}
 &(18,530,55),(22,470,60),(27,430,65),(31,380,70),(35,320,75),\\
 &(40,280,80),(44,260,90),(47,245,100),(49,245,110),(51,245,120).
 \end{aligned}
\]
Here are details for reproducing the finite bounds. Use outward
intervals starting at $208$ bits and increase precision as needed for
absolute radii below $10^{-17}$ in the final sums. One may evaluate
$I(w)$ by summing $(-1)^{r-1}w^r/(r\,r!)$ from $r=1$, using twice the
first omitted modulus beyond $2|w|$ for the remainder, and $K(1)$ by
integrating $e^{-t}/t$ from $1$ to $200$ with tail below $e^{-200}/200$.
For example expand the reciprocal geometrically and the exponential
by its Taylor series at the midpoint of each unit interval through
degree $180$, with respective remainders bounded by
$2(1/3)^{181}$ and $2(1/2)^{181}/181!$.

Use the exponential insertion formula of Lemma~\ref{lem:ang_free_mass},
with $U$ of Definition~\ref{def:ang_profile} zero immediately to the
right of knot $94$. On each of the twelve knot intervals clipped to
$[a_0,a_1]$ use $22$ equal panels with $32$ Gauss nodes for the mass
and eight equal panels with $48$ nodes for the charges. The largest
entry moduli of $W_k$ for the retained modes and of $W$ for the $74$
tests are below $0.00008$ and $1$, respectively, by direct summation.
The mass rule applied to $33\tr[E^\top C E]$ gives less than
$0.0054$ in both cases. Its integral is below $0.00541$ by the same
analytic error bound as for the mass below, taking the identity in
place of $R$. By positive semidefiniteness the sum of absolute entries
is at most thirteen times the trace. Hence the integrated density
errors cost less than $13(0.00541)(3.3\cdot10^{-11})<2.4\cdot10^{-12}$
in the mass.

On midpoint disks of radius $0.0012$ each branch of $E$ has entries
below $40000$ in modulus. Indeed continue the insertion from a real
point along a segment of length at most $0.0012$ on its affine piece,
keeping the remaining integral on the real line. The affine entries
are bounded by $11+10200(0.0012)$ by Lemma~\ref{lem:ang_free_mass},
and $|P_i|<194$ by Lemma~\ref{lem:ang_coord}. The entries of $R$
are bounded by $4(513)(0.00008)e^{128(a_1+0.0012)+8\pi(256)(0.0012)}
<10^{16}$. On disks of radius $0.001$ the entries of $U,U'$ are below
$10^9$ by Cauchy's estimate with radius increment $0.0002$.
Indeed the real exponential factor on the panel is at most one,
and on its $0.0012$-neighborhood it is below two in modulus since
$|hf'-\beta|\le530$ on each piece. The total error per integral is
at most
\[
 2(0.026)33(515)169 M^2 D r^{2k}/(1-r)
\]
by Taylor expansion, positive quadrature exact through degree $2k-1$
and the absolute matrix sums in Lemmas~\ref{lem:ang_short_mass}
and~\ref{lem:ang_second_means}. For $(M,D,r,k)$ take
$(40000,10^{16},0.041,32)$ and $(10^9,1,0.135,48)$,
respectively, where $r$ bounds half the panel width divided by the
disk radius. These errors are below $10^{-57}$ and $10^{-60}$.

In millionths the mass sums before errors exceed $9.1685785,7.4352306$.
The sums of charges including errors are below $0.020846,0.022294$,
respectively, with the first group below $0.000964$ in both.
Subtracting the charges and the mass errors gives the assertion.
\end{proof}

\subsection{Simultaneous bounds for the signed terms}

\begin{lemma}[A common exterior bound for the signed terms]\label{lem:ang_joint_charge}
There are prices $0\le C_U^{\rm j}\le C_U$ and $0\le C_V^{\rm j}\le C_V$
for which the corresponding form of Definition~\ref{def:ang_prime_charged}
satisfies
\[
 \begin{aligned}
 Q_\pi(U,V)&\ge Q_c^{\rm j}(U,V)-0.00000211005+o(1),\\
 \lim_x Q_c^{\rm j}(\widetilde U,\widetilde V)&>0.56436116289.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Keep the heights and weights of Definitions~\ref{def:ang_band_heights}
and~\ref{def:ang_band_cost}. Replace the two portions and their charges
at $k+l=6467$, $l\le3179$. Starting at $532985\eta-kd$, cut at
$T_i-kd$ with successive values of $T_i/\eta$ given by
\[
 \begin{array}{rrrrrrrr}
 532992&533000&533008&533013&533017&533021&533024&533027\\
 533028&533029&533030&533031&533032&533033&533034&533035.
 \end{array}
\]
On portion $i$ set $a:=4T_i-1.702879$, $b:=1-2a$.
Take $G_0,D_0'$ from the first row of Definition~\ref{def:ang_band}
through $i=4$ and the second thereafter. Use its restriction $G_i$
at these $a,b$, and denote its coefficient $c_j$ by $c_i'$.
Write $R_i$ for the part of $U(l)$ on which this offer is used.

Fix $t\in\{0,1,2\}$ and put $T:=T_i-82t\eta$.
Use $M,E,\epsilon$ of Definition~\ref{def:ang_band} at $T$, keeping
$a,b$ fixed as in Lemma~\ref{lem:ang_penult}. If $\epsilon\le0$ put
$Q_{it}:=0$ with zero charges. Otherwise put
\[
 \begin{aligned}
 c&:=1-T-\eta/8-2(M+\epsilon)-8(2T-1+\eta/4+25\eta/12)/3-3\eta/100,\\
 v&:=\eta(\lfloor3c/(2\eta)\rfloor-1),\qquad r:=2v,\qquad
 g:=\max(v,\eta(\lceil14\epsilon/\eta\rceil+1)),\\
 \mathcal P&:=[v,g)\cup[r,b),\qquad
 \mathcal R:=[0,v)\cup[g,r).
 \end{aligned}
\]
Define $Q_{it}$ as $Q_*$ in Definition~\ref{def:ang_signed} with
$\delta:=v$, requiring the primes of the three $d_j$ to have lengths
in $\mathcal P$ and those of the $n_j$ to have lengths outside
$\mathcal R$. Retain all the cuts on $X_j,y_j,s$ there.

We claim that
\[
 [R_i,Y_k]_\pi=[R_i,Y_k]_{G_i}
   +2c_i'\sum_{t=0}^2[R_i,Y_{k,k-t}]_{Q_{it}}+o(1).
\]
In the bilinear step of Lemma~\ref{lem:ang_band_replace} use
$532992\le T_i/\eta\le533035$, $297108\le D\le297110$ and
$-390\le Z\le0$. With $d_1:=0.297110$ we have $d_2\ge0.13197775$,
$d_3\ge0.070350$, $d_2+d_3=0.20288975$, so the placement of
Lemma~\ref{lem:ang_final_range} applies. The five minima by the same
endpoint substitutions in Lemmas~\ref{lem:apply_margin}
and~\ref{lem:ang_cap_bilinear}, in units of $\eta$, are
\[
 3/4,\qquad1160625/32,\qquad4419/128,\qquad
 8366637499/400000,\qquad272917/96.
\]
Here $0.42908<\sigma<0.42966$, $h<0.06608$, $2\theta-\sigma<0.637$
and $l>0.14069$. In the marked cases $a$ does not exceed the source
cutoff, $a+0.255-b\le0.542783<1-a$, $0.255<2b$ and
$1-a-0.25-(2(T_i+5\eta)-0.75+15\eta)>4600\eta$.
This gives the same replacements up to the three high free pairs.

For these pairs use the shorter lift at $T$ since $d>82\eta$.
For indices at most $k-3$ take $T:=0.532789$, which gives
$M>(3(0.429261)-1)/2$. Thus Lemma~\ref{lem:pr_shorter_lift} suffices
there and whenever $\epsilon\le0$. In the remaining cases replace the
two prime intervals of the expansion in Lemma~\ref{lem:ang_band_replace}
by $\mathcal P,\mathcal R$. They partition $[0,b)$, so
$R_b=\mu_{\mathcal P}*\mu_{\mathcal R}*1$.
The cancellation with $Q_{it}$ holds as there when the total length
on $\mathcal R$ is at most $7e$, with $e:=\mu-M>0$.
For larger totals we have $10.5\epsilon<v\le g<r$ by substitution.
If any prime on $\mathcal R$ reaches $7e$, select a largest such
prime in both copies below $v$, in one copy otherwise since $g>14\epsilon$.
If none does, adjoin the primes to first crossing of $7e$. Write $p$
for the final length and $u$ for the preceding total. When $u+p\le v$
select the product in both copies. Otherwise select the preceding
product in both and the last prime in one. In this case
\[
 7e<v-7e/2<u+p/2<10.5e<v,
\]
where the first and fourth steps use $10.5\epsilon<v$, the second
uses $u+p>v$ and $p<7e$, and the third uses $u,p<7e$.

Thus $7e\le w\le v$ up to the localization errors allowed in
Lemma~\ref{lem:ang_band_replace}. The separation there only adds
fixed interval cuts. Use the same endpoint tests for the three margins
of Lemma~\ref{lem:pr_fact_cubic} with $w:=v$ for the first and $w:=7e$
for the second. Over all $(i,t)$ with $\epsilon>0$ the minima in
units of $\eta$ are $1721/1800,1489/1800,1410767/24$, respectively.
This proves the claim by Lemma~\ref{lem:prime_mean}.

For fixed $t$ we next bound all $|Q_{ht}|$ with $h\le i$ by a
common exterior majorant. Omit zero tests. In the notation of
Lemma~\ref{lem:ang_band_square} the restrictions on $s,y_j$ become
\[
 M-6\epsilon\le P\le M+\epsilon,\qquad
 \max(b+P,b+7M/6-P/6)\le X_j\le a-P .
\]
These regions increase with $i$ since $M,b$ decrease and
$a,M+\epsilon$ increase. Also $[v,g)\cup[r,\infty)$ increases,
since $v,r$ decrease and $g$ increases once $g>v$.
Every constituent of $n_j$ exceeds the corresponding $b$ by the
pair exclusion as in Lemma~\ref{lem:ang_band_square}, since
$v>8\epsilon$. Each $n_j$ is a single prime or a pair.
A single has length above $0.28$ and each member of a pair has
length below $0.15$ by $E+8\epsilon-b<0.15$.

At cut $i$ mark all $m_0$ small primes and the primes of one block
$n_j$, with disjoint selections. Use the enlarged small prime set
$[v,g)\cup[r,\infty)$, lower bound $b$ on the block primes and
the displayed restrictions on $P,X_j$. Evaluate $s,y_j$ with the
parameters at $i$. Give a single and a pair respectively the weights
\[
 3^{m_0}\frac{(2s/3-h(s)-y_j)_+}{s-3h(s)},\qquad 3^{m_0},
\]
taking the fraction to be $1/3$ at $s=3$. These choices cover the
absolute sum at every cut up to and including $i$, hence the maximum.
Indeed, for three singles the fractions sum to at least one since
$\sum_j y_j=s$. Otherwise allocate each unordered partition equally
to its pairs. After marking a pair, four large primes in total give
one partition. With five the remaining single is uniquely determined
by its length. With six there are at most three pairings of the
remaining four primes, each charged one third. For each test its
small primes are determined by its own cutoff $b$ and their allocations
cost at most $3^{m_0}$.

Write $\Phi$ for the density bound below and $L,D$ for the single
and pair bounds in Lemma~\ref{lem:ang_band_square}. Put
\[
 C_{it}:=\Phi(L+D)^3(245/3)\epsilon^3/6,\qquad
 H_{it}:=\Phi(70L/9+28D)\epsilon^2/0.086,
\]
both zero for $\epsilon\le0$. Then
\[
 [R_i,R_i]_{|Q_{it}|}\le C_{it}\|R_i\|_x^2+o(1),\qquad
 [Y',Y']_{\max_{h\le i}|Q_{ht}|}\le H_{it}\|Y'\|_x^2+o(1)
\]
for $Y':=Y_{k,k-t}$. The first bound uses the volume and diagonal
mean of Lemma~\ref{lem:ang_band_square}. In the second use the
coprime auxiliary square there at $y:=0.086$, since
$P+X_j+2y\le a+0.172<0.6034$ and all remaining primes in a covered
assignment exceed $b$. The fraction is bounded with a possible
discontinuity only at the vertex on the projected region, so upper
step approximations suffice in Lemma~\ref{lem:prime_marks}.
For the single term integrate in $y_j$ from $h(s)$ to infinity,
then in $s$. This gives $\int_3^{10}2(s-3h(s))\,\d s/9=70/9$.
The pair term uses the original area $28$.

For reproduction put $p_-:=\lfloor(M-6\epsilon)/\eta\rfloor$,
$p_+:=\lceil(M+\epsilon)/\eta\rceil$, $r^\#:=r/\eta$, $v^\#:=v/\eta$,
$g^\#:=g/\eta$. Use $F_j,J_0$ in Lemma~\ref{lem:ang_band_square}
at $j_0:=r^\#$. Put $B(n):=0$ for $n<r^\#$ and
$B(r^\#):=\lceil3/r\rceil$. For $n>r^\#$ take
\[
 B(n):=\max_{\substack{r^\#<j\le n\\ j\equiv r^\#+1\pmod{100}}}
 \lceil3F_{\min(j+99,n)-r^\#}/((j-1)\eta J_0)\rceil .
\]
This bounds the density on $[r,n\eta]$ using only marks at least $r$,
by monotonicity of the cumulative mass on each interval.
Set $q:=(g-v)/(g+v)$ and $z:=6q(1+q^2/(3(1-q^2)))$.
The logarithm series gives $3\log(g/v)\le z$. With $N:=\lfloor p_+/v^\#\rfloor$
take the ceiling of
\[
 \sum_{m=0}^N B(p_+-mv^\#)z^m/m!
  +\frac3v\sum_{\substack{1\le m\le N\\mg^\#\ge p_-}}z^{m-1}/m!
\]
for $\Phi$. The first sum integrates out $m$ marks in $[v,g)$,
leaving at least one mark of length at least $r$. The second allows
only marks in $[v,g)$, integrating all but one. For $t=0$ at
$i=4,8,16$ the ceilings are $2542,3138,6624$.

Take $\lambda_{i0}$ equal to $0.0331,0.0272,0.015$ on successive
ranges ending at $4,8,16$, and $\lambda_{i1}$ equal to $0.020,0.008$
through $8,16$. Put $\lambda_{i2}:=0.001$ throughout and $\lambda_{17,t}:=0$.
For fixed $t$ put $W:=\max_i\lambda_{it}|Q_{it}|$. Then
\[
 W\le\sum_{i=1}^{16}(\lambda_{it}-\lambda_{i+1,t})\max_{h\le i}|Q_{ht}|
\]
by retaining the terms from a maximizing index onwards.
In the bracket with $Y'$ write $Z_i$ for the evaluated $R_i$ and
$Z'$ for the evaluated $Y'$. Pointwise,
\[
 4|Z'\sum_i c_i'Z_iQ_{it}|
 \le W(Z')^2+4(\sum_i c_i'Z_iQ_{it})^2/W,
\]
by completing the square with zero quotient at $W=0$.
The quotients $Q_{it}Q_{ht}/W$ are bounded list tests with finitely
many affine cuts at a common positive lower cutoff. Thus for $i\ne h$
their mixed means vanish up to $o(1)$ by disjointness of the retained
intervals and Lemma~\ref{lem:prime_list} as extended in
Lemma~\ref{lem:ang_band_replace}, since $2(3179)d<0.52498$.
On the diagonal use $|c_i'|<1$ and $Q_{it}^2/W\le |Q_{it}|/\lambda_{it}$.

Consequently in units of $10^{-8}$ the inner additions, summed over
$t$, and the exterior additions at $k-t$ are
\[
 u_i:=\sum_{t=0}^2\lceil4\cdot10^8 C_{it}/\lambda_{it}\rceil,\qquad
 v_t:=\lceil10^8\sum_{i=1}^{16}(\lambda_{it}-\lambda_{i+1,t})H_{it}\rceil .
\]
Substitution gives $(v_0,v_1,v_2)=(740614,53365,119)$ and successive $u_i$
\[
 \begin{array}{rrrrrrrr}
 1530&22828&101301&205088&410189&647288&890109&1201774\\
 2617083&3101427&3668645&4321822&5083542&5959809&6979206&8146018.
 \end{array}
\]
Use $\lceil JD_0'/\beta_k\rceil+10^{-8}Ju_i$ for the new second
price. The term with $G_i$ uses the same slots and neither overlap,
as in Lemma~\ref{lem:ang_band_charge}. For $k\ge3288$ add $10^{-8}v_t$
to the total multiplier at $k-t$ before the harmonic substitution.
Indeed $\|Y'\|_x^2=W_{k,k-t}$ also after that substitution.

Repeat the two sums in Lemma~\ref{lem:ang_band_charge}, choosing
by the original right endpoints first, with the sixteen offers above
in place of the two there. In units of $1/J$ the sums are
\[
 495667354047328712750391,\qquad75242979212271544502073.
\]
All exterior multipliers lie in $(0,1.529)$. Direct comparison with
Definition~\ref{def:ang_cost} gives strict decreases at all $2959$
positive inner and $287$ exterior prices, with zeros unchanged.
Subdivide at the new cuts as in Definition~\ref{def:ang_mesh}.
Only the inner price can decrease further. This defines
$C_U^{\rm j},C_V^{\rm j}$ and preserves Definition~\ref{def:ang_icap}.
Lemma~\ref{lem:ang_final_charge} now gives the prime bound by its
same summation, shifted estimate and exceptional charges.

The upper sums before subdivision in Lemma~\ref{lem:ang_charged_value}
are strictly below $0.00244734786$ for the inner charge and
$0.00246772571$ for the exterior charge. In the subtraction of
Lemma~\ref{lem:ang_mesh_charge} the five successive counts are
\[
 3040,\qquad3230,\qquad16245,\qquad28305,\qquad10405.
\]
The integer decreases sum to $1508052907699108728087$.
With the same lower sums on the cut panels,
the decrease exceeds $1477.073$ billionths at $6467$ and $1726.361$
billionths elsewhere. Thus
\[
 \begin{aligned}
 \lim_x Q_c^{\rm j}(\widetilde U,\widetilde V)
 &>1.23402991181-0.66475687878\\
 &\qquad-0.00244734786-0.00246772571+3203.43\cdot10^{-9}\\
 &=0.56436116289,
 \end{aligned}
\]
where the first step combines Lemma~\ref{lem:ang_charges} with these
costs and decreases, and the second is subtraction.
\end{proof}

\begin{lemma}[Reweighted deletion]\label{lem:ang_joint_delete}
With the prices of Lemma~\ref{lem:ang_joint_charge} we have
\[
 Q_\pi(U,V)\ge Q_c^{\rm j}(U,V)-0.00000183873+o(1).
\]
\end{lemma}
\begin{proof}
We refine the three charges in Lemma~\ref{lem:ang_shift_price} on
the sets of Definition~\ref{def:ang_final_pairs}. For $C=U,V$
respectively set
\[
 \begin{aligned}
 (E_C,a_C,c_C,m_C)&:=(X,0.16322,0.40236,4),(Y,0.19922,0.35836,5),\\
 W_{Cj}&:=c_C(32(E_C-(j-1)d+10^{-6})+(m_C+1)(jd-a_C)).
 \end{aligned}
\]
Write $s$ for the full total, $t$ for the retained total and $z:=s-t$.
As in Lemma~\ref{lem:ang_final_mass} at most $32$ sites can be
deleted, with lengths summing to at most $s-a_C$.
Use the weight $c_C(E_C-t+m_C z+10^{-6})$ in Cauchy--Schwarz for
insertion. The reciprocal sum is at most $1+o(1)$ uniformly by
Lemma~\ref{lem:ext_mask_coordinate}, since
\[
 \int_0^{E_C-t}\frac{\d z}{E_C-t+m_C z+10^{-6}}
 \le\frac{\log(1+m_C)}{m_C}<c_C,
\]
where the first step follows by integration and the second by the
logarithm series at $m_C/(2+m_C)$ through degree $99$ with geometric
remainder. The offset permits uniform partial summation. Summing over
deletions on panel $j$ gives $W_{Cj}$ since
$E_C-t+m_C z=E_C-s+(m_C+1)z$.

Use panels $2588$ through $3189$ for $U$ and $3191$ through $3477$
for $V$. Write $n$ for the last index and $p_i$ for the maximum
price on panel $i$ before the final subdivisions in
Lemma~\ref{lem:ang_joint_charge}. Put $b_j:=n-j+150$ for $U$ and
$b_j:=n-j+300$ for $V$. Start with $q:=n$ and $c:=0$. Among the
remaining $i\le q$ with $p_i>0$ choose the smallest minimizer of
\[
 D_i:=\frac{1/p_i-c}{\sum_{j=i}^q b_j}.
\]
Set $B_{Cj}:=d/(b_j D_i)$ for $i\le j\le q$ and replace
$(q,c)$ by $(i-1,1/p_i)$. Repeat until no eligible index remains.
Use zero on all unassigned panels.

At each stage the reciprocal sum $\sum_{j>q}d/B_{Cj}$ through $n$
equals $c$. The new sum from the chosen $i$ equals $1/p_i$.
By minimality of $D_i$ the sum from any skipped $k\in[i,q]$ with
$p_k>0$ is at most $1/p_k$. For any earlier eligible $k$ one has
$1/p_k\ge c+D_i\sum_{j=k}^q b_j>1/p_i$, so each chosen minimum
is positive by induction. Hence
\[
 p_i\sum_{j=i}^n d/B_{Cj}\le1\qquad(p_i>0).
\]
For a retained root in such a panel take weight $B_{Cj}$ on
insertions ending in panel $j$. That panel has insertion mass at most
$d+o(1)$ by Lemma~\ref{lem:ext_mask_coordinate}. Thus the price times
the reciprocal sum is at most $1+o(1)$, giving $32B_{Cj}$ on each
full root. A zero price needs no estimate.

For $3191\le r\le3455$ take $i(r)$ of Definition~\ref{def:ang_extra_index}.
Charge only $D_r^+:=(C_V^{\rm j}(i(r))-C_V^{\rm j}(r))_+$ on the
shifted roots in retained panel $r$. When $D_r^+>0$ put
\[
 A_r:=10^{-12}\lceil 10^{12}\frac{4(3456-r)d}
 {\sum_{\nu=1}^{12}(4/D_r^+)^\nu/\nu!}\rceil .
\]
Otherwise put $A_r:=0$. For $3191\le j\le3455$ set
\[
 G_j:=\min_{h\in\mathcal H}(h(jd-0.2)/32+
 \max_{3191\le r\le j}(A_r-(h-4)(j-r-1)_+d)_+)
\]
with $\mathcal H:=\{4,4.25,4.5,4.75,5,5.25,5.5\}$. Put $G_j:=0$ elsewhere.
Full totals are below $3455d$ by Lemma~\ref{lem:ang_prime_support}.
For $D_r^+>0$ take insertion weight $A_r+4z$. Then
\[
 D_r^+\int_0^{(3456-r)d}\frac{\d z}{A_r+4z}
 =\frac{D_r^+}{4}\log(1+4(3456-r)d/A_r)\le1,
\]
where the first step is integration and the second uses the lower
sum through degree twelve for $\exp(4/D_r^+)-1$. Thus the same
reciprocal estimate holds.
On a full root subtract $hz$ from each weight. Since
$z\ge(j-r-1)_+d$, the remainder is bounded above by the maximum in
$G_j$. Each such deletion preserves the two shifted primes of total
length greater than $0.2$ by Lemma~\ref{lem:outer_two}. They are the
only primes of length at least $0.0405$ on the full root by the
finer outer test. Restoring the subtractions costs at most $h(jd-0.2)$.
The weights are independent of $h$, so minimizing on each full panel
gives $32G_j$.

Keep the counts and unweighted series of Lemma~\ref{lem:ang_final_mass}.
On each full panel insert the weight of its interval $j$.
The two recursions for $B$ give $175,55$ blocks respectively.
The maxima of $W_{Uj},W_{Vj},B_{Uj},B_{Vj},G_j$ on the respective
ranges are below $0.8,0.42,0.022,0.027,0.067$ by rational evaluation.
The quadrature sums in billionths for $F_V^2,F_U^2,(F_V-F_U)^2$
on the inner range are bounded by
\[
 \begin{array}{c|rrr}
 W_{Uj}&54.961&199.843&133.557\\
 B_{Uj}&1.988&3.059&1.602
 \end{array}
\]
and for $F_V^2$ on the outer ranges by $836.547,15.107,4.079$
with $W_{Vj},B_{Vj},G_j$ respectively. For $G_j$ use only the shifted contribution
as in Lemma~\ref{lem:ang_cross_mass}. Add $0.01$ times each weight bound and apply the matrix row
and scalar factor of Lemma~\ref{lem:ang_final_mass}. In the order
of the five maxima this gives $200.188,839.063,3.068,15.153,4.092$.

Use these estimates in the proof of Lemma~\ref{lem:ang_final_charge}
with the same $H$. The cost beyond $11.87$ billionths is at most
\[
 \begin{aligned}
 &32(4.092)+64\sqrt{3.068}\sqrt{15.153+4.092}\\
 &\qquad +2H\sqrt{200.188}\sqrt{839.063}<1826.855
 \end{aligned}
\]
in billionths by rounding the square roots up in units of $10^{-19}$.
This proves the claim.
\end{proof}

\begin{lemma}[Full Gram matrix on low failures]\label{lem:ang_low_gram}
On failures of Definition~\ref{def:ext_smalltest}, the limiting full squares
of $F_V,F_U,F_V-F_U$ in billionths are below $0.031,0.016,0.047$, respectively.
\end{lemma}
\begin{proof}
For a fixed deletion let $t$ be the retained total and $S_y$ the
sum of retained prime lengths below $y$. Take the $107$ values of $y$
in Definition~\ref{def:ext_mask_low}. A violation at $y'\in[y,27y/25]$
requires $S_y<1.62y$ and $t>c_y:=0.239258-1.62y$ by
Definition~\ref{def:ext_smalltest}. In particular $s\ge t>t_{77}$.
On this event $\exp(24.3-20c_y+20t-15S_y/y)\ge1$.

Write $z_i:=\prod_{l=1}^{33}P_i(t(r_l))$. Use the positive extension
in Lemma~\ref{lem:ang_clear_mass} of the measure of Lemma~\ref{lem:ext_split}
on each site, allowing any list of primes with lengths in $[y,a]$.
Sum the resulting product measures with the displayed exponential
over $y$ and the $33$ deletions. With $v_{mn}:=\ell_m+\ell_n$ and
$w_{mn}:=v_{mn}-20$ put
\[
 \begin{aligned}
 H_{ij}&:=\sum_{m,n} b_{im}b_{jn}\mathcal D_a(v_{mn}),\\
 K_{ij}(y)&:=\sum_{m,n} b_{im}b_{jn}\mathcal D_a(w_{mn})
 e^{I(yw_{mn})-I(yw_{mn}+15)},\\
 W_{ij}&:=33\sum_y e^{24.3-20c_y}H_{ij}K_{ij}(y)^{32}.
 \end{aligned}
\]
Then $W$ integrates $zz^\top$ for the summed measure. Indeed $H$ is
the integral on the omitted site. On a retained site the transform
of a term with $w:=w_{mn}$ is
\[
 \mathcal D_y(w+15/y)e^{J_{y,a}(w)}
 =\mathcal D_a(w)e^{I(yw)-I(yw+15)}
\]
by the formulas of Lemma~\ref{lem:ang_clear_mass}, valid also for $w\le0$.

For each profile take the successive coefficient columns $a_1,\ldots,a_m$
from Definition~\ref{def:ang_profile} at knots $77$ through $105$,
including both sides at $94$ in order, with zero $U$ column on the right.
Put $p(v):=v^\top Wv$. At fixed $z$ the square on each affine piece is
convex, so its supremum is bounded by $\max_j(a_j^\top z)^2$.
For $d_j:=(a_j^\top z)^2$ one has
$2\max_j d_j\le d_1+d_m+\sum_{j<m}|d_{j+1}-d_j|$
by summing to and from a maximizing index. Hence the required integral
is bounded by
\[
 \frac12(p(a_1)+p(a_m)+
 \sum_{j<m}\sqrt{p(a_{j+1}-a_j)p(a_{j+1}+a_j)}),
\]
where we first extend the nonnegative maximum to the product measures,
then factor each difference of squares and apply Cauchy--Schwarz for
the summed measure. For reproduction use outward intervals starting at
$208$ bits as in Lemma~\ref{lem:ang_clear_mass}. Sum over all $132^2$
ordered rate pairs for each $i\le j$, form the power by five squarings
and sum over $y$ before taking square roots. Increase precision until
the final radii in billionths are below $10^{-6}$, intersecting intervals
for $p$ with $[0,\infty)$. The three upper sums in billionths are below
$0.03076,0.01526,0.04614$, respectively.
\end{proof}

\begin{lemma}[Projections with separate deletions]\label{lem:ang_low_proj}
For the prices in Lemma~\ref{lem:ang_five} we have componentwise
\[
 \begin{aligned}
 10^9(\widehat p_2,\widehat q_2,p'_2,q'_2)&<(1643.748,334.857,557.692,80.887),\\
 10^9(\widehat p,\widehat q,p',q')&<(1647.626,307.660,586.319,50.893).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Write $l:=2587d$ and take $b:=Y$ or $X$ according to the full cutoff
of the projection. Use $H_\lambda,K_{\lambda,y}$ given by $H,K(y)$
in Lemma~\ref{lem:ang_low_gram} with $v_{mn}-\lambda$ in place of
$v_{mn}$ in $H$ and of $w_{mn}$ in $K(y)$. Powers and products of
these matrices below are entrywise. For all retained totals take
$\lambda:=0$, $T_y:=a/15$. For retained totals at least $l$ take
\[
 \lambda:=20,\qquad T_y:=e^{-20l}(0.568(b-l)+0.558y)/15.
\]
For a column $c$ of component bounds as in Lemmas~\ref{lem:ang_low_mass}
and~\ref{lem:ang_second_proj}, the projection on low failures alone
is at most $c^\top Wc$ in billionths, where
\[
 W:=33\cdot10^9 e^{24.3}\sum_y
 ((b-c_y)e^{-20c_y}K_{20,y}^{32}+32T_y H_\lambda K_{\lambda,y}^{31}).
\]

Indeed $w_i=1$ on these failures. The factors $P_i$ are nonnegative
by Lemma~\ref{lem:ang_coord}, so we can bound the row in absolute value
before squaring. There are $33$ choices for the failing deletion $j$.
When the projection omits $j$ the available length there is at most
$b-c_y$, giving the first term by the coordinate density bound and
Lemma~\ref{lem:ang_low_gram}. For each of the $32$ other choices
$i\ne j$ only $31$ of the projection's retained sites carry the factor
for small lengths. Site $j$ is unpenalized. On the restricted range
tilt all $32$ retained sites by $20$ and multiply by $e^{-20l}$.

Site $i$ still carries the factor $e^{-15u/y}$ for its small lengths $u$.
Its total mass with this factor is
$\mathcal D_y(15/y)e^{J_{y,a}(0)}=ae^{-K(15)}/15<a/15$
by Lemma~\ref{lem:ang_clear_mass}. On the restricted range its length
is at most $B:=b-l>2y$. The mass there is bounded by
\[
 \frac{y}{15}(1+\log 2+0.568(B/y-2))
 <\frac{0.568B+0.558y}{15},
\]
where the upper bound integrates the unit atom and the list density of
Lemma~\ref{lem:ang_low_full} after bounding $\rho_y$ by one, and
the inequality uses $\log 2<0.694$.

Evaluate as in Lemma~\ref{lem:ang_low_gram}, using the component
bounds in units of $0.01$ from the two cited lemmas. On the restricted
range the upper sums in billionths for rows one, two and five are
$0.422,0.058,0.005$ with $b=Y,X,X$, respectively. On all totals rows
three and four with $b=Y,X$ give less than $0.388,0.038$ for the second
form and $0.414,0.021$ for the first.

Let $h$ bound the sum of absolute row entries. The error bound of
Lemma~\ref{lem:ang_projection} in billionths is
\[
 10^9(2Y\cdot33h^2\cdot4\cdot10^{-14}+10^{-16}).
\]
The two switched rows and row five admit $h:=19.98,6.60,2.32$,
respectively, by summation, including the division by $\alpha_2$ or
$\alpha_*$ on short totals. For rows three and four take $2.71,0.98$
for the second form and $2.82,0.80$ for the first.
Put $p_0:=156.496+0.388$, $q_0:=69.127+0.038$. In billionths we get
\[
 \begin{aligned}
 10^9\widehat p_2&<p_0/\alpha_2^2+1484.838+0.422+0.303<1643.748,\\
 10^9\widehat q_2&<q_0/\alpha_2^2+194.881+70.136+0.063+0.038<334.857,\\
 10^9p'_2&<p_0+400.802+0.006=557.692,\\
 10^9q'_2&<q_0+11.721+0.001=80.887,
 \end{aligned}
\]
where the first steps add the low contributions and error allowances
to the rounded sums of Lemmas~\ref{lem:ang_second_proj}
and~\ref{lem:ang_switch}, and the second follow by arithmetic.
For the first form use $160.442,42.204$ on short totals and
$585.898,50.871$ on all totals from Lemmas~\ref{lem:ang_switch}
and~\ref{lem:ang_projection}, with allowances $0.007,0.001$ on the
last two projections. This gives the second assertion.
\end{proof}

\begin{lemma}[Discarded costs with the full Gram matrix]\label{lem:ang_low_costs}
In the order $\sharp,\natural$ the upper bounds in billionths for the
discarded contributions to $D$, the absolute linear errors on erasure
and the exclusion costs in the prime comparison are respectively
\[
 (63215.995,64641.147),\qquad (5741.600,5753.162),\qquad
 (10240.708,10202.470).
\]
\end{lemma}
\begin{proof}
Work in billionths. In the proof of Lemma~\ref{lem:ang_separate} replace
the low bounds by Lemma~\ref{lem:ang_low_gram}. The column for the three
inner squares and the outer square is bounded by
\[
 x:=(28.231,31.137,14.794,332.98)^\top.
\]
Indeed add $0.01$ to each of $28.190,31.111,14.737$ before adding all
low failures, including those above $X$. The fourth entry counts only
rounded failures above $X$. For a row $r$ put
$M(r):=\operatorname{diag}(r_1,r_2)+r_3(1,-1)^\top(1,-1)$.
Use the following five rows in units of $10^{-8}$.
\[
 \begin{pmatrix}
 100113430&161439&186797\\
 127938&100049108&1\\
 20833&2&100279395\\
 10783889753&18303112820&5338120549\\
 10381335171&13200908100&6622842251
 \end{pmatrix}
\]
The five $M(r)$ majorize the three mass matrices in the proof of
Lemma~\ref{lem:ang_updated_masses} and the two matrices $B_e$ there
for $V_2,V_0$, respectively, on discarded roots. Indeed $s>0.2133>t_{70}$
by Definitions~\ref{def:ext_smalltest} and~\ref{def:ang_round} on the
applicable ranges. For $70<e\le94$ subtract the indicated matrix from
$M(r)$ at each of the eleven rows of Definition~\ref{def:dhl33_adjust}.
By integer multiplication after clearing denominators both diagonal
entries are positive and the determinants exceed $2\cdot10^{-11}$
after restoring the scale. For $e>94$ only the upper left entries are
needed since $F_U=0$. All five differences there are at least $10^{-8}$.

Multiply the five rows by $(x_1,x_2,x_3)^\top$, adding
\[
 x_4(1.00300225,0,0,161.21939,170.04097)^\top
\]
for the remaining outer contribution as in Lemmas~\ref{lem:ang_second_means}
and~\ref{lem:ang_updated_masses}. This gives upper bounds
\[
 (362.321,31.189,14.842,63215.995,64641.147).
\]
The first two entries bound $10^9(v_*,u_*)$ and the final two give the
ordinary corrections. The third entry bounds only the inner part.
We keep $1.00300225x_4$ for the outer part of the difference square
separately below. Substitution of Lemma~\ref{lem:ang_low_proj} in
$10^9J$ of Lemma~\ref{lem:ang_exclusion} gives $5741.600,5753.162$
as upper bounds on erasure and $10040.616,10002.378$ at the prime step.
Here and below round square roots up in units of $10^{-19}$.
For $m,n$ of that proof take $m_0:=14.842$, $n_0:=333.980$.
Indeed the third majorant applied to
$x_1,x_2,x_3$ gives less than $m_0$, and $1.00300225x_4<n_0$.
Thus $m\le m_0$ and $m+n\le m_0+n_0$, counting each low failure once
in the latter bound. The same maximization applies since
$0.14407(31.189)<0.948^2 n_0$. In Lemma~\ref{lem:ang_before_delete}
the cost per deletion is at most
$1.00300225(2.740+0.017104(0.01+0.031))<2.749$.
The quadratic terms in Lemma~\ref{lem:ang_exclusion} therefore cost at most
\[
 \begin{aligned}
 &0.948m_0+2\sqrt{0.14407(31.189)n_0}\\
 &\qquad+33(0.017320)(31.189)+33(2.749)<200.092.
 \end{aligned}
\]
Adding this to the two prime linear bounds proves the claim.
\end{proof}

\begin{lemma}[Comparison with simultaneous charges]\label{lem:ang_joint_ratio}
For every fixed admissible $33$-tuple the weights of
Definition~\ref{def:ang_finer} satisfy $A^\sharp>0.5604271779$ and $A^\natural>0.5605341939$.
\end{lemma}
\begin{proof}
Use the prices of Lemma~\ref{lem:ang_joint_charge} in the prime
estimates of Lemmas~\ref{lem:ang_second_means} and~\ref{lem:ang_cap_ratio}.
The price limits of Definition~\ref{def:ang_icap} permit the bounds of
Lemma~\ref{lem:ang_low_costs}. Put $Q:=0.56436116289-0.00000183873$.
We obtain
\[
 \begin{aligned}
 A^\sharp&>\alpha_2(Q-0.000010240708)-\beta_2\,0.66476188\\
 &\qquad+0.00020510209+0.0000091477>0.5604271779,\\
 A^\natural&>\alpha_*(Q-0.000010202470)-\beta_*\,0.66476188\\
 &\qquad+0.00018200665+0.0000074129>0.5605341939,
 \end{aligned}
\]
where the first steps use Lemmas~\ref{lem:ang_joint_charge}
and~\ref{lem:ang_joint_delete} with the revised exclusion costs, the
unchanged short squares and the additional squares of
Lemmas~\ref{lem:ang_clear_pair} and~\ref{lem:ang_clear_mass}, and
the second follow by substitution. Here we used the prime identities
of Lemma~\ref{lem:ang_finer_means}.
\end{proof}

\subsection{A larger two-prime range}

\begin{definition}[A two-prime cutoff on the full outer range]\label{def:ang_wide}
In Definitions~\ref{def:ang_round} and~\ref{def:ang_dist_support} use
$b_\diamond:=0.2155$ whenever exactly two prime lengths $u\ge v$
reach $0.03$ and $0.05\le v\le0.103375$. Allow this increase
throughout $X<s\le Y$ in the finer test and at every retained total
in the outer support. Call a retained root shifted if it needs this
increase and count it as exceptional. Keep all other restrictions of
Definition~\ref{def:ang_final_pairs}. Use the weights of
Definition~\ref{def:ang_finer} with this change, denoting the weights
and their means by the superscripts $\sharp+,\natural+$, respectively.

Assign exterior interval $r$ to $\max(3213,r)$ on unshifted roots.
On shifted roots assign it to
\[
 i(r):=\max(3365,r,\min(3460,r+29,\lceil(2r+3480)/3\rceil)).
\]
\end{definition}

\begin{lemma}[Placement on the full outer range]\label{lem:ang_wide_place}
In Definition~\ref{def:ang_wide} let $i(r)\le k<3460$ for a shifted
root of original interval $r$. For an unshifted exterior parent of
assigned index $3213\le s\le k$, $T:=T_{rs}$ and
$A_{ks}-\eta\le\gamma\le1/2$, the bilinear estimate of
Lemma~\ref{lem:pr_outer_groups} holds.
\end{lemma}
\begin{proof}
Put $m:=k-r$, $w:=\min(4md,0.009440)$. Either $m\ge29$ or
$k+2m\ge3480$, so $m\ge11$ and $0.0036<w\le0.009440$.
We have $\gamma\ge4T-1.699881+w$. For $T=0.5394$ use
$A_{3365,3213}-\eta>0.47078$. Otherwise use $4md\ge w$ in
Definition~\ref{def:pr_outer_single}.

In Definition~\ref{def:pr_ext_place} take $u_0:=0.3$ and allow the
first two parts to have lengths at most
\[
 B_1:=0.3+w>0.3036,\qquad B_2:=\gamma-0.300010+w>0.174,
\]
respectively, with sum at most $\gamma-10\eta$. At cutoff $0.03$
the total is at most $0.2155+0.227938<\gamma-10\eta$.
As in Lemma~\ref{lem:pr_outer_initial} place both lists before removing
duplicates and absent primes. For an exceptional partner with at
least three lengths put all but its smallest in part two. They total
at most $0.1715$ by Lemma~\ref{lem:outer_two}, leaving at most
$0.2155+0.2155/3$ in part one.

Against a pair $u'\ge v'$ with $u'+v'\le0.15+u'/2$, try putting
$\max(u,u')$ in part two. The remainder is at most
$0.15+v+u/2\le0.15+(0.2155+0.103375)/2=0.3094375$.
If this placement fails, $w=4md<0.009440$ and
\[
 B_1+B_2\ge4(3480+3213)d-1.699891>0.50675,
\]
where the first step uses $k+2m\ge3480$ and the second is arithmetic.
Also $v+u'+v'>B_1$, so $u'>2(B_1-v-0.15)$ and $v'<0.3+v-B_1$.
Thus $v+v'<0.50675-B_1<B_2$. Put these two lengths in part two
and the two larger ones in part one since $2(0.14825)<B_1$.
This covers the exceptional pairs by Lemma~\ref{lem:outer_two}.

Against an ordinary parent of total $S'$ at the cutoff put $u$ in
part two. Suppose $S'+v>B_1$. Then $S'>0.2$. Write $q$ for the
smallest length of that parent at the cutoff. If $S'>0.202875$,
the ordinary test gives $S'+1.5q\le0.272938$. Thus
\[
 u+q<(0.272938-0.3036+0.2155+0.14825/2)/1.5<0.1727,
\]
where the first step uses $S'>0.3036-v$, $u+v\le0.2155$ and
$u\le0.14825$, and the second is arithmetic. For $S'\le0.202875$
and $q\le0.049$ we have $u+q<0.2155-0.3036+0.202875+0.049<0.164$.
In either case put $q$ beside $u$, leaving at most
$0.227938+0.103375-0.03<B_1$. Otherwise $q>0.049$ and
$S'\le0.202875$. For two lengths use the pair argument since the
ordinary test at $0.049$ gives $S'\le0.15+u'/2$ for the largest
length $u'$. For three or more put all but $q$ in part two since
$S'-q<0.202875-0.049$ and $0.2155+0.202875/3<B_1$.

Below the cutoff the exceptional insertion estimates of
Lemma~\ref{lem:pr_outer_initial} use only the two tail bounds,
$T\ge0.5394$, $T\ge(r+s)d$ and $T+2w\ge0.545876$.
For the nominal residuals $U,V$ we have $U,V\ge-w$ and $U+V\ge0$.
Continue the insertion of Lemma~\ref{lem:pr_outer_groups} with $w$ in
place of $\delta$, choose $e\in[-U,V]\cap[-w,w]$ and use
$u_0:=0.3+e$ for the completion there.

In units of $\eta$ the five expressions in Lemma~\ref{lem:dist_bilinear}
are at most $-55,-4,-71,-207395,-297$, respectively. Also
$t(Q)\le0.078100$, $t(RQ^2)\le0.617505$ and $t(RQ)\ge0.539404$
up to dyadic errors. For these bounds substitute
\[
 \begin{aligned}
 w&\in\{0.0036,0.009440\},& T&\in\{0.5394,(2.199881-w)/4\},\\
 e&\in\{-w,w\},& \gamma&\in\{4T-1.699881+w,0.5\}
 \end{aligned}
\]
and both endpoints of the four ranges for $f,u-u_0,v-2\theta+1,\theta-T$
in that proof. The expressions are affine in the remaining variables
after each endpoint substitution, starting with $\gamma$ and $e$,
then $T$ and finally $w$.
\end{proof}

\begin{lemma}[Comparisons with the full outer cutoff]\label{lem:ang_wide_tests}
For Definition~\ref{def:ang_wide} the signed and rectangular comparisons
of Lemmas~\ref{lem:ang_prime_sign} and~\ref{lem:ang_cross_rectangle}
apply with the prices of Lemma~\ref{lem:ang_joint_charge} and the
assigned exterior indices.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:ang_prime_support} deleting either prime leaves
at most $0.14825$ above $0.03$. Below $0.03$ the ordinary thresholds
exceed $0.2155$. If both primes remain the same increase is available.
Thus the enlarged support holds. On a shifted retained root the pair
has sum in $(0.2,0.2155]$, so $v>0.05175$. As in
Lemma~\ref{lem:outer_two} the violation occurs also above $0.040625$,
and the test at $0.0295$ excludes any additional length reaching
$0.0295$. The smaller discarded set still permits the bounds of
Lemma~\ref{lem:ang_prime_tail}.

For mixed tests involving a shifted pair take $y_0:=0.043375$.
Use only the general exceptional bounds of Lemma~\ref{lem:dist_tails},
including $0.499875$ below this cutoff. They use $0.2155$ and
require no improvement at large $u$. This gives
Lemmas~\ref{lem:pr_tag_insert} and~\ref{lem:dist_mesh}, since at most
one length of each parent exceeds $0.103375$.
Above total $0.4999$ the inner parent is nonexceptional.
Give common primes to the outer parent. For all mixed placements
we may use
\[
 d_1\ge0.297110,\qquad d_2\ge0.10344,\qquad d_2+d_3>0.1975.
\]
These bounds follow from Definitions~\ref{def:dist_cap} and~\ref{def:pr_short_cap}
and the ranges used in Lemmas~\ref{lem:ang_cap_place},
\ref{lem:ang_final_range}, \ref{lem:ang_band_replace} and~\ref{lem:ang_joint_charge}.

The inner lengths at or above the cutoff have total $I\le0.1975$ and
number at most four. With at most one, place $v$ in part two and the
rest in part one. Otherwise write $q,t$ for their smallest and
largest. If $q>d_3$, put all but $q$ of the inner lengths in part
two since $I-q<d_2$. The rest fit in part one since
$q\le0.08161$ and $0.2155+0.08161=0.297110$.
If $q\le d_3$, put it in part three. With two inner lengths put
$v$ in part two. With four put the two intermediate inner lengths
in part two since they total at most $2(0.1975-0.043375)/3=0.10275$,
leaving at most $0.2155+0.1975-3(0.043375)$ in part one.
With three put $t$ in part two if possible, leaving at most
$0.2155+(0.1975-0.043375)/2$. Otherwise put both smaller inner
lengths in part three since $I-t<d_3$, and $v$ in part two.
In each case leaving two lengths in part one costs at most
$2(0.14825)$. Remove absent primes and use the same insertion
and completion estimates. This replaces in particular the use of
$u\le0.143375$ in Lemma~\ref{lem:cross_pack}.

For Lemma~\ref{lem:prime_marks} replace $0.52575$ by
$2(0.2155)+0.103375=0.534375<0.548252$ at lengths at least $0.049$,
using $3(0.14825)$ above $0.103375$. In Lemma~\ref{lem:prime_new_means}
with one inner parent the earlier bound $0.516375$ still suffices.
For two outer parents $\theta\ge6382d$ eventually. Through length
$0.09475$ the same divisor construction applies, since
$2(0.2155)+0.09475<6382d$. For $\theta>0.535$ insert all lengths
by the bound $0.534375$. Otherwise the sum of lengths through
$0.09475$ is at least $\theta-0.431>2\theta-1+18\eta$, since
the longer lengths total at most $2(0.2155)$. Thus the divisor
interval of Lemma~\ref{lem:prime_marks} is already reached.
This includes the square at index $3191$ in
Lemma~\ref{lem:ang_prime_sign}. The proof of
Lemma~\ref{lem:ang_exceptional_gram} also applies, since its
outer square uses $\theta_*=0.573210$.

For a shifted exterior group $s\le k$ we have $A_{ks}>0.5$ since
$k+s\ge6730$. Thus only the partner opposite a positive singleton
extension, an exterior deletion or a band of Lemma~\ref{lem:pr_extra_lists}
can be shifted. With $k\ge3460$ every occupied exterior index is at
least $3213$, and $4(3460+3213)d-1.699880>0.5$. Hence no such
exterior terms remain. Below $3460$ use Lemma~\ref{lem:ang_wide_place}
with the original interval of the shifted partner. The other exterior
index is at least $3213$. These bounds also cover intersections
of omissions, using the exterior split when available.

For a center omission against a shifted partner use $l:=3191$ in
Lemmas~\ref{lem:pr_ang_semi_restrict} and~\ref{lem:dhl33_late_pair},
and the actual $l$ in Lemma~\ref{lem:ang_term_place}. Use
$T:=T_{kl}$ and $\delta(T)$ of Definition~\ref{def:pr_outer_single},
allowing $k+l<6604$ on $T'$. The bounds on $A_{kl}-a_*$ precede
the partner split and are unchanged. Here $d_1=0.300020$ and
$d_2\ge0.465499-0.300030=0.165469$. At cutoff $0.03$ the inner
total $S'$ is at most $0.20792$, so the total is below $d_1+d_2$.
If $S'+v\le d_1$ put $u$ in part two and the rest in part one.
Otherwise $v>0.0921$, $u<0.1234$ and there are at least two inner
lengths. Their smallest $q$ is at most $0.08175$ since the shifted
partner excludes an exceptional inner root. If $S'-q\le d_2$ put
all inner lengths except $q$ in part two, leaving at most
$0.2155+0.08175$ in part one. Otherwise $q<0.037$ by the inner test
at $\min(q,0.049)$ when $S'>0.1975$, and by
$q<0.1975-0.165469$ when $S'\le0.1975$. Put $u,q$ in part two,
leaving at most $0.20792+0.103375-0.03$ in part one. Below the
cutoff use the exceptional insertion in Lemma~\ref{lem:pr_outer_initial}
with $kd,ld$, followed by Lemma~\ref{lem:pr_outer_groups}.

The assigned groups are disjoint, retain the lower bound $3190d$
and have the assigned upper bounds. Through $k=3364$ every occupied
exterior group is unshifted, combining the first intervals at $3213$
as in Definition~\ref{def:extra_index}. The signed corrections on
$k-t$ for $k\ge3288$ and $0\le t\le2$ use the assigned upper lengths
and the disjoint group squares. The replacements above therefore
permit the same prefix estimates, harmonic substitution and rectangular
completion, with zero contributions from empty groups and with the
original prices evaluated at the assigned indices.
\end{proof}

\begin{lemma}[Costs on the full outer range]\label{lem:ang_wide_cost}
For Definition~\ref{def:ang_wide} one may use $265.452$ in place
of $332.98$ for the fourth entry of $x$ in the proof of
Lemma~\ref{lem:ang_low_costs}. Moreover
\[
 Q_\pi(U,V)\ge Q_c^{\rm j}(U,V)-0.00000177658+o(1).
\]
\end{lemma}
\begin{proof}
Use the ordered pairs of Definition~\ref{def:ang_pair_delta}
throughout $(X,Y]$, with the sole bin restrictions besides
$1601\le m\le1724$ and exclusion of $\mathcal P_0$ given by
\[
 1\le h,j\le1186,\qquad h+j=m,\qquad \min(h,j)\le827.
\]
Write $R_p^+$ for the corresponding sum. Both bins are at least
$415$. A first failure on this pair cannot have any further length
at least $0.03$, since $1601+240>B'_{46}$ and $B'_{46}>1724$.
Both lengths exceed $0.05$ and the smaller is at most $0.103375$.
Hence the floor covers $m$. In Lemma~\ref{lem:ang_outer_pair}
subtract $R_p^+$ in place of $R_p^\diamond$. Conversely a full root
contributing to a shifted retained root preserves the same two primes,
with no third length reaching $0.03$ by the test there. Their mark is
at most $1724$ by the test at $0.0405$. Membership in $\mathcal P_0$
would suffice without the new floor by Lemma~\ref{lem:ang_outer_pair}.
Thus use $R_p^+$ in place of $R_p^\diamond$ in the outer exceptional
sum of Lemma~\ref{lem:ang_cross_family} as well.

The loop of Lemma~\ref{lem:ang_separate} has $32107$ ordered pairs.
With the same cells, frequencies and panels the sum of absolute
coefficients per entry is below $0.021575$ for $R_p^+$ and below
$0.206697$ for the outer exceptional sum with the additions of
Lemma~\ref{lem:ang_final_mass}. The same error estimates hold since
the marks have the same range and the pair terms are subfamilies
of the original assignments. The absolute coefficient sum for the
revised failure series is below $0.034983+0.021575$ by the triangle
inequality. The panel sum for $R_p^+$ in billionths lies between
$261.440$ and $261.441$. For the difference take the new sum on
each panel before rounding. The total is below $265.442$, or
$265.452$ after adding the error allowance of $0.01$.

Keep $W_{Cj}$ and $B_{Cj}$ of Lemma~\ref{lem:ang_joint_delete}.
Use its $D_r^+$ with $i(r)$ of Definition~\ref{def:ang_wide} for
$3191\le r\le3477$. When $D_r^+>0$ put
\[
 A_r:=10^{-12}\lceil 10^{12}\frac{(3478-r)d}
 {\sum_{\nu=1}^{12}(1/D_r^+)^\nu/\nu!}\rceil,
\]
and otherwise put $A_r:=0$. For $3191\le j\le3477$ set
\[
 G_j:=\min_{4\le a\le32,\ a\in\mathbb Z}
 (h_a(jd-0.2)/32+\max_{3191\le r\le j}(A_r-(h_a-1)(j-r-1)_+d)_+),
\]
where $h_a:=a/4$. Use zero elsewhere. The insertion weight is now
$A_r+z$. For $D_r^+>0$ the price times the reciprocal integral is
$D_r^+\log(1+(3478-r)d/A_r)\le1$ by the exponential sum through
degree twelve. Subtract $h_a z$ before summing over the at most
$32$ deletions. The remainder per deletion is bounded by the maximum
in $G_j$ since $h_a\ge1$. The restored sum is at most $h_a(jd-0.2)$
since each shifted deletion preserves the same two primes with total
above $0.2$. Thus minimizing on the full panel gives $32G_j$.

For $W_{Vj},B_{Vj},G_j$ rational evaluation gives the following
upper bounds on the maxima, the panel sums with $F_V^2$ and the
resulting costs, respectively, with sums and costs in billionths,
\[
 (0.42,0.027,0.012),\qquad (852.868,15.628,1.944),\qquad
 (855.433,15.676,1.950),
\]
where the panel sums use only $R_p^+$ for $G_j$, and the costs
add $0.01$ times each maximum to the corresponding sum before
multiplication by $1.00300225$.

On unshifted exterior roots the positive price increase is below
$0.00000415$ by subtracting the prices at $3191$ through $3212$
from the price at $3213$. The unrestricted inserted square of $P_V$
on this range is below $0.002565$ by summing the panels of
Lemma~\ref{lem:ang_charged_value} from $3190d$ to $3212d$.
The additional charge is at most
\[
 0.00000415(\sqrt{0.002565}+\sqrt{1.754(368)10^{-9}})^2+o(1)
 <32(0.35)10^{-9}+o(1),
\]
where the first bound uses the triangle inequality and the deletion
estimate of Lemma~\ref{lem:ang_prime_tail}, and the second is arithmetic.

Put $g:=1.950+0.35=2.300$. With
$H:=1.469+10^{-9}\sqrt{64498\cdot8899}$ the total cost in billionths is at most
\[
 11.87+32g+64\sqrt{3.068}\sqrt{15.676+g}
 +2H\sqrt{200.188}\sqrt{855.433}<1776.58,
\]
where the first bound applies Lemma~\ref{lem:ang_wide_tests} in the
proof of Lemma~\ref{lem:ang_joint_delete} with unchanged inner charges,
and the second rounds the square roots up in units of $10^{-19}$.
\end{proof}

\begin{lemma}[Comparison on the full outer range]\label{lem:ang_wide_ratio}
For every fixed admissible $33$-tuple the weights of
Definition~\ref{def:ang_wide} satisfy $A^{\sharp+}>0.5604281360$ and $A^{\natural+}>0.5605351534$.
\end{lemma}
\begin{proof}
The enlarged floor can only remove failures. The support of $T_U$
is unchanged since $P_U=0$ above $X$. Use the projection bounds of
Lemma~\ref{lem:ang_low_proj}, which use only the coarse failure set
and the low test. The masks still satisfy the inclusion in
Lemma~\ref{lem:ang_weighted_lift}. The three inner bounds of
Lemma~\ref{lem:ang_low_costs} include all low failures as before.
Replace $x_4$ there by $265.452$. The five matrix products give
upper bounds in billionths
\[
 (294.590,31.189,14.842,52329.172,53158.621).
\]
In the calculation of Lemma~\ref{lem:ang_before_delete} the new
weighted sum before errors is below $2.133$ in billionths by
multiplying the same outer sums by $M_j$. The cost per deletion
is below $1.00300225(2.133+0.017104(0.01+0.031))<2.141$.
The maximization of Lemma~\ref{lem:ang_low_costs} uses
$m_0:=14.842$, $n_0:=266.249$ since $1.00300225x_4<n_0$ and
$0.14407(31.189)<0.948^2 n_0$. The quadratic cost is bounded by
\[
 \begin{aligned}
 &0.948m_0+2\sqrt{0.14407(31.189)n_0}\\
 &\qquad+33(0.017320)(31.189)+33(2.141)<171.727.
 \end{aligned}
\]
In the order $\sharp+,\natural+$ the upper bounds on $10^9 J$
become $9169.044,9129.778$ at the prime step and $5233.928,5232.624$
on erasure by substitution, rounding square roots up in units of $10^{-19}$.

The ordinary and erased identities are unchanged apart from the
discarded terms, by the bare products of Lemma~\ref{lem:dhl33_bare}.
The same short squares apply, and
$\mathscr T\Delta=0$ still holds in Lemma~\ref{lem:ang_clear_pair}
because the discarded set decreased. Thus the additional gains of
Lemma~\ref{lem:ang_clear_mass} remain valid. Put
$Q:=0.56436116289-0.00000177658$. We obtain
\[
 \begin{aligned}
 A^{\sharp+}&>\alpha_2(Q-0.000009340771)-\beta_2\,0.66476188\\
 &\qquad+0.00020510209+0.0000091477>0.5604281360,\\
 A^{\natural+}&>\alpha_*(Q-0.000009301505)-\beta_*\,0.66476188\\
 &\qquad+0.00018200665+0.0000074129>0.5605351534,
 \end{aligned}
\]
where the first steps apply Lemma~\ref{lem:ang_wide_cost} and the
preceding estimates in the proof of Lemma~\ref{lem:ang_joint_ratio},
and the second steps follow by rational arithmetic.
\end{proof}

\subsection{The same cutoff for three or more primes}

\begin{definition}[A constant floor for several primes]\label{def:ang_many}
In Definition~\ref{def:ang_wide}, when at least three prime lengths
reach $0.03$, raise the floor to $0.2155$ on $(X,Y]$ in the finer
test and at all retained totals in the outer support. Call a retained
root additional if it needs this increase. Count it as exceptional
under the same total length conditions. Assign an additional exterior
root of interval $r$ to
\[
 i_2(r):=\max(3365,r,\min(3460,r+21)).
\]
Keep the other assignments and denote the resulting weights and their
means by the superscripts $\sharp 2,\natural 2$, respectively.
\end{definition}

\begin{lemma}[Comparisons for several primes]\label{lem:ang_many_tests}
The comparisons of Lemma~\ref{lem:ang_wide_tests} hold for
Definition~\ref{def:ang_many}.
\end{lemma}
\begin{proof}
At $0.03$ the full finer test bounds the sum by
$1817/8000<0.227938$. Deleting any length reaching this cutoff
leaves less than $0.2$ at or above it. Below the cutoff even the
ordinary outer threshold at $0.03$ exceeds $0.2155$. All other
deletions preserve the new floor. Thus the retained support follows
as in Lemma~\ref{lem:ang_prime_support}.

For an additional root choose a violation at $y$ of the previous
outer conditions. Then $y>0.03$ and the tail exceeds $0.2$. It
contains all lengths at least $0.03$ since $0.2+0.03>0.227938$.
Write $S$ for their sum and $q$ for their smallest length. We have
\[
 0.2<S\le0.2155,\qquad q>(0.272938-0.2155)/1.5>0.03829,
\]
where the bound on $q$ follows from the ordinary test since
$0.346058-3(0.038292)>0.2155$. In particular $S-q<0.17721$.
At most one length exceeds $0.1$. An inner root subject to the
inner test satisfies the ordinary outer test at $y$. Thus disjointness
in Lemmas~\ref{lem:ang_prime_sign} and~\ref{lem:ang_exceptional_gram}
still holds on the exceptional sets. The smooth means and insertion
bounds of Lemma~\ref{lem:ang_wide_tests} use only the same tail bounds,
$0.2155$ and the bound on the number of lengths above $0.103375$.

For mixed placement at $0.043375$, if all outer lengths reaching
$0.03$ remain, use the corresponding case of Lemma~\ref{lem:many_pack}
and the refinements of Lemmas~\ref{lem:pr_ang_balanced_place},
\ref{lem:ang_cap_place} and~\ref{lem:ang_final_range}.
Otherwise the remaining outer total is below $0.17721$.
Above total $0.4999$ the inner total at the cutoff is at most
$0.1975$. Use the three capacities of Lemma~\ref{lem:ang_wide_tests}
and give common primes to the outer parent. With at most three
lengths use up to two largest in part one and any third in part two.
With more lengths, if one fits in part three, put it there and put
another of length at most $0.103375$ in part two. The rest total
at most $0.1975+0.17721-2(0.043375)<d_1$. If none fits in part three,
choose a parent with at least two lengths and put all but its smallest
in part two since their sum is below $0.1975-d_3$. The rest total
at most $0.1975+0.1975/2<d_1$.

For an exterior omission or extension opposite an additional root
use Lemma~\ref{lem:ang_wide_place} with $w:=0.0069$. Indeed $k<3460$
and the unshifted index $s$ is at least $3213$ as in
Lemma~\ref{lem:ang_wide_tests}. Thus $k-r\ge21$, $4(21)d>0.0069$
and $\gamma\ge A_{3365,3213}-\eta>0.47078$. The lower bound
$\gamma\ge4T-1.699881+w$ and the endpoint checks hold as before.
At $0.03$ put all the additional lengths except $q$ in part two since
$B_2>0.17721$. Part one needs at most $0.227938+0.2155/3<B_1$.
The initial sum is at most $0.227938+0.2155<\gamma-10\eta$.

For a center omission use the indices of Lemma~\ref{lem:ang_wide_tests}.
At $0.03$ let $I\le0.20792$ be the inner total. Part two allows
$H:=d_2+\delta(T)\ge0.171621$ by Lemma~\ref{lem:pr_outer_initial}.
The combined total is below $d_1+d_2$. Put $\rho:=(I-H)_+<0.0363$.
Choose an inner subset of sum $W$ in $[\rho,0.08161]$. Indeed for
$\rho=0$ take the empty subset. Otherwise at most one inner length
exceeds $0.08161$, and it is below $H$, so the remaining lengths
suffice. Use a single length in this interval if available, and
otherwise accumulate lengths below $\rho$ until reaching $\rho$.
Their sum is below $2\rho<0.08161$. Put $I-W$ in part two, leaving
$S+W\le0.2155+0.08161<d_1$ in part one. In each placement remove
duplicates and absent primes and use Lemmas~\ref{lem:pr_outer_initial}
and~\ref{lem:pr_outer_groups} below the cutoff. The grouping and
completion in Lemma~\ref{lem:ang_wide_tests} now apply unchanged.
\end{proof}

\begin{lemma}[Costs for several primes]\label{lem:ang_many_cost}
In Lemma~\ref{lem:ang_wide_cost} with Definition~\ref{def:ang_many}
one may replace $265.452$ by $222.756$ and $0.00000177658$ by
$0.00000180261$.
\end{lemma}
\begin{proof}
For $1697\le m\le1724$ put $J(m):=68+\lfloor(m-1697)/4\rfloor$.
Take the terms of $D_p^+$ at these marks and subtract the same terms
with minimum bin raised from $57+4i$ to $57+4J(m)$, where
$m\in I'_i$. Denote the sum of these differences by $D_p^{\rm a}$.
Subtract it from the failure sum and add it to the outer exceptional
sum of Lemma~\ref{lem:ang_wide_cost}.

Indeed $62\le i\le67<J(m)$. A two-prime assignment of true mark $m$
has both bins at least $1697-1186>57+4(74)$, so cancels. Each
transferred assignment at the true mark has at least three lengths
above $0.03$. The floor therefore covers the mark. The assignments
with larger minimum bin were already transferred for three or more
primes in Definition~\ref{def:cross_step_coeff}. The new difference
removes a subset of the remaining assignments even at cyclic
translates, leaving nonnegative squares there.

Conversely, for an additional retained root the full root preserves
all lengths reaching $0.03$ since their sum exceeds $0.2$ and
$0.2+0.03>0.227938$. The full total exceeds $X$ since the violation
at $y$ contradicts the finer inner test. Let $m$ be their total mark.
At $y'_j\le y<y'_{j+1}$ the original rounded cutoff is below $m$,
using $j=83$ if $y\ge0.049$. Thus the raised floor must cover $m$.
The earlier floor cannot cover it since this retained root needs the
increase. In particular $m\le1724$. For $m\le1696$ one would have
$q>(0.272938-0.212)/1.5>0.0405$ and the earlier floor $0.212$
would suffice. Hence $1697\le m\le1724$ and $y\ge y'_i$ by the
original cutoff at $y'_i$. Every bin is at least $57+4i$, ignoring
null endpoints by Lemma~\ref{lem:ext_split}. If all were at least
$57+4J(m)$ the previous floor $0.1715+y'_{J(m)}$ would suffice.
Thus $D_p^{\rm a}$ covers every additional exterior root. The other
exceptional assignments are unchanged. All contributing exceptional
outer deletions preserve the lengths reaching $0.03$, of sum at least
$0.19922$, since $0.19922+0.03>0.227938$.

Evaluate the two sums defining $D_p^{\rm a}$ by the cell and panel
loops of Lemma~\ref{lem:ang_separate}. Before powering, the transform
modulus is below $0.858$. The absolute coefficient sums per entry
are below $0.013252$ and $0.011488$, and below $0.001764$ for their
difference. For the new failure series the triangle inequality gives
$0.034983+0.021575+0.001764<0.215$. Direct summation gives less than
$0.207904$ for the exceptional series. The same frequency and error
bounds hold by restriction of assignments. The panel sum for
$D_p^{\rm a}$ in billionths lies between $42.696$ and $42.697$.
Subtracting before rounding gives less than $222.746$ for failures,
hence $222.756$ including the error.

Keep the two-prime charge $1.950$ of Lemma~\ref{lem:ang_wide_cost}.
Write $G'_j$ for its $G_j$ with $i_2(r)$ in place of $i(r)$.
Every additional deletion preserves the same lengths of total above
$0.2$, so the same insertion argument works. Use $G'_j$ only on
$D_p^{\rm a}$. For $W_{Vj},B_{Vj},G'_j$ the bounds on the maxima,
panel sums and costs, respectively, are
\[
 (0.42,0.027,0.02),\qquad(863.916,15.868,0.331),\qquad
 (866.514,15.916,0.333),
\]
where the maxima follow from the rational recursions, the sums use
$F_V^2$ and the costs include the same errors and scalar factor as in
Lemma~\ref{lem:ang_wide_cost}. Put $g:=1.950+0.333+0.35=2.633$.
With $H$ from that proof we obtain the upper bound in billionths
\[
 11.87+32g+64\sqrt{3.068}\sqrt{15.916+g}
 +2H\sqrt{200.188}\sqrt{866.514}<1802.61,
\]
where the bound uses Lemma~\ref{lem:ang_many_tests} in the deletion
estimate and the inequality rounds square roots up in units of $10^{-19}$.
\end{proof}

\subsection{A floor depending on the smallest length}

\begin{definition}[A variable floor for several primes]\label{def:ang_variable}
In Definition~\ref{def:ang_many} let $q$ be the smallest of the prime
lengths at least $0.03$ when there are at least three such lengths.
For $q<0.043$ take $z$ to be the least multiple of $0.0005$ strictly
above $q$ and raise the floor $0.2155$ to
\[
 b_\circ:=\min(0.227875,0.302375-2z).
\]
Use this change both in the finer test on $(X,Y]$ and on retained
roots in the outer support. Continue to call a root additional if it
needs an increase over Definition~\ref{def:ang_wide}. Keep the same
exceptional sets with these additional roots. Replace the assignment
on all additional exterior roots by
\[
 i_3(r):=\max(3365,r,\lceil(3r+3438)/4\rceil).
\]
Keep all other choices and write $\sharp 3,\natural 3$ for the two
superscripts.
\end{definition}

\begin{lemma}[Exterior placement with the variable floor]\label{lem:ang_variable_place}
In Definition~\ref{def:ang_variable} the conclusion of
Lemma~\ref{lem:ang_wide_place} holds with an additional root in place
of the shifted root and $i_3(r)$ in place of $i(r)$.
\end{lemma}
\begin{proof}
Choose a violation of the previous outer tests as in
Lemma~\ref{lem:ang_many_tests}. All lengths reaching $0.03$ belong
to this tail, since $0.2+0.03>0.227938$. Write $S$ for their total.
Then $0.2<S\le0.227875$ and $q<0.044$ since at $0.044$ the floor
of Definition~\ref{def:cross_steps} already reaches $0.2155$.
Also $S-q\le0.197875$ and $S+q\le0.265125$. For the latter bound
use $S\le0.2155$ or average $S\le0.227875$ and $S+2q\le0.302375$.

Put $m:=k-r$ and $w:=\min(0.0081,4md)$. We have $k+3m\ge3438$ and
\[
 T+2w\ge0.545876,\quad \gamma\ge4T-1.699881+w,\quad
 \gamma+3w>0.493010.
\]
For the first bound use $T\ge0.5394$ at the cap and
$T+2w\ge(k+7m+s)d\ge6651d$ otherwise. For the second use
$A_{3365,3213}-\eta>0.470782$ at $T=0.5394$ and $4md\ge w$
otherwise. For the third use the same bound on $A_{3365,3213}$
at the cap and $4(3438+3213)d-1.699881>0.493017$ otherwise.

Take nominal $u_0:=0.3$ with flexibility $w$ as in
Lemma~\ref{lem:ang_wide_place}. The initial capacities are
\[
 B:=0.3+w,\qquad H:=\gamma-0.300010+w>0.193-2w\ge0.1768.
\]
At cutoff $0.03$ write $S'$ for the other total and $P:=S+S'$.
Then $P\le0.455813<\gamma-10\eta$. With at most two lengths
$t\ge v$ on the other side, padding with zeros, put $t$ in part
two. If $S+v>B$ then $v>B-S\ge0.072125$. For an ordinary parent
$t+v\le0.202875$ by its test at $0.049$, whence
$t+q<0.202875-0.072125+0.044<H$. For an exceptional unshifted
parent we have
\[
 t+q<S+(S+q)+0.3-2B\le0.193-2w<H,
\]
where the first step uses $t+v\le0.15+t/2$ and $v>B-S$, the second
uses the two bounds on $S$ and $S+q$, and the third uses the lower
bound on $H$. Thus add $q$ to part two, leaving at most
$0.197875+0.1<B$ since $v\le0.1$ by Lemma~\ref{lem:outer_two}.

Suppose the other parent has at least three lengths with minimum $q'$.
If $S-q\le H$ put all lengths of the additional parent except $q$
in part two, leaving at most $0.227938+0.044$. If $S'-q'\le H$
do the same with the other parent, leaving at most
$0.227875+0.2155/3<B$. Indeed $q'\le0.2155/3$ by the test at $0.049$
when $q'\ge0.049$. Otherwise the other parent is ordinary since
$S'-q'\le0.1715$ for an exceptional unshifted parent. We have
$S'>H+0.03>0.202875$, so $S'+1.5q'\le0.272938$ and $q'<0.039$.
Thus $P+q+q'\le0.265125+0.272938-0.015=0.523063<3H$.

On each side split all lengths except the smallest into two sums
of at most $0.14825$. Indeed their total is at most $0.197938$.
Take one length at least $0.049688$ if possible, and otherwise
accumulate lengths until first reaching $0.049688$. Let $x,x'$ be
the larger sums on the respective sides. Put $a:=\min(q,q')$,
$b:=\max(q,q')$ and $L:=P-B$. We have
\[
 L-a-b\le0.095813-w<H/2<\min(x,x'),\qquad
 H-L>0.037187-w>b-a,
\]
where the first bound uses $P\le0.455813$ and $a,b\ge0.03$, the
next two use $H>0.193-2w$ and both totals after removing the
minima exceeding $H$, and the bounds on $H-L$ use the same estimates
and $b<0.044$.

If either larger sum plus one of $0,a,b,a+b$ lies in $[L,H]$,
take that sum for part two. Otherwise both larger sums lie in
$(H-a,L)$ or $(H-a-b,L-b)$ since the two middle translates of
$[L,H]$ overlap. A nonempty gap implies $a>H-L$. Thus
\[
 P\le0.227875+0.272938-1.5a<0.4450325+1.5w<1.5B,
\]
where the first step uses $q'\ge a$, the second uses
$a>0.037187-w$ and the third follows from the value of $B$.
Let $j$ count the larger sums in the second gap. Take both smaller
sums and add $a+b,b,0$ for $j=0,1,2$ respectively. The resulting
sum $M$ satisfies
\[
 L<2B-P<M<P+a+b-2H<H,
\]
where the first step uses $P<1.5B$, the next two substitute the
upper and lower gap endpoints respectively in $P-a-b-x-x'$ before
the additions, using $a\le b$, and the fourth uses $P+a+b<3H$.

Remove duplicates and absent primes. Below $0.03$ the ordinary
thresholds exceed $0.227875$. Hence use the exceptional insertion
estimates of Lemma~\ref{lem:pr_outer_initial} and the residual inequalities
of Lemma~\ref{lem:pr_outer_groups} as in Lemma~\ref{lem:ang_wide_place}.
In its endpoint calculation take $w\in\{0,0.0081\}$, with the same
choices of $T,\gamma,e$ and the other endpoints. In units of $\eta$ the
five maxima are $-55$, $-4$, $-71$, $-200195$ and $-297$. We also have
\[
 t(Q)\le0.081700,\qquad t(RQ^2)\le0.621105,\qquad t(RQ)\ge0.539404
\]
up to dyadic errors. This covers $w=0$ as well.
\end{proof}

\begin{lemma}[Comparisons for the variable floor]\label{lem:ang_variable_tests}
The comparisons of Lemma~\ref{lem:ang_wide_tests} hold for
Definition~\ref{def:ang_variable}.
\end{lemma}
\begin{proof}
The full finer test at $0.03$ gives a sum at most $1823/8000$.
Deleting a length reaching this cutoff leaves at most $0.197875$.
Other deletions preserve $q$ and the floor. Below $0.03$ the
unrounded ordinary thresholds exceed $0.227875$. Thus the support
and disjointness arguments of Lemma~\ref{lem:ang_many_tests} apply.
Use $S,q$ of Lemma~\ref{lem:ang_variable_place}. At most one length
exceeds $0.1$ since $2(0.1)+0.03>0.227875$. For the smooth means at
$0.03\le u<0.049$ the two tails plus $u$ are at most
$2(0.227938)+0.049<0.52005$. This follows from the tests at $0.03$,
including for the square at $3191$. For $S>0.2155$ we have $q<0.043$,
so above $q$ the outer tail is at most $0.197875$. All other ranges
in the smooth estimates of Lemma~\ref{lem:ang_wide_tests} are unchanged.

For mixed insertion only $S>0.2155$ and $0.03\le u\le q$ remain.
On this range
\[
 L(u)+2u\le\max(0.1975+S+2q,0.25292+S+q/2)\le0.499875,
\]
where the first bound uses the inner test and the second uses
$S+2q\le0.302375$ and $S+q/2\le(3(0.227875)+0.302375)/4=0.2465$.
Thus Lemmas~\ref{lem:pr_tag_insert} and~\ref{lem:dist_mesh} apply.
For $S\le0.2155$ use the mixed placement of Lemma~\ref{lem:ang_many_tests}.
For $S>0.2155$ the remaining outer total at $0.043375$ is at most
$0.197875$. With at most three lengths in the union use the placement
of Lemma~\ref{lem:ang_many_tests}. For the remaining cases give common primes to the outer parent.

With at least three inner lengths use Lemma~\ref{lem:ang_wide_tests},
putting the smallest outer length in part two in place of $v$ when
required if at least two occur. It is at most $0.197875/2$.
In the case with both smaller inner lengths in part three this leaves
at most $0.11075+0.197875-0.043375$ in part one. With at most one
outer length this case leaves at most two lengths in part one.

With at most two inner lengths write $t\ge v$ for them, padding with
zeros. If $v>d_3$ put $t$ in part two since $t\le0.1975-v<d_2$.
The remainder is at most $0.197875+0.1975/2<d_1$. Otherwise put $v$
in part three. With four outer lengths put the two smallest in part
two since they total at most $0.197875/2$, leaving at most
$0.14825+0.197875-2(0.043375)$. With three put their largest in
part two if possible, leaving at most $0.14825+2(0.197875)/3$.
Otherwise the two smaller fit there since $0.197875<2d_2$.
With two put the smaller in part two. In every case any two remaining
lengths fit in part one. This completes the mixed placements.

For exterior omissions and extensions use Lemma~\ref{lem:ang_variable_place}.
The assigned lower index $3365$ and the absence of occupied exterior
omissions for $k\ge3460$ are unchanged. For a center put
$\delta:=\delta(T)$ and use $B:=0.300020+\delta$,
$C:=\gamma-0.300030+\delta$ at the indices of
Lemma~\ref{lem:ang_wide_tests}. Then $C\ge0.171621$ and
$C+\delta\ge0.173616$ by minimizing $4T-1.999911+j\delta$ for
$j=2,3$ respectively at $T=1.625656/3$. The combined total is at
most $0.227875+0.20792<\gamma-10\eta$.
For inner total $I$ choose $W$ as in Lemma~\ref{lem:ang_many_tests}
with $C$ in place of $H$. Put $I-W$ in part two. If $S+W>B$ move
$q$ there too since
\[
 I-W+q<I+S+q-B\le0.173025-\delta<C,
\]
where the first step uses $W>B-S$, the second uses $I\le0.20792$
and $S+q\le0.265125$, and the third uses the bound on $C+\delta$.
The remaining total is at most $0.197875+0.08161<B$. The residual
conditions of Lemma~\ref{lem:pr_outer_groups} hold, so its insertion and
completion estimates apply at both kinds of center. This proves the
comparisons as in Lemma~\ref{lem:ang_many_tests}.
\end{proof}

\begin{lemma}[Transfer for the variable floor]\label{lem:ang_variable_transfer}
In the transfer $D_p^{\rm a}$ of Lemma~\ref{lem:ang_many_cost}
include also $1725\le m\le1823$ with
\[
 J(m):=\min(72,\lfloor(2307-m)/8\rfloor).
\]
Subtract the enlarged sum from the failure series of
Lemma~\ref{lem:ang_wide_cost} and add it to the outer exceptional
series there. On the additional exterior roots alone one may use
the enlarged sum.
\end{lemma}
\begin{proof}
Let $m\in I'_i$ at the original outer cut. For the new range
$46\le i\le62$ and $i<J(m)$ by substitution. A true mark $m$
with two lengths has both bins at least $1725-1186>57+4(72)$,
so these terms cancel. A transferred assignment at the true mark
therefore has at least three lengths reaching $0.03$. At a first
failure all other lengths are below $0.03$, since the mark there
would otherwise exceed $1823$. Ignore null bin endpoints by
Lemma~\ref{lem:ext_split}. The smallest length satisfies $q<y'_{J(m)}$,
so $z\le y'_{J(m)}\le0.043$. Thus
\[
 m\le\min(1823,2419-2(56+4J(m)))\le8000b_\circ,
\]
where the first step uses the definition of $J(m)$ and the second
uses $8000z\le56+4J(m)$. This excludes a first failure. The raised
minimum again retains a subset at every cyclic translate.

Conversely the exceptional deletions preserve all lengths reaching
$0.03$ since $0.19922+0.03>0.227875$. For a violation on an
additional root the argument of Lemma~\ref{lem:ang_many_cost} gives
full total above $X$, all bins at least $57+4i$ and a floor covering
$m$. Through $1724$ the same transfers suffice. Above $1724$ we
must have $m\le1823$, $q<0.043$ and $m+16000z\le2419$. Thus
$z\le y'_{J(m)}$ since $z$ is a multiple of $0.0005$. This proves
both coverings, with the other exceptional assignments unchanged.
\end{proof}

\begin{lemma}[Frequency bound for the transfer]\label{lem:ang_variable_tail}
For the new marks $1725\le m\le1823$ the frequencies $|p|>120$
in the transfer of Lemma~\ref{lem:ang_variable_transfer} cost less
than $2\cdot10^{-17}$ per series entry.
\end{lemma}
\begin{proof}
Put $B(t):=\max_i\sum_\lambda |b_{i\lambda}|e^{-\ell_\lambda t}$.
The sums of Lemma~\ref{lem:ang_coord} at $0.03,0.287$ give
$B(0.03)<2$ and $B(0.287)<0.19$ by outward evaluation at $192$ bits.
At a start $r'$ the transform of the row product with tilt based at
$r'$ has modulus at most $(B(r')^2+B(0.287)^2)/(|p|\omega)$ for
$p\ne0$. Indeed integrate the exponentials separately to $0.287$.
Each denominator has modulus at least $|p|\omega$ and the tilt at
the upper endpoint is at most one. The offsets of
Definition~\ref{def:bin_fraction} only increase the start and
contribute a factor at most one.

Every nonempty term starts at or beyond $0.03$ since the first bin
is at least $241$. The sum of the coefficient bounds over nonempty
assignments is at most $\exp(e^{177/8000}\log(1186/240))-1<4.13$
by the exponential series in the number of marks. Thus for each
row pair the sum of moduli before raising to power $33$ is at most
\[
 (26.8^2+0.19^2+4.13(2^2+0.19^2))/(|p|\omega)<760/(|p|\omega).
\]
The tail per entry is at most
\[
 \frac{4\cdot99e^{177(Y-1725/8000)}}{\tau}
 \frac{120}{32}(\frac{760}{120\omega})^{33}<2\cdot10^{-17},
\]
where the bound counts both frequency signs and both series and
integrates $t^{-33}$ from $120$, and the inequality follows by
substitution.
\end{proof}

\begin{lemma}[Costs for the variable floor]\label{lem:ang_variable_cost}
In Lemma~\ref{lem:ang_wide_cost} with Definition~\ref{def:ang_variable}
one may replace $265.452$ by $146.554$ and $0.00000177658$ by
$0.00000182735$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:ang_variable_transfer} in the loop of
Lemma~\ref{lem:ang_separate}, keeping $|p|\le256$ through $1724$
and $|p|\le120$ on the new marks by Lemma~\ref{lem:ang_variable_tail}.
The transform modulus before powering is below $0.858$. The sums of
absolute coefficients per entry for the transfer and the exceptional
series are below $0.005596$ and $0.209450$. The failure series has
bound $0.034983+0.021575+0.005596<0.215$. Thus the same panel and
frequency error allowances apply. In billionths the transferred sum
lies between $118.898$ and $118.899$. Subtraction on each panel
before rounding gives less than $146.544$ for failures and less
than $1.195$ with the weights $M_j$ of Lemma~\ref{lem:ang_before_delete}.
Adding $0.01$ to the former proves the first bound.

For the two-prime and additional exterior roots respectively use
Lemma~\ref{lem:ang_wide_cost} with the assignment and slope
$(i,1.15)$ and $(i_3,0.825)$. More precisely, for either slope $c$
replace the numerator $(3478-r)d$ in the definition of $A_r$ by
$c(3478-r)d$ and replace $1/D_r^+$ in the sum by $c/D_r^+$.
The weight $A_r+cz$ then satisfies the reciprocal bound since
\[
 (D_r^+/c)\log(1+c(3478-r)d/A_r)\le1\qquad(D_r^+>0)
\]
by the same exponential series. Use $h_a:=c+a/40$ for $0\le a\le320$
in the minimization for $G_j$ with $h_a-c$ in place of $h_a-1$.
The subtraction proof applies since the preserved lengths total
above $0.2$ in each case and $h_a\ge c$. Denote the two results by
$G^{(1)}_j,G^{(2)}_j$.

In the order $W_{Vj},B_{Vj},G^{(1)}_j,G^{(2)}_j$ the upper bounds
on the maxima, panel sums and costs are respectively
\[
 \begin{aligned}
 &(0.42,0.027,0.012,0.010),\\
 &(883.119,16.349,1.904,0.519),\\
 &(885.775,16.399,1.910,0.521),
 \end{aligned}
\]
where the maxima follow by the rational recursions, the panel sums
use $F_V^2$ on the exceptional series for the first two entries,
$R_p^+$ for the third and the enlarged transfer for the fourth,
and the costs add $0.01$ times each maximum before multiplication
by $1.00300225$.

On the unshifted exterior intervals $3191\le r\le3212$ weight the
unrestricted inserted square in Lemma~\ref{lem:ang_wide_cost} by
$(C_V^{\rm j}(3213)-C_V^{\rm j}(r))_+$ before adding. Summing the
same panels gives less than $9.663$ in billionths. The additional
charge in these units is at most
\[
 (\sqrt{9.663}+\sqrt{0.00000415(1.754)(368)})^2+o(1)<32(0.313)+o(1),
\]
where the first bound uses the triangle inequality in the weighted
norm and the maximum difference on the deleted terms, and the
second follows by squaring.

Put $g:=1.910+0.521+0.313=2.744$. With $H$ of
Lemma~\ref{lem:ang_wide_cost} the total cost in billionths is at most
\[
 11.87+32g+64\sqrt{3.068}\sqrt{16.399+g}
 +2H\sqrt{200.188}\sqrt{885.775}<1827.35,
\]
where the bound uses Lemma~\ref{lem:ang_variable_tests} in the same
deletion estimate and the inequality rounds square roots up in units
of $10^{-19}$.
\end{proof}

\begin{lemma}[Comparison for the variable floor]\label{lem:ang_variable_ratio}
For every fixed admissible $33$-tuple the weights of
Definition~\ref{def:ang_variable} satisfy $A^{\sharp 3}>0.5604299535$ and $A^{\natural 3}>0.5605369738$.
\end{lemma}
\begin{proof}
Use $x_4:=146.554$ by Lemma~\ref{lem:ang_variable_cost}. In the proof of
Lemma~\ref{lem:ang_wide_ratio} the five matrix products are now
bounded in billionths by
\[
 (175.335,31.189,14.842,33160.509,32941.090).
\]
The outer panel sum with the weights $M_j$ of
Lemma~\ref{lem:ang_before_delete} is below $1.195$. The bound per
deletion including errors is
\[
 1.00300225(1.195+0.017104(0.01+0.031))<1.200.
\]
For the quadratic terms put $m_0:=14.842$ and $n_0:=146.994$.
The required inequalities are $1.00300225x_4<n_0$ and
$0.14407(31.189)<0.948^2n_0$. The quadratic cost is at most
\[
 0.948m_0+2\sqrt{0.14407(31.189)n_0}+33(0.017320)(31.189)+33(1.200)<122.898.
\]
For $10^9J$ the bounds at the prime step and on erasure are respectively
\[
 (7342.056,7300.637),\qquad(4169.748,4141.472),
\]
where the entries use the same substitutions and upward rounding in
the order $\sharp 3,\natural 3$. The inclusion of discarded sets again
preserves the projections and short squares.

Put $Q:=0.56436116289-0.00000182735$. We obtain
\[
 \begin{aligned}
 A^{\sharp 3}&>\alpha_2(Q-0.000007464954)-\beta_2\,0.66476188\\
 &\qquad+0.00020510209+0.0000091477>0.5604299535,\\
 A^{\natural 3}&>\alpha_*(Q-0.000007423535)-\beta_*\,0.66476188\\
 &\qquad+0.00018200665+0.0000074129>0.5605369738,
 \end{aligned}
\]
where the first steps apply Lemma~\ref{lem:ang_variable_cost} and the
preceding estimates in the proof of Lemma~\ref{lem:ang_joint_ratio},
and the second steps follow by rational arithmetic.
\end{proof}

\subsection{Three single primes at the transition}

\begin{lemma}[A correction on the last group only]\label{lem:ang_single_list}
Keep $k+l=6467$, $l\le3179$ in Lemma~\ref{lem:ang_joint_charge}.
Starting at $532985\eta-kd$, cut at $T_i-kd$ with
$T_i:=(532986+i)\eta$ for $1\le i\le51$. Use $G_0,D'_0$ from
the first row of Definition~\ref{def:ang_band} through $i=27$ and
the second thereafter. Define $a,b,G_i,c'_i,R_i$ as in
Lemma~\ref{lem:ang_joint_charge} and take $Q_i:=Q_{i0}$ there at $T_i$.
Then
\[
 [R_i,Y_k]_\pi=[R_i,Y_k]_{G_i}+2c_i'[R_i,Y_{k,k}]_{Q_i}+o(1).
\]
Every contributing partition in $Q_i$ has three single primes $n_j$.
\end{lemma}
\begin{proof}
Use the endpoint tests in Lemma~\ref{lem:ang_joint_charge} with
$532987\le T_i/\eta\le533037$. Here $d_2\ge0.13195775$,
$d_3\ge0.070342$ and $d_2+d_3=0.20288975$ with $d_1:=0.297110$.
The same placement works, including Lemma~\ref{lem:ang_variable_tests}.
With the same ranges for $B,C,D,E,Z$ the five bilinear minima
in units of $\eta$ are
\[
 3/4,\qquad1160625/32,\qquad4419/128,\qquad
 8365037499/400000,\qquad272821/96 .
\]
We have $0.42906<\sigma<0.42966$, $h<0.06608$, $2\theta-\sigma<0.637$
and $l>0.14068$ in that test. The source cutoffs are $0.429176,0.43$,
respectively. We have $a+0.255-b\le0.542807<1-a$, $0.255<2b$ and
$1-a-0.25-(2(T_i+5\eta)-0.75+15\eta)\ge4632\eta$.
Thus the restrictions and marked terms work as there.

Consider the expansion of $P_3$ in Lemma~\ref{lem:ang_band_replace}
after removing the intermediate subset exclusion. For assigned indices
below $k$ the total is at most $T_i-d<0.532955$. Keep the block
cuts and the roughness bound $b$, but test the free pairs at
$a':=0.429066$. An intermediate pair uses Lemma~\ref{lem:ang_final_range}
at $T':=0.532985$, with the original short estimate at totals
through $0.4999$. To a low pair adjoin its complementary prime factors
to first crossing of $a'$. This is possible since the full pair
exceeds $1-a$, and each increment is at most $b<1-2a'$.
Use the same bilinear estimate. If all three free pairs are high,
their sum gives
\[
 \mu\le(3a'-1)/2=0.143599<(9-15(T'+5\eta))/7+8\eta .
\]
Hence Lemma~\ref{lem:pr_shorter_lift} suffices on every such group.

Use the selection of Lemma~\ref{lem:ang_joint_charge} at $t:=0$ for
the last group. Substitution gives $v-10.5\epsilon\ge317\eta/4$
and $r-g\ge3056\eta$. The same endpoint tests for
Lemma~\ref{lem:pr_fact_cubic} give the three minima in units of $\eta$
\[
 1721/1800,\qquad1489/1800,\qquad1410047/24 .
\]
This proves the identity.

Each $n_j$ has one or two primes, all of lengths above $b$,
as in Lemma~\ref{lem:ang_band_square} since $v>8\epsilon$.
Suppose $n_1$ has two, of lengths $p,q$. Both lengths are at most
$M+8\epsilon<0.15$ and all $X_j\le E+8\epsilon<0.29$.
Thus $p+X_2,q+X_3<1-a$, so both are below $a$ by exclusion.
Starting at $p+X_2$, adjoin all primes of the three $d_j$ one at
a time. The final length $1-q-X_3$ exceeds $1-a$, whereas every
increment is below $b=1-2a$. This contradicts exclusion at the first
crossing of $a$. Permuting the indices proves the assertion.
\end{proof}

\begin{lemma}[Charges for singles]\label{lem:ang_single_price}
For Definition~\ref{def:ang_variable} the estimate of
Lemma~\ref{lem:ang_variable_cost} holds with a form $Q_c^{\rm p}$
having the same exterior price and a weakly smaller inner price.
Moreover
\[
 \lim_x (Q_c^{\rm p}-Q_c^{\rm j})(\widetilde U,\widetilde V)>351.15\cdot10^{-9}.
\]
\end{lemma}
\begin{proof}
Use $\Phi,L$ of Lemma~\ref{lem:ang_joint_charge} at each $T_i$ with
$t:=0$. For $Q_i$ in the inner square and $\max_{h\le i}|Q_h|$
in the exterior square take respectively
\[
 C_i:=\Phi L^3(245/3)\epsilon^3/6,\qquad
 H_i:=\Phi(70L/9)\epsilon^2/0.087 .
\]
Indeed Lemma~\ref{lem:ang_single_list} leaves only the three singles.
The increasing regions and the three fractional weights of
Lemma~\ref{lem:ang_joint_charge} still cover the maximum.
Use $y:=0.087$ in the auxiliary square since
$P+X_j+2y\le0.429269+0.174<0.6034$ and the two remaining primes
have lengths above $0.28$. The density recursion there gives
$\Phi=1793,2542,3138,7954$ at $i=1,27,41,51$ respectively.

Take $\lambda_i$ successively $0.0315,0.0244,0.014$ through
$27,41,51$, and $\lambda_{52}:=0$. Complete the square with
$\max_i\lambda_i|Q_i|$ as in Lemma~\ref{lem:ang_joint_charge},
retaining the exact $c_i'$ of Lemma~\ref{lem:ang_band_replace}
in the diagonal terms. In units of $10^{-8}$ this gives additions
\[
 u_{ij}':=\lceil4\cdot10^8(c_i')^2 C_i/\lambda_i\rceil,\qquad
 v':=\lceil10^8\sum_{i=1}^{51}(\lambda_i-\lambda_{i+1})H_i\rceil
 =739304 .
\]
Thus the old exterior allowance $740614$ at $k$ suffices, and the
allowances at $k-1,k-2$ may also be kept. The five sums of $u_{ij}'$
over $i$ in row order are
\[
 61913217,\quad61665612,\quad61320893,\quad60330864,\quad59040622 .
\]

For $i\le49$ let $g_{ij}$ be the old $u$ in
Lemma~\ref{lem:ang_joint_charge} on the containing portion minus $u_{ij}'$.
For $i=50,51$ put
\[
 \begin{aligned}
 (m_1,\ldots,m_5)&:=(13218394,12097015,11361695,17955783,25250561),\\
 g_{ij}&:=m_j-10^8D_{172,j}-u_{ij}' .
 \end{aligned}
\]
Indeed $s_{172}=6459$, $s_{173}=6467$, so there is no split of
Definition~\ref{def:pr_cut} at this sum. Beyond $533035\eta$ the old
offers use only the upper endpoint at $6467$ and the four sources of
Definition~\ref{def:pr_inside_later} there, including their restrictions
in Definition~\ref{def:ang_cap_late}. The least of these five source
prices in units of $10^{-8}$ is $m_j$, attained at $h=172$.
Through $533035\eta$ the old signed price is below all five by
substitution, since $0<\beta_k\le1$. The minima of $g_{ij}$ over
$i$ are $0,6,12,31,56$ respectively.

Use $\lceil JD'_0/\beta_k\rceil+10^{-8}Ju_{ij}'$ on each portion.
There is no sharing at $6467$. Thus $JC_U^{\rm j}$ can be reduced
by $100w_kg_{ij}$ there, with $w_k$ of Definition~\ref{def:ang_band_cost}.
For the last two portions use $1/\beta_k\ge1$ on the difference
of the source prices. Both roundings preserve the stated reduction
since $10^{-8}J$ and $10^{-18}J$ are integers.
This defines the new inner price, leaving all harmonic coefficients
unchanged. The summation and shifted estimates of
Lemmas~\ref{lem:ang_joint_charge} and~\ref{lem:ang_variable_cost}
therefore give the claimed comparison.

For the decrease repeat the lower sums of Lemma~\ref{lem:ang_mesh_charge}.
For each $3288\le k\le3477$ cut the panels at $532985\eta-kd$
and the $51$ endpoints $T_i-kd$. Multiply the lower sum for the
inserted inner square on portion $i$ by $100w_kg_{ij}/J$.
With the same $20$ nodes on each resulting panel and the outward
errors of Lemma~\ref{lem:ang_charged_value}, the five decreases
in billionths exceed respectively
\[
 96.895,\qquad48.023,\qquad62.718,\qquad58.341,\qquad85.186 .
\]
Their sum gives the result.
\end{proof}

\subsection{A third angular form and a shorter Fourier sum}

\begin{definition}[A third angular form]\label{def:ang_third_form}
Use $P,V_0$ of Definition~\ref{def:ang_second_form} and put
\[
 V_3:=10^{-10}\begin{pmatrix}
 -44250769&-19174397&-4815393730&-419720020\\
 -19174397&-10131919&-2617924422&-463194107\\
 -4815393730&-2617924422&1667643559785&-581085955612\\
 -419720020&-463194107&-581085955612&2391511679640
 \end{pmatrix}.
\]
Set $\alpha_3:=0.9949470183$, $\beta_3:=0.0045620522$ and
\[
 w_x^{(3)}:=w_x^{\natural 3}+P^\top(V_3-V_0)P
\]
with $w_x^{\natural 3}$ of Definition~\ref{def:ang_variable}.
Use superscript $(3)$ for its means, loss and budget. Form
$M_3$, $C_3$, $Q_3$, $\mathcal Z_3$, $d_{(3)}$, $n_{(3)}$ and the four projections
as in Definition~\ref{def:ang_second_form}, replacing
$V_2,\alpha_2,\beta_2$ by $V_3,\alpha_3,\beta_3$.
\end{definition}

\begin{lemma}[Minima and products of the third form]\label{lem:ang_third_min}
We have $w_x^{(3)}\ge0$ and $C_3>0$.
The limiting squares of $L_0\Gamma,\mathscr T\Gamma$ for $C_3$ exceed
$0.00069691495,0.0000571684$, respectively.
\end{lemma}
\begin{proof}
With $S,T$ of Lemma~\ref{lem:ang_second_min} we have
\[
 C_3=C_2+V_3-V_2+T^\top(Q_2-Q_3)T.
\]
By rational elimination the pivots of $C_3$ exceed $0.004$,
$0.00024$, $0.00094$ and $0.000093$ in order. Those of
$S(V_3)-S(V_0)$ exceed $10^{-9}$ and those of the lower right block
of $V_3$ exceed $166$ and $218$. Thus the minimum argument of
Lemmas~\ref{lem:ang_second_min} and~\ref{lem:ang_finer_means} gives
nonnegativity.

The sums of absolute entries of $V_3,C_3$ are below $524,532$,
respectively. Form the three Gram matrices of
Lemma~\ref{lem:ang_second_means} in the order $F_V,F_U,G_V,G_U$,
rounding entries down in units of $10^{-15}$. The ordinary and erased
contractions with $V_3$ differ from $-0.0065997083671$ and
$-0.0065379318201$ by less than $10^{-13}$. The contraction with
$C_3$ of the short matrix in Lemma~\ref{lem:ang_short_mass} exceeds
$0.0006969149550$. Allowing $1064\cdot10^{-15}$ in each contraction
gives the bounds on $d_{(3)},n_{(3)}$ and the short square.

In Lemma~\ref{lem:ang_updated_masses} substitute the blocks of $V_3$
into $B_e$. The coordinate maxima of $\sigma$ over all $26$ rows
are below $(107.39022,180.65198,58.41276)$ and the upper left entries
on the last eleven rows are below $165.80197$ by integer multiplication.
The discarded increase in $D$ in billionths is at most
\[
 \begin{aligned}
 &(107.39022,180.65198,58.41276,165.80197)\\
 &\qquad\cdot(28.231,31.137,14.794,146.554)^\top<33819.795,
 \end{aligned}
\]
where the bound uses the masses in Lemma~\ref{lem:ang_variable_ratio}
and the inequality follows by multiplication. After adding the two changes we have
$D^{(3)}<D_0-0.00659970836+0.000033819795$.
On erasure
the discarded quadratic term is nonnegative by the lower right block
of $V_3$.

Apply Lemma~\ref{lem:ang_clear_pair} with $C_3$ in the completed
square of Lemma~\ref{lem:ang_short_square}. Indeed $C_3>0$ and the
eliminated block is unchanged. The last two rows applied to $\Gamma$
give $\alpha_3\mathcal Z_3-\beta_3(0,\widetilde U)^\top$.
The mass rule of Lemma~\ref{lem:ang_clear_mass} with $C_3$ gives
less than $0.00757$ for the integrated trace including the factor
$33$. Replacing $515$ by $532$ in the analytic quadrature bounds
leaves the errors below $10^{-57},10^{-60}$. The integrated density
error is below $13(0.00758)(3.3\cdot10^{-11})<3.3\cdot10^{-12}$.
In millionths the mass sum exceeds $57.203666$ and the sum of the
$74$ charges including errors is below $0.035204$, of which the
first group contributes less than $0.001502$. Subtraction proves
the claimed bound on the second square.
\end{proof}

\begin{lemma}[A majorant of degree twelve]\label{lem:ang_window_twelve}
In Lemma~\ref{lem:ang_rounded_lift} one may use
\[
 f_{12}(u):=10^{-8}(4214717+\sum_{l=1}^{12}
   (a_l\cos(l\omega u)+b_l\sin(l\omega u)))
\]
in the omitted coordinate, with the following successive blocks of six
entries for $a,b$ in that order.
\[
 \begin{array}{rrrrrr}
 7281024&4992679&2802473&1285554&410122&-34001\\
 -229921&-291711&-283616&-238154&-172824&-93519\\
 2852770&4374338&4498644&3885580&3085290&2352923\\
 1755771&1288455&921992&630642&390862&185550
 \end{array}
\]
\end{lemma}
\begin{proof}
Set $g(u):=f_{12}(u)-\nu u e^{-\nu u}$. On $[0,\tau]$ we have
\[
 |g''(u)|\le 2\nu^2+10^{-8}\sum_{l=1}^{12}
 (l\omega)^2\sqrt{a_l^2+b_l^2}<74000,
\]
where the first step differentiates twice and uses
$|2-t|e^{-t}\le2$ for $t\ge0$, and the second follows by substitution.
At $u:=j\cdot10^{-6}$ for $0\le j\le160000$ direct evaluation gives
$g(u)>3.3\cdot10^{-6}$. For reproduction use outward intervals at
$192$ bits, starting both powers at one and multiplying successively
by $e^{\mathrm i\omega/10^6}$ and $e^{-\nu/10^6}$. Evaluate the sum
by Horner's rule with coefficients $a_l-\mathrm i b_l$ and take the
real part. Linear interpolation costs at most $74000\cdot10^{-12}/8$.
Thus $g>3\cdot10^{-6}$ on this period. Since $\nu u e^{-\nu u}$
decreases from below $2\cdot10^{-11}$ for $u\ge\tau$, periodicity
gives $\nu u_+ e^{-\nu u}\le f_{12}(u)$ for all real $u$.
This is the only property used in place of Lemma~\ref{lem:ang_window}.
\end{proof}

\begin{lemma}[Projections for the three forms]\label{lem:ang_third_proj}
For the prices of Lemma~\ref{lem:ang_five} the componentwise upper
bounds in billionths for $\widehat p,\widehat q,p',q'$ in the order
$V_3,V_2,V_0$ are
\[
 \begin{array}{rrrr}
 1214.429&249.691&257.122&59.193\\
 1268.051&254.165&430.230&63.501\\
 1270.776&232.741&452.391&40.040
 \end{array}
\]
with the corresponding subscripts understood.
\end{lemma}
\begin{proof}
Use the last two rows of $V_3$ in Lemma~\ref{lem:ang_second_proj}.
The affine rows before insertion have moduli below $5.58,1.20$
by checking both ends of each piece. The component maxima at the
$20$ nodes per panel plus $0.002178$ are bounded in hundredths by
\[
 \begin{array}{rrrrrrrrrrrrr}
 24&4&22&9&8&13&6&16&12&28&34&29&21\\
 10&3&7&2&3&4&8&5&4&8&6&15&15
 \end{array}
\]
by the primitive calculation of Lemma~\ref{lem:ang_charged_value}.
Thus the full low contributions $c^\top Wc$ of
Lemma~\ref{lem:ang_low_proj} for $Y,X$ are below $0.246,0.030$ in
billionths. The component sums $2.26,0.90$ permit allowances
$0.004,0.001$ there. After division by $\alpha_3$ on short totals
the sums are below $19.98,6.60$, so the switched allowances apply.

For the rounded part use Lemma~\ref{lem:ang_window_twelve} in the
calculation of Lemma~\ref{lem:ang_projection}. For $1\le l\le12$
the coefficient at $l$ is $10^{-8}(a_l-\mathrm i b_l)/2$, that at
$-l$ is its conjugate and the constant is $0.04214717$. Multiply by
the same phase $e^{\mathrm i l\omega(E-r)}$ at frequency $p-l$.
The sum of absolute coefficients is below $0.389$ by squaring and
rounding the moduli up to multiples of $10^{-8}$. Use $0.389$ in
place of $0.386$ in the tail bound there, which stays below
$1.4\cdot10^{-15}$. Collect the frequencies through $268$.
For the panel error use the following bound which includes both
signs of the frequency. Let $Q_{iE}$ be the $i,i$ entry of the
$p=0$ term in Definition~\ref{def:dhl33_mark_sum} for $n=32$,
including $1/\tau$, with $f$ replaced by $1$. Then
\[
 513(0.389)\max_i Q_{iX}<0.076,\qquad
 513(0.389)\max_i Q_{iY}<1.588 .
\]
For reproduction use only positive sums. In
Definition~\ref{def:dhl33_bin_shift} bound the integral from
$r'=r+h\delta$ by
\[
 \frac{1-e^{-\nu\delta}}\nu
 \sum_{a=0}^{(0.287-r')/\delta-1}
 e^{-\nu a\delta}P_i(r'+a\delta)^2 ,
\]
using monotonicity from Lemma~\ref{lem:ang_coord}. Sum backwards
on this grid, form the polynomial in $z$, square five times modulo
$z^{1024}-1$ and multiply by the omitted polynomial with $f=1$.
Sum over $I_j$ for the $28$ cutoffs with the weights there.
These bounds allow rounding up to multiples of $10^{-44}$ after
each polynomial product using $192$ bits for the elementary functions.

For fixed $p$ the sum of coefficient moduli from $i,i'$ is at most
$0.389\sqrt{Q_{iE}Q_{i'E}}$ by the triangle inequality on the window
and Cauchy--Schwarz on the remaining products. For $|p|>128$
use instead the absolute tail calculation of Lemma~\ref{lem:ang_projection}
with $128$ in place of $256$ and $0.389$ as above, giving less than
$0.000003$ per range. Thus even for both ranges together the sum
is below $(0.076+1.588)257/513+0.000006<1$. The panel allowances
are unchanged.

With the same $192$-bit rule the sums for rows one, two and five
on totals at least $2587d$ are below $1148.625$, $145.432$ and
$53.387$ in billionths. For rows three and four use the last two
rows of each $V_j$ on the four primitives as in
Lemma~\ref{lem:ang_second_proj}. Upper sums on the first $2724$
panels followed by the sums on all panels are respectively
\[
 \begin{array}{rrrr}
 64.176&50.229&256.872&59.162\\
 117.336&54.752&429.836&63.462\\
 120.108&33.548&451.970&40.018
 \end{array}
\]
in the same order. Thus
\[
 \begin{aligned}
 10^9\widehat p_3&<(64.176+0.246)/\alpha_3^2+1148.625+0.422+0.303
 <1214.429,\\
 10^9\widehat q_3&<(50.229+0.030)/\alpha_3^2+145.432+53.387\\
 &\qquad+0.058+0.005+0.033+0.005<249.691,\\
 10^9p'_3&<256.872+0.246+0.004=257.122,\\
 10^9q'_3&<59.162+0.030+0.001=59.193,
 \end{aligned}
\]
where the first steps add the low terms and allowances with the
short division of Lemma~\ref{lem:ang_switch} on the first two
rows and the second follow by arithmetic. For $V_2,V_0$ use the
same calculation with the corresponding low terms, divisors and
allowances of Lemma~\ref{lem:ang_low_proj}.
\end{proof}

\begin{lemma}[Comparison for the three forms]\label{lem:ang_third_ratio}
For Definitions~\ref{def:ang_variable} and~\ref{def:ang_third_form} we have
$A^{(3)}>0.5592229866$, $A^{\sharp 3}>0.5604312012$ and $A^{\natural 3}>0.5605382188$.
\end{lemma}
\begin{proof}
Use the order $(3),\sharp 3,\natural 3$ throughout. In billionths
take $(175.335,31.189)$ for the bounds on $(v_*,u_*)$ of
Lemma~\ref{lem:ang_variable_ratio}. With Lemma~\ref{lem:ang_third_proj}
the upper bounds for $10^9J$ in Lemma~\ref{lem:ang_exclusion} at the
prime step and on erasure are respectively
\[
 (6315.491,6440.314,6402.070),\quad (2933.099,3666.828,3641.783)
\]
by rounding square roots up in units of $10^{-19}$. The quadratic
cost $122.898$ in Lemma~\ref{lem:ang_variable_ratio} uses only the
profiles, masks and price limits. Adding it gives the prime exclusion
bounds $6438.389$, $6563.212$ and $6524.968$ respectively.

Put $Q:=0.56436116289-0.00000182735+0.00000035115$. We obtain
\[
 \begin{aligned}
 A^{(3)}&>\alpha_3(Q-0.000006438389)-\beta_3\,0.66476188\\
 &\qquad+0.00069691495+0.0000571684>0.5592229866,\\
 A^{\sharp 3}&>\alpha_2(Q-0.000006563212)-\beta_2\,0.66476188\\
 &\qquad+0.00020510209+0.0000091477>0.5604312012,\\
 A^{\natural 3}&>\alpha_*(Q-0.000006524968)-\beta_*\,0.66476188\\
 &\qquad+0.00018200665+0.0000074129>0.5605382188,
 \end{aligned}
\]
where the first steps for the prime means use the comparison of
Lemma~\ref{lem:ang_short_square} with the price of
Lemma~\ref{lem:ang_single_price}, the preceding exclusion bounds and
both retained squares as in Lemmas~\ref{lem:ang_third_min}
and~\ref{lem:ang_variable_ratio}. The second steps are rational arithmetic.
\end{proof}

\subsection{Increasing both floors}

\begin{definition}[Two further increases]\label{def:ang_both}
Use Definitions~\ref{def:ang_variable} and~\ref{def:ang_third_form}.
Take the maximum with the following floors in the indicated finer
full tests and in the corresponding retained supports. In each case
let $q$ denote the smallest of the indicated lengths and $z$ the least
multiple of $0.0005$ strictly above $q$.
\begin{itemize}
\item On $0.2133<s\le X$ in the inner test and at retained inner
totals above $0.2133$, require at least three lengths reaching $0.03$
and $q<0.0485$ for the increase. For $y\ge0.007$ take
\[
 b_{\rm i}:=\min(0.207875,0.226875-z/2,0.297-2z,0.272875-1.5z).
\]
\item On $X<s\le Y$ in the outer test and at retained outer totals,
require no length in $[0.026,0.027)$ and at least three reaching
$0.027$ for the increase. For $y\ge0.026$ take
\[
 b_{\rm o}:=\min(0.302375-2z,0.246875-z/2).
\]
\end{itemize}
Add retained roots needing the inner increase to $U_b$ only and
those needing the outer increase to $V_b$ only, with the total length
conditions of Definition~\ref{def:ang_final_pairs}.
Keep all previous exceptional sets. Assign an exterior root needing
the outer increase to $\max(3460,r)$ on interval $r$. Keep the
remaining assignments, low tests and coarse tests. Write
$(4),\sharp 4,\natural 4$ for the three superscripts in the order
of Lemma~\ref{lem:ang_third_ratio}.
\end{definition}

\begin{lemma}[Support for the two increases]\label{lem:ang_both_support}
In Definition~\ref{def:ang_both} the support and separation required
in Lemmas~\ref{lem:ang_prime_support} and~\ref{lem:ang_exceptional_gram}
hold with the enlarged sets.
\end{lemma}
\begin{proof}
For the inner test the full cutoff at $0.03$ is at most $1663/8000$.
Deleting a length reaching $0.03$ leaves at most $0.177875$ there.
Other deletions preserve the increase. Below $0.03$ the ordinary
inner bound is at least $0.20792$ on the range of the increase.
On a retained root needing it a previous violation must contain all
lengths reaching $0.03$, since $0.1975+0.03>0.20792$.
Write $I$ for their sum. We have
\[
 \begin{aligned}
 0.1975<I&\le0.207875, & I+q/2&\le0.226875,\\
 I+2q&\le0.297, & I+1.5q&\le0.272875.
 \end{aligned}
\]
Thus $I+q\le0.249875$ by averaging and $I+3q<0.346058$ by
$q<0.0485$. Above $q$ the remaining sum is at most $0.177875$.
Hence the ordinary outer tests hold even with floor $0.2$, and
the low conditions are unchanged. No ordinary designated outer pair
can occur since its total is at least $0.19922$ and a third length
reaches $0.03$. This excludes both kinds of outer exceptions.
It also proves that a full root giving an outer exception still
has total above $X$. Otherwise the retained inner test would apply
at the exceptional root, which has total above $0.23698$.

For the outer increase the previous floor suffices for $q\ge0.03$
and $z\ge0.03725$ by comparison with $0.302375-2z$.
The largest new floor is $0.233125$. The ordinary threshold at
$0.026$ is $0.233938$. On a full root needing the increase the
rounded sum of lengths reaching $0.027$ is at most $0.233125$ by
the test at $y'_{40}$. Here the ordinary cutoff uses
$0.272938-1.5(0.0275)$ and the preceding floors are at most $0.227875$.
Deleting such a length leaves at most $0.206125$ above $0.026$.
Through $0.03$ the ordinary test then suffices. At and above
$0.03$ three or more lengths reaching $0.03$ have the previous
floor $0.2155$. For two with sum above $0.2$ the smaller is in
$(0.05175,0.1030625]$, so the same floor applies. The other
deletions preserve the new test.

On a retained root needing this increase let $S$ be the sum at
$0.027$. A violation of the preceding tests contains all these
lengths by the same deletion bound. Thus $S\le b_{\rm o}$ and
$S>0.227875$. For the latter use the previous variable floor if
$q\ge0.03$, and otherwise the ordinary threshold at $q$, which is
at least $0.227938$. The inner test excludes such a root. At most
one length exceeds $0.103375$ since $2(0.103375)+0.027>0.233125$.
This proves the assertions.
\end{proof}

\begin{lemma}[Placements for the two increases]\label{lem:ang_both_tests}
The signed and rectangular comparisons of Lemma~\ref{lem:ang_variable_tests}
and the change in Lemma~\ref{lem:ang_single_list} apply to
Definition~\ref{def:ang_both}.
\end{lemma}
\begin{proof}
Use $I,S$ of Lemma~\ref{lem:ang_both_support}. For a new inner root
use the initial cutoff $0.05$ against an inner partner. In the mixed
comparisons above $0.4999$ the outer partner is ordinary since at
most one exceptional coefficient occurs. Use $y_0\ge0.04975$ from
Lemma~\ref{lem:ordinary_outer}. The initial inner bound $0.1975$
holds in both cases since $q<0.0485$. Thus the earlier placements,
including Lemmas~\ref{lem:ang_final_range} and~\ref{lem:ang_single_list},
apply. On $0.03\le y\le q$ the inner tail plus $y$ is at most
$0.249875$. The previous inner bound plus $y$ is at most
$\max(0.1975+0.0485,0.25292-0.03/2)$. Hence on two inner roots
$L(y)+2y\le0.49975$ whenever an increase is used. On mixed roots
\[
 L(y)+2y\le\max(I+2q+0.202875,I+q/2+0.272938)\le0.499875,
\]
where the first step uses the ordinary and excess bounds of
Lemma~\ref{lem:dist_tails}, and the second uses
Lemma~\ref{lem:ang_both_support}. This suffices for insertion and
the divisor mesh. All other ranges use the previous tail estimates.
For center omissions the inner tests imply the ordinary outer
conditions and preserve the low bound with the actual index, as in
Lemma~\ref{lem:ang_term_place}. Against a shifted or additional
exceptional partner the new inner coefficient is zero.

For the new outer class take $y_0:=0.043375$. On $[0.026,q]$ we have
\[
 L(y)+2y\le\max(0.1975+S+2q,0.25292+S+q/2)\le0.499875,
\]
where the first step uses the previous inner test since the partner
is nonexceptional, and the second uses the two bounds on $S$ in
Definition~\ref{def:ang_both}. Below $0.026$ the tests are unchanged
and above $q$ the outer sum is at most $0.206125$. Thus the earlier
exceptional estimates suffice for insertion and the mesh.

Assign common primes to the outer parent. For three or more inner
lengths at $y_0$ the placements of Lemma~\ref{lem:ang_variable_tests}
apply since the smallest of two or more outer lengths is at most
$0.206125/2<0.10344$. When both smaller inner lengths go in part
three this leaves at most $0.11075+0.206125-0.043375$ in part
one, or only two lengths if there is at most one outer length.
With at most two inner lengths $t\ge v$, padding by zeros, put $t$
in part two if $v>d_3$. Indeed $t\le0.1975-v<d_2$ and the remainder
is at most $0.206125+0.08161<0.297110$ by nonexceptionality.
Otherwise put $v$ in part three. With four outer lengths put the two
smallest in part two and with three put their largest there if it
fits. These leave at most $0.14825+0.206125-2(0.043375)$ and
$0.14825+2(0.206125)/3$, respectively. If the largest of three
does not fit, the other two fit since $0.206125<2d_2$. With two put
the smaller in part two. Any two remaining lengths fit in part one.

For the smooth means the two tails plus $y$ are bounded on
$[0.026,0.03)$ by $2(0.233938)+0.03=0.497876$. At $0.03$ a new
outer root with $q<0.03$ loses that length. Otherwise
$S\le0.246875-0.03/2$. Hence on $[0.03,0.049)$ use
$2(0.231875)+0.049=0.51275$. From $0.049$ the new outer tail
is at most $0.206125$ and the inner bound $0.1975$ holds. This
preserves the exceptional Gram estimate and the square at $3191$.

Against the new exterior class only omitted centers remain since
$4(3460+3213)d-1.699880>0.5$. Use cutoff $0.027$ with
$d_1:=0.300020$ and $d_2>0.17825$ as in Lemma~\ref{lem:ang_term_place}
since $k+l\ge6604$ for the common and actual indices. The inner
total $I'$ there is at most $0.21242$. The combined total is below
$d_1+d_2$. As in Lemma~\ref{lem:ang_many_tests} choose inner lengths
of sum $W$ between $(I'-0.17825)_+$ and $0.08161$, since at most one
exceeds $0.08161$ and $2(0.21242-0.17825)<0.08161$. Put the rest
in part two. If $S+W>d_1$ move $q$ there too since
\[
 I'-W+q<I'+S+q-d_1\le0.21242+0.265375-0.300020<0.17825,
\]
where the first step uses $W>d_1-S$, the second uses
$S+q\le(0.302375+2(0.246875))/3$ and the bound on $I'$, and the
third follows by subtraction. The remainder is at most
$0.206125+0.08161<d_1$. Remove duplicates and absent primes.
On $0.026\le y<0.027$ we have
\[
 L(y)+2y\le0.233125+0.25292+y/2\le0.499545,
\]
where the first step uses the inner test and the absence of outer
lengths in this interval, and the second uses $y<0.027$.
Below $0.026$ use the previous tests. Lemma~\ref{lem:pr_outer_groups}
now completes the placement. All additional cuts are affine on
finitely many pieces, so the localization is unchanged.
\end{proof}

\begin{lemma}[Two transfers of marks]\label{lem:ang_both_mark}
For the inner and outer failure series of Lemmas~\ref{lem:ang_separate}
and~\ref{lem:ang_variable_cost} respectively, use the following
transfers. For each $m$ take $i$ with $m\in I'_i$ at the original
cutoff. Take the contribution with minimum bin $57+4a$ less that
with minimum bin $57+4J$. For $1581\le m\le1663$ in the inner series put
\[
 \begin{aligned}
 a&:=i,\\
 J&:=\min(83,\lfloor(3574-2m)/4\rfloor,\lfloor(2264-m)/8\rfloor,
 \lfloor(4198-2m)/12\rfloor).
 \end{aligned}
\]
For $1824\le m\le1865$ in the outer series put
\[
 a:=\max(40,i),\qquad J:=\min(\lfloor(2307-m)/8\rfloor,\lfloor(1947-m)/2\rfloor).
\]
Subtract each transfer from the corresponding failure series and
add it to the corresponding exceptional series of
Lemmas~\ref{lem:ang_final_mass} and~\ref{lem:ang_variable_cost}.
\end{lemma}
\begin{proof}
We ignore null bin walls by Lemma~\ref{lem:ext_split}. In both cases
raising the minimum selects a subset even at every cyclic translate,
leaving nonnegative squares there. On the inner range $B'_{45}=1663$,
$B'_{59}=1580$ and $46\le i\le59<J$ by substitution. Some selected
bin is at most $56+4J\le388$. A pair is impossible since
$1581-1186>388$. At a first failure no other length reaches $0.03$
since $1581+240>1663$. Thus $q<y'_J$, so $8000z\le56+4J$. We have
\[
 2m+8000z\le3630,\quad m+16000z\le2376,\quad 2m+24000z\le4366
\]
by the three integer parts. Thus $b_{\rm i}$ covers the mark.

Conversely a retained root needing the inner increase preserves all
lengths reaching $0.03$ on its full root by the full test there and
$I>0.1975$. Their mark $m$ lies in $[1581,1663]$. At an earlier
violation $y\le q$ the previous continuous cutoff is below $m/8000$.
Hence the first original index $i$ with $B'_i<m$ has $y'_i\le y$.
For $y'_j\le y<y'_{j+1}$ the finer test at $j$ contains all these
lengths and requires the new floor. Thus $8000z\le56+4J$ by the
integer parts and $q<0.0485$, so the transfer counts this root.

On the outer range $39\le i\le45$ and $a<J\le60$. For a pair both
bins are at least $1824-1186>57+4(60)$. Thus a transferred true mark
has at least three lengths reaching $0.027$. No other length reaches
$0.026$ at a first failure by the preceding test there since
$1824+208$ exceeds its cutoff. We have
\[
 q<y'_J\quad\Longleftrightarrow\quad m+16000z\le2419\text{ and }m+4000z\le1975,
\]
since $8000z$ ranges over multiples of four. Thus $b_{\rm o}$ covers the mark.

Conversely a full root needing this outer increase has total above $X$.
Mark all lengths reaching $0.027$. Their sum in bins is at most $1865$.
Losing one leaves at most $1865-217=1648$, covered below $0.03$ by
the ordinary tests. At and above $0.03$ three or more lengths there
have the previous floor $0.2155$. For two of mark above $1600$ the
smaller bin lies between $1601-1186$ and $824$, giving the pair floor.
Hence a violation includes all marked lengths. For $q<0.03$ the
ordinary rounded tests through $q$ permit $1823$. For $q\ge0.03$
the preceding variable floor permits $1823$ whenever this increase
is needed. Thus $1824\le m\le1865$. The violating test has index
$j\ge i$ with $y'_j\le q$, so every bin is at least $57+4a$.
The new floor covers $m$ and gives $q<y'_J$. This counts the full
root even when a deletion leaves an earlier exceptional assignment.
\end{proof}

\begin{lemma}[Costs for both increases]\label{lem:ang_both_cost}
With Definition~\ref{def:ang_both} one may take
\[
 x:=(13.530,16.847,8.266,143.178)^\top
\]
in the proof of Lemma~\ref{lem:ang_low_costs}. With the price of
Lemma~\ref{lem:ang_single_price} we have
\[
 Q_\pi(U,V)\ge Q_c^{\rm p}(U,V)-0.00000185218+o(1).
\]
\end{lemma}
\begin{proof}
Keep the preceding frequency ranges and take $|p|\le120$ for the two
transfers in Lemma~\ref{lem:ang_both_mark}. Their minimum bins are at
least $241,217$, respectively. In Lemma~\ref{lem:ang_variable_tail}
the sum at $0.027$ gives $B(0.027)<2.126$ at $192$ bits. The nonempty
coefficient bound is $\exp(e^{177/8000}\log(1186/216))-1<4.71$.
Thus the same bound $760/(|p|\omega)$ holds since
$26.8^2+0.19^2+4.71(2.126^2+0.19^2)<760$. For
$(l,m,E):=(83,1581,X),(42,1824,Y)$ respectively the tail per entry
is bounded by
\[
 \frac{4l e^{177(E-m/8000)}}{\tau}\frac{120}{32}
 (\frac{760}{120\omega})^{33},
\]
which is less than $6\cdot10^{-18},9\cdot10^{-19}$ respectively
by substitution.

Use the $4096$ roots, cells and panels of Lemma~\ref{lem:ang_separate}.
The maximum modulus before powering is below $0.858$. The sums of
absolute Fourier coefficients per entry on the transfers are below
$0.003166,0.000367$. For the inner exceptional series the bound is
$0.198159+0.003166$ by Lemma~\ref{lem:ang_final_mass}. For the outer
one direct summation gives less than $0.209457$. The revised failure
series have bounds below $0.215+0.003166$ and
$0.034983+0.021575+0.005596+0.000367$ respectively. These are below
one as required on the panel disks of Lemma~\ref{lem:ang_projection}.
Thus the allowance of $0.01$ in billionths still suffices.

In billionths the transferred inner sums in the order
$F_V^2,F_U^2,(F_V-F_U)^2$ lie between
\[
 (14.7013,14.2900,6.5272)\quad\text{and}\quad(14.7014,14.2901,6.5273).
\]
The outer sum lies between $3.376$ and $3.377$. Subtracting on each
panel before rounding gives upper bounds $(13.489,16.821,8.209)$ and
$143.168$ for failures, with outer sum below $1.163$ under the weights
$M_j$ of Lemma~\ref{lem:ang_before_delete}. Adding $0.01$ to each
unweighted bound and then $(0.031,0.016,0.047,0)$ by
Lemma~\ref{lem:ang_low_gram} gives $x$.

Retain $W_{Cj},B_{Cj}$ of Lemma~\ref{lem:ang_joint_delete}, using the
old inner price as an upper bound. For the earlier inner pairs both
lengths exceed $0.04741$ and their sum exceeds $0.16322$. A third
length reaching $0.0465$ is impossible since $0.16322+0.0465>0.207875$.
If the full root uses the new inner floor, the pair has rounded sum
at most $0.177875$ in length units since a third length reaches $0.03$.
Otherwise the test at $0.0465$ gives bin sum at most $1580$. Thus the
previous inner counts suffice for these pairs. A deletion giving a
new inner exception preserves all lengths reaching $0.03$. They include
the earlier designated pair if present. Hence at most $32$ sites can
be deleted and the deleted lengths sum to at most $s-0.16322$.
Overlaps in the two sums only add nonnegative squares.

On a new outer full root, if all deletions contributing to $V_b$
preserve every marked length, their common sum is at least
$(1824-8)/8000=0.227$ since at most eight lengths reach $0.027$.
Otherwise one such deletion leaves at most $0.206125$ of the marked
lengths. An ordinary violation then occurs above $0.034$ by the lower
tests and the absence of lengths in $[0.026,0.027)$. Ordinary
designated pairs also have both lengths above $0.034$. Thus the
lengths above $0.034$ total at least $0.19922$. Every contributing
deletion preserves them since removing one leaves less than
$0.233125-0.034=0.199125$, excluding both alternatives. This proves
the common length bound for $W_{Vj}$.

For the exterior charges $Y-0.027<3190d$ forces every relevant
deletion to preserve all marked lengths. Use $B_{Vj}$ and put
\[
 \begin{aligned}
 D_r^+&:=(C_V^{\rm j}(\max(3460,r))-C_V^{\rm j}(r))_+,\\
 A_r^{\rm h}&:=10^{-12}\lceil10^{12}
 \frac{11(3478-r)d}{\sum_{\nu=1}^{12}(11/D_r^+)^\nu/\nu!}\rceil,\\
 G_j^{\rm h}&:=\min_{h\in\mathcal H}(h(jd-0.227)/32+
 \max_{3191\le r\le j}(A_r-(h-11)(j-r-1)_+d)_+),
 \end{aligned}
\]
with $A_r^{\rm h}:=0$ if $D_r^+=0$ and
$\mathcal H:=\{11+t/4:0\le t\le120,\ t\in\mathbb Z\}$.
Here $A_r$ is the maximum of $A_r^{\rm h}$ and the intercepts for
slopes $1.15,0.825$ in Lemma~\ref{lem:ang_variable_cost}. Take
$A_r^{\rm h}+11z$ at deleted length $z$ for a retained root needing
the new floor. The reciprocal sum times $D_r^+$ is at most $1+o(1)$
by the same exponential estimate. Keep both previous weights on their
respective retained roots. All three weights are bounded by $A_r+11z$.
Restoring the subtracted lengths on a new full root therefore costs
at most $h(jd-0.227)$ even for earlier retained assignments. The
unshifted charge is unchanged.

For the combined inner exceptional series the upper sums in billionths
are
\[
 \begin{array}{c|rrr}
 W_{Uj}&58.504&203.655&135.296\\
 B_{Uj}&2.135&3.151&1.644
 \end{array}
\]
in the same order as above. For $W_{Vj},B_{Vj}$ on the combined outer
series and $G_j^{\rm h}$ on the outer transfer alone the upper sums
are $883.924,16.375,0.125$. The five weight maxima are below
$0.8,0.022,0.42,0.027,0.09$ by rational evaluation. Add $0.01$ times
each maximum. Since full inner totals here exceed $0.2133$, apply the
second row of Lemma~\ref{lem:ang_low_costs} to the inner sums and
$1.00300225$ to the outer sums. This gives respectively
\[
 203.838,\quad 3.156,\quad 886.582,\quad 16.425,\quad 0.127.
\]
Put $g:=2.744+0.127=2.871$ and keep $H$ of Lemma~\ref{lem:ang_wide_cost}.
The cost in billionths is bounded by
\[
 \begin{aligned}
 &11.87+32g+64\sqrt{3.156}\sqrt{16.425+g}\\
 &\qquad+2H\sqrt{203.838}\sqrt{886.582}<1852.18,
 \end{aligned}
\]
where the bound applies Lemma~\ref{lem:ang_both_tests} in the
deletion estimate of Lemma~\ref{lem:ang_variable_cost} and the
inequality rounds square roots up in units of $10^{-19}$.
\end{proof}

\begin{lemma}[Two increases]\label{lem:ang_both_ratio}
For Definition~\ref{def:ang_both} we have
$A^{(4)}>0.5592235383$, $A^{\sharp 4}>0.5604317620$ and $A^{\natural 4}>0.5605387685$.
\end{lemma}
\begin{proof}
Use the order $(4),\sharp 4,\natural 4$ and work in billionths.
Apply the five rows of Lemma~\ref{lem:ang_low_costs} and the extra
row of Lemma~\ref{lem:ang_third_min} to $x$ of
Lemma~\ref{lem:ang_both_cost}. For $10^9(v_*,u_*)$ and the two parts
of the difference square we may take
\[
 (157.196,16.873),\qquad (m_0,n_0):=(8.292,143.608),
\]
with $1.00300225x_4<n_0$. The respective bounds for the discarded
corrections to $D$ are
\[
 (28718.468,28066.905,28522.122).
\]
The discarded sets have only decreased, so the projection bounds of
Lemma~\ref{lem:ang_third_proj} apply. The coarse arrays and unrestricted
profiles are unchanged. In particular the high prime square estimate
of Lemma~\ref{lem:ang_inner_prime} applies by Lemma~\ref{lem:ang_both_tests},
and the same short squares are retained. Indeed the support of each
$T_C$ is contained in its previous support, so the vanishing on
projection used in Lemma~\ref{lem:ang_short_square} persists.

In Lemma~\ref{lem:ang_before_delete} the cost per deletion is at most
$1.00300225(1.163+0.017104(0.01+0.031))<1.168$.
We have $0.14407(16.873)<0.948^2 n_0$. The quadratic cost is at most
\[
 \begin{aligned}
 &0.948m_0+2\sqrt{0.14407(16.873)n_0}\\
 &\qquad+33(0.017320)(16.873)+33(1.168)<93.417,
 \end{aligned}
\]
where the bound follows from the maximization in
Lemma~\ref{lem:ang_low_costs} and the inequality rounds square roots
up in units of $10^{-19}$. With this rounding the bounds for $10^9J$
in Lemma~\ref{lem:ang_exclusion} at the prime step and on erasure are
respectively
\[
 (5765.621,5881.899,5855.000),\qquad(2672.910,3363.920,3362.458).
\]
Adding the quadratic cost at the prime step gives
$(5859.038,5975.316,5948.417)$.

Put $Q:=0.56436116289-0.00000185218+0.00000035115$. We obtain
\[
 \begin{aligned}
 A^{(4)}&>\alpha_3(Q-0.000005859038)-\beta_3\,0.66476188\\
 &\qquad+0.00069691495+0.0000571684>0.5592235383,\\
 A^{\sharp 4}&>\alpha_2(Q-0.000005975316)-\beta_2\,0.66476188\\
 &\qquad+0.00020510209+0.0000091477>0.5604317620,\\
 A^{\natural 4}&>\alpha_*(Q-0.000005948417)-\beta_*\,0.66476188\\
 &\qquad+0.00018200665+0.0000074129>0.5605387685,
 \end{aligned}
\]
where the first steps for the prime means use the comparison of
Lemma~\ref{lem:ang_short_square} with Lemmas~\ref{lem:ang_both_cost}
and~\ref{lem:ang_single_price}, the preceding exclusion bounds and
both retained squares as in Lemmas~\ref{lem:ang_third_min}
and~\ref{lem:ang_variable_ratio}. The second steps are rational arithmetic.
\end{proof}

\subsection{Inner pairs and a larger retained square}

\begin{definition}[A further floor for inner pairs]\label{def:ang_inner_two}
Use Definition~\ref{def:ang_both}. In its inner ranges, when at least
two lengths reach $0.03$ and their smallest $q$ is below $0.0965$,
put $b:=\lceil8000q\rceil$. For $y\ge0.007$ take the maximum of the
preceding cutoff and
\[
 b_{\rm p}:=\min(0.2,(2353-b)/8000).
\]
Include retained inner roots requiring this increase in $U_b$. Keep the
outer sets and all prices. Use superscripts $(5),\sharp 5,\natural 5$
in the order of Lemma~\ref{lem:ang_both_ratio}.
\end{definition}

\begin{lemma}[Placements with the pair floor]\label{lem:ang_inner_two}
The comparisons of Lemma~\ref{lem:ang_both_tests} hold with
Definition~\ref{def:ang_inner_two}.
\end{lemma}
\begin{proof}
The full inner cutoff at $0.03$ is still at most $1663/8000$.
Deleting one of the indicated lengths leaves at most $0.177875$
at $0.03$ and above. Every other deletion preserves the floor.
On a retained root requiring the increase all lengths reaching
$0.03$ occur at the violation by Lemma~\ref{lem:ang_both_support}.
Their sum $I$ satisfies $0.1975<I\le0.2$ and $I+q\le0.294125$.
The ordinary outer tests hold. An ordinary designated outer pair
has sum at least $0.19922$, excluding a third length reaching $0.03$.
With smaller member below $0.0965$ such a pair has sum above $0.2$
by Definitions~\ref{def:extra_balance}, \ref{def:ang_cap_pairs}
and~\ref{def:ang_final_pairs}. Otherwise the new floor cannot apply.
Thus separation still holds. At cutoffs at least $0.0485$ any inner
tail totals at most $0.2$, by loss of the smallest length for the
earlier increase of Lemma~\ref{lem:ang_both_support}.

For two inner parents use initial cutoff $0.04975$. The capacities
in Definition~\ref{def:dist_cap} satisfy
\[
 d_1=0.299985,\qquad d_2\ge0.100004,\qquad d_2+d_3=0.200006.
\]
Assign each common prime to one parent. Each list has at most four
lengths. If it has at least two, its smallest is at most $0.09875$.
Indeed this holds at total at most $0.1975$, and otherwise all
lengths reaching $0.03$ remain, including $q<0.0965$.
If such a smallest length exceeds $d_3$, put the rest of its list
in part two since their sum is below $0.2-d_3<d_2$. The remainder
fits in part one by $0.2+0.09875<d_1$.

Otherwise, with at most two in each list put the smaller of each
pair in distinct parts two and three. This leaves at most $2(0.14825)$
in part one. With three in a list put its largest in part two if it
fits and its smallest in part three. This leaves at most
$0.2+(0.2-0.04975)/2$ in part one. If the largest does not fit,
put the smaller two in part two since $0.2-d_2<d_2$. With four put
the smaller two there since their sum is at most $0.1$. In these
last two cases put the smallest of the other list in part three if
it has at least two. The remainder in part one is at most
$0.2-2(0.04975)+\max(0.14825,0.2-0.04975)<d_1$.

For mixed placements involving a new inner parent above combined
total $0.4999$, the other parent is ordinary. Use $y_0:=0.0485$.
Only for this case of Lemma~\ref{lem:dist_four} take $u_0:=0.299985$
in place of $0.3021$. The five exponent bounds of
Lemma~\ref{lem:dist_bilinear} in units of $\eta$ become
\[
 -2251,\quad -4,\quad -2267,\quad -206723,\quad -11127,
\]
since decreasing $u_0$ by $2115\eta$ changes them by
$-2115,0,-2115,2115,10575$ respectively in these units, leaving the
three scale bounds unchanged. Keep the earlier capacities for the
second lifts. In all these mixed placements
\[
 d_1\ge0.297110,\qquad d_2\ge0.10344,\qquad d_2+d_3\ge0.200006.
\]

Give common lengths to the outer list. Its total $S$ is at most
$0.202875$ by the ordinary cut since $0.272938-1.5y_0<0.202875$.
With at least two inner lengths let $w$ be their smallest. Then
$w\le0.0965$ since losing one of the lengths at $0.03$ leaves at most
$0.17$, and otherwise $w=q$. If $w>d_3$, put the remaining inner
lengths in part two since their sum is below $0.2-d_3<d_2$.
This suffices if $S+w\le d_1$.

Suppose $S+w>d_1$. Then $w>0.094125$ and $S>0.20061$.
There are exactly two inner lengths, both present since $2w>0.17$.
For the largest outer length $u$ the ordinary cut gives
$u\ge0.1005$ and $S\le0.15+u/2$ since $S>0.272938-1.5y_0$.
If $u\le d_2$ put $u$ alone in part two and all others in part one since
\[
 I+S-u\le I+0.3-S<I+w+0.3-d_1<d_1,
\]
where the first step uses the ordinary cut, the second uses
$S+w>d_1$ and the third uses $I+w\le0.294125$. If an outer length
fits in part three put it there with the larger inner length in part
two, leaving at most $0.202875+0.0965-0.0485<d_1$ in part one.

Otherwise $u>d_2$ and every outer length exceeds $d_3$. At least
two occur. With three or more the smallest is at most $0.09975/2$
since $S-u\le0.15-u/2$. This gives $d_2>0.200006-0.09975/2>0.14825$,
a contradiction. Thus there are two $u\ge v$ with $v>0.2-0.14825$,
so $C=S$ in Lemma~\ref{lem:ordinary_outer}. The basic choice
$d_1=0.299985$ is excluded since $S+w\le0.299375$. In the two
branches for $C>0.2$ in Definition~\ref{def:pr_short_cap} we have
$d_2+d_3>C$. In Lemma~\ref{lem:pr_ang_balanced_place} the inequalities
$u>0.131814$ and $v>0.070686$ contradict Definition~\ref{def:extra_balance}.
In Lemmas~\ref{lem:pr_balanced_place}, \ref{lem:ang_cap_place}
and~\ref{lem:ang_final_range}, and the further ranges with
$d_1=0.297110$, we have $d_2\ge0.10650$ and $d_2+d_3>0.2027$.
Thus $u>d_2$ and $S>d_2+d_3$ contradict Definition~\ref{def:ang_final_pairs}
since the inner root is exceptional.

Now let $w\le d_3$ and put it in part three. With three inner lengths
put their largest in part two and with four put the middle two there,
using $0.2-2y_0=0.103<d_2$. The remainders are bounded by
$S+(0.2-y_0)/2$ and $S+0.2-3y_0$ respectively, both below $d_1$.
With at most one inner length left and at most two outer lengths put
the smaller of two outer lengths in part two. Two remaining lengths
fit in part one. With three outer lengths put their largest in part
two if possible, leaving at most $0.14825+2S/3$. Otherwise the
smaller two fit together since $S<2d_2$. With four the smallest two
sum to at most $S/2$ and leave at most $0.14825+S-2y_0$.
Remove absent primes after each placement.

On $0.03\le y<0.04975$ an inner tail plus $y$ is at most $0.249875$
by Lemma~\ref{lem:ang_both_tests} when the tail exceeds $0.2$ and by
addition otherwise. Thus two inner parents give $L(y)+2y\le0.49975$.
For the mixed placement below $0.0485$ the same proof as in that lemma
works since $0.2+2y\le0.297$ and $0.2+y/2\le0.226875$. Below $0.03$
the tests are unchanged. These bounds give the insertion for both
lifts. In the divisor mesh through $0.103375$ above the initial cut
use $0.2+0.202875+0.103375<0.52498$. Higher up each parent supplies
at most one length. In Lemma~\ref{lem:prime_new_means} with an inner
parent on $[0.049,0.103375]$ take $0.2+0.2155+0.103375<0.52005$.
Below $0.049$ the preceding smooth estimates apply. The second
support holds with the ordinary outer tests, so the unshifted center
placements at both kinds of index persist. Against additional or
shifted exceptional partners the new inner coefficient vanishes.
This also keeps the comparison of Lemma~\ref{lem:ang_single_list}.
\end{proof}

\begin{definition}[Two long inner lengths]\label{def:ang_long_inner}
In the inner ranges of Definition~\ref{def:ang_inner_two} take the
maximum with $0.202625$ for $y\ge0.007$ when exactly two lengths
$t\ge q$ reach $0.03$ and
\[
 q<0.094125,\qquad q<0.070625\ \text{or}\ t<0.13175,
\]
where the first inequality is required in both cases. Include retained
inner roots requiring this increase in $U_b$ only. Write
$(6),\sharp 6,\natural 6$ for the resulting superscripts in the same order.
\end{definition}

\begin{lemma}[Comparison for two long inner lengths]\label{lem:ang_long_inner}
The prime comparisons of Lemma~\ref{lem:ang_inner_two} hold for
Definition~\ref{def:ang_long_inner}.
\end{lemma}
\begin{proof}
Removing either length leaves at most $0.14825$ at $0.03$ and above.
Removing neither preserves the floor. For $0.007\le y<0.03$ the threshold is already at least
$0.20792$. A retained root requiring it has $0.2<I\le0.202625$ with
$I:=t+q$, since the preceding floor permits $0.2$ and both lengths
are needed for a violation. Thus $t>0.105875$ and $I+q<0.29675$.
In particular $I\le0.15+t/2$ and the ordinary outer conditions hold.
The designated outer pairs require $q\ge0.09961$, $I>0.2027$ or
both $q\ge0.070625$ and $t\ge0.13175$. None occurs, even after a
deletion. When only the rounded sum needs the increase and $I\le0.2$
the ordinary outer tests still hold. This preserves the separation
and the outer exceptional sums.

For two inner parents with such a new pair take $y_0:=0.04725$.
On $0.03\le y<y_0$ either inner tail plus $y$ is at most $0.249875$
by $0.202625+y_0=0.249875$ and Lemma~\ref{lem:ang_inner_two}.
Thus $L(y)+2y\le0.49975$. Assign common lengths to the new pair.
The other list at $y_0$ has total $J\le0.202625$ and at most four
lengths. With at least three lengths $J\le0.202$, and if also
$J>0.201$ its smallest length is below $0.0475$. Indeed losing a
length reaching $0.03$ leaves at most $0.177875$. Otherwise use
$0.297-2z$ in Definition~\ref{def:ang_both}, with $z\ge0.0475$.

When $d_1\ge0.297110$, $d_2\ge0.10344$ and $d_2+d_3>0.202625$,
put $t$ in part two if $q>d_3$ since $t\le0.202625-q<d_2$.
This leaves at most $0.202625+0.094125$ in part one. Otherwise put
$q$ in part three. With two on the other list put their smaller
length in part two. With three put their largest there if possible,
leaving at most $0.14825+2(0.202)/3$. Otherwise their two smaller
lengths fit there since $0.202-d_2<d_2$. With four put the smallest
two there, leaving at most $0.14825+0.202-2y_0$. Any two remaining
lengths fit in part one.

At $T=0.52498$ use $d_1:=0.2973$ for $\gamma\ge0.40275$.
Here $d_2\ge0.10544$ and $d_2+d_3=0.202691$. Below $0.40275$
keep $d_1:=0.299985$. Then $d_3>0.09725$ and $d_2\ge0.100004$.
Put $q$ in part three. With two on the other list put their smaller
length in part two since it is at most $0.09875$ by the old bound
or the restrictions on admitted pairs. With four put the largest
there since it is at most $0.202-3y_0$, leaving at most
$0.14825+3(0.202)/4<d_1$. With three the preceding placement works
if the largest or the two smaller together fit in part two. Otherwise
put the middle length $v$ there since $v\le(0.202-y_0)/2$. For
$J\le0.201$ use $v>0.100004/2$, and for $J>0.201$ use
$v>0.100004-0.0475$. Both give $t+J-v<d_1$.

For a mixed pair the other parent is ordinary. Take $y_0:=0.047125$.
On $0.03\le y<y_0$ we have
\[
 L(y)+2y\le\max(0.202625+0.202875+2y,0.202625+0.272938+y/2)<0.499875,
\]
where the first step uses the ordinary outer alternatives and the
second substitutes $y_0$. Give common lengths to the outer list.
Its total $S$ at $y_0$ is at most $0.202875$ since
$0.272938-1.5y_0<0.202875$. Under the three capacity bounds above,
when both inner lengths remain and $q>d_3$ put $t$ in part two,
leaving at most $S+q<d_1$. Otherwise put $q$ in part three if both
remain. Use the same placements on the outer list as on the other
inner list, since $S/2<d_2$, $0.14825+2S/3<d_1$ and
$0.14825+S-2y_0<d_1$. Remove absent primes after placement.

For both placements use the earlier insertion bounds below $0.03$.
The mesh holds by the insertion bounds below the initial cutoff and
$0.202625+0.202875+0.103375<0.52498$ through $0.103375$. Above it
each parent has at most one length. Thus greedy completion applies
as in Lemmas~\ref{lem:dist_four} and~\ref{lem:pr_short_pack}.
In the second lift of Lemma~\ref{lem:pr_short_bilinear} take $d_1:=0.297123$
for the new pairs. Then $d_2+d_3=0.20287675$, $d_2\ge0.10344$ and
the completed first factor meets Definition~\ref{def:pr_short_div}.
For the further second lifts keep their choices $d_1\le0.297298$,
so $d_2+d_3\ge0.20270175$. Here use the actual capacities also in
Lemma~\ref{lem:pr_ang_balanced_bilinear}.

At the mixed levels put $g(T):=4T-1.6977$. For $T\le0.544175$ and
$\gamma\ge g(T)+0.0005$ use $d_1:=0.2973$ in the first lift. For
$g(T)\le\gamma<g(T)+0.0005$ at these levels take the second lift
at $T':=T+0.000125$ only in the localized bilinear estimate. The
total remains at most $T'\le0.5443$ and
$a_\natural(T')<g(T)\le\gamma<g(T')$. Thus the same property S
and the preceding placement give Lemma~\ref{lem:pr_short_bilinear}
by its proof. For $T>0.544175$ and $\gamma\ge g(T)$ take
$d_1:=0.299985$. Here $d_2>0.14825$. Put the larger remaining inner
length in part two, leaving at most $S+q$ in part one.

At $T=0.52498$ in increasing order of $\gamma$, then in the two
mixed first lifts in increasing order of $T$, the five maxima of
Lemma~\ref{lem:dist_bilinear} in units of $\eta$ are
\[
 \begin{gathered}
 (-30,-4,-46,-200060,-22),\\
 (-5466,-4,-5482,-205628,-352),\\
 (-5436,-4,-5452,-205538,-202),\\
 (-2251,-4,-2267,-206723,-11127).
 \end{gathered}
\]
Substitute both endpoints of the stated intervals in $T,\gamma$
and the same endpoints as there for $f,u-d_1,v-2\theta+1,\theta-T$.
The expressions are affine and the three scale bounds still hold.

For signed products of two inner arrays use the three splits in the
proof of Lemma~\ref{lem:dist_signs} directly. Their total is at most
$6378d<T_0$ and the bilinear part at $T_0$ has
$\gamma\ge0.40352-o(1)>a_\natural(T_0)$. The two-inner placement
above works with the second lift at $T_0$ or $T_0+0.000125$ and the
first mixed lift with $d_1=0.2973$ in their respective ranges. The
smooth parts use the same mesh at $T_0$. This supplies the signed
estimates in Lemmas~\ref{lem:ang_cross_upper}, \ref{lem:ang_prime_sign}
and~\ref{lem:ang_inner_prime} and on terminal products, even when the new
pair exceeds the former second support bound at $0.049$.

For smooth means involving the new inner pair on $[0.049,0.094125]$
take $0.202625+0.2155+0.094125<0.52005$. Above $0.094125$ the pair
supplies at most one length, so through $0.103375$ take
$0.14825+0.2155+0.103375<0.52005$. For two inner parents use
$2(0.202625)+0.103375<0.52577$. The lower tests are unchanged.
The center placements persist since the pair meets the ordinary outer
conditions and does not occur against any exceptional outer partner.
\end{proof}

\begin{lemma}[Transfer for the inner pair floor]\label{lem:ang_inner_two_mass}
For Definition~\ref{def:ang_long_inner} the column of discarded squares
in Lemma~\ref{lem:ang_both_cost} may be taken to be
\[
 x:=(7.803,10.605,4.699,143.178)^\top.
\]
\end{lemma}
\begin{proof}
First change the inner transfer for $1581\le m\le1600$ in
Lemma~\ref{lem:ang_both_mark}. In its difference raise the second
minimum bin from $389$ to $753$. Add the true pair terms with
smaller bin $b$ and larger bin $m-b$ for
\[
 753\le b\le2353-m.
\]
There are $420$ ordered terms since $2\sum_{m=1581}^{1600}(2354-m-753)=420$.
Use the factor $1/2$ for both orders as in Definition~\ref{def:cross_pairs}.
The difference retains the earlier cyclic translates and the added
terms remove only true assignments with both bins at least $753$.

At a first failure there are at least two lengths since $m>1186$.
All lengths reaching $0.03$ must be marked as before. A smallest bin
through $752$ gives $b_{\rm p}=0.2$. With smallest bin at least $753$
there are only two lengths and the added terms give $m+b\le2353$.
Thus neither assignment can yield a failure. Conversely, if an inner
exception needs the floor of Definition~\ref{def:ang_inner_two}, the full mark is at most $1600$ unless
the earlier variable floor covers it. The first original index and
the preserved lengths are as in Lemma~\ref{lem:ang_both_mark}. For
$m\le1600$ the floor requires either a smallest bin through $752$ or
one of the added pairs. For $m>1600$ the earlier argument applies to this first change.

For Definition~\ref{def:ang_long_inner} also transfer the true pair
terms with smaller and larger bins $b,h$ satisfying
\[
 1601\le m\le1621,\quad m-1186\le b\le753,\quad h:=m-b,\quad (b,h)\ne(566,1055).
\]
There are $13816$ ordered terms with the same factor $1/2$.
Here $b\ge415$, $h\ge848$, and the excluded pair is the only one
with $b\ge566$ and $h\ge1055$. Thus the new conditions hold off
null walls. Both bins exceed $57+4(59)$ and the preceding transfer
above $1600$ uses a bin at most $388$. Every such pair therefore
occurs and has not yet been removed. A third length reaching $0.03$
at a first failure would give at least $1601+240>1663$ there.
Thus the floor covers the mark. Conversely a full root requiring the
new increase needs a mark in this range since the pair floor already
permits $1600$. Both lengths persist at a retained violation, and
the full cutoff at $0.03$ excludes any third length there. Every
exceptional deletion then preserves both lengths since the earlier
designated pairs require two lengths exceeding $0.04741$.

For an earlier designated pair a third length reaching $0.03$ leaves
pair mark at most $1663-240<1580$. Otherwise a pair mark above $1580$
requires the increase at $0.0465$ and is counted by the transfer.
Consequently the earlier inner exceptional series together with the
revised transfer covers the enlarged set. The same common lengths
as in Lemma~\ref{lem:ang_both_cost} give the deletion bound.

Use the same frequencies through $120$ for the transfer. The tail
estimate there sums absolute bounds over assignments, so applies to
the new subset. The sums of absolute Fourier coefficients per entry
for the transfer and the combined inner exceptional series are below
$0.006062$ and $0.199036$, respectively, by the same finite rule.
In billionths the three transferred panel sums lie between
\[
 (20.4282,20.5315,10.0947)\quad\text{and}\quad(20.4283,20.5316,10.0948).
\]
Subtracting before rounding gives $(7.762,10.579,4.642)$ as upper
bounds. Adding the error and the low bounds of Lemma~\ref{lem:ang_low_gram}
gives the claim.
\end{proof}

\begin{lemma}[Joint charge for the norm and price]\label{lem:ang_inner_two_cost}
For Definition~\ref{def:ang_long_inner} we have
\[
 Q_\pi(U,V)\ge Q_c^{\rm p}(U,V)-0.00000180277+o(1).
\]
\end{lemma}
\begin{proof}
In the order $U,V$ take $(l,n,a,\lambda)$ and $(s_0,\ldots,s_5)$ from
\[
 \begin{aligned}
 &(2588,3189,0.16322,0.8),&&(231,142,281,234,355,207),\\
 &(3189,3477,0.19922,0.58),&&(355,234,190,171,117,10).
 \end{aligned}
\]
Let $p_i$ be the maximum unshifted price over panels $l$ through $i$
from Lemma~\ref{lem:ang_joint_charge} before the final subdivisions,
using zero for the exterior price on $3189,3190$. This majorizes the
corresponding price of Lemma~\ref{lem:ang_single_price}. Put
$J_0:=10^6$, $R:=10^{15}$, $x_i:=5(n-i)/(n-l)$ and
$k:=\min(4,\lfloor x_i\rfloor)$. Take
\[
 h_i:=\lceil J_0((k+1-x_i)s_k+(x_i-k)s_{k+1})/100\rceil.
\]
Proceed downwards from $i=n$ to $l$. For $j>i$ put
$u_{ij}:=K_j+(j-i)h_j$, $v_{ij}:=u_{ij}+h_j$ and use
\[
 \begin{aligned}
 R_i&:=\lfloor R/(1+\lambda p_i)\rfloor-
 \sum_{j>i}\lceil J_0R(u_{ij}+v_{ij})/(2u_{ij}v_{ij})\rceil,\\
 K_i&:=\lceil J_0R/R_i\rceil,\qquad
 W'_i:=(32dK_i+h_i(id-a))/J_0.
 \end{aligned}
\]
All $R_i$ are positive. The minimum, maximum and sum of $K_i$ are
respectively
\[
 (17713850,336757573,62371287176),\qquad
 (14764579,194102942,23411772150)
\]
by integer arithmetic. The maxima of $W'_i$ are below $1.12,0.61$.

At retained total $t$ in panel $i$, insert length $z$ ending in full
panel $j$ with weight $(dK_j+h_jz)/J_0$. Put
$\sigma:=(t-(i-1)d)/d$. By Lemma~\ref{lem:ext_mask_coordinate} the
reciprocal sum is bounded up to $o(1)$ by the integral through $nd$.
The part on panel $i$ is at most $(1-\sigma)J_0/K_i$. On panel $j>i$
integrate $J_0/(K_j+h_j y)$ from $j-i-\sigma$ to $j-i+1-\sigma$.
Convexity in $\sigma$ bounds this by linear interpolation of the
endpoint integrals. At zero use the trapezoidal bound
$J_0(u_{ij}+v_{ij})/(2u_{ij}v_{ij})$ by convexity in $y$.
At one use the corresponding bound for $i+1$ if $j>i+1$, and
$J_0/K_{i+1}$ otherwise.

The sum at zero is at most $1/(1+\lambda p_i)$ by the roundings.
At one it is at most $1/(1+\lambda p_{i+1})$ if $i<n$, and zero
otherwise. The first bound holds throughout by monotonicity of $p_i$.
For an earlier unpriced retained total the full support still starts
in panel $l$ or later, since $2587d<0.2133$ and $3188d<X$. Moving
$t$ down from $(l-1)d$ only decreases the reciprocal integrand at a
fixed full total. Thus insertion by Cauchy--Schwarz bounds the
exceptional squared norm plus $\lambda$ times its unshifted price
by the weighted full mass up to $o(1)$. On each full root in panel $j$
the weight is at most $W'_j$ by the deletion count and length bounds
of Lemmas~\ref{lem:ang_both_cost} and~\ref{lem:ang_inner_two_mass}.

For the combined exceptional series the same quadrature gives the
following upper bounds in billionths for the inner sums and the
outer sum respectively.
\[
 (118.402,282.064,172.625),\qquad 1127.639.
\]
Add $0.01$ times each weight maximum. For the inner part the second
row of Lemma~\ref{lem:ang_low_costs} gives $282.366$. For the outer
part multiplication by $1.00300225$ gives $1131.031$.

Keep $H,g$ of Lemma~\ref{lem:ang_both_cost}. Since $H^2(0.8)(0.58)>1$,
\[
 \begin{aligned}
 &2H\|U_b\|_x\|V_b\|_x+2\Lambda_U\Lambda_V\\
 &\qquad\le2H\sqrt{\|U_b\|_x^2+0.8\Lambda_U^2}
 \sqrt{\|V_b\|_x^2+0.58\Lambda_V^2}
 \end{aligned}
\]
by Cauchy--Schwarz. The shifted increment costs at most $32g$ in
billionths before multiplication by $0.58$. The total cost in these
units is at most
\[
 11.87+32g+2H\sqrt{282.366}\sqrt{1131.031+0.58(32g)}<1802.77,
\]
where the bound uses the preceding inequality in the proof of
Lemma~\ref{lem:ang_both_cost} and the comparison follows by rounding
square roots up in units of $10^{-19}$.
\end{proof}

\begin{lemma}[Projections on two full ranges]\label{lem:ang_inner_two_proj}
For the new weights of Definition~\ref{def:ang_long_inner} we have
$\limsup_x I_x^*<0.66475832342$ in Lemma~\ref{lem:ang_inner_prime}.
The respective upper bounds for the linear terms at the prime step
and on erasure in Lemma~\ref{lem:ang_exclusion}, in billionths, are
\[
 (5513.468,5627.885,5607.693),\qquad(2555.252,3231.064,3244.202).
\]
\end{lemma}
\begin{proof}
Split Definition~\ref{def:ang_mass} at full total $X$. The proof of
Lemma~\ref{lem:ang_rounded_lift} gives the separate kernels
$K_{32,X},K_{32,Y}$ on the two ranges, still extending each integral
over retained totals down to zero. Keep the full low allowances on each.
Use the same window and rule as in Lemma~\ref{lem:ang_third_proj}.
In billionths the two sums for row one on retained totals above
$2587d$ are below $28.535,1120.191$. For row three take the two sums
through $2587d$ followed by both sums on all retained totals. Upper
bounds in the three forms are
\[
 \begin{array}{rrrr}
 5.817&58.459&12.078&244.894\\
 9.505&107.931&19.428&410.508\\
 9.687&110.522&19.458&432.612
 \end{array}
\]
by the same outward evaluation. Divide the short sums including the
low bounds by the corresponding $\alpha^2$ and add the row one bounds
and $0.422+0.303$. On all totals add the low and error allowances for
row three. Thus the two parts of $10^9\widehat p$ followed by those
of $10^9p'$ have bounds
\[
 \begin{array}{rrrr}
 35.385&1180.219&12.328&245.144\\
 39.236&1230.134&19.822&410.902\\
 39.437&1232.685&19.879&433.033
 \end{array}
\]
respectively. Since $C_V$ vanishes through $X$, row one above $2587d$
in the first full range also gives
\[
 10^9\Pi_X((1-L_0)\widetilde U)<28.535+0.422+0.303=29.260.
\]

The first two rows of Lemma~\ref{lem:ang_low_costs} on the inner
entries of Lemma~\ref{lem:ang_inner_two_mass} give $7.838,10.621$.
For the outer part of $10^9v_*$ take $1.00300225(143.178+0.031)<143.639$,
allowing all low failures there as well. Apply
Lemma~\ref{lem:ang_weighted_lift} separately to each part of the first
pairing in Lemma~\ref{lem:ang_exclusion}. For the corresponding first
two entries $(p_1,p_2)$ above and $q$ bounding $10^9\widehat q$ in
Lemma~\ref{lem:ang_third_proj} use
\[
 2\sqrt{33(7.838)p_1}+2\sqrt{33(143.639)p_2}+2\sqrt{33(10.621)q}.
\]
This gives the prime bounds. On erasure use $10^9v_*<151.446$ by
the full first row with the unsplit projections, giving the stated
bounds. For the high inner square Lemma~\ref{lem:ang_prime_tail} gives
\[
 (\sqrt{0.01908075}+\sqrt{1.607(10.621)10^{-9}})^2<0.01911686.
\]
Hence
\[
 \begin{aligned}
 \limsup_x I_x^*&\le0.66475687878+10^{-9}(2\sqrt{33(10.621)(29.260)}\\
 &\qquad +1.607(10.621)+64081(0.01911686))<0.66475832342,
 \end{aligned}
\]
where the first step substitutes the new bounds and the signed estimate
of Lemma~\ref{lem:ang_long_inner} in the proof of
Lemma~\ref{lem:ang_inner_prime} and the second rounds square roots up
in units of $10^{-19}$.
\end{proof}

\begin{lemma}[A larger total for one unrestricted partner]\label{lem:ang_sum_level}
Consider a retained root of total at most $0.239065$. Suppose that for
every $y>2\eta$ the tail of retained primes of length at least $y$ is
empty, consists of a single prime of length at most $0.10249$, or has
total length at most
\[
 b_3(y):=0.239065-y-\min(y,0.013385)-\min(y,0.025679).
\]
Then the conclusion of Lemma~\ref{lem:ang_free_pair} holds against
any retained partner through $Y$.
\end{lemma}
\begin{proof}
Through combined total $0.4999$ use Lemma~\ref{lem:dist_local}.
Otherwise take $T:=0.525665$. In either lift below assign common
primes to the unrestricted partner and put its primes of length
greater than $2\eta$ in part one. The first capacity lies between
$0.297326$ and $0.299985$ and the fourth is at most $0.025679$.
Insert all remaining lengths above $2\eta$ in decreasing order wherever
they fit. The second capacity is at least $0.404780-0.299985-10\eta$
or $0.399999-0.297326-\eta/4$ respectively. Both exceed $0.10249$.
At a first failure of length $y$ the single prime alternative is
impossible since part two would be empty. Hence
\[
 \theta<Y+b_3(y)+y+\min(y,0.013385)+\min(y,0.025679)=T,
\]
where the inequality uses the four residual capacities as in
Lemma~\ref{lem:ang_free_pair} and the equality uses the definition
of $b_3$. This contradicts $\theta>T$. The same argument gives the
mesh since the combined tail plus $y$ is at most $T$ under the tail
bound, at most $Y+2(0.10249)$ for the single prime and at most
$Y+0.14825$ for an empty tail at an occurring length.

In the localization of Lemma~\ref{lem:dist_shortpairs} the long
smooth factor allows direct summation since $0.3999996+T+5\eta<1$.
In the grouped case the shorter length $\gamma$ is at least $0.399999$
for large $x$. For $0.404780\le\gamma\le1/2$ take the first lift and
Definition~\ref{def:dist_cap} with $u_0:=0.299985$ at the present $T$.
Complete as in Lemma~\ref{lem:dist_four}. The five upper bounds of
Lemma~\ref{lem:dist_bilinear} in units of $\eta$ are now
$-2071,-4,-2087,-206183,-10227$ by the same endpoint substitutions
at $\gamma=0.404780,1/2$. Also $t(Q)\le0.120904$,
$t(RQ^2)\le0.646574$ and $t(RQ)>0.52$ up to dyadic errors.
Thus the two-divisor argument applies.

For $0.399999\le\gamma\le0.404780$ take the second lift of
Lemma~\ref{lem:pr_short_pack} with $d_1:=0.297326$. The lift and final
filling use only the size bound, unit lists and initial placement
proved above. In the proof of Lemma~\ref{lem:pr_short_bilinear} use
$\delta\in[0.297324,0.297326]$. In Lemma~\ref{lem:apply_margin} keep
the ranges of $B,C,E$ and take $A:=525665$, $D\in[297324,297326]$
and $Z\in[-171,4610]$. By the same endpoint substitutions the first
minimum in units of $\eta$ is $15/4$ and the four branch minima in
the second bound are at least $1103/9$. Also $0.39999<\sigma<0.405$,
$h<0.052$, $2\theta-\sigma<0.652$ and $l>0.19$. Thus $h<\gamma$,
$\sigma+\xi<1/2-0.97\eta$ and $f\ge\eta/4$. These verify the reductions
in Lemma~\ref{lem:apply_save}, and the two margins give Lemma~\ref{lem:apply_completion_average}
by its proof.

For three smooth factors each pair has length sum greater than
$0.6000004$ up to $o(1)$ by the remaining case of the grouping.
Thus the residual length $\mu$ is at most $0.1$ for large $x$.
Use the first lift and the split of Definition~\ref{def:dist_split}.
For $\nu>0.4998$ use the mesh there. With $s$ the length of the gcd
of the divisor with the conductor and $h:=\nu+3U+3\eta$ we have
\[
 s>0.0066,\qquad \nu-5s-0.1>0.168,\qquad 1-3s-h-2(0.1)>0.120.
\]
Indeed substitute $\theta=T+4\eta,T+5\eta$ and $\nu=0.4998,\theta$
in $t+6\eta-U\le s\le t+8\eta$ as in Lemma~\ref{lem:dist_scale}.
Thus $R^4M\ll Q$ and $RZ\ll Q^2$ with fixed power slack. The proof
of Lemma~\ref{lem:dist_application} using Lemma~\ref{lem:ext_prime_cubic}
needs only a divisor bound for the residual coefficients. The small
conductors, transfer and localization errors are unchanged.
\end{proof}

\begin{definition}[A sum constraint on the retained primes]\label{def:ang_sum_test}
In Definition~\ref{def:ang_clear} put $a_0:=0.21323964$,
$a_1:=0.239065$ and $q:=0.03$. For each retained prime of length
$t\ge q$ put $r(t):=\lfloor200t\rfloor+1$ and use
$m_r:=r+\min(r-6,4)$. Replace the list condition by
\[
 t<0.10249\quad\text{for each such prime},\qquad
 \sum_{t\ge q}m_{r(t)}\le33,
\]
counting all primes of the indicated lengths. Keep the first group
of small-sum tests. In the second take $14\le j\le59$ with the same
formula for $c(s)$ using $b_3$ of Lemma~\ref{lem:ang_sum_level} in
place of $b$. Write $\mathscr T_3$ for this indicator.
\end{definition}

\begin{lemma}[Prime square with the sum constraint]\label{lem:ang_sum_test}
For $V_3$ in Definition~\ref{def:ang_long_inner} one may use
\[
 \lim_x(\mathscr T_3\Gamma,\mathscr T_3\Gamma)_{x,C_3}>0.000061482614
\]
in place of $0.0000571684$ in the lower bound for the prime mean.
\end{lemma}
\begin{proof}
For $v$ in $[0.03,0.035)$, $[0.035,0.04)$, $[0.04,0.045)$ and
$[0.045,\infty)$ the retained prime tail from $v$ has respective
upper bounds $0.14,0.135,0.13,0.125$. Indeed $r/m_r\le7/8$ for
$7\le r\le21$ and $r/m_r\le21/25$ for $8\le r\le21$, so the first
two integer sums of $r$ are at most $28,27$. For $r\ge9$ at most
two primes occur. With two, if at least one index is at least $10$
the two differences $m_r-r$ total at least $7$, and if both are at
least $10$ the differences total $8$. Each prime has length below
$0.10249$. Thus for $v\ge q$ a tail with at least two primes has
length at most $b_3(v)$ since $b_3(0.045)>0.14$, $b_3(0.0625)>0.125$
and at most one prime has length above $0.0625$. Below $q$ the same
bound from $2\eta$ follows from the small-sum tests as in
Lemma~\ref{lem:ang_clear_pair}. Thus Lemma~\ref{lem:ang_sum_level} applies.

For insertion through $E=X,Y$ add $E-a_0+0.000035825/q$ to the four
bounds to control the full rounded tail. In the inner range all four
results are below $0.191<0.1975$. In the outer range the results are
below $0.214555,0.209555,0.204555,0.199555$, respectively. The first
three thresholds before taking the integer part are at least
$0.220438,0.212938,0.205438$ in length units, since the next cutoffs
are at most $0.035,0.04,0.045$ and $0.272938-1.5u\le0.346058-3u$
through $0.045$. The last threshold is at least $0.2$. Below $q$
repeat the proof of Lemma~\ref{lem:ang_clear_pair} since $u\le0.03$
gives $c_*-1.5u\le e_*-3u$ in both ranges. Consequently
$\mathscr T_3\Delta=0$. Since $2587d<a_0$, the same completion with
$(L_0+\mathscr T_3)\Gamma$ preserves the linear term and the inner
prime estimate.

In Lemma~\ref{lem:ang_clear_mass} compute in polynomials through degree
$33$, discarding higher powers. For $7\le r\le21$ put
$z_r:=\min(r/200,0.10249)$. In place of $H_{l,m}$ use
\[
 \begin{aligned}
 H_l(v)&:=\sum_{\mu,\nu} b_{i\mu}b_{j\nu}
 \mathcal D_y(w_{\mu\nu}+h_l)e^{J_{y,q}(w_{\mu\nu})}\\
 &\qquad\cdot\exp(\sum_{r=7}^{21}v^{m_r} J_{(r-1)/200,z_r}(w_{\mu\nu})).
 \end{aligned}
\]
Set $W_{ij}:=\sum_{k=0}^{33}[v^k]\prod_l H_l(v)$. Each selected prime
contributes the degree of its interval. Thus summing coefficients
implements both restrictions and includes the factorials for repeated
positions at each site. Boundary points have zero mass. For the last
exponential start with $g_0:=1$ and use
\[
 n g_n=\sum_{\substack{7\le r\le21\\m_r\le n}}m_r J_{(r-1)/200,z_r}(w_{\mu\nu})g_{n-m_r}
 \qquad (1\le n\le33)
\]
by formal differentiation. At most four primes occur and for four
all indices are $7$ since $3(8)+10>33$. Thus in the Fourier tail
estimate the factor $0.115$ still applies and the multiplier is at most
\[
 \sum_{r=0}^3(32\log(0.10249/0.03))^r/r!+(32\log(7/6))^4/24<10966.
\]
Including the other translates the density error per entry is below
\[
 2500/(e^{32}-1)+8e^{128a_1}(10966)(0.115)^{32}256/31<4.5\cdot10^{-11}.
\]
Keep $(h,\beta):=(5/y,40)$ in the first group. For the second group
take $(h,\beta)$ by linear interpolation in $j$ between the following
triples $(j,h,\beta)$, rounding each value to the nearest integer with
halves rounded up.
\[
 \begin{aligned}
 &(14,552,39),(20,477,45),(26,408,49),(32,352,53),\\
 &(38,310,58),(44,280,64),(48,266,70),(51,261,76),\\
 &(54,264,84),(56,271,94),(58,285,111),(59,303,129).
 \end{aligned}
\]
Repeat Lemma~\ref{lem:ang_clear_mass} with $C_3$, the preceding
polynomial and the same outward precision. The maximum moduli in
$W_k$ for the mass and in $W$ for the $82$ charges are below
$0.000071$ and $1$, respectively. The trace rule including $33$ gives
less than $0.00767$. In the second group $0\le f'\le1$ on each piece,
so $|hf'-\beta|\le530$ by the choices above. Thus the same quadrature
bounds hold with $532$ in place of $515$. The integrated density
error is below $13(0.00768)(4.5\cdot10^{-11})<4.5\cdot10^{-12}$.
In millionths the mass sum exceeds $61.569521$.

Order the intervals $[y_i,u_i]$ of the first group by increasing
$y_i$, indexing them by $-36\le i\le-1$. Put
\[
 h_i:=5/y_i,\qquad
 v_i:=\max(0,1-\sum_{-36\le l<i}v_l e^{3h_l(u_l-u_i)}).
\]
Give each of the $32$ exponential majorants at interval $i$ weight $v_i$.
If a test fails there, each earlier small sum with the same coordinate
omitted is less than $3u_i$. Hence the weighted exponentials with
that omission sum to at least one by the recursion.

For $14\le j\le59$ put $y_j:=j/2000$ and denote the cutoff, its linear
interpolant and the first tilt parameter by $c_j,f_j,h_j$ respectively.
On failure of test $j$ the first group contributes at least
\[
 L_j:=32\sum_{i=-36}^{-1}v_i e^{h_i(3u_i-31c_j(a_1)/32)}.
\]
Indeed the average of the $32$ omitted sums at $y_i$ is
$31S_{y_i}/32$, at most $31c_j(a_1)/32$ by inclusion and monotonicity
of $c_j$. Apply convexity of the exponential at each interval.
With $K$ the common set of interpolation knots including both
endpoints, put
\[
 d_{lj}:=\max_{t\in K}(c_j(t)-c_l(t)),\qquad
 w_j:=\max(0,1-L_j-\sum_{14\le l<j}w_l e^{-h_l d_{lj}}).
\]
On failure of $j$, for $14\le l\le j$ we have
\[
 S_{y_l}\le S_{y_j}<c_j(s)\le f_j(s)\le f_l(s)+d_{lj},
\]
where the first step follows from inclusion, the second from failure,
the third from convexity and the fourth from interpolation on the
common intervals. Thus the second group of exponentials with weights
$w_l$ contributes at least $1-L_j$. Together the weighted exponentials
majorize the indicator of the union of failures.

Integrate against the nonnegative square. At the same outward
precision the minimum weights of the two groups exceed $0.97659$
and $0.14434$, respectively. In millionths we obtain
\[
 61.569521-0.00292355-0.08397852-0.0000045>61.482614,
\]
where the subtractions cover the weighted individual charges of the
first and second groups and the integrated error in order.
\end{proof}

\begin{lemma}[Comparison with the inner pair bounds]\label{lem:ang_pair_sum_ratio}
For Definition~\ref{def:ang_long_inner} we have
$A^{(6)}>0.5592281834$, $A^{\sharp 6}>0.5604320885$ and $A^{\natural 6}>0.5605390889$.
\end{lemma}
\begin{proof}
Use the order $(6),\sharp 6,\natural 6$ and work in billionths.
Apply the rows of Lemmas~\ref{lem:ang_low_costs} and~\ref{lem:ang_third_min}
to the column of Lemma~\ref{lem:ang_inner_two_mass}. The bounds on
$10^9(v_*,u_*)$ and the two parts of the difference square are
\[
 (151.446,10.621),\qquad(m_0,n_0):=(4.714,143.608).
\]
For the three corrections to $D$ this gives
\[
 (26767.457,26116.421,26867.346).
\]
The coarse arrays and unrestricted profiles are unchanged. The
discarded sets are contained in the preceding ones. Keep $1.168$
per deletion as in Lemma~\ref{lem:ang_both_ratio} since the outer
failures are unchanged. We have $0.14407(10.621)<0.948^2 n_0$.
The quadratic cost is at most
\[
 \begin{aligned}
 &0.948m_0+2\sqrt{0.14407(10.621)n_0}\\
 &\qquad+33(0.017320)(10.621)+33(1.168)<78.731,
 \end{aligned}
\]
where the bound uses the maximization in Lemma~\ref{lem:ang_low_costs}
and the inequality rounds square roots up in units of $10^{-19}$.
Adding the prime costs of Lemma~\ref{lem:ang_inner_two_proj} gives
\[
 (5592.199,5706.616,5686.424).
\]

Put $Q:=0.56436116289-0.00000180277+0.00000035115$. We obtain
\[
 \begin{aligned}
 A^{(6)}&>\alpha_3(Q-0.000005592199)-\beta_3\,0.66475832342\\
 &\qquad+0.00069691495+0.000061482614>0.5592281834,\\
 A^{\sharp 6}&>\alpha_2(Q-0.000005706616)-\beta_2\,0.66475832342\\
 &\qquad+0.00020510209+0.0000091477>0.5604320885,\\
 A^{\natural 6}&>\alpha_*(Q-0.000005686424)-\beta_*\,0.66475832342\\
 &\qquad+0.00018200665+0.0000074129>0.5605390889,
 \end{aligned}
\]
where the first steps for the prime means use the comparison of
Lemma~\ref{lem:ang_short_square} with Lemmas~\ref{lem:ang_inner_two_cost}
and~\ref{lem:ang_single_price}, the preceding exclusion bounds and
Lemma~\ref{lem:ang_inner_two_proj}. Keep the squares from
Lemmas~\ref{lem:ang_third_min} and~\ref{lem:ang_variable_ratio},
replacing the second square for $V_3$ by Lemma~\ref{lem:ang_sum_test}.
The second steps are rational arithmetic.
\end{proof}

\subsection{A fourth angular form and the rounded cutoffs}

\begin{definition}[Fourth angular matrix]\label{def:ang_fourth_matrix}
Put $\alpha_4:=0.9948790674$ and $\beta_4:=0.0052222607$.
Let $V_4$ be symmetric with upper triangle of $10^{10}V_4$ in row order
\[
\begin{aligned}
 &(-46173577,-20275608,-4433939654,-498419553,-10724420,\\
 &\quad -2366768595,-664208559,1564029280830,-473684205889,2527812304307).
\end{aligned}
\]
\end{definition}

\begin{definition}[Fourth angular form]\label{def:ang_fourth}
Use $z$ of Definition~\ref{def:ang_weight} with the angular data of Definition~\ref{def:angular_family}
and the exclusions of Definition~\ref{def:ang_long_inner}. With $P,V_0$ of
Definition~\ref{def:ang_second_form} and $V_4$ of Definition~\ref{def:ang_fourth_matrix},
put $w_x^{(7)}:=z^\top M^+z+P^\top(V_4-V_0)P$.
Use subscript $4$ as in Definition~\ref{def:ang_third_form} and superscript $(7)$ on the means.
\end{definition}

\begin{lemma}[Fourth form and the short square]\label{lem:ang_fourth_matrix}
We have $w_x^{(7)}\ge0$, $C_4>0$ and
\[
 d_4<-0.00682177137,\qquad n_4>-0.00676236457,\qquad
 \lim_x(L_0\Gamma,L_0\Gamma)_{x,C_4}>0.00092485996.
\]
\end{lemma}
\begin{proof}
With $T,S$ of Lemma~\ref{lem:ang_second_min} we have
\[
 C_4=C_3+V_4-V_3+T^\top(Q_3-Q_4)T.
\]
By rational elimination the pivots of $C_4$ exceed $0.00399$,
$0.000398$, $0.000572$ and $0.000107$, in order. Those of the lower
right block of $V_4$ exceed $156,238$, and both pivots of
$S(V_4)-S(V_0)$ exceed $10^{-9}$. The minimization of
Lemma~\ref{lem:ang_third_min} applies to the uncorrected column $z$.
Thus $w_x^{(7)}$ is nonnegative.

The absolute entry sums of $V_4,C_4$ are below $506,514$ respectively.
Form the three Gram matrices of Lemma~\ref{lem:ang_third_min} with
the same downward rounding. The ordinary and erased contractions with
$V_4$ differ from $-0.0068217713790$ and $-0.0067623645664$ by less
than $10^{-13}$ each. The short contraction with $C_4$ exceeds
$0.0009248599642$. Allowing $1064\cdot10^{-15}$ for each rounding
gives the assertions.
\end{proof}

\begin{lemma}[A second use of the rounding grid]\label{lem:ang_fourth_grid}
The additional retained squares in the prime comparison with $V_3$ and
$V_4$ can be taken greater than $0.000061488364$ and $0.00008862116$,
respectively.
\end{lemma}
\begin{proof}
Keep the total and list conditions of Definition~\ref{def:ang_sum_test}.
Use the indexing of Lemma~\ref{lem:ang_sum_test}. On each first interval
$[y_i,u_i]$ require the full small sum to be at least $3u_i$ and every
sum with one coordinate omitted to be at least $1.5u_i$. The first
condition gives $s-S_{y_i}\le a_1-3u_i=b_3(u_i)$. The second gives the
low test after insertion and any deletion.

For $14\le j\le59$ put $u_j:=y_j+0.0005$, $\epsilon:=1/8000$ and
\[
 \begin{aligned}
 H_j&:=\epsilon(1+\lfloor(0.272938-1.5u_j)/\epsilon\rfloor),&
 m_j&:=\lfloor H_j/(y_j+\epsilon)\rfloor,\\
 b^\circ_j&:=\min(H_j-m_j\epsilon,(m_j+1)y_j),&
 c'_j(s)&:=\max(Y-b^\circ_j,s-b_3(u_j)).
 \end{aligned}
\]
Require $S_{y_j}\ge c'_j(s)$. Both entries in the minimum for $b^\circ_j$
are at least $H_j-\epsilon Y/y_j$, since $m_j\le Y/y_j$ and
$(m_j+1)y_j>H_jy_j/(y_j+\epsilon)$. Hence $c'_j\le c_j$. The second term
in $c'_j$ preserves the packing of Lemma~\ref{lem:ang_sum_level}.

After insertion through $Y$ the full tail at $y_j$ is at most $b^\circ_j$.
If there are at most $m_j$ primes the rounded length is strictly below
$H_j$, since $m_j\ge1$ and each increase is less than $\epsilon$. Otherwise
there are exactly $m_j+1$ primes of length $y_j$. This length is a
multiple of $\epsilon$, so the rounded sum is again below $H_j$. For insertion
through $X$ the tail is at most $b^\circ_j-(Y-X)$, so there are at most
$m_j$ primes. Its rounded length is below
$H_j-(Y-X)<0.25292-1.5u_j$. In both ranges the linear threshold
used here is the smaller of the two affine thresholds since
$u_j\le0.03$. The remaining cutoffs are unchanged. Thus the new
indicator still annihilates $\Delta$ and the completion of
Lemma~\ref{lem:ang_sum_test} applies to either positive matrix.

Use the same exponential majorants as in that lemma, with the old
cutoffs and tilts. Give each first exponential on interval $i$ weight
$v'_i:=\exp(-3h_i u_i/32)/32$. On failure of an omitted sum the
corresponding weighted exponential exceeds one since $h_i u_i\ge5$.
On failure of the full sum their sum is at least one by convexity,
since the average omitted sum is less than $31(3u_i)/32$.
For the second group put
\[
 \begin{aligned}
 L'_j&:=32\sum_{i=-36}^{-1}v'_i\exp(h_i(3u_i-31c'_j(a_1)/32)),\\
 d'_{lj}&:=\max_{t\in K}(c'_j(t)-c_l(t)),\\
 w'_j&:=\exp(h_j d'_{jj})\max(0,1-L'_j-
 \sum_{14\le l<j}w'_l\exp(-h_l d'_{lj})).
 \end{aligned}
\]
On failure of test $j$ the first group contributes at least $L'_j$
by the same averaging argument. For $14\le l\le j$ we have
\[
 S_{y_l}\le S_{y_j}<c'_j(s)\le f_l(s)+d'_{lj},
\]
where the first step follows from inclusion, the second from failure
and the third from convexity of $c'_j$ on each common interval and
the definition of $d'_{lj}$ at its endpoints. Thus the second group
contributes at least $1-L'_j$ by the recursion.

Use the individual integrals of Lemma~\ref{lem:ang_sum_test} with each
matrix. For $C_4$ the trace bound including $33$ is $0.00926$ and
$13(0.00926)(4.5\cdot10^{-11})<5.5\cdot10^{-12}$. The quadrature
allowances still apply by Lemma~\ref{lem:ang_fourth_matrix}.
The minimum second weight exceeds $0.12599$. With the same outward
precision we get in millionths
\[
 \begin{aligned}
 61.569521-0.000053003-0.08109935-0.0000045&>61.488364,\\
 88.719920-0.00006584-0.09868802-0.0000055&>88.62116,
 \end{aligned}
\]
where each row starts with the lower mass sum and subtracts the first
and second weighted charges and the integrated error, in order.
\end{proof}

\begin{lemma}[Full squares and insertion prices]\label{lem:ang_fourth_price}
For Definition~\ref{def:ang_long_inner} one may take
\[
 x:=(7.785,10.591,4.676,143.169)^\top
\]
in Lemma~\ref{lem:ang_inner_two_mass} and replace the cost in
Lemma~\ref{lem:ang_inner_two_cost} by $0.00000179416$.
\end{lemma}
\begin{proof}
In the full integrals of Lemmas~\ref{lem:ang_rounded_lift}
and~\ref{lem:ang_finer} retain the factor $e^{177(s-E)}$ in the
series error. Per range and square the error in billionths is below
\[
 10^9(51^2\cdot4\cdot10^{-14}/177+10^{-16})<0.001,
\]
where the first term integrates the entrywise allowance of
Lemma~\ref{lem:ang_separate} through $E$ with the absolute row bound
$51$, and the second covers the panel quadrature.

In Lemma~\ref{lem:ang_low_gram} put $c:=0.239258$,
$y_j:=0.007(25/27)^j$ and $S_j:=S_{y_j}$. For $1\le j\le107$ put
\[
 T_j:=\exp(24.3-15S_j/y_j+20(t-c)),\qquad
 a_j:=\begin{cases}(1+\exp(-1.944))^{-1}&j<107,\\1&j=107.\end{cases}
\]
A failure at a cutoff in $[y_j,y_{j-1}]$ implies
$t-S_j>\max(t,c)-1.62y_j$ by Definition~\ref{def:ext_smalltest}.
Hence $S_j<1.62y_j$ and $t-c>S_j-1.62y_j$. For $k=j$ and also
$k=j+1$ when available we have
\[
 \log T_k\ge24.3-(15/y_k-20)S_j-32.4y_j\ge24.3(1-y_j/y_k),
\]
where the first step uses $S_k\le S_j$ and the preceding lower bound
on $t-c$, and the second uses $15/y_k>20$ and the bound on $S_j$.
Thus $T_j\ge1$ and $T_{j+1}\ge\exp(-1.944)$ when available. Since
$y_{107}<2\cdot10^{-6}$, the sum $\sum_{j=1}^{107}a_jT_j$ majorizes
the failure indicator for this deletion.

Replace $e^{24.3-20c_y}$ at $y=y_j$ by $a_j e^{24.3-20c}$ only
in the full square calculation of Lemma~\ref{lem:ang_low_gram}.
The same matrices and variation bound give upper sums of $0.021904$,
$0.010858$ and $0.032849$ in billionths. To the rounded sums of
Lemmas~\ref{lem:ang_inner_two_mass} and~\ref{lem:ang_both_cost} add
the low bounds and the preceding error per entry. This gives
\[
 \begin{aligned}
 x={}&(7.762,10.579,4.642,143.168)^\top\\
 &+(0.022,0.011,0.033,0)^\top+(0.001,0.001,0.001,0.001)^\top.
 \end{aligned}
\]

For $U$ only, in the downward recursion of
Lemma~\ref{lem:ang_inner_two_cost} replace $K_i$ immediately after
its calculation by its maximum with $165J_0$ for $i\ge3180$ and with
$80J_0$ for $3170\le i<3180$. Use the resulting value in $W'_i$ and
all subsequent steps. The reciprocal bound still holds since each
chosen $K_i$ is at least $J_0R/R_i$. All $R_i$ remain positive.
The minimum, maximum and sum of $K_i$ are $40063134,165000000$ and
$62102739964$ respectively, and $W'_i<0.67$. The same three weighted
sums are below $115.128,279.221,172.991$ in billionths. Add $0.0067$
to each before applying the second row of
Lemma~\ref{lem:ang_low_costs}. This gives $279.513$ in place of
$282.366$, with the outer sum unchanged. Thus the cost is below
\[
 11.87+32g+2H\sqrt{279.513}\sqrt{1131.031+0.58(32g)}<1794.16,
\]
where the bound uses Lemma~\ref{lem:ang_inner_two_cost} with these
sums and the inequality rounds roots upwards in units of $10^{-19}$.
\end{proof}

\begin{lemma}[Projections for the fourth form]\label{lem:ang_fourth_proj}
For $V_4$ the upper bounds in billionths for the two parts of
$\widehat p_4$ of Lemma~\ref{lem:ang_inner_two_proj} followed by
$\widehat q_4,p'_4,q'_4$ are respectively
\[
 (34.963,1171.128,258.931,219.128,69.203).
\]
\end{lemma}
\begin{proof}
Take the last two rows of $V_4$ in Lemma~\ref{lem:ang_third_proj}.
Their moduli before insertion are below $5.17,1.36$ by the two ends
of each affine piece. The primitive calculation of
Lemma~\ref{lem:ang_charged_value} at the $20$ nodes on each panel,
adding $0.002178$ to the component maxima, gives bounds in hundredths
\[
 \begin{array}{rrrrrrrrrrrrr}
 22&4&19&8&7&12&6&15&11&26&31&28&20\\
 11&3&8&2&3&4&9&6&4&8&7&17&15
 \end{array}
\]
in this order. The sums are $2.09,0.97$. The two full low bounds
$c^\top Wc$ of Lemma~\ref{lem:ang_low_proj} are below $0.211,0.037$
in billionths with allowances $0.004,0.001$ respectively. The switched
allowances apply since division by $\alpha_4$ keeps these component
sums below $19.98,6.60$.

In the finite sums of Lemma~\ref{lem:ang_third_proj} keep the window,
prices and the first, second and fifth rows. The third and fourth
rows with $V_4$ give upper sums $54.820,59.360$ on the first $2724$
panels and $218.913,69.165$ on all panels. Splitting the first of
these sums before rounding as in Lemma~\ref{lem:ang_inner_two_proj}
gives $5.433,49.488$. We obtain
\[
 \begin{aligned}
 &(5.433+0.211)/\alpha_4^2+28.535+0.725<34.963,\\
 &(49.488+0.211)/\alpha_4^2+1120.191+0.725<1171.128,\\
 &(59.360+0.037)/\alpha_4^2+145.432+53.387+0.101<258.931,\\
 &218.913+0.211+0.004=219.128,\\
 &69.165+0.037+0.001=69.203,
 \end{aligned}
\]
where the first two rows use the split bounds with the low and error
allowances in both ranges, the third uses the second and fifth rows
above $2587d$, and the fourth and fifth add the unsplit allowances on
erasure. The numerical comparisons are rational.
\end{proof}

\begin{lemma}[Fourth form]\label{lem:ang_fourth_ratio}
For Definition~\ref{def:ang_fourth} we have $A^{(7)}>0.5590060573$, $D^{(7)}<D_0-0.006796272502$ and $N^{(7)}>N_0-0.006764768639$.
\end{lemma}
\begin{proof}
Use the order $V_4,V_3,V_2,V_0$. Start in billionths.
For $V_4$ the calculation of Lemma~\ref{lem:ang_third_min} with
its new blocks gives the following upper row for the ordinary change
on the discarded roots, by multiplication on the $26$ pieces and
the last eleven for the fourth entry.
\[
 (107.86235,204.99885,47.65530,155.51677).
\]
Applying this and the three earlier rows of
Lemma~\ref{lem:ang_pair_sum_ratio} to $x$ of
Lemma~\ref{lem:ang_fourth_price} gives respectively
\[
 (25498.868,26760.159,26109.238,26860.575).
\]
In the same calculation the inner and outer bounds on $10^9v_*$
are $7.820,143.630$ with the latter using $1.00300225(143.169+0.031)$.
The unsplit bound is $151.419$. The bounds on $10^9u_*,m_0,n_0$
are $10.607,4.691,143.599$ in the notation of that proof.
The quadratic cost is below
\[
 \begin{aligned}
 &0.948(4.691)+2\sqrt{0.14407(10.607)(143.599)}\\
 &\qquad+33(0.017320)(10.607)+33(1.168)<78.681,
 \end{aligned}
\]
where the bound follows from Lemma~\ref{lem:ang_low_costs} since
$0.14407(10.607)<0.948^2(143.599)$, and the inequality follows by
rounding square roots up in units of $10^{-19}$.

Take the projections of Lemmas~\ref{lem:ang_fourth_proj},
\ref{lem:ang_inner_two_proj} and~\ref{lem:ang_third_proj}. For each
form use $p_1,p_2,q$ for the split first and unsplit second prime
bounds, and $r,s$ for the two unsplit erasure bounds. The costs
including the quadratic term at the prime step are bounded by
\[
 \begin{aligned}
 P_j&:=2\sqrt{33(7.820)p_1}+2\sqrt{33(143.630)p_2}
       +2\sqrt{33(10.607)q}+78.681,\\
 E_j&:=2\sqrt{33(151.419)r}+2\sqrt{33(10.607)s},
 \end{aligned}
\]
respectively, by the two applications of Lemma~\ref{lem:ang_weighted_lift}
in Lemma~\ref{lem:ang_inner_two_proj}. Rounding up as above gives
\[
 \begin{aligned}
 (P_4,P_3,P_2,P_0)&\le(5582.835,5591.391,5705.790,5685.614),\\
 (E_4,E_3,E_2,E_0)&\le(2404.069,2554.860,3230.606,3243.777)
 \end{aligned}
\]
componentwise. On erasure the discarded quadratic term is nonnegative
by positivity of the lower right blocks.

Put $Q:=0.56436116289-0.00000179416+0.00000035115$. We obtain
\[
 \begin{aligned}
 A^{(7)}&>\alpha_4(Q-0.000005582835)-\beta_4\,0.66475832342\\
 &\qquad+0.00092485996+0.00008862116>0.5590060573,\\
 N^{(7)}&>N_0-0.00676236457-0.000002404069=N_0-0.006764768639,\\
 D^{(7)}&<D_0-0.00682177137+0.000025498868=D_0-0.006796272502,
 \end{aligned}
\]
where the first bound on $A^{(7)}$ follows from the completion of
Lemma~\ref{lem:ang_short_square} with the two squares of
Lemmas~\ref{lem:ang_fourth_matrix} and~\ref{lem:ang_fourth_grid}.
Here $Q$ uses the joint price of Lemma~\ref{lem:ang_fourth_price} and
the saving of Lemma~\ref{lem:ang_single_price} once, and the inner
prime estimate is from Lemma~\ref{lem:ang_inner_two_proj}. The first
bound on $N^{(7)}$ uses Lemma~\ref{lem:ang_fourth_matrix} with the
preceding erasure cost. The first bound on $D^{(7)}$ uses the
the $M^0$ part in Definition~\ref{def:ang_weight},
the change of Lemma~\ref{lem:ang_fourth_matrix} and the discarded cost.
The second steps follow by rational arithmetic.
\end{proof}

\subsection{Changing the short radial coefficients}

\begin{definition}[Short radial change]\label{def:ang_short_radial}
In Definition~\ref{def:ang_fourth} keep $V_4$, the probes
and the discarded sets fixed. Replace $\mathbf G$ in the root sums of
Definition~\ref{def:ang_roots} by $\mathbf G'$ as follows, using
$\mathbf P':=\mathbf F-\mathbf G'$ there. For $0\le i<71$ in
Definition~\ref{def:dhl33_adjust} use the first $e>i$ below and
$J'_e:=10^{-6}\begin{pmatrix}a_e&b_e\\c_e&d_e\end{pmatrix}$ in place of $J_e$.
\[
 \begin{array}{c|rrrrrr}
 e&25&33&40&45&50&55\\ \hline
 a_e&82&-3134&-4162&-4877&-4211&-2957\\
 b_e&116&-235&-795&-2047&-2507&-2438\\
 c_e&519&3649&4646&5340&4778&3708\\
 d_e&184&536&1050&2165&2552&2468
 \end{array}
\]
\[
 \begin{array}{c|rrrrrr}
 e&60&65&68&69&70&71\\ \hline
 a_e&-1872&-1091&-658&-425&-303&-115\\
 b_e&-2280&-2109&-2038&-1972&-1937&-1869\\
 c_e&2798&2150&1781&1570&1452&1268\\
 d_e&2311&2151&2078&2014&1979&1910
 \end{array}
\]
Elsewhere take $\mathbf G':=\mathbf G$. Write $w_x^{(8)}$ for the
resulting weight and use superscript $(8)$ for its means, loss and
budget. Write $d',n'$ for $d_4,n_4$ with $\mathbf G'$ in
Definition~\ref{def:ang_change}.
\end{definition}

\begin{lemma}[Transfer of a short change]\label{lem:ang_short_transfer}
We have $w_x^{(8)}\ge0$ and
\[
 D^{(8)}-D^{(7)}=d'-d_4,\qquad A^{(8)}-A^{(7)}=N^{(8)}-N^{(7)}.
\]
In the prime comparison of Lemma~\ref{lem:ang_fourth_ratio} one may
add $n'-n_4$ and replace $\mathcal G$ by $\mathcal G':=\mathcal I_i\mathbf G'$
only in the two linear rows on $L_0=1$. On erasure one replaces $n_4$
by $n'$ and uses the same change in the linear rows.
\end{lemma}
\begin{proof}
Put $\mathbf H:=\mathbf G'-\mathbf G$. It vanishes at totals at least
$t_{71}=0.2132246<2587d<0.2133$. Every discarded root has total
above $0.2133$ by Definitions~\ref{def:ext_smalltest} and~\ref{def:ang_round}
since the later changes only enlarge the retained sets. Hence $T_V,T_U$
and $\Delta$ are unchanged. In $P$ of Definition~\ref{def:ang_second_form}
only the last two entries change, by $D(\mathbf H)$ componentwise.
The minimum in Lemma~\ref{lem:ang_fourth_matrix} applies for arbitrary
values of these entries. Thus the weight is nonnegative
and its entire change comes from $P^\top V_4P$. The ordinary identity
follows from Lemma~\ref{lem:dhl33_bare} since $\mathbf H$ vanishes on
the discarded roots.

Write $\mathcal H_i:=\mathcal I_i\mathbf H$ and let $T_4,Z_4$ be the
upper right and lower right blocks of $V_4$. On the prime event use
$P=D_i(\bar\Gamma)$ as in Lemma~\ref{lem:ang_short_square}. Collecting
all deletions gives
\[
 \begin{aligned}
 A_x^{(8)}-A_x^{(7)}
 &=2[\mathcal H_i,T_4^\top\mathcal F+Z_4(\mathcal G+\Delta)]_\pi
   +[\mathcal H_i,Z_4\mathcal H_i]_\pi\\
 &=2(\mathcal H_i,T_4^\top\mathcal F+Z_4(\mathcal G+\Delta))_x
   +(\mathcal H_i,Z_4\mathcal H_i)_x+o(1)\\
 &=n'-n_4+2(\Delta,Z_4\mathcal H_i)_x+o(1)\\
 &=N_x^{(8)}-N_x^{(7)}+o(1),
 \end{aligned}
\]
where the first step expands the change with componentwise pairings
summed over $i$, the second uses Lemmas~\ref{lem:dist_local}
and~\ref{lem:prime_mean}, the third collects the unrestricted terms by
Definition~\ref{def:ang_change}, and the fourth follows from
Lemma~\ref{lem:dhl33_bare}. Indeed every new pair has retained length
sum at most $t_{71}+Y=0.4998246<0.4999$. The inserted arrays are bounded
by Lemma~\ref{lem:ext_prime_mass}. The erased difference has a limit by the
same bare product calculation. Taking the lower limit gives the prime
identity.

Put $R:=(R_V,R_U)^\top$ with the rows for $V_4$. The linear term
in the prime lower bound of Lemma~\ref{lem:ang_exclusion} before
estimation is $-2\alpha_4(\Delta,R)_x$. We have
\[
 R=-(T_4^\top\mathcal F+Z_4\mathcal G)/\alpha_4
 \qquad\text{on } L_0=1
\]
by Lemma~\ref{lem:ang_switch}. The extra pairing therefore changes
$\mathcal G$ to $\mathcal G'$ there. It vanishes elsewhere. On erasure
the old pairing is $2(\Delta,T_4^\top\mathcal F+Z_4\mathcal G)_x$.
In both comparisons the quadratic term in $\Delta$ is unchanged.
Thus both retained squares and the price estimates in the old prime
lower bound can be kept.
\end{proof}

\begin{lemma}[Products and projections after the short change]\label{lem:ang_short_products}
We have
\[
 d'<-0.00676665754,\qquad n'>-0.00670629146,\qquad n_4<-0.00676236456.
\]
For the rows in Lemma~\ref{lem:ang_short_transfer} the projection bounds
in billionths in the order of Lemma~\ref{lem:ang_fourth_proj} are
\[
 (33.571,1196.251,256.215,242.641,66.514).
\]
\end{lemma}
\begin{proof}
At both ends of every affine piece in Definition~\ref{def:ang_short_radial}
the four rows of $\mathbf F,\mathbf G'$ have moduli below $8.02$ and
within each piece the changes are below $1.764$ by multiplication.
Thus the errors of Lemma~\ref{lem:ang_charged_value} still apply.
Form the ordinary and inserted Gram matrices there as in
Lemma~\ref{lem:ang_fourth_matrix}. With entries rounded down in units
of $10^{-15}$ the upper triangles are
\[
 \begin{pmatrix}
 599795250924277&611126680337382&596997560724&168984287206\\
 &716202938420351&644139946934&198923587745\\
 &&815271562&250640576\\
 &&&90637499
 \end{pmatrix},
\]
\[
 \begin{pmatrix}
 598130884604816&617858872481176&557071624385&156862200466\\
 &665187052170843&600912823102&176620471900\\
 &&598693649&177913968\\
 &&&59836989
 \end{pmatrix}.
\]
The contractions with $V_4$ after rescaling differ from
$-0.0067666575477,-0.0067062914538$ by less than $10^{-13}$ each.
Allow $1064\cdot10^{-15}$ per contraction as in
Lemma~\ref{lem:ang_fourth_matrix}, including its original inserted
contraction for the upper bound on $n_4$.

The last two rows of $V_4$ applied to the four affine rows before
insertion have moduli below $5.17,1.27$ on checking endpoints.
Repeat the primitive calculation of Lemma~\ref{lem:ang_fourth_proj}
with $\mathbf G'$. Including $0.002178$ at the nodes gives the
component bounds in hundredths
\[
 \begin{array}{rrrrrrrrrrrrr}
 19&3&19&8&6&12&5&15&10&26&28&27&13\\
 10&3&7&2&3&4&9&6&3&8&8&16&14
 \end{array}
\]
with sums $1.91,0.93$. In Lemma~\ref{lem:ang_low_proj} the two
$c^\top Wc$ are below $0.186,0.036$ in billionths. The corresponding
errors are below $0.003,0.001$ and the switched allowances still apply.
The sums of Lemma~\ref{lem:ang_fourth_proj} on the first $2724$ panels
are below $4.080,74.379$ for the two parts of row three and $56.673$
for row four. On all panels the unsplit upper sums are $242.452,66.477$.
Here the only change in the finite sums is to use $J'_e$ on the first
$71$ knot intervals in the four primitives. We obtain
\[
 \begin{aligned}
 &(4.080+0.186)/\alpha_4^2+28.535+0.725<33.571,\\
 &(74.379+0.186)/\alpha_4^2+1120.191+0.725<1196.251,\\
 &(56.673+0.036)/\alpha_4^2+145.432+53.387+0.101<256.215,\\
 &242.452+0.186+0.003=242.641,\\
 &66.477+0.036+0.001=66.514,
 \end{aligned}
\]
where the first three rows retain the old long sums since
$\mathcal H_i$ vanishes above $2587d$, and the final two rows include
the low and error allowances on erasure.
\end{proof}

\subsection{The radial coefficients above the inner cutoff}

\begin{definition}[Outer radial change]\label{def:ang_outer_radial}
Keep Definition~\ref{def:ang_short_radial} through $X=t_{94}$.
On $(X,Y]$ use $\mathbf G'':=(10^{-5}a_e F_V,0)^\top$ with the knot
conventions of Definition~\ref{def:dhl33_adjust} and
\[
 \begin{array}{c|rrrrrrrrrrr}
 e&95&96&97&98&99&100&101&102&103&104&105\\ \hline
 a_e&-3&29&42&57&66&68&67&64&61&93&127
 \end{array}
\]
Elsewhere put $\mathbf G'':=\mathbf G'$. Use $\mathbf P'':=\mathbf F-\mathbf G''$
in the root sums, keeping all tests, probes and matrices.
Use superscript $(9)$ on the weight, means, loss and budget. In this
subsection use the insertion notation for these new rows, and write
$d'',n''$ for the two products before exclusions with $V_4$.
\end{definition}

\begin{lemma}[Unrestricted products with the outer change]\label{lem:ang_outer_products}
We have $w_x^{(9)}\ge0$ and
\[
 d''<-0.00676864963,\qquad n''>-0.00671281576.
\]
The two retained squares exceed $0.00088997440$ and $0.00008933444$, respectively.
\end{lemma}
\begin{proof}
The minimum of Lemma~\ref{lem:ang_fourth_matrix} still applies, since
only the final two entries of $P$ change.
The changes above $X$ can pair with long roots, so we evaluate the
prime comparison anew.

Use the knot endpoints as in Lemma~\ref{lem:ang_short_products}.
The bounds $8.02,1.764$ on the moduli and changes still hold, and
$11,3.3$ suffice also for $\mathbf P''$. Thus the products of
Lemma~\ref{lem:ang_charged_value} use the same panels and errors.
In the ordinary and inserted Gram matrices of
Lemma~\ref{lem:ang_short_products} replace the four entries of row
three, with the same replacements in column three, by
\[
 \begin{aligned}
 &(597556812471,644139946934,805705547,250640576),\\
 &(563364869539,605716890198,608077519,179361824),
 \end{aligned}
\]
respectively, in the same units. Contracting with $V_4$ after rescaling
gives values within $10^{-13}$ of $-0.0067686496381$ and
$-0.0067128157512$. The inserted product on the first $2724$ panels
contracted with $C_4$ exceeds $0.0008899744043$ before the same
allowance of $1064\cdot10^{-15}$ per contraction.

On the additional retained set of Lemma~\ref{lem:ang_fourth_grid}
the exclusions still vanish since the tests are unchanged. Use
$\mathbf G''$ in the inserted rows of Lemma~\ref{lem:ang_sum_test}.
The transforms of the retained lists and the two groups of exponential
weights are unchanged. With the same nodes and precision the integrated
trace including $33$ is below $0.00879$. In millionths we get
\[
 89.435952-0.00006748-0.10143817-0.0000055>89.33444,
\]
where the initial term is the lower mass sum, the next two terms
bound the weighted sums of the $36$ and $46$ charges respectively,
and the last subtraction covers the integrated error as in
Lemma~\ref{lem:ang_fourth_grid}.
\end{proof}

\begin{lemma}[Exterior price after changing the rows]\label{lem:ang_outer_transfer}
We have
\[
 \lim_x Q_c^{\rm j}(\widetilde U,\widetilde V)>0.56445318101.
\]
The further decrease in the inner charge exceeds $351.15\cdot10^{-9}$.
\end{lemma}
\begin{proof}
For $3191\le r\le3477$ write $c_r:=C_V(r)$ from
Definition~\ref{def:ang_cost} and $p_r:=C_V^{\rm j}(r)$ from
Lemma~\ref{lem:ang_joint_charge}. Write $m_r^0,m_r$ for the limiting
unrestricted inserted $V$ squares on this interval with $\mathbf G$
and $\mathbf G''$, respectively. Put $a:=0.99447595$. We have
\[
 \begin{aligned}
 \sum_r p_rm_r
 &=a\sum_r p_rm_r^0+\sum_r p_r(m_r-am_r^0)\\
 &\le a\sum_r p_rm_r^0+\sum_r c_r(m_r-am_r^0)_+\\
 &<a(0.00246772571)+0.000007655114\\
 &<0.00246174899,
 \end{aligned}
\]
where the first step adds and subtracts the old square with multiplier
$a$, the second uses $0\le p_r\le c_r$, the third uses the exterior
sum of Lemma~\ref{lem:ang_joint_charge} and the interval calculation
below, and the fourth is multiplication.

For each interval sum the panels of Lemma~\ref{lem:ang_charged_value}
for the inserted square of $F_V-G_V$ with each choice of rows.
In units of $10^{-20}$ let $u_r,v_r$ be the old and new finite sums
rounded down. Allow ten units on either side before this rounding,
which covers four products on at most $6005$ panels with the errors
of that lemma. With $J=10^{20}$ the integer sum
\[
 \sum_r (Jc_r)\max(0,10^8(v_r+11)-99447595(u_r-10))
 <7655114\cdot10^{36}
\]
gives the claimed upper bound after division by $10^{48}$.

The inner insertion differs from the original one only below $t_{71}$,
where the price vanishes by Lemma~\ref{lem:ang_switch}. Thus both the
inner estimate of Lemma~\ref{lem:ang_joint_charge} and its further
decrease in Lemma~\ref{lem:ang_single_price} persist. In particular
\[
 \begin{aligned}
 \lim_x Q_c^{\rm j}(\widetilde U,\widetilde V)
 &>1.23419294550-0.66483387107\\
 &\qquad-0.00244734786-0.00246174899+3203.43\cdot10^{-9}\\
 &=0.56445318101,
 \end{aligned}
\]
where the first step uses twice the inserted mixed product and the
inner square of Lemma~\ref{lem:ang_outer_products} followed by the two
price bounds and the inner subdivision saving, and the second is
subtraction.
\end{proof}

\begin{lemma}[Discarded terms with the outer change]\label{lem:ang_outer_rows}
The upper bounds in billionths for the discarded ordinary cost,
the prime exclusion cost and the absolute linear cost on erasure are
$25498.904,5617.625,2415.695$, respectively. The comparison fee
before the saving of Lemma~\ref{lem:ang_single_price} is below
$1794.16$ in the same units, and $\limsup_x I_x^*<0.66483531572$.
\end{lemma}
\begin{proof}
Use $x$ of Lemma~\ref{lem:ang_fourth_price}. The underlying $F_V,F_U$
are unchanged. On discarded roots through $X$ the old coefficients
apply. Above $X$ put $z:=10^{-5}a_e$. The discarded square multiplier
$(1-z)^2$ is at most $1.0000600009<1.00300225$. Thus the mass,
reciprocal and shifted bounds in Lemmas~\ref{lem:ang_low_costs},
\ref{lem:ang_inner_two_cost} and~\ref{lem:ang_fourth_price} persist.
For the ordinary cost, on these eleven pieces the coefficient of
$F_V^2$ is
\[
 (V_4)_{33}(1-z^2)+2(V_4)_{13}(1-z)<155.51702
\]
by substitution. This lies below $107.86235+47.65530$ for low
failures above $X$. Thus the ordinary cost in billionths is below
\[
 (107.86235,204.99885,47.65530,155.51702)x<25498.904.
\]
The same bounds give $7.820,143.630,151.419,10.607$ for the masses
in the order of Lemma~\ref{lem:ang_fourth_ratio} and $78.681$ for
the quadratic cost.

In Lemma~\ref{lem:ang_prime_tail} the two unrestricted inner tail
bounds are unchanged. The unrestricted square for $V_h$ is below
$0.03609878$ by the inserted calculation of
Lemma~\ref{lem:ang_outer_products} from interval $2875$ through $3190$.
Since
\[
 (\sqrt{0.03609878}+\sqrt{1.754(152)10^{-9}})^2<0.036405,
\]
the same signed bound applies. This verifies the remaining tail input
for the fee in Lemma~\ref{lem:ang_fourth_price}. The insertion
$\widetilde U$ above $2587d$ and $T_U$ are unchanged. Hence
\[
 \begin{aligned}
 \limsup_x I_x^*&\le0.66483387107+10^{-9}(2\sqrt{33(10.621)(29.260)}\\
 &\qquad +1.607(10.621)+64081(0.01911686))<0.66483531572,
 \end{aligned}
\]
where the first step replaces only the unrestricted inner square in
Lemma~\ref{lem:ang_inner_two_proj} and the second follows by squaring.

For the projections use Lemma~\ref{lem:ang_five}. The last two rows
of $V_4$ applied to the four affine rows have component moduli below
$2.80,1.27$ by comparing endpoints. The node maxima with the additions
of Lemma~\ref{lem:ang_low_mass} still admit its first, second and fifth
rows. For rows three and four use, in hundredths,
\[
 \begin{array}{rrrrrrrrrrrrr}
 19&3&19&8&6&8&5&10&10&18&28&20&13\\
 11&3&7&2&3&4&9&6&3&7&8&16&14
 \end{array}
\]
with sums $1.67,0.93$. Thus the full low terms of
Lemma~\ref{lem:ang_low_proj} are below $0.152,0.036$, with errors
below $0.003,0.001$ respectively, in billionths. The switched
allowances still apply.

Repeat the sums of Lemma~\ref{lem:ang_fourth_proj} with the new rows.
On the first $2724$ panels the two parts of row three and row four
give upper sums $4.166,74.082,55.748$. On the remaining panels the
two parts of row one followed by rows two and five give
$28.535,1116.776,145.387,53.365$. On all panels the unsplit sums
for rows three and four are below $223.273,65.305$. We obtain
\[
 \begin{aligned}
 &(4.166+0.152)/\alpha_4^2+28.535+0.725<33.623,\\
 &(74.082+0.152)/\alpha_4^2+1116.776+0.725<1192.502,\\
 &(55.748+0.036)/\alpha_4^2+145.387+53.365+0.101<255.213,\\
 &223.273+0.152+0.003=223.428,\\
 &65.305+0.036+0.001=65.342,
 \end{aligned}
\]
where the first three rows combine short and long totals with the
switched allowances, and the last two add the full allowances on
erasure. Inserting these bounds in $P_j,E_j$ of
Lemma~\ref{lem:ang_fourth_ratio} and rounding roots up to multiples
of $10^{-19}$ gives $5617.625,2415.695$, respectively.
\end{proof}

\begin{lemma}[Outer change]\label{lem:ang_outer_result}
For Definition~\ref{def:ang_outer_radial} we have $A^{(9)}>0.5590629953$, $D^{(9)}<D_0-0.006743150726$ and $N^{(9)}>N_0-0.006715231455$.
\end{lemma}
\begin{proof}
Put $Q:=0.56445318101-0.00000179416+0.00000035115$. We obtain
\[
 \begin{aligned}
 A^{(9)}&>\alpha_4(Q-0.000005617625)-\beta_4\,0.66483531572\\
 &\qquad+0.00088997440+0.00008933444>0.5590629953,\\
 N^{(9)}&>N_0-0.00671281576-0.000002415695=N_0-0.006715231455,\\
 D^{(9)}&<D_0-0.00676864963+0.000025498904=D_0-0.006743150726,
 \end{aligned}
\]
where the first step for $A^{(9)}$ uses Lemma~\ref{lem:ang_short_square}
with the retained squares, prices and prime bounds of
Lemmas~\ref{lem:ang_outer_products}--\ref{lem:ang_outer_rows}.
For the first bounds on the other means, apply Lemma~\ref{lem:ang_fourth_ratio}
with the products of Lemma~\ref{lem:ang_outer_products} and the costs
of Lemma~\ref{lem:ang_outer_rows}.
The second steps follow by rational arithmetic.
\end{proof}

\subsection{A correction from individual prime lengths}

\begin{definition}[A centered sum at one site]\label{def:ang_mark}
Use the roots of Definition~\ref{def:ext_measure} and the factors of
Definition~\ref{def:ang_coord}. Put $t_j:=t(r_j)$ and
\[
 Z(r_j):=\sum_{p\mid r_j}t(p)^2-t_j^2/2.
\]
Take consecutive intervals $J_l$, open on the left, with endpoints
$(29,63,87,113)/1000$. Put $c:=(1.94,1.65,0.93)$,
$L:=(0.180,0.215,0.232)$, $r:=0.26285$, $w:=0.0006$ and $n:=18$.
Let $R_l$ be the convolution of $\ind_{[L_l,r-nw]}$ with $n$ copies
of the uniform probability density on $[0,w]$. Put
\[
 f:=\sum_{j=1}^{33}\sum_{l=1}^3
 c_l R_l(s)\ind_{J_l}(t_j)Z(r_j)\prod_{k\ne j}P_1(t_k).
\]
\end{definition}

\begin{definition}[A discarded part]\label{def:ang_mark_cut}
Use the discarded set $\mathcal R'$ of the fourth form. Write $D_y$
for the sum of the prime lengths at least $y$ before deletion. Put
\[
 b(y):=\begin{cases}
 0.262938-1.5y&2\eta\le y<0.007,\\
 \max(0.1991,\min(0.272938-1.5y,0.346058-3y))&0.007\le y\le0.049 .
 \end{cases}
\]
On $\mathcal R'$ take $f_0:=f$ if $D_y>b(y)$ for some such $y$.
Set $f_0:=0$ elsewhere. In Definition~\ref{def:ang_fourth} replace
$z$ throughout, including in $P$, by
\[
 z^{\rm m}:=z+(e_1+e_6)D(f)+(e_{11}+e_{12})D(f_0).
\]
Write $w_x^{\rm m}$
for the resulting weight and use the same superscript for its means,
loss and budget.
\end{definition}

\begin{lemma}[Orthogonality and masses]\label{lem:ang_mark_norm}
In the limiting root measure $f$ is orthogonal to every bounded
piecewise continuous function of the site totals. The same holds
for $\mathcal I f$ on the retained sites. In billionths the squared
norms of $f,f_0,\mathcal I f$ and $\ind_{[0.21323964,0.239065]}(s')
\mathcal I f$ are bounded respectively by
\[
 2002,\qquad 0.26,\qquad 960,\qquad 460 .
\]
Here $\mathcal I$ denotes insertion with the norms summed over deletions,
and $s'$ is the retained total.
\end{lemma}
\begin{proof}
At a site of length $t\le0.113<a$ the conditional factorial measures
of distinct prime lengths $v_i$ are
$\ind_{\sum v_i<t}\prod_i\d v_i/v_i$. Indeed select the indicated
entries in Lemma~\ref{lem:ext_split} and sum the remaining lists, whose
density is one through $a$ by Lemma~\ref{lem:ext_mask_coordinate}.
The contribution of lengths below $\epsilon$ to the sum of squares
is at most $\epsilon t$. Different sites separate by
Lemma~\ref{lem:dhl33_bare}. Thus the conditional mean of the sum of
squares is $t^2/2$, and its second moment is
$t^4/4+\int_{u+v<t}uv\d u\d v=t^4/4+t^4/24$ on the positive quadrant.
This gives both orthogonality assertions. Insertion at the marked
site gives zero in the limit and distinct marked sites are orthogonal.

Here are positive sums for the first and last two norms. Use cells
of width $d_0:=10^{-5}$ starting at zero through $r$, indexed from zero.
Let $p,q$ be the cell trapezoidal integrals of $P_1^2,P_1$ respectively.
They are upper bounds since $b_{1\nu}\ge0$ by the angular data.
For each $l$ take $a_j$ to be the integral of
$c_l^2\ind_{J_l}(t)t^4/24$ on cell $j$, and $v_j$ the maximum of
$R_l$ on $[jd_0,(j+33)d_0]$. With discrete convolution, sum over $j,l$
the quantities
\[
 33(p^{*32}*a)_j v_j^2,\qquad
 1056(p^{*31}*a)_j(\sum_k q_k v_{j+k})^2,
\]
extending by zero beyond the grid. The second sum uses the $32$
choices left for the mark and bounds each separate insertion.
For the restricted sum retain indices with $[jd_0,(j+32)d_0]$
meeting the indicated interval. The sums in billionths are below
$2001.12,959.76,459.79$. For evaluating $R_l$ use the difference
of the distribution function
\[
 F(u):=\sum_{k=0}^n(-1)^k\binom nk(u-kw)_+^n/(n!w^n)
\]
at $s-L_l$ and $s-r+nw$, by inclusion and exclusion on the cube.

For $f_0$ use Cauchy--Schwarz with weights $t_j$ and
$|Z(r_j)|\le t_j^2/2$. This leaves a factor $33r$ with one
marked site carrying $c_l^2 t^3/4$ on $J_l$, the factor $R_l^2$
and $32$ sites carrying $P_1^2$. Work in units of $10^{-6}$ for
the following grid endpoints only. Start at $50$, repeatedly replace
$y$ by $\min(7000,2\lceil5y/8\rceil)$ until $7000$, then step by
$1000$ to $49000$. The omitted initial range has $b(y)>r$.
For each cell with endpoints $y,z$ in actual lengths take
$B:=b(z-)$ and test $D_y>B$. These tests cover every failure by
monotonicity. On the first failed cell we also have $D_y\le B_{\rm prev}$
from the preceding cell.

At one site write $u$ for the total below $y$ and $v$ for the rest.
The measure is bounded by $\d u$ times a unit atom at zero and a
density $k_y(v)$ on $v\ge y$ in the second variable.
Indeed by Lemma~\ref{lem:ext_split} sum the convolution powers of
$\ind_{[y,a]}(v)/v$ divided by the factorials. Marking one summand gives
$vk_y(v)\le1+\int_y^{v-y}k_y(t)\d t$, with empty integral zero.
Induction gives $k_y\le1/y$, with bounds $1/v$ up to $2y$ and
$(1+\log(v/y-1))/v$ from $2y$ to $3y$.

Multiply the site integrands by $e^{-Tu}$ and put
$A(T):=\sum_{\mu,\nu}b_{1\mu}b_{1\nu}/(T+\ell_\mu+\ell_\nu)$.
On $y<0.017$ take $T:=\lceil25/(r-B)\rceil$. The total over these
cells is below $0.00017$ billionths by summing
\[
 33(0.263)(0.113)^3(1+0.113/y)e^{T(r-B)}
 (A(T)+1.04/(y(T+13)))^{32}/T .
\]
Here the exponential restores the tilt since $\sum u\le r-B$.
At the mark use $c_l^2/4<1$. Elsewhere use $A(T)$ at zero and
$P_1(v)^2/(T+13)$ on the continuous part by $\ell_\nu>6.5$ and
Lemma~\ref{lem:ang_coord}.

For $y\ge0.017$ take $T:=\lceil15/(r-B)\rceil$ and $d_1:=0.0001$.
Use bins starting at $v_i:=id_1$ through $r$. Set $h_0:=1$ and
$h_i:=0$ for $0<v_i<y$. From $y$ on, use $d_1$ times the three
density bounds above in order of increasing length, using left
endpoints in denominators and right endpoints in logarithms.
Put $a_0:=A(T)$ and $a_i:=h_iP_1(v_i)^2/(T+13)$ for $i>0$.
Let $m_i$ be the supremum of $\sum_l c_l^2\ind_{J_l}(t)t^3/4$
on the open interval $(v_i,v_i+2d_1)$ and put
\[
 q_i:=h_i(1-e^{-Td_1})\sum_{k\ge0}e^{-Tkd_1}m_{i+k}/T,
 \qquad p:=a^{*32}*q .
\]
Indeed these upper sums use one bin each for $v$ and $u$ at the mark.
Set $s_j:=r-nw+0.0002j$ for $0\le j\le54$ and $g_j:=F(r-s_j)^2$.
The total over these cells is below $0.251$ billionths by summing
\[
 33r\sum_{j=1}^{54}(g_{j-1}-g_j)
 \sum_i p_i e^{T(s_j-\max(B,v_i))},
\]
where the inner sum requires $s_j>B$, $v_i<\min(B_{\rm prev},s_j)$ and
$v_i+\lfloor r/y\rfloor d_1>B$. Indeed the differences give an upper
step function for $R_l^2$ using the nested conditions $s\le s_j$.
At most $\lfloor r/y\rfloor$ sites have positive upper lengths, giving
the last restriction and the stated restoration of the tilt.
For reproduction use outward arithmetic at $160$ bits for the input
values and positive sums, evaluating $F$ rationally. This proves the bounds.
\end{proof}

\begin{definition}[A marked site]\label{def:ang_mark_site}
For opposite and marked parameters $z,z'$ in Definition~\ref{def:ang_fourier}
put $g(x):=P_i(x)e^{-zx}$. For probe $v$ of length $u$ let $M_{ilv}$
be the integral over $t\in J_l$ of $e^{-z't}$ times the following
function of $t$. For a hit with interval $(\lambda,u]$ take
\[
 u^{-1}\int_{(\lambda,u]\cap[0,t]}
 (ty-3y^2/2)(g(t-y)-g(t))\d y .
\]
For a divisor probe take $\int_0^\infty K(t,x)g(x)\d x/(1.6u)$,
where $K$ is zero except on the following pieces, ignoring endpoints.
\[
 K(t,x):=\begin{cases}
 (x-u)(u+t-x)&x>u,\quad x-u<t<x,\\
 (x-u)(t-u+x)&0<x<u,\quad u-x<t<u,\\
 u(t-u)+(x-t)^2+(3t-2u)(x-t)&\max(u,x)<t<x+u .
 \end{cases}
\]
\end{definition}

\begin{lemma}[One mixed product]\label{lem:ang_mark_site}
For the cross term of the first ten entries with
$(e_1+e_6)D(f)$ in $M^0$, use zero at an untouched mark and
$M_{ilv}$ at a mark with probe $v$. On erasure the mark must survive.
\end{lemma}
\begin{proof}
Fix the length $t$ on the marked side. The common diagonal exclusion
in Definition~\ref{def:ext_site} has no nontrivial translate here since
$t<a$. Before normalization the divisor kernel is $G_u/2$, where
\[
 G_u g(t):=\int_0^\infty
 (\ind_{|x-t|\le u}+\ind_{x+t\le u})g(x)\d x .
\]
Put $G_u:=0$ for $u\le0$. This kernel also follows by integrating
the two exponentials in Lemma~\ref{lem:ang_sites} before multiplication
by $W(h)$.

Select a prime of length $y$ on the marked side. First keep
$y\ge\epsilon>0$. With $g_y(x):=g(x+y)$ the marked difference for a
divisor probe, before division by $0.8u$, is
\[
 \int_0^t y\{G_u g_y(t-y)+G_{u-y}(g-g_y)(t-y)-G_u g(t)\}\d y .
\]
Indeed without the prime in the probe divisor it must also occur
on the opposite side, by the mean and second moment of $\lambda_{p,j}$.
With it in that divisor the available length is $u-y$ and the two
choices on the opposite side give signs $+,-$ by the hit value $-1$
and the M\"obius sign. The selected prime contributes $\d y/y$ times
$y^2$, and the last term integrates to the centering subtraction.
For explicit evaluation put $G_u(t,x):=\ind_{|x-t|\le u}+\ind_{x+t\le u}$
on the positive quadrant for $u>0$, zero otherwise. Twice the integral
of $y$ times
\[
 G_u(t-y,x-y)+G_{u-y}(t-y,x)-G_{u-y}(t-y,x-y)-G_u(t,x)
\]
from zero to $t$ gives $K(t,x)$ by taking the differences of squares
at the endpoints of the indicated intervals.

For a hit at length $y$ use Definition~\ref{def:dhl33_hit_diff}.
When the marked root does not contain this prime the centered mean is
zero. When it does, the marked multiplier has mean
$y^2+(t-y)^2/2-t^2/2$ and the other side gives $g(t)-g(t-y)$.
This gives the hit formula. The untouched and erased assertions
follow from Lemma~\ref{lem:ang_mark_norm}.

For passage to the limit use Lemmas~\ref{lem:dhl33_hit_limit}
and~\ref{lem:ang_product}. In the selected-prime calculation the
remaining local factors change by $O(1/p)$ upon removal of that prime,
uniformly for the smoothed frequencies there. For fixed $\epsilon$
this is $O(x^{-\epsilon})$ against the logarithmic powers in the proof
of Lemma~\ref{lem:ang_product}. The variable positive part in the probe
is the same one with a translated argument. The extra interval in
$t$ can first be smoothed with arbitrarily small squared error in the
bare root norm by Lemma~\ref{lem:ext_mask_coordinate}. The omitted prime
squares are bounded by $\epsilon t$. Cauchy--Schwarz against the old
entries of bounded second moment permits both limits, also after
insertion by Lemma~\ref{lem:ang_prime_tail}. The resulting integral
has no center contribution from subtracting $\chi_v$.
\end{proof}

\begin{definition}[Mixed series]\label{def:ang_mark_series}
Use $c=5$ in Definition~\ref{def:ang_series}. Sum both orders of
$z,z'=z_+,z_-$ with factor $\sigma_p/2$ and take real parts.
Use $b,X_v$ for the untouched and centered single entries at
$(i,1)$ with parameters $(z,z')$. For a nonempty list
$\ell=(v_1,\ldots,v_m)$ and block $j=0,1$ put
\[
 d_{\ell j}:=\frac{(32)_{m-1}2^{-e_\ell}}{g_m}
 \sum_{k=1}^5 E_{\ell k}(M_{1,5j+k}+M_{6,5j+k}),\qquad
 U_{il\ell}:=b^{33-m}\sum_{a=1}^m M_{ilv_a}\prod_{h\ne a}X_{v_h}.
\]
For $C_D$ use the summand
\[
 33\sum_{i,l,j,\ell} c_l\widehat R_l(z')\widehat R_{ij}(z)d_{\ell j}U_{il\ell},
 \qquad
 \widehat R_l(z'):=\frac{e^{(r-nw)z'}-e^{L_lz'}}{z'}
   (\frac{e^{wz'}-1}{wz'})^n ,
\]
where $R_{ij}$ are the ordinary rows there. For $C_N$ use the erased
rows of Definition~\ref{def:ang_erased_rows}. Replace $U_{il\ell}$ by its
derivative in $b,X_v$ along $(1,h_v)$ as in Lemma~\ref{lem:ang_delete}.
Multiply the summand by
\[
 W_1(z'):=\int_0^Y P_1(t)\rho(t)e^{-z't}\d t .
\]
\end{definition}

\begin{lemma}[Size of the mixed series]\label{lem:ang_mark_series}
The mixed series of Definition~\ref{def:ang_mark_series} converge absolutely.
Their tails are bounded by the five sums below.
\end{lemma}
\begin{proof}
Here are details for reproducing the finite calculation.
On Definition~\ref{def:ang_frequencies} for $Q_5$, combine terms of
the same $|k|$ with $z'=5+\pi\mathrm i k/0.8$, conjugating negative
indices. Omit $W_1$ in this step. For the $399408$ pairs keep each
$l$ separate and sum the resulting moduli before restoring $W_1$.
We have $|W_1|\le\sum_\nu b_{1\nu}/\ell_\nu<0.261$.

Use Lemmas~\ref{lem:ang_siteerrors} and~\ref{lem:ang_finite_transform}.
For the hit difference put $x=t-y$ in the first term and integrate
the second coefficient in $y$. Split the polygons of
Definition~\ref{def:ang_mark_site} at the intersections of their
bounding lines, including the ends of $J_l$. Integrate first in $t$
between affine endpoints and then in $x$. For $P$ polynomial and
exponent $-z$ subtract the upper endpoint value of
\[
 e^{-zx}\sum_{a=0}^{\deg P}P^{(a)}(x)/z^{a+1}
\]
from the lower one. After the first integration the exponents in $x$
have rates $\ell_\nu+z+d z'$ for $d=0,\pm1$, all with real part
above $6.5$. This also allows reuse of the four basis sums.
Use outward arithmetic, increasing precision to enclose each marked
entry within $10^{-19}$ and $\widehat R_l$ within $10^{-24}$ before
binary conversion.

For an error check sum the positive expansions before combining,
replacing factors by moduli and using floors $0.05,0.02,10^{-9},10^{-6}$
on $b,X_v,M_{ilv},\widehat R_{ij}$ respectively. Increase
$|\widehat R_l|$ by $10^{-23}$ and omit $W_1$.
Use pairwise addition with binary64 products and
round the rational coefficients to nearest. Each marked entry costs
at most $1.01\cdot10^{-10}$ times its floored modulus, and the other
site and row errors cost less than $10^{-11}$ in relative units of
the positive expansion, including the last transform by evaluating
it to relative error $10^{-16}$ before conversion. For example, for
at most $320$ lists of length at most eight there are fewer than
$2000$ real roundings on a path through the expanded products
and the addition tree. For arbitrary rational coefficients one may
instead use outward arithmetic throughout.

For the tails, $|M_{ilv}|<0.04$ by the three terms of the divisor
difference and the hit formula. For the former use
$10(26.8)\int_{J_l}t^2\d t/2$, and for the latter
$2(26.8)(0.113)^2|J_l|$. Use the bounds
\[
 \begin{aligned}
 b_p&:=\min(0.987,\max_i|\sum_{\mu,\nu}
 b_{i\mu}b_{1\nu}/(\ell_\mu+\ell_\nu+10+2\mathrm i\beta)|
 +0.016/p+10^{-7}),\\
 x_p&:=\min(5.14,\max(119/p+1.66b_p,227/p))
 \end{aligned}
\]
for $|b|,|X_v|$ at $1\le p<400$. At zero use $0.985536,5.14$.
Indeed the density is at most one and the maximum of
$\int_0^\infty e^{-10t}P_i(t)P_1(t)\d t$ is below $0.969536$
by the double sum of Lemma~\ref{lem:ang_coord}. Starting
from $400$ on use $78/p,249/p$. Indeed Lemmas~\ref{lem:ext_kernel}
and~\ref{lem:ang_coord} give the diagonal bound by subtracting
the unrestricted density. The difference in amplitudes has variation
at most $2e^{-10a}P_i(a)P_1(a)$ since one factor increases from zero
to at most one and the other decreases. Integration by parts gives
the allowance $0.016/p$. Alternatively use $|W(h)|<1.011$ and
$|H|\le1/(2\beta)$ in Lemma~\ref{lem:ang_sites}, with coefficient
sums below $26.8,22.38$ respectively. This gives $78/p$ and, with
the four shifts of the hit and factor at most $11/15$, also $227/p$.

Put $A_i(t):=\sum_\nu|b_{i\nu}|e^{-\lambda_\nu t}$.
The three integrals in the proof of Lemma~\ref{lem:ang_pair_large}
give the uncentered bound
\[
 \frac{1.011}{0.8u\beta}\int_0^u
 (A_i(t)A_1(0)+A_1(t)A_i(0)+A_i(t)A_1(u-t))\d t .
\]
Multiplication by $p$ gives maxima below $119,76,55,43,34,28,22$
in order by integration of exponentials. The uniform bound follows
from Lemmas~\ref{lem:ext_variation}, \ref{lem:dhl33_hit_norm} and
\ref{lem:ang_coord}, including the center at most $1.66$.

Let $g_p$ be the sum for $1\le m\le6$ of
$a_m b_p^{33-m}x_p^{m-1}$, and $h_p$ the sum with each term multiplied
by $(33-m)/b_p+2.5(m-1)/x_p$. Use any
$a_m\ge\max_j m\sum_{|\ell|=m}|d_{\ell j}|$.
Sum $g_p,h_p$ on the five successive ranges starting at
$0$, $100$, $125$, $160$ and $204$.
Use $192$ bits through $399$, then sum inverse powers by the first
term plus the integral.

For each of the first four ranges let $d$ be its exclusive upper
index, $F:=3.9269(2Q_5(p)-d)$ and use respectively
$u:=0.1356,0.376,0.624,0.865$. For $q\ge Q_5(p)$ the box transform
has modulus at most $u$. Use $(1+e^{5w})/(wF)$ on the first three
ranges. On the fourth use the decrease of $\sin x/x$ through $\pi$
from $x=wF/2$, the bound $1/\pi$ thereafter and an extra $e^{5w}-1$
for the real part of the exponent. The square sum norm of
$\widehat R_l$ over both orders for these $q$ is at most
\[
 2e^{5r}u^n\sqrt{2/(2(3.9269)F)}
\]
by integration of the inverse square. For $p\ge204$ use
$\sqrt{0.8}(1.1)$ by Parseval since $e^{5r}\sqrt{r-0.180}<1.1$.
Multiply these bounds by the respective sums of $g_p,h_p$ and by
\[
 3.125(33)(0.04)(\sum_l c_l)\sqrt{0.8}
 \quad\text{times}\quad 45.21,\quad 4.32(0.261)
\]
respectively by Cauchy--Schwarz and Lemma~\ref{lem:ang_radnorm}.
\end{proof}

\begin{lemma}[Translated products]\label{lem:ang_mark_dn}
We have $w_x^{\rm m}\ge0$. For $M^0$ the mixed sums are $C_D,C_N$.
The positive translates of the unscaled squares cost at most $8.47,17.75$ billionths.
\end{lemma}
\begin{proof}
The minimization in Lemma~\ref{lem:ang_fourth_matrix} holds for
every input column. Also $S_*$ vanishes on the changed rows and
columns.

First consider $M^0$. Its single mixed product with the new column
in the translated series of Lemma~\ref{lem:ang_translate} is $C_D$
or $C_N$. Indeed Lemma~\ref{lem:ang_mark_site} requires a probe at
the mark. There are $33$ choices of site and $(32)_{m-1}$ placements
of the others. On erasure the derivative counts precisely the
remaining choices by Lemma~\ref{lem:ang_delete}. Extend the new
erased radial row to negative arguments by the same integral
$\int_0^Y R_l(s+t)P_1(t)\rho(t)\d t$. This gives the factor $W_1$.
In this mixed product the radial supports lie in $[-0.1066,Y]$
and the difference of totals is at most $0.213$. Since
$0.1066+Y+0.213<0.8$, no difference translate occurs. The proof of
Lemma~\ref{lem:ang_translate} applies, with absolute convergence by
Lemma~\ref{lem:ang_mark_series} and zero endpoint mass by the untouched
sites. Positivity on each common translate follows in the same
residue model, first truncating the prime sum as in
Lemma~\ref{lem:ang_mark_site}. For the new square use its bare diagonal.

Use billionths for changes of bounds. The multiplier of the new
square is $M_{11}+2M_{16}+M_{66}<3.829$ in one-based indexing.
Before this multiplier the positive translates cost at most
$8.47,17.75$ for the ordinary and erased squares. Indeed the first
bound follows from
\[
 10^9\frac{33(1.04)^{32}}{e^8-1}
 \sum_l c_l^2\int_{J_l}t^4\d t/24<8.47
\]
by dropping the radial restrictions and using Lemma~\ref{lem:ang_coord}.
For the second multiply the left side by $32(0.261)^2/1.04$ for the
surviving mark and the two insertions. At a mark the computation
of Lemma~\ref{lem:ang_mark_norm} is unchanged, since its length stays
below $a$. At other sites the full diagonal density is at most one.
To bound the changed $M^0$ part above one may keep all common
translates together, by their nonnegativity. The two cross terms
then contribute $2C_D$ or $2C_N$.

It remains to include $V_4$. Use $m:=2002$, $t:=0.26$, $v:=7.820$,
$u:=10.607$ from Lemmas~\ref{lem:ang_mark_norm} and~\ref{lem:ang_fourth_ratio}.
In the ordinary product, $f$ is orthogonal to $\mathbf F,\mathbf G$.
Its remaining linear terms involve only the inner discarded masses.
On the support of $f_0$ we have $(W_V,W_U)=(F_V,F_U)$. The third row
of $V_4$ on $(\mathbf F,\mathbf F)$ has coefficients bounded in
modulus by $109,48$ in $F_V,F_V-F_U$. The two terms involving $V_{11}$
and $V_{13}$ of this matrix in the new square are nonpositive since
$f f_0=f_0^2$. The additional cost is at most
\[
 2(0.444\sqrt{mv}+0.05\sqrt{mu})+
 2\sqrt t(109\sqrt{7.785}+48\sqrt{4.676})+157t<583
\]
by Cauchy--Schwarz and Lemma~\ref{lem:ang_fourth_price}.
On erasure keep discarding the entire quadratic term in the last
two discarded insertions, now with $T_V+f_0$ in place of $T_V$.
The linear price for $f_0$ uses the third row on $\Gamma$ by
Lemmas~\ref{lem:ang_weighted_lift} and~\ref{lem:ang_fourth_proj},
since $f_0$ is supported on the same discarded roots. For the
remaining terms apply Lemmas~\ref{lem:ang_mark_norm} and
\ref{lem:ang_prime_tail}. The cost is below
\[
 \begin{aligned}
 &2\sqrt{33t(219.128)}+0.0047(960)\\
 &\quad+2\sqrt{960}(0.444\sqrt{1.754}(\sqrt{151.419}+\sqrt t)
       +0.05\sqrt{1.607u})<571 .
 \end{aligned}
\]
\end{proof}

\begin{lemma}[Marked prime mean]\label{lem:ang_mark_ratio}
In Definition~\ref{def:ang_mark_cut} we have $A^{\rm m}>0.5590049533$.
\end{lemma}
\begin{proof}
Write $H':=\mathcal I(f-f_0)$. In the prime comparison $V$ becomes
$V+H'$ and $U$ is unchanged. The correction is supported through
$X<3189d$. Outside $\mathcal R'$ all the inner tests apply, hence
the ordinary outer tests and separation from the exceptional outer
sets by Lemmas~\ref{lem:ang_both_support}, \ref{lem:ang_inner_two}
and~\ref{lem:ang_long_inner}. On $\mathcal R'$ a surviving root
satisfies the outer tests directly by Definition~\ref{def:ang_mark_cut},
since removing primes decreases $D_y$ and the total is below $0.262938$.
A designated ordinary outer pair would sum to at least $0.19922$
with smaller length at least $0.19922-a>0.049$. This contradicts
$D_{0.049}\le0.1991$. Thus neither the exceptional terms nor the
exterior charges change.

In billionths the squared norm of $H'$ is at most
$(\sqrt{960}+\sqrt{1.607(0.26)})^2<1001$ by
Lemmas~\ref{lem:ang_mark_norm} and~\ref{lem:ang_prime_tail}.
Replacing $2[U,H']_\pi$ by $2(U,H')_x$ costs less than $0.1$
in these units up to $o(1)$. Indeed in Lemma~\ref{lem:ang_prime_sign}
only the two high ranges need the comparison with $E'_0$. The
$3191$ square bound applies to the high part of $H'$ since the upper
length and ordinary tail bounds used there hold. Use
Lemma~\ref{lem:prime_mean} for the bounded arrays and
Lemma~\ref{lem:pr_shift_replace} with the placements of
Lemma~\ref{lem:ang_long_inner}. The same bounds for $U_h,U^\sharp$
hold since $10.607<34$. Cauchy--Schwarz on $E'_0$ and the ordinary
product gives the cost
\[
 \begin{aligned}
 &2(\sqrt{2.15(0.019146)}+\sqrt{64498(0.0000002144)})
     \sqrt{8899(1001)10^{-9}}\\
 &\qquad+2(2.15)\sqrt{0.019146(1001)10^{-9}}<0.1 .
 \end{aligned}
\]

Use the same test $(L_0+\mathscr T)\Gamma$ as in
Lemma~\ref{lem:ang_fourth_ratio}, with $\mathscr T$ the indicator
of Lemma~\ref{lem:ang_fourth_grid}. In the completion of
Lemma~\ref{lem:ang_clear_pair} the other column $\bar\Gamma$
increases by $e_1\mathcal I f+e_3\mathcal I f_0$ in four coordinates.
The unrestricted partner comparison of Lemma~\ref{lem:ang_sum_level}
still applies. We have $\mathscr T\mathcal I f_0=0$ by the insertion
tests in Lemma~\ref{lem:ang_fourth_grid}, and the pairing of
$\mathcal I f$ with $L_0\Gamma$ vanishes in the limit by
Lemma~\ref{lem:ang_mark_norm}. For the other pairing with
$\mathcal I f$ use $0<(C_4)_{11}<0.004$ by rational substitution
in Lemma~\ref{lem:ang_fourth_matrix}. With $\epsilon:=0.0046$
the loss from the additional retained square is at most
$\epsilon(88621.16)+0.004(460)/\epsilon$ in billionths, by keeping
$1-\epsilon$ of that square and completing the remainder.

Finally $(\widetilde U,\mathcal I f)_x=o(1)$.
Combining $-(\widetilde U,\mathcal I f_0)_x$ with the third row of
the short test gives the negative pairing with $R_V$ of
Definition~\ref{def:ang_switch} for $V_4$, after extracting
$2\alpha_4$. Indeed $C_V$ vanishes through $X$. Apply
Lemma~\ref{lem:ang_weighted_lift} to $f_0$ with the inner part of
Lemma~\ref{lem:ang_fourth_proj}. Bound the remaining pairing of
$\widetilde U-U$ with $H'$ by Cauchy--Schwarz.
Using $\alpha_4<1$ the whole cost in billionths is below
\[
 \begin{aligned}
 &0.1+\epsilon(88621.16)+0.004(460)/\epsilon\\
 &\quad+2\sqrt{33(0.26)(34.963)}
       +2\sqrt{1.607(10.607)(1001)}<1104 .
 \end{aligned}
\]
Subtracting this allowance in Lemma~\ref{lem:ang_fourth_ratio}
gives the asserted prime estimate.
\end{proof}

\begin{lemma}[The marked column with both radial changes]\label{lem:ang_mark_outer}
Applying Definition~\ref{def:ang_mark_cut} to the column of
Definition~\ref{def:ang_outer_radial} gives $A^{\rm m9}>0.5590618883$
for the resulting prime mean.
\end{lemma}
\begin{proof}
The first ten entries before marking are unchanged, so the same
mixed series and translates apply in Lemma~\ref{lem:ang_mark_dn}.
The new unmasked rows are still functions of the site totals.
The discarded set, the functions on it through $X$ and the four
mass bounds are unchanged by Lemma~\ref{lem:ang_outer_rows}.

In Lemma~\ref{lem:ang_mark_ratio} the tail comparison still holds by
Lemma~\ref{lem:ang_outer_rows}. Use the new inner projection there
and the second retained square of Lemma~\ref{lem:ang_outer_products}.
With $\epsilon:=0.0046$ the prime cost in billionths is at most
\[
 \begin{aligned}
 &0.1+\epsilon(89334.44)+0.004(460)/\epsilon\\
 &\quad+2\sqrt{33(0.26)(33.623)}
       +2\sqrt{1.607(10.607)(1001)}<1107 .
 \end{aligned}
\]
Substitution in Lemma~\ref{lem:ang_outer_result} gives the bound.
\end{proof}

\subsection{Two outer lengths and a centered sum}

\begin{definition}[A further allowance for two lengths]\label{def:ang_room_pair}
Keep Definition~\ref{def:ang_outer_radial}. In the finer outer test on
$(X,Y]$ and the outer test at all retained totals take for $y\ge0.007$
the maximum of the previous bound and $0.220875$ when exactly two
lengths $u\ge v$ reach $0.03$ and
\[
 u\le0.121375,\qquad v\le0.0995 .
\]
Include a retained root requiring this increase in $V_b$ above total
$0.23698$. Assign its exterior interval $r$ to $\max(3460,r)$, as in
Definition~\ref{def:ang_both}. For the signed and rectangular comparisons
include in $U_b$ above total $0.2133$ also those roots with two lengths
both above $0.0815$ of sum above $0.1755$. Keep the remaining assignments
and tests. Write $(10)$ on the weight, means, loss and budget.
\end{definition}

\begin{lemma}[Placements with two outer lengths]\label{lem:ang_room_tests}
The signed and rectangular comparisons of Lemma~\ref{lem:ang_both_tests}
apply to Definition~\ref{def:ang_room_pair}.
\end{lemma}
\begin{proof}
Below $0.03$ the ordinary threshold at $0.03$ already exceeds
$0.220875$. At and above this cutoff, removing a member of the pair
leaves at most $0.121375$. Otherwise the pair remains. This proves
support at every deletion. On a retained root needing the change put
$S:=u+v$. A violation requires $S>0.2$, hence $v>0.078625$.
Definition~\ref{def:ang_wide} then gives $0.2155<S\le0.220875$.
The inner test fails at the violating cutoff. The new inner flag
changes no inner test and therefore preserves separation by
Lemmas~\ref{lem:ang_both_support} and~\ref{lem:ang_long_inner}.

On mixed pairs above total $0.4999$ with the new outer root the inner
parent is nonexceptional, since $0.4999-X>0.23698$ and
$0.4999-Y=0.2133$. Take initial cutoff $0.04$. Below $0.03$ use the
previous insertion bounds. For $0.03\le y<0.04$ we have
\[
 L(y)+2y\le\max(0.1975+S+2y,0.25292+S+y/2)\le0.498375,
\]
where the first step uses the nonexceptional inner test and the second
uses $S\le0.220875$ and $y<0.04$. This suffices also for insertion
in the second lift.

Give common primes to the outer parent. At cutoff $0.04$ the inner
sum $I$ is at most $0.1975$ and its second largest length, when present,
is at most $0.08161$ by Definition~\ref{def:ang_final_pairs}.
In the mixed placements of Lemma~\ref{lem:ang_wide_tests} we have
\[
 d_1\ge0.297110,\qquad d_2\ge0.10344,\qquad d_2+d_3>0.1975.
\]
With at most one inner length put $v$ in part two, leaving at most
$0.121375+0.14825$ in part one. Otherwise write $q$ for the smallest
inner length. If $q\le d_3$, put $q$ in part three and $v$ in part
two, leaving at most $0.121375+0.1975-0.04$ in part one.
Suppose $q>d_3$. With at least three inner lengths put all but $q$
in part two since $I-q<d_2$. The remaining sum is at most
$0.220875+0.1975/3$.

With two inner lengths and $I\le0.1755$ put $v$ in part two since
$I+u\le0.296875$. Otherwise $q\le0.0815$ by the new inner flag.
Put $u$ in part two, leaving $I+v\le0.297$. For $\gamma\ge0.424$
we have $d_2\ge0.424-0.3021-10\eta>0.121375$ by
Definitions~\ref{def:dist_cap} and~\ref{def:pr_short_cap}.
For $\gamma<0.424$, the inequality $d_3<q\le0.0815$ implies
$\gamma>0.4185$. In this mixed case use the second lift with
$d_1:=0.297110$, giving $d_2>0.4185-0.297110-\eta/4>0.121375$.
These placements precede removal of absent primes.

In this last case take $T':=\max(T,(\gamma+1.702490)/4)$ in the
proof of Lemma~\ref{lem:pr_short_bilinear}. The size bound persists since
$T'\ge T$. Use the added primes of Lemma~\ref{lem:pr_short_pack} at level
$T'+\eta/8$. The grouped tests use $\gamma\ge4T-1.702880$ by
Lemmas~\ref{lem:ang_final_range}, \ref{lem:ang_joint_charge}
and~\ref{lem:ang_single_list}, including the loss of $\eta$ at
$4T-1.702879$. Thus in the notation of Lemma~\ref{lem:apply_margin}
put $A:=T'/\eta$. We have
\[
 530247\le A\le531723,\quad
 297108\le D\le297110,\quad -390\le Z\le0 .
\]
Since $\theta-d_4=0.49999975$ the greedy filling in
Lemma~\ref{lem:pr_short_pack} gives the same ranges of $B,C,E$.
Use the eighth moment of
Lemma~\ref{lem:ang_cap_bilinear}. Substituting both endpoints of each
interval gives the five minima in the order of
Lemma~\ref{lem:ang_final_range}, in units of $\eta$,
\[
 3/4,\qquad1160625/32,\qquad4419/128,\qquad
 9416237499/400000,\qquad335893/96.
\]
Also $0.418<\sigma<0.425$, $h<0.064$, $2\theta-\sigma<0.643$
and $l>0.151$. In particular $h<\gamma$ and
$\sigma+\xi<1/2-0.97\eta$. The proof of Lemma~\ref{lem:apply_save}
therefore applies with that moment as in Lemma~\ref{lem:ang_final_range}.

For the smooth means and divisor mesh use the bounds of
Lemma~\ref{lem:ang_both_tests} below $0.03$ and
$2(0.231875)+0.049<0.52005$ from $0.03$ to $0.049$.
With one inner parent use
$0.202625+0.220875+0.0965=0.52$ from $0.049$ through $0.0965$,
and $0.1975+0.220875+0.0995<0.52005$ through $0.0995$.
Indeed an inner increase above $0.202625$ requires the smallest
length reaching $0.03$ to be below $0.0485$. All increases above
$0.1975$ require this length to be below $0.0965$ by
Definitions~\ref{def:ang_both}, \ref{def:ang_inner_two}
and~\ref{def:ang_long_inner}. Losing it leaves at most $0.207875-0.03$.
Above $0.0995$ the new pair contributes at most one length, so
$0.2+2(0.14825)<0.52005$ suffices.

For two outer parents the older increases above $0.2155$ have lost
their smallest length by $0.049$. Use $2(0.220875)+0.103375<0.548252$
through $0.103375$, and above this each parent contributes at most
one length. This gives the checks in Lemmas~\ref{lem:prime_marks}
and~\ref{lem:ang_exceptional_gram}. For Lemma~\ref{lem:prime_new_means}
use $2(0.220875)+0.084<6382d$ through $0.084$. When $\theta\le0.546$
the available lengths through this cutoff have sum at least
$\theta-0.44175>2\theta-1+18\eta$, sufficient for the required interval.
At larger $\theta$ insert all lengths using $2(0.220875)+0.103375<0.546$.
This includes the square at index $3191$.

For exterior products only omitted centers remain against the new
assignment by Lemma~\ref{lem:ang_both_tests}. Take cutoff $0.04$.
Put $u$ in part two and the remaining lengths in part one. Indeed
\[
 u<0.17825<d_2,\qquad I+v\le0.297<0.300020,\qquad I+S<d_1+d_2.
\]
The proof of Lemma~\ref{lem:pr_outer_groups} with the preceding insertion
bounds now gives the placements of Lemmas~\ref{lem:dhl33_late_pair}
and~\ref{lem:ang_term_place}.
\end{proof}

\begin{lemma}[Transfer of the further pairs]\label{lem:ang_room_cost}
In Lemma~\ref{lem:ang_fourth_price} for Definition~\ref{def:ang_room_pair}
one may take $x:=(7.785,10.591,4.676,140.934)^\top$ and bound the
fee before the saving of Lemma~\ref{lem:ang_single_price} by
$1799.56$ billionths.
\end{lemma}
\begin{proof}
Use the ordered pair assignments of Lemma~\ref{lem:ang_wide_cost} with
\[
 1725\le m\le1767,\quad h+j=m,\quad
 \max(h,j)\le971,\quad \min(h,j)\le796 .
\]
Both bins exceed $753$. Thus the pair cancels in the difference
of Lemma~\ref{lem:ang_variable_transfer}, whose raised minimum bin
is at most $345$. At a first failure no third length reaches $0.03$
since $1725+240>1865$ exceeds even the largest raised threshold
there. The floor now covers the pair. Conversely a full root
requiring this increase has mark above $1724$ by the previous
pair floor. The two individual bounds give the remaining bin
restrictions. A deletion producing a new retained exception must
also come from these assignments. Indeed the pair survives and a
third length reaching $0.03$ would violate the full test there.
Losing a member of the pair leaves at most
$Y-0.094125<0.19922$ so gives no outer exception. Other cyclic
translates contribute nonnegative squares as in
Lemma~\ref{lem:ang_variable_transfer}.

Subtract the assignments from the failure series and add them to
the exceptional series. There are $1892$ ordered pairs since the
count at $m$ is $2(1768-m)$. Use the factor $1/2$ and multiplicities
$33,1056$ for one and two sites respectively. With $|p|\le256$,
the same cells and full panels of Lemma~\ref{lem:ang_separate}, the
absolute coefficient sum per entry of the transfer is below $0.000284$.
The tail bounds apply since these assignments are subfamilies of
the original marks, and the panel bounds in Lemma~\ref{lem:ang_both_cost}
remain below one with this addition. In billionths the panel sum is
between $2.23504$ and $2.23505$. Subtracting before rounding gives
less than $140.933$ for failures. Add $0.001$ by
Lemma~\ref{lem:ang_fourth_price}.

The inner support is unchanged. The additional flag requires both
bins to be at least $653$, already counted in Lemma~\ref{lem:ang_final_mass}
through $m=1580$. Higher marks are covered by
Lemma~\ref{lem:ang_inner_two_mass}. A contributing deletion losing
either member would leave at most $0.207875-0.0815<0.16322$ at
$0.03$, excluding every inner exceptional class. Thus the previous
deletion count and common length bound still apply.

For the joint reciprocal estimate of Lemma~\ref{lem:ang_inner_two_cost}
keep the weights of both families. The added full outer roots have
common length above $(1725-2)/8000>0.215$ and at most $32$ contributing
deletions. The weighted outer sum is below $1128.419$, giving
$1131.813$ after adding $0.0061$, multiplying by $1.00300225$ and
rounding up. For the additional exterior charge use $G_j^{\rm h}$ of
Lemma~\ref{lem:ang_both_cost} with $0.215$ in place of $0.227$ on
this transfer only. The same assignment permits the same reciprocal
estimate, including the earlier assignments after deletion.
The maximum is below $0.09$ and the weighted sum below $0.105$.
This gives $0.107$ after the allowances. With $g:=2.871+0.107$ and
$H:=1.469+10^{-9}\sqrt{64498\cdot8899}$ the fee is bounded by
\[
 11.87+32g+2H\sqrt{279.513}\sqrt{1131.813+32(0.58)g}<1799.56,
\]
where the bound uses Lemmas~\ref{lem:ang_room_tests}
and~\ref{lem:ang_fourth_price} in the joint estimate and the
inequality follows by rounding roots up to multiples of $10^{-19}$.
\end{proof}

\begin{lemma}[Comparison with the further pairs]\label{lem:ang_room_ratio}
In Definition~\ref{def:ang_room_pair}, $A^{(10)}>0.5590630272$, $D^{(10)}<D_0-0.006743498306$ and $N^{(10)}>N_0-0.006715215751$.
\end{lemma}
\begin{proof}
The full discarded set only shrinks. Thus the positive projection
bounds of Lemma~\ref{lem:ang_outer_rows} and the annihilation of
$\Delta$ in Lemma~\ref{lem:ang_fourth_grid} persist. The unrestricted
rows, both retained squares and the prices of the
unrestricted comparison in Lemma~\ref{lem:ang_outer_transfer} are
unchanged. Nonnegativity follows from the same minimization.

Use billionths. The ordinary discarded charge is bounded by
\[
 (107.86235,204.99885,47.65530,155.51702)x<25151.324,
\]
where the row is from Lemma~\ref{lem:ang_outer_rows} and the inequality
uses Lemma~\ref{lem:ang_room_cost}. In the order of
Lemma~\ref{lem:ang_fourth_ratio} the inner, outer and unsplit bounds
for $v_*$ followed by the bounds for $u_*,m_0,n_0$ become
\[
 7.820,\quad141.389,\quad149.177,\quad10.607,\quad4.691,\quad141.358 .
\]
These use the same rows on $x$, including $1.00300225(140.934+0.031)$
for the outer part. Replacing $143.599$ by $141.358$ in the quadratic
cost gives less than $78.449$. For $P_4,E_4$ use the projection bounds
$(33.623,1192.502,255.213,223.428,65.342)$ of
Lemma~\ref{lem:ang_outer_rows}. Rounding roots up as before gives
$P_4<5580.153$ including the quadratic cost and $E_4<2399.991$.

Put $Q:=0.56445318101-0.00000179956+0.00000035115$. We obtain
\[
 \begin{aligned}
 A^{(10)}&>\alpha_4(Q-0.000005580153)-\beta_4\,0.66483531572\\
 &\qquad+0.00088997440+0.00008933444>0.5590630272,\\
 N^{(10)}&>N_0-0.00671281576-0.000002399991=N_0-0.006715215751,\\
 D^{(10)}&<D_0-0.00676864963+0.000025151324=D_0-0.006743498306,
 \end{aligned}
\]
where the first steps use the comparison of Lemma~\ref{lem:ang_outer_result}
with the new fee and the three charges just computed, and the second
steps follow by rational arithmetic.
\end{proof}

\begin{lemma}[Pairing on the omitted part of an interval]\label{lem:ang_room_interval}
Use the unmarked $\Gamma$ for Definition~\ref{def:ang_room_pair},
$\mathscr T$ of Lemma~\ref{lem:ang_fourth_grid} and $f$ of
Definition~\ref{def:ang_mark}. Then
\[
 2\limsup_x |(e_1\mathcal I f,\mathscr T\Gamma)_{x,C_4}|
 \le 2\cdot10^{-9}\sqrt{0.004(460)(90972.531-89334.44)} .
\]
\end{lemma}
\begin{proof}
Put $J:=\ind_{[0.21323964,0.239065]}(s')$ at retained total $s'$.
The indicator $\mathscr T$ is bounded by $J$ by
Definition~\ref{def:ang_sum_test}. The limiting entries of $J\Gamma$
are functions of the retained site totals. Thus
$(e_1\mathcal I f,J\Gamma)_{x,C_4}=o(1)$ by
Lemma~\ref{lem:ang_mark_norm}. It suffices to pair with
$(J-\mathscr T)\Gamma$.

The interval for $J$ lies in $[2587d,0.2391218]$, panels $2725$
through $3050$ inclusive in Lemma~\ref{lem:ang_outer_products}.
On these panels the inserted Gram matrix with the downward rounding
of Lemma~\ref{lem:ang_short_products} has upper triangle
\[
 \begin{pmatrix}
 83630013425257&84263720044015&48926280155&10394183666\\
 &85333794080454&49772794575&11448375191\\
 &&34404612&8029437\\
 &&&3735692
 \end{pmatrix}.
\]
The contraction with $C_4$ in billionths is below $90972.529856$
before the allowance $1064\cdot10^{-6}$ in these units.
Since $C_4$ is positive definite by Lemma~\ref{lem:ang_fourth_matrix},
restriction to $J$ can only decrease the result. Hence
\[
 \begin{aligned}
 &\limsup_x ((J-\mathscr T)\Gamma,(J-\mathscr T)\Gamma)_{x,C_4}\\
 &\quad\le\limsup_x (J\Gamma,J\Gamma)_{x,C_4}
 -\liminf_x (\mathscr T\Gamma,\mathscr T\Gamma)_{x,C_4}\\
 &\quad<10^{-9}(90972.531-89334.44),
 \end{aligned}
\]
where the first step separates disjoint supports and the second
uses the upper sum and Lemma~\ref{lem:ang_outer_products}. Apply
Cauchy--Schwarz with $Je_1\mathcal I f$, using $(C_4)_{11}<0.004$
and the restricted norm bound of Lemma~\ref{lem:ang_mark_norm}.
\end{proof}

\begin{definition}[A scaled centered sum]\label{def:ang_room_mark}
Use Definition~\ref{def:ang_room_pair} with $f,f_0$ as in
Definitions~\ref{def:ang_mark} and~\ref{def:ang_mark_cut}.
Put $\lambda:=1.074$ and replace $z$ throughout, including in $P$, by
\[
 z^{(11)}:=z+\lambda((e_1+e_6)D(f)+(e_{11}+e_{12})D(f_0)).
\]
Use superscript $(11)$ on the weight and its means.
\end{definition}

\begin{lemma}[Comparison with the scaled sum]\label{lem:ang_room_combined}
For every fixed admissible $33$-tuple the weight $w_x^{(11)}$ of
Definition~\ref{def:ang_room_mark} satisfies $A^{(11)}>0.5590625921$.
\end{lemma}
\begin{proof}
The minimization in Lemma~\ref{lem:ang_mark_dn} proves nonnegativity
for every multiplier.
The mark vanishes above $0.26285<X$, so its discarded part is
unchanged. The first ten entries before marking are unchanged, and
therefore the mixed series and translates are the same as in
Lemma~\ref{lem:ang_mark_dn}. The full radial rows remain functions
of the site totals. On the support of $f_0$ both discarded rows
still equal the corresponding entries of $\mathbf F$.

Measure changes in billionths. Put
\[
 (m,t,v,u):=(2002,0.26,7.820,10.607),\qquad
 (c,b,w,y):=(0.444,0.05,1.754,1.607).
\]
Set
\[
 \begin{aligned}
 d_1&:=2(c\sqrt{mv}+b\sqrt{mu})+2\sqrt t(109\sqrt{7.785}+48\sqrt{4.676}),\\
 d_2&:=3.829(m+8.47)+157t.
 \end{aligned}
\]
In billionths, add
$2\lambda 10^9 C_D+d_1\lambda+d_2\lambda^2$
to the ordinary estimate with $S^D$ in place of $D_0$ in
Lemma~\ref{lem:ang_room_ratio}. Here $d_1$ bounds the two ordinary
pairings of Lemma~\ref{lem:ang_mark_dn}. The quadratic term uses the bare
square and its translates together with the $f_0$ square, since
$f f_0=f_0^2$. Here and below the numerical inequalities round roots
up to multiples of $10^{-19}$.

For the $V_4$ contribution on erasure put
\[
 \begin{aligned}
 n_1&:=2\sqrt{33t(223.428)}
 &\qquad+2\sqrt{960}(c\sqrt{w(149.177)}+b\sqrt{yu}),\\
 n_2&:=0.0047(960)+2\sqrt{960}c\sqrt{wt}.
 \end{aligned}
\]
This part decreases by at most $n_1\lambda+n_2\lambda^2$.
The pairing with $f_0$ uses
the fourth projection of Lemma~\ref{lem:ang_outer_rows}. The other
linear terms use the unsplit bounds $149.177,u$ of
Lemma~\ref{lem:ang_room_ratio}. Keep discarding the nonnegative
quadratic term in the last two discarded insertions with
$T_V+\lambda f_0$ in place of $T_V$. This leaves in $n_2$ the charge
on the inserted mark and its pairing with the inserted discarded mark.

In the prime comparison add $\lambda H'$ to $V$, with
$H':=\mathcal I(f-f_0)$. By the support argument of
Lemma~\ref{lem:ang_mark_ratio} this uses only ordinary outer roots
through $X$. The additional outer class needs sum above $0.2155$,
so does not change this assertion. Lemma~\ref{lem:ang_room_tests}
includes the enlarged inner exceptional set. Keep the unmarked test
$(L_0+\mathscr T)\Gamma$ in the completion of
Lemma~\ref{lem:ang_clear_pair}. The change is then linear and
$\mathscr T\mathcal I f_0=0$ as in Lemma~\ref{lem:ang_mark_ratio}.
The lower bound decreases by at most
\[
 \begin{aligned}
 \lambda[&0.1+2\sqrt{0.004(460)(90972.531-89334.44)}\\
 &+2\sqrt{33t(33.623)}+2\sqrt{yu(1001)}]<435.097,
 \end{aligned}
\]
where the four terms are respectively the prime replacement of
Lemma~\ref{lem:ang_mark_ratio}, the pairing of
Lemma~\ref{lem:ang_room_interval}, the first projection of
Lemma~\ref{lem:ang_outer_rows} applied to $f_0$ and the pairing
of $\widetilde U-U$ with $H'$ using its squared norm bound $1001$.

Subtract this prime cost from the first bound in Lemma~\ref{lem:ang_room_ratio}.
\end{proof}

\begin{lemma}[Tilted translates]\label{lem:ang_tilted}
For Definition~\ref{def:ang_room_mark} the positive translates
of the two unscaled squares before multiplication cost at most
$0.268,0.738$ billionths, respectively.
\end{lemma}
\begin{proof}
Use billionths. First, in Lemma~\ref{lem:ang_mark_norm} take
$d_0:=0.000002$ in the first positive sum only. The three parts
of the ordinary square are below $621.941,915.126,448.934$
respectively. Thus we can take $m:=1986.01$. For reproduction
round the input masses and each convolution coefficient up to a
multiple of $10^{-23}$, forming the power by five squarings and
using the same rational maxima.

For the erased transform in Definition~\ref{def:ang_mark_series} put
$g(t):=e^{-5t}P_1(t)\rho(t)$ on $[0,Y]$. In $W_1$ replace $g$ by
its midpoint values on cells of width $0.00002$. Integrate
$e^{-\pi\mathrm i kt/0.8}$ exactly on each cell, using the width
at $k=0$. The function $g$ decreases from below $26.8$ by
Lemma~\ref{lem:ang_coord}, so the error per transform is at most
$0.00001(26.8)$ by summing the half widths times the oscillations.
Hence we may use $0.000268+10^{-12}$ times the grouped modulus
sum of Lemma~\ref{lem:ang_mark_series} when the cell transforms are
evaluated to absolute error below $10^{-12}$.

For the positive translates in Lemma~\ref{lem:ang_mark_dn} put
\[
 \begin{aligned}
 K&:=\int_0^\infty e^{8t}P_1(t)^2\d t<1.175646,\\
 J&:=\int_0^Y e^{4t}P_1(t)\d t<0.318553,\\
 H&:=10^9\sum_l c_l^2 e^{8(\sup J_l-L_l)}
       \int_{J_l}t^4\d t/24<81.871 .
 \end{aligned}
\]
For $K$ use the double sum of Lemma~\ref{lem:ang_coord} with $c=-4$,
valid since $\ell_\nu>6.5$. For $J$ sum
$b_{1\nu}(1-e^{-(\ell_\nu-4)Y})/(\ell_\nu-4)$ at the same precision.
For $H$ substitute the three intervals of Definition~\ref{def:ang_mark}.
At translate $j\ge1$ use
$R_l(s-0.8j)\le e^{4(s-0.8j-L_l)}$. Squaring and including the
damping gives $e^{-14.4j}$ times the tilted integrand. At the mark
use the conditional variance as before. The other sites have density
at most one. On erasure the mark must survive, leaving $32$ choices
per deletion and two integrals bounded by $J$. Hence the ordinary
and erased translated squares before the multiplier are bounded by
\[
 \frac{33HK^{32}}{e^{14.4}-1}<0.268,\qquad
 \frac{33\cdot32HJ^2K^{31}}{e^{14.4}-1}<0.738 .
\]

\end{proof}

\subsection{Exterior omissions and the inserted sum}

\begin{lemma}[A cutoff for each omission]\label{lem:ang_exterior_omit}
In the comparison for Definition~\ref{def:ang_room_pair} one may use
$443.519$ in place of $1192.502$ for the second part of the first
prime projection in billionths. In particular $A^{(10)}>0.5590648583$.
\end{lemma}
\begin{proof}
Write $s$ for the retained total. At $s>3190d$ all full totals are
above $X$ and the inserted length is at most $Y-s<0.024$. The choices
of the outer floor are common to all insertions since they depend only
on lengths reaching $0.026$, including the gap test of
Definition~\ref{def:ang_both}. We have $U=\widetilde U=L_0=0$.
With $p:=C_V^{\rm j}$ the contribution to the difference of the
unrestricted and restricted charged forms in
Lemma~\ref{lem:ang_exclusion} is therefore
\[
 p(V^2-\widetilde V^2).
\]
If the retained list alone fails a finer rounded test, insertion
cannot restore it. Then $V=0$, so the contribution is nonpositive by
Lemma~\ref{lem:ang_joint_charge}. Omit it before expanding the
difference. The previous positive upper bound for the quadratic
price term on this range still applies.

On the remaining exterior roots a finer rounded failure at $y'_h$
requires an inserted prime of length at least $y'_h$. For the index
$j$ of the first coarse failure we have
\[
 y_j\le y'_h\le Y-s,
\]
where the first step uses coarse failure in the interval containing
$y'_h$ by Lemma~\ref{lem:ang_weighted_lift} and the second uses the
inserted prime. In that lemma for this pairing use the original
weights on full roots failing the finer rounded test and unit weights
on the other full roots. Their sum is at most $33$ in either case.
The latter roots contribute only on low failure and are covered by
Lemma~\ref{lem:ang_low_proj} with unit weights.

In $K_{32,Y}$ of Lemma~\ref{lem:ang_rounded_lift}, for this exterior
part of row one alone, retain index $j$ of Definition~\ref{def:dhl33_mark_sum}
only through $s=d\lceil(Y-y_j)/d\rceil$. Thus for $j=0,\ldots,11$
the final interval indices are
\[
 3393,3374,3356,3338,3320,3302,3283,3265,3247,3229,3211,3192 .
\]
No larger $j$ contributes. The cutoffs are panel boundaries.
Use the degree twelve window and frequencies of
Lemma~\ref{lem:ang_third_proj}, summing over the indicated indices
before collecting the coefficients. For every resulting partial
series the sum of absolute coefficients per entry is below $0.000020$
counting both signs.
The absolute tail estimate of Lemma~\ref{lem:ang_projection} still
applies since it sums the bounds separately over $j$.

In billionths the same panel calculation as in
Lemma~\ref{lem:ang_outer_rows} gives less than $0.038$ on this
exterior range with row $-C_V\widetilde V$ bounding the price
in modulus. For the outer full range at retained totals from $2587d$
through $3190d$ the unchanged sum is below $367.654265$. Thus
\[
 \begin{aligned}
 367.654265+0.038+0.100&<367.793,\\
 (74.082+0.152)/\alpha_4^2+367.793+0.725&<443.519,
 \end{aligned}
\]
where the first line combines the two sums and the integration
allowance, and the second includes the short projection and the
full low and error allowances of Lemma~\ref{lem:ang_outer_rows}.

Substitution in $P_4$ of Lemma~\ref{lem:ang_room_ratio} gives
$P_4<3739.591$ with the quadratic term included. Replacing only
$0.000005580153$ by $0.000003739591$ there gives the stated prime
bound.
\end{proof}

\begin{lemma}[Inserted and translated masses]\label{lem:ang_omit_norms}
In billionths the squared norms of $f,\mathcal I f,J\mathcal I f$
with $J$ of Lemma~\ref{lem:ang_room_interval} are bounded by
$1984.135,948.937,450.281$, respectively. The positive translates
of the ordinary and erased squares before the multiplier in
Lemma~\ref{lem:ang_mark_dn} cost at most $0.245,0.156$, respectively.
\end{lemma}
\begin{proof}
Take $d_0:=10^{-6}$ in the first three convolution sums of
Lemma~\ref{lem:ang_mark_norm}, keeping $0\le j<262850$. For the
restricted sum use $j\le239065$ and $j+32\ge213240$.
In the order of the three norms the sums over $J_1,J_2,J_3$ are
bounded row by row by
\[
 \begin{pmatrix}
 621.66571&393.31095&126.50555\\
 914.30163&413.43987&268.84812\\
 448.16676&142.18538&54.92666
 \end{pmatrix}.
\]
Use outward arithmetic at $166$ bits for the positive sums. At grid
points form each exponential by powers of $e^{-\ell_\nu d_0}$.
Use the distribution function of Lemma~\ref{lem:ang_mark_norm}
on the rising part and its reflection on the falling part. In each
convolution retain degrees below $262850$, reversing $v$ before
convolving with $q$ and reversing the result for the insertion.
Summing columns gives the bounds.

In the proof of Lemma~\ref{lem:ang_tilted} put $T:=8.25$ and take
\[
 \begin{aligned}
 K&:=\int_0^\infty e^{Tt}P_1(t)^2\d t,\\
 J_l'&:=\int_0^{r-L_l}e^{Tt/2}P_1(t)\d t,\\
 H_l&:=10^9 c_l^2\int_{J_l}e^{T(t-L_l)}t^4\d t/24.
 \end{aligned}
\]
At translate $j\ge1$ the factor $R_l(s-0.8j)$ is bounded by
$e^{T(s-0.8j-L_l)/2}$ on its support. For fixed retained total each
of the two insertion integrals uses an interval of length at most
$r-L_l$. The tilted integrand without the density is decreasing
since $b_{1\nu}\ge0$ and $\ell_\nu>T/2$. Moving the interval to
zero therefore gives $J_l'$ as an upper bound. Keep the tilt inside
the integral at the marked site. The other sites still cost at most
$K$ each. The bounds for the translated squares are thus
\[
 \frac{33K^{32}\sum_l H_l}{e^{8+0.8T}-1}<0.245,\qquad
 \frac{1056K^{31}\sum_l H_l(J_l')^2}{e^{8+0.8T}-1}<0.156,
\]
where the denominators sum the damped translates and the factors
count the marked site and, for erasure, the omitted site.
For the comparisons integrate the exponentials as in
Lemma~\ref{lem:ang_tilted}, with $-T/2$ in place of $-4$ in the
double sum. At $192$ bits this gives $K<1.183902$ and componentwise
upper bounds
\[
 (0.196569,0.157633,0.132495),\qquad
 (10.72220,29.16369,33.25885)
\]
for $J_l'$ and $H_l$, respectively.
\end{proof}

\begin{lemma}[Comparison after restricting the omissions]\label{lem:ang_omit_ratio}
Taking $\lambda:=1.103$ and superscript $(13)$ in
Definition~\ref{def:ang_room_mark} gives $A^{(13)}>0.5590644819$.
\end{lemma}
\begin{proof}
Use billionths. For any bounded profile through full total $E=X,Y$
the multiplier on the full squared norm for insertion can be taken
as $(33E/32)\log 33$ by the first proof in Lemma~\ref{lem:ang_insert_two},
replacing $X$ throughout by $E$. Indeed the sum of weights is
$33E/32+33\epsilon$ and the reciprocal integral is unchanged.
Thus take $y:=0.948$ through $X$ and $w:=1.034$ through $Y$, since
$\log 33<3.497$.

Use $t:=0.26$, $u:=10.607$ of Lemma~\ref{lem:ang_room_combined} and
$h:=948.937$, $j:=450.281$ of Lemma~\ref{lem:ang_omit_norms}.
The squared norm of $H'$ is at most
$(\sqrt h+\sqrt{yt})^2<980$ by the triangle inequality.

For the prime mean start at Lemma~\ref{lem:ang_exterior_omit}. Its exterior restriction
is unchanged since $H'$ vanishes there. The cost is at most
\[
 \begin{aligned}
 \lambda[&0.1+2\sqrt{0.004j(90972.531-89334.44)}\\
 &+2\sqrt{33t(33.623)}+2\sqrt{yu(980)}]<376.391,
 \end{aligned}
\]
where the second term uses the restricted norm in
Lemma~\ref{lem:ang_room_interval} and the fourth uses the insertion
bound through $X$ on $T_U$. Each comparison rounds square roots up
in units of $10^{-19}$.

Applying this change to Lemma~\ref{lem:ang_exterior_omit} gives the claimed estimate.
\end{proof}

\begin{lemma}[A marked prime at the failing cutoff]\label{lem:ang_marked_insert}
For Definition~\ref{def:ang_room_pair} one may use $285.095$ in place
of $443.519$ in Lemma~\ref{lem:ang_exterior_omit}. In particular $A^{(10)}>0.5590654258$.
\end{lemma}
\begin{proof}
Write $s$ for the retained total, $t$ for the inserted length and
$\Delta_o:=\mathcal I T_{\rm out}$ as in Lemma~\ref{lem:ang_exclusion}.
For $2588d<s\le X$ the outer price and $L_0$ vanish. Keep the two
terms containing $\Delta_o$ together in the difference of charged forms,
\[
 2\widetilde U\Delta_o-2\Delta_U\Delta_o=2U\Delta_o.
\]
Omit both terms at $U=0$ before estimating them separately. The
mixed bound of Lemma~\ref{lem:ang_insert_two} still applies on the
remaining retained roots. Indeed its two Cauchy--Schwarz estimates
bound the integral of the absolute product, and the final sums of
positive weights can only decrease. For $X<s\le3190d$ both terms
vanish. For $s>3190d$ make the omission of
Lemma~\ref{lem:ang_exterior_omit}, keeping its quadratic upper bound.

Consider an outer insertion still needed at $s>2588d$ that fails the
finer rounded test at $y'_h$. We claim that one of its inserted primes
reaches $y'_h$. For $s>3190d$ this follows from
Lemma~\ref{lem:ang_exterior_omit}. For $2588d<s\le X$ a successful
inner insertion exists since $U\ne0$. Its full total exceeds $0.2133$,
so all finer inner tests hold. In the absence of such an inserted
outer prime, the outer rounded sum at $y'_h$ is the retained sum and
is no larger than the successful inner sum there.

For $y'_h<0.03$ the outer base threshold dominates the inner threshold
even with the largest inner floor $0.207875$, by
Definitions~\ref{def:ext_rounded}, \ref{def:ang_round} and~\ref{def:ang_both}.
For $y'_h\ge0.03$ a failure requires a retained rounded sum above
$0.2$ and an inner floor above $0.2$. At $0.03$ the inner rounded
sum is at most $0.207875$. Every length of that inner root reaching
$0.03$ must occur in the retained sum at $y'_h$, since losing even
one leaves at most $0.177875$.

If at least three lengths reach $0.03$ on the outer root its floor
is at least $0.2155$ by Definition~\ref{def:ang_many}. Otherwise
the inner increase above $0.2$ requires exactly two lengths as in
Definition~\ref{def:ang_long_inner}, since the increase in
Definition~\ref{def:ang_inner_two} is at most $0.2$. The smaller
length is below $0.094125$ and above $0.05$, since the larger is
at most $0.14825$ and rounding adds less than $0.00025$ in total.
The outer floor is again at least $0.2155$ by Definition~\ref{def:ang_wide}.
Both cases contradict failure, proving the claim.

Let $j$ be the first failing coarse index. We have $y_j\le y'_h$ by
Lemma~\ref{lem:ang_weighted_lift}. Thus for $s>2588d$ the omitted
mark $m_i$ is positive and $s\le Y-y_j$. For $s\le2588d$ every
outer insertion has $t>X-2588d>0.0495$. Consequently every deletion
needed for this pairing on finer rounded failure has $t\ge y_j$,
and at most one such deletion can have zero mark. Indeed all lengths
unmarked at $y_j$ together have sum at most
\[
 Y-\epsilon(B_j+1-\lfloor Y/y_j\rfloor)\le0.0891,
\]
where the bound subtracts the marked length allowing one rounding
unit per marked prime and the inequality follows by substitution for
$0\le j<28$. Each positive mark is at least $15+3j$ off null endpoints.

On the outer full range put
\[
 \begin{aligned}
 n_j&:=\min(33,\lfloor Y/y_j\rfloor,1+\lfloor B_{j-1}/(15+3j)\rfloor),\\
 w'_i&:=33(10+m_i)/(10n_j+B_{j-1})
 \end{aligned}
\]
for the needed deletions on finer rounded failure, with $B_{-1}:=615$.
There are at most $n_j$ such deletions by the length and mark bounds.
Their weights sum to at most $33$ since the total mark is at most
$B_{j-1}$. On the other full roots use unit weights for low failure
as in Lemma~\ref{lem:ang_exterior_omit}.

Keep the previous projection estimates through $2588d$ since
$w'_i\ge w_i$ on the rounded part. Above this endpoint use
Lemma~\ref{lem:ang_rounded_lift} for $E=Y$ only, retaining index $j$
through $s=d\lceil(Y-y_j)/d\rceil$. Replace $V_{32}$ in
Definition~\ref{def:dhl33_mark_sum} by
\[
 \frac{10n_j+B_{j-1}}{330+B_{j-1}}\sum_{m>0} W_{Y,j}(m,s)z^m.
\]
The ratio accounts for the change in the reciprocal weight. The
coefficients remain nonnegative at real $s$, so extending to the
panel boundary adds a nonnegative majorant before Fourier truncation.

Use the degree twelve window of Lemma~\ref{lem:ang_third_proj} with
$|p|\le256$. For each panel collect the allowed indices before
summing frequencies. The absolute coefficient sums per entry for all
partial series, counting both signs, are below $0.00042$. The tail
bound still applies since the omitted polynomial only loses terms
and its prefactor decreases. In billionths the panel calculation of
Lemma~\ref{lem:ang_outer_rows} gives less than $1.244914$ from
$2587d$ through $2588d$ even including the inner full range, and
less than $208.023383$ above $2588d$. Thus
\[
 \begin{aligned}
 1.244914+208.023383+0.100&<209.369,\\
 (74.082+0.152)/\alpha_4^2+209.369+0.725&<285.095,
 \end{aligned}
\]
where the first line includes the integration allowance and the
second includes the short projection and the remaining low and error
allowances of Lemma~\ref{lem:ang_outer_rows}.

In Lemma~\ref{lem:ang_room_ratio} this gives $P_4<3169.210$, consisting
of less than $3090.761$ for the three linear terms and less than
$78.449$ for the quadratic terms. Replacing $0.000005580153$ by
$0.000003169210$ there gives the stated prime bound.
\end{proof}

\begin{definition}[Eight marked intervals]\label{def:ang_eight}
In Definition~\ref{def:ang_mark} keep $Z,r$ and use consecutive
intervals $J_l$ with endpoints
$(29,45,63,75,87,100,113,130,148)/1000$.
Put $n:=25$, $w:=0.00022$ and take $F$ of Lemma~\ref{lem:ang_mark_norm}
with these parameters. Take $10^6(a_0,\ldots,a_{13})$ to be
\[
 \begin{aligned}
 &(142000,158000,173000,183000,194000,205000,215000,\\
 &\qquad 223000,230000,237000,243000,249000,254000,257350).
 \end{aligned}
\]
Replace $c_l R_l(s)$ by
$R_l^*(s):=\sum_{j=1}^{13}c_{lj}(F(s-a_{j-1})-F(s-a_j))$, where the rows of $10(c_{lj})$ are
\[
 \begin{array}{rrrrrrrrrrrrr}
 0&18&29&33&33&29&27&22&15&14&19&17&9\\
 -9&-6&0&13&22&26&25&22&20&21&22&22&18\\
 0&-6&0&0&3&9&14&18&21&25&28&28&28\\
 0&0&0&0&0&0&6&9&14&18&23&25&27\\
 0&0&0&0&0&0&2&5&8&12&15&18&20\\
 0&0&0&0&0&0&0&2&4&7&10&12&14\\
 0&0&0&0&0&0&0&0&3&5&7&8&10\\
 0&0&0&0&0&0&0&0&2&3&4&5&6
 \end{array}.
\]
Use the resulting $f$ and its discarded part of
Definition~\ref{def:ang_mark_cut} in Definition~\ref{def:ang_room_mark}
with $\lambda:=1$. Use superscript $(14)$.
\end{definition}

\begin{lemma}[Mass bounds for eight intervals]\label{lem:ang_eight_norm}
In the order $f,f_0,\mathcal I f,J\mathcal I f$ of
Lemmas~\ref{lem:ang_mark_norm} and~\ref{lem:ang_room_interval},
the squared norms in billionths are bounded by
$4056.19,0.245,1894.53,711.19$, respectively.
The translated ordinary and erased squares before the multiplier
cost at most $1.18,0.87$ in the same units.
\end{lemma}
\begin{proof}
Since $0.148<a$, the conditional means and variances of
Lemma~\ref{lem:ang_mark_norm} still apply. In its positive sums
take $d_0:=0.000002$ and omit the coefficient from $a_j$.
Write $R_l^*$ as a sum of multiples of $F(s-a_i)$. On the interval
for $v_j$ use the right endpoints for positive multiples and the
left endpoints for negative ones for an upper bound. Interchange
endpoints for a lower bound and take the larger modulus.
The ordinary and two inserted sums in billionths are below
$4056.181,1894.521,711.188$, respectively. For reproduction use
the reversal in Lemma~\ref{lem:ang_omit_norms} with $131425$ cells,
evaluating $F$ rationally. In the tilted sums there take $T:=8$,
$c_l:=\max_j|c_{lj}|$ and $L_l$ the first $a_{j-1}$ with $c_{lj}\ne0$.
These suffice since $|R_l^*|\le c_l$ with support in $[L_l,r]$.
The sums of $H_l,H_l(J_l')^2$ are below $361.072,9.744$ respectively.
With $K<1.175646$ this gives the two translated bounds.

For the discarded mass use the first failed cell of
Lemma~\ref{lem:ang_mark_norm}. Below $y=0.017$ multiply its bound
$0.00017$ by $(3.3^2/4)(148/113)^4$, giving less than $0.00137$.
For larger $y$ keep the two totals $u,v$ at each site separate.
Use $d_1:=0.0001$ and $d_2:=0.00001$. For $v$ take a unit atom at
zero and cells $[id_1,(i+1)d_1)$ for $id_1\ge y$ with upper masses
\[
 b_i:=d_1\max(1/(id_1),0.568/y)
\]
by Lemma~\ref{lem:ang_low_full}. At an unmarked site take for $u$
the cell integrals on mesh $d_2$ of $P_1^2$ at the atom and of
$e^{-13u}$ otherwise, in both cases by the trapezoidal rule.
On a positive cell for $v$ include also $P_1(id_1)^2$ since
$P_1(u+v)\le e^{-6.5u}P_1(v)$.

Let $k$ of the $32$ unmarked sites have $v>0$. Denote by $A_k(i)$
the $k$-fold convolution of $b_iP_1(id_1)^2$ on the positive cells,
and by $U_k(z)$ the sum of the convolution of all $32$ arrays in $u$
over indices $m$ with $md_2<z$. On the mark integrate in $t=u+v$
on cells of width $d_1$ and put
\[
 m_j:=d_1\sup_{jd_1<t<(j+1)d_1}\sum_l c_l^2\ind_{J_l}(t)t^3/4 .
\]
Let $R_{kij}$ sum the masses for $v$ at the mark, using the atom
if $id_1<B_{\rm prev}$ and $(i+k)d_1>B$, and the positive cells
of index $b\le j$ with
\[
 (i+b)d_1<B_{\rm prev},\qquad (i+b+k+1)d_1>B .
\]
Indeed the marked $v$ is at most $t$ and the high total lies in
$(B,B_{\rm prev}]$ up to null endpoints. The case $k=0$ is impossible
since $B\ge0.1991$. In $U_k$ use the lower endpoints for both the
marked total and the high total off the mark.

Take $s_h:=r-nw+0.0001h$, $0\le h\le55$, and
$g_h:=F(r-s_h)^2$. The contribution in billionths is at most
\[
 10^9\cdot33r\sum_y\sum_{k=1}^{\lfloor B_{\rm prev}/y\rfloor}
 \binom{32}k\sum_{i,j}A_k(i)m_jR_{kij}
 \sum_{h=1}^{55}(g_{h-1}-g_h)U_k(s_h-(i+j)d_1).
\]
Here $33r$ uses the weighted Cauchy--Schwarz bound of
Lemma~\ref{lem:ang_mark_norm}, and the last sum uses
$|R_l^*(s)|\le c_l F(r-s)$. For $k=1,2$ and $k\ge3$ the sums
are below $0.21490,0.02570,0.00012$, respectively. For all positive
sums use outward arithmetic at $192$ bits, omitting indices with
lower length above $r$. Adding the low bound proves the assertion.
\end{proof}

\begin{lemma}[Two mixed sums on eight intervals]\label{lem:ang_eight_series}
For Definition~\ref{def:ang_eight} the marked entry has modulus at
most $m_l$ below. The bounds of Lemma~\ref{lem:ang_mark_series} apply with the following changes.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:ang_mark_series}, replacing $c_l\widehat R_l$
by the transform of $R_l^*$. This uses the sum over $j$ of
$c_{lj}(e^{a_j z'}-e^{a_{j-1}z'})$ in place of the numerator there.
The site formulas are unchanged since every marked length is below
$a$. On the same direct frequencies in Lemma~\ref{lem:ang_mark_series}
use the midpoint expression of Lemma~\ref{lem:ang_tilted} for $W_1$,
grouping by marked frequency and interval before multiplication.

For either kind of probe put $m_l:=20\int_{J_l}t^2\d t$.
Then $|M_{ilv}|\le m_l$. For hits use $|ty-3y^2/2|\le t^2/2$,
$|g|<26.8$ and interval ratio at most $11/15$.
For divisors $|K(t,x)|\le t^2/2$ on a set in $x$ of length at most
$2u$. The first two pieces are products up to sign of two
nonnegative lengths summing to $t$. For the third piece put
$z:=u/t$ and $b:=(t-x)/t$. On $0\le b\le z\le1$ the expression
$z-z^2+b^2-3b+2zb$ is concave in $z$ and convex in $b$.
The endpoint tests give the bound.

Use $b_p,g_p,h_p$ of Lemma~\ref{lem:ang_mark_series}, allowing
$0.987$ at zero here. For $1\le p<400$ replace $x_p$ in both
sums by
\[
 \min(5.14,\max(K_p/p+1.66b_p,0.734(b_p+66/p))).
\]
Take $K_p:=119$ except on the three ranges starting at $100,125,160$
below $204$, where $K_p:=\min(119,65000/F_*)$ and
$F_*:=3.9269(2Q_5(p)-d)$ with $d$ the exclusive upper index.
For a hit use Lemma~\ref{lem:ang_far_exp} with just one difference.
Its proof applies for $p>0$, with the shifted terms bounded by
$1.011(8.74)(26.8+22.38+8.74)/(2\beta)<66/p$.
For a divisor in the three ranges use the integral in the same proof.
The two rates and their difference have imaginary parts of modulus
at least $F_*,F_*,2F_*$ respectively in the omitted transverse range.
Exact integration bounds the three terms together by $5/F_*$.
Including the other factors gives the numerator bound since
$5(1.011)(26.8)(22.38)/(2(3.9269)(0.4)(0.015))<65000$.

Use the same five ranges as in Lemma~\ref{lem:ang_mark_series}.
One may keep $x_p$ of that lemma throughout the first range.
The four bounds on the single box transform can be taken as
$0.222,0.848,0.944,0.981$. Use $\sin x/x$ at $wF_*/2$ and
$0.22$ past $\pi$, taking the larger and adding $e^{5w}-1$.
On $[\pi,4.55]$ the tangent to $-\sin x$ at $4.49$ is below $0.22x$,
and thereafter $1/x<0.22$.
For the first four ranges replace $0.04\sum_l c_l$ in the tail
calculation by half the sum over $l$ of $m_l$ times the total
variation of the coefficient row, including zero at both ends.
This is $0.031658313\ldots$ by summing absolute jumps.
For the last range use $\sum_l m_l c_l<0.02959$ with the maxima
of Lemma~\ref{lem:ang_eight_norm} and replace $1.1$ by $1.30$
since $e^{5r}\sqrt{r-0.142}<1.30$.
\end{proof}

\subsection{Extension of the centered sum across the inner endpoint}

\begin{definition}[Seventeen radial pieces]\label{def:ang_long_mark}
Use Definition~\ref{def:ang_eight} with $r:=0.28$. Keep $a_0,\ldots,a_{13}$
and set
\[
 10^6(a_{14},a_{15},a_{16},a_{17}):=(261000,264000,269000,274500).
\]
Sum through $j=17$ in $R_l^*$. Keep the first twelve columns and take
columns $13$ through $17$ of $10(c_{lj})$ to be
\[
 \begin{pmatrix}
 0&0&-17&-24&-26\\
 17&13&8&0&0\\
 26&23&20&17&12\\
 25&24&22&20&16\\
 19&19&19&19&17\\
 13&14&14&14&14\\
 9&10&10&11&11\\
 6&7&7&7&8
 \end{pmatrix}.
\]
Use Definition~\ref{def:ang_mark_cut} for $f_0$ through $X$.
Above $X$ put $f_0:=\ind_{\mathcal R'}f$ with the discarded set
of Definition~\ref{def:ang_room_pair}. Keep $\lambda:=1$ in
Definition~\ref{def:ang_room_mark} and write $(15)$ on the resulting
weight, means, loss and budget.
\end{definition}

\begin{lemma}[Masses across the endpoint]\label{lem:ang_long_mass}
Use $J$ of Lemma~\ref{lem:ang_room_interval}. In
Definition~\ref{def:ang_long_mark} the respective squared norms
of $f$, $\mathcal I f$, $J\mathcal I f$ and $C_V^{1/2}\mathcal I f$
in billionths are bounded by
\[
 7359.13,\qquad 3839.04,\qquad 1046.94,\qquad 33.47 .
\]
The corresponding bounds for $f_0$ through $X$ and above $X$ are $0.565,0.750$.
For $f$ restricted by $D_{0.026}>0.1991$ one may take $27.49$.
\end{lemma}
\begin{proof}
In the first convolution sums of Lemma~\ref{lem:ang_eight_norm}
take $140000$ cells. On retained totals through
$0.270,0.273,0.277,0.280$ take the respective upper bounds
$0.011,0.15,0.6,1.3$ for $C_V$, using zero below $0.262941$.
Indeed on the first $86,123,171,207$ exterior panels the maxima
in Definition~\ref{def:ang_cost} are below
$0.009918,0.121795,0.563318,1.179483$, respectively, by the
integer sums of Lemma~\ref{lem:ang_charged_value}.
Use the price bound at $(j+32)d_0$ for the fourth sum, extending
the last bound through the end of any intersecting cell.
The four sums are below $7359.121,3839.039,1046.938,33.469$.

For the discarded mass first allow the low failures separately.
In Definition~\ref{def:ext_mask_low} put $M:=A(15/y)+1.04/15$ with
$A$ of Lemma~\ref{lem:ang_mark_norm}. This bounds $M_1(y)$.
For all $107$ values of $y$ we have $M<0.228$ and
$\sum_y M^{31}<1.611\cdot10^{-20}$ by the double sum there.
The marked density $c_l^2 t^3/4$ is below $0.00103$ on every $J_l$.
In a low failure above $X$ the sum of lengths below $y$ off
one deleted site is less than $1.62y$ by Lemma~\ref{lem:ang_low_full}.
For the low condition in $f_0$ through $X$ this holds on all sites
since $X<0.262938$. Put $b:=0.2936/15$ and
$K:=10^9(33r)(0.00103)e^{24.3}$. Upper bounds through and above
$X$ in billionths are
\[
 Kb\sum_y M^{32}<0.000025,\qquad
 K\sum_y (rM^{32}+32(1.04)bM^{31})<0.00393,
\]
where the bounds use Lemma~\ref{lem:ext_mask_tilt} after the weighted
Cauchy--Schwarz estimate of Lemma~\ref{lem:ang_mark_norm}.
In the second sum the deletion is either at the mark or at one
of the $32$ other sites.

For the remaining failures use Lemma~\ref{lem:ang_eight_norm}
with the same $d_1,d_2$. Start at $y=0.007$ in steps of $0.0005$.
Through $X$ take $B:=b(y+0.0005)$ of Definition~\ref{def:ang_mark_cut}
through the cell starting at $0.0485$, with initial previous bound
$0.26287$. Replace the last sum over $h$ by $U_k(0.26287-(i+j)d_1)$
and $33r$ by $33(0.26287)$.

Above $X$ use the cells through the one starting at $0.038$, with
\[
 B:=\max(0.2155,0.272938-1.5(y+0.0005))-\lfloor Y/y\rfloor/8000.
\]
Also test $D_{0.1033}>0.20675$ separately. These tests cover all
finer rounded failures. Indeed the minimum in the base threshold
uses the first affine function on these cells. If the displayed
tests all pass, the rounded totals are at most the displayed
maximum before subtraction, since rounding adds at most
$\lfloor Y/y\rfloor/8000$. At $0.038$ and later they are thus
at most $0.2155$. If the floor $0.2155$ is needed, the rounded
sum exceeds $0.2$ at a cutoff at least $0.038$. With three or more
lengths reaching $0.03$ use Definition~\ref{def:ang_many}.
Otherwise there must be two, the smaller above $0.05$ since
$a+0.05+2/8000<0.2$. It is at most $0.103375$ by the separate
test, so Definition~\ref{def:ang_wide} applies.

Use initial previous bound $r$ for this outer sum and each
separate test. Stop the sum over $k$ at $32$ if necessary.
For the inner, outer and separate sums, followed by the single
test $D_{0.026}>0.1991$, the upper bounds in billionths for
$k=1,2$ and $k\ge3$ are respectively
\[
 \begin{pmatrix}
 0.509246&0.054338&0.000310\\
 0.501180&0.195005&0.011720\\
 0.036972&0.000001&0\\
 14.994945&10.954593&1.537437
 \end{pmatrix}.
\]
For reproduction use the positive sums at $192$ bits as in
Lemma~\ref{lem:ang_eight_norm}, evaluating the $g_h$ rationally.
Adding the low bounds gives the assertions.
\end{proof}

\begin{lemma}[Mixed series across the endpoint]\label{lem:ang_long_series}
For Definition~\ref{def:ang_long_mark} the positive translates of the unscaled ordinary and erased squares before multiplication cost at most $1.31,1.17$ billionths.
\end{lemma}
\begin{proof}
Repeat the direct sums of Lemma~\ref{lem:ang_eight_series} through
$j=17$ in the radial transform.
For the tails take $0.03417,0.03094$ as upper bounds for the
weighted half variation and sum of weighted maxima by summing
the seventeen columns with zero boundary values. Use
$e^{5r}\sqrt{r-0.142}<1.51$.
For the translates the sums of $H_l,H_l(J_l')^2$ of
Lemma~\ref{lem:ang_omit_norms} at $T:=8$ are below
$399.366,13.105$ by the same exponential integrals.
Substitution gives the two bounds.
\end{proof}

\begin{lemma}[Exterior charges of the extended sum]\label{lem:ang_long_fees}
Put $H':=\mathcal I(f-f_0)$ and $p:=C_V^{\rm j}$.
In billionths the squared norms of $H'$ and $p^{1/2}H'$ are bounded by
$3985,41.422$. In Lemma~\ref{lem:ang_room_cost} the fee with $V+H'$
in place of $V$ is below $2427.26$ in the same units.
\end{lemma}
\begin{proof}
Through $X$ the support argument of Lemma~\ref{lem:ang_mark_ratio}
still applies. Above $X$ the correction uses only successful full
roots of Definition~\ref{def:ang_room_pair}. Thus the placements
of Lemma~\ref{lem:ang_room_tests} persist. Use the masses of
Lemma~\ref{lem:ang_long_mass}. We have
\[
 \begin{aligned}
 (\sqrt{3839.04}+\sqrt{1.034(1.315)})^2&<3985,\\
 (\sqrt{33.47}+\sqrt{33(0.017104)(0.750)})^2&<41.422,
 \end{aligned}
\]
where the first line bounds the unpriced square by the insertion
estimate of Lemma~\ref{lem:ang_omit_ratio}, and the second bounds
the priced square since $p$ vanishes through $X$ and
$p(t)(Y-t)_+\le0.017104$ by Lemma~\ref{lem:ang_charged_value}.
For the latter apply Cauchy--Schwarz to each insertion, of mass
at most $(Y-t)_++o(1)$ at retained total $t$.
The new squared norm on the high range is below
$(\sqrt{0.036405}+\sqrt{3985\cdot10^{-9}})^2<0.038$.
With $v_0:=0.038$ in Lemma~\ref{lem:ang_prime_sign} its cost is
below $12.09$ billionths.

A full root contributing to $H'_b$ has $X<s\le r$ and
$D_{0.026}>0.1991$. Indeed a designated pair reaches $0.19922$
by Lemma~\ref{lem:ang_final_mass}. Any exceptional violation of
the ordinary outer threshold requires at least $0.2$ at a cutoff
at least $0.026$ by Definitions~\ref{def:ang_wide}, \ref{def:ang_many},
\ref{def:ang_variable}, \ref{def:ang_both} and~\ref{def:ang_room_pair}.
For retained total $t$ the insertion interval has length at most
$\min(r-X,r-t)$ on this support. By the four price bounds of
Lemma~\ref{lem:ang_long_mass},
\[
 (1+0.58p(t))\min(r-X,r-t)<0.018 .
\]
Thus the exceptional square plus $0.58$ times its unshifted price
costs at most $0.61(27.49)$ in billionths since $33(0.018)<0.61$.

For the positive increment from the assigned exterior index,
the maximum of $C_V$ through panel $3460$ is below $7.166$ and
$C_V(3213)<0.000012$ by Definition~\ref{def:ang_cost}.
All assignments used here are through $3460$ since $r<3460d$.
On shifted roots use $r-3190d<0.017057$ for the insertion length.
On unshifted roots only the assignment to $3213$ can increase
the price. Thus the increment for $H'$ costs at most
\[
 33(7.166)(0.017057)(27.49)+0.000012(3985)<111
\]
in billionths. Take $H$ of Lemma~\ref{lem:ang_room_cost} and put
\[
 F_*:=(\sqrt{1131.813}+\sqrt{0.61(27.49)})^2,\qquad
 G_*:=(\sqrt{32(2.978)}+\sqrt{111})^2.
\]
These bound the combined exceptional cost before the shift and
the positive increment respectively by the triangle inequality
in the two weighted norms. The fee in billionths is below
\[
 12.09+G_*+2H\sqrt{279.513}\sqrt{F_*+0.58G_*}<2427.26,
\]
where the bound uses Lemma~\ref{lem:ang_inner_two_cost} and the
inequality rounds square roots up in units of $10^{-19}$.
\end{proof}

\begin{lemma}[Comparison across the endpoint]\label{lem:ang_long_mark}
For every fixed admissible $33$-tuple Definition~\ref{def:ang_long_mark}
gives $A^{(15)}>0.5590637168$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:ang_room_combined} with multiplier one.
The minimization still applies. The marked lengths are below $a$,
$r<Y$ and the unmasked sum is orthogonal to functions of the site totals.
For the mixed product on erasure
the lower support endpoint is $0.142-Y$ and
$2Y-0.142+0.213<0.8$. Use billionths and put
\[
 (m,h,j,t_i,t_o):=(7359.13,3839.04,1046.94,0.565,0.750),
 \qquad t:=t_i+t_o.
\]
On outer discarded roots $f=f_0$ and the two columns
$\mathbf W,\mathbf F$ both equal $(F_V,0)^\top$. The squared
norms there of $F_V,T_V$ are each at most $141.389$ by
Lemma~\ref{lem:ang_room_ratio}. The third row of $V_4$ on this
column repeated twice has coefficient of modulus below $156$.
Consequently use
\[
 \begin{aligned}
 d_1&:=2(0.444(\sqrt{7.820m}+\sqrt{141.389t_o})+0.05\sqrt{10.607m})\\
 &\quad+2\sqrt{t_i}(109\sqrt{7.785}+48\sqrt{4.676})+312\sqrt{141.389t_o},\\
 d_2&:=3.829(m+1.31)+157t.
 \end{aligned}
\]
Here $d_1$ bounds the linear terms with $V_4$ by splitting at $X$
in Lemma~\ref{lem:ang_mark_dn} and $d_2$ includes the translated
square of Lemma~\ref{lem:ang_long_series}. On erasure the same
unsplit projection applies to $f_0$ on both ranges by Lemma~\ref{lem:ang_outer_rows}.

For the prime comparison retain the unmarked test
$(L_0+\mathscr T)\Gamma$ and increase $V$ to $V+H'$.
Keep the estimate of Lemma~\ref{lem:ang_marked_insert} on the
unchanged terms. In the charged form the change is
\[
 2(U-pV,H')_x-(pH',H')_x.
\]
The pairing of $\widetilde U-p\widetilde V$ with $\mathcal I f$
vanishes in the limit by Lemma~\ref{lem:ang_mark_norm}.
The negative pairing with $\mathcal I f_0$ combines with the
third row of the short test to give $R_V$ of
Definition~\ref{def:ang_switch} with the current prices and rows.
Use both projections of Lemma~\ref{lem:ang_outer_rows} without
omissions on this new term. As in Lemma~\ref{lem:ang_room_combined},
$\mathscr T\mathcal I f_0=0$ and for the pairing of
$\mathcal I f$ with $\mathscr T\Gamma$ we may subtract $J\Gamma$.
Put $z:=3985$ and $q:=41.422$. The prime cost is at most
\[
 \begin{aligned}
 &2427.26-1799.56+2\sqrt{0.004j(1638.091)}\\
 &\quad+2\sqrt{33t_i(33.623)}+2\sqrt{33t_o(1192.502)}\\
 &\quad+2\sqrt{0.948(10.607)z}+2\sqrt{33(1.168)q}+q<1709,
 \end{aligned}
\]
where the first line uses Lemmas~\ref{lem:ang_long_fees}
and~\ref{lem:ang_room_interval}, the second uses the split
projection just described, and the third uses Cauchy--Schwarz
for $\widetilde U-U$ and $p^{1/2}(\widetilde V-V)$ with the
bounds of Lemma~\ref{lem:ang_fourth_ratio}, then the priced
square of Lemma~\ref{lem:ang_long_fees}. Here $\alpha_4<1$.

Apply this cost to Lemma~\ref{lem:ang_marked_insert} to obtain the stated bound.
\end{proof}

\subsection{A cubic correction at the marked site}

\begin{definition}[Two centered polynomials]\label{def:ang_cubic}
Use Definition~\ref{def:ang_long_mark}. At the marked site of length
$t:=t_j$, put
\[
 Z_3(r_j):=\sum_{p\mid r_j}t(p)^3-6t\sum_{p\mid r_j}t(p)^2/5+4t^3/15 .
\]
Replace $R_l^*Z$ in $f$ by $R_l^*Z+S_l^*Z_3$, where $S_l^*$ uses
the same differences of $F$ with coefficients $b_{lj}$ in place
of $c_{lj}$. The rows of $(b_{lj}/10)$ are
\[
 \begin{array}{rrrrrrrrrrrrrrrrr}
 15&16&10&0&0&0&-11&-14&-11&-14&-30&-44&-46&-36&-24&-23&-37\\
 0&0&0&0&0&0&-4&-7&-8&-10&-14&-18&-18&-17&-17&-19&-25\\
 0&0&-4&-3&0&0&0&0&0&-3&-4&-6&-7&-8&-8&-10&-13\\
 0&0&-2&-3&-2&-1&0&0&0&0&-2&-3&-3&-4&-4&-6&-8\\
 0&0&0&-2&-2&-2&-1&0&0&0&0&-1&-2&-2&-2&-3&-4\\
 0&0&0&0&0&-1&-1&-1&0&0&-1&-1&-1&-1&-1&-2&-3\\
 0&0&0&0&0&0&0&0&0&0&-1&-1&-1&-1&-1&-1&-2\\
 0&0&0&0&0&0&0&0&0&0&0&-1&-1&-1&-1&-1&-1
 \end{array}.
\]
Take the same restriction for $f_0$ as for the extended sum.
Use $\lambda:=0.905$ in Definition~\ref{def:ang_room_mark} and
superscript $(16)$ for this trial.
\end{definition}

\begin{lemma}[Masses with the cubic term]\label{lem:ang_cubic_mass}
In billionths the four squared norms in Lemma~\ref{lem:ang_long_mass}
before scaling are bounded respectively by
$8174.83,4206.09,1114.36,41.64$. For $f_0$ through and above $X$
use $0.346,0.503$. For $f$ on $D_{0.026}>0.1991$ use $16.24$.
\end{lemma}
\begin{proof}
Conditionally at length $t<a$, put $T_i:=\sum_{p\mid r_j}t(p)^i$.
For $i,k\in\{2,3\}$ the factorial measures in
Lemma~\ref{lem:ang_mark_norm} give
\[
 \E[T_i\mid t]=t^i/i,\qquad
 \E[T_iT_k\mid t]=t^{i+k}(1/(i+k)+(i-1)!(k-1)!/(i+k)!).
\]
The two summands come from equal primes and the integral on
$u+v<t$ for distinct primes. Thus $Z_3$ is centered, orthogonal
to $Z$ and has conditional second moment $t^6/900$.
In the four sums of Lemma~\ref{lem:ang_long_mass} add a copy
using $S_l^*$ and $t^6/900$ instead of $R_l^*$ and $t^4/24$.
The added sums are below $815.695,367.046,67.412,8.164$,
respectively.

For the remaining estimates keep the grids and tests of that lemma.
Use the following modification at the mark. For $t$ in cell $j$
of width $d_1$ in $J_l$ maximize over $(c,b):=(c_{li},b_{li})$
for $1\le i\le17$. Indeed the coefficients are nonnegative
combinations of these pairs with sum of multipliers at most
$F(r-s)$ by symmetry of the box convolution. Keep this last factor
as before. Put
\[
 H(x):=c(x-1/2)+tb(x^2-6x/5+4/15).
\]
The weighted mean of $H(t(p)/t)$ with weights $t(p)/t$ equals
$(cZ+bZ_3)/t^2$. Thus we may use
$t_+^3\max_{x\in[0,1]} H(x)^2$ in place of $c_l^2t^3/4$,
where $t_+$ is the upper endpoint and the maximum also uses both
endpoints for $t$ in $H$. The largest bound is below $0.00465$
by testing endpoints and stationary points. This multiplies the
two low bounds by at most $0.00465/0.00103$.

For the other tests keep the total $v$ of lengths at least $y$
at the mark. For the low primes there allow all lengths at total
$u:=t-v$. This dominates the integral of the square by positivity
in Lemma~\ref{lem:ext_split}, with density one at $u<a$.
At the atom $v=0$ use $t_+^3(c^2/24+t_+^2b^2/900)$.
For $v>0$ write $w':=v/t$ and let $x$ range over the individual
high lengths divided by $v$. Put
\[
 P(w',x):=w'\{c((x+1/2)w'-1)
       +tb(1/5+(2/5-6x/5)w'+(x^2-1/3)(w')^2)\}.
\]
The conditional mean of $(cZ+bZ_3)/t^2$ is the average of
$P(w',x)$ with weights $x$. Indeed the high power sums enter
linearly, and the low power sums have means $u^i/i$.
The centered low contribution before division is
$(c-6vb/5)Z+bZ_3$ evaluated at $u$. Hence we can also use
\[
 t_+^3\{P(w',x)^2+(c-6vb/5)^2(1-w')^4/24
                       +(tb)^2(1-w')^6/900\}.
\]
Take the smaller of the two bounds after maximization on the cell.

On a positive cell of index $q\le j$ split the mass for $v$.
One high length contributes at most $1/q$ with $x=1$.
The rest requires $qd_1\ge2y$ and contributes at most
$0.568d_1/y-1/(q+1)$ by Lemma~\ref{lem:ang_low_full}, subtracting
the density $1/v$ since $v\le t<a$. Here use just the $H$ bound
if $y<0.026$, and otherwise take $x$ between
$260/(q+1)$ and $1-260/(q+1)$.
For reproduction use $q/(j+1)\le w'\le\min(1,(q+1)/j)$.
Bound $|P|$ by the largest modulus of its four cubic Bernstein
coefficients on this interval. These are the endpoint values and
the values plus the inward derivatives times a third of the width.
Test both endpoints in $t$ and endpoints and stationary points
of the quadratics in $x$. In the variance terms use the lower
bound on $w'$ and maximize each square at endpoints of its cell.

Thus in $m_j R_{kij}$ of Lemma~\ref{lem:ang_eight_norm} sum
$d_1$ times these bounds times the indicated masses for the
same allowed cells and atom. The inner, outer and separate sums
and the last single test in Lemma~\ref{lem:ang_long_mass} are below
$0.34540,0.46182,0.02277,16.236$, respectively, by the same
positive convolutions. Adding the low allowances suffices.
\end{proof}

\begin{lemma}[Mixed sums with the cubic term]\label{lem:ang_cubic_series}
For Definition~\ref{def:ang_cubic} the positive translates of the unscaled ordinary and erased squares before multiplication cost at most $1.54,1.41$ billionths.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:ang_mark_site} the selected prime in the cubic
term contributes $(y^2-6ty/5)\d y$. Its integral from zero to $t$
is $-4t^3/15$, as required for the subtraction. For a hit replace
$ty-3y^2/2$ by
\[
 (t^3-(t-y)^3)/3-y^3-6t(ty-3y^2/2)/5
 =-t^2y/5+4ty^2/5-2y^3/3 .
\]
This uses the conditional means in Lemma~\ref{lem:ang_cubic_mass}.
The truncation there and in Lemma~\ref{lem:ang_mark_site} applies
since the omitted cubes sum to at most $\epsilon^2 t$.

For the divisor formula put $J(v):=v^3/3-3tv^2/5$ and
$z:=(t+u-x)/2$. Replace $K(t,x)/2$ by zero off $|x-t|<u<x+t$
and on that region by
\[
 J(z)-J(t-z)-J(t)+
 \begin{cases}
 2J(t)-J(t+u-x)&x>\max(t,u),\\
 J(x+t-u)&u>\max(t,x),\\
 2J(x)-J(x+u-t)&t>\max(u,x).
 \end{cases}
\]
Indeed integration of the four indicators in
Lemma~\ref{lem:ang_mark_site} now takes differences of $J$
at the same endpoints. Ties may be ignored.

The modulus of this replacement is at most $t^3/15$.
By homogeneity put $t=1$. In the first two cases with $a:=|x-u|$
the polynomials are $\pm(9a-24a^2+15a^3)/60$.
In the last put $a:=1-x$, $b:=x+u-1$ on $a,b\ge0$, $a+b\le1$.
The polynomial times $60$ is
\[
 12a-12a^2-6b+21b^2-15b^3-60ab+60a^2b+30ab^2 .
\]
Its degree four Bernstein coefficients lie in $[-4,4]$.
To check the coefficient at $(k,l)$ with $k+l\le4$, replace
each $a^i b^j$ by
\[
 \frac{\binom ki\binom lj}{\binom4{i+j}\binom{i+j}i}.
\]
The same test gives the first two bounds and bounds the hit
polynomial by $t^3/12$ in modulus on $0\le y\le t$.
Thus in Lemma~\ref{lem:ang_eight_series} use $4.5\int_{J_l}t^3\d t$
for the cubic term since $2(26.8)/(15(0.8))<4.5$ for divisors
and $2(26.8)(11/15)/12<4.5$ for hits. For the old term use
$17\int_{J_l}t^2\d t$. Indeed $|K|\le t^2/2$ on a set of
length at most $2u$. For the hit, $|ty-3y^2/2|\le t^2/6$
through $0.8t$, and its integral in modulus through $t$ is
$4t^3/27$. Use the former if $u\le0.8t$, the latter otherwise,
with $|g(t-y)-g(t)|\le2(26.8)$.

Use both rows in the finite calculation of
Lemma~\ref{lem:ang_long_series}, integrating the cubic polynomials
by the endpoint rule of Lemma~\ref{lem:ang_mark_series}.
For the divisor split at the same three regions as before.
In the grouped modulus sum before $W_1$ keep both types of mark separate.
The weighted half variation and sum of weighted maxima over both
sets of rows are below $0.05235,0.04496$ by summing absolute
jumps and taking row maxima.
For translates add the cubic copy in Lemma~\ref{lem:ang_omit_norms}
with $t^6/900$ and the corresponding first nonzero endpoints.
At $T:=8$ the sums of $H_l,H_l(J_l')^2$ are below $469.997,15.770$
by the same exponential integrals. Substitution gives the bounds.
\end{proof}

\begin{lemma}[Comparison with two centered polynomials]\label{lem:ang_cubic}
For every fixed admissible $33$-tuple the weight of
Definition~\ref{def:ang_cubic} gives $A^{(16)}>0.5590640758$.
\end{lemma}
\begin{proof}
The support, minimization and vanishing mixed terms of
Lemma~\ref{lem:ang_long_mark} persist by the two conditional
means. Use billionths and put
\[
 (m,h,j,t_i,t_o):=(8174.83,4206.09,1114.36,0.346,0.503),
 \qquad t:=t_i+t_o .
\]

Use Lemma~\ref{lem:ang_long_fees} before scaling with $41.64$
in place of $33.47$ and $16.24$ in place of $27.49$.
The two squares are bounded by $z:=4329$, $q:=48.801$ and
the positive increment by $66$. The high range bound $0.038$
persists since $\lambda<1$. With $H$ of Lemma~\ref{lem:ang_room_cost}
put
\[
 F_*:=(\sqrt{1131.813}+\lambda\sqrt{0.61(16.24)})^2,\qquad
 G_*:=(\sqrt{32(2.978)}+\lambda\sqrt{66})^2 .
\]
The fee is at most $12.09+G_*+2H\sqrt{279.513}\sqrt{F_*+0.58G_*}
<2208.34$ by the two triangle inequalities there.
The prime cost is below
\[
 \begin{aligned}
 &2208.34-1799.56+2\lambda(\sqrt{0.004j(1638.091)}
  +\sqrt{33t_i(33.623)}+\sqrt{33t_o(1192.502)})\\
 &\qquad+2\lambda(\sqrt{0.948(10.607)z}+\sqrt{33(1.168)q})
  +\lambda^2q<1350,
 \end{aligned}
\]
where the linear pairings and priced square use
Lemma~\ref{lem:ang_long_mark} with $\lambda H'$ in place of $H'$.
All radical estimates here round up at $10^{-19}$.
Applying this cost to Lemma~\ref{lem:ang_marked_insert} gives the assertion.
\end{proof}

\subsection{Row pairs in the ordinary series}

\begin{lemma}[Ordinary rounding]\label{lem:ang_order_round}
Under the hypotheses of Lemma~\ref{lem:ang_block_round} the error
for ordinary blocks in Lemmas~\ref{lem:ang_finite} and~\ref{lem:ang_interp} is at most
$7.17\cdot10^{-14}C_{jk}+10^{-120}$.
\end{lemma}
\begin{proof}
For $p<204$ the untouched modulus exceeds $0.162$ at damping five.
Indeed, form the first entry of Lemma~\ref{lem:ang_sites} for the
$204\cdot169$ choices at $q=0$ as in Lemma~\ref{lem:ang_siteerrors}.
The minimum exceeds $0.16245$ and $h$ is independent of $q$.
The final sum of errors in Lemma~\ref{lem:ang_siteerrors} is below
$3.89\cdot10^{-17}$ for a pair. For a centered single use
$4.3\cdot10^{-18}+1.66\cdot10^{-19}$. Thus with the floors of
Lemma~\ref{lem:ang_block_round} the error before conversion on an
active site is at most $1.95\cdot10^{-15}$ per selection, counting
a pair twice. With $u_0:=2^{-53}$ the input error on each product
relative to its positive bound is at most
\[
 (1+1.12\cdot10^{-16})^{33}(1+1.95\cdot10^{-15})^{12}-1
 <2.71\cdot10^{-14},
\]
where the first factor covers conversion and the untouched errors.

There is no differentiation. The recurrence uses at most $36$
additions on a path since the product of the list lengths starts at
most $36$ and decreases by at least the number of additions at each
step. For complex multiplication the component products contribute
at most $\sqrt2u_0$ times the product of the moduli, by
Cauchy--Schwarz on each component. Rounding the two component sums
therefore gives a combined cost below $2.42u_0$ in the same units.
With $\gamma_j$ of Lemma~\ref{lem:ang_block_round} we may use
$\gamma_{400}$ since $2.42(33)+80+36+158+4<400$. The claimed
coefficient exceeds
\[
 \frac{2.71\cdot10^{-14}+(1+2.71\cdot10^{-14})\gamma_{400}}
 {1-\gamma_{1200}}.
\]
The underflow estimate is unchanged.
\end{proof}

\begin{lemma}[Knot sums by node]\label{lem:ang_knot_node}
In Lemma~\ref{lem:ang_interp} the block error term may be replaced
by $7.17\cdot10^{-14}\sum_l a_l C_l$, with $a_l,C_l$ below.
\end{lemma}
\begin{proof}
Keep the signed sum of Lemma~\ref{lem:ang_interp}. Before multiplying
by the block for $i,h$ form
\[
 Z_{ih}:=\sum_{j,k}M_{r,j-k,l}J^+_{ibj}J^-_{hdk},\qquad
 a_l:=\max_{p,r,b,d}\frac{\sum_{i,h}|Z_{ih}|}{J_b^+J_d^-}.
\]
Let $C_l$ be the part of $C$ in that lemma for node $l$.
The block error now uses $\sum_l a_l C_l$ by taking the maximum
positive block only after the knot summation. For $C_l$ accumulate
the positive sums as in Lemma~\ref{lem:ang_interp}, stopping at each node.
For $a_l$,
at each $p,l$ convolve the two jump rows by $j-k$, then sum against
the $211$ moments for each residue before taking moduli. The maximum
is over $80\cdot800\cdot4$ quotients per node. Add $10^{-9}$ to each
quotient for rounding. Indeed the path count and moment errors of
Lemma~\ref{lem:ang_interp} give total absolute error at most
$10^{-11}J_b^+J_d^-$ in the numerator and relative error below
$10^{-11}$ in the denominator.

Apply Lemma~\ref{lem:ang_order_round} to the blocks and keep the other errors unchanged.
\end{proof}

\begin{lemma}[Untouched factors by row pair]\label{lem:ang_row_factor}
For $204\le p<800$ the ordinary block bound for rows $i,h$ may be
multiplied by $(b_{ih}/b)^{21}$ with $b_{ih},b$ below.
\end{lemma}
\begin{proof}
For $204\le p<800$ let $b_{ih}$ be the untouched modulus for rows
$i,h$ with the addition $10^{-7}$ of Definition~\ref{def:ang_long}.
Put $b:=\max_{i,h}b_{ih}$. Every ordinary monomial has at least $21$
untouched factors since the two lists use at most twelve sites.
Hence the bound $G_{jd}(V_p)$ for this row pair may be multiplied
by $(b_{ih}/b)^{21}$.

Expand the two row sums in Definition~\ref{def:dhl33_far_rows}
and multiply each product by this factor. Add the unchanged tail of
Lemma~\ref{lem:ang_far_rows}. Divide by the original enlarged
$J_{jd,p}$. The maxima over the $596$ indices, in block order
$00,01,10,11$, are below
\[
 0.1546,\quad0.1505,\quad0.1618,\quad0.1606.
\]
For reproduction form $b_{ih}$ as in Lemma~\ref{lem:ang_long}.
For each $p,j,d$ first sum the $10850$ products for each of the
$169$ pairs with the modulus allowances of Lemma~\ref{lem:ang_erased_transverse_tails}.
Sum once with the powers and once without, in each case including
$6.25$ on the finite part. Add $10^{-5}$ to the quotient for
rounding, which suffices by the positive path count in
Lemma~\ref{lem:ang_tailpoly} since the denominator exceeds $39$.

\end{proof}

\subsection{Four centered polynomials at one site}

\begin{definition}[Marks through degree five]\label{def:ang_higher}
Use Definition~\ref{def:ang_cubic} and write $Z_2:=Z$. For $2\le n\le5$
define the lower triangular matrix $C$ and the centered sums by
\[
 C_{nk}:=\frac{(-1)^{n-k}\binom{n-1}{k-1}\binom{n-1+k}{n-1}}
 {\binom{2n-1}{n-1}},\qquad
 Z_n:=\sum_{k=2}^n C_{nk}t^{n-k}(T_k-t^k/k),
\]
where $T_k$ is as in Lemma~\ref{lem:ang_cubic_mass}.
In the marked sum take all four terms, using the differences of
$F$ in Definition~\ref{def:ang_long_mark} with coefficients
$a_{nlj}$ for $Z_n$. Take $a_{2lj}:=c_{lj}$, $a_{3lj}:=b_{lj}$.
The first twelve columns of $a_{4lj}/100$ and $a_{5lj}/10000$,
respectively, are
\[
 \begin{array}{*{12}{r}}
 74&0&0&0&25&0&0&-44&-79&-101&-142&-170\\
 24&12&-9&-16&-10&0&9&0&-23&-34&-36&-42\\
 0&5&6&0&-15&-19&-13&-7&-6&-3&0&0\\
 0&0&3&4&0&-2&-4&-6&-9&-9&-7&-7\\
 0&0&0&2&2&2&2&0&-2&-5&-6&-8\\
 0&0&0&0&1&1&2&1&0&-1&-2&-3\\
 0&0&0&0&0&1&1&1&1&1&1&0\\
 0&0&0&0&0&0&0&0&0&0&1&1
 \end{array}
\]
and
\[
 \begin{array}{*{12}{r}}
 45&38&0&0&0&0&0&0&-76&-100&-93&-32\\
 9&6&0&0&0&0&0&0&-11&-21&-27&-30\\
 0&3&0&-5&-7&-6&-6&-4&0&0&-4&-6\\
 0&0&2&1&0&-2&-4&-4&-2&-2&-2&-3\\
 0&0&0&0&0&0&-2&-2&-2&-2&-2&-2\\
 0&0&0&0&0&0&0&-1&-1&-1&-1&-1\\
 0&0&0&0&0&0&0&0&0&0&0&0\\
 0&0&0&0&0&0&0&0&0&0&0&0
 \end{array}.
\]
Take the final five columns in the same order to be
\[
 \begin{array}{*{5}{r}}
 -170&-170&-170&-170&-139\\
 -52&-70&-89&-90&-75\\
 -10&-19&-26&-28&-23\\
 -9&-12&-15&-17&-16\\
 -9&-11&-12&-11&-10\\
 -4&-6&-7&-8&-8\\
 0&-1&-2&-2&-3\\
 0&0&0&-1&-1
 \end{array},\qquad
 \begin{array}{*{5}{r}}
 -55&-100&-100&-100&-100\\
 -32&-34&-35&-34&-33\\
 -7&-6&-4&-5&-7\\
 -2&-1&0&-1&-4\\
 -2&-1&0&0&-1\\
 -1&-1&-1&-1&-1\\
 0&0&0&0&0\\
 0&0&0&0&0
 \end{array}.
\]
Use $\lambda:=0.916$ and the superscript $(17)$.
\end{definition}

\begin{lemma}[Four conditional variances]\label{lem:ang_higher_mass}
In billionths the seven bounds of Lemma~\ref{lem:ang_cubic_mass}
can be taken to be
\[
 8736.58,\quad4474.01,\quad1175.18,\quad45.55,\quad
 0.260,\quad0.414,\quad15.78.
\]
\end{lemma}
\begin{proof}
The conditional moment formulas of Lemma~\ref{lem:ang_cubic_mass}
hold through degree five by the same two integrals. Thus the four
$Z_n/t^n$ have mean zero and diagonal covariance with entries
\[
 (\nu_2,\nu_3,\nu_4,\nu_5):=(1/24,1/900,1/7840,1/198450).
\]
Indeed multiply the matrix with entries
$1/(i+k)+(i-1)!(k-1)!/(i+k)!-1/(ik)$ by $C,C^\top$ on the left
and right. For the first four bounds add two copies in
Lemma~\ref{lem:ang_long_mass} with densities $\nu_n t^{2n}$,
$n=4,5$. Their combined contributions are below
$561.746,267.918,60.815,3.909$, respectively.

For the remaining bounds use the marked cells of
Lemma~\ref{lem:ang_cubic_mass}. For each column $j$ put
\[
 h_n:=a_{nlj}t^{n-2},\qquad p:=hC,\qquad
 H(x):=\sum_{k=2}^5 p_k(x^{k-1}-1/k).
\]
The convex combination argument there gives the bound
$t_+^3\sup |H|^2$ after taking the maximum over the columns.
It suffices to keep columns $1$ through $15$ through $X$, and
$14$ through $17$ above $X$, since $a_{15}>X>a_{13}+25w$.
Use all columns for the test at $0.026$.
At the atom take also $t_+^3\sum_n\nu_n h_n^2$.
For positive $v$ let $u':=1-w'$ in the notation of that lemma.
Define
\[
 P(w',x):=\sum_{k=2}^5p_k((w')^kx^{k-1}+((u')^k-1)/k),
 \qquad b:=(p_k(u')^k)_{k=2}^5 C^{-1}.
\]
Use also the bound
\[
 t_+^3(\sup |P|^2+\sum_n\nu_n\sup |b_n|^2).
\]
Indeed the conditional mean is the average of $P$ with weights
$x$ and the centered low sum has coefficients $b$ on the four
normalized polynomials at the low total. The endpoint $u'=0$
can be taken by continuity. Maximize the whole bound over columns
before taking the smaller estimate.

For reproduction use tensor Bernstein coefficients of degrees
$3,5,4$ in $t,w',x$, omitting absent variables. On $[a,b]$
replace $X^i$ in degree $d$ at index $k$ by the mean product of
$i$ entries sampled without replacement from $d-k$ copies of $a$
and $k$ copies of $b$. Take the largest absolute coefficient.
For $H$ use eight equal subintervals of $[0,1]$. For $P$ keep the
single and multiple length rules there on the indicated intervals.
The two low tests use maxima below $0.006751,0.004316$ for the
marked density by this calculation. In the four positive sums
before the low allowances one obtains less than
$0.25890,0.38442,0.01215,15.779$ in order, with the third sum
for the separate outer test. Adding the first two allowances of
Lemma~\ref{lem:ang_long_mass} with the new density maxima gives
the assertions.
\end{proof}

\begin{lemma}[Mixed products through degree five]\label{lem:ang_higher_mixed}
For Definition~\ref{def:ang_higher} the positive translates of the unscaled ordinary and erased squares before multiplication cost at most $1.68,1.59$ billionths.
\end{lemma}
\begin{proof}
For $n=4,5$ put
\[
 h_n(y):=\sum_{k=2}^n C_{nk}t^{n-k}y^k,\qquad
 J_n(v):=\int_0^v h_n(y)\frac{\d y}y .
\]
Use $J_n$ for $J$ in Lemma~\ref{lem:ang_cubic_series} and
$J_n(t)-J_n(t-y)-h_n(y)$ for its hit polynomial.
Indeed the selected prime contributes $h_n(y)\d y/y$ and the
opposite choice at a hit uses the mean on total $t-y$.
The omitted lengths below $\epsilon$ cost $O(\epsilon)$ as before.

For each $n$ divide by $t^n$ and use the same three regions,
interval and triangle of that lemma. For the first two divisor
regions together, the third region, and the hit, respective
absolute bounds are
\[
 (1/112,151/7840,1/28),\qquad(73/58752,97/35910,2/315).
\]
These are the maxima of the absolute Bernstein coefficients by
the binomial formula there in degrees $8,20$ respectively.
Multiplying the divisor bounds by $2(26.8)/0.8$ and the hit bounds
by $2(26.8)(11/15)$ therefore allows
$1.41\int_{J_l}t^4\d t$ and $0.25\int_{J_l}t^5\d t$.
The weighted half variation and sum of weighted maxima for all
four sets of rows are below $0.07386,0.05907$ by the two finite
sums in Lemma~\ref{lem:ang_cubic_series}.

For reproduction use the same $399408$ frequency pairs, keeping
the four polynomials separate. For the two added polynomials
use the endpoint rule of Lemma~\ref{lem:ang_mark_series} to
absolute error below $10^{-22}$ before conversion on each marked
entry, with floor $10^{-12}$ there. This preserves the relative
error bound in units of the positive expansion. Group by marked
frequency, interval and polynomial before multiplying by $W_1$
as in Lemma~\ref{lem:ang_tilted}.
For the translates the sums of $H_l,H_l(J_l')^2$ in
Lemma~\ref{lem:ang_omit_norms}, including the two additional
densities as in Lemma~\ref{lem:ang_higher_mass}, are below
$514.430,17.805$ at $T:=8$ by the exponential integrals there.
\end{proof}

\begin{lemma}[Comparison through degree five]\label{lem:ang_higher}
For every fixed admissible $33$-tuple the weight of
Definition~\ref{def:ang_higher} satisfies $A^{(17)}>0.5590640728$.
\end{lemma}
\begin{proof}
The support and conditional means used in Lemma~\ref{lem:ang_cubic}
are unchanged, so the same minimization and vanishing pairings
apply. Use billionths and put
\[
 (m,h,j,t_i,t_o):=(8736.58,4474.01,1175.18,0.260,0.414),
 \qquad t:=t_i+t_o .
\]
The coefficient $d_1$ of Lemma~\ref{lem:ang_long_mark} satisfies
$d_1<3072.40$ by substitution with roots rounded up at $10^{-19}$.

For the prime cost use $45.55,15.78$ in place of $41.64,16.24$
in Lemma~\ref{lem:ang_cubic}. This gives bounds $z:=4587$,
$q:=52.31$ and $64$ for the two squares before scaling and the
positive increment. The high range estimate persists since
$(\sqrt{0.036405}+\lambda\sqrt{10^{-9}z})^2<0.038$.
With $15.78,64$ in $F_*,G_*$ the fee is below $2206.90$.
Substitution in the prime cost of that lemma gives less than
$1353$. Subtract this from the prime estimate $A^{(10)}>0.5590654258$
of Lemma~\ref{lem:ang_marked_insert}, in the same units.
\end{proof}

\subsection{Bounds between the interpolation nodes}

\begin{lemma}[Site bounds from adjoining nodes]\label{lem:ang_node_sites}
For $p<20$ at damping five take the coefficient bounds $v_k$
of Definition~\ref{def:ang_arguments} for one active entry, before
the list recurrence. Let $s$ be the maximum modulus over the
$169$ row pairs, $800$ residues and eight nodes of the exponential
entry at $(\theta,\omega)=(0,1)$. In the whole transverse tail
one may replace $v_0$ by
\[
 \min(v_0,s+0.0097(v_1+v_2)+2\cdot10^{-10}).
\]
\end{lemma}
\begin{proof}
Keep a fixed residue and row pair. In the variable $x$ of
Definition~\ref{def:ang_grid}, the first derivative has modulus
at most $v_1$ and the second at most $2v_2$ by the product rule
in Lemma~\ref{lem:ang_tailpoly}. The outer two intervals have
length below $0.0097$. On each of these compare with the closest
node. Between consecutive nodes use the linear interpolant, of
modulus at most $s$. Its error is at most $v_2$ times the product
of the distances to the two nodes, by taking the real component
in the direction of the error. The node spacing is at most
$\sin(\pi/16)<0.196$, and $0.196^2/4<0.0097$.
For the finite evaluation take the maximum as above with
Lemma~\ref{lem:ang_siteerrors}. The addition covers the site
errors and rounding of the moduli. This estimate also bounds
the constant term used with any derivatives in the product rule.
\end{proof}

\begin{lemma}[Two tails at damping five]\label{lem:ang_node_tails}
For $p<204$ the row factors of Lemma~\ref{lem:ang_row_factor}
apply to the finite tail products below with exponent $21$ in the ordinary sum and $20$ on erasure.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:ang_node_sites} in the positive recurrence of
Lemma~\ref{lem:ang_tailpoly}, retaining all higher coefficients.
For $p<80$ in the ordinary sum use $2^{-15}[y^8]Z_p$ in
Lemma~\ref{lem:ang_ordinary_transverse_tail}.

For $80\le p<204$ in the ordinary series, and $0\le p<204$ in
the erased series, use the finite sum in Lemma~\ref{lem:ang_erased_transverse_tails}
with the respective transforms through $q=11099$. Inside the
two row sums, multiply each product by $(b_{ih}/b)^m$ as in
Lemma~\ref{lem:ang_row_factor}, using the addition $10^{-10}$
of Definition~\ref{def:ang_arguments} in both moduli. Take
$m:=21,20$ respectively, since deletion loses at most one
untouched factor. For the remaining terms apply the bound of
Lemma~\ref{lem:ang_far_rows} with $v_p:=22201-p$ and $\sigma_p$
in place of $6.25$, without the row factor. Both frequency indices
are at least $21998$, so the same constants apply.

Sum in $q$ first for each row pair and then apply $G_{bd,p}(0)$
with the indicated power. For the infinite remainder sum the four
products for each $p$.
\end{proof}

\subsection{Radial decay in the mixed sums}

\begin{lemma}[Radial factors for a mark]\label{lem:ang_rad_mark}
In the first four ranges of Lemma~\ref{lem:ang_eight_series} we can use
the two radial bounds below in the tail estimate of Lemma~\ref{lem:ang_mark_series}.
\end{lemma}
\begin{proof}
In each of the first four ranges of Lemma~\ref{lem:ang_eight_series}
put $F:=3.9269(2Q_5(p)-d)$ with $d$ the exclusive upper index.
In the tail product of Lemma~\ref{lem:ang_mark_series} replace
$\sqrt{0.8}(45.21)$ and $\sqrt{0.8}(4.32)(0.261)$ respectively by
\[
 \frac{355.86+204638/F}{\sqrt{3.9269F}},\qquad
 \sqrt{0.8}(4.32)\frac{44.76}{F}.
\]
Indeed, for either order let $k:=2q+1\pm p$. By the knot sums of
Lemma~\ref{lem:ang_ordinary_transverse_tail} the sum of absolute ordinary row transforms
is at most $(355.86+204638/F)/(3.9269|k|)$. Also
\[
 \sum_{q\ge Q_5(p)}\sum_{\pm}(3.9269|2q+1\pm p|)^{-2}
 \le\frac1{3.9269F},
\]
by integrating the convex inverse square over the unit intervals
about $q+1/2$ with $p$ replaced by $d$ in the smaller frequency.
This gives the first replacement by Cauchy--Schwarz.
For the second retain Parseval for the erased rows and integrate
$W_1$ by parts. Its amplitude on $[0,Y]$ decreases from below
$22.38$ by Lemmas~\ref{lem:ang_coord} and~\ref{lem:ang_mark_series},
so its variation including the endpoints is below $44.76$.

For the four polynomials use the weights $0.07386,0.05907$ of
Lemma~\ref{lem:ang_higher_mixed}, keeping the final range unchanged.
Here the first four products use the box bounds to power $25$
and $r:=0.28$ as in Lemma~\ref{lem:ang_long_series}.
\end{proof}

\subsection{A second direction with short support}

\begin{definition}[A short mark]\label{def:ang_short_u}
Use $Z_2$ of Definition~\ref{def:ang_higher} in the uncut sum
of Definition~\ref{def:ang_eight}, with the same eight intervals,
$n,w,a_0,\ldots,a_4$. End at $a_5:=0.2075$ and take
\[
 10(c_{lj})_{l\le8,j\le5}:=
 \begin{pmatrix}
 4&5&6&3&3\\
 3&3&5&4&5\\
 0&3&3&4&6\\
 0&0&2&3&5\\
 0&0&2&2&4\\
 0&0&0&2&3\\
 0&0&0&1&2\\
 0&0&0&0&1
 \end{pmatrix}.
\]
Denote this sum by $u$. It is supported through total $0.213$.
Take the first ten entries of $r$ from $e_6$ and solve for the
last two so that $(M^+r)_{11}=(M^+r)_{12}=0$.
For $f,f_0,\lambda$ of Definition~\ref{def:ang_higher} put
\[
 \begin{aligned}
 z_\lambda&:=z+\lambda((e_1+e_6)D(f)+(e_{11}+e_{12})D(f_0)),\\
 P_\lambda&:=H(z_\lambda)_I,\qquad
 z_{\rm s}:=z_\lambda+rD(u),\\
 w_x^{\rm s}&:=z_{\rm s}^\top M^+z_{\rm s}
 +P_\lambda^\top(V_4-V_0)P_\lambda .
 \end{aligned}
\]
Use the same superscript for the means, loss and budget.
\end{definition}

\begin{lemma}[Short products]\label{lem:ang_short_u}
In billionths $(u,u)<76.11$, $(u,f)<60.23$,
$(\mathcal Iu,\mathcal Iu)<28.54$ and $(\mathcal Iu,\mathcal If)<99.17$.
\end{lemma}
\begin{proof}
Only $Z_2$ in $f$ contributes by Lemma~\ref{lem:ang_higher_mass}.
Use Lemma~\ref{lem:ang_eight_norm} with $140000$ cells of width
$d_0:=0.000002$. For each row bound both radial factors from
above on $[jd_0,(j+33)d_0]$ by taking right endpoints in the
positive jumps and left endpoints in the negative jumps of the
distribution function expansion. Replace negative bounds by zero.
This suffices also in the mixed products since the radial factor
of $u$ is nonnegative. For insertion convolve each reversed bound
with $q$ of Lemma~\ref{lem:ang_omit_norms} and reverse again
before multiplying. Use $32$ unmarked squared factors for the
ordinary sum and $31$ for insertion, with multipliers $33,1056$
respectively. Rounding the positive convolution coefficients up
at $10^{-43}$ gives bounds
$76.109,60.224,28.539,99.161$ in order.
\end{proof}

\begin{lemma}[Short translated squares]\label{lem:ang_short_u_tail}
For $u$ the unscaled translate costs are below $0.061,0.034$
billionths. The weighted half variation and sum of maxima are below $0.005,0.00491$.
\end{lemma}
\begin{proof}
In the tilted sums of Lemma~\ref{lem:ang_omit_norms} take $T:=8$, endpoint $0.213$
and the maxima and first nonzero columns as in
Lemma~\ref{lem:ang_eight_norm}. The sums of $H_l,H_l(J_l')^2$
are below $18.398,0.37178$, giving the translated bounds.

For the mixed sums $C_D(u),C_N(u)$ use Definition~\ref{def:ang_mark_series}
with the five columns of Definition~\ref{def:ang_short_u} and just the
sixth row of $M$ in $d_{\ell j}$.
Use the same frequency pairs and grouping as in
Lemma~\ref{lem:ang_higher_mixed}. In Lemma~\ref{lem:ang_cubic_series}
weight each row by $17\int_{J_l}t^2\d t$. Summing the absolute jumps
and taking the maximum of each row give weighted half variation
below $0.005$ and sum of maxima below $0.00491$.
\end{proof}

\begin{lemma}[Comparison with two directions]\label{lem:ang_short_u_ratio}
The weight of Definition~\ref{def:ang_short_u} is nonnegative and satisfies
$A^{\rm s}>0.5590638645$.
\end{lemma}
\begin{proof}
In the minimization of Lemma~\ref{lem:ang_second_min} the terms
added to the first square by $rD(u)$ are independent of the last
two coordinates of $z_\lambda$. Consequently the increment in the
minimum on adding the second form is still $S(V_4)-S(V_0)$ on the
first two entries of $P_\lambda$. This is positive definite by
Lemma~\ref{lem:ang_fourth_matrix}. The limits follow as in
Lemma~\ref{lem:ang_mark_dn}, since its support is shorter and
its conditional mean given the site totals is zero.

Use $I,J,H$ of Definition~\ref{def:ang_residual} and put
\[
 \begin{aligned}
 C&:=M^+-S_*,\qquad R:=H^\top(C_{II}-C_{IJ}C_{JJ}^{-1}C_{JI})H,\\
 v&:=RHr_I,\quad c:=(Hr_I)^\top v,\quad
 \rho:=r^\top M^+r,\quad \sigma:=r^\top M^+(e_1+e_6).
 \end{aligned}
\]
By rational elimination $v_3=v_4=0$, $-0.990<v_1<-0.989$,
$c>-0.994$, $3.50<\rho<3.501$ and $1.385<\sigma<1.386$.
At a prime the new vector still gives
zero on $S_*$ by Lemma~\ref{lem:ang_prime_support}. Minimize over
$J$ in the first form with $S_*$ subtracted. Adding the second
form gives
\[
 P_\lambda^\top(C_4+T^\top Q_4T)P_\lambda
 +2D(u)v^\top P_\lambda+cD(u)^2,
\]
where the first term uses $R+V_4-V_0=C_4+T^\top Q_4T$
as in Lemma~\ref{lem:ang_fourth_matrix}. Keep the estimate of
Lemma~\ref{lem:ang_higher} for this term. In the two additional
terms the combined total is at most $0.213+Y=0.4996$.
Lemmas~\ref{lem:dist_local} and~\ref{lem:prime_mean} therefore
give the ordinary inserted products. Those with $F_V,F_U$
vanish by Lemma~\ref{lem:ang_mark_norm} and the mark in the
leading pair of $P_\lambda$ occurs only in its first entry.
In billionths the additional prime cost is thus below
\[
 2(0.990)\lambda(99.17)+0.994(28.54)<208.3
\]
by Lemma~\ref{lem:ang_short_u}.

Apply this cost to Lemma~\ref{lem:ang_higher}.
\end{proof}

\subsection{Longer probe lists with fixed radial rows}

\begin{definition}[A family of $320$ lists]\label{def:ang_rk}
Keep the radial and angular factors and retained roots of
Definition~\ref{def:ang_room_pair}. Use the lists of \texttt{D025}.
Take $E_K,M_K$ and the first ten entries of $b_K$ from
\texttt{D026}, \texttt{D027} and \texttt{D028} in Definition~\ref{def:rep_variants},
respectively, in units of $10^{-14}$.
\end{definition}

\begin{definition}[Long probes]\label{def:ang_rk_probes}
In Definitions~\ref{def:ang_matrix} and~\ref{def:ang_probe_data} use
Definition~\ref{def:ang_rk} with at most eight entries per list.
Put $g_6:=834000$, $g_7:=13344000$ and $g_8:=226848000$.
Let $z_K$ be the column of Definition~\ref{def:ang_weight} with these changes.
Keep the $500$ pairs of Definition~\ref{def:ang_contrast_row}.
\end{definition}

\begin{definition}[Change in the minimum]\label{def:ang_rk_difference}
Use subscript $K$ for the new matrices, vectors and sums. For $H,I,J$
of Definition~\ref{def:ang_residual} set
$\mathcal S_K(C):=H^\top(C_{II}-C_{IJ}C_{JJ}^{-1}C_{JI})H$,
$R_K:=\mathcal S_K(M_K^+-S_*)-V_0$ and
$\delta_K:=\mathcal S_K(M_K^+-S_*)-\mathcal S_K(M^+-S_*)$.
Here $M^+$ uses \texttt{D016}.
\end{definition}

\begin{definition}[Multipliers for the longer lists]\label{def:k_multiplier}
Take $b_K,\zeta_K$ as in Definition~\ref{def:ang_corrected_weight} with
Definition~\ref{def:ang_rk}. Apply Definitions~\ref{def:choice_data}
and~\ref{def:choice_multiplier} to this family with $\tau_*:=0.93867$.
Write $Q_K,d_K,u_{*,K}$ for the resulting matrix and vectors.
\end{definition}

\begin{lemma}[Positivity of the square]\label{lem:k_square}
We have $10^{-14}<1-\zeta_K<2\cdot10^{-14}$ and $Q_K\succeq0$.
\end{lemma}
\begin{proof}
For the first inequalities solve the last two equations of
Definition~\ref{def:ang_corrected_weight} over the rationals using
\texttt{D027} and \texttt{D028}, and evaluate $b_K^\top M_K^+b_K$.
The orthogonality of the shell increments in Lemma~\ref{lem:ang_contrast_formula}
writes the quadratic form as $\zeta_K$ times the integral of a real square.
\end{proof}

\begin{definition}[Weight for the longer lists]\label{def:ang_rk_weight}
Take $f,f_0$ of Definition~\ref{def:ang_higher} before scaling,
$\lambda:=0.956$ and
\[
 z':=z_K+\lambda((e_1+e_6)D(f)+(e_{11}+e_{12})D(f_0)),\qquad P':=Hz'_I.
\]
Use Definitions~\ref{def:ang_contrast_row}, \ref{def:ang_correction_sum}
and~\ref{def:ang_corrected_weight} with the data of Definition~\ref{def:ang_rk}.
Replace $c'_j,\tau_*$ by those of Definition~\ref{def:k_multiplier} and put
\[
 w_x^{(18)}:=(z'-\tau_*b_K T_{x,K})^\top M_K^+(z'-\tau_*b_K T_{x,K})
 +(P')^\top(V_4-\delta_K-V_0)P'.
\]
Use superscript $(18)$ in Definitions~\ref{def:ang_means}
and~\ref{def:ang_quot}.
\end{definition}

\begin{lemma}[The minimum on the empty lists]\label{lem:ang_rk_min}
The weight $w_x^{(18)}$ is nonnegative. At a prime site it is bounded
below by $(P')^\top(C_4+T^\top Q_4T)P'$ with $T$ as in
Lemma~\ref{lem:ang_second_min}.
\end{lemma}
\begin{proof}
The first column of $E_K$ is the first coordinate vector by
Definition~\ref{def:rep_paircols}.
Use the integer elimination of Lemma~\ref{lem:ang_matrix} after
multiplication by $10^{14}$. Use the three matrices in the order
\[
 M_K,\qquad M_K^+,\qquad M_K^+-S_*-B_*^{\rm mat}.
\]
Their counts of positive leading minors, the numbers of digits
in their determinants and the residues of their determinants
modulo $1000003$ are respectively
\[
 (10,12,12),\qquad (102,118,118),\qquad (124980,854111,664343).
\]
The last two rows of $M_K^+$ agree with those of $M^+$ and vanish
on $J$. Thus $R_K,\delta_K$ vanish off their first two rows and
columns. For reproduction, solve against each of the first two
columns of $C_{JI}H$ in $\mathcal S_K(C)$ by rational elimination.
The upper triangle of the nonzero block
of $\delta_K$ satisfies the componentwise bounds
\[
 \begin{aligned}
 (-2.07,2.20,-2.25)&<10^{13}((\delta_K)_{11},(\delta_K)_{12},(\delta_K)_{22})\\
 &<(-2.06,2.21,-2.24).
 \end{aligned}
\]

In the minimization over the last two coordinates in
Lemma~\ref{lem:ang_second_min} the increment in the minimum is
$S(V_4)-S(V_0)$ less the leading block of $\delta_K$. This
is positive definite by the two rational pivots, both above
$10^{-9}$. The minimization applies for every $T_{x,K}$ since
$M_K^+b_K$ vanishes on the last two coordinates. This proves
nonnegativity. At a prime the correction vanishes by the same
centering as in Lemma~\ref{lem:ang_preserve}. We have
$(z')^\top S_*z'=0$ since $S$ is skew and entries $1,6$ have
zero rows in $S_*$. Minimize over $J$ with $z'_I$ fixed.
The resulting matrix in $P'$ is
\[
 R_K+V_4-\delta_K=\mathcal S_K(M^+-S_*)+V_4-V_0=C_4+T^\top Q_4T,
\]
where the first step uses Definition~\ref{def:ang_rk_difference}
and the second uses Definition~\ref{def:ang_residual} since
the subtracted comparison uses only $I$.
\end{proof}

\begin{lemma}[Limits for the longer lists]\label{lem:ang_rk_limits}
The limits $D^{(18)},N^{(18)}$ exist and $0\le A^{(18)}\le33D^{(18)}$.
The correction adds $-2\tau_* C_K+\tau_*^2G_K$ to $D^{(18)}$ and leaves both other means unchanged.
\end{lemma}
\begin{proof}
Enumerating the ranks of \texttt{D025} gives distinct nondecreasing lists
of at most eight probes and total length at most $0.213$ each.
The first list is empty with exponent zero. Thus Lemma~\ref{lem:ang_sample} still uses
$2(Y+0.213)=0.9992$. Products select at most sixteen positions.
The partitions in Lemma~\ref{lem:dhl33_hit_limit} still form a
fixed finite set, with one or two selections per site as before.
After erasure at least $32-16=16$ untouched sites remain. In
Lemma~\ref{lem:ang_product} keep one untouched factor and use
$O(\log^{16}(2+R))$ for the numerator below the split. The
dyadic bound is summable since $\sum_{j\ge0}(1+j)^{17}2^{-j}<\infty$.
Above the split the same power saving absorbs
$(\log\mathcal L)^{O(1)}$. This proves the product limits, with
the same null boundary argument and the derivative of
Lemma~\ref{lem:ang_delete}. The translation argument uses the same
untouched factors and positivity of $M_K$. Thus on the $M_K^0$ part
before correction we may apply Lemmas~\ref{lem:ang_translate}
and~\ref{lem:ang_mark_dn}. For the mixed product
with the mark, $2Y-0.142+0.213<0.8$ still excludes every difference
translate. Absolute summability for this product follows from
the bounds in Lemma~\ref{lem:ang_rk_mixed} below. The square of the mark
uses the bare diagonal as in Lemma~\ref{lem:ang_mark_dn}.

The correction vanishes on erasure and at a prime by the exact
one-site centering. In its mixed product with a list there are at
least $25$ untouched positions, so the convergence proof of
Lemma~\ref{lem:ang_contrast_limit} applies. The last two entries
of $M_K^+b_K$ vanish. For the product of $T_{x,K}$ with $D(f)$,
the sampling exponent is at most $0.499+Y<1$ by
Lemma~\ref{lem:ang_preserve}. In the bare product with $D^\circ$
the extra coincidences of a prime at distinct sites cost
$O(\sum_{p>w_0}p^{-2})=o(1)$, with $w_0$ the small prime cutoff
of Definition~\ref{def:ext_measure}. The remaining diagonal pairs $f$
against functions of the site totals. The cell averages converge
by Lemma~\ref{lem:ext_mask_coordinate}, and the limiting pairing is zero
by the conditional means of Lemma~\ref{lem:ang_higher_mass}.
The added form on $P'$ does not use the correction. Thus the two formulas of
Lemma~\ref{lem:ang_contrast_formula} give $-2\tau_*C_K+\tau_*^2G_K$
with $C_K,G_K$ the mixed and square terms there.
The remaining products are bare products by
Lemma~\ref{lem:dhl33_bare}. The prime inequalities follow by
nonnegativity.
\end{proof}

\begin{definition}[Trial for the longer lists]\label{def:k_trial}
Use Definitions~\ref{def:trial_assembly}--\ref{def:trial_bounds} with
$Q_K,d_K$, the two finite evaluations in Lemma~\ref{lem:ang_rk_contrast}
and $\gamma:=0.0001$. Use the same trial vector $v$ also in
Lemma~\ref{lem:ang_rk_projection_error}.
\end{definition}

\begin{lemma}[Correction with the longer lists]\label{lem:ang_rk_contrast}
For Definition~\ref{def:ang_rk_weight} we have
$2\tau_*C_K-\tau_*^2G_K>0.0001859264$.
\end{lemma}
\begin{proof}
Write $Q=Q_K$, $d=d_K$ and $u=u_{*,K}$ throughout this proof.
Then $\tau_*^2G_K=u^\top Qu$, while $\tau_* C_K$ equals $d^\top u$
plus the tail with $|k|>6000$.
Expand Definition~\ref{def:ang_contrast_poly} as in
Lemma~\ref{lem:ang_contrast_major}. There are $774$ sorted sublists,
of which $747$ give a nonzero entry.
Summation over both blocks bounds the monomial moduli by
\[
 \mathscr M(s,t):=\sum_{j=0}^8 c_j s^{33-j}t^j,\qquad
 (c_j)_{j=0}^8:=(2,11,152,1190,3327,4152,2981,1182,349).
\]
Here $s,t$ bound the untouched and active moduli. In particular
the coefficient sum at degree one is below $10.99993$.

For $|k|>6000$ use $s:=1000/|k|$ and $t:=3.3$ from
Lemma~\ref{lem:ang_contrast_tail}. The sum of the radial moduli
over $i,d$ is below $0.0077$ by the knot bound of
Lemma~\ref{lem:ang_rad_mark} with $F:=3.9269(12000)$ and index $2k$.
By Definitions~\ref{def:choice_multiplier} and~\ref{def:k_multiplier},
$\sum_j |a_j(u)|\le\sqrt{500}/50<0.45$. The tail of $\tau_*C_K$ is below
\[
 2.5(0.45)(0.0077)(12000/24)\mathscr M(1/6,3.3)<9\cdot10^{-13}
\]
by integration of $(6000/x)^{25}$ in both directions. Thus for
$\|v\|_2\le1/50$, Lemma~\ref{lem:k_choice} gives
\[
 2\tau_* C_K-\tau_*^2 G_K
 \ge 2d^\top v-v^\top Qv-2.2\cdot10^{-12}.
\]

In Definition~\ref{def:k_trial} use both square kernels for each
$j\le l$ as in Lemma~\ref{lem:ang_contrast_numbers}.
Use the polynomial $\mathscr M$
in the five omission tests with threshold $5\cdot10^{-12}$. At each
retained node form the $774$ products in increasing degree,
including predecessors with zero coefficients. Group each block over
nodes before multiplication by the radial transforms. There are
$7496313$ triples $(j,k,i)$ with a retained node.

Evaluating both finite sums at the trial vector gives
\[
 \begin{aligned}
 \|v\|_2&<0.00591,\quad L_v<0.042741,\quad C_+<32.6091,\\
 X_v&>0.000186091230,\qquad Y_v<0.000186087750,\qquad F_v>0.000186094709.
\end{aligned}
\]
The same Cholesky check as in Lemma~\ref{lem:ang_contrast_numbers}
gives a maximum absolute row sum below $10^{-6}$. The four bounds on
$\|v\|_2,L_v,C_+$ and $F_v$ suffice here.

The omission cost in $d^\top v$ is below
$2.5(0.042741)711(3.5)(5.1)10^{-12}$ as in
Lemma~\ref{lem:ang_contrast_numbers}. At a retained node the untouched modulus exceeds $0.18$.
Indeed $\mathscr M(0.18001,3.301)<1.5\cdot10^{-12}$,
so the last omission test discards every smaller value.
For retained nodes the error
in units of the positive product is at most
\[
 (1+10^{-12}/0.18)^{25}(1+12\cdot10^{-12}/0.05)^8(1+10^{-11})-1
 <2.069\cdot10^{-9}.
\]
The first two factors use Lemma~\ref{lem:ang_contrast_fft} with
at most eight active entries. The last covers the transform errors and
arithmetic. Even $774$ sequential additions cost less than $10^{-13}$
in units of the positive sum, with paired sums
over nodes, rows, frequencies and tests. Allowing for the positive
sum as well gives $C_+<32.6092$. Thus the error in $d^\top v$ is below
$68.8246\cdot10^{-9}$. For the square the error is below
\[
 4(1.000001)(0.042741)^2(3.5)
 (33(1.24)^{32}10^{-12}+(1.24)^{33}10^{-11})<1.1334\cdot10^{-9}.
\]
Subtracting twice the first error, the square error and
$2.2\cdot10^{-12}$ proves the claim.
\end{proof}

\begin{lemma}[Block errors for the longer lists]\label{lem:ang_rk_blocks}
At damping five the direct and interpolated block errors are at most
$8\cdot10^{-14}C_{jk}+10^{-120}$ ordinarily and $10^{-13}C_{jk}+10^{-120}$ on erasure.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:dhl33_abs_rec} with the centers of
Definition~\ref{def:ang_recenter}. For the other evaluations
below allow also $(\theta,\omega)=(0,0)$. Subset expansion by
Lemma~\ref{lem:dhl33_recenter} gives $320$ lists at $(1,0)$,
$747$ at $(0,0)$ and $774$ at each other center. These counts
include all sorted sublists obtained by retaining the positions
whose change of center vanishes and any subset of the rest.
The three numbers of unordered pairs with repetition are
$51360,279378,299925$. After combining both orders for distinct
lists as in Lemma~\ref{lem:ang_block_round}, the absolute
coefficients are below $1.28$. Indeed for rows $u,v$ of $TE_K$
and each block $A$ of $M_K$, evaluate $u(A+A^\top)v^\top$
over the rationals, dividing by two on the diagonal. The maximum
modulus over all five centers and three blocks is below $1.277298$.

Apply Lemma~\ref{lem:ang_order_round} with sixteen selections.
In units of the positive product the input allowance is
\[
 (1+1.12\cdot10^{-16})^{33}(1+1.95\cdot10^{-15})^{16}-1
 <3.49\cdot10^{-14}.
\]
This also applies after replacing one site by a direction,
allowing the direction error separately.
Store the normalized recurrence and its derivative as in
Lemma~\ref{lem:ang_block_round}, adding the final terms by
index modulo $2048$ and then in pairs. There are at most
$147+11=158$ additions on a path at this stage since
$\lceil299925/2048\rceil=147$.
The ordinary recurrence needs at most $64$ additions since the
product of the remaining lengths drops by at least the length of
the opposite list at every deletion. The differentiated
recurrence needs at most $2(64)+16=144$ by the product rule.
Thus the two signed arithmetic allowances are
$\gamma_{400},\gamma_{520}$ since
\[
 2.42(33)+80+64+158+4<400,\qquad 2.42(33)+80+144+158+4<520 .
\]
Here $80$ covers the real products and conversions, including
the divisions in the empty pair and the multiplicities, and
$4$ covers a direction. Use $\gamma_{1200}$ for the positive
calculation, allowing also the moduli. Adding the input error to
each signed allowance and dividing by $1-\gamma_{1200}$ gives
the two constants. For underflows use the same amplification
bound with $33^{16}$ in place of $33^{12}$, still below $10^{170}$
including the list sums.
\end{proof}

\begin{lemma}[Derivatives from four nodes]\label{lem:ang_rk_secant}
For $0\le p<80$ fix one active site at center $(0,1)$.
Use its Taylor bounds $v_j$ of Definition~\ref{def:ang_arguments}.
Put $a:=x_0$, $b:=x_2$, $c:=x_5$, $d:=x_7$ from
Definition~\ref{def:ang_grid}. Take the maximum over the $800$
residues and $169$ row pairs of each of the following moduli for
the site $F$ as a function of $x$,
\[
 \begin{array}{ll}
 s_0:& F(a), F(b), F(c), F(d),\\
 s_1:& F[a,d],\\
 s_2:& F[a,b,c], F[b,c,d],\\
 s_3:& F[a,b,c,d].
 \end{array}
\]
Here brackets denote divided differences. Starting with $w_j:=v_j$
for $j\ge4$, one may use the following Taylor bounds with
$\epsilon:=10^{-9}$,
\[
 \begin{aligned}
 w_3&:=\min(v_3,s_3+2w_4+\epsilon),\\
 w_2&:=\min(v_2,s_2+2w_3+\epsilon),\\
 w_1&:=\min(v_1,s_1+w_2+\epsilon),\\
 w_0&:=\min(v_0,s_0+0.01w_1+0.078w_2+\epsilon).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
For fixed phases, divided differences of order $j$ on $[0,1]$
are bounded by the maximum modulus of $F^{(j)}/j!$. For distinct
nodes subtract the interpolating polynomial, take the real component
in the direction of the leading coefficient and apply Rolle's theorem
$j$ times. Take limits for coincident nodes. Moving an argument from
$u$ to $t$ changes such a difference by $t-u$ times the difference
of order $j+1$ with both arguments included, by the recursion.
Move all arguments to $t$. The sums of distances are at most
$2,2,1$ in orders $3,2,1$ respectively by convexity in $t$ and
$a+d=b+c=1$. This proves the first three replacements in order.
For the last use the nearest endpoint on the two end intervals
of length below $0.01$. On the other intervals compare with the
linear interpolant as in Lemma~\ref{lem:ang_node_sites}, since
the largest spacing is below $0.556$ and $0.556^2/4<0.078$.

For the finite evaluation use Lemma~\ref{lem:ang_siteerrors} and
evaluate each node distance before binary64 conversion. The distance
denominators at successive orders are above $0.21,0.76,0.98$.
The allowance $\epsilon$ covers the input and rounding errors.
Indeed the site moduli are below $500$ as in
Lemma~\ref{lem:ang_block_round}, and the differencing and taking
moduli cost less than
$(6\cdot10^{-17}+500\gamma_{30})\,8/(0.21\cdot0.76\cdot0.98)$,
with $\gamma_j$ of that lemma. Apply the final factor of
Lemma~\ref{lem:ang_tailpoly} also to the positive calculations with
these bounds.
\end{proof}

\begin{lemma}[Tails for the longer lists]\label{lem:ang_rk_tails}
For the sums $S_K^D,S_{5,K}$, in millionths, the respective
absolute errors for $p\ge204$ are below $0.62485,0.10452$. For
$p<204$ the errors beyond the direct range are below
$0.02505,38.053$, respectively, after including the ordinary
interpolation $I_K$ of Definition~\ref{def:ang_interp}.
\end{lemma}
\begin{proof}
Repeat the positive evaluations of Lemma~\ref{lem:ang_tailpoly}
with the new coefficients. With at most $299925$ pairs, the
path count there is still below $10^8$ and the final factor
$1.001$ suffices. Take $m:=17$ for the ordinary sum and $m:=16$
on erasure. At least $m$ untouched factors remain in every
term. Thus use the multiplier $(b_{ih}/b)^m$ of
Lemma~\ref{lem:ang_row_factor} for each row pair in the finite radial sums
for $204\le p<800$. Omit the multiplier in the corresponding
infinite remainders and for $p\ge800$.

For $204\le p<800$ use $(\theta,\omega)=(0,0)$ and
Definition~\ref{def:ang_long} as in Lemma~\ref{lem:ang_long}.
In the order of the two sums the weighted finite contributions
through $q=10849$ are below $0.61468,0.10428$ and the
remainders of Lemma~\ref{lem:ang_far_rows} are below
$0.00788,0.00001$. For $p\ge800$ use $93/p$
for the untouched entry and the nonincreasing bounds of
Lemma~\ref{lem:ang_long} on the other entries. Hence the values
$G_{bd}$ at $800$ times $(800/p)^m$ suffice. With these bounds,
for $800\le p<1400$ sum the products in
Definition~\ref{def:dhl33_far_rows} through $q=10574$. For the
remainder use Lemma~\ref{lem:ang_far_rows} with $v_p:=21151-p$
and $19752$ in place of $20902$ in the ordinary $K_b$. Indeed
$v_p\ge19752>19700$ and the largest finite index is $22548$.
For $p\ge1400$ use
\[
 5\sum_{b,d}M_b M_d G_{bd}(V_{800})(800/1400)^m(1+1400/(m-1)),
\]
where the first factor with $M_b M_d$ uses Parseval as in
Lemma~\ref{lem:ang_long}, and the two factors after the block
bound sum the decreasing power by its first term and integral.
The finite, remainder and Parseval contributions in millionths
are less than
\[
 (0.001636,0.000014,0.000014),\qquad
 (0.000069,10^{-9},0.000048)
\]
respectively. Adding to the first range and multiplying by $1.001$
proves the longitudinal assertions.

For the transverse errors use $(0,1)$ and
Lemma~\ref{lem:ang_node_sites} at $p<20$ with the original
upper coefficients in positive degrees. For ordinary interpolation
through $p=79$ use the bounds of Lemma~\ref{lem:ang_rk_secant} instead.
The sums of $2^{-15}[y^8]Z_p$ of Lemma~\ref{lem:ang_ordinary_transverse_tail}
through $p=19$ and from $20$ through $79$ are below
$6.44\cdot10^{-8},1.03\cdot10^{-10}$. For $80\le p<204$ in the ordinary
series and $0\le p<204$ in the erased series use the two
sums of Lemma~\ref{lem:ang_node_tails} with the indicated
powers $m$. The finite terms through $q=11099$ are below
$0.00797,36.226$, and the remaining terms are below
$0.01704,1.788$. Thus the two errors are below
\[
 1.001(6.46\cdot10^{-8}+0.00797+0.01704)<0.02505,\qquad
 1.001(36.226+1.788)<38.053 .
\]
\end{proof}

\begin{definition}[Interpolation of a block]\label{def:ang_rk_fold}
At each $p,r$ of Definition~\ref{def:ang_grid} let
$P_{bd,j}^{ih}$ denote the ordinary block of
Definition~\ref{def:ang_poly} at node $x_j$ and row pair $i,h$.
Write $Z_{bd,l}^{ih}$ for $Z_{ih}$ of
Lemma~\ref{lem:ang_knot_node} at node $x_l$, with block order $b,d$.
For $m=6,8$ keep $P_{bd,l}^{ih}$ at $0\le l<m$.
At $l\ge m$ use the indices $J_p$ given below,
\[
 J_p:=
 \begin{cases}
  \{0,1,2,3,4,5\}&0\le p<13,\\
  \{0,3,5\}&13\le p<80.
 \end{cases}
\]
Set $t_{lj}^{(m)}:=\ind_{j=l}$ if $l<m$. Otherwise take
$t_{lj}^{(m)}:=\prod_{v\in J_p,\,v\ne j}(x_l-x_v)/(x_j-x_v)$
for $j\in J_p$ and zero elsewhere. Put
\[
 I_{K,m}:=\Re\sum_{p,r,b,d,i,h}\frac{\sigma_p}{\Omega^2}
 \sum_{l=0}^7 Z_{bd,l}^{ih}\sum_{j=0}^{m-1}t_{lj}^{(m)}P_{bd,j}^{ih}.
\]
Thus $I_{K,8}=I_K$. The radial terms always use all eight nodes.
\end{definition}

\begin{lemma}[Error on the last two blocks]\label{lem:ang_rk_fold}
In millionths, $|I_{K,6}-I_K|<0.00442$.
\end{lemma}
\begin{proof}
For each range of $p$ with constant $J_p$ put $k:=|J_p|$.
At $l=6,7$ use the interpolation remainder of degree $k-1$
on the real component in the direction of the block error.
With $b_{ih}/b$ as in Lemma~\ref{lem:ang_node_tails}, the cost
in ordinary units is bounded by
\[
 \prod_{v\in J_p}|x_l-x_v|
 \sum_{p,r,b,d,i,h}\frac{\sigma_p}{\Omega^2}
 |Z_{bd,l}^{ih}|(b_{ih}/b)^{17}[y^k]G_{bd,p}.
\]
Indeed $b_{ih}$ is independent of $x$, so the untouched factors
of Lemma~\ref{lem:ang_rk_tails} persist after differentiation.
Use the bounds of Lemma~\ref{lem:ang_rk_secant} at center $(0,1)$.

For reproduction, for each $p,i,h,l$ add the two orders of the
mixed block before taking the modulus since $P_{01}=P_{10}$ by
interchanging the lists. Thus in the displayed bound group their
$Z$ entries first, using the common $G_{01,p}$. Sum the moduli
over the $800$ residues and then add $10^{-8}J_b^+J_d^-$ for each
order, with $J_b^+,J_d^-$ of Lemma~\ref{lem:ang_interp}.
This covers the residue sums since at each residue the knot
calculation there costs at most $10^{-11}J_b^+J_d^-$. For
$l=6,7$ in order the products with the resulting sums in millionths,
before the factor $1.001$, are below
\[
 (0.000081,0.000069)\quad\text{for }p<13,\qquad
 (0.002706,0.001553)\quad\text{for }13\le p<80 .
\]
Adding and multiplying by $1.001$ proves the bound.
\end{proof}

\begin{definition}[Positive sums over the knots]\label{def:ang_rk_knot}
In $I_{K,m}$ first combine the mixed orders as in
Lemma~\ref{lem:ang_rk_fold}. For each $j$ replace
$Z_{bd,l}^{ih}$ in the sum by
\[
 \widetilde Z_{bd,j}^{ih}:=\sum_{l=0}^7 t_{lj}^{(m)}Z_{bd,l}^{ih},
\]
thus summing over $l$ before multiplication by the block at $j$.
For $U_m$ sum the absolute values termwise after this grouping,
replacing the block by its positive evaluation
$C_{bd,j}^{ih}$ of Definition~\ref{def:dhl33_abs_rec}.
For $R_m,C_m$ use $\sum_l |t_{lj}^{(m)}|J_b^+J_d^-$ in
place of $|\widetilde Z_{bd,j}^{ih}|$, taking the $J$ factors
at $l$ and adding both products on the mixed block,
and replace the block
by the respective maxima over row pairs of its computed modulus
and of $C_{bd,j}^{ih}$. In these two sums take the maximum once
in place of the sum over $i,h$.
\end{definition}

\begin{lemma}[Rounding on the knots]\label{lem:ang_rk_knot}
The absolute error in $I_{K,m}$ is at most
\[
 8\cdot10^{-14}(U_m+10^{-10} C_m)+10^{-11}R_m+10^{-12}.
\]
\end{lemma}
\begin{proof}
Use the knot calculation in Lemma~\ref{lem:ang_knot_node}
and the block error of Lemma~\ref{lem:ang_rk_blocks}. Evaluate
the $t_{lj}^{(m)}$ to relative error below $10^{-15}$, setting
the zeros exactly. The error in a knot sum, including this
coefficient and the remaining arithmetic, is bounded in units
of $|t_{lj}^{(m)}|J_b^+J_d^-$ by $10^{-11}$ as in
Lemma~\ref{lem:ang_interp}. Indeed the sum over both rows is
already covered by the two factors, and the additional additions
over $j,l$ can be made in pairs. This gives $10^{-11}R_m$
for the computed blocks and permits the extra $10^{-10} C_m$
in applying the block error to the knot sums. Allow the final
$10^{-12}$ for underflows and printing.
\end{proof}

\begin{lemma}[Mixed sums for the longer lists]\label{lem:ang_rk_mixed}
For the $M_K^0$ part of Definition~\ref{def:ang_rk_weight}
the mixed products of Definition~\ref{def:ang_mark_series}
before scaling, in billionths, satisfy
\[
 C_D<-34786,\qquad -19790<C_N<-19543 .
\]
\end{lemma}
\begin{proof}
Retain the four polynomials of Lemma~\ref{lem:ang_higher_mixed}
and substitute the new arrays in $d_{\ell j}$. In
Lemma~\ref{lem:ang_mark_series} sum through $m=8$. By summing
$m|d_{\ell j}|$ over lists of size $m$ in each block we may take
\[
 (a_m)_{m=1}^8:=(0.06,0.68,9.59,54.98,87,130.02,175.75,42.38).
\]
Use $b_0:=0.987$ and keep the original $x_p$ on $p<100$.
For $100\le p<204$ use the replacement of
Lemma~\ref{lem:ang_eight_series}. Summing $g_p,h_p$ in the
same five ranges gives bounds
\[
 \begin{aligned}
 &(20600000,10^{-6},2.66\cdot10^{-8},3.2\cdot10^{-10},6.28\cdot10^{-11}),\\
 &(615000000,7.69\cdot10^{-5},2.3\cdot10^{-6},3.2\cdot10^{-8},6.66\cdot10^{-9}).
 \end{aligned}
\]
Here at $400$ use $78/p,249/p$ and multiply the first bounds
there by $17$, which suffices by integrating powers of exponent
at most $-31$. The two weights $0.07386,0.05907$, box estimates
and radial factors of Lemma~\ref{lem:ang_rad_mark} give tails
below $39.55,71.24$ in billionths.

On the $399408$ direct pairs use the endpoint integrals and
grouping of Lemma~\ref{lem:ang_higher_mixed} with the two
orders kept until conjugation. The finite sums in billionths
before errors are within $0.1$ of $-34827.814,-19666.248$.
The grouped modulus sum before $W_1$ is below $178562$ in these
units. The two positive expansions are below $10.156,19.112$
in ordinary units. The rounding rule of
Lemma~\ref{lem:ang_mark_series} still uses fewer than $2000$
real roundings per path with paired sums, since there are at
most eight positions and $320$ lists. Thus allow $2,3$
billionths respectively and an additional $48$ in the
second sum since $178562(0.000268+10^{-12})<48$.
Adding the error bounds gives the claims.
\end{proof}

\begin{lemma}[Prime and ordinary comparison for the longer lists]\label{lem:ang_rk_pd}
For every fixed admissible $33$-tuple,
\[
 \begin{aligned}
 A^{(18)}&>0.5590640088,\\
 D^{(18)}&<S_K^D-0.00676864963+0.000025151324
 -0.0001859264-0.000032586+10^{-12}.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
The prime minimum of Lemma~\ref{lem:ang_rk_min} is exactly the
starting form of the fourth comparison, with $P'$ in place of
the old column. In particular the two unrestricted profiles,
the projections, the retained tests and all the prices used
in Lemma~\ref{lem:ang_marked_insert} are unchanged. All further
changes to this lower bound use only $f,f_0$ and their multiplier.
Use the calculation in Lemma~\ref{lem:ang_higher} with
$\lambda=0.956$. In billionths the bounds $z=4587$, $q=52.31$
and $64$ for the positive increment still apply. The high
square remains below $0.038$ since
$(\sqrt{0.036405}+\lambda\sqrt{4587\cdot10^{-9}})^2<0.038$.
In the notation of Lemma~\ref{lem:ang_cubic} use
\[
 F_*:=(\sqrt{1131.813}+\lambda\sqrt{0.61(15.78)})^2,\qquad
 G_*:=(\sqrt{32(2.978)}+\lambda\sqrt{64})^2 .
\]
With roots rounded up at $10^{-19}$ the fee there is below
$2227.73$ and the whole prime cost below $1417$.
Thus $A^{(18)}>0.5590654258-1417\cdot10^{-9}$.

The change $-\delta_K$ costs less than $10^{-12}$ in each
of the ordinary and erased means. Indeed the two leading
squared norms are each below one by the two Gram matrices
of Lemma~\ref{lem:ang_short_products} and the triangle
inequality with the first two bounds of
Lemma~\ref{lem:ang_higher_mass}. Apply the four entry bounds
of Lemma~\ref{lem:ang_rk_min}.

For the ordinary calculation the multiplier on the $M_K^0$
square of $f$ is $3.8676045518903<3.868$ by addition.
The ordinary translated square before multiplication still
costs at most $1.68$ in billionths. The terms with $V_4$ are
unchanged, so the coefficients $d_1,d_2$ of
Lemma~\ref{lem:ang_long_mark} are bounded by $3072.40$ and
$3.868(8736.58+1.68)+157(0.674)<33905.408$, respectively.
The saving in billionths exceeds
\[
 (69572-3072.40)\lambda-33905.408\lambda^2>32586,
\]
where the first bound uses Lemma~\ref{lem:ang_rk_mixed}
and the second uses $\lambda=0.956$.
Apply Lemma~\ref{lem:ang_room_ratio} with $S_K^D$ as the upper bound
for the unmarked $M_K^0$ part by Lemma~\ref{lem:ang_rk_limits}.
Subtract the correction saving of Lemma~\ref{lem:ang_rk_contrast}
once to obtain the ordinary estimate.
\end{proof}

\begin{lemma}[Both bounds on the erased mean]\label{lem:ang_rk_erased}
For Definition~\ref{def:ang_rk_weight},
\[
 0.5640252<N^{(18)}<S_{5,K}-0.00671281574+0.000015737 .
\]
\end{lemma}
\begin{proof}
Let $N'$ denote the erased mean of the $M_K^0$ square on
$z'$. For its lower bound use $(z')^\top S_*z'=0$ also
at erasure. Minimizing over $J$ gives the form $R_K$ on
$P'$ by the calculation of Lemma~\ref{lem:ang_rk_min}.
Only the first two entries are needed. By
Lemma~\ref{lem:ang_mark_norm} the inserted mark is orthogonal
to the unmarked rows, and $(R_K)_{11}>0.0086$ by elimination.
Thus the added square can be discarded. In the notation of
Lemma~\ref{lem:ang_short_products},
\[
 N'\ge(\mathcal F,\mathcal F)_{R_K}>0.57074136936,
\]
where the first bound uses the leading block of $R_K$ on
the limiting insertions, and the second contracts that block
with the leading two by two inserted Gram matrix there. Its
contraction before the rounding allowance is within $10^{-13}$
of $0.5707413693654$, and the absolute entry sum of the block
is below $2.985$.

For the upper bound on $N'$ keep all the positive translates
in Lemma~\ref{lem:ang_rk_limits}, including the mixed products
and squares together. In billionths,
\[
 10^9(N'-S_{5,K})<-2(19543)\lambda
 +3.868\lambda^2(4474.01+1.59)<-21544,
\]
where the first step uses Lemmas~\ref{lem:ang_rk_mixed},
\ref{lem:ang_higher_mass} and~\ref{lem:ang_higher_mixed}, and
the second follows by substitution.

It remains to estimate the $V_4$ part. In the inserted column
$\Gamma$ of Definition~\ref{def:ang_short_square}, with the rows
of Lemma~\ref{lem:ang_outer_products}, the increment is
\[
 (\lambda\mathcal I f,0,\mathcal I(T_V+\lambda f_0),\mathcal I T_U)^\top .
\]
In billionths the unrestricted contraction $n''$ lies between
$-6712815.76$ and $-6712815.74$ by the two-sided calculation
there. The pairing of $\mathcal I f$ with $\Gamma$ vanishes.
The remaining linear terms in absolute value together are below
\[
 2399.991+2\lambda\sqrt{33(0.674)(223.428)}<2534.78,
\]
where the first bound uses $E_4$ in Lemma~\ref{lem:ang_room_ratio}
and the additional projection for $f_0$ of
Lemma~\ref{lem:ang_room_combined}, and the second is arithmetic.

Put
\[
 g:=4474.01\lambda^2,\quad
 a:=(\sqrt{1.034(149.177)}+\lambda\sqrt{1.034(0.674)})^2,\quad
 b:=0.948(10.607).
\]
These bound the three squared norms in the increment by
Lemmas~\ref{lem:ang_higher_mass}, \ref{lem:ang_room_ratio}
and~\ref{lem:ang_omit_ratio}. The terms of the quadratic
increment involving its first coordinate have total modulus
below
\[
 0.0047g+2\sqrt{g}(0.444\sqrt a+0.05\sqrt b)<790.05
\]
by the entries of $V_4$ and Cauchy--Schwarz. The remaining
form is nonnegative by Lemma~\ref{lem:ang_fourth_matrix}
and bounded above by $157a+253b+95\sqrt{ab}<33955.31$.
Adding to the two estimates for $N'$ and allowing $10^{-12}$
in ordinary units for $-\delta_K$ as in
Lemma~\ref{lem:ang_rk_pd} proves both bounds.
\end{proof}

\begin{lemma}[Fourier sums on the longer lists]\label{lem:ang_rk_values}
The two upper bounds at damping five are
\[
 S_K^D<0.56595715658, \qquad S_{5,K}<0.58510406888.
\]
\end{lemma}
\begin{proof}
Use the direct ranges, floors and order of Lemma~\ref{lem:ang_finite}
on all $399408$ modes. Keep both orders of the mixed block, taking
the $169$ row pairs in each. In order of the two sums, the signed
values to twelve places and upper bounds on $U,V$ there are
\[
 \begin{aligned}
 &(0.565950054914,0.585065655713),\\
 &(9638253,2547536), \qquad (4167,889).
 \end{aligned}
\]
For reproduction use the centers of Definition~\ref{def:ang_recenter}
and the summation in Lemma~\ref{lem:ang_rk_blocks}. Use the two
coefficients of that lemma in place of $1.6\cdot10^{-13}$ in
Lemma~\ref{lem:ang_finite}. With the same $10^{-12}V+10^{-12}$
for transforms, summation and printing, the direct errors are
below $0.775229,0.255644$ millionths, respectively.

For $I_{K,6}$ use the same centers as for the interpolation.
For each $j<6$ form $\widetilde Z_{bd,j}^{ih}$ of Definition~\ref{def:ang_rk_knot}
from $l=j,6,7$, combining the two mixed orders first. Multiply by
the corresponding block at $x_j$. Sum over $0\le p<80$,
$0\le r<800$ as in Lemma~\ref{lem:ang_interp}. The signed value $\widehat I_{K,6}$
to twelve places and bounds of Definition~\ref{def:ang_rk_knot} are
\[
 \widehat I_{K,6}=0.000005503887,\qquad
 R_6<233,\quad C_6<33370901,\quad U_6<2073633 .
\]
Thus the rounding cost is below $0.168222$ millionths by
Lemma~\ref{lem:ang_rk_knot}. We obtain
\[
 \begin{aligned}
 S_K^D&<0.565950054914+0.000005503887\\
 &\qquad+10^{-6}(0.775229+0.168222+0.00442+0.02505+0.62485)<0.56595715658,\\
 S_{5,K}&<0.585065655713+10^{-6}(0.255644+38.053+0.10452)<0.58510406888,
 \end{aligned}
\]
where the ordinary sum includes the rounding costs, the error of
Lemma~\ref{lem:ang_rk_fold} and the two tails of
Lemma~\ref{lem:ang_rk_tails}. The erased sum uses only its direct
rounding cost and the two tails. The final bounds are by addition.
\end{proof}

\begin{definition}[Two directions on the longer lists]\label{def:ang_rk_second}
Use $u$ of Definition~\ref{def:ang_short_u}. Take $r_K$ equal to $e_6$
on the first ten entries and solve for its final two entries so that
$M_K^+ r_K$ ends in two zeros. For $z',P'$ of
Definition~\ref{def:ang_rk_weight} put
\[
 \begin{aligned}
 z''&:=z'+r_K D(u)-\tau_* b_K T_{x,K},\\
 w_x^{(19)}&:=(z'')^\top M_K^+ z''+(P')^\top(V_4-\delta_K-V_0)P'.
 \end{aligned}
\]
Use superscript $(19)$ on the means, loss and budget.
\end{definition}

\begin{lemma}[Short direction]\label{lem:ang_rk_second}
We have $w_x^{(19)}\ge0$, $A^{(19)}>0.5590637927$,
$D^{(19)}<S_K^D-0.006962434905$ and
$0.5635<N^{(19)}<S_{5,K}-0.00671281574+0.000015624$.
\end{lemma}
\begin{proof}
Since $M_K^+ r_K$ ends in two zeros, the argument of
Lemma~\ref{lem:ang_rk_min} still gives nonnegativity.
The new products have limits as in Lemma~\ref{lem:ang_short_u_ratio}.
The mixed mean of $D(u)$ with $T_{x,K}$ vanishes in the limit
by the diagonal argument of Lemma~\ref{lem:ang_rk_limits},
since $u$ has conditional mean zero given the site totals by
Definition~\ref{def:ang_short_u} and Lemma~\ref{lem:ang_higher_mass}.
At a prime put $R:=\mathcal S_K(M_K^+-S_*)$, $p:=H(r_K)_I$,
$v:=Rp$ and $c:=p^\top v$. The added terms in the minimum are
$2D(u)v^\top P'+c D(u)^2$. By rational elimination
$v_3=v_4=0$, $-0.990<v_1<-0.989$ and $c>-0.994$.
Thus the further cost in the prime lower bound of
Lemma~\ref{lem:ang_rk_pd} is below
\[
 2(0.990)\lambda(99.17)+0.994(28.54)<216.1
\]
in billionths by Lemma~\ref{lem:ang_short_u_ratio}, since the total
$0.213+Y$ is unchanged. Here the unmarked pairings again vanish
and the first component of $P'$ contains $\lambda D(f)$.

For the mixed sums of Lemma~\ref{lem:ang_short_u_tail} use row six of
$M_K$. In order of increasing degree, bounds for $a_m$ are
\[
 (0.05,0.64,8.88,45.02,63.39,119.43,164.60,56.08).
\]
In the calculation of Lemma~\ref{lem:ang_rk_mixed} the two rows
of bounds become
\[
 \begin{aligned}
 &(23450000,10^{-6},2.67\cdot10^{-8},3.24\cdot10^{-10},6.84\cdot10^{-11}),\\
 &(699000000,7.68\cdot10^{-5},2.31\cdot10^{-6},3.24\cdot10^{-8},7.25\cdot10^{-9}).
 \end{aligned}
\]
Use the weights $0.005,0.00491$ of Lemma~\ref{lem:ang_short_u_tail}
and endpoint $0.213$ to obtain tails below $2.81,5.79$.
The finite sums are within $0.1$ of $-435.142,-252.109$
before rounding costs. The grouped modulus sum is below $8722$
and the positive expansions are below $0.658,1.202$ in ordinary
units. Allow one billionth per sum for rounding and three more
for $W_1$ by Lemma~\ref{lem:ang_tilted}. This gives $C_D(u)<-431$ and
$C_N(u)<-242$ in billionths.

The corresponding multipliers satisfy
\[
 \begin{aligned}
 3.609&<r_K^\top M_K^+r_K<3.610,&
 1.405&<r_K^\top M_K^+(e_1+e_6)<1.406,\\
 (M_K)_{66}&<3.612,&
 |(M_K)_{16}+(M_K)_{66}|&<1.404
 \end{aligned}
\]
by direct substitution. For each of the two upper bounds first
keep all translates together for the $M_K^0$ form as in
Lemma~\ref{lem:ang_mark_dn}. At translate zero use the first line
of multipliers. Indeed $M_K^+r_K-M_K^0 e_6$ vanishes outside
positions $1,6$, where the unmarked products vanish by orthogonality.
The mixed product with $f_0$ has coefficient zero, and the mixed
product with the correction again vanishes. For the positive
translates use the second line of multipliers.
The further ordinary saving is greater than
\[
 862-3.610(76.11)-2(1.406)\lambda(60.23)
 -3.612(0.061)-2(1.404)\lambda\sqrt{1.68(0.061)}>424.2.
\]
The further saving in the erased upper bound is greater than
\[
 484-3.610(28.54)-2(1.406)\lambda(99.17)
 -3.612(0.034)-2(1.404)\lambda\sqrt{1.59(0.034)}>113.
\]
Here the first two costs in each estimate use
Lemma~\ref{lem:ang_short_u}, and the last two use the translated
squares of Lemma~\ref{lem:ang_short_u_tail} and Cauchy--Schwarz with
Lemma~\ref{lem:ang_higher_mixed}.

For the lower bound on erasure the mixed product with the unmarked
column uses only $M_K^0 e_6$ as above. The unmarked $M_K^0$ square
is at most $S_{5,K}<0.59$ by Lemmas~\ref{lem:ang_rk_limits}
and~\ref{lem:ang_rk_values}. Thus the decrease is less than
\[
 2\sqrt{0.59(3.612)(28.54)10^{-9}}
 +2(1.406)\lambda\sqrt{28.54(4474.01)}10^{-9}<0.000498,
\]
where the two terms follow by Cauchy--Schwarz with the unmarked
square and the mark respectively. Use the lower bound of
Lemma~\ref{lem:ang_rk_erased}.
\end{proof}

\begin{lemma}[Comparison on the longer lists]\label{lem:ang_rk_ratio}
For every fixed admissible $33$-tuple,
\[
 \begin{aligned}
 B^{(18)}&>0, & L^{(18)}/B^{(18)}&<0.99645254,\\
 B^{(19)}&>0, & L^{(19)}/B^{(19)}&<0.99644187 .
 \end{aligned}
\]
In particular, infinitely many translates of the tuple contain at least
two primes.
\end{lemma}
\begin{proof}
For $j=18,19$ use the following bounds in order,
\[
 \begin{aligned}
 (a_{18},a_{19})&:=(0.5590640088,0.5590637927),\\
 (d_{18},d_{19})&:=(0.5589951459,0.5589947217),\\
 (n_{18},n_{19})&:=(0.5784069902,0.5784068772).
 \end{aligned}
\]
By Lemmas~\ref{lem:ang_rk_pd}, \ref{lem:ang_rk_erased},
\ref{lem:ang_rk_values} and~\ref{lem:ang_rk_second},
\[
 0<D^{(j)}<d_j<a_j<A^{(j)},\qquad
 d_j<0.5635<N^{(j)}<n_j .
\]
Here $D^{(j)}>0$ follows from $A^{(j)}\le33D^{(j)}$.
In particular $B^{(j)}>0$. We have
\[
 \frac{L^{(j)}}{B^{(j)}}
 =\frac{N^{(j)}-A^{(j)}}{N^{(j)}-D^{(j)}}
 <\frac{n_j-a_j}{n_j-D^{(j)}}
 <\frac{n_j-a_j}{n_j-d_j},
\]
where the first step uses Definition~\ref{def:ang_quot}, the second
uses $A^{(j)}>a_j>D^{(j)}$ and the increase of
$(t-a_j)/(t-D^{(j)})$ for $t>D^{(j)}$, and the third uses
$n_j-a_j>0$. The two final fractions are
\[
 \frac{193429814}{194118443}<0.99645254,\qquad
 \frac{193430845}{194121555}<0.99644187,
\]
where cross multiplication at denominator $10^8$ leaves positive
differences $158819522$ and $27150785$ in order.

The sign of the gap is also visible before adding either mark.
Indeed, set $\lambda=0$ in Definition~\ref{def:ang_rk_weight}
and denote the resulting means by $A',D'$. The same minimum and
correction calculation gives
\[
 \begin{aligned}
 A'&>0.5590630272,\\
 D'&<S_K^D-0.00676864963+0.000025151324-0.0001859264+10^{-12}\\
 &<0.5590630272,
 \end{aligned}
\]
where the first bound is the original prime comparison of
Lemma~\ref{lem:ang_room_ratio} by Lemma~\ref{lem:ang_rk_min}.
The second uses the unmarked ordinary calculation of that comparison,
Lemma~\ref{lem:ang_rk_contrast} and the entry bounds for $\delta_K$.
The last follows from Lemma~\ref{lem:ang_rk_values}.

For the translate assertion take $j=18$. The lower limit of
\[
 \langle w_x^{(18)}
 (\sum_{i=1}^{33}\ind_{\mathbb P}(n+h_i)-1)
 \rangle_x
\]
equals $A^{(18)}-D^{(18)}>0$ by Lemma~\ref{lem:ang_rk_limits}.
Since the weight and $g$ of Definition~\ref{def:ang_average} are
nonnegative, for every sufficiently large $x$ some $x<n<2x$ has
at least two prime shifts. These $n$ are unbounded.
\end{proof}

\subsection{The marked square on the discarded roots}

\begin{lemma}[Two bounds for the first direction]\label{lem:ang_inner_mark}
Use $f$ before scaling in Definition~\ref{def:ang_rk_weight}
and $\mathcal R'$ of Definition~\ref{def:ang_room_pair}.
In billionths the limiting ordinary squares of $f$ and
$\ind_{\mathcal R'}\ind_{s\le X} f$ are less than
$8719.85$ and $10.45$, respectively.
\end{lemma}
\begin{proof}
First use the ordinary sum of Lemma~\ref{lem:ang_higher_mass}
with $d_0:=0.000002$. For the upper measure on a product of cells
use $P_1^2$ on the other $32$ sites and $\nu_n t^{2n}$ on
the marked site in degree $n$. The density at any point is at
most $1.07$ times its cell average. Indeed the logarithmic
slope of $P_1^2$ has modulus at most
$2\sum_\nu b_{1\nu}\ell_\nu/\sum_\nu b_{1\nu}<978$
by nonnegativity of the coefficients, Cauchy--Schwarz and
summation at zero. The marked slope is at most $10/0.029$,
and $\exp(33\cdot 978d_0)<1.07$. All endpoints of the marked
intervals are cell boundaries.

If the cell indices sum to $j$, the fraction of this mass outside
$[(j+13)d_0,(j+20)d_0]$ is at most
\[
 \frac{2(1.07)}{33!}\sum_{i=0}^{13}(-1)^i\binom{33}i(13-i)^{33}
 <0.037
\]
by symmetry and inclusion and exclusion on the unit cube.
Use the two endpoint bounds of Lemma~\ref{lem:ang_eight_norm}
for the absolute radial factor on this shorter interval.
They are no larger than the original bound on
$[jd_0,(j+33)d_0]$. With the same trapezoidal masses the
shorter calculation gives upper sums by degree
\[
 (7346.2484,812.7774,465.3830,94.7872).
\]
For reproduction, convolve the $32$ arrays on $140000$ cells
by repeated squaring, cutting off indices at $140000$ and rounding
coefficients up to multiples of $10^{-49}$ after each product.
Convolve with the cell integrals of $\nu_n t^{2n}$ on each
$J_l$ and sum against $33$ times the squared radial bound.
Evaluate the distribution function of
Lemma~\ref{lem:ang_mark_norm} rationally. The ordinary bound is
$0.963(8719.197)+0.037(8736.58)<8719.85$ by splitting the mass
on each cell product before summation.

For the restriction use the weighted Cauchy--Schwarz inequality
of Lemma~\ref{lem:ang_mark_norm}. On cells $j$ of width
$e:=0.0001$ at the mark take $m_j$ to be the bound
$t_+^3\sup |H|^2$ of Lemma~\ref{lem:ang_higher_mass} with the
first fifteen columns. Use the same Bernstein coefficients on
eight equal subintervals and take zero off the marked intervals.
This gives $m_j<0.006751$. For low failures use the estimate
with one deletion in Lemma~\ref{lem:ang_long_mass}, also through
$X$. The contribution is below
$0.00393(0.006751)/0.00103<0.026$.

On any finer rounded failure through $X$ we have
$D_{ye}>Be$ for at least one of
\[
 (y,B)=(70,2270),(140,2175),(220,2063),(300,1964).
\]
Indeed partition the finer left endpoints at these four cutoffs
$ye$. Use the inner threshold of Definition~\ref{def:ang_round}
at the right end of each range, ending at $0.049$,
and subtract $\lfloor X/(ye)\rfloor/8000$ for rounding.
The resulting lower bounds exceed the displayed $Be$.
All subsequent increases of the threshold preserve this implication.

For each pair use $U_k$ of Lemma~\ref{lem:ang_eight_norm}
on mesh $0.00001$, with the high lengths starting at $ye$.
Put $b_i:=\ind_{i\ge y}\max(1/i,0.568/y)$ for $i\ge1$,
$b_0:=0$, and let $A_k$ be the $k$-fold convolution of
$b_i P_1(ie)^2$. Put
\[
 R_{kij}:=\ind_{i+k>B}+\sum_{q=\max(y,B-i-k)}^j b_q .
\]
The sum of the high lengths off the mark is below $(i+k)e$.
The high total at the mark is either zero or in a cell $q\le j$.
In the latter case $i+k+q+1>B$ is necessary. Thus $R_{kij}$
bounds the high mass at the mark by Lemma~\ref{lem:ang_low_full}.
We may drop all restrictions on the low lengths there except
the cell of the total at the mark, since their density is at most
one. The case $k=0$ cannot contribute since $t\le0.148$ at the mark.
In the displayed order the four sums
\[
 10^9\cdot33(0.2629)e\sum_{k=1}^{32}\binom{32}k
 \sum_{i,j} A_k(i)m_jR_{kij}U_k(0.2629-(i+j)e)
\]
are below $0.15237,0.27418,1.93041,8.04847$, respectively.
Use $i+j<2629$, $290\le j<1480$ and the positive convolutions
of Lemma~\ref{lem:ang_eight_norm}, with outward rounding at
$192$ bits. Here $0.2629$ bounds both the sum of the weights in
Cauchy--Schwarz and the full length. Adding the low estimate
proves the second bound.
\end{proof}

\begin{lemma}[Comparison after restricting the first direction]\label{lem:ang_inner_mark_ratio}
For Definition~\ref{def:ang_rk_second} we have
$D^{(19)}<0.5589944200$, $B^{(19)}>0$ and $L^{(19)}/B^{(19)}<0.9964263824$.
\end{lemma}
\begin{proof}
In the two inner pairings in $d_1$ of
Lemma~\ref{lem:ang_long_mark} the factors $T_V,T_U$ vanish
off $\mathcal R'$. Thus only the restricted square is needed
there. The quadratic cost still uses the full ordinary square.
In billionths, with $\lambda:=0.956$,
\[
 \begin{aligned}
 d_1&\le 2(0.444(\sqrt{7.820(10.45)}+\sqrt{141.389(0.414)})
             +0.05\sqrt{10.607(10.45)})\\
 &\quad+2\sqrt{0.260}(109\sqrt{7.785}+48\sqrt{4.676})
             +312\sqrt{141.389(0.414)}<2818.932,\\
 d_2&\le 3.868(8719.85+1.68)+157(0.674)<33840.697,
 \end{aligned}
\]
where the first bounds use Lemmas~\ref{lem:ang_inner_mark}
and~\ref{lem:ang_rk_pd}, and the numerical bounds round roots
up at $10^{-19}$. The ordinary saving is greater than
\[
 (69572-2818.932)\lambda-33840.697\lambda^2>32887.70
\]
by the mixed sum of Lemma~\ref{lem:ang_rk_mixed}.

For the second direction use the following diagonal bound
throughout Lemma~\ref{lem:ang_rk_second}. By Definition~\ref{def:ang_rk},
\[
 (M_K)_{66}=361131924767426/10^{14}<3.612,\qquad
 |(M_K)_{16}+(M_K)_{66}|=1.40259382455509<1.404 .
\]
Taking $3.612$
for the diagonal in the two translated squares gives savings
greater than $424.24858$ and $113.62770$ billionths,
respectively. With the same diagonal bound the decrease in
the erased lower estimate is less than
\[
 2\sqrt{0.59(3.612)(28.54)10^{-9}}
 +2(1.406)\lambda\sqrt{28.54(4474.01)}10^{-9}<0.00049420
\]
by Cauchy--Schwarz as in that lemma. Thus its bounds $424.2$,
$113$ and $0.000498$ all hold.

Replacing $32586$ by $32887.70$ in Lemma~\ref{lem:ang_rk_pd}
leaves the second direction, prime and erased estimates unchanged.
Thus Lemmas~\ref{lem:ang_rk_second} and~\ref{lem:ang_rk_values}
give
\[
 D^{(19)}<0.56595715658-0.006962434905-0.00000030170
 <0.5589944200.
\]
In particular the budget is positive. We have
\[
 \frac{L^{(19)}}{B^{(19)}}<
 \frac{1934308450}{1941245720}<0.9964263824,
\]
where the first step uses the increasing quotient of
Lemma~\ref{lem:ang_rk_ratio} with $A^{(19)}>0.5590637927$
and $N^{(19)}<0.5784068772$, and the second is cross
multiplication with difference $1290833280$ at denominator $10^{10}$.
\end{proof}

\begin{lemma}[Centered estimates for the ordinary sum]\label{lem:ang_rk_reduced}
For the rows and lists of Definition~\ref{def:ang_rk} we have
$S_K^D<0.56595631984$.
\end{lemma}
\begin{proof}
We first refine the ordinary block error of Lemma~\ref{lem:ang_rk_blocks}.
Use the same computation and positive evaluations. In units of
$C_{jk}$ the error allowances, apart from the unchanged $10^{-120}$,
are $5.90\cdot10^{-14}$ at $(\theta,\omega)=(1,0)$ and
$7.25\cdot10^{-14}$ at all other centers.
Indeed, fix a product path with $t$ paired sites and $m$ active sites.
There are at most $16-2t$ single sites. For a single the input error
before conversion in units of its floored modulus is at most
$(4.3\cdot10^{-18}+1.66\cdot10^{-19})/0.01<4.5\cdot10^{-16}$
by Lemma~\ref{lem:ang_order_round}. Thus the input allowance is
\[
 e_t:=(1+1.12\cdot10^{-16})^{33}
 (1+4.5\cdot10^{-16})^{16-2t}(1+1.95\cdot10^{-15})^{2t}-1 .
\]
When a partner is selected with $a$ occurrences on the chosen
side and $b$ on the other, the product of the two lengths drops
by $a+b-1$, whereas the number of additions is at most $b$.
The value of $a$ is at least the number of pairs still to be
selected including this one. A single selection drops the product
by $b$. Thus at most $64-t(t-1)/2$ recurrence additions occur.
Allow $2(33-m)$ real products or reciprocal conversions for the
empty pair, $m$ multiplications by integer multiplicities and four
operations for the final coefficient and scaling. The last summation
costs at most $37$ additions at $(1,0)$ since
$\lceil51360/2048\rceil+11=37$, and at most $158$ elsewhere.
Together with $2.42(33)<80$ for the complex products and $m\ge t$
these give
\[
 n_t:=251-t(t+1)/2,\qquad n_t+121
\]
as the respective counts. For $t=0,\ldots,8$ and $n$ equal to the
respective count, $(e_t+(1+e_t)\gamma_n)/(1-\gamma_{1200})$
is below the asserted allowance by substitution.

Keep the direct signed sum of Lemma~\ref{lem:ang_rk_values}.
In its positive sum $U$ first add the two products of transforms
for the mixed block at fixed row pair before taking the modulus.
This is valid since both multiply the same computed block and the
same block error. The terms for $00,11$ use the modulus of their
single product. With the same weights and positive blocks, summing
over the $399408$ modes gives less than $7646231$ at $(1,0)$
and $1779580$ elsewhere. For reproduction use the transform indices
$p+2q+1,p-2q-1$ and take the unfloored products in this calculation.
The two computed sums are less than $7646230,1779579$ respectively.
The effect of the transform and modulus errors and paired summation
is bounded by $10^{-10}$ times the original floored $U<9638253$,
by the path count in Lemma~\ref{lem:ang_finite}.
The direct error is thus below
\[
 (5.90(7646231)+7.25(1779580))10^{-14}
 +4168\cdot10^{-12}<0.58432\cdot10^{-6},
\]
where the second term retains the original transform and summation
allowance. In Definition~\ref{def:ang_rk_knot} the contribution
to $U_6$ for $p<13$ is below $21$ by stopping the same sum at
$p=12$. For $p\ge13$ the center is $(1,0)$.
Consequently the interpolation rounding cost is less than
\[
 \begin{aligned}
 &5.90(2073633)10^{-14}
 +7.25(21+10^{-10}(33370901))10^{-14}\\
 &\qquad +233\cdot10^{-11}+10^{-12}<0.12468\cdot10^{-6},
 \end{aligned}
\]
by the proof of Lemma~\ref{lem:ang_rk_knot} and the three
positive bounds of Lemma~\ref{lem:ang_rk_values}.

For $204\le p<300$ in the ordinary tail use the center $(0,1)$
of Definition~\ref{def:dhl33_offsets}, by Lemma~\ref{lem:dhl33_recenter}.
Keep the untouched and pure $K$ bounds of Definition~\ref{def:ang_long}
with $0.0001$ replacing $0.01$ before the maximum. Indeed the
allowance $520000\cdot10^{-10}$ in Lemma~\ref{lem:ang_long}
is below $0.0001$. Denote the untouched and single $K$ bounds
by $b,k_v$, and the old uncentered bounds for $H,HH,HK$ by
$h_r,h_{rs},h_{r,v}^K$. Put
\[
 \beta_*:=3.14159p/0.8,\qquad R_*:=1.011/(2\beta_*),\qquad
 w_r:=\delta_r/u_r,\qquad \sigma_r^*:=\eta_r-w_r .
\]
For a centered pair of prime selections use
$h_{rs}+\eta_r h_s+\eta_s h_r+\eta_r\eta_s b$
by expansion and the triangle inequality.

On the mesh of step $h:=1/4000$ through $0.296$ put
\[
 \begin{aligned}
 Q(y)&:=10^{-4}\lceil10^4\max_i\sum_\nu
             |b_{i\nu}|e^{-\lambda_\nu y}\rceil,\qquad Q_0:=Q(0),\\
 J_a(v)&:=h\sum_{0\le jh<v} Q(a+jh).
 \end{aligned}
\]
All mesh sums use nonnegative integer indices. By monotonicity
$J_a(v)-J_a(d)$ for mesh endpoints $0\le d\le v$ bounds the
integral of $B_i(a+x)$ over $[d,v]$ for every $i$, with $B_i$
as in Lemma~\ref{lem:ang_far_exp}. Evaluate such differences
directly as sums over the indicated range.
Write a bar for the arithmetic mean over the left endpoints
$c$ of the mesh cells in $(l_r,u_r]$. For a centered single $H$
use
\[
 \begin{aligned}
 &\sigma_r^* b+w_r R_*\min\{
 \overline{Q(c)(2Q_0+Q(c))},\ Q_0\overline{Q(c)}+E_r^*/(\beta_*\delta_r)\},\\
 &E_r^*:=Q_0(Q(l_r)+Q(u_r))+(Q(l_r)^2+Q(u_r)^2)/2 .
 \end{aligned}
\]
Indeed in the multiplier $D_z:=(1-e^{-sz})(1-e^{-tz})$
the constant term after integration and centering gives
$-\sigma_r^*$ times the untouched entry. For the other terms use
the shifted bound of Lemma~\ref{lem:ang_far_exp} on each cell.
Alternatively keep this bound only for $e^{-tz}$ and integrate
$e^{-sz}$ and $e^{-(s+t)z}$ at the two endpoints of the whole
interval. The denominators have moduli at least $\beta_*,2\beta_*$
respectively, giving $E_r^*$.

For the centered mixed entry, fix $v$ and for each $c$ put
$d:=(v-c-h)_+$ and $r':=(v-c)_+$. Define
\[
 \begin{aligned}
 C(a,b',y)&:=\min\{Q(a)J_{b'}(y),Q(b')J_a(y)\},\\
 L_c(a,b')&:=Q(a)(J_{b'}(v)-J_{b'}(d))
          +Q(b')(J_a(v)-J_a(d))\\
 &\qquad+C(a,b',v)+C(a,b',r'),\\
 Z_c&:=2L_c(0,c)+L_c(c,c)+3Q_0J_0(r').
 \end{aligned}
\]
Use the smaller of $h_{r,v}^K+\eta_r k_v$ and
$\sigma_r^* k_v+w_r R_*\overline{Z_c}/(0.4v)$.
To see the second bound, put
\[
 U_y:=\int_0^y(e^{-sx}+e^{-tx}-e^{-sx-t(y-x)})\d x .
\]
In the proof of Lemma~\ref{lem:ang_far_exp} the mixed multiplier
at $z$ is $D_z(U_v-U_y)$ with $y:=(v-z)_+$.
After subtracting the offset, the expression to average, apart
from $-\sigma_r^*$ times the single $K$ entry, has numerator
\[
 (D_z-1)(U_v-U_y)-U_y .
\]
Indeed the constant part of $D_z$ gives $U_v-U_y$ and the
$w_r$ part of the offset cancels $U_v$. The factor outside the
average is $w_r/(0.4v)$ before the common site multipliers.
On $c<z\le c+h$ we have $d\le y\le r'$.
For shifts bounded below by $a,b'$ the first two integrals
in $U_v-U_y$ run from $y$ to $v$. Their bounds after taking
out $R_*$ are the first two terms of $L_c$. For a convolution
of length $y$ bound either shifted profile by its value bound
at the initial point and integrate the other. This gives the
bound $C(a,b',r')$ since both upper sums increase with the length.
The same argument at $v$ gives $C(a,b',v)$.
The three nonconstant shifts of $D_z$ therefore give the first
two terms of $Z_c$. Each of the three integrals in $U_y$ without
shifts costs at most $Q_0J_0(r')$. This proves the mixed bound.

For reproduction evaluate $Q$ by outward intervals at $220$ bits.
The sum of the $1185$ integers $10^4Q(y)$ is $9971861$.
Use the positive recurrence of Lemma~\ref{lem:ang_rk_tails}
with the $774$ sublists for $204\le p<300$ and keep the original
bounds and center for $p\ge300$. The row multiplier
$(b_{ih}/b)^{17}$ still applies by the same untouched count.
Summing through $q=10849$ for $204\le p<800$ gives less than
$0.02060$ millionths and the remainder for those indices is below
$0.000265$ millionths. All new site bounds use positive sums, so
the same factor $1.001$ suffices. The longitudinal charge in
millionths is below
\[
 1.001(0.02060+0.000265+0.001636+0.000014+0.000014)<0.02256,
\]
where the last three terms retain the costs for $p\ge800$ from
Lemma~\ref{lem:ang_rk_tails}. We conclude
\[
 \begin{aligned}
 S_K^D&<0.565950054914+0.000005503887\\
 &\qquad +(0.58432+0.12468+0.00442+0.02505+0.02256)10^{-6}\\
 &<0.56595631984,
 \end{aligned}
\]
where the first step uses the two signed values in
Lemma~\ref{lem:ang_rk_values}, the revised rounding costs,
the block interpolation error in Lemma~\ref{lem:ang_rk_fold},
the unchanged transverse error and the revised longitudinal
charge, and the second is addition.
\end{proof}

\begin{lemma}[Erased tail by pairs of rows]\label{lem:ang_rk_row_erase}
For $S_{5,K}$ the sum of absolute values of the mode contributions
with $p<204$ and $q\ge Q_5(p)$, after summing over rows and blocks, is below $7.718$ millionths.
\end{lemma}
\begin{proof}
For $80\le p<204$ retain the calculation of
Lemma~\ref{lem:ang_rk_tails}. Before multiplication by $1.001$
the finite and remaining terms in millionths are below
$0.000002$ and $0.0000001$ respectively.

For $p<80$ write $X:=H_i^V$ and $Y:=H_i^U$ on each row.
Use $(X,Y)$ in the two positions of Definition~\ref{def:ang_series}
and change the block coefficients accordingly.
For each unordered pair of sublists at center $(0,1)$ let
$c_{00},c_{01},c_{11}$ be the three rational coefficients after
combining both orders as in Definition~\ref{def:dhl33_positive}.
In that definition use the moduli of
\[
 c_{00}+2c_{01}+c_{11},\qquad -c_{01}-c_{11},\qquad c_{11}
\]
in the respective positions.
Indeed the original rows are $(X,X-Y)$ and the two mixed
polynomials coincide. Expanding the two row factors therefore gives
these three coefficients before taking absolute values.
This identity persists after differentiation.

For $p<20$ and each of the $91$ unordered row pairs $\{i,h\}$ including
repetitions use the larger of $b_{ih},b_{hi}$ from the proof of
Lemma~\ref{lem:ang_node_tails} with the $10^{-10}$ addition.
For each active entry and each ordering of the row pair
compute $w_0$ of Lemma~\ref{lem:ang_rk_secant}, restricting
all four maxima $s_0,s_1,s_2,s_3$ there to the $800$ residues
for this ordering. Use the larger of these two bounds, capped
by the bound over all rows from Lemma~\ref{lem:ang_node_sites}.
Both proofs apply since the interpolation
is at fixed rows and residue. Apply the positive differentiated
recurrence of Definition~\ref{def:dhl33_positive} once to these
entries and the changed coefficients. Denote the three outputs
by $G_{00},G_{01}=G_{10},G_{11}$, depending on $p,i,h$.
There is no further row multiplier.

For the finite sum let $t_{i0}(k),t_{i1}(k)$ be the two computed
erased transforms at $5+5\pi\mathrm i k/4$ in the original order
of Definition~\ref{def:ang_series}. Use
\[
 \begin{aligned}
 E_i(k)&:=10^{-12}(|t_{i0}(k)|+|t_{i1}(k)|)+10^{-18},\\
 T_{i0}(k)&:=|t_{i0}(k)|+E_i(k),\\
 T_{i1}(k)&:=|t_{i0}(k)-t_{i1}(k)|+E_i(k).
 \end{aligned}
\]
These bound the two new transform moduli by
Lemma~\ref{lem:ang_finite_transform}, including the subtraction
and the calculation of the moduli.
For $d=0,1$ let $K_{id}$ be the sum of the two positive sums
in the proof of Lemma~\ref{lem:ang_transform} at $c=5$ on row $i$
for $A_i^V,A_i^U$ respectively, rounded up in units of $10^{-3}$.
That proof applies to either row separately. The sums over $i$
are below $3769$ and $1410$ in order.

Sum over $0\le p<20$, both ordered row indices, and
$b,d\in\{0,1\}$, using the two factors below in turn with
$G_{bd}$. Put $v_p:=22201-p$. In millionths the results are
\[
 \begin{aligned}
 10^6\sum_{p,i,h,b,d}\sigma_pG_{bd}
 \sum_{q=3200}^{11099}T_{ib}(2q+1+p)T_{hd}(2q+1-p)&<7.47533,\\
 10^6\sum_{p,i,h,b,d}\sigma_pG_{bd}
 K_{ib}K_{hd}\frac{v_p^{-4}+v_p^{-3}/6}{3.92698^4}&<0.21458,
 \end{aligned}
\]
where the first expression uses conjugation at the negative
frequency and the second bounds the rest by the decreasing power
and integral as in Lemma~\ref{lem:ang_far_rows}.

For $20\le p<80$ repeat these two sums with the same changed
coefficients and transforms. For the active entries use $w_0$ from
Lemma~\ref{lem:ang_rk_secant} over all row pairs, with $b_*:=\max_{i,h}b_{ih}$
for the untouched entry. Include $(b_{ih}/b_*)^{16}$ only in the finite
sum as in Lemma~\ref{lem:ang_node_tails}. The two sums in millionths
are below $0.019083$ and $0.001242$ respectively.

Use the arithmetic of Lemma~\ref{lem:ang_tailpoly}, forming the
three changed coefficients before conversion. Thus in millionths
the bound is
\[
 1.001(7.47533+0.21458+0.019083+0.001242+0.000003)<7.718 .
\]
\end{proof}

\begin{lemma}[Erased sum with the two tail refinements]\label{lem:ang_rk_erase_sum}
We have $S_{5,K}<0.585073633499$.
\end{lemma}
\begin{proof}
For $204\le p<300$ use the same centered entries as in
Lemma~\ref{lem:ang_rk_reduced} with the differentiated positive
recurrence in Definition~\ref{def:dhl33_positive}.
The absolute direction on the singles is $5/2$ on $K$ and
$\eta_r$ on $H_r$, by Lemma~\ref{lem:dhl33_recenter}.
Keep all other longitudinal entries as in
Lemma~\ref{lem:ang_rk_tails}. With the exponent $16$ in the
finite row multiplier, the finite sum through $q=10849$ for
$204\le p<800$ is below $0.004020$ millionths and the
remaining sum there is below $0.000000002$ millionths.
The longitudinal cost in millionths is therefore below
\[
 1.001(0.004020+0.000000002+0.000069+10^{-9}+0.000048)<0.004142,
\]
where the last three terms are the costs for $p\ge800$ of
Lemma~\ref{lem:ang_rk_tails}.
Consequently
\[
 S_{5,K}<0.585065655713+10^{-6}(0.255644+7.718+0.004142)
 =0.585073633499,
\]
where the inequality uses the direct sum and rounding cost
of Lemma~\ref{lem:ang_rk_values}, the transverse bound of
Lemma~\ref{lem:ang_rk_row_erase} and the longitudinal bound just
proved, and the equality is addition.
\end{proof}

\begin{lemma}[Comparison with centered Fourier bounds]\label{lem:ang_pair_center_ratio}
For every fixed admissible $33$-tuple the weight of
Definition~\ref{def:ang_rk_second} satisfies
\[
 \begin{aligned}
 A^{(19)}&>0.5590637927,\qquad 0<D^{(19)}<0.55899358324,\\
 0.5635&<N^{(19)}<0.57837644176 .
 \end{aligned}
\]
In particular $B^{(19)}>0$ and $L^{(19)}/B^{(19)}<0.9963777552$.
Infinitely many translates of the tuple contain at least two primes.
\end{lemma}
\begin{proof}
Keep the prime and lower estimates of Lemmas~\ref{lem:ang_rk_second}
and~\ref{lem:ang_rk_ratio}. We have
\[
 \begin{aligned}
 D^{(19)}&<0.56595631984-0.006962434905-0.00000030170\\
 &<0.55899358324,\\
 N^{(19)}&<0.585073633499-0.00671281574+0.000015624\\
 &<0.57837644176,
 \end{aligned}
\]
where the first step uses Lemma~\ref{lem:ang_rk_reduced} in the
calculation of Lemma~\ref{lem:ang_inner_mark_ratio}, the second
rounds up, the third uses Lemma~\ref{lem:ang_rk_erase_sum}
in Lemma~\ref{lem:ang_rk_second} and the fourth rounds up.
In particular $N^{(19)}-D^{(19)}>0.00450641676$.
With the previous upper bound for $N^{(19)}$ the ordinary
improvement alone gives $L^{(19)}/B^{(19)}<1934308450/1941329396
<0.9963834340$ by Lemma~\ref{lem:ang_rk_ratio}.
With both improvements,
\[
 \frac{L^{(19)}}{B^{(19)}}=
 \frac{N^{(19)}-A^{(19)}}{N^{(19)}-D^{(19)}}
 <\frac{1931264906}{1938285852}<0.9963777552,
\]
where the first step uses Definition~\ref{def:ang_quot},
the second uses the increase in the erased mean proved in
Lemma~\ref{lem:ang_rk_ratio} since $0.5590637927>D^{(19)}$,
and the third is cross multiplication with difference $1516794304$
at denominator $10^{10}$. The lower limit of the weighted mean
of the prime count minus one is $A^{(19)}-D^{(19)}>0.00007020946$.
Nonnegativity of the weight and the support $x<n<2x$ give
the assertion on translates.
\end{proof}

\subsection{The number of large prime factors at a marked site}

\begin{lemma}[Separate estimates for two large factors]\label{lem:ang_high_pairs}
For the unscaled mark of Definition~\ref{def:ang_rk_weight} the
limiting squares of $f_0$ through and above $X$, in billionths,
are less than $0.185$ and $0.2122$, respectively.
For $f$ restricted by $D_{0.026}>0.1991$ the bound is $9.437$.
\end{lemma}
\begin{proof}
Use the four positive sums of Lemma~\ref{lem:ang_long_mass}
with the polynomials of Lemma~\ref{lem:ang_higher_mass}.
Write $d_1:=10^{-4}$, $d_2:=10^{-5}$ and $y:=Y_0d_1$ for
the cutoff separating high and low lengths in each sum. The
four tests in order are the inner test, the outer test, the
separate test at $0.1033$ and the test at $0.026$.

For the outer sum at $y=0.007,0.0075,\ldots,0.038$ put
\[
 \begin{aligned}
 m_y&:=1+\lfloor8000\max(0.2155,0.272938-1.5(y+0.0005))\rfloor,\\
 B_y&:=\min_{1\le l\le40}\max(ly,(m_y-l)/8000).
 \end{aligned}
\]
Use $D_y>B_y$ in the first violation sum with initial previous
bound $0.28$. Indeed there are at most $40$ high lengths since
$41(0.007)>Y$. If $l$ such lengths give a rounded sum of at
least $m_y$ in units of $1/8000$, their sum is at least $ly$
and exceeds $(m_y-l)/8000$. Equality in the first bound has
zero limiting mass by Lemma~\ref{lem:ext_split}. Thus passing these
tests and the separate test gives the rounded bounds used
in Lemma~\ref{lem:ang_long_mass}, including the floor from
$0.038$ onwards. Keep the three other tests as there.

On a positive cell $q\ge Y_0$ for the high total $v$, use
\[
 b_q:=\max(1/q,0.568/Y_0),\qquad
 L_q:=\frac{\log((q-Y_0)/Y_0)}{q+1},\quad
 U_q:=\frac{\log((q+1-Y_0)/Y_0)}q ,
\]
where $L_q,U_q$ are set to zero for $q<2Y_0$.
Before imposing the prime cap the density from exactly two
lengths at $v\ge2y$ is
\[
 \frac12\int_y^{v-y}\frac{\d u}{u(v-u)}
 =\frac{\log((v-y)/y)}v
\]
by Lemma~\ref{lem:ext_split} and partial fractions. Its cell mass
therefore lies between $L_q$ and $U_q$. Off the mark replace
$b_q$ by $\min(b_q,1/q+U_q)$ for $q<3Y_0$. Then, for any
$q\ge1483$, subtract $1/(q+1)$ from the resulting bound.
Indeed the one-length density $1/v$ on such a cell is removed
by the cap $a=0.14825$. These are upper bounds in the
convolution $A_k$ of Lemma~\ref{lem:ang_eight_norm}.

At the mark the total $t$ is at most $0.148<a$. Keep the atom
and single length bounds of Lemma~\ref{lem:ang_cubic_mass}.
For $q\ge2Y_0$ let $c_q:=0.568/Y_0-1/(q+1)$.
If $Y_0<200$ use the bound with $H$ of
Lemma~\ref{lem:ang_higher_mass} and mass $c_q$ for all multiple
lengths. Otherwise use masses
\[
 \min(c_q,U_q),\qquad
 \ind_{q\ge3Y_0}\max(0,c_q-L_q)
\]
for two and at least three lengths respectively, by subtracting
the single and then the double contribution from the full bound
of Lemma~\ref{lem:ang_low_full}.

For the last two cases let $g$ be the largest member of
$(200,260,310,350,380,420,460,480)$ at most $Y_0$ and set
$\epsilon:=g/(q+1)$. Use the notation $p,w',u',b,P$ of
Lemma~\ref{lem:ang_higher_mass}. For at least three lengths
bound $P(w',x)$ on $\epsilon\le x\le1-2\epsilon$, since every
other high length has fraction at least $\epsilon$. For two
lengths the exact mean polynomial is
\[
 \begin{aligned}
 xP(w',x)+(1-x)P(w',1-x)
 &=\sum_{k=2}^5 p_k((w')^k E_k(z)+((u')^k-1)/k),\\
 z&:=x(1-x),\\
 (E_2,E_3,E_4,E_5)&:=(1-2z,1-3z,1-4z+2z^2,1-5z+5z^2),
 \end{aligned}
\]
where the identity follows by expanding $x^k+(1-x)^k$.
Use $\epsilon(1-\epsilon)\le z\le1/4$ for this quadratic.
In both estimates keep the variance from the low lengths
as in Lemma~\ref{lem:ang_higher_mass}. In particular we
retain the two fractions together before bounding their mean.

For reproduction use the same columns and cell endpoints
as in Lemma~\ref{lem:ang_higher_mass}. At each of the four
Bernstein indices in $t$ take the corresponding coefficient
vector of $(a_{nlj}t^{n-2})_{n=2}^5$. With this fixed vector
use degree five in $w'$ and degree four in $x$ or two in $z$,
taking the largest modulus of the coefficients for the mean
and separately for each $b_n$. Add the squared mean bound to
the sum of the latter squares with weights $\nu_n$. Multiply
by $t_+^3$ and take the largest bound over the four indices and
the indicated columns. This is valid by convexity of the
sum of squares in the vector. Take the minimum with the bound
from $H$ on eight subintervals as before.

Use $U_k$ of Lemma~\ref{lem:ang_eight_norm} with the left
endpoint bound for $e^{-13u}$ on positive high cells.
For indices $i,j$ off the mark and at the mark respectively,
sum the positive cells $q$ from
$\max(Y_0,\lfloor B/d_1\rfloor-i-k)$ through
$\min(j,\lceil B_{\rm prev}/d_1\rceil-1-i)$, and keep the
atom when $id_1<B_{\rm prev}$ and $(i+k)d_1>B$.
Here $B$ is the current bound and $B_{\rm prev}$ the preceding
one. These limits follow from the two strict inequalities in
Lemma~\ref{lem:ang_eight_norm}. One may form the interval sums
by differences of integer prefixes after rounding the marked
contribution per positive cell up in units of $10^{-19}$ before
the factor $d_1$. Use the same $55$ differences of squared
distribution values as there except in the inner sum, which
uses $U_k(0.26287-(i+j)d_1)$ directly.

The four upper sums before the low allowances, in the order
specified above, are less than
\[
 0.18481,\qquad 0.18345,\qquad 0.01215,\qquad 9.437 .
\]
These bounds can be checked with outward arithmetic at $192$
bits, using the first $11000$ cells for the low variables
and rounding the low convolution entries up at $10^{-85}$
after each product. No longer low sum is needed since
$(i+j+k+1)d_1>B$, $B\ge0.1991$ and $k\le32$.
The first bound increases by less than
$0.000025(0.006751)/0.00103$, and the sum of the next two
by less than $0.00393(0.004316)/0.00103$, by the low estimates
of Lemmas~\ref{lem:ang_long_mass} and~\ref{lem:ang_higher_mass}.
This proves all three assertions.
\end{proof}

\begin{lemma}[Joint ordinary bound for the discarded terms]\label{lem:ang_signed_price}
Use the ordinary comparison of Lemma~\ref{lem:ang_rk_pd}, in
billionths, with $\lambda:=0.956$. Including the unmarked discarded
charge, the linear terms from $V_4$ and the quadratic terms of
the first direction, one may use
\[
 25151.324+1997.565\lambda+33752.938\lambda^2 .
\]
\end{lemma}
\begin{proof}
Write $v_{ij}:=(V_4)_{ij}$, with indexing starting at one.
Use the limiting root measure in units of $10^{-9}$.
Put $m:=8719.85$, $m_i:=10.45$, $t_i:=0.185$ and $t_o:=0.2122$
for the full square of $f$, its discarded square through $X$
and the two squares of $f_0$ through and above $X$, respectively,
as upper bounds by Lemmas~\ref{lem:ang_inner_mark}
and~\ref{lem:ang_high_pairs}.

Let $u_1,u_2,u_3$ be the integrals of $F_V^2,F_U^2,(F_V-F_U)^2$
on the discarded roots through $X$ together with the low failures
above $X$. Let $u_4$ be the integral of $F_V^2$ on the rounded
failures above $X$. Thus $u_j\le x_j$ with
$x:=(7.785,10.591,4.676,140.934)^\top$ by
Lemmas~\ref{lem:ang_fourth_price} and~\ref{lem:ang_room_cost}.
The unmarked discarded charge is at most $r u$, where
\[
 r:=(107.86235,204.99885,47.65530,155.51702),
\]
by the pointwise bound of Lemma~\ref{lem:ang_outer_rows}.
Here $F_U=0$ above $X$ and $r_1+r_3>r_4$, so this also covers
the low failures there, including any overlap.

The two changes in the four entries are $\lambda f$ and
$\lambda f_0$ in positions one and three by
Definition~\ref{def:ang_rk_weight}. The pairing of $f$ with the
unrestricted rows vanishes by Lemma~\ref{lem:ang_mark_norm}.
The remaining linear integrand before $2\lambda$ is
\[
 f(v_{13}T_V+v_{14}T_U)+f_0(C F_V-b F_U),
 \qquad C:=v_{33}+v_{13},\quad b:=-v_{34}-v_{23},
\]
since $\mathbf W=\mathbf F$ on the support of $f_0$ by
Lemma~\ref{lem:ang_mark_dn}. Through $X$ the first summand costs
at most
\[
 |v_{13}|\sqrt{7.820m_i}+|v_{14}|\sqrt{10.607m_i}
\]
by Cauchy--Schwarz and Lemma~\ref{lem:ang_room_ratio}.

Put $a:=C-b$ and $q:=(aC,-ab,bC,0)$.
The identity
\[
 (C F_V-b F_U)^2=aC F_V^2-ab F_U^2+bC(F_V-F_U)^2
\]
bounds the squared norm of this row through $X$ on the discarded
set by $q u$, since extending the square to the low failures above
$X$ adds a nonnegative integral. Put
$R:=q x$ and $h:=\lambda\sqrt{t_i/R}$. Then
\[
 \begin{aligned}
 r u+2\lambda\sqrt{t_i q u}
 &\le (r+h q)u+hR\\
 &\le (r+h q)x+hR\\
 &=r x+2\lambda\sqrt{t_i R},
 \end{aligned}
\]
where the first step follows from the arithmetic and geometric
mean inequality, the second from $u\le x$ and $h ab<6.35<r_2$,
and the third from $q x=R$. In particular the negative coefficient
is used only in combination with the ordinary charge.
By multiplication $111644.06553<R<111644.06554$ and
$r x=25151.32309458$.

Above $X$ on the discarded set, $f=f_0$,
$T_V=(1-z)F_V$ and $T_U=F_U=0$, with $z:=10^{-5}a_e$ of
Definition~\ref{def:ang_outer_radial}. The coefficient of $f_0F_V$
is $C+v_{13}(1-z)$, positive and at most
$c:=155.516703262536058$ by substitution at $a_e=127$.
The squared norm of $F_V$ there is at most $140.934+0.022$ by
the low bound in Lemma~\ref{lem:ang_fourth_price}.
Consequently the linear contribution together with the
unmarked discarded charge is bounded by $25151.324+\lambda d_1$
with
\[
 \begin{aligned}
 d_1&:=2(|v_{13}|\sqrt{7.820m_i}+|v_{14}|\sqrt{10.607m_i}
           +\sqrt{t_i R}+c\sqrt{140.956t_o})\\
 &<1997.565,
 \end{aligned}
\]
where the bound uses Cauchy--Schwarz on the outer range and the
inequality rounds the roots up in units of $10^{-19}$.

Put $k:=3.8676045518903$ as in Lemma~\ref{lem:ang_rk_pd}.
The $V_4$ quadratic terms before scaling are
$v_{11} f^2+(2v_{13}+v_{33}) f_0^2$ by $f f_0=f_0^2$ and
Lemma~\ref{lem:dhl33_bare}. Combine the first term with the
$M_K^0$ square at translate zero before using the upper bound
on that square. Since $k+v_{11}$ and $2v_{13}+v_{33}$ are positive,
the quadratic price before scaling is at most
\[
 (k+v_{11})m+1.68k+(2v_{13}+v_{33})(t_i+t_o)<33752.938,
\]
where the middle term uses the translated square of
Lemma~\ref{lem:ang_higher_mixed} and the inequality follows by
substitution. The separate allowance for $-\delta_K$ is unchanged.
\end{proof}

\begin{lemma}[Projection errors for the longer lists]\label{lem:ang_rk_projection_error}
With the correction and multiplier of Definition~\ref{def:ang_rk_weight},
\[
 2\tau_* C_K-\tau_*^2G_K>0.00018608552 .
\]
\end{lemma}
\begin{proof}
We refine the allowances for the finite sums of
Lemma~\ref{lem:ang_rk_contrast}. Use the same $500$ tests, the
same omission rules and the same $96$ Gauss nodes per cell of
length $h:=0.001$. We give the details of evaluating the active
shells with the primitive on the ordinary side.

Write $f:=f_{ik}$ and $\phi:=\phi_j$ as in
Definition~\ref{def:rep_long_shells}. For $y\ge0$ put
$F(y):=\int_0^y f(t)\d t$. For $g_u$ extend $F$ by odd reflection
as in Definition~\ref{def:ang_marginal}. For $g_r^H$ extend it by
zero to negative arguments. With $l:=l_r$, $u:=u_r$ we have
\[
 \begin{aligned}
 u g_r^H(f)(t)
 &=(\delta_r+\min(\delta_r,(t-l)_+))f(t)\\
 &\quad+F(t+l)-F(t+u)-F(t-l)+F(t-u)
 \end{aligned}
\]
by integrating the four terms of Lemma~\ref{lem:ang_marginal_h}.
For either marginal $g$ the coefficient at degree $a-1$ is
\[
 \int_{I_a}\phi g-\mu_a\int_{I_a}g+
       (\mu_{a-1}-\mu_a)\int_0^{T_{a-1}}g ,
\]
where $I_a,\mu_a$ are from Definition~\ref{def:dhl33_contrast_cell}.
This follows by subtracting consecutive projections.

At a node add the preceding full cell integrals of $f$ in order
and integrate the degree $95$ interpolant on its cell. Use the
integrated Legendre matrix of Lemma~\ref{lem:ang_contrast_fft},
dividing each column by the corresponding Gauss weight when
that weight is included in the sample. Each shift is by whole
cells and reflection reverses the node order. Before division the
absolute row sum is at most $h$ by Gauss exactness on the squared
interpolant and Cauchy--Schwarz, taking samples with the signs of
the integration weights. On the disk of radius $0.0019$ about
each midpoint Lemma~\ref{lem:ang_coord} gives
\[
 |f|\le194\exp(5(0.0014)+15000\pi(0.0019))<1.5\cdot10^{41}.
\]
Subtract the Taylor polynomial through degree $95$. The partial
integral error is at most
$2h(1.5\cdot10^{41})(5/19)^{96}/(1-5/19)<9\cdot10^{-18}$,
including the exact integral and the interpolant. For full cells
use exponent $192$. The primitive error is below $10^{-17}$ and
the resulting marginal error below $4\cdot10^{-17}/0.015$.

Let $\|\cdot\|_q$ denote the discrete $L^2$ norm with Gauss weights
on the $124$ cells. We have $\|\phi\|_q<1.12$ and $\|g\|_q<2.94$.
Indeed the integral estimates in Lemma~\ref{lem:ang_contrast_size}
give $2.5$ for the $K$ marginal and at most $4(11/15)$ for
the $H$ marginal. On each disk of radius $0.0015$ the square
integrands and the products in the coefficient formula have
modulus below $10^{70}$, continuing conjugates by reflection.
For the primitives continue from the shifted real midpoint,
adding at most $0.0015$ times the supremum of $|f|$ on the
shifted disk. All changes of branch are at cell boundaries.
The degree $191$ Taylor estimate of Lemma~\ref{lem:ang_contrast_quad}
then costs less than $10^{-23}$ per cell.
The discrete projections are nested orthogonal projections.
Thus a change $e$ in the sampled marginal changes the shell in
sum of absolute coefficients by at most $1.12\|e\|_q$ by
Cauchy--Schwarz on the orthogonal increments.

Put $u_0:=2^{-53}$. Number the cells from zero for the next bounds.
For $0\le j<272$ set
\[
 A_j:=e^{-5jh}P_i(jh),\qquad D_j:=(j+32)h\sum_{v=0}^j A_v ,
\]
and put $D_j:=0$ for negative $j$. For successive entries $L,U$
of $(4,15,29,45,63,87,113,148)$ set for $0\le j<124$
\[
 \begin{aligned}
 K_j&:=1250(D_{j+U}+D_{\max(j-U,U-j-1)})/U,\\
 H_j&:=1000(D_{j+U}+D_{j+L}+D_{j-L}+D_{j-U})/U+150A_j.
 \end{aligned}
\]
The marginal rounding errors in cell $j$, in units of $u_0$,
are bounded by $K_j,H_j$, respectively, apart from the absolute
input tolerance. To see this, use monotonicity of the amplitude
and the absolute integration weight bound. For a primitive
at a node of cell $v$ allow $v$ additions for the prefix,
seven for a paired sum, three for the weighted sample and offset
phase including conversion, two for an integration multiplier,
five for the cell phase including conversion, and one final addition.
Each complex multiplication costs at most $4u_0$ in units of
the product of moduli. The remaining additions, outer weight,
normalizer and higher orders fit in the remaining fourteen units
of $v+32$. For the unshifted term form the truncated difference
on its known branch. The normalized multiplier has modulus at
most two and absolute error below $100u_0$, since $t\le Uh$ in
the difference branch. Allowing the two phases, products and
additions gives the term $150A_j$.
Summing over $j$ for each row and interval with $240$-bit outward arithmetic
and taking the maximum over the thirteen rows and seven intervals gives
\[
 (h\sum_{j=0}^{123}K_j^2)^{1/2}<1115,\qquad
 (h\sum_{j=0}^{123}H_j^2)^{1/2}<1825 .
\]
Use the precomputation of Lemma~\ref{lem:ang_contrast_fft} including
the divided matrix to absolute error below $10^{-27}$ before conversion.
The divided entries have modulus at most $96$ by the Legendre
formula. The input error per primitive is below
$(272(96)4+96(96(4)+2))10^{-27}<2\cdot10^{-22}$.
The least quadrature weight exceeds $3\cdot10^{-7}$ by the
same rule. Even after dividing the weighted marginal by its node
weight the absolute input cost is below $10^{-16}$, using four
primitive terms of modulus below eight and normalizers below $84$.

For the remaining cell arithmetic the sum of the absolute terms
in the coefficient formula is at most $14\|g\|_q$ by the untouched
estimate of Lemma~\ref{lem:ang_contrast_fft}, now with discrete means.
The same norm bound $2.94$ applies after the marginal perturbation.
For the prefix additions alone, with $j:=a-1$ and $\nu_a$
the cell mean of $\phi$, use
\[
 \sum_{a=2}^{124}j|\mu_{a-1}-\mu_a|\sqrt{jh}
 \le(123+\sqrt{123(124)/2})\|\phi\|_q<214(1.12),
\]
where the first step uses $j|\mu_{a-1}-\mu_a|\le
|\mu_{a-1}|+|\nu_a|$, the estimate
$\sqrt{jh}|\mu_{a-1}|\le\|\phi\|_q$ and Cauchy--Schwarz on
the cell means, and the second is substitution.
The prefix of $|g|$ is at most $\sqrt{jh}\|g\|_q$.
For the remaining operations allow $16u_0$ per path, including
seven paired additions, one complex multiplication, one conversion
of a test value, mean or mean difference, the two final additions
and higher orders. For the untouched entry allow $26u_0$ instead
with $\|f\|_q<1$, forming the two cell integrals directly using
the single frequencies $k$ and $k-m_j$. This also covers the
offset and cell phases and the multiplication of the two real
amplitudes. In both cases the mean differences are precomputed
before conversion.

Including the twelve Fourier stages as in
Lemma~\ref{lem:ang_contrast_fft}, the respective active and
untouched errors are therefore below
\[
 \begin{aligned}
 &(1.12(1826)+(16(14)+214(1.12))2.94+110(3.31))u_0
       +4\cdot10^{-15}<4.5\cdot10^{-13},\\
 &(26(14)+214(1.12)+110(1.121))u_0
       +2\cdot10^{-15}<10^{-13}.
 \end{aligned}
\]
The absolute allowances include the primitive discretization
by the discrete projection bound, the outer rule and the
precomputation errors.

At each retained node the untouched modulus exceeds $0.18$
by Lemma~\ref{lem:ang_rk_contrast}.
Each monomial has at least $25$ untouched factors. In units of the
floored positive product the error is now bounded by
\[
 (1+10^{-13}/0.18)^{25}(1+4.5\cdot10^{-13}/0.05)^8
 (1+10^{-11})-1<9.6\cdot10^{-11}.
\]
The remaining arithmetic factor is unchanged.
The calculation of Lemma~\ref{lem:ang_rk_contrast} uses
$7496313$ triples with a retained node and $6012113507$ retained
nodes. For the trial vector of Definition~\ref{def:k_trial} the
error in $d_K^\top v$ is therefore less than
\[
 32.6092(9.6)10^{-11}+2.5(0.042741)711(3.5)(5.1)10^{-12}
 <4.4866\cdot10^{-9}.
\]

Finally let $q_{jl}^\pm$ be the sum of the computed shell
coefficient moduli for the two choices of the second frequency
in the square, increased by $10^{-8}$. This covers both the
exact and computed transformed moduli by the square calculation
of Lemma~\ref{lem:ang_contrast_fft}. Summing the same consecutive
mean differences as in Lemma~\ref{lem:ang_contrast_numbers} gives
\[
 2\zeta_K\sum_{j\le l}(2-\ind_{j=l})|a_j(v)a_l(v)|
  ((q_{jl}^+)^{32}+(q_{jl}^-)^{32})<0.0840 .
\]
For reproduction form both coefficient sums before the Fourier
transform for each of the $125250$ row pairs.
Use these separate powers for the $32$ factors in the square error
formula of Lemma~\ref{lem:ang_contrast_numbers} and keep $1.24$
for the remaining factor in the arithmetic term. The error in
$v^\top Q_Kv$ is below $0.0840(3.5)(33\cdot10^{-12}+1.24\cdot10^{-11})$.
From Lemma~\ref{lem:ang_rk_contrast} we conclude that
\[
\begin{aligned}
 2\tau_*C_K-\tau_*^2G_K
 &>0.000186094709-2(4.4866)10^{-9}\\
 &\quad-0.0840(3.5)(33\cdot10^{-12}+1.24\cdot10^{-11})-2.2\cdot10^{-12}\\
 &>0.00018608552.
\end{aligned}
\]
\end{proof}

\begin{lemma}[The two insertion costs]\label{lem:ang_pair_fees}
In the comparison of Lemma~\ref{lem:ang_rk_pd} the prime cost of
the first direction is less than $1227.38$ billionths. On erasure
the upper cost of all changes to the unrestricted $V_4$ form,
including the allowance for $-\delta_K$, is below $36418.27$
billionths.
\end{lemma}
\begin{proof}
Use billionths and put $\lambda:=0.956$, $t_i:=0.185$,
$t_o:=0.2122$, $e:=9.437$, $t:=t_i+t_o$. In the order of the
two squares and the positive increment in Lemma~\ref{lem:ang_long_fees}
we can take $z:=4560.153$, $q:=50.342$ and $g:=38.12$.
Indeed
\[
 \begin{aligned}
 (\sqrt{4474.01}+\sqrt{1.034t})^2&<z,\\
 (\sqrt{45.55}+\sqrt{33(0.017104)t_o})^2&<q,\\
 33(7.166)(0.017057)e+0.000012z&<g,
 \end{aligned}
\]
where the first two bounds use the insertion estimates with
Lemmas~\ref{lem:ang_higher_mass} and~\ref{lem:ang_high_pairs},
and the third uses the restriction at $0.026$. Since $z<4587$
the same high square estimate applies.

In the fee of Lemma~\ref{lem:ang_cubic} use
\[
 F_*:=(\sqrt{1131.813}+\lambda\sqrt{0.61e})^2,\qquad
 G_*:=(\sqrt{32(2.978)}+\lambda\sqrt g)^2 .
\]
With $H$ of Lemma~\ref{lem:ang_room_cost}, the fee is below
\[
 12.09+G_*+2H\sqrt{279.513}\sqrt{F_*+0.58G_*}<2117.378 .
\]
Substitute this bound and $j:=1175.18$ in the prime cost of
Lemma~\ref{lem:ang_cubic} with the displayed $z,q,t_i,t_o$.
The result is below $1227.38$ on rounding roots up in units
of $10^{-19}$.

In the erased comparison of Lemma~\ref{lem:ang_rk_erased}
replace $0.674$ by $t$, including in the definition of $a$ there.
This gives upper bounds $2503.462,779.514,33135.288$ for the
linear terms, the quadratic terms involving the first entry
and the remaining square respectively by the same rounding.
Their sum plus $0.001$ gives the asserted bound.
\end{proof}

\begin{lemma}[Comparison with the separated high factors]\label{lem:ang_high_ratio}
For every fixed admissible $33$-tuple the weight $w_x^{(19)}$ of
Definition~\ref{def:ang_rk_second} satisfies
\[
 \begin{aligned}
 A^{(19)}&>0.55906398232,\qquad 0<D^{(19)}<0.55899255869,\\
 0.5635&<N^{(19)}<0.57837557903 .
 \end{aligned}
\]
In particular, $B^{(19)}>0$ and $L^{(19)}/B^{(19)}<0.9963151445<1$.
Infinitely many translates of the tuple contain at least two primes.
\end{lemma}
\begin{proof}
First, replacing only the correction in
Lemma~\ref{lem:ang_pair_center_ratio} by that of
Lemma~\ref{lem:ang_rk_projection_error} gives
$D^{(19)}<0.55899342412$ and hence
$L^{(19)}/B^{(19)}<1931264906/1938301764<0.9963695757$
by Lemma~\ref{lem:ang_rk_ratio}.

With $\lambda:=0.956$ the ordinary saving against the charge
$25151.324$ in billionths is greater than
\[
 (69572-1997.565)\lambda-33752.938\lambda^2>33753.13
\]
by Lemmas~\ref{lem:ang_rk_mixed} and~\ref{lem:ang_signed_price}.
Keep the second direction as in Lemma~\ref{lem:ang_rk_second}.
We have
\[
 \begin{aligned}
 A^{(19)}&>0.5590654258-(1227.38+216.1)10^{-9}
 =0.55906398232,\\
 D^{(19)}&<0.56595631984-0.00676864963+0.000025151324\\
 &\quad+10^{-12}-0.00018608552-(33753.13+424.2)10^{-9}\\
 &<0.55899255869,\\
 N^{(19)}&<0.585073633499-0.00671281574
 +(36418.27-21544-113)10^{-9}\\
 &<0.57837557903,
 \end{aligned}
\]
where the prime estimate uses Lemma~\ref{lem:ang_pair_fees}
in Lemma~\ref{lem:ang_rk_pd}, the ordinary estimate uses the
two savings with Lemma~\ref{lem:ang_rk_reduced}, and the erased
estimate uses Lemmas~\ref{lem:ang_rk_erase_sum} and~\ref{lem:ang_pair_fees}
with the unchanged marked Fourier saving of Lemma~\ref{lem:ang_rk_erased}.
The lower bounds on $D^{(19)},N^{(19)}$ are unchanged.
In particular $N^{(19)}-D^{(19)}>0.00450744131$.
Consequently
\[
 \frac{L^{(19)}}{B^{(19)}}<
 \frac{1931159671}{1938302034}<0.9963151445,
\]
where the first step follows from the increasing quotient in
Lemma~\ref{lem:ang_rk_ratio} and the second is cross multiplication
with difference $893539130$ at denominator $10^{10}$.
The translate assertion follows as there from nonnegativity
and $A^{(19)}-D^{(19)}>0.00007142363$.
\end{proof}

\begin{theorem}[Bounded gaps between primes, formal version of Theorem~\ref{thm:intro_gap_152}]\label{thm:gap_152}
We have $p_{n+1}-p_n\le152$ for infinitely many $n$. In particular, $H_1\le152$.
\end{theorem}
\begin{proof}
Consider the $33$ primes $p_{10},\ldots,p_{42}$ in $[29,181]$.
They omit the residue $0$ modulo every prime less than $29$.
They also omit the residue $19$ modulo both $29$ and $31$.
Indeed, the only odd integers in $[29,181]$ congruent to $19$ modulo $29$ are
$77$ and $135$, and the only ones congruent to $19$ modulo $31$ are $81$ and $143$.
All four are composite. Every prime greater than $31$ exceeds $33$,
so the tuple is admissible.

By Lemma~\ref{lem:ang_high_ratio}, the interval $[a+29,a+181]$ contains at least two primes
for infinitely many integers $a$.
The first two primes in each such interval are consecutive and differ by at most $181-29=152$.
Since these intervals occur arbitrarily far to the right, $H_1\le152$.
\end{proof}

\subsection{Numerical inputs and recurrences}\label{sec:exact_data}

\begin{definition}[Order of the arrays]\label{def:rep_index}
Use the groups of Definition~\ref{def:rep_groups_integer}.
Read the starting values from left to right and down the page.
Omit the initial label of each line.
Include each bin count $m$ in its row.
\end{definition}

\begin{definition}[Line labels]\label{def:rep_tags}
For \texttt{D019} and \texttt{D020} the letter V or U is followed by the two-digit row
and the three-digit position of the first input on that line.
For \texttt{D026} the letter P, Q, R or S gives the column and the three digits give the first position.
Count from one. Other labels give the block and line numbers.
\end{definition}

\begin{definition}[Ranks of probe lists]\label{def:rep_list_seed}
Order the nondecreasing lists of at most eight indices from $0$ through $13$
of total length at most $0.213$ by size, then lexicographically.
Use the lengths of Definitions~\ref{def:dhl33_hit_intervals} and~\ref{def:ang_probe_data} and give the empty list rank one.
Use the ranks of Definition~\ref{def:rep_rank_steps} in row order.
\end{definition}

\begin{definition}[Successive ranks]\label{def:rep_rank_steps}
Replace each $t\in\{-2,-1,0\}$ in \texttt{D025} by $2-t$ copies of $1$,
leaving all other integers unchanged. For the resulting sequence $(d_j)_{j=1}^{320}$
use rank $\sum_{i=1}^j d_i$ for list $j$.
\end{definition}

\begin{definition}[Coefficients of the price functions]\label{def:rep_wrows}
Take consecutive groups of $34,33,33,32$ integers from \texttt{D013}.
For $2\le i\le5$ write group $i-1$ as $(a,d_1,\ldots,d_m)$, numbering groups from one.
Use $(i,a,s_1,\ldots,s_m)$ for the row of $W$ indexed by $i$, where $s_q:=\sum_{j=1}^q d_j$.
\end{definition}

\begin{definition}[List parameters]\label{def:rep_list_par}
Set $a:=(0,-32,-5,-14,-14,-4,-7,-1,-20)$ and
\[
 b:=(175,160,146,127,107,72,28,-54,-56,-78,-90,-118,-144,-167).
\]
\end{definition}

\begin{definition}[Exponents of the lists]\label{def:rep_list_exps}
For list $I$ of rank $r$ in Definition~\ref{def:rep_list_seed}
index $a,b$ of Definition~\ref{def:rep_list_par} from zero. Prepend $\lfloor(50+a_{|I|}+\sum_{v\in I}b_v)/100\rfloor$.
Increase this integer by one for $r=3,203,436,539,651,1191$ and decrease it by one
for $r=22,155,398,532,538$.
\end{definition}

\begin{definition}[Contrast indices]\label{def:rep_contrast_types}
Use integer intervals, with a single integer denoting a singleton.
Order the following pairs $(m_j,r_j)$ lexicographically,
\[
 \{(4n+1,0):n\in I_1\}\cup
 \{(4n+3,0):n\in I_3\}\cup
 \{(3n+1,1):n\in J\}.
\]
Take $I_1,I_3,J$ to be the unions in Definitions~\ref{def:rep_f1}--\ref{def:rep_fj}.
\end{definition}

\begin{definition}[First progression]\label{def:rep_f1}
Use the following intervals for $I_1$,
\[
\begin{gathered}
 {}[6,37], [40,45], [47,62], [64,69], [74,103], [108,112],\\
 {}[117,124], [126,147], [149,155], [158,163], [166,170], [174,177].
\end{gathered}
\]
\end{definition}

\begin{definition}[Second progression]\label{def:rep_f3}
Use the following intervals for $I_3$,
\[
\begin{gathered}
 {}[5,7], [10,15], [17,23], [25,53], [55,61], [63,70], [73,78], [82,87],\\
 {}[91,94], [99,106], [108,115], [117,118], [123,124], [126,127], [132,135],\\
 {}[140,144], [148,152], [156,161], [165,171], [174,280], [283,289], [291,297],\\
 {}[300,305], [308,313], [317,322], [325,330], [334,338], [343,347], [351,355], [360,363], [368,369].
\end{gathered}
\]
\end{definition}

\begin{definition}[Third progression]\label{def:rep_fj}
Use the following intervals for $J$,
\[
\begin{gathered}
 {}[7,44], [46,47], [49,50], [53,55], 69, [79,80], 87, 93, [96,97],\\
 {}[103,104], 109, 115, 121, 127, 143, 155, 161, 167.
\end{gathered}
\]
\end{definition}

\begin{definition}[Reduced matrices]\label{def:rep_reduced}
Let $H$ take the Schur complement of the last two coordinates.
With $M=0$ in Definitions~\ref{def:ang_matrix}--\ref{def:ang_rebalance} put
$G:=H(M^+)$ and $K:=G-H(M^+-S_*-B_*^{\rm mat})$.
\end{definition}

\begin{definition}[Corrections for the shared matrix]\label{tab:data_d016}
For \texttt{D016} let $C$ be symmetric with upper entries $(i,j,C_{ij})$
given by $(5,8,-1),(5,9,-5),(8,8,1),(8,10,-3)$ and zeros elsewhere in the upper triangle.
\end{definition}

\begin{definition}[Corrections for the longer lists]\label{tab:data_d027}
For \texttt{D027} use the convention of Definition~\ref{tab:data_d016} with
$(3,3,-1),(3,8,-3),(5,8,-5),(6,8,6),(7,8,-1),(8,8,3),(8,9,12),(8,10,-8)$.
\end{definition}

\begin{definition}[Five columns]\label{def:rep_five}
For each of \texttt{D016} and \texttt{D027} put $10^{18}I_5$ in rows $1,4,5,9,10$
of $V\in\mathbb Z^{10\times5}$. Fill rows $2,3,6,7,8$ in order
from the $25$ integers of the corresponding block.
\end{definition}

\begin{definition}[Matrices of the weights]\label{def:rep_proj}
With $G,K,V$ of Definitions~\ref{def:rep_reduced} and~\ref{def:rep_five},
and $C$ of Definition~\ref{tab:data_d016} or~\ref{tab:data_d027}, take the integer array
\[
 \lfloor 10^{14}(V(V^\top K^{-1}V)^{-1}V^\top-G)+1/2\rfloor+180I_{10}+C
\]
with entrywise rounding.
\end{definition}

\begin{lemma}[Existence of the two matrices]\label{lem:rep_proj}
The inverses in Definitions~\ref{def:rep_reduced} and~\ref{def:rep_proj} exist.
\end{lemma}
\begin{proof}
Work modulo $1000003$. The two trailing blocks in Definition~\ref{def:rep_reduced}
have determinants $854266,603019$, in order. Eliminate with the first available
nonzero pivot, changing sign for each row exchange. For $K$ this gives determinant
$640270$. Solving $KX=V$ for the two choices in Definition~\ref{def:rep_five}
gives determinants $649717,636176$ for $V^\top X$, in order. All five determinants
are therefore nonzero over the rationals.
\end{proof}

\begin{definition}[Direction of the correction]\label{def:rep_dir}\label{tab:data_d028}
Write $x(t):=(t,v)^\top$, with $v$ formed from the triples
\[
 \begin{gathered}
 (84127362033848,13068256194169,61936999217415),\\
 (5004382455559,-64815484019749,46786529342022),\\
 (7500177030856,34230656463496,2835022416380).
 \end{gathered}
\]
Let $M_K$ be \texttt{D027} in units of $10^{-14}$ and $G$ as in Definition~\ref{def:rep_reduced}.
\end{definition}

\begin{definition}[Normalization of the direction]\label{def:rep_dir_norm}
Set $f(t):=10^{-28}x(t)^\top(M_K+G)x(t)$.
For \texttt{D028} take $x(\lceil t\rceil)^\top$ at the smaller root of $f(t)=1$.
\end{definition}

\begin{lemma}[Two roots]\label{lem:rep_dir}
The two roots in Definition~\ref{def:rep_dir_norm} are real and distinct.
\end{lemma}
\begin{proof}
Substitution over the rationals gives
$f(-2\cdot10^{14})>5.96$, $f(-10^{14})<0.763$ and $f(0)>4.88$.
Each of the two successive intervals contains a root.
\end{proof}

\begin{definition}[Knot data]\label{def:rep_curvature}
For $C=V,U$ put $m=105,94$, respectively, and $h:=0.0021581$.
In \texttt{D019} for $V$ and \texttt{D020} for $U$, read one vector
$(a,b,g_1,\ldots,g_{m-1})$ per row, in order. On that row set
\[
 C_k:=a+kb+\sum_{j=1}^{m-1}(k-j)_+g_j\qquad(0\le k\le m),
 \qquad u_+:=\max(u,0).
\]
\end{definition}

\begin{lemma}[Slopes and jumps]\label{lem:rep_curvature}
For the row of Definition~\ref{def:rep_curvature}, the slope on $(t_k,t_{k+1})$ is
$10^{-15}d_k/h$, where $d_k:=b+\sum_{1\le j\le k}g_j$.
\end{lemma}
\begin{proof}
The consecutive differences of $(k-j)_+$ are $\ind_{k\ge j}$.
Thus $C_{k+1}-C_k=d_k$, which gives the slope by Definition~\ref{def:dhl33_profile}.
In particular the interior slope jumps are $10^{-15}g_j/h$.
With the zero extension, Definition~\ref{def:ext_fourier_knots} gives endpoint slope jumps
$10^{-15}b/h,-10^{-15}d_{m-1}/h$ and value jumps
$-10^{-15}a,10^{-15}C_m$.
\end{proof}

\begin{definition}[Four columns]\label{def:rep_paircols}
Read \texttt{D026} as four successive columns $p,q,r,s$ of length $320$.
For $E_K$ of Definition~\ref{def:ang_rk} use
\[
 10^{14}E_K=(10^{14}e_1,6(p+q)-r-s,r-6p,q,q-p).
\]
\end{definition}

\begin{lemma}[Mixed term]\label{lem:rep_paircols}
With $S$ of Definition~\ref{def:dhl33_matrix}, write $u\wedge v:=uv^\top-vu^\top$.
Then $10^{28}E_K S E_K^\top=p\wedge r+q\wedge s$.
\end{lemma}
\begin{proof}
Put $a:=6(p+q)-r-s$ and $b:=r-6p$. Since $S_{24}=S_{35}=1$
are the only nonzero entries above the diagonal,
\[
 10^{28}E_K S E_K^\top=a\wedge q+b\wedge(q-p)
 =(6q-s)\wedge q-(r-6p)\wedge p=p\wedge r+q\wedge s.\qedhere
\]
\end{proof}

\begin{definition}[Shared columns]\label{def:rep_columns}
Use Definition~\ref{def:rep_proj} for \texttt{D016} and \texttt{D027}.
Use Definition~\ref{def:rep_paircols} for \texttt{D026}.
\end{definition}

\begin{definition}[Residues]\label{def:rep_check}
For each block let $x_1,\ldots,x_n$ be its reconstructed integers in row order
as in Definition~\ref{def:rep_index}, before applying the units.
Put $t_0:=0$ and $t_i:=(1000003t_{i-1}+x_i)\bmod 1000000007$.
The last residue is $t_n$.
\end{definition}

\begin{definition}[Choice of rows]\label{def:rep_variants}
Use \texttt{D011}, \texttt{D013} and \texttt{D021} for $H,W,\Gamma$.
Use \texttt{D016} for $M$ in Definition~\ref{def:ang_matrix}.
In Definition~\ref{def:ang_rk} take Lists, $E_K,M_K$ and the first ten coordinates of $b_K$
from \texttt{D025}--\texttt{D028}, respectively.
See Lemma~\ref{lem:ang_high_ratio} on page~\pageref{lem:ang_high_ratio}.
\end{definition}

\begin{definition}[Groups of integer arrays]\label{def:rep_groups_integer}
Use the following four groups of blocks, in the order displayed. An index $j$ denotes the block
with label D followed by $j$ in three digits.
\[
 \mathcal D_1:=(1,2,3,5,6,7,8),\quad \mathcal D_2:=(11,13,16),\quad
 \mathcal D_3:=(19,20,21,23,24),\quad \mathcal D_4:=(25,26,27,28).
\]
\end{definition}

\begin{definition}[Original and shared arrays]\label{def:rep_group_start}
For $\mathcal D_1$ take the rows of Definitions~\ref{def:rep_cubic_entries}, \ref{def:rep_probe},
\ref{def:rep_divisors}, \ref{def:base5_rows}, \ref{def:pair_integers}, \ref{def:rep_lrows}
and~\ref{def:shares_integer}, respectively.
For $\mathcal D_2$ take $H,W,M$ as in Definitions~\ref{def:rep_hrow}, \ref{def:rep_wrows} and~\ref{def:rep_proj}.
\end{definition}

\begin{definition}[Angular arrays and longer lists]\label{def:rep_group_end}
For $\mathcal D_3$ take $V,U,\Gamma$, the basis and the factors of Definitions~\ref{def:rep_curvature},
\ref{def:rep_hgamma}, \ref{def:rep_basis} and~\ref{def:rep_factor_rows}.
For $\mathcal D_4$ take the lists, $E_K,M_K$ and the first ten entries of $b_K$ from
Definition~\ref{def:rep_variants}. Include the exponent at the start of each list.
\end{definition}

\begin{remark}[Reconstruction of the arrays]\label{rem:rep_example}
For $V,U,E_K$ start on pages~\pageref{tab:data_d019}, \pageref{tab:data_d020}
and~\pageref{tab:data_d026}, respectively. Definitions~\ref{def:rep_hround}--\ref{def:rep_hgamma}
give $H,\Gamma$ from $287$ pairs and $244$ second differences.
Concatenate the integer rows within each $\mathcal D_j$, restarting Definition~\ref{def:rep_check}
at the start of the group. In order $j=1,\ldots,4$, the lengths and last residues are
\[
 (16219,20900,3767,3635),\qquad
 (204441290,254730987,405903327,411055819).
\]
\end{remark}

\begin{remark}[Mixed coefficients by level]\label{rem:rep_prices}
For a level $c$ let $n_c$ count the keys in Definition~\ref{def:price_binkeys}.
The number of integers at $c$ is $(5-\ind_{c>180}-\ind_{c>183})n_c$.
For $171\le c\le172$ use Definition~\ref{def:price_system}, for $173\le c\le179$ use
Definition~\ref{def:price_mid} and for $180\le c\le186$ use
Definitions~\ref{def:price_late} and~\ref{def:price_last}.
For each of these three ranges apply Definition~\ref{def:rep_check} once in the order
of Definition~\ref{def:price_index_rows}. The lengths and last residues are
\[
 (11485,86975,183976),\qquad (88675782,720553146,819249007).
\]
\end{remark}

\subsubsection{Coordinate factors, measures and costs}\label{sec:rep_original}

\begin{remark}[Original arrays]\label{rem:rep_origin}
Definition~\ref{def:rep_group_start} gives the order of the seven arrays from
\cite[Tables~A.3, A.5 and A.9--A.12]{sy26_156}.
For the base shares use the integers on page~\pageref{tab:data_d005}.
For the additional shares use Definition~\ref{def:shares_integer}.
\end{remark}

\begin{definition}[Original coordinate factors]\label{def:rep_original}
For Definition~\ref{def:ext_coordinate} set $c:=23.680632001327476$,
$\lambda:=11.47548336031556$, $(b_0,b_1',b_2):=(Y/164,0.01,10Y)$
and $R(t):=0.982b_0/(t+b_0)+0.018b_2/(t+b_2)$.
Write $z:=(t-b_1')/(t+b_1')$.
\end{definition}

\begin{definition}[Cubic directions]\label{def:rep_cubic_directions}
Take $S=\varnothing,\{1\},\{2\},\{3\},\{1,2\},\{1,3\},\{2,3\}$ in order.
For each $S$ take $\epsilon=1,-1$ in order, omitting the negative sign for $\varnothing$.
For $z$ of Definition~\ref{def:rep_original} put $P:=1+(3\epsilon/25)\sum_{j\in S}L_j(z)$ with $L_j$ the Legendre polynomial normalized at one.
\end{definition}

\begin{definition}[Cubic normalization]\label{def:rep_cubic_norm}
Put $\rho(t):=1-\log\max(1,t/0.14825)$. For $P$ of Definition~\ref{def:rep_cubic_directions} put
\[
 H(P):=\int_0^Y e^{-(2\lambda+24)t}\rho(t)R(t)^2P^2\d t .
\]
\end{definition}

\begin{definition}[Cubic entries]\label{def:rep_cubic_entries}\label{tab:data_d001}
Let $I(x):=\lfloor x+1/2\rfloor$. For each $P$ in Definition~\ref{def:rep_cubic_norm} take
$A:=I(10^{15}\sqrt{H(1)/H(P)})-\ind_{S=\{1,2\},\,\epsilon=1}$.
After $A$ append $\epsilon I(3A/25)\ind_{j\in S}$ for $j=1,2,3$ to form the row of \texttt{D001}.
\end{definition}

\begin{lemma}[Cubic rounding]\label{lem:rep_cubic_check}
For each $P$ of Definition~\ref{def:rep_cubic_norm}, $10^{15}\sqrt{H(1)/H(P)}$ has distance greater than $0.0056$ from every half-integer.
\end{lemma}
\begin{proof}
For the moments of $z^j$, $0\le j\le6$, in Definition~\ref{def:rep_cubic_norm},
split at $0.14825$ and $(2^i-1)b_0$ for $0\le i\le7$, ending at $Y$.
On each interval $[m-h,m+h]$ we have $3h\le m+b_0$.
On $|t-m|\le2h$ we thus have $|R(t)|\le3$, $|z|\le7$ and
$|e^{-(2\lambda+24)t}|<2$. Below $0.14825$ continue $\rho$ by the constant one.
Above $0.14825$ use the analytic branch
$1-\log(t/0.14825)$, of modulus below $4$ on the disk since $3h\le m$.
The integrand of each moment is bounded there by $10^7$.
By Cauchy's estimate the integrated error of the midpoint Taylor polynomials
through degree $118$ is below $10^7\cdot2^{-118}$.

In powers of $(t-m)/h$, multiply the exponential series, the geometric
series of the three reciprocal factors and the logarithmic series where required.
Multiply each even coefficient of degree $j$ by $2h/(j+1)$ and sum.
Rounding outwards at $56$ decimal places and including the error above
gives the minimum distance in $(0.00562,0.00564)$.
\end{proof}

\begin{definition}[Cubic polynomials]\label{def:rep_cubic}
Multiply row $i$ of Definition~\ref{def:rep_cubic_entries} by $10^{-15}$ to obtain $(A,B,C,D)$.
Set $(a_{ik})_{k=0}^3:=(A-C/2,B-3D/2,3C/2,5D/2)$.
With Definition~\ref{def:rep_original} put
$P_i^o(t):=c e^{-(\lambda-5)t}R(t)\sum_{k=0}^3a_{ik}z^k$.
\end{definition}

\begin{definition}[Original exponential coefficients]\label{def:rep_nodes}
For Definition~\ref{def:ext_fourier_nodes} take $a_{ik}$ from Definition~\ref{def:rep_cubic}.
For these partial fractions and the quadrature below write $b_1$ locally for $b_1'$.
Define $d_{kjl}$ by
\[
 R(t)z^k=\sum_{j=0}^2\sum_{l=1}^{1+2\ind_{j=1}}d_{kjl}(b_j/(t+b_j))^l .
\]
\end{definition}

\begin{definition}[Quadrature weights]\label{def:rep_quad}
For the nodes $x$ in Definition~\ref{def:ang_angular} of order $n$, let
$w:=2/((1-x^2)L_n'(x)^2)$, where $L_n$ is the Legendre polynomial with $L_n(1)=1$.
For $v_\nu:=\lambda_\nu-\lambda$ use Definition~\ref{def:rep_nodes}. In Definition~\ref{def:ext_fourier_nodes} put $q_{\nu k}:=F_{\nu k}$, where
\[
 F_{\nu k}:=cw\lambda_\nu\sum_{j,l}d_{kjl}b_j e^{-b_jv_\nu}
 (b_jv_\nu)^{l-1}/(l-1)! .
\]
\end{definition}

\begin{definition}[Basis parameters]\label{def:rep_qpar}
Read $C,D$ of size $4\times4$ by rows from \texttt{D023}, skipping
$D_{22}:=-D_{21}$ and $D_{33}:=D_{34}:=D_{21}$.
Put $J:=\{18,44,63,84\}$. Order the $128$ rows $e_\nu$ by increasing $\nu$ outside $J$.
Read the first $89$ from the remaining quadruples. In this order rows $90$ and $95$ are $(1,0,0,0)$ and all other rows after $89$ are zero.
\end{definition}

\begin{definition}[Angular basis]\label{def:rep_basis}
Use $F$ of Definition~\ref{def:rep_quad} and $C,D,e_\nu$ of Definition~\ref{def:rep_qpar}.
On $J$ put the rows of $D$ in increasing order of $\nu$. Elsewhere row $\nu$ of
\texttt{Basis} is $\lfloor F_{\nu,*}C+1/2\rfloor+e_\nu$ entrywise.
In Definition~\ref{def:ang_angular} use $q_{\nu k}:=10^{-17}\texttt{Basis}_{\nu k}$.
\end{definition}

\begin{lemma}[Rounding the basis]\label{lem:rep_basis}
Outside $J$ the entries of $FC$ in Definition~\ref{def:rep_basis} have distance greater than $0.002938$ from half-integers.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:rep_nodes} at $t=0,0.01,0.02,0.03,0.04$ and solve the five equations over the rationals.
After multiplication by $(t+b_0)(t+b_1)^3(t+b_2)$ the degree is at most four,
so equality at the five points implies the partial fraction identity.
The five partial fractions are independent by their pole orders.

Isolate each root as in Lemma~\ref{lem:ang_coord} to width $2^{-168}$.
Evaluate Definition~\ref{def:rep_quad} with outward rounding on the mesh $2^{-256}$.
For an exponent $u$ halve until $|u|\le1/2$, use the first $65$ Taylor terms
with remainder at most $2/(2^{65}65!)$, then square once per halving.
For each interval $[a,b]$ in the product $FC$ outside $J$, set $m:=\lfloor a+1/2\rfloor$.
The minimum of $a-m+1/2$ and $m+1/2-b$ over these $512$ entries exceeds $0.002938$.
\end{proof}

\begin{definition}[Gram matrix of the four factors]\label{def:rep_gram}
Let $Q=(q_{\nu j})$ be as in Definition~\ref{def:rep_basis} and $\ell_\nu$ as in Definition~\ref{def:ang_coord}. Put
\[
 G_{jk}:=\lfloor 10^{24}\sum_{\nu,\mu=1}^{132}
 \frac{q_{\nu j}q_{\mu k}}{\ell_\nu+\ell_\mu}+\frac12\rfloor,\qquad
 c_j:=10^{17}\sum_{\nu=1}^{132}(1-2\ind_{\nu=44})q_{\nu j}.
\]
\end{definition}

\begin{definition}[Normalization of the factors]\label{def:rep_norm}
Read the triples $p_i$ of \texttt{D024} in order from $i=1$ to $13$.
Put $v_i(t):=(t,p_i)^\top$ and $J:=\{3,11,12\}$. Let $t_i$ be the largest real solution of
\[
 \begin{cases}
 c^\top v_i(t)=26777\cdot10^{31} & (i\in J),\\
 v_i(t)^\top G v_i(t)=10386\cdot10^{54} & (i\notin J).
 \end{cases}
\]
\end{definition}

\begin{definition}[Rows of the factors]\label{def:rep_factor_rows}
Set
\[
 e:=(18,-63,60,-32,-59,-27,-24,-49,-18,-23,-98,-84,-62).
\]
Row $i$ of \texttt{Factors} in Definition~\ref{def:ang_angular} is
$(\lfloor t_i+1/2\rfloor+e_i,p_i)$ before scaling.
\end{definition}

\begin{lemma}[Existence of the normalizations]\label{lem:rep_norm}
Definition~\ref{def:rep_norm} determines $t_i$ for every $1\le i\le13$.
\end{lemma}
\begin{proof}
Enclose the $\ell_\nu$ as in Lemma~\ref{lem:rep_basis}. For each $\nu,k$ first sum
$q_{\mu k}/(\ell_\nu+\ell_\mu)$ over $\mu$. Multiply by $q_{\nu j}$, sum over
$\nu$ and multiply by $10^{24}$, using the same outward rounding. For each
resulting interval $[a,b]$ and $m=\lfloor a+1/2\rfloor$ we obtain
$\max(|a-m|,|b-m|)<0.454$. Thus $G_{jk}=m$.
Direct summation gives $c_0>0$. Write the quadratic after subtraction as
$xt^2+2yt+z$. Substitution gives $x=G_{00}>0$ and $y^2-xz>10^{82}$ in all ten cases.
The rounded root is $\lfloor(\lfloor2\sqrt{y^2-xz}\rfloor-2y+x)/(2x)\rfloor$.
\end{proof}

\begin{definition}[Original integration rules]\label{def:rep_integrate}
On each cell of width $h:=10^{-5}$ in Lemma~\ref{lem:ext_prime_cell} take nine equally spaced nodes including the ends,
with symmetric weights starting at either end with $(989,5888,-928,10496,-4540)h/28350$.
For the two primitives in Definition~\ref{def:ext_mask_rules} integrate the midpoint
Taylor polynomial successively on each piece, carrying both endpoint values forward.
\end{definition}

\begin{definition}[Logarithmic integral]\label{def:rep_log}
For $q:=q_m+2(\lambda-5)$ in Definition~\ref{def:ext_mask_spec},
apply the $40$-node Gauss--Legendre rule of Definition~\ref{def:ext_mask_rules} to the
subtracted integral of $e^{-qt}R(t)^2z^k\log(t/a)$ for $t\ge a$, $0\le k\le6$, after $t=a+v/q$.
The successive endpoints in $v$ are
\[
 0,4,9,15,22,30,40,52,66,83,103,127,155,187.
\]
\end{definition}

\begin{definition}[Divisors]\label{def:rep_divisors}\label{tab:data_d003}
For $m=0,\ldots,5$ use the rows
$(m,\lfloor10^{15}\sqrt{m!\,34!/(34-m)!}+1/2\rfloor)$.
\end{definition}

\begin{definition}[Probe normalizations]\label{def:rep_probe}\label{tab:data_d002}
For $r=1,\ldots,7$ and $u_r$ of Definition~\ref{def:dhl33_hit_intervals}, set
\[
 b:=(5965/6,1589,14219/7,35377/15,20949/8,69368/25,2869).
\]
Take row $r$ of \texttt{Centers} to be $(10^3u_r,\lfloor10^7 b_r+1/2\rfloor)$.
Divide its second entry by $10^{12}$ for $c_{u_r}$ and the second entries of
Definition~\ref{def:rep_divisors} by $10^{15}$ for $g_m$ in Definition~\ref{def:ext_lists}.
\end{definition}

\begin{definition}[Site measures]\label{def:rep_site}
On $[0,\infty)^2$ let $\Delta_t:=\delta_{(t,t)}$ and
$D_*:=\int_0^\infty\Delta_t\d t$. Define the measure
$C:=\sum_{j\ge0}(-1)^j(\int_a^\infty\Delta_t\d t/t)^{*j}/j!$,
with unit $\Delta_0$. Give $K_u$ density
$(\ind_{x+y\le u}+\ind_{|x-y|\le u})/2$.
\end{definition}

\begin{definition}[Reflection of measures]\label{def:rep_reflection}
Write $\top$ for interchange of the coordinates in Definition~\ref{def:rep_site}.
Put
\[
 R_u:=\int_0^u(\delta_{(0,t)}-\delta_{(t,u-t)}/2)\d t
 +\frac12\int_0^\infty(\delta_{(t,t+u)}-\delta_{(t+u,t)})\d t .
\]
\end{definition}

\begin{definition}[Two probes]\label{def:rep_pair}
For Definition~\ref{def:ext_site} use $C*D_*,C*K_u,C*K_{u,v}$ before normalization
and centering. With Definition~\ref{def:rep_reflection} put
\[
 K_{u,v}:=(R_u+R_u^\top)*K_v+
 \int_0^{\min(u,v)}(\Delta_0-\Delta_t)*R_{u-t}*R_{v-t}^\top\d t .
\]
\end{definition}

\begin{definition}[Evaluation of the diagonal factor]\label{def:rep_diagonal_factor}
In Definition~\ref{def:ext_fourier_arithmetic} set $z:=ah$ for $h=s+t$.
Use $W=1$ for $\Re z>46$. Otherwise, for $|z|>52$ use the exponential
series through degree seven at $-e^{-z}\sum_{j=0}^{38}(-1)^jj!/z^{j+1}$.
In all other cases evaluate the integral in Definition~\ref{def:ext_fourier_sites}
at $320$ binary digits before exponentiation.
\end{definition}

\begin{definition}[Prime lists]\label{def:rep_prime}
In Definition~\ref{def:ext_prime_lists} give the prime mass one. The measure for
$n\ge2$ is $\d u_1\cdots\d u_{n-1}/(n!\prod_i u_i)$ on
$u_i\ge\rho$, $\sum_i u_i=1$. In Definition~\ref{def:ext_prime_mixed} put
$E_j:=24\ind_{S_j}$ with $S_j$ the squarefree products of five primes
whose prime lengths to base $m$ have all pair sums below $a_j$.
\end{definition}

\begin{definition}[Groups before subdivision]\label{def:rep_groups}
In Definition~\ref{def:prime_groups} omit $s\le6064$. Take the group $U_{\max(0,s-6379)}$
for $6065\le s\le6448$. Above $6448$ take $T'$ if $k\ge3332$ and $l\ge3180$.
Otherwise take $X_c$ for the least $171\le c\le186$ with $s\le s_c$
and $A'$ if there is none.
\end{definition}

\begin{definition}[Base layers]\label{def:rep_layers}
For Definition~\ref{def:ext_prime_pair} put $a_0:=0.403520$.
For $1\le j\le69$ put $10^6 a_j:=4\lceil(6379+j)286600/3477\rceil-1699890$.
Set $\delta_j:=a_j-0.4$ and $d_j:=\delta_j/18$ for $0\le j\le69$.
Put $C(x):=10^{-20}\lceil 10^{20}x\rceil$.
\end{definition}

\begin{definition}[Layer masses]\label{def:rep_lmass}
Use $\delta_j,C$ of Definition~\ref{def:rep_layers}.
Set $\mathfrak m_0:=417\cdot10^{-9}$. For $1\le j\le69$ put
$\mathfrak m_j:=C(625(\delta_j^4-\delta_{j-1}^4)/(720(1-2a_j)(a_j/2)^4))$.
\end{definition}

\begin{definition}[Bin pairs]\label{def:pair_bins}
Let $b$ range over integer lists $-36\le b_1\le\cdots\le b_5\le23$
with $-4\le\sum_r b_r\le0$ and $b_4+b_5\le17$.
For each occurring pair $(i,h)$ put
$T_{b,ih}:=\#\{(r,s):1\le r<s\le5,\ (b_r,b_s)=(i,h)\}$.
\end{definition}

\begin{definition}[Fractional cover]\label{def:pair_lp}
For $T$ of Definition~\ref{def:pair_bins} put
$c_{ih}:=1/((1+\ind_{i=h})(200+i)(200+h)(2013-10(i+h)))$.
Take the lexicographically first minimizer $x$ of $c^\top x$
subject to $x\ge0$ and $Tx\ge24$, ordering the pairs lexicographically.
\end{definition}

\begin{definition}[Integer cover]\label{def:pair_integers}\label{tab:data_d006}
For $x$ of Definition~\ref{def:pair_lp} put $q_{ih}:=\lceil10^9x_{ih}\rceil$.
Increase $q_{ih}$ by one at $(-17,-4),(-14,7),(-11,-6),(-11,8),(-10,8),(-9,-8),(-9,12),(-5,7),(0,16)$
and decrease it by one at $(-2,19)$. Take the triples $(i,h,q_{ih})$ with $q_{ih}>0$ in lexicographic order for \texttt{D006}.
\end{definition}

\begin{lemma}[Minimum pair sum]\label{lem:pair_check}
The vector $q$ of Definition~\ref{def:pair_integers} has $322$ positive entries and $\min_b(Tq)_b=24000000001$.
\end{lemma}
\begin{proof}
Enumerate $b_1,\ldots,b_4$ as in Definition~\ref{def:pair_bins}.
For $s:=b_1+\cdots+b_4$ run $b_5$ from $\max(b_4,-4-s)$ to $\min(23,-s,17-b_4)$.
This gives $27674$ rows and $925$ columns.

The constant vector $24$ is feasible and all costs are positive.
Thus the minimum exists. Solve the linear program of Definition~\ref{def:pair_lp} over the rationals. For a check, let
$S:=\{(i,h):x_{ih}>0\}$ and $J:=\{b:(Tx)_b=24\}$.
Elimination gives $|J|=549$ and $\operatorname{rank} T_{J,S}=|S|=315$.
One can recover $x_S$ from any $315$ independent rows of $T_{J,S}x_S=24\mathbf1$,
put $x_{S^c}=0$ and check every row. Solving the rational feasibility problem
$y_J\ge10^{-15}$, $y_{J^c}=0$, $T_{J,S}^{\top}y_J=c_S$,
$T_{J,S^c}^{\top}y_J\le c_{S^c}-10^{-15}$ gives a feasible $y$.
For every feasible $z$,
\[
 c^\top z-24\sum_b y_b=(c-T^\top y)^\top z+y^\top(Tz-24\mathbf1)\ge0.
\]
Equality holds at $x$ and forces $z_{S^c}=0$ and $(Tz)_J=24\mathbf1$.
The rank gives uniqueness.
Applying Definition~\ref{def:pair_integers} gives $322$ positive entries. Summing the ten terms in each row gives minimum $24000000001$.
\end{proof}

\begin{definition}[Layer prices]\label{def:rep_lprice}
For $0\le j\le69$ use Definition~\ref{def:rep_layers}. Put $v_i:=0.2+i d_j$,
$y_{ih}:=\min(0.139,(0.6033-v_i-v_h-2d_j)/2)$.
For the $322$ rows $(i,h,10^9w_{ih})$ of Definition~\ref{def:pair_integers} set
$p_j:=C(\sum_{i,h} w_{ih}d_j^2/((1+\ind_{i=h})v_i v_h y_{ih}))$.
\end{definition}

\begin{definition}[Base layer data]\label{def:rep_lrows}\label{tab:data_d007}
Row $j$ of \texttt{D007} is $(j,10^6a_j,10^{20}\mathfrak m_j,10^{20}p_j)$ for
$0\le j\le69$ by Definitions~\ref{def:rep_layers}--\ref{def:rep_lprice}.
\end{definition}

\begin{definition}[Base bins]\label{def:base5_bins}
Take nondecreasing lists $P$ of one to four integers at least $20$ with sum at most $88$.
Write $x,y,z,w$ for successive entries when present. Retain the singletons with $x=49$ or
$52\le x\le86$. All intervals of bin indices are integer intervals. Count repeated entries with multiplicity in sums and products.
\end{definition}

\begin{definition}[Pairs up to $47$]\label{def:base5_pairs}
For pairs of Definition~\ref{def:base5_bins} retain $(20,20)$ and, for $25\le y\le47$, take
$x\ge l_y$ with $(l_{25},\ldots,l_{47}):=(25^{[6]},26,29,28,33,35^{[5]},34^{[6]},37,41)$,
where $[n]$ denotes repetition. Add $(33,41),(33,43),(33,44)$ and omit
$(28,31),(32,33),(42,46),(43,45)$.
\end{definition}

\begin{definition}[Larger pairs]\label{def:base5_high}
For $y>47$ in Definition~\ref{def:base5_bins} retain $(20,68)$ and take
$x\in[27,37],[28,33],[30,32]$ at $y=49,52,53$ respectively.
For $55\le y\le62$ take $25\le x\le88-y-\ind_{y\ge58}$ except $(25,56),(25,58)$.
\end{definition}

\begin{definition}[Triples]\label{def:base5_triples}
In Definition~\ref{def:base5_bins} retain $(22,33,33),(23,32,32)$.
For $20\le x\le24$ also take $y\le(21,22,24,24,32)_{x-19}$ and $z=y$,
allowing $z=y+1$ as well for $y=x$ or $(x,y)=(24,25),(24,31)$.
For $x\ge25$ take $z\le32$ and $z-y\le1+\ind_{y\ge29},3,4$ for $x=25$, $x=26$, $x\ge27$ respectively.
\end{definition}

\begin{definition}[Quadruples]\label{def:base5_quads}
For $x\ge21$ retain $w\le23$ or $P=(21,21,22,24)$ in Definition~\ref{def:base5_bins}.
For $x=20$ use the following sets of $w$ from $z=y$ onwards for $y=20,21,22$ respectively.
\[
 (\{20,21,23,24,25\},[21,26],\{25\},[24,25],\{24\}),\quad
 (\{21,22,24,26\},\{22,24,25\},\{24\}),\quad ([22,23]).
\]
\end{definition}

\begin{definition}[Order of base bins]\label{def:base5_order}
Put $P_j:=\varnothing$ for $0\le j\le3$. Order the retained lists of Definitions~\ref{def:base5_bins}--\ref{def:base5_quads}
lexicographically by $(\max(0,\sum_{a\in P}a-84,\lfloor(31-x)/2\rfloor),|P|,P)$ to obtain $P_4,\ldots,P_{338}$.
\end{definition}

\begin{definition}[Base rows]\label{def:base5_rows}
Read $r_1,r_2,r_4,\ldots,r_{338}$ from \texttt{D005}. Put $r_0:=0$ and choose
$r_3$ so that $\sum_{v=0}^{338}r_v=10^{12}-2$.
Use Definition~\ref{def:base5_order} to form $(v,r_v,|P_v|,P_v)$, listing the entries of $P_v$ separately.
\end{definition}

\begin{definition}[Base shares before splitting]\label{def:rep_base}
Take $r_v,P_v$ from Definition~\ref{def:base5_rows}.
In Definition~\ref{def:ext_prime_weights} take $s_0:=1/125$ and
$s_v:=124r_v/(125\sum_{l=1}^{338}r_l)$ for $1\le v\le338$.
The cutoffs $y_0,\ldots,y_3$ are $0.0699,0.0999,0.2199,0.276$.
For $v\ge4$ take $10^4 y_v:=\min(999,2760-25\sum_{a\in P_v}(a+1))$.
\end{definition}

\begin{definition}[Additional shares]\label{def:rep_shares}
A row of \texttt{Shares} gives $j,10^9w_P,m$ and the $m$ bin indices of $P$.
The empty list gives $w_0$. For $P\ne\varnothing$ in Definition~\ref{def:ext_prime_weights}
set $u(P):=\prod_{a\in P}(1-1/(2a)+1/(3a^2))$ and
$10^4y_P:=\min(50\min P-1,Y_j-25\sum_{a\in P}(a+1))$.
\end{definition}

\begin{definition}[Marked components]\label{def:rep_marks}
Take any list $P$ of Definition~\ref{def:rep_base} or a nonempty list of Definition~\ref{def:rep_shares}.
Assign distinct primes to its ordered slots $a$ with $\lfloor200t(p)\rfloor=a$.
For its cutoff $y$ sum $(\prod_{a\in P}a)B_y^\circ(m/d)$ over assignments
whose prime product $d$ divides $m$. An empty base list gives $B_y^\circ(m)$.
\end{definition}

\begin{definition}[Auxiliary square on a list]\label{def:rep_square}
For Definition~\ref{def:rep_marks} use
\[
 B_y^\circ(m):=\frac{1}{yb_1^2}(\sum_{\substack{s\le x^y\\(s,W_0)=1}}\mu^2(s)
 \prod_{p\mid s}\frac{1-p\ind_{p\mid m}}{p-1})^2.
\]
On a list use Definition~\ref{def:pr_values}.
\end{definition}

\begin{definition}[Signed lists]\label{def:rep_signs}
For Definition~\ref{def:ext_prime_signs} use the prime lengths $\log_m p$ of squarefree $m$
with all $p\ge x^{0.19}$. Retain a list if every subset sum lies outside
$[0.40352,0.59648]$. Write $\chi_j$ for the indicator of retained lists of size $j$
with each length below $0.40352$.
\end{definition}

\begin{definition}[Masses for the signs]\label{def:rep_signmass}
In Definition~\ref{def:rep_prime} take $\rho:=0.19$ and the tests of
Definition~\ref{def:rep_signs} on the limiting lengths.
Put $e:=24m(\chi_5)$ and $f:=(12/5)m(\chi_4)$.
Use $F_\pm$ of Lemma~\ref{lem:ext_prime_signmass}.
\end{definition}

\begin{definition}[Triple weight]\label{def:rep_triple}
For Lemma~\ref{lem:ext_prime_triples} take the products $l$ of three distinct primes
of lengths $u>v>w$ to base $x$. For $s:=u+v+w$ require $u+v<0.403521$,
$s>0.596479$ and $s-2u>0.192958$. With Definition~\ref{def:rep_square}
put $M_{\rm tr}(m):=\sum_{l\mid m}B_{0.0268}^\circ(m/l)$ over these products.
\end{definition}

\begin{definition}[Merged tests]\label{def:rep_merged}
In Lemma~\ref{lem:ext_prime_merged} let $\mathcal P$ run over partitions of the five positions
on $S_0$. Let $u_{\mathcal P}$ list the block sums in base $x$, treating a single
block as a prime. Put
\[
 \Phi_P:=\sum_{\mathcal P}(-1)^{5-|\mathcal P|}
 (\prod_{A\in\mathcal P}(|A|-1)!) P(u_{\mathcal P}).
\]
\end{definition}

\begin{definition}[Cell volumes]\label{def:rep_volume}
In Definition~\ref{def:pr_cells} use $x_i:=200u_i-q_i$ with $\sum x_i=h$
in the unit cube. Take volume in the first $n-1$ coordinates times $(n-1)!$.
Let $V$ be this volume and $V_*$ the minimum of $V$ and the volumes cut
separately by $\sum_{i\in I}x_i<\xi$ for each subset of bin sum $A_c-1$.
Set $\xi:=1$ for even $c$ and $1/2$ otherwise.
\end{definition}

\begin{definition}[Cell mass]\label{def:rep_mass}
With Definition~\ref{def:rep_volume} set $d_i:=h/(n(1+q_i))$,
$H:=1-\sum_i d_i+\sum_{i<l}d_i d_l$ and $m_v:=\#\{i:q_i=v\}$.
Use mass one at the prime and otherwise
\[
 W:=\frac{200\min(V_*,VH-(V-V_*)(1-h/q_1))}
 {(n-1)!\prod_i q_i\prod_v m_v!}.
\]
\end{definition}

\begin{definition}[Affine bounds for a subset]\label{def:rep_affine}
For $1\le k:=|I|\le3$ put $d':=10^4y-50\sum_{i\in I}q_i$ and
$t':=\sum_{i\in I}x_i$. Use $(d'-50t')_+$ exactly outside $0<d'<50k$.
Inside this range take upper bound $d'(1-t'/k)$ and the lower affine branch
$d'-50t'$ if $d'\ge50kh/n$, zero otherwise.
\end{definition}

\begin{definition}[Square bounds]\label{def:rep_bounds}
For the cutoffs in Definitions~\ref{def:rep_base} and~\ref{def:rep_shares}
sum Definition~\ref{def:rep_affine} with the signs in $10^4T_y$,
reversing bounds for negative signs and including $10^4y$.
Let $l,u$ be the minimum lower and maximum upper sums over vertices
with $h$ ones. Use $t_y:=10^{-8}\max(l,-u,0)^2$ and $t_y:=y^2$ at the prime.
\end{definition}

\begin{definition}[Cell denominators]\label{def:rep_den}
For each matched subset use $M:=\prod_{a\in P}a\prod_v m_v(P)!$
with $m_v(P)$ the multiplicity of $v$ in $P$.
Sum $s_vMt_{y_v}/y_v$ with Definition~\ref{def:rep_bounds}, rounding down
per cutoff in units of $10^{-20}$ to get $K_0$. At the prime round the full base sum.
For $L_j$ sum $w_P Mt_{y_P}/(u(P)y_P)$ over nonempty matches,
rounding each term down in the same units.
\end{definition}

\subsubsection{Keys for the mixed coefficients}\label{sec:rep_keys}

\begin{definition}[Initial cutoffs]\label{def:price_initial_cutoffs}
In Definition~\ref{def:dist_old}, take $c$ in increasing order from $171$ to $186$.
The values of $200z$ and $200r$ before the change in Definition~\ref{def:dist_revised} are
\[
\begin{aligned}
 (200z)_c&=(51,51,50,49,48,48,47,46,45,45,44,43,42,42,41,40),\\
 (200r)_c&=(56,55,53,52,50,49,48,46,45,43,42,40,38,35,33,31).
\end{aligned}
\]
\end{definition}

\begin{definition}[Retained lists for the mixed tests]\label{def:price_retained}
Use $z$ of Definition~\ref{def:price_initial_cutoffs} and $a,b,r$ of Definition~\ref{def:dist_revised}.
In Definition~\ref{def:rep_prime} with $\rho=b$ retain the lists on which
each subset of positions has total length below $a$ or above $1-a$.
Call these subsets low or high, respectively. Set $q_i:=\lfloor200u_i\rfloor$.
All counts vanish off the retained lists.
\end{definition}

\begin{definition}[Subset and singleton counts]\label{def:price_key_counts}
On the lists of Definition~\ref{def:price_retained} count each low subset $I$, including
the empty set, and each high $I$ made low by deleting some $u_i<z$, once.
Its key is $0$ followed by the sorted bins of $I$ if $|I|\le3$, and $(2,|I|)$ otherwise.
In each unordered partition into three nonempty low blocks, count $(1,q_i)$
once for each singleton block $\{i\}$ with $u_i<r$.
\end{definition}

\begin{definition}[Order of the mixed coefficients]\label{def:price_index}
For $171\le c\le186$ put $A_c:=\lceil c/2\rceil$. Take the prime
and all sorted integer tuples $q_1\le\cdots\le q_n$ with $q_1\ge200-c$ and
$1\le200-\sum q_i<n$. Discard tuples having complementary subsets of bin
sums both at least $A_c$, or a subset of size $k$ of bin sum in $[A_c,200-A_c-k]$.
\end{definition}

\begin{definition}[Keys on bins]\label{def:price_binkeys}
On the tuples of Definition~\ref{def:price_index} use Definition~\ref{def:price_key_counts}
with low meaning bin sum below $A_c$, high meaning bin sum at least $A_c$,
and cutoffs $q_i<200z$ and $q_i<200r$. Collect all distinct keys at each $c$,
including $(0)$ at the prime. Include $(3)$ also at $c=171,172$.
\end{definition}

\begin{definition}[Rows of the mixed coefficients]\label{def:price_index_rows}
Order the keys of Definition~\ref{def:price_binkeys} first by increasing $c$,
then lexicographically, placing a proper prefix first. For each key take the integers from Section~\ref{sec:price_recurrences}
 in increasing order of $j$ from $1+\ind_{c>180}+\ind_{c>183}$
to $5$. Multiply by $10^{-9}$ and put zero in the omitted rows.
\end{definition}

\begin{lemma}[Number of mixed coefficients]\label{lem:price_key_count}
Definition~\ref{def:price_index_rows} uses $71822$ keys and $282436$ integers.
\end{lemma}
\begin{proof}
For each bin tuple insert $(0)$ and consider each nonempty subset.
For a subset of bin sum $S$, subtract its largest bin below $200z$, or zero
if none exists. If the result is below $A_c$, insert the subset key.
For each position with bin below $200r$ test whether the remaining positions
split into two nonempty parts of bin sum below $A_c$. Insert its singleton
key if such a split exists. These are the two tests of
Definition~\ref{def:price_key_counts} on the bins of Definition~\ref{def:price_index}.
After removing repetitions and adjoining the extra key at the first two levels,
the counts in increasing order of $c$ are
\[
\begin{aligned}
 &1116,1181,1529,1602,2072,2226,2887,3099,\\
 &3980,4334,5519,5957,7442,8123,10012,10743 .
\end{aligned}
\]
Summing gives the first count. Weighting the first ten counts by five,
the next three by four and the last three by three gives the second.
\end{proof}

\subsubsection{Equations for the mixed coefficients}\label{sec:price_recurrences}

\begin{definition}[Rows and counts]\label{def:price_matrix}
Take the prime first, then the tuples of Definition~\ref{def:price_index}
in order of length, lexicographically within each length.
Let $p$ indicate the prime. Take the key counts of Definition~\ref{def:price_binkeys}
as the matrix $M$, including column $(3)$ at $171,172$ as in Lemma~\ref{lem:pr_cellbound}.
\end{definition}

\begin{definition}[Arithmetic for the iteration]\label{def:price_binary}
Let $\mathrm{fl}$ round to the nearest binary number of precision $53$ with ties to even.
In the iterations round constants and each operation separately, except for
$[a,b,s]:=\mathrm{fl}(ab+s)$, which has one rounding. Start sums at zero
and add in increasing index order unless specified otherwise.
\end{definition}

\begin{definition}[Weights for the iteration]\label{def:price_iteration_weights}
For $173\le c\le186$ take $W$ of Definition~\ref{def:rep_mass}, $K_0,L_j$ of
Definition~\ref{def:rep_den} and the empty share $w_0$ of row $j$ in
Definition~\ref{def:rep_shares}. Compute $K^o$ exactly and round $W/K^o$ once.
\[
 K^o:=\lfloor w_0 K_0/0.99944584064\rfloor_J+L_j,\qquad
 w:=\mathrm{fl}(W/K^o),\qquad J:=10^{20}.
\]
Here $\lfloor u\rfloor_J:=\lfloor Ju\rfloor/J$.
\end{definition}

\begin{definition}[Column order at the middle levels]\label{def:price_perm}
For $173\le c\le179$ order the columns of $M$ by first occurrence in
Definition~\ref{def:price_matrix}. Within a row visit the subset keys first,
in order of subset size and then lexicographically, followed by the singleton
partition keys in increasing bin order. Skip all zero counts.
\end{definition}

\begin{definition}[Matrix at the middle levels]\label{def:price_gram}
With Definition~\ref{def:price_perm} start each $G_{it}$ at zero.
For successive rows $q$ put
$G_{it}:=[\mathrm{fl}(w_qM_{qi}),M_{qt},G_{it}]$.
Then add $10^{-9}$ to each diagonal entry and set $d_i:=1/G_{ii}$.
For $v=Gu$ accumulate $v_i:=[G_{it},u_t,v_i]$ from zero in increasing $t$.
\end{definition}

\begin{definition}[Product accumulation]\label{def:price_dot_acc}
Use the rounding of Definition~\ref{def:price_binary}.
Start with $s_0=\cdots=s_{63}=0$.
For each successive pair $x_j,y_j$ on index $i$ put
$s_i:=\mathrm{fl}(s_i+x_j y_j)$, rounding only once.
Each full group of $64$ uses $i=0,\ldots,63$ in order.
\end{definition}

\begin{definition}[Final indices]\label{def:price_dot_tail}
In Definition~\ref{def:price_dot_acc} write the remaining length as
$32a+16b+8c+q$, where $a,b,c\in\{0,1\}$ and $0\le q<8$.
Use eight consecutive indices starting at each of $0,8,16,24$ if $a=1$,
then $32a,32a+16$ if $b=1$, then $32((a+b)\bmod 2)$ if $c=1$.
Finish with $8-q,\ldots,7$.
\end{definition}

\begin{definition}[Rounded scalar product]\label{def:price_dot}
After Definition~\ref{def:price_dot_tail} take $d=32,8,16,4,2,1$ in order.
Starting with all indices, pair $i$ and $i+d$ when both remain and
$\lfloor i/d\rfloor$ is even.
Put $s_i:=\mathrm{fl}(s_i+s_{i+d})$ and drop $i+d$ in each pair.
The result is $s_0$.
\end{definition}

\begin{definition}[Search direction]\label{def:price_search}
For successive pairs $(h,\rho)$ take $u:=h$ on the first step.
On subsequent steps set $u:=h+(\rho/\rho_{\rm prev})u_{\rm prev}$.
In either iteration stop if $\rho=0$. Products $\odot$ and vector quotients are componentwise.
\end{definition}

\begin{definition}[Iteration for $173\le c\le179$]\label{def:price_mid}
Write $[v,z]$ for Definition~\ref{def:price_dot}. Start with $x=0$ and
$r=w_1 e_1$ where the first row is the prime. Repeat $260$ times in this order,
using Definition~\ref{def:price_search} for $u$ after computing $\rho$.
\[
\begin{aligned}
 h&:=d\odot r,&\rho&:=[r,h],& v&:=Gu,\\
 \alpha&:=\rho/[u,v],&x&:=x+\alpha u,&r&:=r-\alpha v .
\end{aligned}
\]
\end{definition}

\begin{definition}[Last seven levels]\label{def:price_late}
For $180\le c\le186$ use lexicographic key order, $\lambda:=10^{-10}$ and
$d_i:=(\sum_q w_q(M_{qi}^2))+\lambda$. Start with $x=0$, $r=p$.
Take $1250$ steps for $c=180$, $700$ for $181\le c\le183$ and $440$ thereafter.
Use ordinary successive sums for all matrix and scalar products.
\end{definition}

\begin{definition}[Iteration for the last seven levels]\label{def:price_last}
In Definition~\ref{def:price_late}, form $u$ by
Definition~\ref{def:price_search} after computing $\rho$. Use the following order.
\[
\begin{aligned}
 g&:=M^\top(w\odot r)-\lambda x, &h&:=g/d, &\rho&:=g^\top h,\\
 v&:=Mu, &\alpha&:=\frac{\rho}{v^\top(w\odot v)+\lambda(u^\top u)}. &&
\end{aligned}
\]
Replace $x$ by $x+\alpha u$ and $r$ by $r-\alpha v$.
\end{definition}

\begin{definition}[Integer coefficients]\label{def:price_round}
At the end of Definition~\ref{def:price_mid} or~\ref{def:price_last} take the
nearest integer to $\mathrm{fl}(10^9x_i)$ with ties to even.
Restore the keys to lexicographic order before reading the rows of
Definition~\ref{def:price_index_rows}.
\end{definition}

\begin{remark}[Verification of the prices]\label{rem:price_use}
The iterations select rational coefficients. The upper bounds use the integer
sums in Lemmas~\ref{lem:pr_cellbound}, \ref{lem:pr_better_cells} and~\ref{lem:pr_integer_costs},
with $K^\flat$ of Definition~\ref{def:pr_lower} in the first sum.
No convergence estimate for an iteration is needed.
\end{remark}

\begin{remark}[Order of the price calculations]\label{rem:rep_pricecheck}
Form the shares, then the coefficients of Remark~\ref{rem:rep_prices}, then the prices of
Definitions~\ref{def:pr_prices} and~\ref{def:pr_price_sums}, before forming the heights.
In units of $10^{-8}$ apply Definition~\ref{def:rep_check} separately to the five lists
\[
 ((D_{Aj},D_{Tj}))_j,\quad
 (D_{cj})_{c,j},\quad (D'_{cj})_{c,j},\quad (D''_{cj})_{c,j},\quad (e_c)_c .
\]
Read the pairs by increasing $j$ and the three rectangles in increasing lexicographic order,
including zeros through $c=186$. Read the last list by increasing $c$.
In this order the five residues are
\[
 129966690,\quad 55686314,\quad 235976767,\quad 476592641,\quad 946300576.
\]
\end{remark}

\begin{definition}[The first two mixed levels]\label{def:price_system}
For $c\in\{171,172\}$ take $M,p$ from Definition~\ref{def:price_matrix} in lexicographic key order.
For each $1\le j\le5$ put $R:=\operatorname{diag}(W/K^\flat)$ using
Definitions~\ref{def:rep_mass} and~\ref{def:pr_lower}. Set
\[
 H:=M^\top RM+10^{-10}I,\qquad b:=10^9M^\top Rp.
\]
\end{definition}

\begin{definition}[Rounding at the first two levels]\label{def:price_nearest}
With $H,b$ of Definition~\ref{def:price_system}, solve $Hx=b$ over the rationals.
For key $t$ take the integer $\lfloor x_t+1/2\rfloor$ in Definition~\ref{def:price_index_rows}.
For a rational vector $y$ put $E(y):=10^{10}\|Hy-b\|_1$.
\end{definition}

\begin{lemma}[Computation of the mixed integers]\label{lem:price_system}
Definition~\ref{def:price_nearest} determines $11485$ integers uniquely.
Rounding $y$ gives the same integers if $E(y)<\min_t\operatorname{dist}(y_t,\mathbb Z+1/2)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pr_lowerbound} and the nonnegativity of the cell masses,
\[
 v^\top Hv=(Mv)^\top R(Mv)+10^{-10}\|v\|_2^2\ge10^{-10}\|v\|_2^2 .
\]
Thus $H$ is invertible and $x$ is rational. Lemma~\ref{lem:price_key_count}
gives $5(1116+1181)=11485$ entries. Since $\|H^{-1}\|_2\le10^{10}$,
\[
 \|x-y\|_\infty\le\|H^{-1}(b-Hy)\|_2
 \le10^{10}\|b-Hy\|_2\le E(y).
\]
Under the stated inequality no interval with endpoints $x_t,y_t$ meets a half-integer.
\end{proof}

\subsubsection{Heights and price sequences}\label{sec:rep_heights}

\begin{definition}[Rounding for the heights]\label{def:rep_hround}
Let $I$ round to the nearest integer with ties to even. Set $R(0):=0$ and
$R(x):=2^a I(2^{-a}x)$ for $x>0$, where $a:=\lfloor\log_2 x\rfloor-52$.
For $x\ge0$ put $Z(x):=\max(1,I(R(10^{20}R(\sqrt{R(x)}))))$.
\end{definition}

\begin{definition}[Differences of sequences]\label{def:rep_predict}
For $n=1,\ldots,287$ and $d\ge1$ let $r:=\min(d,n-1)$ and put
\[
 T_{n,d}(x):=\sum_{i=1}^r(-1)^{i-1}\binom ri x_{n-i}.
\]
Thus $x_n-T_{n,d}(x)$ is the backward difference of order $r$ at $n$.
Read the pairs $(a_n,b_n)$ of \texttt{D011} in order.
\end{definition}

\begin{definition}[Mass sequence]\label{def:rep_mseq}
For each $n$ put $v_n:=10^{\#\{j\in\{1,2,7,20,57,208\}:j<n\}}$ and set
\[
 q_n:=b_n+\lfloor\frac{T_{n,10}(x)}{v_n}+\frac12\rfloor,
 \qquad x_n:=v_n q_n,\qquad F_j:=\sum_{i=1}^j x_i\quad(0\le j\le n).
\]
Use $u_{3190-n}:=R(10^{-26}x_n)$ and $u_l:=0$ elsewhere.
\end{definition}

\begin{definition}[Partial masses of the layers]\label{def:rep_partial_mass}
Write row $i$ of \texttt{D007} in Definition~\ref{def:rep_lrows} as $(i,*,M_i,Q_i)$.
Let $j:=\max(n-69,0)$ and $c:=54\ind_{n>256}$. With $F$ of Definition~\ref{def:rep_mseq} put
\[
 s_n:=10^{14}(M_0 F_j+64081\cdot10^{11}F_{\min(j,10)}
       -\sum_{i=1}^c M_i(F_{n+1-i}-F_j)).
\]
\end{definition}

\begin{definition}[Initial heights]\label{def:rep_hseed}
Use $c,s_n$ of Definition~\ref{def:rep_partial_mass}, $m_n:=256Q_c$ and $k:=3190+n$.
Starting at $n=1$, form
\[
 h_n:=a_n+\lfloor\sqrt{\frac{\max(0,T_{n,8}(y)-s_n)}{m_n}}+\frac12\rfloor,
 \qquad y_n:=m_n h_n^2+s_n,\qquad A_k:=16h_n.
\]
\end{definition}

\begin{definition}[Layer pairs]\label{def:rep_hpairs}
Write row $i$ of \texttt{D007} in Definition~\ref{def:rep_lrows} as $(i,*,M_i,Q_i)$.
For $k,u_l$ of Definitions~\ref{def:rep_hseed} and~\ref{def:rep_mseq} set $S_{70}:=0$,
$S_i:=R(S_{i+1}+u_{6379+i-k})$ for $i=69,\ldots,1$.
For layer $i$ take the pair
$(R(S_iR(10^{-20}R(M_i))),R(10^{-20}R(Q_i-Q_{i-1})))$.
\end{definition}

\begin{definition}[Merging consecutive layers]\label{def:rep_hmerge}
Append the pairs in Definition~\ref{def:rep_hpairs} in order $1,\ldots,69$, starting with an empty list.
After each insertion, while the last two pairs $(b,c),(d,f)$ satisfy $R(bf)<R(cd)$,
replace them by $(R(b+d),R(c+f))$ on the union of their intervals of layers.
\end{definition}

\begin{definition}[Prices for the residual height]\label{def:rep_hprice}
For $k+l>6448$ use the groups of Definition~\ref{def:rep_groups} with the row $j$ and prices
of Definitions~\ref{def:pr_prices} and~\ref{def:pr_price_sums}. Put $P_{kl}:=D_{Tj}$ on $T'$, $P_{kl}:=D_{Aj}$ on $A'$ and
$P_{kl}:=D_{cj}+e_c\ind_{j=1,\ l\ge3180}$ on $X_c$.
\end{definition}

\begin{definition}[Eight partial sums]\label{def:rep_hpartial}
For each $k$ of Definition~\ref{def:rep_hseed} start $x_0,\ldots,x_7$ at zero.
For $l=6449-k,\ldots,3189$ in increasing order replace $x_{l\bmod 8}$ by
$R(x_{l\bmod 8}+u_l R(P_{kl}))$ using Definition~\ref{def:rep_hprice}.
For $d=4,2,1$ in turn replace $x_i$ by $R(x_i+x_{i+d})$ for $0\le i<d$.
\end{definition}

\begin{definition}[Rows of the height array]\label{def:rep_hrow}
In row $(k,t_k,A_k,h_{k1},\ldots,h_{k,69})$ of $H$ put $h_{ki}:=\min(A_k,Z(b/c))$
for each layer $i$ in a final pair $(b,c)$ of Definition~\ref{def:rep_hmerge}.
With $Z$ and $x_0$ from Definitions~\ref{def:rep_hround} and~\ref{def:rep_hpartial}
put $t_k:=Z(x_0)-1024\cdot\ind_{k=3452}$.
\end{definition}

\begin{definition}[Differences of the angular prices]\label{def:rep_hgamma}
Set $j_1:=3191$ and $j_{i+1}:=k_i+1$ for $1\le i\le243$ with $k_i$ from Definition~\ref{def:pr_prefix_factors}.
For $3191\le k\le3477$ and entries $d_i$ of \texttt{D021} take row $k$ of $\Gamma$ to be
$(k,\sum_{i=1}^{r}(r+1-i)d_i)$ with $r:=\max\{i:j_i\le k\}$.
\end{definition}

\begin{lemma}[First height and first mixed test]\label{lem:rep_seedcheck}
We have $h_{3191,1}=21465226442102$ and $h_{3191,i}=1$ for $2\le i\le69$.
At a prime $10^9F_{171,1}=24063$.
\end{lemma}
\begin{proof}
Pair $1$ of \texttt{D011} gives $A_{3191}=101992638498468688$
and $u_{3189}=R(50220230648155349\cdot10^{-26})$.
In Definition~\ref{def:rep_hpairs} only $S_1$ is nonzero.
The first two layer prices and the first positive-index mass give
\[
 Q_0=943882378202322041,\quad Q_1=1019425563602465988,\quad M_1=6930866588940.
\]
For the first pair $(b,c)$ this gives $Z(b/c)=21465226442102$.
No pair merges, and the remaining heights use $Z(0)=1$.

For $c=171$ and $j=1$ use Definition~\ref{def:price_system}.
Take $y_t:=10^{-30}\lfloor 10^{30}x_t+1/2\rfloor$.
Substitution gives $E(y)<3\cdot10^{-17}$ and
$\min_t\operatorname{dist}(y_t,\mathbb Z+1/2)>0.00045$.
By Lemma~\ref{lem:price_system} the first and last keys give $579199$ and $999396738$.
At the prime only $(0)$ and $(3)$ occur, both once. We obtain
$10^9-579199-999396738=24063$.
\end{proof}

\begin{remark}[Checks at the later levels]\label{rem:rep_later}
For the first active $j$ at $c=173,180,186$ the integer at $(0)$ is
$999346058$, $996388053$, $820350944$, respectively. The last key gives
$-2020336008$, $-1471639293$, $-4911515857$, respectively.
\end{remark}

\subsubsection{The longer lists}\label{sec:rep_long}

\begin{definition}[Row order for the longer lists]\label{def:rep_long}
In Definition~\ref{def:ang_rk} the first entry of each row of
\texttt{Lists} is the exponent, followed by the probe indices starting at zero.
Pair each list of Definition~\ref{def:rep_list_exps} with the same row of $E_K$.
Use the $500$ pairs of Definition~\ref{def:rep_contrast_types} with the multipliers
of Definition~\ref{def:k_multiplier}.
\end{definition}

\begin{definition}[Factors in the longer correction]\label{def:rep_long_shells}
With Definitions~\ref{def:rep_cubic} and~\ref{def:ang_coord} put
\[
 \phi_j(t):=P^o_{1+r_j}(t)e^{(9+\mathrm i\xi m_j)t},
 \qquad f_{ik}(t):=P_i(t)e^{-(5+\mathrm i\xi k)t}.
\]
Use $T_l=l/1000$ through $l=124$. Assign degree $l-1$ to cell $l$
and sum degrees $0$ through $499-33=466$ in the product.
\end{definition}

\begin{definition}[Shell and radial transforms]\label{def:rep_long_transforms}
For Definition~\ref{def:rep_long_shells} form $h_0,h[v]$ by
Definitions~\ref{def:dhl33_shell_poly} and~\ref{def:dhl33_contrast_rows}.
Use $R_{idk}=\widehat R_{id}(5+\mathrm i\xi k)$ with the angular rows
and the positive transform convention of Definitions~\ref{def:ang_fourier} and~\ref{def:ang_series}.
\end{definition}

\subsubsection{Equations for the additional shares}\label{sec:shares_gen}

\begin{definition}[Auxiliary cell data]\label{def:shares_cells}
For $171\le c\le184$ take the rows and counts of Definition~\ref{def:price_matrix}
without column $(3)$. In increasing order of $c$ use
\[
 (200r)_c=(56,55,53,52,50,48,46,44,42,40,38,36,34,32).
\]
Use $200z$ as in Definition~\ref{def:price_initial_cutoffs}.
\end{definition}

\begin{definition}[Column counts]\label{def:shares_keys}
Use the order of Definition~\ref{def:price_perm} at every level.
At $182,184$ omit subsets of size exceeding three and in triple keys
replace each bin $a$ by $\lfloor a/2\rfloor$ after testing the subset.
\end{definition}

\begin{definition}[Auxiliary masses]\label{def:shares_mass}
Use Definitions~\ref{def:rep_volume} and~\ref{def:rep_mass}, taking $\xi=1$
and omitting singleton cuts in $V_*$. For odd $c$ include also all cut
volumes with $\xi=1/2$, including singleton cuts, in the outer minimum
in the numerator, keeping the same $V_*$. Denote the masses by $m$.
\end{definition}

\begin{definition}[Columns for the additional shares]\label{def:shares_columns}
For tuple $P$ and integer $y>0$ let $R(P,y)$ sum $10^4 M_P t_{y/10^4}/y$
over matches with $M_P$ the multiplier in Definition~\ref{def:rep_den}.
Count each matching subset of positions once, including the empty match with $M_\varnothing=1$.
For $P\ne\varnothing$ use $y=\min(50\min P-1,Y-25\sum_{a\in P}(a+1))$.
Use zero for $y\le0$.
\end{definition}

\begin{definition}[Auxiliary base column]\label{def:shares_base}
Use $K_0$ of Definition~\ref{def:rep_den} for $K$, rounding down also at the prime.
In $K$ and in the preliminary columns $R(P,y)$ use only subsets of size
at most two in the affine bounds for even $c\le180$.
Elsewhere, including all final columns $R(P,y)$, add the terms of size three with a positive sign.
\end{definition}

\begin{definition}[Rounding for the shares]\label{def:shares_fl}
Use Definition~\ref{def:price_binary} with gradual underflow at spacing $2^{-1074}$.
Round $m,K$ and each entry of $R$ once from their exact values.
In each matrix-vector product use $[a,b,s]$ in increasing order of the contracted index.
Let $[x,y]$ be the scalar product of Definition~\ref{def:price_dot} and use
$\|v\|:=\sqrt{[v,v]}$ for norms.
\end{definition}

\begin{definition}[Preconditioned equations]\label{def:shares_ls}
Given positive weights $w$, put $L:=\operatorname{diag}(\sqrt w)M$,
$\epsilon:=5\cdot10^{-9}$ and $q_i:=1/\sqrt{\sum_l L_{li}^2+\epsilon}$,
rounding the squares separately. Stack $L$ over $\sqrt\epsilon I$
and multiply column $i$ by $q_i$ to get $B$.
Use increasing column order in $Bv$ and increasing row order in $B^\top u$.
\end{definition}

\begin{definition}[Starting vectors]\label{def:shares_start}
At each level use $x:=X_{\rm prev}/q$ componentwise, with $X_{\rm prev}$
the last answer at that level in the same run, initially zero.
Let $u:=\sqrt{w_1}e_1-Bx$. Put $\beta:=\|u\|$, $u:=(1/\beta)u$,
$v:=B^\top u$, $\alpha:=\|v\|$, $v:=(1/\alpha)v$ in turn.
Take $h:=v$, $g:=0$, $Z:=\alpha\beta$, $a:=\alpha$,
$\rho=\bar\rho=C=1$, $S=0$.
\end{definition}

\begin{definition}[Rotation]\label{def:shares_rot}
For $a\ge b>0$ let $p:=b/a$, $c:=1/\sqrt{1+p^2}$ and
$U(a,b):=(c,cp,a/c)$. For $0<a<b$ interchange the first two outputs of $U(b,a)$.
\end{definition}

\begin{definition}[One step]\label{def:shares_step}
After initialization by Definition~\ref{def:shares_start}, assign in order at each step
\[
\begin{aligned}
 u&:=Bv-\alpha u,&\beta&:=\|u\|,&u&:=(1/\beta)u,\\
 v&:=B^\top u-\beta v,&\alpha&:=\|v\|,&v&:=(1/\alpha)v .
\end{aligned}
\]
Then put $(c,s,r):=U(a,\beta)$, $t:=s\alpha$, $a:=c\alpha$,
$T:=Sr$ and $(C,S,b):=U(Cr,t)$.
\end{definition}

\begin{definition}[Update of the solution]\label{def:shares_update}
With Definition~\ref{def:shares_step} set
\[
 g:=h-((Tr)/(\rho\bar\rho))g,\quad x:=x+((CZ)/(rb))g,\quad h:=v-(t/r)h.
\]
Replace $(Z,\rho,\bar\rho)$ by $(-SZ,r,b)$.
After the prescribed steps return $X_i:=q_i x_i$ and $f:=e_1-MX$.
\end{definition}

\begin{definition}[Solves in a round]\label{def:shares_solves}
For each level compute $f$ by Definitions~\ref{def:shares_ls}--\ref{def:shares_update}
with the given $w$ and step count. Use $v,g$ within a solve as local variables.
Outside a solve, $v$ gives the shares and $g$ the vector used to update them.
Use componentwise vector products and quotients.
\end{definition}

\begin{definition}[First four runs]\label{def:shares_first}
Each run uses $c=172,174,176,178,180$. Take $(Y,\lambda,p)$ successively as follows.
\[
\begin{aligned}
 &(3210,(610,380,120,34,4),0.06),\quad (3120,(536,538,350,220,119),65),\\
 &(3015,(480,610,470,375,313),710),\quad (3210,(536,538,350,220,119),65).
\end{aligned}
\]
\end{definition}

\begin{definition}[First columns]\label{def:shares_initial}
At each $c$ use $K$ as column zero followed by $R(\varnothing,y)$
for $y=699,999,2199,2760$ and $R(P,y)$ for nonempty sublists $P$
of size at most four with $\max P\le91$.
Keep nonzero columns in order of first nonzero entry, breaking ties as below.
Use the same rule scanning levels in order for the union of the columns.
\end{definition}

\begin{definition}[Order within a row]\label{def:shares_order}
Use $K$ and the four empty columns in the order of Definition~\ref{def:shares_initial}.
Order nonempty sublists by the following placement rule, applied before
discarding entries. Scan all nonempty sublists of sizes one through four by size
then lexicographically, ignoring repeated sublists.
\end{definition}

\begin{definition}[Slot indices]\label{def:shares_slot}
Compute modulo $2^{64}$. Starting with $h:=2870177450012600261$, for each bin $a$
of $P$ add $14029467366897019727a$, rotate the $64$ bits left by $31$, then
multiply by $11400714785074694791$. Finally add
$|P|\mathbin{\mathrm{xor}}2870177450012600261\mathbin{\mathrm{xor}}3527539$. If $h=2^{64}-1$ set $h:=1546275796$.
\end{definition}

\begin{definition}[Placement]\label{def:shares_place}
Start each row with $n=8$ empty slots numbered from zero.
For each list begin at $i=h\bmod n$.
Use the first free slot among $i,\ldots,i+9$ if $i+9<n$, and test only
$i$ otherwise. On failure set $h:=\lfloor h/32\rfloor$ and
$i:=(5i+h+1)\bmod n$ and repeat.
\end{definition}

\begin{definition}[Reading the slots]\label{def:shares_read}
When the occupied count $k$ satisfies $5k\ge3(n-1)$, replace $n$ by
the least power of two exceeding $4k$. Insert the occupied lists again
in slot order into the new empty array, recomputing $h$ for each.
Read the final occupied lists in slot order.
\end{definition}

\begin{definition}[Initial shares]\label{def:shares_init}
In each run take $v_0:=0.5$, $v_P:=0.3/23$ for singletons in $[49,71]$
and $0.2/N$ elsewhere, with $N$ the number of columns in the union.
Normalize by dividing by the sum in union order. For level $c$ write $v_c$
for the restriction to local column order and $R_c$ for the corresponding matrix.
\end{definition}

\begin{definition}[Preliminary iteration]\label{def:shares_early}
Use $48$ rounds with $w=m/(R_cv_c)$ and $500$ steps on the first round,
$80$ thereafter. In each round start $g=0$. At successive levels add
$\lambda_c(R_c^\top h)$ to the corresponding entries of $g$ in union order, where
$h_i:=((m_if_i)f_i)/(R_cv_c)_i^2$. Then add $p/v_0^2$ to $g_0$.
\end{definition}

\begin{definition}[Preliminary update]\label{def:shares_round}
Set $d_i:=\mathrm{fl}(g_i+10^{-18})$ and $b_i:=\mathrm{fl}(d_i^{\mathrm{fl}(0.68)})$.
Apply Definition~\ref{def:shares_adjust} to $b_i$, multiply $v_i$ by $b_i$
and then normalize the vector in union order.
\end{definition}

\begin{lemma}[Rounding the powers]\label{lem:rep_pow}
For a positive normal input $d$, the power in Definition~\ref{def:shares_round}
can be rounded by rational comparisons.
\end{lemma}
\begin{proof}
The exponent is $p/q=6124895493223875/2^{53}$ in lowest terms.
At any positive rounding midpoint $a$ the sign to test is that of $d^p-a^q$.
A tie would force the odd part of $d$ to be a $q$th power. It is less than $2^{53}$
and hence would equal one. Then $a$ would be a power of two, which is impossible
at a midpoint in the normal range. For the inputs here $d\ge\mathrm{fl}(10^{-18})$
since the gradient entries are nonnegative, so only normal outputs occur.

For smaller integers in the comparison use $p\log d-q\log a$.
Remove powers of two and evaluate $\log 2$ and the remaining logarithms on $1\le x\le2$.
With $z=(x-1)/(x+1)$ the remainder in
\[
 \log x=2\sum_{k=0}^{m-1}\frac{z^{2k+1}}{2k+1}+R_m
\]
satisfies $0\le R_m\le2z^{2m+1}/((2m+1)(1-z^2))$ by geometric summation.
Doubling $m$ until the sign is determined therefore terminates.
\end{proof}

\begin{definition}[One-unit adjustments]\label{def:shares_adjust}
In Definition~\ref{def:shares_round} number rounds from one and columns in union order from zero.
For a listed pair $(r,i)$ in run $s$ replace the rounded power in
round $r$, column $|i|$, by its immediate neighbor in direction
$\operatorname{sgn}(i)$ before multiplying the weight.
\end{definition}
\begingroup\raggedright
\noindent Run $1$.
$(1,1117)$ $(1,-4614)$ $(1,-5314)$ $(2,-743)$ $(3,-1123)$ $(5,-840)$ $(5,-5046)$ $(5,-5585)$
$(6,-1146)$ $(7,-2181)$ $(8,-373)$ $(8,-949)$ $(9,-1163)$ $(10,-3264)$ $(13,-1711)$ $(14,-1187)$
$(16,-57)$ $(16,-2214)$ $(17,-1195)$ $(17,5330)$ $(18,-5054)$ $(19,-2504)$ $(19,-2513)$ $(20,-2307)$
$(21,-2503)$ $(22,-950)$ $(22,-1088)$ $(25,-64)$ $(25,-288)$ $(25,-934)$ $(25,1093)$ $(26,-2681)$
$(28,-701)$ $(29,-1133)$ $(33,-1129)$ $(34,1073)$ $(34,-2307)$ $(35,-24)$ $(41,-5022)$ $(43,1408)$
$(44,-2011)$ $(44,2476)$ $(46,-3771)$ $(47,-64)$ $(47,-1003)$ $(48,-5104)$ $(48,-5378)$
\par
\noindent Run $2$.
$(2,45)$ $(2,-2955)$ $(3,-1572)$ $(4,2913)$ $(5,1786)$ $(5,-1870)$ $(6,-1244)$ $(6,-2453)$
$(8,-1785)$ $(10,-1015)$ $(10,-1664)$ $(10,-1880)$ $(11,-2045)$ $(11,2172)$ $(11,-5047)$ $(14,899)$
$(14,-1094)$ $(15,-1564)$ $(17,-921)$ $(18,-1575)$ $(18,-1842)$ $(20,-3784)$ $(21,1187)$ $(26,-1570)$
$(26,1869)$ $(27,-335)$ $(27,-1841)$ $(30,-2880)$ $(31,-334)$ $(32,-1510)$ $(32,-2009)$ $(36,-928)$
$(37,-1306)$ $(38,15)$ $(39,-973)$ $(40,-1031)$ $(41,-1762)$ $(42,4735)$ $(48,311)$
\par
\noindent Run $3$.
$(1,10)$ $(1,-540)$ $(1,-1136)$ $(2,-4587)$ $(3,-926)$ $(3,-2634)$ $(5,-1612)$ $(6,830)$
$(7,1597)$ $(7,-4379)$ $(10,1280)$ $(11,-1287)$ $(13,-1706)$ $(17,-987)$ $(17,-1513)$ $(17,-2216)$
$(21,-3188)$ $(32,-1303)$ $(32,-1596)$ $(34,-1586)$ $(35,-4390)$ $(37,306)$ $(39,-1739)$ $(40,-828)$
$(40,849)$ $(43,-2587)$ $(44,1295)$ $(45,-4423)$ $(47,-821)$ $(47,-3690)$
\par
\noindent Run $4$.
$(1,-2061)$ $(3,-965)$ $(3,-1169)$ $(5,-27)$ $(5,-1667)$ $(5,-3272)$ $(6,-2054)$ $(7,-13)$
$(7,-1448)$ $(7,-2527)$ $(7,4716)$ $(8,-262)$ $(8,-976)$ $(8,-1019)$ $(8,4584)$ $(9,-352)$
$(9,-1407)$ $(9,-5314)$ $(11,-1631)$ $(11,-3268)$ $(14,-900)$ $(14,-1064)$ $(14,-2028)$ $(14,3264)$
$(15,-1954)$ $(15,2946)$ $(17,-3)$ $(17,-1066)$ $(17,1829)$ $(17,5865)$ $(18,1185)$ $(19,-354)$
$(19,1118)$ $(19,1660)$ $(22,-993)$ $(23,-1724)$ $(24,-4506)$ $(26,92)$ $(26,-1075)$ $(27,-287)$
$(28,284)$ $(28,2181)$ $(29,-1727)$ $(29,-1733)$ $(30,-2239)$ $(32,2800)$ $(34,1136)$ $(35,-1902)$
$(35,-1917)$ $(35,1971)$ $(35,2264)$ $(36,-1040)$ $(36,1105)$ $(38,1072)$ $(38,-5151)$ $(40,-894)$
$(40,-1056)$ $(40,2743)$ $(40,-4059)$ $(41,-957)$ $(41,-1443)$ $(43,-1656)$ $(43,-1919)$ $(45,-2521)$
\par
\endgroup

\begin{definition}[Final lists]\label{def:shares_final}
Take $\varnothing$, the singletons $28$ through $84$ and the nonempty lists
with weight above $2\cdot10^{-7}$ in any of the first three runs.
Forget the cutoff and order the $597$ distinct lists lexicographically.
For $j=1,\ldots,5$ use run $1,4,2,2,3$, respectively.
\end{definition}

\begin{definition}[Restart]\label{def:shares_restart}
Sum the weights in the indicated run by list, in union order, dropping lists
outside Definition~\ref{def:shares_final} and combining all empty columns.
Normalize in list order, add $0.001/597$ to every entry and normalize again.
At each $j$ use $Y=Y_j$ of Definition~\ref{def:ext_prime_squares} and set the
previous answers to zero before the first round.
\end{definition}

\begin{definition}[Parameters for the final rounds]\label{def:shares_parameters}
Use consecutive levels starting at $171$. The five rows $(\lambda,p)$ are
\[
\begin{aligned}
 &((540,560,360,220,115,65,27,11,3,1),0.035),\\
 &((109,169,163,132,94,85,58,48,28,18,8,2),3.8),\\
 &((177,288,294,259,198,196,146,139,100,93,71,47,38,22),19),\\
 &((98,163,161,155,119,124,94,95,75,78,65,48,43,27),120),\\
 &((112,187,201,186,151,159,128,133,106,109,96,74,73,55),580).
\end{aligned}
\]
\end{definition}

\begin{definition}[Final rounds]\label{def:shares_late}
Run $15$ rounds, with $110$ steps on the first and $35$ thereafter.
At each level use the $597$ columns of Definition~\ref{def:shares_final}, forming $R$ with a zero empty column, $W:=Kv_0+Rv$ and $w:=m/W$.
For $h_i:=((m_if_i)f_i)/W_i^2$ take $R^\top h$ with first entry
replaced by the product of $K,h$ from Definition~\ref{def:price_dot}.
\end{definition}

\begin{definition}[Final update]\label{def:shares_store}
Start with $g_0:=p/v_0^2$ and all other entries zero. Add the vectors of Definition~\ref{def:shares_late}
times $\lambda_c$ in increasing level order. Multiply each $v_i$ by
$\sqrt{\max(10^{-6},g_i)}$ and normalize in list order.
\end{definition}

\begin{definition}[Integer shares]\label{def:shares_integer}\label{tab:data_d008}
After the last round retain the entries $v_P\ge10^{-7}$ with
$Y_j>25\sum_{a\in P}(a+1)$. Round $\mathrm{fl}(10^9v_P)$ to the nearest integer with ties to even and
adjust the empty entry to make the sum $10^9$. For each retained list
take $(j,10^9w_P,|P|,P)$ with the resulting integer $10^9w_P$.
Sort the rows lexicographically.
\end{definition}

\begin{remark}[Counts for the shares]\label{rem:shares_counts}
In Definition~\ref{def:shares_initial} the sizes of the four unions are $5866$, $5579$, $5132$ and $5866$.
The five values of $j$ in Definition~\ref{def:shares_integer} give $469$, $556$, $510$, $409$ and $304$ rows,
respectively. In each group the second entries sum to $10^9$.
\end{remark}

\subsubsection{Initial values}\label{sec:rep_blocks}

\par\noindent\textbf{D005}\phantomsection\label{tab:data_d005}\quad Base shares of Definition~\ref{def:base5_rows}\par\nobreak
\hbox{D0050001 1000002 543023126 10 6 1 1 570 14940 3493422 2143394 2321198 1236088 1391215}
\hbox{D0050002 1395745 1290252 1239693 1184198 4076029 440817 21624203 1579313 33257 10485 3355}
\hbox{D0050003 2091 547 34 17 9 4 2 1 1 1 5 6 10541014 19884749 1074992 95 23410875 18777787}
\hbox{D0050004 238 5404765 1213591 1 51111150 78301505 4 186168 88866991 125008108 75 242 7 92}
\hbox{D0050005 43344 119246577 499190 38550 4401777 973 11555 191293 2 147929153 5945794}
\hbox{D0050006 7207116 1291 14045499 42364779 93313550 116262469 66115790 66434473 5356722 2511}
\hbox{D0050007 169879909 45684855 37689290 232743158 205707405 249338244 233516952 138436773}
\hbox{D0050008 109878752 11361152 5983 345959215 786379489 627079425 582699731 474460975}
\hbox{D0050009 212064804 125896587 29963388 58872 232 489281390 758657706 710469822 564130226}
\hbox{D0050010 254883615 154582813 31683916 38390 183 800382561 1334217758 1008368596 486361274}
\hbox{D0050011 302958749 134255154 287133 687372155 1052150824 552469235 374062471 227947173}
\hbox{D0050012 612213069 698047407 498744895 518210844 72 1431694 16461 102 12 5309 14 127965}
\hbox{D0050013 31077635 48093418 7978 85 64 7652 17 708744 1110728 1065399 56084493 464635 222}
\hbox{D0050014 26479066 186743839 674 3595202 390478178 938887695 20590328 42132563 42 1292893}
\hbox{D0050015 2175414 407759 2182 1510 6 245 198762 1856868 1119 5173 24 2725559 1489149 11923}
\hbox{D0050016 527 1 48 1712 9518920 19493982 39408 30821 596992 75663623 72119578 2303382}
\hbox{D0050017 131541168 6893 40170942 647643927 403154080 10834061 13697899 3594 1 29354453}
\hbox{D0050018 28795386 8819 1 29701935 22830732 31963 10 26772593 27437715 8038691 20290719}
\hbox{D0050019 14014745 29792894 11970034 144264 41 42140418 55271820 29146802 9491218 41481450}
\hbox{D0050020 40547939 20607069 38675718 4 1 1 2 3 1 19 9 1 2 10 1 4 65 5026 5310 35106093}
\hbox{D0050021 44173463 44291 2917 5128 61562993 3383870 6660 5723614 59 713269 34528 15638 484}
\hbox{D0050022 4201 4422816 348 3412471 445736 7430873 3834 1686706 2010 480936 1214 532611}
\hbox{D0050023 3935 1 6339129 5463281 174 5741718 158 8759836 578 9824227 10833583 4953297}
\hbox{D0050024 22810028 6145163 1508 266 109 1 831960 1344291 10 3870 3 2 94500 3 147 13360}
\hbox{D0050025 3695 140 18 784 40 125 63 797 2682 40044 138 32 71 264216 31 4648 9999 1 1 337}
\hbox{D0050026 5888 147 259 327 20585 4000 4038 3149 1140 4 6738 3752 1 1 7709 4230 47 1 21 38}
\hbox{D0050027 69 51 2 3 941 11423 33025 34441 58176 3 7418 6016 3722}

\par\noindent\textbf{D011}\phantomsection\label{tab:data_d011}\quad Differences for Definitions~\ref{def:rep_predict}--\ref{def:rep_hseed}\par\nobreak
\hbox{D0110001 6374539906154293 50220230648155349 26418668855892 31044417323194177}
\hbox{D0110002 141501156672 3361155731990722 339848041 294514891656046 1004302 14301380991374}
\hbox{D0110003 33799 -2016404321479 -8288 364241961398 1435 -8283682014 -256 2192701399 -250}
\hbox{D0110004 -643251926 -91 203960971 -230 135017526 11 90701084 -202 61774618 4 42620138}
\hbox{D0110005 -78 29764275 -76 21027637 4 15016969 -64 10837906 -29 7896909 6 581216 -65}
\hbox{D0110006 431317 19 322932 -14 244378 -49 185124 -14599394 143048 -128780096}
\hbox{D0110007 -6607420119108 536101441 -1647869410946 -560636821 170842720053597 -26228304}
\hbox{D0110008 -601551763580623 318893375 946776946900532 -122077979 -742322576522719 -2688735}
\hbox{D0110009 200440988962920 2920 104357963431565 2471 -88500897866091 1887 18140908026812}
\hbox{D0110010 1511 70968744878 1265 7864868 983 5745171 881 4245523 626 3166206 580 2388142}
\hbox{D0110011 528 1813405 306 1391098 444 1073921 162 838233 351 652189 159 520241 111 408669}
\hbox{D0110012 327 327372 -92 264750 -7247457 210152 -177404138 1849502748203 555532627}
\hbox{D0110013 11169727528178 -308479909 -112911240606732 -513540529 322918838695793 648629370}
\hbox{D0110014 -425237017342070 -185129558 21971786225559 -12373166 8580794369846 2398}
\hbox{D0110015 -17499650068474 2062 8639963727176 1532 -1437323173536 1289 -34553032538 1036}
\hbox{D0110016 251096 851 179435 681 129538 592 94979 487 69715 370 52085 378 39350 275 29250}
\hbox{D0110017 225 23000 236 17236 174 13292 131 11014 161 7511 101 7339 -112660 4180}
\hbox{D0110018 -10316689 -71977422397 23954636 -1568134642155 9541481 10661484681430 -65694045}
\hbox{D0110019 -24798306596082 57104630 21903757090684 -12332538 8018278121212 -2151155}
\hbox{D0110020 -34310190324746 1361 30240941649005 1052 -11666104981852 791 1465464482050 740}
\hbox{D0110021 124788811330 482 -222679 484 -158656 362 -114970 268 -84125 307 -61709 132}
\hbox{D0110022 -46833 280 -34063 49 -27126 160 -19723 158 -15527 1 -12620 162 -8478 13 -8441}
\hbox{D0110023 75 -4865 -21145 -5548 -36601990 -6087076325 36188884 -550919011786 202916485}
\hbox{D0110024 2953605675041 -438515872 -4833773236656 285438022 -1291244277910 -28159439}
\hbox{D0110025 14802053025920 -21247161 -21517532450706 489 14662224429644 323 -4618053547138}
\hbox{D0110026 314 283471105933 215 116255834900 240 -127686 76 -93192 220 -65067 35 -50764}
\hbox{D0110027 164 -33882 4 -28841 132 -18955 6 -16240 98 -11122 -18 -10027 105 -5988 -42}
\hbox{D0110028 -6495 112 -3926 -48 -3323 43 -3331 -9079511 -81175287 -10501919 -139674190871}
\hbox{D0110029 119395341 557108795960 -188963326 -50846057395 91392480 -3481014605633 13549096}
\hbox{D0110030 8374112210061 -15790563 -9257222566821 -7853 5231932340312 1294 -1177716526220}
\hbox{D0110031 832 -139016460057 776 82418410716 568 -48885 497 -34760 365 -25778 359 -17448}
\hbox{D0110032 226 -15221 265 -8440 132 -9813 212 -3341 66 -7153 201 -1627 -10 -3056 164 -3139}
\hbox{D0110033 32 -259 46 -2151 124 -1264 1916426 35 9718502 -617242563351 -50268893}
\hbox{D0110034 1111425369929 63553402 8556359523763 -14738543 -39044719364406 -20144236}
\hbox{D0110035 70106218636300 9868868 -64359233433275 101195 27405501092947 -1300 -35811705659}
\hbox{D0110036 -784 -4200840848023 -867 1077717452550 -519 627447373 -479 -409316 -453 -300784}
\hbox{D0110037 -252 -214089 -286 -163082 -236 -117932 -132 -90465 -244 -67186 9 -54384 -245}
\hbox{D0110038 -37432 15 -33095 -153 -23768 -5 -19445 -95 -14631 -35 -12682 267284 -9678}
\hbox{D0110039 4086819 223605284179 -13876604 514026793747 10241233 -8794749448395 7340400}
\hbox{D0110040 28301313632995 -11761914 -42080597544137 3549168 29554166723208 149844}
\hbox{D0110041 -3200842615435 853 -9177095419293 255 5761806854904 566 -1089694055262 257}
\hbox{D0110042 -11941492428 193 318902 378 229546 -53 169029 320 121253 5 93418 160 68587 46}
\hbox{D0110043 51167 26 40870 200 30639 -174 22540 268 20165 -124 13193 59 12469 115 8183}
\hbox{D0110044 -748762 841 -33221457 -806232422 89856981 -9320529676 -14237117 75167841515}
\hbox{D0110045 -149149408 -196983059569 148189139 227278247984 -36679797 -58956963700 -4011898}
\hbox{D0110046 -138023862195 296 160778928308 504 -70033110252 141 10425947165 319 472810207}
\hbox{D0110047 123 -3512 222 -2928 1 -1657 269 -1566 -79 -1060 216 -642 -82 -725 203 -437 -80}
\hbox{D0110048 -143 79 -672 98 333 -103 -665 135 200 -17 -194 65064 -164 17285052 2640849878}
\hbox{D0110049 -29435760 109303329325 -52101066 -661843935003 153279046 1354752764795}
\hbox{D0110050 -113379637 -696963349884 18324517 -1641689271018 5965090 3248734487963 -232}
\hbox{D0110051 -2490232427749 -465 877694835838 -182 -88059704825 -225 -14337700791 -161 31079}
\hbox{D0110052 -117 22680 -222 16634 157 11504 -417 9700 276 5922 -324 5637 156 3602 -210 2955}
\hbox{D0110053 173 2462 -3 1596 -30 1535 109 1080 -191 858 167 735 -545292 -45098060 39598}
\hbox{D0110054 -11889352501 4826241 56155613361 -8726983 -59751709952 4997329 -145159081786}
\hbox{D0110055 -44204 490408138004 -546978 -606704859074 190 376632272056 -153 -103887837054}
\hbox{D0110056 152 84314243 -86 4157607184 171 -1201 -300 4 479 -1297 -499 732 356 -1345 -100}
\hbox{D0110057 946 -62 -1125 93 674 -5 -510 -89 96 122 34 -47 -269 -67 333 173 -372 -235 219}
\par\noindent\textbf{D013}\phantomsection\label{tab:data_d013}\quad First coefficients and successive differences\par\nobreak
\hbox{D0130001 17709 99074 -1943 -1935 -1205 4518 4676 -1821 657 -395 299 2232 8291 1489 -21354}
\hbox{D0130002 -27396 -24756 3344 -22425 -33091 -30133 -4088 7979 -2575 3095 1016 -776 1133 85}
\hbox{D0130003 382 3550 9941 9839 12293 38964 93639 7684 -992 -2331 3058 2200 -1257 -356 -898}
\hbox{D0130004 -1931 -1356 -8457 -4444 -17404 -20041 -15548 -1526 -21198 -23413 -21752 -5370}
\hbox{D0130005 2521 -3944 8786 -3856 -2452 -978 -694 1704 9883 22805 7918 76065 99012 1442 -719}
\hbox{D0130006 -1438 -1382 951 1856 -150 -290 -750 -2798 -3663 -9869 -5638 -7750 -15102 -10290}
\hbox{D0130007 628 -10882 -17076 -16073 -19 -6874 -9921 5582 -6474 -4528 -773 1366 7716 13905 1}
\hbox{D0130008 97333 99151 -1782 -643 -653 -919 508 2194 507 -927 -872 -2723 -3399 -7278 -3960}
\hbox{D0130009 -4112 -10291 -5472 -667 -5784 -9354 -10914 -1414 -12009 2961 8592 -30845 -1764}
\hbox{D0130010 745 1124 -28 -18397}
\par\noindent\textbf{D016}\phantomsection\label{tab:seed_d016}\quad Five rows of $V$ in Definition~\ref{def:rep_five}\par\nobreak
\hbox{D0160001 5422402678887023 58516109608530498 -60279654848625176 241948477185285593}
\hbox{D0160002 -245558396241141012 -6166159370628164 -54408379587940304}
\hbox{D0160003 101545189497301748 2643456052937014 229359257876214875 6574067053277044}
\hbox{D0160004 -6505033116404840 10244121534008712 -507855356958096918 27789454050826297}
\hbox{D0160005 -511931639731123833 -241401057222200654 -778949126314031}
\hbox{D0160006 -91447086348333770 94541175409266588 25608390106987288 241023743697370092}
\hbox{D0160007 -222019965969236157 92236762008406328 -175696325186057916}
\par\noindent\textbf{D019}\phantomsection\label{tab:data_d019}\quad Initial values, first differences and scaled slope jumps of Definition~\ref{def:rep_curvature}\par\nobreak
\hbox{V01001 -508262370747724 -15005448221022 15372840607341 -16247975325554 15565656482177}
\hbox{V01006 8239076942254 -4042799501134 -1837840429932 214271883098 -2741295492620}
\hbox{V01011 -12836676587794 10282964957121 15133718725015 -35226468795301 17926409847094}
\hbox{V01016 -11986084424895 9910340503450 -11450529290612 -30682854138571 23812289693866}
\hbox{V01021 2753789956783 5991804176462 9445620783927 1796950680636 15144672527962}
\hbox{V01026 -33244087751716 8631029151074 -89562466986 2344470025944 14303678788447}
\hbox{V01031 -17360294136973 -4740364576853 -3664790611438 -3565625333823 -2214744414161}
\hbox{V01036 -2779158927303 5352223052402 -6912086022829 550028497387 1329162826512}
\hbox{V01041 -4869392866104 5080315647313 -1303747889190 2928508997357 3286754662551}
\hbox{V01046 6113333851564 7138844615692 8670801215643 1636628001782 1647520251991}
\hbox{V01051 10804121104547 8418953251115 3935385746277 1361818967543 3283629877848}
\hbox{V01056 7756793382828 -2027613214116 -2197964206307 -3292353380142 808375746493}
\hbox{V01061 7641885809140 -9076389823452 -10140993419499 7513917101965 -10096808210031}
\hbox{V01066 -8499417284860 7415701179505 -7927573122096 3497162636468 -5780896228628}
\hbox{V01071 -793127193314 11328869710604 -14879454836075 17278837776620 -16468982421595}
\hbox{V01076 7920705292842 7742639093504 -3106726611930 11181666723636 5226947629348}
\hbox{V01081 13164781334235 7159283926895 -1805854863266 -18322541294998 -22058003272374}
\hbox{V01086 -41610796322399 -68378320128292 -53317937261695 -95235279181985 -35367655690541}
\hbox{V01091 11237847320738 43857464286193 61683207875129 128565697440062 -9675688357306}
\hbox{V01096 188226907753896 391676509944566 95025180783856 110639507923086 107835165273469}
\hbox{V01101 -22875330043480 -157251080981737 -121909993727722 -295493414699381}
\hbox{V01105 -462612688774609 86021343856777}
\hbox{V02001 115448402656518 -22284098991630 -11503296930847 19436005037907 7541571892960}
\hbox{V02006 7181586315739 6970585128961 -4193091160118 -15193999912275 -4419285106572}
\hbox{V02011 7758653142699 3114406769296 -1300976657928 11040573080085 -1083613628599}
\hbox{V02016 6291028624251 -2641772485229 3521570556835 8563112672646 -8836085232019}
\hbox{V02021 -5681457151006 -4842634917621 -6973500431403 -2469700987981 -327323699608}
\hbox{V02026 10172500976347 1190984733003 -746726925354 -3249567117605 -4060069286233}
\hbox{V02031 1409130378053 3411536686243 2629741895448 2416799470490 574864428195}
\hbox{V02036 -3053496573492 -232646771109 -1369526707691 1574782043012 759821522937}
\hbox{V02041 -1532949488838 3366092213878 -3804688982540 -395992609796 -1791601036589}
\hbox{V02046 -177549613235 -67083798757 -3768702652804 -1725539692100 -3225943196446}
\hbox{V02051 -357683807484 1214162361908 -9043467799620 1013452586276 992302504087}
\hbox{V02056 2987067017566 3710816361626 713083864411 -137915748828 597648833788}
\hbox{V02061 2516434632742 -4551521400957 -6609660435421 7594703034454 301869376184}
\hbox{V02066 -3884474447852 8650334673210 2508117966435 2465268239470 3230102872016}
\hbox{V02071 -922579795930 -8164703707735 -4478403810328 8051862319284 8132427084512}
\hbox{V02076 801590951720 9379583908845 -11495272875029 -962699043172 -8737315012502}
\hbox{V02081 -3549972078600 -4657779516338 -54887639945 1363147122471 6497584952478}
\hbox{V02086 25736404216744 1094221060771 -1962878155136 12221782957317 5167055705540}
\hbox{V02091 28253069480253 12792787486150 103866151135438 -61300592950831 -287221220125705}
\hbox{V02096 89497596035537 139347740380882 10558431163032 -16233729549045 -73048380210716}
\hbox{V02101 -63545844812949 28070747711213 5526816798102 66686545666492 206655645783936}
\hbox{V02106 27276650075918}
\hbox{V03001 -285692048016934 -85169045056066 76738087767469 31294527502491 -47963496897835}
\hbox{V03006 -19267827116729 20899033475519 4210929325310 -1787527616929 6453491954253}
\hbox{V03011 36365649924481 -42997324706431 -58226127100036 113546374970637 -62588754557864}
\hbox{V03016 44637804176274 -33488879438321 25767953363517 93859921193386 -78381714661293}
\hbox{V03021 586285324474 -4590699862138 -24412406972797 1427024996882 -63071556022619}
\hbox{V03026 107861122231735 -42574598489704 -3434370842330 -10712936756686 -75956607040244}
\hbox{V03031 51402914600219 -7897298862501 -7204876847137 1164381850720 1673278617575}
\hbox{V03036 8707609996223 -55253738452421 45171038657296 -4490421061427 -19827027493060}
\hbox{V03041 26684442730789 -41691671600789 34425373188644 -13542963905528 7226583578999}
\hbox{V03046 3768902631709 140934488716 3370816699515 3894347895661 8775203995437}
\hbox{V03051 8379538940924 2813180541753 8135092371212 10387473938023 10087253263292}
\hbox{V03056 -944315117706 4136876937385 2696374347709 -5757217847 4702256268275 -2290639325}
\hbox{V03062 1243439203371 5123429001816 -9904666504162 -8298817666509 2121528728949}
\hbox{V03067 -8669019776304 1705475555847 -1830832950864 -2979180232293 -19560694453328}
\hbox{V03072 -30230986175371 53504869969695 -30625358492119 80457884784007 39451424349233}
\hbox{V03077 13512963191366 31730293156849 -2654796942756 -268973102533 -18665547008566}
\hbox{V03082 -65375640050108 -32991997559334 -66033944550564 -75966990423363 -54472227761822}
\hbox{V03087 -29087271270149 -69877895791371 46845877838874 83656075720212 113775731208051}
\hbox{V03092 212789531668200 163718253450570 161236088382096 -147720458439932}
\hbox{V03096 437888855378354 -27696675194216 173817151526666 -99627209905221 -271997559692058}
\hbox{V03101 -317676948730958 -347576275837766 -319770404622474 -345811880707460}
\hbox{V03105 -103924044444784 682763874692543}
\hbox{V04001 -226251400366613 28002441161259 7569663165224 -29479527642280 3040931670795}
\hbox{V04006 -591249402712 -6539253935840 -246514982664 1748140913435 -6175431199820}
\hbox{V04011 -12577416727042 10255656954593 16975277168004 -25555197768823 15072564553237}
\hbox{V04016 -10823932205984 7413291529225 -4355292625345 -20895771081360 15696582905959}
\hbox{V04021 -1674080180435 -2593689080993 4849573096388 -3528540695788 12828030132396}
\hbox{V04026 -24669244489111 7519224676875 -2448034614751 -2163448202014 13090429983737}
\hbox{V04031 -14543451331545 -329543852926 -740944091480 -1827070913450 -2031635825517}
\hbox{V04036 -3461215490355 12103691859220 -11744114009365 1079674340390 5015112295846}
\hbox{V04041 -6526456421164 12947244690970 -8601095362674 7377747750268 609317484406}
\hbox{V04046 3466485531966 4675472378224 1414179219115 5706460949286 2389157945697}
\hbox{V04051 2542978220747 2693723743524 1119984488635 4568857086516 2356316247971}
\hbox{V04056 211510846164 85001402305 2017320957743 -887509496627 329659273368 1720783321110}
\hbox{V04062 -2666497322398 771291128331 -1049922980873 -3688783376192 1919883749245}
\hbox{V04067 471036125002 -1602624457239 6408362851099 -1988209150272 4631668678832}
\hbox{V04072 -9734524844286 -9725203799581 19885919719476 2829568716648 2604022009148}
\hbox{V04077 -335547993345 -3953539165809 -2852760340046 -10843566899615 -4757767099364}
\hbox{V04082 -6499354728450 1832395759694 -2091745780155 -3478826802574 -5048788136919}
\hbox{V04087 -4514158727808 -10435803326443 6914742029919 26905449195413 49805815616082}
\hbox{V04092 61871088225551 54867618426272 25547679117521 -155445996016154 49410464192782}
\hbox{V04097 179635327068182 46768026933866 -44584591733868 -94157350853151 -120318790952888}
\hbox{V04102 -107914394906742 -101420808409363 -93629847732732 -32598938475075}
\hbox{V04106 143542800544097}
\hbox{V05001 276676725458989 -14002453392967 -355072282966 1279718640915 -2620979876905}
\hbox{V05006 -4702256267484 2088974394321 1798601345914 -215277198761 5261803937737}
\hbox{V05011 11457936837994 1492572046165 25940535303 18326406525087 -5600821625528}
\hbox{V05016 2997367516585 -8440642095967 -4230827391573 600866461189 -8020579824588}
\hbox{V05021 4265141518692 3391799707954 3781942157888 5037572402017 -1660701318969}
\hbox{V05026 -5121033202500 -3523023855977 2058603773618 3801657290102 5397010939964}
\hbox{V05031 -3852766495164 -3531513851713 -1643572124754 -2417998754752 -1165667059536}
\hbox{V05036 1446131352858 6083089740673 -3839378335682 -1092312455807 -325757058187}
\hbox{V05041 -686668279365 1763928328957 -2903859554608 1366509554089 539058611901}
\hbox{V05046 77775006802 -487453233864 -92769630552 1904180982977 3197562370434}
\hbox{V05051 -1797682278091 675040979717 4249648032103 -61903921717 9705023660 -2722577379476}
\hbox{V05057 -1073001991213 -322541073606 466265500925 430513006127 -3823276873482}
\hbox{V05062 2700357746921 5190952585451 -6150956831870 -257250192958 2097039330145}
\hbox{V05067 -4157116311053 -562502229917 -2481398553629 -1839056036386 -1673467786839}
\hbox{V05072 1707423376878 7774110847169 -11481747951795 -4067035525302 -1439077399374}
\hbox{V05077 -7397187695562 5307787921608 1262237358908 5526747404171 4156335211680}
\hbox{V05082 1651623841848 1158268828065 1553980740304 -4311453982476 -12750002577867}
\hbox{V05087 -86787974715 3040238340378 15832000165825 -10540311168465 -26291141663926}
\hbox{V05092 -50995237242300 -43045093574689 -102916019469805 450039256140735}
\hbox{V05096 -196364905288184 -166642830178251 150690886241 8175253493993 69294908917603}
\hbox{V05101 63775581778112 -19560020654385 3007949732001 -49316599084503 -185207179249819}
\hbox{V05106 -14502713663020}
\hbox{V06001 6607989332499 -28648035670561 24752391844796 -743461593785 8919719686958}
\hbox{V06006 1217916523762 2616911597965 -506399006424 -429157345287 3450958509151}
\hbox{V06011 2476179011471 -3637779873502 -8553469513076 279187487582 -5541365912470}
\hbox{V06016 -416215685518 845262071745 339360193975 3629482409829 193834709563 -394453932928}
\hbox{V06022 842677796071 -2828370791038 -599160394272 -3107073160811 3347362043831}
\hbox{V06027 -1167225451108 -1010100086189 -822611077813 -3051190292418 2738401743392}
\hbox{V06032 153099025851 851762210052 1503560723979 1771323150048 3305662507482}
\hbox{V06037 1504875140565 2876354053738 893914711243 -12464698363 4668782855704}
\hbox{V06042 -1142772609337 -1257412799625 475618280193 475200728758 -380264278335}
\hbox{V06047 -1842729869477 -4012527249414 1096786837852 -2113087039296 2545965289049}
\hbox{V06052 -851282183794 -8687776312835 3607660353171 -2018138156802 -3992957622981}
\hbox{V06057 -784860234241 -3818822741 -195186646966 -2538348707073 4895600305802}
\hbox{V06062 1124491691193 -5857348239375 5351188813239 387717336944 -1115075865325}
\hbox{V06067 2889156801027 1216688934640 -697771324300 1853602570012 121700835501}
\hbox{V06072 -1772896565238 1501852533055 2441174930100 6267904476244 -4293474001418}
\hbox{V06077 379772184909 -5776921676526 -3215188949395 -3159731868831 -7140942264718}
\hbox{V06082 -1161876074175 2358532049453 10566460217332 15724802788921 40101809202556}
\hbox{V06087 41401324331209 56931177813392 51077080793652 51400145655351 9068988800230}
\hbox{V06092 -50972115094669 -152064629635243 -50649838584905 -231822489260964}
\hbox{V06096 153892081929518 -287233979959495 -147374090066589 -134876945693216}
\hbox{V06100 -66000001541744 4892197840542 75920128443656 138642964144461 196926579249070}
\hbox{V06105 202810144834478 206008603886738}
\hbox{V07001 -223246584691848 13190270000711 6983013449330 -26841207317120 18483580355371}
\hbox{V07006 3972929261197 -20392118873215 227645221664 7339103323247 -3253938642405}
\hbox{V07011 -14223552706486 32522332084205 45808894171954 -67061226435637 35958326075505}
\hbox{V07016 -27106551660320 13979953382236 -14060651473925 -55711717141735 44473225496139}
\hbox{V07021 1873196008678 -880308562529 18283667403805 -6534613832263 31936350199819}
\hbox{V07026 -78553414786869 11063079706814 -3565468482892 6682645207846 54240705785935}
\hbox{V07031 -44947239448760 -5434094883366 -3230847920478 -8826026739771 -5259546944208}
\hbox{V07036 10289224890944 75923659998308 -48292737176222 -9764168210194 25767484489940}
\hbox{V07041 -18048640391589 41484188225879 -45115029559770 18962940012421 -3179689678275}
\hbox{V07046 -1726753114104 -8368176084630 -32547113181656 23957414901982 -3125525864737}
\hbox{V07051 5847450912586 6736075584369 -17549604797018 41253023416311 8243602959566}
\hbox{V07056 -16455847782892 3727455299818 5595599011203 -412356153200 -1622516310958}
\hbox{V07061 5652259224571 -10306366891620 -5025683161767 4817611891243 -23051074680991}
\hbox{V07066 -7596442928640 -839718731497 -12555164895345 2118647400379 -14660234908339}
\hbox{V07071 -163974765044 -45705710557223 -12985241281367 70428450407095 53659669921093}
\hbox{V07076 39916573387263 38902302609590 17542882177564 4803937686338 -29420731489741}
\hbox{V07081 -36240007749914 -64341131621710 -52626492085522 -53157258226105 -60478294383451}
\hbox{V07086 -29413360756534 -21285152210418 -22362751029620 26950095009767 38082112462163}
\hbox{V07091 53379109139844 125720835944952 139057253099936 263664569312493 -82080074296537}
\hbox{V07096 158743520756080 -305386244020111 51523799631319 -35494523408484 -27768094758045}
\hbox{V07101 -87375023352700 -100808967262902 -59921259047285 -81090580437406 151096660487295}
\hbox{V07106 325599722953359}
\hbox{V08001 -155890113532312 -27875873784158 40310345241147 -9989793608007 6084542536329}
\hbox{V08006 -4558641527863 -4464627677145 419378593594 -6964580929252 -10472729982853}
\hbox{V08011 -385871540676 -1822245480658 2918215584223 5827557540307 1238570200702}
\hbox{V08016 5404639144286 -1133657839515 8516846464420 13436027450399 -8234290215667}
\hbox{V08021 -3966375599352 -6151803745859 -6833396958719 -4623279739076 -8413245010088}
\hbox{V08026 22337209974278 -3144574167520 -2871787936522 -6059962863295 -18187859683402}
\hbox{V08031 13137976903649 3529515933275 859747714904 2884638242257 507343146524}
\hbox{V08036 -2639296547201 -22302118008660 13477302916550 1392735762529 -3428821820417}
\hbox{V08041 6358218497096 -10354501141010 14554762316583 -4291712158099 1049576379272}
\hbox{V08046 515907893367 3945691012421 9170190437118 -4426465139827 -1252003513253}
\hbox{V08051 -2862205798935 -3371331443570 12091981563853 -9094624337594 770246922720}
\hbox{V08056 5809520354065 -756582563799 1466105852341 -345064929492 1501875056934}
\hbox{V08061 -2037178419194 -3861214816 5447593450821 -5329434451516 2598859310066}
\hbox{V08066 5232752138908 -4973286253628 -1880165596909 4448301032923 -400959191096}
\hbox{V08071 5227755108872 4892897420302 -15314402584627 16210370863591 -5992002735301}
\hbox{V08076 10232499304139 2345564450328 9494565666324 -1946905053624 -1980471099673}
\hbox{V08081 -6259431628479 1670853760682 -12219412113531 -11714875712085 -16387430116049}
\hbox{V08086 -33298271321828 -28439641422975 -41153194662934 -74951934118670 -4919110735090}
\hbox{V08091 48901907937970 143127291533140 142265690533241 345176051529537 -504861282444907}
\hbox{V08096 274610566795449 297530804617307 112476202806340 91153915666883 -71593825276329}
\hbox{V08101 -97781803780098 -48919921255529 -161801649895934 -97514172440845 117994076574949}
\hbox{V08106 -262883900744640}
\hbox{V09001 343852681751577 -19445926307539 29466051558263 -17244452985735 6428589480947}
\hbox{V09006 2005992116469 -4309521414717 -1591710522406 6825225543586 5933219967034}
\hbox{V09011 -3587484552229 10695957418836 12004349514358 -20573023310191 9884661054797}
\hbox{V09016 -9916078847318 4336485632190 -4584506629531 -16713452578457 13802646700889}
\hbox{V09021 601782574366 -808580154285 5960238299574 -442339536387 12074321754893}
\hbox{V09026 -18134377622810 7585166123902 2544655577995 2743780989143 16253781980437}
\hbox{V09031 -8873860111947 3030626779295 2331019629336 -623771225704 -783094865774}
\hbox{V09036 -3178271891412 10964817338249 -10917407563320 -151410101218 2388450591290}
\hbox{V09041 -5343430780431 6036850049436 -7622907064143 2060130649167 -3117530973368}
\hbox{V09046 -2912658428966 -2111368304033 -2834346865744 -1086688104152 -2582286778133}
\hbox{V09051 -5610017843953 -1349818020550 562039188849 -3118533215094 -1970491023068}
\hbox{V09056 492334767766 1003291167948 -145403880796 1920132049221 226543459946}
\hbox{V09061 -4069680459710 1773029602196 3564015434969 -18481978305 2608196748379}
\hbox{V09066 820953342512 126344387864 322245117984 -1630600064796 1561918286005}
\hbox{V09071 3017109126692 4935980232834 -4096230772654 -1716187514953 -11443502503696}
\hbox{V09076 -8630041210715 -4554448739996 -3367669318029 181983147226 346992155907}
\hbox{V09081 1660292644815 5652355006865 5434826973339 8815445854299 7899820506568}
\hbox{V09086 351908072428 -3863632081537 -2612089597098 -9640968513240 -54755403936680}
\hbox{V09091 -53239938504098 -42733963764651 48919132628762 -71515709810106 365672104149200}
\hbox{V09096 -380821102567069 -2357373320277 56778157796120 98213021092601 104006209368859}
\hbox{V09101 108821616996222 83724220541715 27358467440236 20958421643708 12577863297438}
\hbox{V09106 -252022084489263}
\hbox{V10001 485237205997949 -5722853557510 28437380731246 -30717111762479 22839335333245}
\hbox{V10006 11711194774410 -12579494044204 -254456548130 1330670665337 -11296883906201}
\hbox{V10011 -22564251379682 26635734323022 42496750260875 -64538302694366 37095060792875}
\hbox{V10016 -23434449422098 12894730505652 -19912443835676 -57844603709914 42261533157954}
\hbox{V10021 6044513826396 7130978243077 21152272437559 277944707606 30094066545463}
\hbox{V10026 -63353548666708 15678772224492 2555539225759 9501579840955 39888167216612}
\hbox{V10031 -28407917951779 1568315790157 2519296642043 91046899877 2103520166844}
\hbox{V10036 4533383364441 34769440039754 -18707502481882 2085370718090 17499637766023}
\hbox{V10041 -12559590199845 22670833199879 -16887380820552 4781922845666 -5079605815713}
\hbox{V10046 -3858703355486 -5619968356226 -11219166028094 -1733483359670 -13803971022564}
\hbox{V10051 -6866067532069 -3836632466988 -10646665361537 -1600035696540 -6699785913540}
\hbox{V10056 -7884294711091 -3450119261128 -9993077565317 -3887204463372 -2240385186917}
\hbox{V10061 313265141964 -7478299974451 -10324669738882 13658901200590 -5319655964466}
\hbox{V10066 -11701622332278 13198678734232 519578521187 1015383209565 670251791170}
\hbox{V10071 3572636814194 -6634608275195 -35246455224641 22717917849878 -26946504636097}
\hbox{V10076 -18576167427499 12291049050622 -18627793930704 6604093152628 10347564667921}
\hbox{V10081 25506610039880 44581224653220 34430370515229 70533482617231 76263570908558}
\hbox{V10086 101469381971109 101829949570143 92492896477143 63970643793625 20696869698813}
\hbox{V10091 -90268537883086 -250296637966876 -401786172723752 -267717149097263}
\hbox{V10095 -478875989014698 245130438487836 -169135460715132 -324156985449086}
\hbox{V10099 -159286450757640 74555273764887 112167716781619 164809207388237 279457278762337}
\hbox{V10104 264691318328723 230804479519409 306817386567650}
\hbox{V11001 317734265856853 22209304691105 -47476244691257 24796518530910 -8337463571394}
\hbox{V11006 782495028417 13784748376552 1574761026732 -2919089260642 6580000279071}
\hbox{V11011 13488422880191 -12879706811248 -22225143938609 34702866929952 -16095103989524}
\hbox{V11016 13647937130820 -5769280899994 4600706738971 24247164882959 -17120326012482}
\hbox{V11021 4275328092917 8102449823224 -1656346108732 7300082736504 -13821822340084}
\hbox{V11026 24753139182875 -8400934918138 6012843171065 11279909358701 -4922013476769}
\hbox{V11031 18820797857461 646313736779 2159484691629 3185228848165 6551056454611}
\hbox{V11036 16727558838534 6281009462785 12658852738545 -1345359260323 -1948312736491}
\hbox{V11041 12562483602378 -7278275113870 -4583250303231 -10324262582870 -4924085097202}
\hbox{V11046 -10791039857038 -19772589189969 -21328646311616 -9703271167865 -9769094292095}
\hbox{V11051 -7587009717245 -9757723129919 -17283611759978 2193055649450 -6155157053176}
\hbox{V11056 -12928268474882 -1616644866674 -8281141448031 -1401951080927 -5373014273281}
\hbox{V11061 2261126484569 -750115509226 -16282542567277 14387813204173 986230408073}
\hbox{V11066 -20142243883438 1939961351091 -3035787160950 -23690851721394 -5505189447446}
\hbox{V11071 -16450480945207 4888670018094 16945880300543 -20902109578529 12017066705355}
\hbox{V11076 7146887904138 38434173769176 18558664689514 17894655147429 19161663868036}
\hbox{V11081 -2802307425727 -5540364919418 -30072752684862 -11338679992877 -11134935970691}
\hbox{V11086 31979970873274 46230776759043 50478022712759 39508551337886 -17616113485214}
\hbox{V11091 -114991102173996 -199280970843624 -231347014923894 16090643744798}
\hbox{V11095 124950912637588 108050490919654 -1044018559755465 -471046955153258}
\hbox{V11099 -59633409617453 226582871311039 352054516985012 399607093055609 530769012191826}
\hbox{V11104 703795044484403 638700039838473 -123868030610852}
\hbox{V12001 16227401227857 2394919891260 -35137707027752 31557540040415 -1909461170559}
\hbox{V12006 3047804204736 1973233215400 -1722785959422 -4752279420245 -560205884067}
\hbox{V12011 6559495756002 -16445141469215 -21612358370626 24668893589393 -18322841291294}
\hbox{V12016 12751901818562 -8976668922353 8770635814100 31845875391842 -24212313828866}
\hbox{V12021 -3987375292259 -4279919345234 -16003197989060 582596439909 -21232756956788}
\hbox{V12026 59548919478418 -3634726108389 833046562315 -12909671657612 -52848405215880}
\hbox{V12031 34607074985521 6723068293143 2870978136683 8512892406383 2386827704642}
\hbox{V12036 -21091813639717 -93508804360487 47669537884710 10826570683773 -30206055314698}
\hbox{V12041 15265158676395 -53061593179976 61909108739286 -18987329908300 7194063977616}
\hbox{V12046 8463326904556 23386812663205 59139996447422 -25117965572100 8147960241086}
\hbox{V12051 -714760608326 -2901110964106 38674778761498 -62341159833404 -9377919562280}
\hbox{V12056 34722379202306 -4420853534164 -3151857965177 1638256032614 6086453507615}
\hbox{V12061 -10528626546314 17047471484145 19371961031572 -15948421701123 38837379475522}
\hbox{V12066 27891777238452 2863473967079 22256254490195 12050595638641 32822035254985}
\hbox{V12071 11035083165903 97231370721908 16518687651384 -115354241834916 -118310728188116}
\hbox{V12076 -78481726409824 -108883221597816 -47649438965346 -24022736691824 45614539364828}
\hbox{V12081 68719059511453 134137444406576 116472929829440 100221263381248 122157245683479}
\hbox{V12086 11505163999620 -31244727951592 9449299460343 -139534876810469 -102018665875080}
\hbox{V12091 -40047510748337 -112067947792846 -76746715702797 -495538825792190}
\hbox{V12095 386718601533223 -566259780453848 1515329860835596 313028917184607}
\hbox{V12099 277820206274053 18502403098334 52590452701974 15102146342482 -251896728961162}
\hbox{V12104 -462289566295150 -1124742911487369 -1140169931584581}
\hbox{V13001 182285159807437 -9529531073659 5732317417115 -12165326955743 9475559517429}
\hbox{V13006 4254799816459 -5907464914949 -3055226883158 -4625302746133 -7978028339720}
\hbox{V13011 -15295767248673 6258305852209 15633345944307 -35136857337149 23229643400701}
\hbox{V13016 -7864388486129 16059111676869 247005465173 -23350139688660 26447562656278}
\hbox{V13021 -8293305364 1635147044033 9369015058447 1097946673757 25380505434164}
\hbox{V13026 -28748226847417 18598279856919 4733801943977 6979341721576 26133766225602}
\hbox{V13031 -16767116007726 158604372519 -3037627213323 -7125186508803 -6549823553993}
\hbox{V13036 -3642248016655 20342626528750 -22870794956082 -10947459579502 -1941731122141}
\hbox{V13041 -23401119218186 12432053349068 -19331642857811 -815357192112 -4751666452573}
\hbox{V13046 -5386276158714 -9243358184212 -11513732428280 8870994920220 15117297979943}
\hbox{V13051 547128688483 280778837904 -8406183980046 13939992633611 3741567520558}
\hbox{V13056 -6104424138371 8832777875355 11916780871129 10351875909123 150225555232}
\hbox{V13061 -8073857376300 19585869096338 17648437618071 -20931262135175 15789118762104}
\hbox{V13066 19320332972915 -22379368854119 13256722465315 -6459230348528 4295065103255}
\hbox{V13071 -2531592559273 -6702265087421 65273570399453 -56468635452080 45315556073729}
\hbox{V13076 3522199222799 -20412209553681 19167585994277 -16892864493861 -7231503967838}
\hbox{V13081 -18723703570125 -39658080931739 -16195765573857 -31283383328297 -34546569814018}
\hbox{V13086 -42007588183204 -8295670531614 -35559846820421 27803802481834 1746809312068}
\hbox{V13091 19321769275859 118245759039630 189168389527300 -17929094342046 555824723636957}
\hbox{V13096 -460372519019986 -135491939809805 135735621344796 35944116629786 -76510468502372}
\hbox{V13101 -1642999339453 5484894563107 -44764293397403 81716764425643 36084439182474}
\hbox{V13106 -260048203031887}
\par\noindent\textbf{D020}\phantomsection\label{tab:data_d020}\quad Initial values, first differences and scaled slope jumps of Definition~\ref{def:rep_curvature}\par\nobreak
\hbox{U01001 -191132485490227 15063396345097 -9808338555805 -13982647293124 18296715594520}
\hbox{U01006 11443999580133 -3696937866944 -6234075327789 -5756963866641 -6078238466306}
\hbox{U01011 -10462844093279 14526843024612 20119326266005 -26236926076741 16327351666267}
\hbox{U01016 -12752524897862 5958246361139 -12848083297298 -29126553257217 18810795464638}
\hbox{U01021 -58073251984 2526277219974 6852003393706 -1811288367367 9029105647374}
\hbox{U01026 -31635503805090 7422118246101 2280826556377 4635616597830 16528040251425}
\hbox{U01031 -9692497227523 1900204666879 2432457990134 2544023802107 3195349949886}
\hbox{U01036 1004624044217 7057166287181 -4606473199627 1702543782803 -5346430184577}
\hbox{U01041 -756231436520 -11941121715983 -4064174634679 -8679555828523 -10162912661647}
\hbox{U01046 -10583956274980 -9604434789800 -8425209137562 -15010395368378 -9587494088869}
\hbox{U01051 -11467962225457 -8843324123248 2702768415628 -11650830643544 -3327483880023}
\hbox{U01056 2335411283448 -2519416552387 -1735293793450 -444061886447 6724052517909}
\hbox{U01061 4283322247101 -2925634268875 7573878346103 13256776955709 -881709838022}
\hbox{U01066 -4260803062694 11753148485008 -1966524969206 11714544332464 13919736179928}
\hbox{U01071 18672422658626 23429265123857 -1023257950515 35393136356688 -8041961381704}
\hbox{U01076 -1133570539301 3194280954179 -8729562095797 6102773619448 525338492203}
\hbox{U01081 14964677035388 29360616549931 42876720252701 38652906979892 37415595118695}
\hbox{U01086 25476333525700 4814188759679 -1724592737510 -15761658904251 -18536149535986}
\hbox{U01091 -200083825837 20668328713744 60303894889992 10738893638618 -205168350050977}
\hbox{U02001 -220215928128643 23870199442140 4183492857995 -8343506298418 -15482873299560}
\hbox{U02006 -10902451537719 -3004252671620 -1669435549966 3471044703722 9414743890937}
\hbox{U02011 5225737493744 -8672372136599 -8863632910906 11115928083878 64372995157}
\hbox{U02016 4926885921616 -2774372207761 1846571902229 7400127373322 -3299849221108}
\hbox{U02021 1834129846964 2618489414001 -345278610433 -95474314382 -1089004083418}
\hbox{U02026 6723882071310 1165420191310 -1606183185046 -2863905544888 -1106742795608}
\hbox{U02031 5411844093486 2370370589514 760070337618 431033989975 297350223169}
\hbox{U02036 -1836253877151 978759930884 -1677983328011 -332032325585 -2708557972497}
\hbox{U02041 -3372481537891 -4401039280162 -4284931988960 -206701589023 -999184108987}
\hbox{U02046 -748628974100 -56523441102 -3161000671852 -2643260474083 -3080445690221}
\hbox{U02051 -5921734200443 -1796974434943 1861583151343 1494165295417 -2027143987777}
\hbox{U02056 -438935825640 763934610329 -1860636912243 -1994053989751 -602591484681}
\hbox{U02061 1427677394390 -5723934471738 -3503991331635 7668513588163 2425936802354}
\hbox{U02066 -3709103218354 6459562785353 3569677560423 -1685598348623 -1782452321387}
\hbox{U02071 1972435814674 10247505459217 -1902359590833 -2310634448386 -13254874532904}
\hbox{U02076 -8614386054155 17957458510392 9825716326567 11622452681244 8085062799694}
\hbox{U02081 -446479390716 2031100212608 -10957340854029 -16377861027660 -13429472080517}
\hbox{U02086 -11239579594833 8506198265657 32524119473702 8288047520370 28352462385070}
\hbox{U02091 193622174249 -17350381388598 -110731668543390 93997270303399 157292631572676}
\hbox{U03001 21755651671099 62498882994926 -117454158816934 103055284331858 -51727992936316}
\hbox{U03006 -4040640851320 18262436890871 3263342913874 -12355703632684 -3075228366814}
\hbox{U03011 23868991557560 -53238527271043 -69380746031345 82048398583456 -61117486075632}
\hbox{U03016 34042170923688 -32018594887576 22802206787452 81127408393397 -68353130049495}
\hbox{U03021 -1345211702413 -1622167780893 -21952573445556 7600592077444 -46721772735074}
\hbox{U03026 100953459428505 -30139319407095 -3310075900676 -4832951812994 -63069729619693}
\hbox{U03031 48388599186682 -7200534913237 -6856398599661 1200387059989 2015942837785}
\hbox{U03036 9988896570437 -49041442986576 36032290794185 -13627816972934 -3483545914154}
\hbox{U03041 -12749998716945 6892172861841 -3951535369762 -3782450702117 1105010934827}
\hbox{U03046 -905776273640 -8333316122360 -704856212504 -3613960824516 -4271105028576}
\hbox{U03051 3822715342618 -2268365346118 -6209521304221 11040433613114 4500284590784}
\hbox{U03056 -4666835787454 4160842335982 7261824638384 5869073856855 5147473063714}
\hbox{U03061 16919786744506 8035517561663 8393858737651 10318734895069 4097314422001}
\hbox{U03066 12305194792606 -1602069472978 9546938387230 9834674402628 16562197407110}
\hbox{U03071 53528971698142 23791916040105 45588839919086 -23062918720277 -12531317759260}
\hbox{U03076 -39745374153130 -40385540555138 13251360335675 -382771529322 10387437181341}
\hbox{U03081 32263742542538 31678070468150 59670991208572 23881343637487 23904314991238}
\hbox{U03086 4393382705241 35970783384300 -7012068040564 -24230793637220 -17334184174555}
\hbox{U03091 -24868347243208 -20753159313613 55874977299182 -157290382141020 214818858017744}
\hbox{U04001 -140915021336402 -3020327374167 1176540448598 -9701613164557 2953899460564}
\hbox{U04006 -11713993138181 -14627598936459 4915121679090 11917838432196 6365359704497}
\hbox{U04011 -5689386999671 8596850925089 14280692553653 -24110249820263 13949792960854}
\hbox{U04016 -7885425155185 6500845255604 -3397247230110 -17511254661401 13888162375171}
\hbox{U04021 -873608839084 -1382446293588 2681822350562 -3869188091847 9824941494186}
\hbox{U04026 -21971845573654 6519454855558 478876426329 271694313946 13757942372998}
\hbox{U04031 -10362454034134 2917031487203 2569522750679 968787515195 111017284556}
\hbox{U04036 -1915497904340 11692104807683 -8380774486474 1949698344973 1396910591482}
\hbox{U04041 1748220864643 -4182461374978 -287146922883 -1430558032752 -3256212646551}
\hbox{U04046 -2578122820997 -288395982914 -4923993820838 1309444601969 -3873145084607}
\hbox{U04051 -195764199183 630467428588 -3937912968350 2574486380325 -1009600739210}
\hbox{U04056 -340875995280 17265047635 3388378091885 1152169315820 2138337316740}
\hbox{U04061 1402842125020 1108256052670 3848512845401 1470461304982 -232469222278}
\hbox{U04066 5932005229654 3459381492558 494227404492 5616849328473 518168289610}
\hbox{U04071 4619431378501 17006472375612 13310760221173 -8999725812406 -9699836541731}
\hbox{U04076 2528131415110 559519262409 2590808967730 5016677079187 9347618567742}
\hbox{U04081 10249752791493 6626580858044 3139350901343 4059906553977 -2507087938819}
\hbox{U04086 2413009590625 -10421736911129 2325142653085 -19224634259657 -26246162936802}
\hbox{U04091 -29960897956914 -21811213426868 1089842280793 5960500296226 118494179504680}
\hbox{U05001 244140374652383 21383706293805 7314214723576 -1910919498232 -3526813145568}
\hbox{U05006 -3763989105484 3511752856062 5381816450497 4325294956436 -569393650408}
\hbox{U05011 -5675138811601 -16235928211215 -13735068117691 8356645443297 -8617872210958}
\hbox{U05016 3456876118791 -3315051084780 -48700497243 2411527325497 -5795700346160}
\hbox{U05021 3403278753880 1506384937512 914535464227 1962927031488 -2125893411473}
\hbox{U05026 -6340643148624 -4281531484856 380600011555 2283155892106 3780682444971}
\hbox{U05031 -5137905730911 -3669017513741 -1567482305641 -2236610832662 -1482838132812}
\hbox{U05036 458966220399 4968405380028 -3498685217662 -945650947099 2796471493941}
\hbox{U05041 915639353701 2999667318249 1857916352347 1782040179713 1646534420262}
\hbox{U05046 966608242459 697667374077 734220361990 3122255927245 2360848272176}
\hbox{U05051 4972835782959 982329844289 -3393654629061 3572134010305 1344723239207}
\hbox{U05056 -68836223347 935092791014 1739597692048 1886463168047 -591634243237}
\hbox{U05061 1811598930670 3910476055122 -366794221198 -2806442906118 -189839490677}
\hbox{U05066 2103383768151 -6188820834288 -961043562452 -539682054526 1321834369911}
\hbox{U05071 -161170799419 -6712544528588 -1495705060614 1510677495055 9957974831733}
\hbox{U05076 340639047663 -13892112527492 -6210213777996 -12016988985164 -6073398774728}
\hbox{U05081 -4254031435640 -1378078939290 6893860030185 10779857382722 10935836339922}
\hbox{U05086 3997317350313 -5475002106570 -28936400952557 -34522040066744 -18188124908033}
\hbox{U05091 -5534966409141 42614756226544 26197091913210 64728326689521 -350275853316414}
\hbox{U06001 -63219780591772 31306577740123 -35585370472900 -8970522474675 6381965803871}
\hbox{U06006 9232742004446 4341640945665 -5011936030219 -10844865525353 -7875284177521}
\hbox{U06011 -1973711029902 1903723354633 2093502594871 8960131037494 1733057989753}
\hbox{U06016 3034531967203 2373605393366 847189546262 2796407131789 -293203513707}
\hbox{U06021 -2457903313194 -467053218245 -2525347870871 -854188983341 -2872461764847}
\hbox{U06026 2333164009015 -1177032056392 -2266191330956 -2120654371617 -4834676241756}
\hbox{U06031 190471429476 -2296838834735 -2704125057683 -1950326997897 -2193935709392}
\hbox{U06036 -936496565966 -2508491630068 -809708966474 -1790820083112 240310469375}
\hbox{U06041 -3158226803065 2982861022701 2201630469730 2800579413467 2548040067864}
\hbox{U06046 3785608923374 3333022592076 2689565738301 6686631497008 7507415785035}
\hbox{U06051 2316047739191 3991581106855 6814471986860 6331797488146 4096165268777}
\hbox{U06056 1207387463888 4643290478306 4080758453144 4692991797298 4740566900142}
\hbox{U06061 348428553829 2782595886372 4871471088865 1883654091454 1974803175355}
\hbox{U06066 -577454472651 2874600252774 1122567077897 -2559054483666 3832384360}
\hbox{U06071 -3301403128650 -2471734530364 3851202629204 -10437750553226 604894450146}
\hbox{U06076 -8152561990386 -98364785913 -3718788184259 -2287267578366 -3470137693690}
\hbox{U06081 -4401110530563 -9021444205847 -4875667852869 -9956453002065 -18685423180938}
\hbox{U06086 -19832021367875 -18240499195435 -25537936915623 -23783872145720 -40790808509450}
\hbox{U06091 -12973214248717 -7030307947588 73178143284369 -87202053529892 317863276205510}
\hbox{U07001 373182735300577 -5014337837147 57153068954139 -58794380667056 -1414894447192}
\hbox{U07006 -18044355463401 -22780515900553 3002246494635 19906793687827 9651634644269}
\hbox{U07011 -4443925951770 34871936138999 43932426054047 -52531718281127 36320964873039}
\hbox{U07016 -16721887571576 16403632022557 -12541204186651 -48784513699608 37953101772267}
\hbox{U07021 3948697289245 -1886098419740 14678689106511 -9807870527926 21085286156078}
\hbox{U07026 -75439251715082 2169376748888 -5050129402839 2256367757969 43937854199824}
\hbox{U07031 -46276167481054 -12136952234563 -10715376164970 -18224140861165 -16875480257648}
\hbox{U07036 -3812494067832 56297106250101 -53244502370760 -15248386969861 3271680583370}
\hbox{U07041 -6598753438940 11859318757239 -12138623651841 18279559779228 3901760987904}
\hbox{U07046 6312157201813 2470384093899 -23858195338309 30778620494879 -1311934895982}
\hbox{U07051 5451602274233 3355727856774 -19648401261510 35887131514600 4146369026952}
\hbox{U07056 -14576081499387 5421331757685 12376522317207 9255075856649 8652250571154}
\hbox{U07061 9582702090048 1803851951081 11559957943528 21118649225660 -6248145165359}
\hbox{U07066 6992467519690 8850277609561 -4170484384829 5599341827814 -3016201211358}
\hbox{U07071 26629255029551 51558212495834 43658994530971 -56944407920197 -62776257043699}
\hbox{U07076 -28182821804731 -4786752064785 4617451761205 10510223239742 13654991338616}
\hbox{U07081 13674048169565 -629477729086 -6120075278287 -7362494961271 -6485429685003}
\hbox{U07086 27792681360732 42549467766338 79637929756310 79759778226696 84959347299310}
\hbox{U07091 24262811428904 -64451052728821 -40300777352665 -284268736322482 103568066946456}
\hbox{U08001 -391356246012318 46251514101856 6542191007595 -38509963531342 -30823332606450}
\hbox{U08006 -28997687824816 -8521156412809 17725743165159 25838720056951 10864175653527}
\hbox{U08011 1439672459244 -7506335179126 -5779445739953 -2003479945983 -8086092202445}
\hbox{U08016 -1171025650735 -2464891801437 7830875226631 12955185701954 -6602403371853}
\hbox{U08021 -1325434132285 -2562879625314 -2130824075768 630242008761 -408494719901}
\hbox{U08026 27182149363325 3227695180757 3161389561466 -102597023002 -11392163296458}
\hbox{U08031 15606951921025 7877618141945 5771174541841 7416810005369 5717672319805}
\hbox{U08036 2689750205015 -15409549617194 14867849150518 2609320738177 -962330923245}
\hbox{U08041 -649357762724 -3864859185182 -466097854833 -7816602630269 -5316800075303}
\hbox{U08046 -5138788013250 -3826975189195 1517424327401 -10613440619421 -10704726681235}
\hbox{U08051 -3795233353576 -3334530921730 -3727628919717 -12114930450313 -4972525578917}
\hbox{U08056 -1194260397939 -6972274043018 -4813180510307 -5729719569369 -4697401232021}
\hbox{U08061 -7036226188048 -2480443317858 -1650988605847 -8489394811758 -2230863606477}
\hbox{U08066 4337689086387 -1969789159012 1017437218344 5181718436057 -6152064931359}
\hbox{U08071 -1865631650999 1914084984280 5219585295671 66039117613 -3291589532941}
\hbox{U08076 20869511509459 11801177242033 13324747104057 14448879938366 8794331513524}
\hbox{U08081 13316512618261 -4630639215020 -7772537003604 -4227757785826 8391721616715}
\hbox{U08086 19293418854797 29533105109387 52777752248631 111676129523860 42485024199308}
\hbox{U08091 568766676256 -53396276865741 -37668292334936 -185919197178798 451565985072878}
\hbox{U09001 170416485776150 19409433180278 -50460165845977 8200905996587 20650527979236}
\hbox{U09006 19328666378109 -143233501028 -7288863503268 -8226970171621 -2021058123336}
\hbox{U09011 -1165422881488 13899122439466 14285474361461 -16697755735835 13987658727401}
\hbox{U09016 -4014072016436 4416056398332 -4842609457534 -15064246500320 12921123199250}
\hbox{U09021 1397428316914 75600134947 4010056284489 47713488260 10108277482633}
\hbox{U09026 -17068634065980 5576304256323 1233594204222 1315644565394 12837643780590}
\hbox{U09031 -9301842574684 1735638626995 1785026537491 -508794638625 -936380879871}
\hbox{U09036 -2485493203880 11080836009246 -7472177792184 2342830204346 4186042344456}
\hbox{U09041 571496386867 4014826135268 -169179745559 2172921894810 1176462240807}
\hbox{U09046 1883105395237 2618280891154 375805617608 2411925687504 -127548932905}
\hbox{U09051 2339791927860 -46089975820 -3119870379466 -2105413903272 -1871527737676}
\hbox{U09056 -271420861974 -2324126630398 -3991971757862 -3338808756570 -4745369416062}
\hbox{U09061 -2990273232021 -3404316498710 -7024535375689 -5791594304789 -2535501995343}
\hbox{U09066 -2818967362487 -4287585854044 -3305980029336 -4648647296971 -6176026971190}
\hbox{U09071 -13824275361267 -11248532134879 -9996156638643 -1562666621310 6626835688916}
\hbox{U09076 9975044747272 3188858453614 -870663006999 -4684382534554 -5801108695070}
\hbox{U09081 -11203054541655 -11950362096895 -16224016530904 -7857720359021 4478789854940}
\hbox{U09086 4418294212912 10167271768390 14182939456782 7608453389854 34788954594835}
\hbox{U09091 14771021047521 3522105977050 -95246863946989 98520902056024 -332180058473115}
\hbox{U10001 143098569917568 18388863832191 28669565040358 -34730157230031 9243156743346}
\hbox{U10006 -3810759765219 -13969215963414 7433458417110 20262759326132 8695902083544}
\hbox{U10011 -7836837855788 31156733300945 42118402712388 -52348434806969 33036118745414}
\hbox{U10016 -19219394903887 13646288699672 -15742342572100 -48372286662503 37717574915612}
\hbox{U10021 7321480962609 5516941368001 17500031993240 -4533034895941 18896543390127}
\hbox{U10026 -61460291569861 7425972127475 -576180766785 2765754222171 29423427286331}
\hbox{U10031 -31630345692620 -5923242195177 -5680719304578 -9397814278320 -8350918946375}
\hbox{U10036 -7853380595270 19316152262666 -28111672409724 -7552594778539 -8077728218328}
\hbox{U10041 -3374455737113 -10223175921134 -8242157278902 -733205001498 -5280014505414}
\hbox{U10046 -3671639714462 -1349034376154 -6043020044604 7328252424831 -6053717182202}
\hbox{U10051 1793812676941 2497436248165 -1300727579380 7908861789499 1442599001583}
\hbox{U10056 -268400718010 3721398201443 -1132938209121 2363990707126 763667498595}
\hbox{U10061 487809392468 -5366990766362 -2699535385794 22333702973880 -268668113729}
\hbox{U10066 -6556211504955 15859341870332 -1120382004833 -4904778709944 -5167166519004}
\hbox{U10071 -3128862737472 11556716141301 -9232379175922 15862754147067 -29558541339417}
\hbox{U10076 -6796839402895 16920334330075 -12204423433146 7051195868543 7525324459911}
\hbox{U10081 9356672030074 26133485693055 -14744975161272 -11921270541163 -39650359643148}
\hbox{U10086 -44989361990473 -95219635897822 -82330700257691 -57849309951004 -13466079446560}
\hbox{U10091 31248400371416 70119741664603 223893464833188 73087418088033 229507757559598}
\hbox{U11001 508612887151095 -29770362371834 13148270616776 16853416969508 14782757891330}
\hbox{U11006 19930797772444 25984400181659 5813833145472 -8290998092298 -3138861168082}
\hbox{U11011 5255203951361 -12587593150921 -17980426443757 31281264473560 -15570201063567}
\hbox{U11016 8770313763267 -6152063951897 4902406304980 22581813943739 -13628314254432}
\hbox{U11021 3147264150730 8047754552763 -221459118140 6412559481081 -13093135497101}
\hbox{U11026 19011987595529 -11944157526883 -3422123348375 198351718630 -15344996931527}
\hbox{U11031 4947449810441 -13268989607651 -13596575246430 -12372535843429 -8771637781966}
\hbox{U11036 957610225886 -8491159747482 -1825188220872 -13653345729876 -4535575468932}
\hbox{U11041 -7935881228587 4583357063575 3249948601767 10071838566519 14092504209692}
\hbox{U11046 10775143320553 3834499527188 5605835239692 12871609444436 14052670534113}
\hbox{U11051 3769043366893 3237328322248 5446744380401 13069646805916 5564120031794}
\hbox{U11056 -3138885124259 6111737496237 -3052055313515 1790229916353 -1944850429920}
\hbox{U11061 -1318684489982 -1198828118454 -5498662020274 13456293276204 2799497250904}
\hbox{U11066 -19517010336367 -1783388236271 -4883235671056 -21208402010809 -2672699055831}
\hbox{U11071 -10343993759960 -28854881993341 -34480197498741 1028395597576 -8739713417518}
\hbox{U11076 -35180778876197 1590001344206 -9294558940576 -4597314005007 -16230958671023}
\hbox{U11081 -30837775111463 -34341394962788 -52351604048581 -44872606594259 -48878476409288}
\hbox{U11086 -15233318303754 28957698657168 69429482944423 166792918136532 174802214193563}
\hbox{U11091 155968426693112 76082420779776 33235622159342 -268367799283364 57849520247637}
\hbox{U12001 -553970929393298 -35209617508361 45641903139260 -6634301913961 -4583959257578}
\hbox{U12006 -860107518026 2368873829089 -11178016477941 -13593508250976 -9768871238555}
\hbox{U12011 574274632208 -14575763346894 -20236520433467 22355297952610 -19419731313406}
\hbox{U12016 6838741118413 -9724377223248 5369910715116 25709585049292 -23507989153055}
\hbox{U12021 -6261100779029 -6095296642719 -13085879017383 3597238980094 -12092581851160}
\hbox{U12026 60929900996296 6876684441857 8551788295733 -1452497561378 -35108513372977}
\hbox{U12031 45568337538796 23134909457108 22480578784099 30343114320130 27440471206618}
\hbox{U12036 7933366642356 -57246505543586 66282203761273 31145502697959 3619318868993}
\hbox{U12041 15178676566867 -8424871798902 15688090518755 -24984668608423 -11165687991355}
\hbox{U12046 -11059339123595 -2729511331906 33067968740688 -47348953148719 -4922070538363}
\hbox{U12051 -8173944014370 -5878038412190 29801196614476 -61547000683655 -8076863395899}
\hbox{U12056 26238306402743 -11415119526643 -17050152063482 -14611301366086 -11073713046561}
\hbox{U12061 -13980903810435 -2304261409289 -16760883760262 -46902534355773 5062127520518}
\hbox{U12066 -3767366309749 -16711118560255 8440228002856 4899629981391 4271126512862}
\hbox{U12071 -45647105465178 -86026923762142 -73297535993061 110545215320800 131563574813469}
\hbox{U12076 83139703219348 14461173916345 -6031304332229 -20209371288069 -29053077668906}
\hbox{U12081 -18247360309416 12819063939582 56021102539851 53631191322184 74619186834994}
\hbox{U12086 -26861167669934 -74419208036621 -218826836792114 -284564098482081}
\hbox{U12090 -318777937825043 -183688680558731 59788175086285 -3847068291907 805539369403280}
\hbox{U12095 -527451200962833}
\hbox{U13001 -28124704991799 11185914724403 9677546622601 -18237799913809 1523918928747}
\hbox{U13006 -5453066130023 -9459407695395 -953288545526 5554213327072 2354778683014}
\hbox{U13011 -9241094757276 6288189653213 12927530122596 -32768805691357 13240734667059}
\hbox{U13016 -15981087093863 5441034772035 -8419182241505 -27800176130957 16441105619726}
\hbox{U13021 -6042690378106 -6820927646395 -789569116302 -12162574089399 6053099480381}
\hbox{U13026 -41068003886607 1573636134477 -6632608443374 -4089713350475 15867896018371}
\hbox{U13031 -19216204337617 -3089363762395 -4211790255807 -6152729434207 -2446020670776}
\hbox{U13036 2904223996146 28607497067318 -5458034820416 12173497496212 14876685698803}
\hbox{U13041 29563602196010 18877885961800 17365724054195 27831891032179 27854317187941}
\hbox{U13046 23031348792746 17676442137163 9789166190101 24316197402257 26143896174318}
\hbox{U13051 11227967817570 7298213892619 1598161901653 13127057395092 3706311587526}
\hbox{U13056 -5373932144866 4250996174821 3908495818066 312152321532 -7154960213009}
\hbox{U13061 -3990965483804 9661901957077 -5100690290124 -32763715354125 1866746649678}
\hbox{U13066 6915557914853 -29333922087819 -42096946970 -13469894710539 548403082085}
\hbox{U13071 -12611632777872 -36084660397325 4725774363262 -45004690856847 35357926636760}
\hbox{U13076 -5162823042931 -30766715674350 13658803824376 -19641961967372 -5786997362894}
\hbox{U13081 -28373326715964 -29243473522980 -14682442108510 -12793409679776 -8180172777472}
\hbox{U13086 10989884038666 54219750815953 43364567647457 34161522800038 4499689651829}
\hbox{U13091 1595580362594 -43151867104486 -177554617483518 13577307073828 -230982159354011}
\par\noindent\textbf{D021}\phantomsection\label{tab:data_d021}\quad Second differences of the distinct angular prices\par\nobreak
\hbox{D0210001 25507322280978693 -24543776011258453 1063740324196431 -58868420115688}
\hbox{D0210002 -263111460764490 139871852937109 672708294874359 -416792484841734}
\hbox{D0210003 385528765682262 910952705436524 -857180090418572 480068365769416 515699642941689}
\hbox{D0210004 198198137141935 -548637385440321 1360168399266163 -554507323826200}
\hbox{D0210005 401253086451038 74757470084002 560351838618360 523620851118186 53902250098451}
\hbox{D0210006 380092082008401 72532697302173 194468587831449 1397363448956910}
\hbox{D0210007 -1362645562693406 2131643153008227 -120743221685906 1197722822472303}
\hbox{D0210008 -1741636503574804 1840687098398108 980597742850805 851664665988061}
\hbox{D0210009 -1258030481735602 1589814329044811 751792819300075 -706265825444741}
\hbox{D0210010 3875829765210003 -1946825735571439 943288180263301 388340840485691}
\hbox{D0210011 1309426038844903 2549348197787200 -2990215669143391 3463885030747405}
\hbox{D0210012 68440177210165687 -45044233906323193 28103595533664478 -5568240195277637}
\hbox{D0210013 -338763118960079 -753500764058889 -6446186098227042 10033444284145118}
\hbox{D0210014 7490536984218111 10188974352305705 -32680231625221019 30822374749597084}
\hbox{D0210015 16991159151907756 22199710692054298 18394286295691391 75770804761269611}
\hbox{D0210016 58864868773900975 158501893324306316 -323053055606321665 373012204382209807}
\hbox{D0210017 111197986357294852 150139251844422405 213551614873656677 -697954676225073605}
\hbox{D0210018 -7827761353145545 -8044654611841145 -8163312332595717 -7708029453494443}
\hbox{D0210019 390877044669964772 -375522035718323647 -6223970540414304 819412474215587449}
\hbox{D0210020 -586065607817121807 11212092931762194 -6691551855082483 -49785116017489210}
\hbox{D0210021 -52398546738042501 -83163340275942761 -11445318859932043 237690277065032411}
\hbox{D0210022 -34014051982903020 -20308822973894384 55844436753118526 -98835063203621123}
\hbox{D0210023 -153377177838099434 871402599088113571 -398976965699838862 -116064486202464107}
\hbox{D0210024 3049166510454664 33077735598107372 -77209949016258676 -175626399668413038}
\hbox{D0210025 928123470477456980 142857421405735552 -414737905761596169 -215085608858047476}
\hbox{D0210026 14707622790720832 112542973031896479 -189056972776702172 -319485171547436535}
\hbox{D0210027 944783602117397708 -395991172959395157 27772118550029594 52862694802383607}
\hbox{D0210028 93202853297160925 -101925228604406666 -94169459412945084 599694970748157916}
\hbox{D0210029 -218659229437899084 6683884430325143 16531293403887725 153345299741327509}
\hbox{D0210030 13499041943809059413 -14403095664259686510 2490887165584129124}
\hbox{D0210031 -2288298079398462520 -3544108451495961 -3526695957589387 -3335928142029162}
\hbox{D0210032 -3936416015826355 -4300222689762851 49519403603230570 1304585109115940501}
\hbox{D0210033 -1329187960434208103 -6390088142648028 -6247109061634342 -5648943948501504}
\hbox{D0210034 -5258090861402124 104629247361597247 1867694113402483448 505674647977076444}
\hbox{D0210035 -549928922767398031 -594856481894180394 -1170605629508332191 -3711553980852496}
\hbox{D0210036 -3755709551357661 6610692136119332017 -7341984912609069451 2710374202684430259}
\hbox{D0210037 385285380850165201 -834244603963562567 -1008397288436269102 -499031260682315982}
\hbox{D0210038 -5539966103650917 -5550957445837348 26189146712471689 2334586907126571709}
\hbox{D0210039 -153804401164374560 -12985451565347721 230117617626792935 210953556199419222}
\hbox{D0210040 -271046230035909724 -1583879167140527905 330921067139247584 -529618128668834653}
\hbox{D0210041 754649880568567244 1519783484508842599 264608760691531598 24648895663013153}
\hbox{D0210042 75620355500194198 231751835166347736 508321283444743770 -197066842117388972}
\hbox{D0210043 98333798254156297 -142468064831745735 1045346444082985788 359912663812556381}
\hbox{D0210044 220433544308814970 5673689000460371987 -10352609942004047153 364122777410757991}
\hbox{D0210045 -10671829207174483 -11027544671849198 -11314435412556513 4979457279188687393}
\hbox{D0210046 -1896855984639294770 621591712335445149 21840908795081903 175611649529233488}
\hbox{D0210047 174283294853416151 580242854068086124 -124064216879984729 -79763742764757042}
\hbox{D0210048 -711695451942384294 1706759686959815704 63891323197433081 1717791007319823950}
\hbox{D0210049 -1238473433871330237 -637366512530925742 1497804234746292161 -82956093515311343}
\hbox{D0210050 146187804616156036 88442016917260853 881418695501722217 202987234040608281}
\hbox{D0210051 356649419483929926 364426844649628589 1201872972861517292 912342970441694719}
\hbox{D0210052 727441369264077633 -2070752338278718327 -7580836499758392550 770963738739421075}
\hbox{D0210053 26524469932028321 26873477034864243 27081416790571301 10956891756237960227}
\hbox{D0210054 212854446160879608 -22039796001980907 1139487813750082879 1240584473678279137}
\hbox{D0210055 1009274389979191119 1338453768766469299 -2688731834975616023}
\hbox{D0210056 13743128975728419135 180166170999814057 -1614895711980695066 1535963835114244012}
\hbox{D0210057 3694485760720469700 3798204460463099414 6973642812135183065 12207883129539135520}
\hbox{D0210058 -17719586819595673118 16949515036831469455 14131256591147635683}
\hbox{D0210059 9040915071988786103 12419085033916662174 16713824554932657944}
\hbox{D0210060 22545037460215994601 30845881159337686504 44190805171842850669}
\hbox{D0210061 65511365357238604525 105470834860587955561 174980575928177839931}
\hbox{D0210062 313909392653015019526 685373988437915269624 2013714906024253534636}
\hbox{D0210063 11722462485446947496879}
\par\noindent\textbf{D023}\phantomsection\label{tab:data_d023}\quad Basis transformation, exceptional rows and corrections\par\nobreak
\hbox{D0230001 83441621340694119 117657246604766738 5990644277145890 212635525452082016}
\hbox{D0230002 32618350954964422 -31893437574351993 -991048706041487 -39282181507338288}
\hbox{D0230003 98458071544320724 8380300196894217 -14834067140875543 -101820670239917326}
\hbox{D0230004 59046353100114545 6067337179423537 -15710562760724238 -10227959413889413}
\hbox{D0230005 81104581436796976 -285664972262078592 45227565891795024 58896744163846160}
\hbox{D0230006 474190108214068544 -52186296848744648 -52626496439789360 -14737132277374}
\hbox{D0230007 -76410059425492880 39956837597528696 -13635022468213018 202672747675589216}
\hbox{D0230008 58913533896553296 -12 -10 8 27 -9 110 25 -137 -8 -92 -13 108 -73 291 -79 -21 7}
\hbox{D0230009 -22 5 0 4 -14 2 1 5 -12 2 2 6 -12 3 2 6 -15 3 -1 7 -15 4 3 5 -21 5 1 7 -19 4 0 8}
\hbox{D0230010 -21 5 3 7 -26 6 3 8 -27 4 -1 9 -21 4 4 10 -30 5 4 12 -30 6 -1 10 -33 6 9 9 -34 5}
\hbox{D0230011 3 11 -24 5 2 9 -36 2 0 6 -26 3 3 4 -28 6 2 10 -9 -3 2 6 -17 4 6 10 -13 4 12 9}
\hbox{D0230012 -17 1 1 9 -25 1 4 3 -7 -1 0 1 -5 0 5 3 1 0 4 2 -3 0 -1 2 -6 0 2 1 0 0 1 1 -2 0 0}
\hbox{D0230013 2 -4 0 3 -1 -6 0 3 2 -8 -2 4 -2 2 2 1 0 5 -4 12 -2 17 0 10 -6 14 -3 -2 -4 25 -1}
\hbox{D0230014 15 -7 25 -12 -5 3 -10 9 7 -19 34 5 -31 -10 -10 -7 -33 -16 47 -4 16 -17 7 -10 29}
\hbox{D0230015 37 -13 8 -13 -5 12 -6 -57 1 -32 13 37 7 5 -3 40 -3 -1 1 -38 11 -30 6 24 5 -7 15}
\hbox{D0230016 -21 1 -17 -13 15 -12 -21 -5 -22 16 49 0 21 -12 -23 0 10 1 -6 -2 29 1 -13 1 0 -1}
\hbox{D0230017 11 3 1 0 3 0 1 1 3 1 0 8 5 2 4 -4 5 -3 10 2 -3 -5 15 -11 3 -1 12 13 -9 -3 -10}
\hbox{D0230018 -11 -23 8 13 15 -24 19 -10 -22 -2 2 -26 -29 36 -5 2 -5 0 -4 -7 16 -8 4 3 2 19 -9}
\hbox{D0230019 -20 16 25 -2 2 -5 11 2 11 -3 -6 3 -1 -3 1 -6 -7 5 -1 -6 7 5 12 -5 1 -1 1 0 2 3}
\hbox{D0230020 -1 -1 1 2 1 0 3 0 -1 0 2 -1 0 0 -1}
\par\noindent\textbf{D024}\phantomsection\label{tab:data_d024}\quad Triples of Definition~\ref{def:rep_norm}\par\nobreak
\hbox{D0240001 13076179831893602 -1881989627865208 13547715680549396 -327323}
\hbox{D0240002 -72881679104206816 169446087360248 14573271153322800 45532793222142192}
\hbox{D0240003 40212619179066376 16879313073445268 72820699653863840 16930239612203326}
\hbox{D0240004 -7298880932017288 -23114848240098196 21456398787706292 17090412513420020}
\hbox{D0240005 -20626814824430644 27569885731916116 -4253388062484350 112870318889208480}
\hbox{D0240006 18368847842938980 1121871612649384 21195841606261016 31372673903858060}
\hbox{D0240007 25454935450788420 -2469904215504492 23533844940623268 1927738757092446}
\hbox{D0240008 44311837494829656 14707840473884324 5232829851254654 107825471838253568}
\hbox{D0240009 29419866089726364 -361450648603484 116592230459387888 34246670141432904}
\hbox{D0240010 2871193608527714 24648506145845112 3323191964532072}
\par\noindent\textbf{D025}\phantomsection\label{tab:data_d025}\quad Rank increments of Definition~\ref{def:rep_rank_steps}\par\nobreak
\hbox{D0250001 0 3 -1 14 12 1 8 12 2 10 59 12 17 40 11 9 41 2 40 1 99 92 42 118 10 6 29 0 6 85 640}
\hbox{D0250002 -1425 53 78 13 254 10 4 9 3 9 7 37 9 9 149 140 180 17 10 42 10 37 7 87 6 1 7 23 1 67 1}
\hbox{D0250003 136 14 19 1 -1443 3 0 47 16 7 75 37 38 27 2 4 2 1 2 2 13 13 2 1 2 0 43 156 30 4 3 4}
\hbox{D0250004 122 5 1 25 4 2 2 1 17 3 62 1 3 13 2 2 1 8 1 34 1 3 2 1 188 7 373 5 19 1 58 -1511 40 148}
\hbox{D0250005 1235 -665 444 38 276 1 7 90 221 8 1 31 69 7 1 21 1 54 99 5 1 241 0 5 -4 5 2 11 1 27}
\hbox{D0250006 -260 34 1 4 185 11 26 45 79 -2058 49 443 193 10 6 -938 281 -480 55 90 1 274 61 110 2}
\hbox{D0250007 321 66 44 92 -1092 82 38 31 46 31 142 254 89 -42 75 171 8 175 8 28 5 63 -1239 864}
\hbox{D0250008 300 24 66 421 70 3 11 36 10 129 5 49 7 1 123 240 25 -2217 840 459 344 818 1 10 39 87}
\hbox{D0250009 142 168 405 95 1 93 1 -1038 10 14 26 2 5 -1 2 18 1 2 1 52 1 5 1 2 1 14 -2 33 74 0 3 -2}
\hbox{D0250010 9 0 26 127 -2 8 180 0 213 0 35 0 3 52 0 3 -2 9 76 1 2 0 7 98 0 115}
\par\noindent\textbf{D026}\phantomsection\label{tab:data_d026}\quad Coordinates of Definition~\ref{def:rep_paircols}\par\nobreak
\hbox{P001 -48597830042014 44347859929 -24600868927 17475529919 -50128793563 -98008576066}
\hbox{P007 -118062186656 -213229339124 406233208145 -304693890908 -79689006536 676885773545}
\hbox{P013 150574515824 -944396827763 538521886919 204910036388 380096146502 -434328871935}
\hbox{P019 396038887996 -58204294926 745634286657 -409940152197 563238503989 1016800297487}
\hbox{P025 2640346408867 -1543792352492 136218099574 -330715043857 2783707994477}
\hbox{P030 2666388671413 -7175695192920 191788953494 101131655510 1360809651899 -891858517990}
\hbox{P036 -1407812635 -105310129151 518147409325 -802547643062 -177360155075 -5819672867297}
\hbox{P042 4467329570553 2059516040847 -6391262898249 1570058627915 1001393374811}
\hbox{P047 -5598359281266 2152961907786 -3734709658456 646822919003 -292430160218}
\hbox{P052 3880567322669 3646476302578 -1668780409733 6294081467665 -15950567059116}
\hbox{P057 4393303911157 -906425743721 -1323749571654 117102972480 -12822825836483}
\hbox{P062 2623661542746 -13295823062182 39122953119306 5600291706024 -6301703140142}
\hbox{P067 -492906219216 1047200445263 -519170714881 -4031197980530 -10126972106 1426681187}
\hbox{P073 5760790716 5501575366 4357724978 454958178 -8287600537 7331655355 -25181316393}
\hbox{P080 12787342425 1178891541 -4426162873 140087637504 86371189772 45149019231}
\hbox{P086 -63144467845 62905422504 20197398679 -225855487509 75765585913 -31144669627}
\hbox{P092 236932919999 -22862054703 -118589572363 13982168886 362968297292 165981169413}
\hbox{P098 -27907675288 -174574594711 -359432313612 -300889966329 119381187401 -54302856384}
\hbox{P104 126318476924 -445191292945 -102244990658 128894285576 -61104827881 110301499639}
\hbox{P110 -31996200806 29698358251 108000296986 59065459444 -113144974882 39643974965}
\hbox{P116 -76143528463 89013346213 73393458896 -58776259377 77531048212 -108893855684}
\hbox{P122 33613477732 -83247484767 106701540944 486357123159 -816269464249 197868952212}
\hbox{P128 -136959044052 225788135370 -157167702891 -22022269775 -20534812445 -203748073647}
\hbox{P134 727902528785 8345662411533 -6328828313 -142840838209 115786940949 33199791259}
\hbox{P140 -97598897507 -5899910449 89397352309 5745731832107 11264008462213 741110836416}
\hbox{P146 -12930256567322 -41587283556501 -33525989490049 6929257492537 -15089438321126}
\hbox{P151 18802074949260 8305416451224 19090223511073 12104806409507 -6891084717130}
\hbox{P156 -6258168665484 9044209460556 -2925979468186 -5040712736397 -2146200358390}
\hbox{P161 7702567759759 853379424433 -10518034440208 348874306806 3986918259520}
\hbox{P166 -111586419799 -215706266636 -46069104855 584700664191 -762775490633 2824627210255}
\hbox{P172 -3754310681390 2067846280599 -367745547763 -294311924797 182841818253}
\hbox{P177 -778825814253 1332386577586 -56732081918 198025198740 -169219050382 -311038819551}
\hbox{P183 403290724925 595348918373 -1086223946457 151092649825 1719553677753 3580113420420}
\hbox{P189 -988315266904 879073488218 -127844699309 -762936891365 988297192279 -1725692708092}
\hbox{P195 9503618722 -28941076724 -3137038427 -40833660162 -45661098301 -89893803752}
\hbox{P201 -64395500085 261004357477 -43614599426 20305366363 27518201699 -332172092494}
\hbox{P207 499302337159 7023800902 100802172807 51753003005 -242818772837 -41874279784}
\hbox{P213 -17826024421 -5389530936 -11144785494 65140533541 -52430060187 1448403864}
\hbox{P219 11718437686619 -4120296075772 -1525139724322 4926283058040 92663447729}
\hbox{P224 -489295950723 -392158701693 284235052616 -179350053278 112161168212 107898866478}
\hbox{P230 -407913717052 316954896414 -1171441501676 1245327093047 157329813379 -51221388737}
\hbox{P236 -3897285052600 5092689284213 4416303376589 5013078564775 -32933746248006}
\hbox{P241 -2591967479894 18653655641832 3110613990234 -18085364552280 -3066350752309}
\hbox{P246 8184565292802 9604586298257 1098369159966 -3075325217972 -3564711440849}
\hbox{P251 6671186693485 -145148498422 -20953411591699 47033513624231 -19066946294268}
\hbox{P256 -375518787089 -18564730669133 -30288105362813 9158012509348 3761271236262}
\hbox{P261 14400481078446 -7739217401216 10295880669693 -99711128650024 21542764056841}
\hbox{P266 10671005591870 33157108179567 16675023974488 62451021622667 -12721081147463}
\hbox{P271 -9650239776598 -20840620556986 -2948307722239 2599832097373 29342267477303}
\hbox{P276 -16301663286727 -4151646013661 46921471497487 -905694321310 -7230283837342}
\hbox{P281 -12258442208991 3012882286906 -28063005634116 6271383807873 -4814773615905}
\hbox{P286 9294918329266 -25733018343643 6327289772768 -16440034217596 1951952579479}
\hbox{P291 5039537197605 -2158289539025 4625931554380 -97043177075 3885452556414}
\hbox{P296 -1923242339235 24794275382 1519730406737 -468063857130 -12696346557689 51952912552}
\hbox{P302 11834174720705 -27585913478373 5225859054863 -2043127812975 10045970899331}
\hbox{P307 -6746900600880 21303544932815 -1612347662846 -9883061891908 -37244878135595}
\hbox{P312 46296444976328 7355898811093 -15778243304079 -7749794769896 20989361241393}
\hbox{P317 51422604441545 -19736751842118 -29891524044962 -14781668065149}
\hbox{Q001 -49032791977397 481565224773 -1416822304490 -1209453923876 -1394619554060}
\hbox{Q006 -1700843699941 178474913736 -2053619635155 3969211274385 -8575766158096}
\hbox{Q011 -5597968464885 5484611917637 -916850575850 -8242842496657 6208379742637}
\hbox{Q016 3154888178633 3135840634080 -14186477595193 7808126882494 9032854384048}
\hbox{Q021 8611645724519 -12498104047850 10360606109278 9068539501653 22530934528148}
\hbox{Q026 -41255865646762 49187080054073 -107940842910265 36425491097933 83734980261532}
\hbox{Q031 -179233663594743 34226064944906 32003102865394 56150329379551 -185911917630051}
\hbox{Q036 -269602492048 3295027288045 7314743388826 -10955773660720 -9355863735292}
\hbox{Q041 -53103168317751 44722371433205 4197992723493 -73022164848899 28390294083790}
\hbox{Q046 11948714029040 -52012034393060 107331271512903 -101579583153527 3171562953108}
\hbox{Q051 -34795324456109 51190087355992 41251949325161 -17259541435082 -426958734625967}
\hbox{Q056 616239527756304 -259657887401371 33025134073126 21187897520909 -755742643379218}
\hbox{Q061 966465039910123 -102224585388083 1005892065394450 -1231701899322820}
\hbox{Q065 -358572297428214 193837503962648 -20584989264565 46517248282781 -106148260829994}
\hbox{Q070 68090315341942 -79645267956 109390795706 88478438300 70387255439 395608377430}
\hbox{Q076 181044588720 -63058594488 -367856169090 -789089194724 205996184051 3657228257556}
\hbox{Q082 -41077612049 7457904882884 -11358442622970 705285565376 -6820636649469}
\hbox{Q087 2304433303030 230468186289 -9237872244944 9415353116966 -687585885944}
\hbox{Q092 9403870897333 -1511297568035 -3745845173079 110458066117 6400647313980 19725747031}
\hbox{Q098 -3171003355849 -422904806391 -6393393271682 -7266386252322 3620212982551}
\hbox{Q103 -1768501345424 5630046548832 -18734995159256 -6135903223058 4655725964272}
\hbox{Q108 -6421638196822 6915816818608 -5992934122113 -685532280992 -17666684578109}
\hbox{Q113 6370735594528 9972050914240 -8610087391177 -3465618459483 1678346918886}
\hbox{Q118 3521117143181 -2137622349712 4173620228115 -1719791340117 739304525648}
\hbox{Q123 -4522156327632 2454388823329 -1152764818720 320367626912 6361703903851}
\hbox{Q128 -8133480243996 -219626969257 -1371728531161 21389242906 -546871733878}
\hbox{Q133 8111816519696 1112466277139 165271815072544 -151253171641 1037124763638}
\hbox{Q138 -615991834736 1212929237037 -3263261909667 3160831910415 1034486672733}
\hbox{Q143 283289628682770 -433026265894930 -870556832537300 319661471134614 -974018133388297}
\hbox{Q148 -329811237051953 1189291874533735 479171690899829 -600147029932350}
\hbox{Q152 -158727377811739 272576500423677 -80914949866147 -374247129362159 19281000329627}
\hbox{Q157 -43413570515859 -36634340763837 36736508303556 -9736609542150 44370931815948}
\hbox{Q162 -230216534996 -60433678873603 22465026884351 35182359742357 1362350846922}
\hbox{Q167 -3069523431398 -2254881373086 -3128706441686 -6175458552670 27158638598660}
\hbox{Q172 -43592912752603 30065934044809 -7414325077611 -6726234595026 3894375719184}
\hbox{Q177 1439193830799 3403707349048 -4326161986171 6473327299963 3379136801707}
\hbox{Q182 -11655335939598 1919704189204 5054168267747 -9134059974013 8260311402484}
\hbox{Q187 42876827595930 60602572435063 -28668163606469 6598228987123 -917743396640}
\hbox{Q192 -10388145381582 -31739566467305 59878526427304 72199445727 -338479161338}
\hbox{Q197 -32127671586 -703159783843 -757540851268 -1126619341149 -873873309497 4823229960521}
\hbox{Q203 -3020989186883 267346587895 608794881151 414188035493 -55845017953 194970151927}
\hbox{Q209 103669506330 -4464431674281 2237104492519 7107637696391 1308460297810 -97073878399}
\hbox{Q215 -1323843436816 2163601467097 -626465702502 30468464193 106717519042274}
\hbox{Q220 -72384042231680 32059543816859 91792247535980 -32610720899944 34845035462169}
\hbox{Q225 4315674492415 684609757879 1836587621291 300978626417 2387751335159}
\hbox{Q230 -1917178097521 4637983285001 -3292186935702 -13111563173570 -4783712298770}
\hbox{Q235 10678255123527 43642095587251 -17996023753286 -206031528422068 -104332396768979}
\hbox{Q240 275646058809426 122545014268047 -62715695282332 -65828844806415 -243030135553135}
\hbox{Q245 105774601473781 -130896463160811 445948913576334 16753212541965 -76774176093439}
\hbox{Q250 -42979602471752 61154363962302 -127061020395206 -225195484884385 -248178604066327}
\hbox{Q255 313521379648142 -4709267332825 181672640948867 196254408493841 -129737044866861}
\hbox{Q260 94981107476749 -165207009836913 -193467431732260 190653462885879 769980614606105}
\hbox{Q265 -479998088091399 155478506053054 -236610873404320 278392013471488 -437500952083919}
\hbox{Q270 205954230733124 -226666328742382 202273625261839 -80876253374225 -94416771952587}
\hbox{Q275 324450350582807 -90192267795717 459992223632177 -736987901757258 165640833527745}
\hbox{Q280 -120540780549816 57376743857454 -558815707623645 268274438184653 140288643234598}
\hbox{Q285 119776448379126 92731120608769 -127062504910546 2460925095274 -221097886593395}
\hbox{Q290 190788863761238 152839973793523 -10485424315577 13399787193773 20744529420225}
\hbox{Q295 -10359539317710 9703145618485 1339166021918 -20491859590004 -7308571844841}
\hbox{Q300 -121652107012815 -2011988398168 61859565362867 -22815041073871 -69295577216794}
\hbox{Q305 -307945251800138 26122564654530 114957136206912 255039180785193 16700447068204}
\hbox{Q310 152507123714061 -197010712131065 19253993854923 632913843799798 -21406201747330}
\hbox{Q315 -139453331440277 -298262729992165 69238779082128 21406765690805 -88457501986592}
\hbox{Q320 10395890572024}
\hbox{R001 -291526692210540 -49604176721 16035430592 -436303231353 68598370668 313158242199}
\hbox{R007 497648055347 587759895504 -1747115273920 1365897823910 3106108930993}
\hbox{R012 -1964571079676 -1614221224363 2572169136308 -3229107757061 -1952284371986}
\hbox{R017 -636728149853 20695689516506 -8625672297591 14517945713904 -11365898217525}
\hbox{R022 12123865429390 -9166405622911 41985093524779 -8561049507559 11086449670444}
\hbox{R027 -40652348323068 110583176099506 25326576663 -10109391751499 -65852937028463}
\hbox{R032 -42930434461321 12432656406942 -16271292679316 44316512986559 -708321416907}
\hbox{R037 -1490011727686 8753103896506 9720072629004 3531213807342 -94361644523182}
\hbox{R042 -21955372309222 3163472792250 49663245397925 -20783333655758 1252143225764}
\hbox{R047 2196008756857 -37607443379875 15164125797607 -6724006788905 19476655542298}
\hbox{R052 63390837729721 -38714741804871 20862962140312 337971222952422 -472087299713801}
\hbox{R057 107334293135441 -1670537040316 -8780155337884 346646742662526 -480727064387552}
\hbox{R062 -19536422690877 -787885419048465 1088238807523778 330428220224011 -202544969630486}
\hbox{R067 -164208880034356 18345456600628 -229365613030223 -75733156236301 -4161289828}
\hbox{R072 -5640755909 -31885431750 -29895180257 -38868887561 25405369293 -7486769770}
\hbox{R078 -238126859452 203124702997 161667239701 -2243181198570 49538780652 -2607252997025}
\hbox{R084 4772198476520 121720307266 1689797476633 -480679467118 165777149393 3012728182024}
\hbox{R090 -3869505070625 222190688204 -1922994917938 -226469147504 714911875183 -51602129128}
\hbox{R096 -620405531509 133689314996 -2618772328203 -579986226682 3050153588200}
\hbox{R101 -2746575367217 -3595809338587 -577357198948 3788974041122 7508219368066}
\hbox{R106 -2332692690079 -7047743547056 6330978713814 -592513611253 8035785321217}
\hbox{R111 -1859090777193 9748480067601 -3052914389611 -7613188229984 6637400139090}
\hbox{R116 1458259139181 -766755642110 -1249343122650 1024463117301 -1641736892585}
\hbox{R121 320923727689 -177662196748 1393575133150 -463321015461 9722945353681}
\hbox{R126 -15811478626383 6628223776831 -4808834215993 13299394692227 -4205011678960}
\hbox{R131 10984239292487 -461974552290 -6770150550524 5161827069378 382744852975689}
\hbox{R136 -52041943056 2808519996672 -763033174282 71325717464 -1382980672060 -2857011699395}
\hbox{R142 2292765751191 -790164964015170 271478570994599 -1191937028067154 -6829125745127}
\hbox{R147 -490414144287257 1388189529895879 562887158998479 -559850845559037}
\hbox{R151 160154088135242 254662965716125 99539929712527 -51462806291203 -64079616146353}
\hbox{R156 -250485246883759 303687879061707 7260569605330 -167584786435129 -69546393766611}
\hbox{R161 312737018685248 21593589478645 -439627059482725 32117169818135 179763877629408}
\hbox{R166 -213752852868 -4781310373884 -5406637087951 3131716944081 -30900499670172}
\hbox{R171 117844897025953 -159439209065120 87120378518545 -14471130066989 -1428609342866}
\hbox{R176 -1650553725542 -38248590763426 40548104634238 589388313163 1059167276812}
\hbox{R181 -8984143143109 -4868437320341 -1724435976944 -2159537890004 -7126796116883}
\hbox{R186 -19532943770994 24514040919611 -3105663919634 11908626644287 7088494202810}
\hbox{R191 1168764482056 2804773079289 142506955681990 -84853448887250 -36277715125}
\hbox{R196 286085477187 13608620839 425777764478 127506909190 383810413092 -245812015241}
\hbox{R202 8848300851597 -5968788759595 -140046002197 -300933103011 -8651488940856}
\hbox{R207 12124326942167 952127049885 299096800876 -13572578339831 1164317020140}
\hbox{R212 14529086954668 -886086249768 35507544571 3202879430626 -5994990344740}
\hbox{R217 2726144502328 -15594539357 582108979799539 -96452133108088 26749748883995}
\hbox{R222 126760529445435 -28674317169943 -22013482238019 -1575527201093 25475152801832}
\hbox{R227 588755068467 3128757152734 3280458549148 -3289959235987 3274687687251}
\hbox{R232 -1681758561294 5212258025390 -2611793853669 -65012501723853 13019493429912}
\hbox{R237 130832530870020 -242066213220269 211258139755376 -1398673015839806}
\hbox{R241 851684643571357 181638793841858 40529343222422 -513101761583355 -124723204225084}
\hbox{R246 -35386128306 688334537756579 48717422977478 -234651135462403 -32617151545833}
\hbox{R251 305803113951634 7667449863376 -356712053656508 620555124697539 -222189791819010}
\hbox{R256 -7559373988417 -578470932644597 -433891846394874 208152091025168 -53475006161182}
\hbox{R261 421525905104501 -109428122037224 249679944290809 -856677606440215 44813298745179}
\hbox{R266 70065218263365 561948648167597 355713903206413 686067802116488 -211670442782117}
\hbox{R271 108129107136798 -530028870542143 2147662387485 -245223412176832 679179720875396}
\hbox{R276 -338574098044009 638946662458935 -182047753470992 128418591048453 -47998243956345}
\hbox{R281 -188776248352278 -524988899105556 -138350035150502 -39724782556031}
\hbox{R285 -127343535090602 394637218595643 -514462484355361 115497403473266 -770039298234403}
\hbox{R290 284116005706994 403489961723037 4064528858746 68713332234857 -48061838467153}
\hbox{R295 35415570415741 -47633005659326 734527920745 165328870872729 -9752130917857}
\hbox{R300 -205440549260778 1193386477782 564140510466175 -580435435719376 123476892983717}
\hbox{R305 -1128663790992394 479803163694004 -276560394714962 351463388477313}
\hbox{R309 -288419562348305 371274410283673 -1578263707543525 1258208655358520}
\hbox{R313 2692828055746774 -648914066289553 -135067591077475 -652235627482662}
\hbox{R317 1177247034273767 -492748716172174 -1368798011888253 -138916943439307}
\hbox{S001 -307625969996389 -795508084683 4075777613461 4656732675347 2636996321712}
\hbox{S006 2286545284419 -4803794341498 356662042952 1690834675341 16820493439416}
\hbox{S011 17606859205165 4042008646691 11546593485957 -7018124741482 3314151069362}
\hbox{S016 -367091732470 2808782608925 -38284565557807 27268988930002 -150972746626401}
\hbox{S021 11084359010540 -839971854755 4146470315481 -105314294358193 -8394655521954}
\hbox{S026 -34999323695553 88328546052678 -168712754646437 -1289289359838 174808314602426}
\hbox{S031 9042363737253 45285059560952 -30527276262365 66399930361479 -13890986640205}
\hbox{S036 2739531489734 -8342435136089 70402184718673 -26166878956410 -23880074320283}
\hbox{S041 112334339792291 45583170263931 -67091928672248 -112962886099514 77966557431118}
\hbox{S046 -16961354080664 22638353787585 149472069368110 -127532749891374 84033338611991}
\hbox{S051 -42225565718869 227862322432873 98933842565016 -48254454420211 -1816076258180646}
\hbox{S056 2451900783471140 -1370638936345780 127043303914059 88633365783555}
\hbox{S060 -1859783750751373 885624524779867 -216777023620837 1584046918693158}
\hbox{S064 -1635311181080853 -999755736705680 525103001605492 849860048986910 51318635971169}
\hbox{S069 1557234085474865 -119821179543418 549348141733 -222881019436 -15446177731}
\hbox{S074 11039044313 -644113923232 -625913434566 213207153551 2801175015400 15904289095044}
\hbox{S080 -1512006790530 -666719137466 185900289867 -1204835231550 4341663919413}
\hbox{S085 253750355603 13892813062061 -285917507342 -2272440198995 237304880141 620520379260}
\hbox{S091 -1996059883168 -6825822652464 4542982102007 2323543063156 108589571720}
\hbox{S096 -9428249210513 -17406544667533 -35935554742218 24385555523859 7759127147213}
\hbox{S101 52667396400370 4596119346984 5521661140576 -3800828637005 -28916731041584}
\hbox{S106 6522328687674 -19725442758861 -7981843911448 -17054601664649 22163663514504}
\hbox{S111 10679780201850 46546679275706 -29969422490412 -16047860199280 16558326985018}
\hbox{S116 6443540775813 2323941387116 -9112253606773 845092482128 -5813514329165}
\hbox{S121 110394930066 -395362284958 8408290475911 -4149601940749 -68881258275436}
\hbox{S126 69040039964711 -9268825655129 -5446363984619 -158472686073242 28605368348055}
\hbox{S131 -37598938904296 5500180423689 -43350640634581 -88124915047157 -1931641724777399}
\hbox{S136 -50437108322 -25998419965098 11043435086507 14321643197558 245197434276}
\hbox{S141 12205223934284 -2686550426977 870024675051949 -796880349801836 -843979655046237}
\hbox{S146 843441119753474 -1665767583530907 2255151549217711 1264549340041987}
\hbox{S150 210872309313618 -1173588793586520 -461257342419707 -16104175740787}
\hbox{S154 -1772351711912041 -228657946125063 1102923262543309 -1727655793562787}
\hbox{S158 56429007399212 1338812182318106 445013918622491 -1510865798041727}
\hbox{S162 -159828525892271 1875523633690573 100609613410511 -700921533885870 2814552161743}
\hbox{S167 -33326526212833 27601754839423 10065269787095 75114654587581 -263499418366918}
\hbox{S172 302068243062380 -106901504507441 -6704063538541 292439693620 -7437239726367}
\hbox{S177 154398728383798 -160685462700031 -1155922294853 -2297768859666 114015169947041}
\hbox{S182 11658109139990 6564213077853 15549324704534 -157621445180383 284282420965634}
\hbox{S187 -6665722996125 56683651318926 18615510162092 -4297538007167 -5290152216504}
\hbox{S192 -3944329672365 105792379463207 101309255785084 50290104543 -452955617821}
\hbox{S197 66164993960 -335826025843 2022270436832 -2435267590792 -1880762226952}
\hbox{S202 -77160943199968 33976082800625 710306488629 1426286596033 34500049249024}
\hbox{S207 -35700531962140 -9205775407772 20730872720540 98099822945293 -10878019605859}
\hbox{S212 -72744295394158 -1824011936019 -54475865970 -23995572886460 47023102169260}
\hbox{S217 -21301637902350 77046371946 -603639830328003 -403638029560796 -88217218932190}
\hbox{S222 509184599077977 72822659121187 424850905563317 -3782492851955 -218556545659392}
\hbox{S227 14892674896111 -19411334425860 -11276904537655 -21464940000769 57544343347671}
\hbox{S232 -58813057950720 -70763898218224 58763346552032 293470195194398 589827229525475}
\hbox{S237 -608746338392779 -1818585207518785 -1644640559809550 6846080183359434}
\hbox{S241 -1560851389269085 -902960574200859 -772712878474949 -1270901665049605}
\hbox{S245 1243298494138933 -779166623363662 2270287013968095 197203727232365}
\hbox{S249 -1126581996653411 -209911093750372 769844249639940 72629398622946 314231520606470}
\hbox{S254 -2197989820409109 871745676060002 -20229886287404 1582520595999232}
\hbox{S258 1263173418575565 -953499713151525 306838506548126 -1086481126236388}
\hbox{S262 -535730138527265 -1275371540611933 4063581280021684 221870163511209}
\hbox{S266 572771128633372 -990837836316954 24061073763433 -2369748242728367}
\hbox{S270 1099529531757114 -700337704800412 1268621732712342 -71511477347217}
\hbox{S274 458429874537168 -351392567054026 1283897729239580 12615897020750}
\hbox{S278 -1880329976225346 -282774446193753 -450021029347687 324313152809273}
\hbox{S282 -967993809529029 1099848807621181 469320251027023 433841037858383}
\hbox{S286 -437687312384969 631153838204979 -499912397189420 540413592558017 420699495700082}
\hbox{S291 265175529621089 112529846027252 -72302317482750 72885073386308 -168070207752014}
\hbox{S296 323143730109131 6461109301490 -1169630163802416 -31791500299406 -796012993225925}
\hbox{S301 86166171172 -1906185530336826 1849402164323718 -945949137480833 1849144475005818}
\hbox{S306 -2048953712729102 2336346826854030 1502630051672222 1022329712074322}
\hbox{S310 -134611104359453 4810389805307819 -3952703374802488 -4710316343465064}
\hbox{S314 2656860685589074 -783955079380247 275494817949884 -3515813789540457}
\hbox{S318 1674356569252652 3033513799861561 799043436402947}
\par\noindent\textbf{D027}\phantomsection\label{tab:seed_d027}\quad Five rows of $V$ in Definition~\ref{def:rep_five}\par\nobreak
\hbox{D0270001 -6423669014928219 59046464536561709 62334068080854650 248035555297584987}
\hbox{D0270002 255276671498847050 -6615803929753964 54626886474273381 106746900714546815}
\hbox{D0270003 -3258224916865460 237690478025451446 5412427554508750 6762663821505277}
\hbox{D0270004 10507871720243710 515042198163140841 29420475137796878 520067460611662291}
\hbox{D0270005 -247535719166330160 915583962099846 -96072773653412879 -100844605162044132}
\hbox{D0270006 27464773412054723 -247916118837953416 -227372849878493534}
\hbox{D0270007 -97310345146151823 -182703560999912698}

\clearpage
\appendix
\section*{AI Disclosure}
The authors began working on this problem with AI assistance on July 20, 2026. The paper was completed on December 17, 2026. The AI tools used in this paper were ChatGPT Astra 6.3. Over those five months, the authors used AI tools to understand all of the papers in the literature. The major ideas came from the authors. The authors determined on their own what should be proved and guided AI to perform calculations and prove lemmas. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. All proofs have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The authors take full responsibility for correctness of the entire paper.

\bibliographystyle{alpha}
\bibliography{ref}

\end{document}